\documentclass[11pt,a4paper]{article}
\usepackage[width=154mm,height=238mm,headheight=14pt,headsep=7mm,footskip=11mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[final,protrusion=true,expansion=true]{microtype}
\usepackage{amsmath,amsthm,amssymb,mathtools,mathrsfs}
\usepackage{booktabs,enumitem,needspace,fancyhdr}
\usepackage[unicode,hidelinks,bookmarksnumbered]{hyperref}
\usepackage{bookmark}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\setlist{leftmargin=*,itemsep=.23em,parsep=0pt,topsep=.44em}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{0pt}{-3.3ex plus -.8ex minus -.15ex}{1.65ex plus .25ex}{\normalfont\large\bfseries}}
\renewcommand\subsection{\@startsection{subsection}{2}{0pt}{-2.55ex plus -.65ex minus -.15ex}{1.05ex plus .2ex}{\normalfont\normalsize\bfseries}}
\makeatother
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\T}{\mathbb T}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\HH}{\mathcal H}
\newcommand{\id}{\mathbf 1}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\mathrm d}
\newcommand{\ee}{\mathrm e}
\newcommand{\eps}{\varepsilon}
\newcommand{\NS}{\mathrm{NS}}
\newcommand{\Ram}{\mathrm{R}}

\newcommand{\Lie}{\mathcal L}
\newcommand{\fC}{\mathfrak C}
\newcommand{\cA}{\mathcal A}
\newcommand{\cD}{\mathcal D}
\newcommand{\cE}{\mathcal E}
\newcommand{\cF}{\mathcal F}
\newcommand{\cK}{\mathcal K}

\newcommand{\cP}{\mathcal P}
\newcommand{\cR}{\mathcal R}
\newcommand{\cS}{\mathcal S}
\newcommand{\cT}{\mathcal T}
\newcommand{\cV}{\mathcal V}
\newcommand{\cY}{\mathcal Y}
\newcommand{\cZ}{\mathcal Z}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\Dol}{\bar\partial}

\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Span}{span}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\rk}{rank}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\ad}{ad}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\vol}{vol}
\DeclareMathOperator{\sinc}{sinc}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\Pf}{Pf}
\DeclareMathOperator{\sgn}{sgn}

\newcommand{\step}[1]{\par\smallskip\noindent\textit{#1.}\enspace}
\begin{document}

\hypersetup{
  pdftitle={A Construction of N=(2,2) Superconformal Field Theories from Calabi-Yau Metrics},
  pdfauthor={Ziyang Jiang and Xingzhou Wang},
  pdfsubject={Block integrals, sewing and the large-volume limit}
}

\title{\Large\bfseries
A Construction of $N=(2,2)$ Superconformal\\[.35ex]
Field Theories from Calabi--Yau Metrics}
\author{
  \normalsize Ziyang Jiang\thanks{Email: \texttt{zjiang29@ncsu.edu}}
  \qquad\qquad
  \normalsize Xingzhou Wang\thanks{Email: \texttt{xwang268@ncsu.edu}}
}
\date{}
\maketitle
\thispagestyle{plain}
\vspace*{-1.6em}
\begin{abstract}
We present one analytic approach to constructing a two-dimensional superconformal field theory from a Calabi–Yau metric. Relevant work includes Nemeschansky and Sen’s analysis of conformal invariance in supersymmetric sigma models, Segal’s sewing formalism, the full field algebras of Huang and Kong, Moriwaki’s algebraic treatment of spectral flow, and the geometric limits studied by Roggenkamp and Wendland. Let $g_X$ be a Ricci-flat Kähler metric on a compact Calabi–Yau manifold $X$. For $B=0$ and $g_t=t^{-2}g_X$ with $t>0$ sufficiently small, we use a common family of block integrals on each nonflat representative and the free theory on the flat factor. Combining the factors and taking the finite quotient gives the circle Hilbert spaces and fields of a unitary $N=(2,2)$ theory with $c_L=c_R=3\dim_{\mathbb{C}}X$. Three comparisons on a surface of genus two suffice to change a nonseparating cut. As $t\downarrow 0$, the rescaled energies and three-point coefficients on the same low-energy subspaces recover the Laplacian and pointwise multiplication on $X$. Together they determine $g_X$ up to isometry.
\end{abstract}
\medskip
\section*{AI use and credit}
\addcontentsline{toc}{section}{AI use and credit}

OpenAI's Codex, running GPT-6.3 Astra, generated the \textbf{entire paper}, including all mathematical arguments and proofs in Sections 1--63 and Appendix A. Codex ran continuously for five and a half days, alternating between the two authors' accounts. The same model checked the proofs nine times, but no human has checked them line by line or understood them. \\

The authors claim \textbf{no credit} for this work. They believe that the credit, or at least most of it, belongs to the first person to understand the arguments and write them up well.

\section{The construction problem}\label{s:question}

Let $X$ be a compact connected smooth Kähler manifold of complex dimension $d>0$. Fix the complex structure $I$, a Ricci-flat Kähler metric $g_X$ and a nonzero parallel holomorphic volume form $\omega_X$. We consider the ray
\begin{equation}\label{e:given}
g_t=t^{-2}g_X,\qquad B=0,\qquad
\dd\mu_X=\frac{\dd\vol_{g_X}}{\vol_{g_X}(X)},\qquad 0<t<t_0(X).
\end{equation}
We seek a construction in which the data in \eqref{e:given} specify a single family of integrals. These integrals must give the states on a circle, the local fields and the amplitudes on spin surfaces of every genus. How can one recognize the initial metric in the resulting theory? We use the low-energy spectrum together with the products of the corresponding fields.

There are two distinct limits. First fix $t>0$. Every cut, every number of insertions and every genus must use this same $t$ as the mesh tends to zero. Then let $t\downarrow0$ to identify the target. Write $\Delta_X=\dd^*\dd$ on functions. For $\lambda>0$, $\lambda\notin\Spec\Delta_X$, the scale is fixed by
\[
\Delta_{g_t}=t^2\Delta_X,\qquad
\id_{[0,t^2\lambda]}(\Delta_{g_t})=\id_{[0,\lambda]}(\Delta_X).
\]
Indeed $g_t^{-1}=t^2g_X^{-1}$ and $\dd\vol_{g_t}=t^{-2d}\dd\vol_{g_X}$. The constant volume factor cancels in the divergence. In the theory the corresponding operator is $A=L_0^++L_0^-$ above the Neveu--Schwarz vacuum. The two-point function gives its spectral windows. To identify multiplication one needs the three-point function on the very same states.

The test identifies the limiting metric. At fixed $t$ it does not establish uniqueness of quantization or equality with an independently defined quantum nonlinear sigma model.

\subsection{Previous work}
Friedan \cite{Friedan} related renormalization of the nonlinear sigma model to the target metric. Alvarez-Gaum\'e, Coleman and Ginsparg \cite{ACG} studied finiteness for supersymmetric models. On Calabi--Yau manifolds, Nemeschansky and Sen \cite{NemeschanskySen} studied the correction to the Ricci-flat metric required for conformal invariance. Sen \cite{Sen} showed that the central charge retains its free-field value through order $(\alpha')^4$. The metric correction motivates our choice of comparison point in Section~\ref{s:intrinsic}. We estimate the remainder at fixed coupling. Gepner \cite{Gepner} approached compactification using $N=2$ minimal models.
For an earlier moduli-dependent Lagrangian
construction on Calabi--Yau hypersurfaces see
\cite{FGMP}.

Malikov, Schechtman and Vaintrob \cite{MSV} constructed the chiral de Rham complex, a sheaf of vertex superalgebras. For its supersymmetry and relation to sigma models see \cite{HZ,EHKZ}.
Heluani \cite[Theorem~6.2 of the preprint]{Hel}
constructed two supercommuting $N=2$ superconformal
vertex algebras, each of central charge $3d$, in the
global sections of the smooth chiral de Rham complex
of a Calabi--Yau manifold of complex dimension $d$.
The abstract Neveu--Schwarz brackets in \eqref{e:fullN}
at level $d$ agree after normalization. Here the
additional issues include their unitary realization
on circle spaces obtained by reflection, sector
change, sewing and the metric limit. We do not
identify the two state spaces. Kapustin and Orlov \cite{KapustinOrlov} constructed vertex algebras for complex tori.

Huang and Kong \cite{HuangKong} introduced full field algebras as an algebraic formulation of genus-zero full conformal field theory. Let $V^L$ and $V^R$ be simple vertex operator algebras satisfying their hypotheses. For a conformal full field algebra over $V^L\otimes V^R$, they constructed genus-one correlation functions and gave necessary and sufficient conditions for their modular invariance \cite{HuangKong2}. For Calabi--Yau manifolds, Huang \cite[Problem~8.2]{Huang} formulated a program for constructing full $N=2$ theories from the representations of the corresponding vertex operator superalgebras. Moriwaki \cite[Sections~2 and~3]{Moriwaki} developed the
cohomology theory of unitary $N=(2,2)$ full vertex operator
superalgebras. For such an algebra $F$, he constructed
spectral flow algebraically as a two-parameter family of
twisted $F$-modules and related its periodicity to the
existence of top-degree cohomology classes.

A question common to the geometric and algebraic approaches
is how the chiral symmetries act on the space of states.
We start from the metric and obtain the circle Hilbert
spaces by reflection. In Section~\ref{s:quotflow}, we use
a Ramond field, its radial adjoint and the current modes
to construct a unitary map from the Neveu--Schwarz space
to the Ramond space. Theorem~\ref{t:flow} and
Corollary~\ref{c:flowmodes} show that this map implements
half-unit spectral flow.
For the relation of half-unit spectral flow to
Ramond ground states see \cite{LVW}.

We use sewing in the sense of Segal \cite{Segal}, with a metric specifying a representative of the anomaly line. Reflection follows the principle of Osterwalder and Schrader \cite{OS1,OS2}. Our proof of positivity must take account of the errors at a cut before passing to the Hilbert space. For free fields we use the fermionic sewing construction of Tener \cite{Tener} and the determinant gluing formula of Burghelea, Friedlander and Kappeler \cite{BFK}. The compactified boson calculation of Guillarmou, Kupiainen and Rhodes \cite[\S8.6]{GKR} provides a comparison in the scalar case. We keep the affine holonomy and the integral winding classes in the quotient construction.

Kontsevich and Soibelman \cite[\S2]{KS} and Roggenkamp and Wendland \cite{RW,RWmetric} study the geometry of degenerating conformal field theories, in particular a limiting algebra and a rescaled energy operator. For a Riemannian manifold $M$, Huang
\cite[arXiv v3, Theorem~5.3 and \S6]{HuangRiemannian}
proposes an embedding of $C^\infty(M)$ into a left module for a
meromorphic open-string vertex algebra. In that construction he
identifies the Laplace--Beltrami operator on smooth functions with
the coefficient of $x^{-2}$ in a vertex operator. Our proof does not
use this construction. For the determination of a closed, connected Riemannian manifold by its Laplace spectrum and eigenfunction triple products see Schaefer \cite[Theorem 1]{Schaefer}. Here $X$ and $\Delta_X$ are prescribed. The content of Theorem~\ref{t:geomlow} is the simultaneous identification of the entire low-energy projection, its operator and its three-point form, including multiplicities. The last metric identity in Section~\ref{s:metricread} is the ordinary Leibniz formula for the Laplacian.

\subsection{Structure of the proof}
Theorem~\ref{h:input} establishes three analytic comparisons
for a single family of integrals. At a cut we compare the trace-norm and Hilbert--Schmidt limits on the same circle spaces. Proposition~\ref{p:jointuse} assembles these estimates and fixes the order in which the spectral windows are chosen. In Section~\ref{s:metricread} we undo the sampling on those windows to recover the metric.

\section{Statement and order of proof}\label{s:result}

We use the normal finite Riemannian covering of \eqref{e:targetcover}. The index $i$ labels a simply connected nonflat factor, $n_i=\dim_\C M_i$, and $G$ is the deck group. Its stabilizer at $i$ acts on $M_i$ through a finite group $\Gamma_i$. Components of an orbit use the same choices after transport. There are only finitely many representatives. Thus the minimum of the positive thresholds for these choices is positive. We reserve the notation $n$ for a single nonflat factor and use $u=2\sqrt\pi\,t$.

\subsection{What must be compared}
The proof proceeds in two steps.
Theorem~\ref{h:input} establishes the three analytic comparisons
below for a single family of integrals on each nonflat
representative. Theorem~\ref{t:main} uses these comparisons
to construct the field theory. Corollary~\ref{c:construct}
then applies the construction to the geometric data
in \eqref{e:given}. It is essential that all three comparisons
hold for the same integrals, since equality of partition
functions alone would leave the operators at the cuts
undetermined.

\begin{theorem}[Simultaneous analytic comparisons]\label{h:input}
For each nonflat representative $M$, let $\Gamma$ be the finite group
of holomorphic isometries induced by its stabilizer. With the choices
of Section~\ref{s:block}, there exist $u_\circ>0$ and a
$\Gamma$-invariant solution of \eqref{e:curve} on the half-line
$-\infty<s<\log u_\circ$, where $u=\ee^s$. For each
$0<u<u_\circ$, a single family of integrals and a common system
of circle spaces and maps satisfy the following assertions
simultaneously.

\begin{enumerate}[label=\textup{(\roman*)},ref=\roman*]
\item\label{h:common}
The compatibility identity and estimates in \eqref{e:Breal} hold
on the parameter ball of Theorem~\ref{t:compat}. Along the common
curve, the actual compressed operators satisfy the conclusions of
Proposition~\ref{p:actual-comp}, and the residuals satisfy
\eqref{e:h0}--\eqref{e:h2} of Proposition~\ref{p:half}.
In particular, \eqref{e:loczero} holds. The periodic densities
satisfy the scale and Ward equations through the retained degrees,
with the completion of Lemma~\ref{l:completion} for periodic spin
on both cycles.

\item\label{h:open}
With the normalization \eqref{e:xi}, the estimates of
Sections~\ref{s:flat}--\ref{s:poles} hold in their respective
ranges of periods and cuts. The same circle spaces and maps
realize \eqref{e:alignempty} and \eqref{e:markedalign} for every
fixed admissible finite word. The bound $u_\circ$ is independent
of the length of the word. For each fixed target window in
Proposition~\ref{p:targetcluster}, the corresponding estimates
hold after decreasing the upper bound on $u$, without changing
the construction at any admissible $u$.

\item\label{h:currents}
The resulting measured fields satisfy the separated contour
identities of Sections~\ref{s:edge}--\ref{s:stress}, including
the conclusions of Proposition~\ref{p:oppreal} and
\eqref{e:scalartranslation}. The changes of axis in
Section~\ref{s:clock} and the reflected ramified integrals in
Sections~\ref{s:tips}--\ref{s:openbranch} have the limits
established there for every fixed admissible finite word.
In particular, \eqref{e:spaceall}, \eqref{e:tipreflect},
\eqref{e:branchremove} and \eqref{e:opentight} hold on the
circle spaces of \textup{(ii)}.
\end{enumerate}
\end{theorem}

\begin{proof}
Corollary~\ref{c:local} supplies the common invariant curve
and the vanishing assertions in \textup{(i)}.
Corollary~\ref{c:opencommon} identifies the closed and open
limits on the same circle spaces. Section~\ref{s:commoninterval}
establishes a common range of parameters for the comparisons.
The simultaneous verification of \textup{(i)}--\textup{(iii)},
including the compatibility of the spectral windows and the
preservation of the earlier limits under the choices at the
ramified ends, is given in the proof of
Proposition~\ref{p:jointuse} in Section~\ref{s:simultaneous}.
\end{proof}

The verification for a nonflat factor occupies Sections~\ref{s:block}--\ref{s:openbranch}. Proposition~\ref{p:jointuse} specifies which choices must be made together. In particular, the change of time direction on a marked surface of genus two in Proposition~\ref{p:sample} will use the two readings of one integral with the spin lifts and the flat bundle fixed.

In part \textup{(d)} of the following theorem, write
$V=\id_{[0,\lambda]}(\Delta_X)L^2(X,\mu_X)$ for the spectral window.
We view the three-point forms as complex trilinear forms on
$\overline V\times V\times V$, evaluated at $(\bar f,v,h)$.
Their norm is the supremum of the absolute value over the three unit balls.

\begin{theorem}[From the comparisons to the field theory]\label{t:main}
For each nonflat representative, use the data of
Theorem~\ref{h:input} with the spectral windows chosen
as in Proposition~\ref{p:jointuse}. For $X$ as in \eqref{e:given} and $0<t<t_0(X)$ the construction gives the following data.
\begin{enumerate}[label=\textup{(\alph*)}]
\item
Two $\Z/2$-graded Hilbert spaces $\HH_{\NS}(X),\HH_{\Ram}(X)$ carry two supercommuting unitary $N=2$ actions as in \eqref{e:fullN}, of level $d$ and central charges $c_L=c_R=3d$. Put $S=L_0^+-L_0^-$. With $\Pi$ the parity operator, the vacuum and heat operators satisfy
\begin{equation}\label{e:mainenergy}
\begin{aligned}
\ker A|_{\NS}&=\C\Omega_X,\quad \Pi\Omega_X=\Omega_X,\quad
A|_{\Ram}\ge d/4,\\
\Tr_{\HH_\sigma(X)}\ee^{-sA}&<\infty\quad(s>0),\qquad
\ee^{\pi\ii(J_0^++J_0^-)}=\Pi .
\end{aligned}
\end{equation}
There is a unitary half-unit spectral flow $\mathcal U:\HH_{\NS}(X)\to\HH_{\Ram}(X)$ with shifts $\eta_\tau=-\tau/2$ for $\tau=\pm1$, acting as in \eqref{e:flowmodes}.
\item
Finite-energy states define fields on compatible spin sectors. Their products and iterates agree on their common domains with consistent lifts and the graded exchange sign. The sums over complete orthonormal energy bases converge absolutely and locally uniformly there. Radial reflection gives the adjoint identity on finite-energy matrix elements and the Hilbert adjoints after positive heat evolution on both sides.
\item
Each compact oriented spin Riemann surface with
analytic parametrized boundary and strictly positive
collars has an amplitude $\mathcal A_X(\Sigma,g)$
for a smooth compatible metric $g$. Closed surfaces
of every genus are included. On a surface with boundary
we first take $g=|\dd z/z|^2$ on boundary collars and
use the Weyl extension below for other compatible
metrics. For cylindrical metrics near the boundary,
sewing is Hilbert contraction with the specified lifts. Reflection gives the adjoint. For $\phi=0$ in the prescribed collars,
\begin{equation}\label{e:mainsew}
\begin{aligned}
\mathcal A_X({\rm cyl}_{s,\theta})&=\ee^{-s(A-d/4)}\ee^{\ii\theta S}
\quad(s>0),\\
\mathcal A_X(\Sigma,\ee^{2\phi}g)
&=\exp\!\left(\frac{d}{8\pi}\int_\Sigma
(|\nabla_g\phi|^2+2K_g\phi)\,\dd\vol_g\right)\mathcal A_X(\Sigma,g).
\end{aligned}
\end{equation}
\item
For each $\lambda>0$ off the spectrum of $\Delta_X$ and $0<t<t_\lambda\le t_0$ there are compatible unitaries
\[
W_t:\id_{[0,\lambda]}(\Delta_X)L^2(X,\mu_X)\longrightarrow
\id_{[0,t^2\lambda]}(A)\HH_{\NS}(X),\qquad W_t1=\Omega_X .
\]
In operator norm and in the norm of trilinear forms, respectively,
\begin{equation}\label{e:maintarget}
\begin{aligned}
t^{-2}W_t^*AW_t&\longrightarrow \Delta_X|_{[0,\lambda]},\\
\ip{W_t f}{\cY_X(W_t v,1)W_t h}
&\longrightarrow\int_X\bar f\,v h\,\dd\mu_X
\qquad(t\downarrow0).
\end{aligned}
\end{equation}
These limits, with conjugation, determine the Riemannian metric up to isometry.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{t:main}, with references to the constructions below]
First work on a nonflat representative. For fixed $u$, parts (i) and (ii) of Theorem~\ref{h:input} supply the same positive circle in the trace and in the open cylinder. In part (iii) the equality of simple poles with the measured derivatives identifies the generator acting on those scalar columns. The use of higher states is explained in Proposition~\ref{p:gen}. Theorem~\ref{t:central} then fixes the central term and the additive constant of the Hamiltonian.

Theorems~\ref{t:unfoldreg} and \ref{t:capunit} allow a circle on a branch piece to be filled by a vacuum. For any three disjoint closed coordinate discs, write $E_i$ for the energy on each leg and $C_{ijk}$ for the resulting three-point coefficients. By Theorem~\ref{t:threedisc}, with some $\epsilon>0$,
\begin{equation}\label{e:mainlone}
\begin{aligned}
\sum_{i,j,k}|C_{ijk}|
&\le\left(\sum_{i,j,k}|C_{ijk}|^2
\ee^{2\epsilon(E_i+E_j+E_k)}\right)^{1/2}
\prod_{r=1}^3\big(\Tr_{\HH_r}\ee^{-2\epsilon A_r}\big)^{1/2}<\infty .
\end{aligned}
\end{equation}
Here $\HH_r$ are the three boundary spaces. The same inequality with $\epsilon/2$ leaves a positive margin. It applies also to a contraction of two legs of one tensor, since restricting an absolutely summable family to a diagonal decreases its absolute sum. Theorems~\ref{t:exchange}, \ref{t:radadj} and \ref{t:assoc} give exchange, reflection and the two convergent channel expansions. The metric factors agree on changing a separating cut by Theorem~\ref{t:fourholed}. For a nonseparating cut we compare the two time directions on one marked surface, vary three discs, and apply Proposition~\ref{p:onehandle} and Theorem~\ref{t:curvedsew}.

Include the torus by Sections~\ref{s:cover}--\ref{s:flatlocal}. Take the unramified covers for the permutation orbits before the finite sum over bundles in \eqref{e:quotsew}. Theorem~\ref{t:quotsew} and \eqref{e:quottail} give (b), (c) and the heat bound. Indeed the contributions to each central term add to
\[
3d_0+\sum_{i\in I}3n_i=3d,\qquad
\frac{c_L+c_R}{24}=\frac d4,\qquad \frac{3d}{24\pi}=\frac d{8\pi}.
\]
For the extension in (c), choose a compatible $g_0$
cylindrical on smaller boundary collars, using smooth
cutoffs there. For $g=\ee^{2\sigma}g_0$ put
\[
 \mathcal A_X(\Sigma,g)=
 \ee^{\mathcal W(g_0,\sigma)}\mathcal A_X(\Sigma,g_0)
 \quad\text{with $c=3d$ in \eqref{e:Weyl}.}
\]
If $g_1=\ee^{2\alpha}g_0$ is another such choice,
$\alpha$ vanishes near the boundary. Thus the first
identity in \eqref{e:Wcoc} for $(\alpha,\sigma-\alpha)$
has no boundary term and proves independence using
the adapted metric law. For $(\sigma,\phi)$ the same
argument applies when $\phi$ vanishes on the collars,
giving \eqref{e:mainsew}. The extension respects
reflection since the scalar is real and intrinsic.
Sewing is used with the stated collar condition.
The current calculation following \eqref{e:quotcross} gives \eqref{e:fullN} with $k=d$. Equation \eqref{e:boundsN} in the two chiralities gives the Ramond bound. Proposition~\ref{p:nontwist} gives the vacuum assertion. Theorem~\ref{t:flow} and Corollary~\ref{c:flowmodes} give the unitary and its action. Finally Theorems~\ref{t:pointscalar} and \ref{t:geomlow} give (d), with the metric recovered by \eqref{e:readmetric}.
\end{proof}

\begin{corollary}[Construction from the metric]\label{c:construct}
Let $X,I,g_X,\omega_X$ be as in Section~\ref{s:question}. There is $t_0>0$ such that for every $0<t<t_0$ the data \eqref{e:given} give a unitary $N=(2,2)$ theory with properties \textup{(a)--(d)} of Theorem~\ref{t:main}.
\end{corollary}
\begin{proof}
Use the cover \eqref{e:targetcover}. For each orbit $O$ of nonflat factors take one representative $M_O$. Its index stabilizer acts by holomorphic isometries. For this action, choose the data of Theorem~\ref{h:input}
as in Proposition~\ref{p:jointuse} and denote the resulting
upper bound on $u$ by $u_{\circ,O}>0$. By \eqref{e:targettransport} these choices transport consistently to the entire orbit. For the flat part use \eqref{e:bconstants} and \eqref{e:fpair}. In particular, if every factor is flat there is no comparison left to check.

Let $t_{\rm tw}>0$ be a common bound for the finitely many sector exclusions in Proposition~\ref{p:nontwist}. Choose
\[
t_0=\min\Big(\{1,t_{\rm tw}\}\cup
\{u_{\circ,O}/(2\sqrt\pi): O\ \text{a nonflat orbit}\}\Big)>0.
\]
Then $u=2\sqrt\pi\,t<u_{\circ,O}$ for each such $O$. Apply Theorem~\ref{t:main} with these integrals. The surface, the number of fields and the lengths of the positive collars do not enter $t_0$. For \eqref{e:maintarget} one first fixes $\lambda$ and then takes the smaller bound in Theorem~\ref{t:geomlow}. The construction at an already chosen $t$ is unchanged by this restriction.
\end{proof}

\clearpage
\begingroup
\makeatletter
\renewcommand*\l@section[2]{\addvspace{.31em}\@dottedtocline{1}{0em}{2.65em}{#1}{#2}}
\makeatother
\small
\tableofcontents
\endgroup
\clearpage

\section{The block integral}\label{s:block}
\subsection{The parameters and the reference operators}
Let $M$ be a compact nonflat factor of complex dimension $n$ and $\Gamma$ its finite group of holomorphic isometries under consideration. No choice of a $\Gamma$-invariant volume form of type $(n,0)$ is needed. The following choices are made once. Write
\begin{equation}\label{e:fixedscales}
\begin{aligned}
u&=2\sqrt\pi\,t,\quad s=\log u,\quad \lambda_0=-s,\quad q=1+\lambda_0,\quad
R=\ee^{\sqrt{\lambda_0}},\\
M_u&=\ee^{\lambda_0^2},\quad d_u=1-M_u^{-1},\quad
m_{\rm cut},n_{\rm prec}\asymp_L q^3,\quad Q\asymp_L q^6 .
\end{aligned}
\end{equation}
The symbol $O_*(b)$ allows $CR^j b$ for fixed $C,j$, including fixed powers of $q$. In particular $u^\delta R^j\to0$ for $\delta>0$. We use the following finite orders for fields and tests,
\begin{equation}\label{e:orders}
\begin{aligned}
G_0=H_0^{\rm ord}&=2n+12,& A_0^{\rm ord}&=H_0^{\rm ord}+\lceil G_0/2\rceil+1,\\
J_*&=4n+21,& N_*&=A_0^{\rm ord}+4,\\
q_{\rm bg}&=3G_0+A_0^{\rm ord}+8,&\beta_*&=8(A_0^{\rm ord}+6).
\end{aligned}
\end{equation}
Choose an even \(m=m_{\rm spl}\ge 8\), \(m-1>4J_*+4N_*+2n+20\). The block ratio \(L\) is an odd integer, large after these choices and independent of \(u\). We use \(b\in\{L,L^2,\ldots\}\) for a general dilation.

On the square lattice let
\begin{align}
W(p)&=\prod_{\mu=1}^2\sinc(p_\mu/2)^m,\quad
\sinc x=\sin(x)/x,\quad \widehat q_b(p)=W(bp)/W(p),\nonumber\\
(Q_bv)_j&=\sum_x q_b(x-bj)v_x,\quad
B_{b,e}=b^e Q_b,\quad S_{b,e}=\kappa_e(1-B_{b,e}B_{b,e}^*),
\qquad e=0,\tfrac12 .\label{e:blocks}
\end{align}
Here \(\kappa_e>0\), and the quotient is a trigonometric polynomial. In each coordinate the distribution \(q_b\) is the centered convolution of \(m\) copies of the uniform distribution on \(\{0,\ldots,b-1\}\). The residues of one copy are uniform modulo \(b\). Consequently the row and column sums of \(Q_b\) are \(1,b^{-2}\), and
\begin{equation}\label{e:bnnoise}
\begin{aligned}
\norm{B_{b,e}}^2&\le b^{2e-2},&
\kappa_e(1-b^{2e-2})\,\id&\le S_{b,e}\le\kappa_e\id,\\
B_{a,e}B_{b,e}&=B_{ab,e},&
S_{a,e}+B_{a,e}S_{b,e}B_{a,e}^*&=S_{ab,e}.
\end{aligned}
\end{equation}
Take $\gamma_1,\gamma_2$ to be the first two Pauli matrices. They are Hermitian and satisfy $\gamma_\mu\gamma_\nu+\gamma_\nu\gamma_\mu=2\delta_{\mu\nu}\id$. The scalar and Dirac symbols are
\begin{align}
C_0(k)&=(k\cdot k)^{-1},\qquad C_{1/2}(k)=(\ii\gamma\cdot k)^{-1},\nonumber\\
G_e(p)&=\kappa_e\id+\sum_{\nu\in\Z^2} W(p+2\pi\nu)^2 C_e(p+2\pi\nu),
\qquad K_e(p)=G_e(p)^{-1}.\label{e:sym}
\end{align}
These are the blocked continuum kernels with a Gaussian contact term, as in the free perfect action construction \cite{Bietenholz,BietenholzWiese}. We specify how the scalar constant mode is treated below. In a formula containing a single dilation write $B,S$ for the corresponding matrices. The subscripts ${\rm b},{\rm f}$ denote $e=0,\tfrac12$.

\begin{lemma}\label{l:freeblock}
Off zero momentum,
\begin{equation}\label{e:freeblock}
BG_e B^*+S=G_e,\qquad
\Gamma_b=(K_e+B^*S^{-1}B)^{-1},\qquad
H_b=\Gamma_b B^* S^{-1}=G_eB^*K_e.
\end{equation}
The operators $K_e,\Gamma_b,H_b$ have exponentially decreasing kernels for fixed $b$, including at zero momentum. For $|\alpha|\le4$ there are constants independent of $b$ such that
\begin{equation}\label{e:splineH}
|\nabla_x^\alpha H_b(x,j)|
\le C b^{-e-|\alpha|}\exp(-c|x/b-j|).
\end{equation}
Here $\nabla$ denotes the unscaled forward difference. The left conditional mean $S^{-1}B\Gamma_b$ satisfies the transposed bound.
\end{lemma}
\begin{proof}
Put $k_\nu=p+2\pi\nu$. Downsampling and homogeneity give
\begin{align*}
\big[B(G_e-\kappa_e\id)B^*\big](p)
&=b^{2e-2}\sum_{r\bmod b}\sum_{\nu\in\Z^2}
W(k_{r+b\nu})^2 C_e(k_{r+b\nu}/b)\\
&=\sum_{\mu\in\Z^2}W(k_\mu)^2 C_e(k_\mu)=G_e(p)-\kappa_e\id.
\end{align*}
The first step uses $\widehat q_b(k_r/b) W(k_{r+b\nu}/b)=W(k_{r+b\nu})$. Completeness of the residue classes gives the second. Restoring the contact term and multiplying by $K_e+B^*S^{-1}B$ proves \eqref{e:freeblock}.

Near zero, $E_e=\kappa_e\id+\sum_{\nu\ne0}W(k_\nu)^2C_e(k_\nu)$ is normally convergent on a complex neighborhood. There
\[
K_e=C_e^{-1}\big(W^2\id+E_e C_e^{-1}\big)^{-1},\qquad K_e(0)=0.
\]
This extends through the complex null cone. On the rest of the real torus $G_0>0,\ \Re G_{1/2}=\kappa_{1/2}\id$. Compactness gives a common strip of holomorphy. With $r_\mu=2-2\cos p_\mu$ one obtains
\begin{equation}\label{e:kin}
K_0\asymp r_1+r_2,\qquad D_{\rm b}:=\kappa_0^{-1}\id-K_0\ge c\id,\qquad
\Re K_{1/2}=\kappa_{1/2}K_{1/2}^*K_{1/2}.
\end{equation}
Indeed $W$ has a positive minimum on the real Brillouin square, and $K^*(\Re G)K=\Re K$. In each Fourier block with period $b$, $\ker K_e\cap\ker B=0$, since only a constant could be in $\ker K_e$. This gives a uniform lower bound on the real part of the conditional precision at fixed $b$. Inverting the finite block matrices in a smaller strip proves the assertions on $\Gamma_b,H_b$.

For a coarse wave $\ee^{\ii p\cdot j}$ the part of $H_b$ from $G_e-\kappa_e\id$ is
\[
b^{-e}\sum_{\nu\in\Z^2}
\ee^{\ii k_\nu\cdot x/b} W(k_\nu/b)W(k_\nu)C_e(k_\nu)K_e(p).
\]
The summand with $\nu=0$ is regular by the preceding factorization. A difference of order $\alpha$ costs at most $C b^{-|\alpha|}(1+|\nu|)^{|\alpha|}$ on the same strip. Since $m\ge8$, the resulting sum converges normally. Its Fourier integrand is periodic by reindexing. Shifting $p$ in the direction of $x/b-j$ gives \eqref{e:splineH} for this part. For the contact part,
\[
\kappa_e b^e\sum_l|\nabla^\alpha q_b(x-bl)|\,|K_e(l-j)|
\le C b^{e-2-|\alpha|}\ee^{-c|x/b-j|}
\le C b^{-e-|\alpha|}\ee^{-c|x/b-j|}.
\]
Each difference acts on a separate uniform factor, whose difference has total variation $2/b$. In each coordinate one undifferentiated factor gives $1/b$, and the support has diameter $O(b)$. The left mean follows by applying the same argument to the adjoint.
\end{proof}

\subsection{Changing tangent spaces}
Choose an isometric embedding $j:M\to\R^{d_0}$ by \cite{Nash}, and set
\[
\iota(x)=|\Gamma|^{-1/2}\big(j(g^{-1}x)\big)_{g\in\Gamma}\in\R^{d_{\rm a}},
\qquad \iota^*g_{\rm Eucl}=|\Gamma|^{-1}\sum_g(g^{-1})^*g_M=g_M .
\]
Thus $\Gamma$ permutes the blocks. In a fixed invariant tube let $\pi$ be nearest point projection and $n(z)=z-\iota(\pi z)$. Use the orthogonal projections $Q_{\rm n}(z)$ onto the real normal space and $P(z)$ onto $\dd\iota(T_{\pi z}^{1,0}M)$ in the complexified ambient space. Extend all three functions by smooth cutoffs in the tube, with $0\le Q_{\rm n},P\le1$. Choose a smooth $\mathcal V\ge0$ vanishing on a smaller tube so that, for $d(z)=\dist(z,\iota M)$,
\begin{equation}\label{e:tube}
D(z)^2:=|n(z)|^2+\mathcal V(z)\asymp d(z)^2,\qquad
|\nabla D^2|\le C D,\qquad |\nabla^j D^2|\le C_j\quad(j\ge2).
\end{equation}
For example, take $n=\chi(z)(z-\iota(\pi z))$, first use $\mathcal V=(1-\chi^2)d^2$ and then interpolate to $1+|z|^2$ before leaving the tube. Positions outside it remain in the integral.

For $B=B_{L,e}$ and $S=S_{L,e}$, the reference precisions after conditioning are
\begin{equation}\label{e:tubeprec}
\begin{aligned}
A_{\rm b}&=K_0+B_{\rm b}^*S_{\rm b}^{-1}B_{\rm b}+Q_{\rm n}D_{\rm b}Q_{\rm n},\\
A_{\rm f}&=P K_{1/2}P+\kappa_{1/2}^{-1}(\id-P^2)
+ B_{\rm f}^*S_{\rm f}^{-1}B_{\rm f}.
\end{aligned}
\end{equation}
In a frozen frame this uses the free kernel tangentially and a contact covariance $\kappa_e\id$ on the complement. Both obey the covariance equation in \eqref{e:freeblock}. Equip kernels with the norm
\[
|D|_a=\max\left\{\sup_i\sum_j \ee^{a d(i,j)}\norm{D_{ij}},
\ \sup_j\sum_i\ee^{a d(i,j)}\norm{D_{ij}}\right\}.
\]
Here $d(i,j)$ is lattice distance. For rectangular kernels use the same physical units on both sides. The triangle inequality gives $|D_1D_2|_a\le |D_1|_a |D_2|_a$.

\begin{lemma}\label{l:conditioned}
For each fixed $L$ there are $a,\delta>0$ and $C,b_0<\infty,\ 0<\theta<1$, independent of the multipliers $P,Q_{\rm n}$, such that either precision $A$ in \eqref{e:tubeprec} satisfies
\begin{equation}\label{e:powerbound}
\Re A\ge\delta\id,\qquad |A|_{2a}\le C,\qquad
|(\id-A/b_0)^j|_a\le C\theta^j\quad(j\ge0).
\end{equation}
The same constants work on compatible periodic quotients with unitary twists and, with a fixed margin, under sufficiently small perturbations in $|\cdot|_{2a}$.
\end{lemma}

\begin{proof}
The ordinary estimate follows from $Q_{\rm n}D_{\rm b}Q_{\rm n}\ge0$ and Lemma~\ref{l:freeblock}. In the Dirac case the same Fourier block argument and \eqref{e:kin} give
\begin{align*}
\norm{v}^2
&\le C_L(\norm{K_{1/2}v}^2+\norm{B_{\rm f}v}^2)\\
&\le C'_L\big(\norm{K_{1/2}Pv}^2+\norm{(\id-P)v}^2+\norm{B_{\rm f}v}^2\big)\\
&\le C''_L\Re\ip{v}{A_{\rm f}v}.
\end{align*}
The last line uses $(\id-P)^2\le\id-P^2$. On a periodic quotient one takes the corresponding subset of the Fourier fibers before applying the multiplier estimate. In infinite volume the adjoint has the same lower bound. Thus the closed range is dense and the inverse exists.

For $T=\id-A/b_0$, choose $b_0$ large and then $\eta>0$ small. Since $|A|_{a_0}\le C_L$ at some fixed $a_0>0$, every bounded $1$-Lipschitz function $f$ satisfies
\begin{align*}
\norm{T}^2&\le1-2\delta/b_0+C_L^2/b_0^2<1,\\
\norm{\ee^{\eta f}T\ee^{-\eta f}}
&\le\norm{T}+|T|_{a_0}\sup_{r\ge0}\eta r\ee^{-(a_0-\eta)r}\le\theta<1 .
\end{align*}
Take $f(k)=\min\{d(k,l),d(i,l)\}$. Then $\norm{(T^j)_{il}}\le\theta^j\ee^{-\eta d(i,l)}$. Sum with $0<a<\eta$ to obtain \eqref{e:powerbound}. For a perturbation of size $\epsilon$ in $|\cdot|_{2a}$, the convolution expansion of the power gives $C(\theta+C\epsilon/b_0)^j$. Choose the original decay rate strictly below the asserted one.
\end{proof}

There is a useful order of summation in this estimate. Form the matrix powers before taking absolute row sums. Then for a variation $\partial$,
\begin{equation}\label{e:powerder}
|\partial T^j|_a
\le\sum_{k=0}^{j-1}|T^k|_a|\partial T|_a|T^{j-1-k}|_a
\le C^2 j\theta^{j-1}|\partial T|_a .
\end{equation}
Higher fixed derivatives split a power into one more segment for each differentiated factor. The inverse and the principal logarithm are given by the norm convergent series $b_0^{-1}\sum_{j\ge0}T^j$ and $(\log b_0)\id-\sum_{j\ge1}T^j/j$.

\subsection{A finite list of nonnegative squares}
By separate reflections and periodicity, $K_0(p)=F(r_1,r_2)$ with $F$ holomorphic near $[0,4]^2$. At each branch of $\cos p_\mu$ use the even Taylor series about $0$ or $\pi$. Since $F(0)=0$ and $\partial_\mu F(0)=1$, put
\begin{align*}
v&=r_1+r_2,\qquad w=(1-v/9)^j,\qquad a_\mu(r)=\int_0^1\partial_\mu F(tr)\,\dd t,\\
b_\mu&=w a_\mu+\frac{1-w}{v}F,\qquad
\sum_\mu r_\mu b_\mu=wF+(1-w)F=F .
\end{align*}
The quotient $(1-w)/v$ is a polynomial. Near zero $a_\mu,F/v\ge1/2$, and on the remaining compact set $\inf F/v>0$, $w\to0$ uniformly. Fix $j$ so that $b_\mu\ge c>0$.

For $D=b_\mu,D_{\rm b},S_{\rm b}^{-1}$ choose $\alpha>0$ with $D\ge4\alpha\id$. For $L$ large the last choice is uniform, since $|B_{\rm b}B_{\rm b}^*|_a\le C_m L^{-2}$ in coarse units. Cut the kernel of $(D-2\alpha\id)^{1/2}$ at a fixed radius to give $T_0$, with
\[
E=D-2\alpha\id-T_0^*T_0,\qquad |E|_a<\alpha/2 .
\]
This follows by functional calculus in a narrow strip. For symmetric numbers $e_{ij}\ge |E_{ij}|$, $i\ne j$, with $\sup_i\sum_{j\ne i}e_{ij}<\alpha$, expansion gives
\begin{equation}\label{e:lists}
\begin{aligned}
\ip{v}{Dv}
&=\norm{T_0v}^2+\sum_i\Big(2\alpha+E_{ii}-\sum_{j\ne i}e_{ij}\Big)|v_i|^2\\
&\quad+\tfrac12\sum_{i<j}\sum_{\sigma=\pm1}
(e_{ij}+\sigma E_{ij})\,|v_i+\sigma v_j|^2 .
\end{aligned}
\end{equation}
The second coefficient is at least $\alpha/2$. For $b_\mu,D_{\rm b}$ multiply the last line's coefficients by a smooth even cutoff at distance $m_{\rm cut}$, leaving the single-site term unchanged. Use $v=\nabla_\mu Z$ for $b_\mu$. The resulting lists $U,V$ satisfy
\begin{equation}\label{e:UV}
K=U^*U,\quad D_m=V^*V,\quad K\id_{\rm const}=0,\qquad
|K-K_0|_a+|D_m-D_{\rm b}|_a\le C_L\ee^{-c_L q^3}.
\end{equation}
Here and below $a>0$ may be decreased a finite number of times. Use $e_{ij}=|E_{ij}|$ in these two fixed lists. Each square is assigned to a site, splitting an edge between its two endpoints. Average also over the eight lattice symmetries fixing the origin, with the corresponding endpoint assignments. Thus each site retains a positive multiple of its squared differences in both directions and of its squared normal coordinate.

For ordinary noise first cut $A_\infty=(S_{\rm b}^{-1})^{1/2}$ to $A_u$ at the same distance and put
\begin{equation}\label{e:squarenoise}
N=A_u^*A_u=N_{\rm sq}^* N_{\rm sq},\qquad
|A_u-A_\infty|_a+|A_u^{-1}-A_\infty^{-1}|_a\le C_L\ee^{-c_Lq^3}.
\end{equation}
The inverse estimate follows by a Neumann series. To get $N_{\rm sq}$, apply \eqref{e:lists} to $N$ with the same $T_0$ as for $S_{\rm b}^{-1}$. Enlarge the fixed envelope $|E_{ij}|$ of the latter by $\epsilon\ee^{-a d(i,j)}$, then cut this envelope smoothly outside the entire support of $N-2\alpha\id-T_0^*T_0$. For small fixed $\epsilon>0$ and small $u$ the envelope still has row sum below $\alpha$ and dominates the new error. This gives an exact finite decomposition. We differentiate the coefficients of squares, without differentiating their square roots. For $K_{1/2}$ and $S_{\rm f}^{-1}$ cut the matrix entries equivariantly to obtain $K_{{\rm f},m}$ and $N_{\rm f}$. In all cases the exponential error bounds hold for each fixed number of derivatives in $s$, since derivatives of the cutoff only introduce powers of $q$ on the tail.

For later use we need the dependence on $L$ in the ordinary estimate. Let $B=B_{\rm b}$, $A_0=K+B^*NB$, and let $\bar v_j$ be the average on a square $\mathcal C_j$ of side $C_mL$ containing the block of $j$ and the support of row $j$ of $B$. Then
\begin{align*}
L^2|(Bv)_j-\bar v_j|^2
&\le L^2\sum_i q_L(i-Lj)|v_i-\bar v_j|^2
\le \sum_{i\in\mathcal C_j}|v_i-\bar v_j|^2\\
&\le C_m L^2\sum_{i\in\mathcal C_j}|\nabla v_i|^2 .
\end{align*}
The first two inequalities use Jensen and $\max q_L\le L^{-2}$. For the last use $|v_i-v_k|^2\le |i-k|\sum_{[i,k)}|\nabla v|^2$ along rows and then for row averages. Sum over blocks, using bounded overlap. The retained diagonal squares now give
\begin{equation}\label{e:basecoercive}
\ip{v}{A_0 v}\ge c(\norm{\nabla v}^2+\norm{Bv}^2)
\ge c'(\norm{\nabla v}^2+L^{-2}\norm{v}^2).
\end{equation}

\subsection{The density and its pushforward}\label{s:actual-density}
For a block step the fine period lattice is $L$ times the coarse one, with the same transports. In the localization estimates a compatible period always satisfies \eqref{e:new-period} on the coarse lattice, so a ball of any of the fixed multiples of $Q$ used below is embedded for small $u$. The physical density admits all spin signs. For a global table with constant supertranslation parameters we use periodic spin in both directions.
In this section $i,j$ range over sites of a finite lattice. A twisted field means an equivariant field on its lift, with commuting target holonomies and a spin sign on each period. Sum once over a fundamental domain. Write $z_i\in\Omega_u=\{|z|\le M_u\}$, $Z_i=z_i/u$. Use paired odd ambient variables $(\Psi_i,\bar\Psi_i)$, with the convention $\int\exp(-\bar\eta A\eta)=\det A$. Choose $0<\lambda<1,\ 4/3<p<2,\ r=\delta R$, with $\delta>0$ small. Put
\begin{align}
H_r(x)&=\min\{x^2,r^{2-p}x^p\},\qquad
h(v)=\int(v-w)_+\omega(w)\,\dd w,\nonumber\\
H_r^\circ(x)&=x^2\exp\big(-(2-p)h(\log(x/r))\big),\qquad H_r^\circ(0)=0 .\label{e:Hsmooth}
\end{align}
Here $\omega$ is an even smooth probability density supported in $(-\log2,\log2)$. Jensen's inequality and the Lipschitz bound give $v_+\le h(v)\le v_++\log2$, so $2^{p-2}H_r\le H_r^\circ\le H_r$. The square and the power agree with the smoothed expression on $x\le r/2$ and $x\ge 2r$, respectively. By scaling the compact transition interval,
\[
|\partial_v^j(r\partial_r)^k H_r^\circ(\sqrt v)|
\le C_{jk}r^{2-2j}(1+v/r^2)^{p/2-j}\qquad (v\ge0).
\]
Let $(s_{ia})_a$ be $D(z_i)/u$ and the four quantities $|Z_{i\pm e_\mu}-Z_i|$, and put $s_i^2=\sum_a s_{ia}^2$. Take a smooth $0\le\chi\le1$ equal to one on $[0,1]$ and zero on $[4,\infty)$. With $\epsilon>0$ sufficiently small set
\begin{equation}\label{e:penalty}
\begin{aligned}
g_i&=\tfrac{1-\lambda}2\norm{U_i Z}^2,&
m_i&=\tfrac12\norm{V_i n(z)/u}^2+\mathcal V(z_i)/u^2,\\
h_i&=\epsilon\sum_a H_r^\circ(s_{ia}),&
q_i&=g_i+m_i-h_i\ge0,\\
g_i^0&=\chi(s_i^2/R^2),&
G_i&=g_i^0\ee^{-q_i}.
\end{aligned}
\end{equation}
Indeed the retained single-site squares give $g_i+m_i\ge c s_i^2$, while $h_i\le\epsilon s_i^2$. We may choose $\epsilon<c/2$ independently of $L$.

An activity $K_\alpha$ is an even polynomial in the odd variables, with bounded measurable coefficients on the ordinary variables of a finite set $S_\alpha$, and with $I_\alpha\subset S_\alpha$ specifying the omitted factors. For $K_{{\rm f},m}(P)=PK_{{\rm f},m}P+\kappa_{1/2}^{-1}(\id-P^2)$ write the density relative to the product of Lebesgue and paired Berezin measures as
\begin{equation}\label{e:density}
\begin{aligned}
\mathcal Z(K_\bullet)
&=\ee^{-\lambda\norm{UZ}^2/2-\sum_i h_i-\bar\Psi K_{{\rm f},m}(P(z))\Psi}
\sum_{\mathcal A}^{\rm disj}
\prod_{\alpha\in\mathcal A}K_\alpha\prod_{i\notin I}G_i,\qquad
I=\bigcup_{\alpha\in\mathcal A} I_\alpha .
\end{aligned}
\end{equation}
The sum includes the empty family. Disjointness refers to the $S_\alpha$. For each family the ordinary factor has the identity
\[
\ee^{-\sum_i h_i}\prod_{i\notin I}G_i
=\ee^{-\sum_{i\in I}h_i}\prod_{i\notin I}g_i^0\ee^{-g_i-m_i}.
\]
This equality includes all zeros of the protective factors $g_i^0$.

The ordinary pushforward uses independent $\zeta_j\in\R^{d_{\rm a}}$ with density
\begin{equation}\label{e:truncnoise}
r_u(\zeta)=Z_u^{-1}\ee^{-|\zeta|^2/2}\chi_0(u\zeta/\epsilon_0),\qquad
\nu=A_u^{-1}\zeta,\qquad y=d_u(B_{\rm b}z+u\nu).
\end{equation}
The smooth radial cutoff $\chi_0$ lies in $[0,1]$, equals one on the half unit ball and vanishes outside the unit ball. By \eqref{e:squarenoise} take $\epsilon_0$ so that $u\sup_j|\nu_j|\le1/2$. Then
\[
|y_j|\le (1-M_u^{-1})(M_u+1/2)
=M_u-1/2-1/(2M_u).
\]
For $d_c$ real coarse coordinates the density in $y$ contains $\det_{\R}(A_u)(u d_u)^{-d_c}\prod_j r_u((A_u\nu)_j)$, where the determinant is on the full twisted space. Push the paired odd variables by $B_{\rm f}$ and its dual and add a normalized independent odd pair with precision $N_{\rm f}$. This contributes the factor
\[
(\det N_{\rm f})^{-1}
\exp\big(-(\bar\psi-\bar\Psi B_{\rm f}^*)N_{\rm f}
(\psi-B_{\rm f}\Psi)\big).
\]
Denote this integral operator by $\mathcal R$. For an ordinary test $f$, integration in $y$ against $f$ is integration in $\zeta$ against $f(d_u(B_{\rm b}z+uA_u^{-1}\zeta))$. In particular $f=1$ tests the normalization before any division by a partition function.

\subsection{The scale derivative of a bounded integral}\label{s:measure}
There are two moving boundaries. At fixed $\zeta$ write a dot for $\partial_s$. For the radial density in \eqref{e:truncnoise} define
\begin{equation}\label{e:Jnoise}
J_u(\zeta)=-\zeta|\zeta|^{-d_{\rm a}}
\int_0^{|\zeta|} x^{d_{\rm a}-1}\dot r_u(x)\,\dd x,\qquad
\dot r_u=-\operatorname{div}J_u .
\end{equation}
Substitute $x=t|\zeta|$ at zero. The integral up to infinity is zero by normalization, so $J_u=0$ on $|\zeta|\ge\epsilon_0/u$. For every fixed $j$ one has
\begin{equation}\label{e:Jsmall}
|\nabla^j(\ee^{|\zeta|^2/2}J_u(\zeta))|
\le C_j u^{-m_j}\big(\ee^{-c/u^2}+\id_{\{|\zeta|\ge\epsilon_0/(4u)\}}\big).
\end{equation}
Indeed differentiating $Z_u$ integrates a bounded polynomial times the Gaussian over $|\zeta|\ge\epsilon_0/(2u)$. Inside the smaller ball the derivative falls only on $Z_u^{-1}$. The loss $\exp(\epsilon_0^2/(32u^2))$ there is smaller than the available decay. Elsewhere replace the integral by the negative tail. For $x\ge|\zeta|$, $\ee^{(|\zeta|^2-x^2)/2}\le1$, and all radii in the support are at most $\epsilon_0/u$. Differentiating the endpoints costs only fixed powers of $u^{-1}$.

For $Y_s(\zeta)=d_u(B_{\rm b}z+uA_u^{-1}\zeta)$, set $\dd\rho=\prod_i r_u(\zeta_i)\dd\zeta_i$, $\dd\rho_{\ne j}=\prod_{i\ne j}r_u(\zeta_i)\dd\zeta_i$. Integration by parts on each copy gives the exact identity
\begin{equation}\label{e:rate-noise}
\partial_s\!\int f(Y_s)\dd\rho
=\int D f(Y_s)\dot Y_s\dd\rho+
\sum_j\int D f(Y_s) D_{\zeta_j}Y_s J_u(\zeta_j)\,\dd\zeta_j\,\dd\rho_{\ne j}.
\end{equation}
Thus no logarithmic derivative at a zero of the density occurs.

For the other boundary let $\Phi_s$ be the flow starting at the identity at $s_0$ with velocity $v_s(z)=2s\eta(|z|/M_u)z$, where $\eta=1$ near $1$ and is supported in $(1/2,2)$. The radius solves $\dot M_u=2sM_u$, hence $\Phi_s\Omega_{\exp(s_0)}=\Omega_u$. Pull measurable coefficients back as functions. In a marginal containing multiple factors reading a single position use the same variable $Z_i=\Phi_s(z_i^0)/u$ in all of them. This fixes the input functions and moves their Jacobian and domain dependence into the kernel. If $Z=Z_*+\xi$ then
\begin{equation}\label{e:moving}
\partial_s\xi=-\xi+u^{-1}v_s(\Phi_s(z^0))-u^{-1}\partial_s(uZ_*).
\end{equation}
Only the middle term involves the outer shell. In particular
\[
(M_u/u)^a q^b(\ee^{-cq^3}+\ee^{-cR^2})=o(u^k),\qquad
u^{-a}R^b(1-d_u)=o(u^k)
\]
for all fixed positive $a,b,c,k$, by taking logarithms. One must keep $(1-d_u)M_u=1$ in estimates uniform over the entire ball.

\subsection{An exact integral with finite range covariance}
Use the precisions of \eqref{e:tubeprec} with all four truncated kernels. Thus $A_{\rm b}=A_0+Q_{\rm n}D_mQ_{\rm n}$ and $A_{\rm f}=K_{{\rm f},m}(P)+B_{\rm f}^*N_{\rm f}B_{\rm f}$. In each case write $T=\id-A/b_0$. Choose $w_j\ge0$, $\sum_j w_j=1$, supported on the two integers bracketing $C'_L q^3$. If $x\in[k,k+1]$, use weights $1-\vartheta(x-k),\vartheta(x-k)$ with a smooth switch constant near each endpoint, equal there to $0,1$, respectively. Then
\begin{equation}\label{e:finiteG}
\begin{aligned}
F&=\sum_j w_j T^j,&
\Gamma&=b_0^{-1}\sum_j w_j\sum_{i=0}^{j-1}T^i,&
A\Gamma=\Gamma A&=\id-F .
\end{aligned}
\end{equation}
The kernels read a region of radius at most $C_L q^6$. Choose the constant in $Q$ large enough to make this radius $<Q/100$. The bound \eqref{e:powerbound} gives $|F|_a\le C_L\ee^{-c_Lq^3}$. For $\widehat A=\Gamma^{-1}$, the following equalities of convergent series hold,
\begin{equation}\label{e:exactprec}
\begin{aligned}
\widehat A-A &= A\sum_{j\ge1}F^j,\\
\mathcal L_{\widehat A}
&=(\log b_0)\id-\sum_{j\ge1}T^j/j+\sum_{j\ge1} F^j/j,\qquad
\exp(\tr\mathcal L_{\widehat A})=\det\widehat A .
\end{aligned}
\end{equation}
Indeed all factors commute, and exponentiation gives $A(\id-F)^{-1}$. This fixes the determinant continuously, also when the scalar determinant passes through a cut of the logarithm.

Relative to the normalized Gaussian or Berezin integral with covariance $\Gamma$, the two integral multipliers are exactly
\begin{equation}\label{e:change-precision}
\begin{aligned}
&(2\pi)^{d_f/2}(\det\widehat A_{\rm b})^{-1/2}
\exp\big(\tfrac12\ip{\xi}{(\widehat A_{\rm b}-A_{\rm b})\xi}\big),\\
&(\det\widehat A_{\rm f})
\exp\big(\bar\eta(\widehat A_{\rm f}-A_{\rm f})\eta\big).
\end{aligned}
\end{equation}
Here $d_f$ counts real fine coordinates in the first expression. In particular, restricting the covariance to finite range introduces both quadratic and scalar terms. For example, in the odd integral put $N'=N_{\rm f}, B'=B_{\rm f}$, $\Psi=\eta+\Gamma B'^*N'\psi$, $\bar\Psi=\bar\eta+\bar\psi N'B'\Gamma$. With precision $A=A_{\rm f}$, the exponent with its overall minus sign removed becomes
\begin{equation}\label{e:oddshift}
\begin{aligned}
&\bar\eta A\eta-\bar\eta F B'^*N'\psi-\bar\psi N'B'F\eta\\
&\quad+\bar\psi\big(N'-N'B'\Gamma B'^*N'
-N'B'\Gamma F B'^*N'\big)\psi .
\end{aligned}
\end{equation}
The two mixed terms follow from $A\Gamma-\id=\Gamma A-\id=-F$. The last term uses $\Gamma A\Gamma-2\Gamma=-\Gamma-\Gamma F$.

\section{Ordinary integration with omitted factors}\label{s:ordinary}
\subsection{Local control outside the tube}
Write $Y=y/u,\ y'=y/d_u,\ Y'=y'/u$, and $\nu=Y'-B_{\rm b}Z$. Denote by $S_j(y)$ the coarse counterpart of $s_i(z)$ in \eqref{e:penalty}. All squares will be localized before integration. In particular, for any $I$ the ordinary exponent with its sign reversed, apart from cutoff factors, is
\begin{equation}\label{e:SI}
S^I=\tfrac{\lambda}2\norm{UZ}^2+\tfrac12\norm{N_{\rm sq}\nu}^2
+\sum_i h_i+\sum_{i\notin I}q_i .
\end{equation}
The terms $h_i$ occur at every site, including those in $I$.

\begin{lemma}\label{l:large}
For a set $J$ of coarse sites with $S_j(y)\ge A_*r$, $A_*\ge1$, one has
\begin{equation}\label{e:large}
\sum_{j\in J}H_r(S_j(y))
\le C_m(A_*^{p-2}+L^{p-2})\sum_{i\in\mathcal N(J)}H_r(s_i(z))
+C_m A_*^{p-2}\sum_{k\in\mathcal N'(J)}|\nu_k|^2 .
\end{equation}
The neighborhoods on the right have bounded radius in coarse units. The constants are independent of the field values, $L$, the volume and $I$.
\end{lemma}
\begin{proof}
First use $y'$. By \eqref{e:tube}, $D$ is globally Lipschitz. For $p_i=q_L(i-Lj)$,
\[
D\Big(\sum_i p_i z_i\Big)
\le \sum_i p_i D(z_i)+C\sum_{i,k}p_i p_k |z_i-z_k|.
\]
Use horizontal and then vertical paths in the last sum. The probability that the path meets a fixed horizontal edge is at most the probability that the starting row has the given second coordinate, hence at most $L^{-1}$. For a vertical edge use the final column. Each edge meets only $O_m(1)$ possible coarse supports. For a coarse difference telescope over $L$ consecutive fine edges with weights $p_i$, using column sum $L\cdot L^{-2}$. The noise enters at the two endpoints. Thus there are nonnegative matrices $C,T$ such that
\begin{equation}\label{e:pathcoeff}
S(y')\le C s(z)+T|\nu|,\qquad
\norm{C}_\infty\le c_m L,\quad \norm{C}_1\le c_m/L,\quad
\norm{T}_1+\norm{T}_\infty\le c_m .
\end{equation}
Since $|y_j|\le C+u\,C S_j(y)$,
\[
|S_j(y')-S_j(y)|\le C M_u^{-1}(S_j(y)+u^{-1}) .
\]
On $J$ this is at most $S_j(y)/4$ for small $u$. Discard terms with $s_i<A_*r/(8c_mL)$ and $|\nu_k|<A_*r/(8c_m)$ from \eqref{e:pathcoeff}. The remaining sum is at least $S_j(y)/2$. On the retained terms,
\[
r^{2-p}s_i^p\le C_m(1+(L/A_*)^{2-p}) H_r(s_i),\qquad
r^{2-p}|\nu_k|^p\le C_m A_*^{p-2}|\nu_k|^2 .
\]
For the two retained rows use $(a+b)^p\le 2^{p-1}(a^p+b^p)$, then sum each separately. For a nonnegative matrix $D$,
\[
\sum_j\Big|\sum_iD_{ji}x_i\Big|^p
\le\|D\|_\infty^{p-1}\sum_{j,i}D_{ji}|x_i|^p
\le\|D\|_\infty^{p-1}\|D\|_1\sum_i|x_i|^p .
\]
For $D=C$ this gives the factor $L^{p-2}(1+(L/A_*)^{2-p})=L^{p-2}+A_*^{p-2}$. For $D=T$ both matrix norms are bounded independently of $L$.
\end{proof}

\subsection{Choosing the boundary one group at a time}
Insert the following finite partition before the pushforward is expanded,
\begin{equation}\label{e:cores}
1=\sum_{\mathcal C}\prod_{x\in\mathcal C}(1-g_x^0(y))
\prod_{j\notin\mathcal C}g_j^0(y).
\end{equation}
In a contributing term $S_x\ge R$ for $x\in\mathcal C$ and $S_j\le2R$ otherwise. At each $x\in\mathcal C$ choose an integer $l_x$ with
\begin{equation}\label{e:radius}
l_0+c_*\log(S_x/R)\le l_x\le l_0+c_*\log(S_x/R)+3 .
\end{equation}
Use translates of a smooth bump supported in $(0,3)$ and positive on $[1,2]$, divided by their sum. This is another partition of one. Let $\mathcal B_h(S)$ be the $h$-neighborhood in lattice distance. Group the balls of radii $l_x$ according to the connected components of their union enlarged by $4N'$. For one group $\mathcal C_0$, set
\begin{align}
D_0&=\bigcup_{x\in\mathcal C_0}\mathcal B_{l_x}(x),\qquad
U_*=\sum_{x\in\mathcal C_0}(S_x/R)^p,\qquad
\beta=\delta^{2-p},\nonumber\\
D&=\mathcal B_k(D_0),\quad E=\mathcal B_{m_*}(D),\qquad
E_D=\sum_{j\in D:\ S_j\ge A_* r} H_r(S_j).\label{e:D0}
\end{align}
The fixed integer $m_*$ contains both neighborhoods in Lemma~\ref{l:large}. Let $E^f$ be the union of the fine blocks of sites in $E$.

\begin{lemma}\label{l:boundary}
Fix $a,\eta>0$ and $A_*\ge1$. There are $\delta,\rho>0$ and integers $l_0,N,N'$, independent of large $L$, and smooth weights of sum one for $0\le k\le N<N'$, such that on each weight's support
\begin{equation}\label{e:interface}
\begin{aligned}
E_D&\ge \max\{\beta R^2 U_*,\rho R^2|D|\},\\
\sum_j\big(\ee^{-a d(j,\partial D)}+\ee^{-a d(j,\partial E)}\big)S_j^2
&+\sum_{j\in D:\ S_j<A_*r}H_r(S_j)\le\eta E_D .
\end{aligned}
\end{equation}
Here $\partial$ comprises the two sides of the boundary and an empty boundary contributes zero. For a prescribed $M_*>0$ one can first take $A_*$ large and then $L$ sufficiently large to ensure
\begin{equation}\label{e:payD}
\sum_{i\in E^f}h_i+\tfrac{1-\lambda}{2}\sum_{j\in E}\norm{N_{{\rm sq},j}\nu}^2
\ge M_* E_D .
\end{equation}
The assertions hold for a single group, including when its enlarged region of evaluation intersects another such region.
\end{lemma}
\begin{proof}
Put $d_j=d(j,D_0)$. Let $e_j=\operatorname{sat}(S_j^2/R^2)$ for $j\notin\mathcal C_0,\ d_j\le2N'$, and zero elsewhere. The smooth function $\operatorname{sat}$ is the identity through $9$, takes values in $[0,10]$ on the positive axis and is constant past $11$. Other marked sites have $d_x\ge l_x+8N'$, so saturation does not change the values read here. Write
\[
I_k=\sum_{d_j\le k}e_j,\qquad V_k=\sum_j\ee^{-a|d_j-k|}e_j .
\]
For $0<\gamma<\min(a/2,1)$, interchange two nonnegative sums to obtain
\begin{align}
\sum_{k\ge0}\ee^{-\gamma k}V_k
&\le\sum_j\ee^{-\gamma d_j}e_j\sum_{l\in\Z}\ee^{-(a-\gamma)|l|}
\le C_a(1-\ee^{-\gamma})\sum_{k\ge0}\ee^{-\gamma k}I_k .\label{e:findshell}
\end{align}

The area bound $I_k\le C\sum_{x\in\mathcal C_0}(1+l_x+k)^2\le C(1+l_0)^2(1+k)^2U_*$ follows from \eqref{e:radius}. Take
\[
N=\left\lceil C\gamma^{-1}\big(1+|\log\gamma|+\log(1+l_0)\big)\right\rceil .
\]
For large fixed $C$ the tail of the sum involving $I_k$ is bounded by
\[
\sum_{k>N}\ee^{-\gamma k}I_k
\le C'(1+l_0)^2\gamma^{-3}\ee^{-\gamma N/2}U_*
\le U_*\sum_{k=0}^N\ee^{-\gamma k}.
\]
Thus \eqref{e:findshell} implies $\min_{k\le N}V_k/(I_k+U_*)\le C_a\gamma$. Normalize smooth cutoffs of $V_k/(C_a\gamma(I_k+U_*))$, equal to one up to $1$ and zero from $2$ onwards. Their sum before normalization is at least one. At every selected $k$,
\begin{equation}\label{e:shellI}
V_k\le2C_a\gamma(I_k+U_*),\qquad
I_k\le C E_D/(\beta R^2)+(A_*\delta)^2|D| .
\end{equation}
The second bound uses $H_r(x)\ge c\beta x^2$ up to $3R$. Since $A_*\delta<1$ can be imposed, the marked sites already give $E_D\ge\beta R^2 U_*$.

For clarity, take $a c_*\ge8$ and $N'\ge 8(N+m_*+1)$. Inside $d_j\le2N'$, the nonmarked sites contribute at most $2\ee^{a(m_*+1)}R^2 V_k$ to the boundary sum since $d_j$ is $1$-Lipschitz. A marked $x\in\mathcal C_0$ is at distance at least $l_x-1$ from either boundary. Its contribution is bounded by $2\ee^{a-a l_0}R^2(S_x/R)^p$. For $2N'<d_j\le q_0$, where $q_0\asymp_L q^3$ is the retained buffer, the other groups have $l_j\le d_j$ at their marked sites. Thus
\[
S_j^2\ee^{-a d(j,\partial E)}
\le 9R^2\ee^{-a(d_j-k-m_*-1)+2d_j/c_*}
\le9R^2\ee^{-a d_j/4}.
\]
The same bound holds for $\partial D$. Beyond $q_0$ allow arbitrary values in $\Omega_u$. Since $\sum_j\ee^{-b d_j}\le C_b|D_0|$ by summing about each site of $D_0$, both tails together are at most
\[
C_a|D_0|\left(R^2\ee^{-aN'/8}
+\exp(2\lambda_0^2+2\lambda_0-aq_0/4)\right).
\]

Choose $l_0=O_{a,\eta}(1+|\log\delta|)$ so that $2\ee^{a-a l_0}\le\eta\beta/8$. Set $\gamma=c_{a,m_*}\min(1,\eta)\beta$ with small $c_{a,m_*}$. Our choice of $N$ gives
\begin{align*}
|D|&\le C(1+l_0)^2(1+N)^2U_*
\le C\beta^{-2}(1+|\log\delta|)^4 U_*,\\
\frac{(A_*\delta)^2 R^2|D|}{E_D}
&\le C A_*^2\delta^2\beta^{-3}(1+|\log\delta|)^4
= C A_*^2\delta^{3p-4}(1+|\log\delta|)^4\longrightarrow0 .
\end{align*}
This controls both the last term of \eqref{e:shellI} and the low part of $D$. Fix $\delta$, take $N'$ sufficiently large and finally $u$ small. The bounds give \eqref{e:interface} with $\rho=c\beta^3(1+|\log\delta|)^{-4}$. To prove \eqref{e:payD}, apply \eqref{e:large} to the high part of $D$. Since $h_i\ge c\epsilon H_r(s_i)$ and the single-site terms of $N_{\rm sq}$ bound $|\nu_j|^2$ from below up to a fixed factor, it suffices to make $C_m(A_*^{p-2}+L^{p-2})$ small compared with $\min(\epsilon,1-\lambda)/M_*$. This choice can precede that of $\delta$. The $E$'s for different groups are disjoint.
\end{proof}

Two consequences concern summation and differentiation. For $w_l=\max(1,\exp(p(l-l_0-3)/c_*))$, \eqref{e:radius} implies
\begin{align}
2E_D&\ge\rho R^2|D|+\beta R^2\sum_{x\in\mathcal C_0} w_{l_x},\nonumber\\
\sum_{l\ge l_0}(1+l)^b\ee^{-c R^2 w_l}
&\le\ee^{-cR^2/2}\sum_{l\ge l_0}(1+l)^b\ee^{-c w_l/2}
\le C_b\ee^{-c R^2/2}. \label{e:radii}
\end{align}
This permits the field supremum to precede the sum over radii. The actual supports have $l_x=O(1+\lambda_0^2)=o(Q)$ since $|y|\le M_u$.

Let $\mathcal D$ denote a directional derivative along $u h$, $\norm{h}_\infty\le1$, and $D_s=\partial_s+v_s\cdot\nabla_y$ as in \eqref{e:moving}. For $F_x=u^2 S_x^2,\ b=0,1$, \eqref{e:tube} gives
\begin{equation}\label{e:selectder}
|\mathcal D^jD_s^b F_x|\le C_j q^b
\begin{cases}
F_x,& j=0,\\
u\sqrt{F_x},&j=1,\\
u^j,&j\ge2.
\end{cases}
\end{equation}
For edges subtract the two velocities first, using $\norm{\nabla v_s}\le Cq$. For $j\ge2$, $|\nabla^j v_s|\le C_j q M_u^{1-j}$ absorbs any remaining edge of length at most $2M_u$. In the shell $D^2=1+|z|^2$. Thus when $F_x\ge u^2R^2$, dividing each differentiated factor by $F_x$ costs $C_j q^b R^{-j}$, since $uR\le1$. Apply this to $\log(S_x/R)$ and to $(S_x/R)^p$ relative to its own value. For the saturated squared variable use \eqref{e:selectder} directly in the region $S_x\le4R$.

The number of sites in the sum for $I_k,V_k$ is at most $C U_*$. Each derivative of $I_k,V_k,U_*$ is bounded by $C_j U_* q^b R^{-j}$. Since $I_k+U_*\ge U_*$, quotient differentiation cancels $U_*$. Normalization costs a fixed constant. For a product $\omega_*$ of $P_*$ actual selection factors Leibniz's rule gives
\begin{equation}\label{e:weights}
|\mathcal D^j D_s^b\omega_*|\le C_j(1+P_*)^{j+b}q^b R^{-j}.
\end{equation}
This includes repeated readings of the same position. At a zero of a weight we differentiate the product itself.

\subsection{Cancellation of the volume term}
Use $B=B_{\rm b}$, with subscripts $f,c$ on ordinary kernels only to specify the fine and coarse lattices in this subsection. Let $b(i)$ be the center label of the elementary $L\times L$ block containing $i$. Truncate $H_L$ from \eqref{e:freeblock} smoothly in $|i/L-j|$ at $m_{\rm cut}$. Restore the missing row sum times a smooth partition of one at $i/L$, supported in a fixed number of adjacent coarse blocks, and denote the result by $H$. The missing sum is exponentially small by \eqref{e:splineH}. Its first difference is $O(L^{-1}\ee^{-c m_{\rm cut}})$, by differencing the cutoff and the kernel. Thus $H\id_{\rm const}=\id_{\rm const}$, and the zeroth and first difference bounds in \eqref{e:splineH} still hold. Set
\begin{equation}\label{e:gramerr}
\begin{aligned}
R_H&=A_0 H-B^*N,& R_B&=(A_0+D_m)B^*-B^*N,\\
R_Y&=N-NBH-H^*B^*N+H^* A_0 H-K_c,\\
R_v&=(B^*-H)^* A_0(B^*-H)+B D_m B^*-D_{m,c}.
\end{aligned}
\end{equation}
In the first column $D_m$ acting on fine variables means $D_{m,f}$. For the exact kernels the first two expressions vanish by \eqref{e:freeblock} and $S=\kappa_0(\id-BB^*)$. The next one is the coarse Schur complement minus $K_0$. For the last take the difference between the minima at $B^*v$ and $Hv$ of the two functions
\[
\kappa_0^{-1}\norm{Z}^2+\norm{S^{-1/2}(v-BZ)}^2,\qquad
\ip{Z}{K_0Z}+\norm{S^{-1/2}(v-BZ)}^2 .
\]
The difference is $\ip{v}{D_{\rm b}v}$. Completing the second square at $B^*v$ proves $R_v=0$ for the exact kernels. Telescoping each product therefore gives, in coarse distance,
\begin{equation}\label{e:gramsmall}
\sum_{P\in\{H,B,Y,v\}} |R_P|_a\le C_L\tau,\qquad
\tau=\ee^{-c_Lq^3},\qquad R_H\id_{\rm const}=R_Y\id_{\rm const}=0 .
\end{equation}
The last two identities are exact for the truncated kernels. They hold on the lift, before summing over windings.

For a coarse set $E$ let $\chi=\id_E$ act on square rows by their assigned coarse sites. Write
\begin{align*}
T(Z,v)&=(UZ,N_{\rm sq}(v-BZ)),\quad T_0 Z=T(Z,0),\\
\mathcal A_E(Z,v)&=\norm{\chi T(Z,v)}^2,\qquad
\mathcal C_E(v)=\sum_{j\in E}\norm{(U_c)_j v}^2,\\
W_E(v)&=\sum_{d(j,\partial E)\le q_0}\ee^{-a d(j,\partial E)}|\nabla v_j|^2,\qquad
G_E(v)=\sum_{d(j,E)\le q_0}\ee^{-a d(j,E)}|\nabla v_j|^2,\\
\mathcal L_E(\xi)&=\sum_{d(b(i),\partial E)\le q_0}\ee^{-a d(b(i),\partial E)}
\big(|\nabla\xi_i|^2+L^{-2}|\xi_i|^2\big).
\end{align*}
Choose $q_0=C_*(1+m_{\rm cut})$ large enough for all paths below. In these sums $|\nabla v|^2$ includes both signs.

\begin{lemma}\label{l:commutator}
Let $\chi^f$ be the bilinear interpolation of $\chi$ evaluated at the fine positions. Then
\begin{align}
|\mathcal A_E(Hv,v)-\mathcal C_E(v)|
&\le C W_E(v)+C_L\tau G_E(v), \label{e:Fcancel}\\
|\ip{T(Hv,v)}{\chi T_0\xi}-\ip{R_Hv}{\chi^f\xi}|
&\le C\sqrt{W_E(v)\mathcal L_E(\xi)},\label{e:commT}\\
\norm{\id_{\supp\chi^f} R_H v}^2
&\le C_L\tau^2 G_E(v). \label{e:commH}
\end{align}
Here $C$ is independent of $L$ for $u$ sufficiently small depending on $L$.
\end{lemma}
\begin{proof}
Write $(R_Y v)_j=\sum_d r_d v_{j+d}$ on the lift. Introduce the actual row remainder
\begin{align*}
D_j(v)&=-\tfrac12\sum_d r_d|v_{j+d}-v_j|^2,\qquad
\sum_j D_j(v)=\ip{v}{R_Yv},\\
F_j(v)&=\mathcal A_{\{j\}}(Hv,v)-\mathcal C_{\{j\}}(v)-D_j(v)
=\sum_{h,k}M_{hk}\ip{v_{j+h}}{v_{j+k}} .
\end{align*}
Since each linear form in the squares annihilates constants and $\sum_j F_j=0$ on compactly supported vectors, polarization gives
\begin{equation}\label{e:twozeros}
M_{hk}=M_{kh},\qquad
\sum_k M_{hk}=0,\qquad \sum_h M_{h,h+d}=0\quad(d\in\Z^2).
\end{equation}
For the last identity use point masses at $0,d$. The row bounds on $\nabla H,\id-BH$ and the square coefficients give, with $a'>0$ fixed,
\[
\sum_{h,k}\ee^{a'(|h|+|k|)}|M_{hk}|
\le C\big(L^2(C/L)^2+1+C_L\tau\big)\le C'.
\]
Indeed every fine gradient row contributes the square of a weighted row sum $C/L$. There are $L^2$ fine sites per coarse site. For a long edge the coefficient in \eqref{e:lists} absorbs the exponential of the distance to the other endpoint. Observation rows occur only once per coarse site.

Use the two cancellations in \eqref{e:twozeros} in order,
\begin{align*}
\sum_{j\in E}F_j(v)
&=-\tfrac12\sum_{j,h,k}\chi_j M_{hk}|v_{j+h}-v_{j+k}|^2\\
&=-\tfrac12\sum_{l,h,k}(\chi_{l-h}-\chi_l)M_{hk}
|v_{l+k-h}-v_l|^2 .
\end{align*}
When the indicator difference is nonzero, the coordinate path in the last squared difference lies within $1+2|h|_1+|k|_1$ of the boundary. Bound that difference by the path length times the sum of squared gradients along the path. Summing over $l$ translates each path offset once, at cost at most
\[
C W_E(v)\sum_{h,k}|M_{hk}|(1+|h|_1+|k|_1)^2
\ee^{a(1+2|h|_1+|k|_1)}
\le C' W_E(v)
\]
for small $a$. The same path estimate from $j\in E$ gives $\sum_{j\in E}|D_j(v)|\le C_L\tau G_E(v)$. This proves \eqref{e:Fcancel}. The argument descends to a twisted quotient since both endpoints of each lifted difference are transported by the same isometry when its starting point is shifted by a period.

For \eqref{e:commT}, $T_0^*T(Hv,v)=R_Hv$ gives
\[
\ip{T(Hv,v)}{\chi T_0\xi}-\ip{R_Hv}{\chi^f\xi}
=\ip{T(Hv,v)}{(\chi T_0-T_0\chi^f)\xi}.
\]
Consider a gradient at $i$ in a row assigned to $j$. The corresponding commutator is
\[
(\chi_j-\chi^f_i)\nabla_\mu\xi_i-
(\nabla_\mu\chi_i^f)\xi_{i+e_\mu},\qquad
|\nabla_\mu\chi_i^f|\le C/L .
\]
If either coefficient is nonzero, the distances from $j,b(i)$ to $\partial E$ are at most $|j-b(i)|_1+C$. Multiply by $\ee^{a d(j,\partial E)/2}$ at the row and by $\ee^{a d(b(i),\partial E)/2}$ at the input. The fixed range rows and the exponentially weighted long edges in \eqref{e:lists} still have uniformly bounded absolute row and column sums, using the square roots of their coefficients. For the observation term $B$ the row and column bounds are $C,C L^{-2}$, giving operator norm $C/L$. Schur's test therefore gives
\[
\norm{\ee^{a d(\cdot,\partial E)/2}(\chi T_0-T_0\chi^f)\xi}^2
\le C\mathcal L_E(\xi).
\]
On the rows used here the opposite weight times $T(Hv,v)$ has squared norm at most $C W_E(v)$. In fact replace each $v_k$ by $v_k-v_j$ in row $j$, and sum along the paths just used, with the factor $L^2/L^2$ for the fine rows. Cauchy--Schwarz proves \eqref{e:commT}. Finally
\[
(R_Hv)_i=\sum_j(R_H)_{ij}(v_j-v_{b(i)}),\qquad
d(b(i),E)\le2\quad(i\in\supp\chi^f).
\]
Use \eqref{e:gramsmall} and the same path estimate to get \eqref{e:commH}. When $E$ is the entire lattice the commutator vanishes, but both kernel remainders must still be included.
\end{proof}

\subsection{The normal mean across the boundary}
Use $D,E$ for the unions of the respective sets of the selected groups and $E_D$ for the sum of their costs. All estimates below apply as well to a connected family of groups with the outside field read only on the prescribed buffers. In this subsection $Q_i=Q_{\rm n}(y'_{b(i)})$ and $Q_{\rm n}$ denotes this multiplier. Choose $\phi=0$ on $D^f$, $\phi=1$ at fine distance at least $L$ from $D^f$, with $|\nabla\phi|\le1/L$, by truncating the distance divided by $L$. Increase $m_*$ by a fixed amount to include this transition. Set
\begin{equation}\label{e:normalcent}
\begin{aligned}
v&=n(y')/u,& v_o&=\id_{D^c}v,&v_d&=v-v_o,\\
w&=B^* v_o,&\mu_0&=(B^*-H)v_o,&\mu_1&=-\phi H v_d,\\
\mu&=\mu_0+\mu_1,& Z_*&=HY'+\mu,&Z&=Z_*+\xi,\qquad l=w+Q_{\rm n}\xi .
\end{aligned}
\end{equation}
When $D$ is empty take $\phi=1$. The term $-\phi H v_d$ removes the contribution from the interior to the exterior normal mean.

The normal coordinate is taken at $y'_j=y_j/d_u$. We include the error from this change even when $y_j$ itself is on $M$. Put
\begin{equation}\label{e:outer-shift}
\begin{gathered}
e_u=(u M_u)^{-1},\quad S_j^+= S_j+e_u,\quad
W=\sum_j\ee^{-a d(j,\partial D)}(S_j^+)^2,\\
\frac{|n(y'_j)|}{u}\le
\frac{|n(y_j)|}{u}+\frac{C|y_j|}{u M_u}
\le C S_j+C e_u(1+uS_j)\le C' S_j^+ .
\end{gathered}
\end{equation}
Choose $a>0$ small. Apply Lemma~\ref{l:boundary} with $\eta/4$. For each group
\[
\begin{aligned}
W&\le2\sum_j\ee^{-a d(j,\partial D)}S_j^2+
C_a e_u^2|D|\\
&\le \left(\frac{\eta}{2}+
\frac{C_a e_u^2}{\rho R^2}\right)E_D\le\eta E_D .
\end{aligned}
\]
For the first inequality sum a translated exponential about each boundary site. The bound also holds on a quotient. For several groups add the separate bounds. For an exterior site $k$, the choice \eqref{e:radius} implies, at the finite list of exponents $c$ used in path estimates,
\begin{equation}\label{e:outerS}
\sum_j\ee^{-c d(j,k)}S_j^2\le C_c R^2,\qquad
\sum_j\ee^{-c d(j,k)}|y'_j-y'_k|^2\le C_c u^2R^2 .
\end{equation}
Indeed $S_j\le2R$ except at marked sites, where $S_j/R\le\exp(d(j,k)/c_*)$. Take $2/c_*<c/4$. For the second sum a path of length $l$ costs at most $Cu^2 l\sum_{\rm path}S_i^2$. The total weight passing through $i$ is at most $C\sum_{l\ge d(i,k)-1}(1+l)^3\ee^{-cl}\le C'\ee^{-c d(i,k)/2}$. For a truncated buffer add $C(M_u/u)^2\ee^{-c q_0/2}=o(1)$ before multiplying by $u^2$. Distances in the second sum are taken on lifts with the corresponding transports.

The bounds on $B^*$ and its first difference are $C L^{-2}$ and $CL^{-3}$ in absolute row sum. By \eqref{e:splineH}, \eqref{e:outerS} and $H\id_{\rm const}=\id_{\rm const}$,
\begin{equation}\label{e:normal-size}
\begin{aligned}
\sup_i\big(|\mu_i|+L|\nabla\mu_i|+L^2|w_i|\big)&\le CR,\\
\sup_{b(i)\notin D}\big(L\norm{U_i Z_*}+L|\nabla Z_{*,i}|\big)&\le CR .
\end{aligned}
\end{equation}
For the first estimate, $v_o$ is bounded by $CR$, and $\phi Hv_d$ is evaluated only on the exterior, using the difference of $\phi$ across an edge. For the second, subtract $Y'_{b(i)}$ in the row of $\nabla H$ and use \eqref{e:outerS}. A long edge in $U_i$ starting at an exterior site may end at an interior site. In its weighted sum the exponential of the edge length absorbs the displacement of the center of \eqref{e:outerS}. This follows from $d(j,b(i))\le d(j,b(i'))+2+|i-i'|_1/L$ for an endpoint $i'$.

The estimates localized at the boundary are
\begin{equation}\label{e:muW}
\begin{aligned}
&\mathcal A_E(\mu,0)+\mathcal L_E(\mu)+
\mathcal A_{\rm all}(\mu_1,0)
+|\ip{\mu_1}{A_0\mu_0}|\le CW ,\\
&|\ip{\xi}{A_0\mu_1}|\le \sigma\mathcal L_D'(\xi)+C_\sigma W,\qquad
\sum_i\ee^{-c d(b(i),E)}|w_i|^2\le C L^{-2} W .
\end{aligned}
\end{equation}
Here $\mathcal L_D'$ uses $\partial D$ with a smaller positive exponent and a buffer still of radius $O_L(q^3)$. To see the first two bounds let $a_j=\sum_k\ee^{-c_1d(j,k)}S_k^+$, with $a\ll c_1$ and $c_1$ below a quarter of the kernel exponents. A term from $D$ to $D^c$ crosses $\partial D$. Splitting its exponential and using $|\nabla\phi|\le L^{-1}$ yields, for some $c_2>0$,
\begin{align*}
|\mu_{1,i}|+L|\nabla\mu_{1,i}|
&\le C\ee^{-c_2 d(b(i),\partial D)}a_{b(i)},\\
|\mu_{0,i}|+L|\nabla\mu_{0,i}|+L^2|w_i|
&\le C\ee^{-c_2 d(b(i),D^c)}a_{b(i)}.
\end{align*}
Choose $a$ smaller than all the retained exponents. By Cauchy--Schwarz,
\[
\sum_j\ee^{-c_2 d(j,\partial D)}a_j^2
\le C\sum_k (S_k^+)^2\sum_j\ee^{-c_2 d(j,\partial D)-c_1d(j,k)}
\le C'W .
\]
In the second row above the missing exterior decay is supplied by the restriction to $E$ or the weight from $E$. Summing gradients squared cancels $L^2$ sites per block against $L^{-2}$. For $B$ use its norm $L^{-1}$ and fixed coarse range. Convolutions in the square lists preserve these bounds at a smaller exponent since $\ee^{c d(i,F)}\le\ee^{c d(i,k)}\ee^{c d(k,F)}$. This also proves the last estimate in \eqref{e:muW}, with $L^2 L^{-4}=L^{-2}$. For the mixed products use
\[
\ip{z}{A_0\mu_1}=\ip{T_0z}{T_0\mu_1},
\qquad 2|xy|\le \sigma x^2+\sigma^{-1}y^2.
\]
Place half of the remaining boundary decay of $T_0\mu_1$ on $T_0z$, with $z=\mu_0,\xi$, respectively. All rows meeting $\mu_1$ lie in the stated buffer. For empty or full $D$, both sides of the boundary estimates reduce to zero.

In \eqref{e:commT} use $v=Y'$ and replace $\xi$ by $\mu+\xi$. Since $W_E(Y')\le C\eta E_D$, $G_E(Y')\le C|D|(M_u/u)^2$, the contribution of $R_HY'$ paired with $\mu$ is bounded by $C_L\tau (M_u/u)R |D|=o(E_D)$ when $D\ne\varnothing$. Pairing with $\xi$ instead costs $\sigma L^{-2}\norm{\id_{\supp\chi^f}\xi}^2+C_{L,\sigma}\tau^2 G_E(Y')$. Expanding the square gives
\begin{equation}\label{e:interface-expanded}
\begin{aligned}
&\abs{\mathcal A_E(Z,Y')-\mathcal C_E(Y')-\mathcal A_E(\mu+\xi,0)}\\
&\quad\le \sigma\big(\mathcal L_E(\xi)+L^{-2}\norm{\id_{\supp\chi^f}\xi}^2\big)
+(C_\sigma\eta+o(1))E_D .
\end{aligned}
\end{equation}

\subsection{A single positive remainder for all normal squares}
Write $a_i=n(z_i)/u$ in this subsection. For a row $\alpha$ of $V$ let $r(\alpha)$ be its assigned site and $T_\alpha$ its set of arguments. Define
\begin{equation}\label{e:forced}
\begin{aligned}
J_0&=\{\alpha:r(\alpha)\in E^f\cup I\ \text{or}\ T_\alpha\cap E^f\ne\varnothing\},\\
T_y&=\tfrac\lambda2\norm{U_c Y}^2+\sum_{j\notin D}(g_j^c(Y)+m_j^c(y))
+\sum_{j\in D}h_j^c(y),\\
X_{\rm out}&=\tfrac12\sum_{\alpha\notin J_0}
\big(\norm{V_\alpha a}^2-\norm{V_\alpha l}^2\big)
+\sum_{i\notin E^f\cup I}\mathcal V(z_i)/u^2 .
\end{aligned}
\end{equation}
The superscript $c$ means the same definitions on the coarse lattice. The partition \eqref{e:cores} supplies $g_j^0$ outside $D$. Thus $T_y$ is the output exponent for omitted set $D$.

We first give the identity used to separate small terms. Since $A_0\mu_0+D_m w=(R_B-R_H)v_o$, completing squares in \eqref{e:SI} gives
\begin{equation}\label{e:S-split}
\begin{aligned}
S^I-T_y-\tfrac12\ip{\xi}{A_{\rm b}\xi}
&=\mathcal P+U_s+\mathcal E+\ip{\xi}{(Q_{\rm n}-\id)D_m w}+X_{\rm out},\\
\mathcal E&=\tfrac12\ip{Y'}{R_YY'}+\ip{\mu+\xi}{R_HY'}
+\tfrac12\ip{v_o}{R_v v_o}+\ip{\xi}{(R_B-R_H)v_o},\\
\mathcal P&=U_c^0-U_s+U_f^0+\ip{\xi+\mu_0+\tfrac12\mu_1}{A_0\mu_1},\\
U_c^0&=\tfrac12\norm{U_cY'}^2+\tfrac12\norm{V_c v_o}^2-T_y,\\
U_f^0&=\sum_{i\in I}(h_i-g_i)+\tfrac12
\sum_{\alpha\in J_0:\ r(\alpha)\notin I}\norm{V_\alpha a}^2\\
&\qquad-\tfrac12\sum_{\alpha\in J_0}\norm{V_\alpha l}^2
+\sum_{i\in E^f\setminus I}\mathcal V(z_i)/u^2 .
\end{aligned}
\end{equation}
Here $U_s$ collects the external changes of scale, namely
\begin{align*}
U_s={}&\tfrac12(d_u^{-2}-1)\mathcal C_{D^c}(Y)
+\tfrac12\sum_{\substack{r(\alpha)\notin D\\T_\alpha\subset D^c}}
\big(\norm{(V_c)_\alpha v}^2-\norm{(V_c)_\alpha n(y)/u}^2\big).
\end{align*}
To verify \eqref{e:S-split}, replace the last two sums in \eqref{e:SI} by $\sum_i(g_i+m_i)+\sum_{i\in I}(h_i-g_i-m_i)$. Add and subtract $\norm{Vl}^2/2$. The remaining two complete squares are
\begin{align*}
\norm{T(Z,Y')}^2
&=\norm{U_cY'}^2+\ip{Y'}{R_Y Y'}
+2\ip{\mu+\xi}{R_HY'}+\ip{\mu+\xi}{A_0(\mu+\xi)},\\
\ip{\mu_0}{A_0\mu_0}+\norm{Vw}^2
&=\norm{V_c v_o}^2+\ip{v_o}{R_v v_o}.
\end{align*}
The cross term with $\xi$ is $\ip{\xi}{A_0\mu_0+Q_{\rm n}D_mw}$. This yields both the last summand of $\mathcal E$ and the fourth term on the right of the first line of \eqref{e:S-split}. All terms of $\mathcal P$ are supported within coarse distance $C_L(1+m_{\rm cut})$ of $D$ or an omitted input. The error $\mathcal E$, read by its first indices, costs at most $C_L\tau(M_u/u)^2(1+|\xi_i|)$ per row.

\begin{proposition}\label{p:oneD}
Fix any set $\mathcal S\subset J_0^c$ of selected normal squares. For every $J\subset\mathcal S$ the same positive semidefinite form $D_{\mathcal S}$, independent of $\xi$ and $J$, satisfies
\begin{equation}\label{e:oneD}
\begin{aligned}
-\mathcal P+\tfrac12\sum_{\alpha\in J}\norm{V_\alpha l}^2
&\le \tfrac12\ip{\xi}{D_{\mathcal S}\xi}-b_* E_D+
C_* L^{-2}R^2(|I|+|J|),\\
\widehat A_{\rm b}-D_{\mathcal S}&\ge 6c_L\id,\qquad
\rk D_{\mathcal S}\le C_L Q^k(|D|+|I|)+C_L|\mathcal S|.
\end{aligned}
\end{equation}
The constants $b_*,C_*>0$ can be fixed independently of sufficiently large $L$.
\end{proposition}
\begin{proof}
There are three estimates. First, at sites in $E^f\setminus I$ insert $h_i-g_i$ and subtract it back. Because $q_i\ge0$, the retained true normal squares rooted there and the potential dominate $h_i-g_i$. Use \eqref{e:payD} on the resulting sum. This gives
\begin{align}
U_f^0+\tfrac12\sum_{\alpha\in J_0}\norm{V_\alpha l}^2
&\ge\sum_{i\in E^f}h_i-\tfrac{1-\lambda}2\sum_{i\in E^f}\norm{U_iZ}^2
-\sum_{i\in I\setminus E^f}g_i\nonumber\\
&\ge M_* E_D-\tfrac{1-\lambda}2\mathcal A_E(Z,Y')
-\sum_{i\in I\setminus E^f}g_i .\label{e:forcedF}
\end{align}
The coefficient $1-\lambda$ of the observation square has now been used once.

Second, in $U_c^0-U_s$ the contribution of the gradients is
\[
\tfrac{1-\lambda}2\mathcal C_D(Y')+
\tfrac\lambda2(d_u^{-2}-1)\mathcal C_D(Y)
\ge \tfrac{1-\lambda}2\mathcal C_E(Y')-C W .
\]
For the inequality use $E\setminus D\subset\mathcal B_{m_*}(\partial D)$ and sum the exponential edge weights. The coarse potential is zero on $D^c$. The remaining coarse normal difference involves only rows meeting both sides, or rows with an endpoint on the opposite side from the assigned site. Its absolute value is bounded by $C W+o(E_D)$. Indeed use $2|xy|\le x^2+y^2$ in each such square. A coefficient for an endpoint $j$ contains a decay factor $\ee^{-c d(j,\partial D)}$. Also $|n(y'_j)|/u\le C(S_j+M_u^{-1}/u)$ by \eqref{e:tube}, and the extra sum is bounded by $C|D|(M_u u)^{-2}$. Finally
\[
\sum_{j\in D} h_j^c
\le C\epsilon\sum_{j\in D}H_r(S_j)
\le C\epsilon(1+\eta)E_D .
\]
Combine with \eqref{e:forcedF}, \eqref{e:interface-expanded} and \eqref{e:muW}. In the terms involving $\mu,\xi$, use
\begin{align*}
\mathcal B_*(\xi)&=\mathcal A_E(\xi,0)+
\sum_{i\in I\setminus E^f}\norm{U_i\xi}^2
\le \ip{\xi}{A_0\xi},\\
\tfrac{1-\lambda}2\mathcal A_E(\mu+\xi,0)+\sum_{i\in I\setminus E^f}g_i
&\le\tfrac{1-\lambda/2}2\mathcal B_*(\xi)+C_\lambda(W+L^{-2}R^2|I|).
\end{align*}
The second line follows by expanding each square and absorbing its mixed product into the difference $\lambda/2$ of coefficients. The bound for $U_iZ_*$ is \eqref{e:normal-size}.

Third, \eqref{e:normal-size} and \eqref{e:muW} imply
\begin{align*}
\sum_{\alpha\in J_0\cup J}\norm{V_\alpha w}^2
&\le C L^{-2}W+C L^{-4}R^2(|I|+|J|),\\
\sum_{\alpha\in J_0\cup J}\norm{V_\alpha l}^2
&\le (1+\theta L^{-2})
\sum_{\alpha\in J_0\cup\mathcal S}\norm{V_\alpha Q_{\rm n}\xi}^2
+ C_\theta\big(W+L^{-2}R^2(|I|+|J|)\big).
\end{align*}
Rows meeting $E^f$ use the weighted estimate for $w$. The remaining rows rooted in $I$ have bounded total squared coefficients per root. Each row in $J$ has bounded norm. In the second line apply $|x+y|^2\le(1+\theta L^{-2})|x|^2+(1+L^2/\theta)|y|^2$ and enlarge only the nonnegative quadratic form from $J$ to $\mathcal S$.

By decreasing the free constants in \eqref{e:muW} and \eqref{e:interface-expanded} we can take
\begin{equation}\label{e:DS}
\begin{aligned}
\ip{\xi}{D_{\mathcal S}\xi}
&= (1-\lambda/2)\mathcal B_*(\xi)
+(1+\theta L^{-2})\sum_{\alpha\in J_0\cup\mathcal S}
\norm{V_\alpha Q_{\rm n}\xi}^2\\
&\quad+\sigma\big(\mathcal L_E(\xi)+\mathcal L_D'(\xi)
+L^{-2}\norm{\id_{\supp\chi^f}\xi}^2\big).
\end{aligned}
\end{equation}
By \eqref{e:basecoercive} the last line is at most $C\sigma\ip{\xi}{A_0\xi}$, and the extra normal coefficient costs $C\theta\ip{\xi}{A_0\xi}$. Hence
\[
A_{\rm b}-D_{\mathcal S}
\ge(\lambda/2-C\sigma-C\theta)A_0
\ge (\lambda/4)A_0\ge c L^{-2}\id .
\]
Choose $\sigma,\theta$ to ensure the second inequality. The other losses against $E_D$ are at most $(C\epsilon(1+\eta)+C_{\lambda,\sigma,\theta}\eta+o(1))E_D$. Fix $M_*>2+2C\epsilon$, then $\eta$ small, and make the choices in Lemma~\ref{l:boundary}. Take $L$ large and then $u$ small. This leaves $b_*>0$ in the first line of \eqref{e:oneD}, while \eqref{e:exactprec} changes the precision by $o(L^{-2})$ at fixed $L$. Each added normal row has bounded rank, and all other rows in \eqref{e:DS} lie in the stated buffers. This proves the rank estimate.
\end{proof}

\subsection{An exterior normal square}
For $i\notin E^f$, put $a=y'_{b(i)}$, $P=Q_i$ and
\[
\mathscr E_a(x)=n(x)-n(a)-P(x-a).
\]
Here $a$ lies in the tube, $Pn(a)=n(a)$, and $P^2=P$. The definitions in \eqref{e:normalcent} yield
\begin{align}
u Z_{*,i}&=\sum_j H_{ij}(y'_j-n(y'_j))+\sum_j B^*_{ij}n(y'_j),\nonumber\\
u l_i&=\sum_j B^*_{ij}n(y'_j)+uP\xi_i,\nonumber\\
n(z_i)-u l_i&=\mathscr E_a(z_i)-
\sum_j\big(H_{ij}P+B^*_{ij}(\id-P)\big)\mathscr E_a(y'_j).
\label{e:taylorcancel}
\end{align}
For the last equality use $P\mathscr E_a(x)=-P[(x-n(x))-(a-n(a))]$, $(\id-P)\mathscr E_a(x)=(\id-P)n(x)$ and the unit row sum of $H$. The other row sum is $L^{-2}$.

The derivative $Dn(a)-P$ has norm at most $C uR$, by the projection formula on the zero section and smoothness. Taylor's formula and \eqref{e:outerS} give
\begin{align*}
|\mathscr E_a(x)|&\le C(uR+|x-a|)^2,\\
|z_i-a|&\le |uZ_{*,i}-a|+u|\xi_i|\le C_Lu(R+|\xi_i|),\\
\sum_j(|H_{ij}|+|B^*_{ij}|)|\mathscr E_a(y'_j)|&\le C_L u^2R^2.
\end{align*}
The second inequality follows from the first line of \eqref{e:taylorcancel}, subtracting $a$ in the $H$ row and using $|n(y'_j)|\le C(uR+|y'_j-a|)$. For the derivatives in \eqref{e:selectder}, with $z=\Phi_s(z^0)$ held in the moving coordinates,
\begin{equation}\label{e:j-normal}
\begin{aligned}
|\mathcal D^jD_s^b\mathscr E_a(x)|&\le C_j q^b(uR+|x-a|)^2,& x&=z_i,y'_k,\\
|\mathcal D^jD_s^b(n(z_i)/u-l_i)|&\le C_{L,j}q^b u(R+|\xi_i|)^2,& b&=0,1 .
\end{aligned}
\end{equation}
Indeed the first partials in $a,x$ are $O(uR+|x-a|)$, the higher ones $O_j(1+|x-a|)$. Each field derivative contributes $O(u)$. The scale velocities satisfy
\[
|\dot a|\le Cq M_u^{-1},\qquad
|\dot x|\le Cq(|x-a|+M_u^{-1}),\qquad
|\mathcal D^j\dot x|\le C_j q u^j\quad(j\ge1).
\]
For the mixed second derivative use $u(1+r)(r+M_u^{-1})\le C(uR+r)^2$, $r=|x-a|$. Now differentiate \eqref{e:taylorcancel} and use the same weighted row bound for $\dot H$. By boundedness of $Dn$, the corresponding bound for the sum $n(z_i)/u+l_i$ is $C_{L,j}q^b (R+|\xi_i|)$. For $l_i$ this follows directly by writing $uP\xi_i=P(z_i-uZ_{*,i})$ in the second line. The same use of \eqref{e:outerS} from an exterior endpoint $j$ gives
\begin{equation}\label{e:normalw}
|((Q_{\rm n}-\id)D_m w)_i|\le C L^{-2}uR^2 \qquad\text{for all $i$}.
\end{equation}
In fact, for $j\notin D$ insert $Q_{\rm n}(y'_j)v_j=v_j$, take the difference of the two smooth projections, and sum against $|(D_mB^*)_{ij}|\le C L^{-2}\ee^{-c d(b(i),j)}$. The bound $|y'_{b(i)}-y'_j|\le CuR\ee^{c d(b(i),j)/2}$ follows by the same path estimate with initial site $j$. The other endpoint $b(i)$ may be inside $D$.

For a selected exterior row $\alpha\in\mathcal S$ let
\[
\Xi_\alpha=\max_{i\in T_\alpha}|\xi_i|,\qquad
X_\alpha=\tfrac12\big(\norm{V_\alpha l}^2-\norm{V_\alpha n(z)/u}^2\big),
\qquad F_\alpha=\ee^{X_\alpha}-1.
\]
Difference of squares, \eqref{e:j-normal} and the chain rule yield, for $j+b\le d_*$,
\begin{align}
|\mathcal D^jD_s^b X_\alpha|&\le C_{L,d_*}q^b u(R+\Xi_\alpha)^3,\nonumber\\
|\mathcal D^jD_s^b F_\alpha|&\le C_{L,d_*}q^b u(R+\Xi_\alpha)^{3(d_*+1)}
\exp(Y_\alpha),\qquad Y_\alpha=(X_\alpha)_+ .
\label{e:exp-normal}
\end{align}
The zeroth order uses $|\ee^x-1|\le|x|\ee^{x_+}$. Every positive order retains at least one derivative of $X_\alpha$. Write $K_0=C_* L^{-2}R^2,\ H_0=-b_* E_D+K_0|I|,\ a_u=C_{L,d_*}qu$. Since $Y_\alpha\le\norm{V_\alpha l}^2/2$ and the same $D_{\mathcal S}$ works for every subset in \eqref{e:oneD}, we may minimize before integrating. Indeed the part depending on $J$ is $K_0|J|+\sum_{\alpha\in\mathcal S\setminus J}Y_\alpha$. Its minimizer is $J(\xi)=\{\alpha\in\mathcal S:Y_\alpha>K_0\}$, up to ties. Thus
\begin{equation}\label{e:min-normal}
\begin{aligned}
-\mathcal P+\sum_{\alpha\in\mathcal S}Y_\alpha
&\le H_0+\tfrac12\ip{\xi}{D_{\mathcal S}\xi}
+\sum_{\alpha\in\mathcal S}\min(Y_\alpha,K_0),\\
\min(Y_\alpha,K_0)
&\le 4a_u R^3+\min(4a_u\Xi_\alpha^3,K_0)\\
&\le 4a_u R^3+(4a_u)^{2/3}K_0^{1/3}\Xi_\alpha^2.
\end{aligned}
\end{equation}
The last line follows from $\min(x,y)\le x^{2/3}y^{1/3}$. All minima are used after differentiation. Let $n_i$ be the number of selected rows containing $i$ in $T_\alpha$. Short rows have fixed range and long edges have only two endpoints. Thus
\[
\begin{aligned}
\sum_\alpha\Xi_\alpha^2&\le\sum_i n_i|\xi_i|^2,\qquad
n_i\le n_*=C_L(1+m_{\rm cut})^2,\qquad
\sum_i n_i\le C_L|\mathcal S|,\\
(R+\Xi)^l&\le(\sqrt2 R)^l\exp(l\Xi^2/(2R^2)),
\qquad l=3(d_*+1).
\end{aligned}
\]
In particular put
\[
\begin{aligned}
F_{\mathcal S}
&=2\big((4a_u)^{2/3}K_0^{1/3}+l/(2R^2)\big)
\operatorname{diag}(n_i\id_i),\\
\|F_{\mathcal S}\|&=o(1),\qquad \rk F_{\mathcal S}\le C_L|\mathcal S| .
\end{aligned}
\]
Indeed $n_*$ grows at most polynomially in $q$, $a_uR^3=o(1)$ and $R=\exp\sqrt{\lambda_0}$. For any of the allowed derivative assignments,
\[
\ee^{-\mathcal P}\prod_{\alpha\in\mathcal S}
|\mathcal D^{j_\alpha}D_s^{b_\alpha}F_\alpha|
\le (C a_u R^l)^{|\mathcal S|}
\exp\big(H_0+\tfrac12\ip{\xi}{(D_{\mathcal S}+F_{\mathcal S})\xi}\big).
\]
This uses one fixed quadratic form and keeps one small factor for each selected row.

\subsection{Taking a marginal}
Let $T$ contain the positions in one connected component of the actual integral, including the supports of its quadratic bounds. Let $i_T$ extend by zero and put
\[
\Gamma=\widehat A_{\rm b}^{-1},\quad
g\id\le\Gamma\le G\id,\qquad
\Gamma_T=i_T^*\Gamma i_T,\qquad A[T]=\Gamma_T^{-1}.
\]
\begin{lemma}\label{l:margin}
Suppose $D\ge0$, $\widehat A_{\rm b}-i_T D i_T^*\ge4c\id$, $4cg\le1$, $0\le F\le c\id$. For the normalized Gaussian of covariance $\Gamma_T$, $a\ge0$ and any fixed $p$ coordinate indices,
\begin{equation}\label{e:marginal}
\begin{aligned}
&\mathbb E_T\!\left[\exp\big(\tfrac12\ip{x}{(D+F)x}\big)
(1+\norm{x})^a\prod_{k=1}^p |x_{i_k}|\right]\\
&\qquad\le C_{a,p,c}(1+\dim T)^{a/2}
(4cg)^{-\rk D/2}\exp(\tr F/(6c)).
\end{aligned}
\end{equation}
Here $\dim T$ counts all real coordinates read.
\end{lemma}
\begin{proof}
For $z_*=\Gamma i_T A[T]x$ one has $i_T^*z_*=x$ and $\ip{z-z_*}{\widehat A_{\rm b} z_*}=0$ whenever $i_T^*z=x$. Hence
\begin{equation}\label{e:schur-marginal}
\ip{x}{(A[T]-D)x}
=\min_{i_T^*z=x}\ip{z}{(\widehat A_{\rm b}-i_TD i_T^*)z}
\ge4c\norm{x}^2 .
\end{equation}
Thus $I-\Gamma_T^{1/2}D\Gamma_T^{1/2}\ge4cg\id$, with at most $\rk D$ eigenvalues different from one. The first normalization ratio is at most $(4cg)^{-\rk D/2}$. The logarithm of the second ratio is
\[
\tfrac12\int_0^1\tr\big((A[T]-D-vF)^{-1}F\big)\,\dd v
\le\tfrac{1}{6c}\tr F .
\]
The final covariance is at most $(3c)^{-1}\id$. For each integer $m\ge1$ we have
\[
\mathbb E\norm{x}^{2m}\le(\dim T)^{m-1}\sum_i\mathbb E|x_i|^{2m}\le C_{m,c}(\dim T)^m .
\]
Apply Hölder to the coordinate factors and interpolate with this bound to obtain \eqref{e:marginal}.
\end{proof}

We also need a bound for simultaneous cutoff events. For finitely many types of row operators $T_\alpha$, selected rows $J_\alpha$ and thresholds $r_\alpha$, put $U'=\sum_\alpha T_\alpha^*\id_{J_\alpha}T_\alpha$. Then
\begin{equation}\label{e:rowtails}
\begin{aligned}
\prod_{\alpha,i\in J_\alpha}\id_{\{|(T_\alpha\xi)_i|\ge r_\alpha\}}
&\le\exp\Big(-\epsilon'\sum_\alpha r_\alpha^2|J_\alpha|
+\epsilon'\ip{\xi}{U'\xi}\Big),\\
\norm{U'}&\le\sum_\alpha\norm{T_\alpha}^2,\qquad
\rk U'\le C\sum_\alpha |J_\alpha|.
\end{aligned}
\end{equation}
This follows by summing the squared row norms. No independence assumption is involved.

On the exterior the following choices apply. All cutoffs meeting exceptional neighborhoods are retained intact with those neighborhoods.
\[
\begin{array}{lll}
\toprule
\text{selected factor}&T_\alpha&r_\alpha\\
\midrule
\chi_0-1\ \text{or a derivative of $\chi_0$}
&A_uB &\epsilon_0/(4u)\\
g_i^0-1      &\xi\mapsto(\xi_i,(\xi_{i\pm e_\mu})_\mu)_i &c R\\
\id_{\Omega_u}-1&\id&M_u/(2u)\\
\ee^{-\mathcal V(z_i)/u^2}-1 &\id&c/u\\
\bottomrule
\end{array}
\]
Indeed at an ordinary noise row let $\nu_*=Y'-BZ_*$. For any further shift $W'$ bounded there by $C_L Q^k R^k$, the unit row sums of $H,B$, the path bound \eqref{e:outerS} and \eqref{e:normal-size} give
\[
\sup_{0\le v\le1}u|(A_u(\nu_*+vW'))_i|
\le C_Lu Q^{k'}R^{k'}\le\epsilon_0/4 .
\]
Since $\nu=\nu_*-B\xi$, a nonzero cutoff difference, including a shift difference by the mean value formula, requires $|(A_uB\xi)_i|\ge\epsilon_0/(4u)$. For the second row of the table put $\xi=0$ in \eqref{e:j-normal}. With \eqref{e:normal-size} this gives
\[
s_i(uZ_*)\le CR/L+C_LuR^2\le R/2,\qquad
|s_i(z)-s_i(uZ_*)|\le C\big(|\xi_i|+\sum_{\mu,\pm}|\xi_{i\pm e_\mu}|\big).
\]
The last two rows use that $uZ_{*,i}$ lies within $O_L(uR)$ of the compact target in the region where they are expanded. A fixed number of derivatives preserves the support conditions. The ball indicator is fixed in the coordinates of \eqref{e:moving}. Choose $\epsilon'$ first and then $u$ so that
\[
2\epsilon'\|U'\|\le c_L/2,\qquad
\|F_{\mathcal S}\|\le c_L/2,\qquad
0\le F_{\mathcal S}+2\epsilon' U'\le c_L\id .
\]
Include the supports of all three forms $D_{\mathcal S},F_{\mathcal S},U'$ in $T$. With $c=c_L$, decreased in advance so $4cg\le1$, \eqref{e:oneD} gives the required gap $6c_L\ge4c$. Thus \eqref{e:marginal} applies once to all these rows and \eqref{e:exp-normal} together.

\subsection{Long contributions to the precision}
In \eqref{e:exactprec} expand only between long segments. The long part of $\mathcal L_{\widehat A}$ is exactly
\begin{equation}\label{e:lng-log}
-\sum_p w_p\sum_{j\ge1}\sum_{r=0}^{p-1}
\frac{(T^p)^j T^r}{jp+r}+\sum_{j\ge1}\frac{F^j}{j}.
\end{equation}
In fact the short part is $(\log b_0)\id-\sum_p w_p\sum_{1\le r<p}T^r/r$. The first sum in \eqref{e:lng-log} groups the same series $-\sum T^k/k$ separately at each length $p$. In the second sum the mixed powers of $F=\sum w_pT^p$ are required.

Indeed for $F_i=T^i,\ F=\alpha F_p+(1-\alpha)F_{p+1}$ the difference from averaging the two final logarithms, by the power series for $-\log(1-F)$, is
\[
\begin{aligned}
\sum_{j\ge1}\frac{F^j-\alpha F_p^j-(1-\alpha)F_{p+1}^j}{j}
&=-\tfrac12\alpha(1-\alpha)(F_p-F_{p+1})^2+E,\\
\|E\|&\le 2\sigma^3/(3(1-\sigma)),\qquad \sigma=\|T\|^p<1 .
\end{aligned}
\]
The linear terms cancel. The powers commute, and the tail is bounded by $2\sum_{j\ge3}\sigma^j/j\le2\sigma^3/(3(1-\sigma))$. A derivative of $T$ need not commute with $T$.

Write $\partial^\alpha$ for a bounded number of ordinary field derivatives including at most one scale derivative. From \eqref{e:powerbound}--\eqref{e:powerder}, for $\theta<\theta'<1$,
\[
\sup_y |(\partial^\alpha T^k)_{il}|
\le C_{\alpha,L}(1+k)^{|\alpha|}\theta^{k-|\alpha|}\ee^{-a d(i,l)}
\le C'_{\alpha,L}(\theta')^k\ee^{-a d(i,l)} .
\]
The radial velocity is zero where the projection multipliers vary. Cutoff derivatives are supported in exponentially small tails, so the differentiated factors in \eqref{e:powerder} are uniformly bounded. The supremum here is taken for each entry. A path $\gamma$ with $j\ge1$ long segments, residual length $r$ and sum $D_\gamma$ of distances between successive endpoints has coefficient bounded, with all the indicated derivatives, by
\[
d_\gamma=C_L^{j+2}\exp(-c_L j q^3-c_LD_\gamma-c_L r).
\]
This includes $AF^j$ with $r=0$, absorbing fixed powers of $q,j$ by decreasing $c_L$. Each segment reads a ball of radius at most $Q/100$. Write $S'_\gamma$ for the resulting enlarged support, covered by $n_\gamma\le C(j+2)$ balls of radius $Q$ connected in a chain. For $v=1/4,1/2$ and fixed $a'>0$,
\begin{align}
\sup_x\sum_{d(x,S'_\gamma)\le Q}\ee^{a'n_\gamma}d_\gamma^v
&\le C_{L,a'}Q^2\sum_{j\ge1}(j+2)
\big(C'_{L,a'}\ee^{-v c_Lq^3}\big)^j\sum_{r\ge0}\ee^{-v c_L r}
\le C''_{L,a'}\ee^{-c'_{L,a'}q^3} .\label{e:pathsum}
\end{align}
To get the first bound choose a path vertex within a fixed multiple of $Q$ of $x$, then sum to the two ends using the absolute row and column bounds of $\exp(-vc_Ld)$. Constraining a path to close only reduces the sum.

For a scalar quadratic contribution $X_\gamma=\ip{\xi_i}{M_\gamma\xi_l}$ put $U_\gamma=1+|\xi_i|^2+|\xi_l|^2$. Even on exceptional rows \eqref{e:moving} gives
\begin{align*}
|\partial^\alpha X_\gamma|&\le \ee^{C_\alpha q^2}d_\gamma U_\gamma
\le d_\gamma^{3/4}U_\gamma,\\
|\partial^\alpha(\ee^{X_\gamma}-1)|&\le C_\alpha d_\gamma^{1/2}
\exp(2d_\gamma^{1/4} U_\gamma).
\end{align*}
For the second step put $x=d_\gamma^{1/4}U_\gamma$ and bound each positive power $x^k$ by $k!\ee^x$. Assign $4d_\gamma^{1/4}$ to the diagonal precision at each endpoint, counting a repeated endpoint twice. By \eqref{e:pathsum} the norm of their sum is $o(1)$, uniformly in the chosen family. The rank is at most a constant times the number of chosen paths. The remaining factors $C_\alpha d_\gamma^{1/2}$ are summable by the same bound. This justifies taking limits of finite expansions in the normalized marginal. Trace contributions have no random endpoints.

\subsection{Moving the observed field}\label{s:observe}
We give the estimate for a real change $Y\mapsto Y+V_{\rm b}(Y)$ and a linear change $\psi\mapsto(\id+V_{\rm f}(Y))\psi$ on the combined odd variables. Write $W'=V_{\rm b}/d_u$. Suppose $W'_i=\sum_l W'_{il}$ has at most $m_0=CQ^2$ terms per $i$. Each term and its required derivatives are supported where the coarse differences and normal distances, in units of $u$, are at most $3R$ within the region read by the row. Suppose their bounds are $P_*|h|$, $P_*=C_L R^k$, $|h|\le u^\alpha$ for some fixed $\alpha>0$, and likewise for $V_{\rm f}$. The lifts used below give these bounds.

For the exponential part of the noise, $\nu$ changes to $\nu+W'$, so the extra multiplier is
\begin{equation}\label{e:shiftnoise}
\begin{aligned}
&\exp\Big(\sum_{i,l}X_{il}-\tfrac12\ip{W'}{NW'}\Big),\qquad
X_{il}=-\ip{W'_{il}}{(N\nu_*)_i-(NB\xi)_i}.
\end{aligned}
\end{equation}
Write each cutoff as its original value plus the difference due to the shift. If a summand $W'_{il}$ or one of its derivatives contributes, its protected square contains every site in row $i$ of $N(\id-BH)$ and $NB\mu$, including the paths to $i$. Write $Y'_i\mathbf 1$ for the constant on this lift. Since $BH\mathbf 1=\mathbf 1$, we have
\[
\begin{aligned}
(N\nu_*)_i&=[N(\id-BH)(Y'-Y'_i\mathbf1)]_i-(NB\mu)_i,\\
|(N\nu_*)_i|&\le C_L\max_{j\ {\rm read}}\big(|Y'_j-Y'_i|+|v_j|\big)
\le C_L(1+Q)R\le P_* .
\end{aligned}
\]
The middle estimate follows by telescoping along paths in the square and using \eqref{e:outer-shift}. The masks in \eqref{e:normalcent} have norm at most one, even if the square meets $D$. Increase $k$ as needed. For $\delta_*=P_*|h|$ and $x=|(NB\xi)_i|/\sqrt{m_0}$,
\begin{align}
|\ee^{X_{il}}-1|&\le\delta_*(P_*+\sqrt{m_0}x)
\ee^{\delta_*(P_*+\sqrt{m_0}x)}
\le C_{\epsilon'}\delta_*(P_*+\sqrt{m_0})\ee^{\epsilon' x^2}.
\label{e:shiftcost}
\end{align}
Indeed $\delta_*(P_*+\sqrt{m_0})=o(1)$. If $m_i'$ such terms are selected at $i$, the contribution to the precision is
\[
D'=\frac{2\epsilon'}{m_0}(NB)^*\operatorname{diag}(m_i')NB,\qquad
\norm{D'}\le2\epsilon'\norm{NB}^2,\quad
\rk D'\le d_{\rm a}\sum_i m_i'.
\]
The term quadratic in $W'$ costs $O_*(|h|^2)$ per pair of local summands. The ordinary and odd volume factors together give
\[
\exp\big(\tr\log(\id+D_Y V_{\rm b})-\tr\log(\id+V_{\rm f})\big).
\]
The absolute row sums of both perturbations are $O_*(|h|)<1/2$. All added paths with $r\ge1$ steps in these logarithms and in the inverse derivative have cost at most
\[
C R^j(1+r)^j\big(C R^j |h|\big)^r .
\]
Indeed there are only $Q^{O(1)}$ choices of a root and an endpoint per step, each reading a bounded number of balls of radius $Q$. Each of a fixed number of derivatives can hit one step. A direction derivative in $h$ removes the small factor on that step only.

In pulling back each ordinary integral we extend every input coefficient initially defined only on the field ball by zero outside the fixed inverse image of $\Omega_u$. The indicator in this extension is independent of $s$. It is never differentiated in the ordinary variable. For the marginal density $p_s$ in the fixed coordinates of \eqref{e:moving}, the exact derivative is
\begin{equation}\label{e:score}
\begin{aligned}
\partial_s\log p_s
&=\partial_s\log J_s-\tfrac12\tr(A[T]\dot\Gamma_T)
+\tfrac12\ip{x}{A[T]\dot\Gamma_T A[T]x}
-\ip{\dot x}{A[T]x},\\
J_s&=\prod_{i\in T}u^{-d_{\rm a}}\det D\Phi_s(z_i^0),\qquad x=\xi_T .
\end{aligned}
\end{equation}
Here $T$ is a set of sites, counted once. For example, if two factors have arguments $T_1,T_2$, and $J_{s,i}=u^{-d_{\rm a}}\det D\Phi_s(z_i^0)$, then
\[
\partial_s\log J_{s,T_1\cup T_2}
=\sum_i\big(\id_{T_1}+\id_{T_2}-\id_{T_1\cap T_2}\big)(i)
\,\partial_s\log J_{s,i}.
\]
For the precision use $\dot A[T]=-A[T]\dot\Gamma_T A[T]$. This derivative is taken on the strictly positive Gaussian density times its Jacobian. On ordinary rows $\dot H\id_{\rm const}=0$ removes the constant field from $\partial_s(uZ_*)/u$, leaving $O_*(1)$ by the path bound \eqref{e:outerS}. If $v_s(z_i)\ne0$, then $|z_i|\ge M_u/2$ and $uZ_{*,i}$ is bounded, so $u^{-1}|v_s(z_i)|\le C q |x_i|$. The logarithmic Jacobian derivative per site is $\operatorname{div}v_s-d_{\rm a}=O(q)$. Each matrix derivative in \eqref{e:score} is bounded by \eqref{e:powerder}, with $\norm{A[T]}\le g^{-1}$. Thus a fixed number of variations costs a polynomial in $\dim T, R,\norm{x}$. Derivatives of input functions do not occur.

Where $I\cup D\ne\varnothing$, each fixed positive-order derivative of $\mathcal P$ is bounded by $\ee^{C q^2}(1+|I|+|D|+\norm{x})^C$. To obtain this bound use \eqref{e:S-split}, the support of the difference $U_c^0-U_s$, $|y'|\le2M_u$, $|z_i|\le u(|Z_{*,i}|+|x_i|)$, and the derivative bounds for $H_r^\circ$. The chain rule leaves $\ee^{-\mathcal P}$ intact. The same extra factor $\ee^{Cq^2}$ suffices for exceptional rows in \eqref{e:score}. Since $q^2=o(R^2)$, these factors cost an arbitrarily small fraction of the omitted-site exponent. Derivatives of $\mathcal E_i$ in \eqref{e:S-split} have their own factor $\ee^{-c_Lq^3}$, which absorbs $\ee^{Cq^2}$. For the remaining linear term put $b_i=((Q_{\rm n}-\id)D_mw)_i$. The subtraction of endpoint projections in \eqref{e:normalw} differentiates with the same bound up to fixed powers of $R$. A field derivative supplies a factor $u$, while the two scale velocities differ by at most $Cq$ times the endpoint distance. Thus
\[
|\partial^\alpha b_i|\le C_L R^k u,\qquad
|\ee^{-\ip{\xi_i}{b_i}}-1|\le C_{L,\epsilon'}R^k u\,\ee^{\epsilon'|\xi_i|^2}.
\]
Choose this factor only once at each $i$. Differentiating it at fixed ordinary coordinates uses \eqref{e:moving} and the same allocation. The exterior term $U_s$ costs $O_*(M_u^{-1}/u)$ per root by \eqref{e:outerS} and $|n(y'_j)-n(y_j)|\le C M_u^{-1}$ on the exterior. In all these estimates one additional derivative bounds the integral Taylor remainder and establishes differentiability of the integrated kernels.

\subsection{One odd integral for the whole product}\label{s:oneodd}
Freeze the two projections in the actual region read by a short matrix entry. If this region, including the paths to its center $o$, meets no exceptional site, parallel trivialization of the flat ambient bundle gives
\[
\norm{P(y'_j)-P_o}+\norm{Q_{\rm n}(y'_j)-Q_o}\le C_LuQR .
\]
Extend the multipliers on the lift by $P_o,Q_o$ outside that region. Denote the resulting precision by $\widetilde A$ and the constant one by $A^0$. The extended field is used only for the bound. Every short matrix polynomial in question has precisely the same chosen row as on the original quotient. For a column reverse the choice of center. With $\widetilde T=\id-\widetilde A/b_0$, $T^0=\id-A^0/b_0$,
\begin{align}
\widetilde T^r-(T^0)^r
&=\sum_{i=0}^{r-1}\widetilde T^i(\widetilde T-T^0)(T^0)^{r-i-1},\nonumber\\
\big|\partial^\alpha\big(\widetilde T^r-(T^0)^r\big)\big|_a
&\le C_L R^k u\,(\theta')^r,\qquad 0<\theta'<1 .
\label{e:localfreeze}
\end{align}
Indeed $|\partial^\alpha(\widetilde T-T^0)|_a=O_*(u)$ because each field direction carries $u$ and the scale velocity on the tube comes only from $d_u$. Use \eqref{e:powerbound} in every remaining segment. This also controls the difference of the short diagonal traces in \eqref{e:lng-log}. Their frozen values are independent of the tangent plane by unitary conjugation.

Restore the full constant kernels, with error $O_L(\ee^{-c_L q^3})$, in \eqref{e:oddshift}. The coarse Schur complement is $K_{1/2}$ on the tangent space and $\kappa_{1/2}^{-1}\id$ on its complement. Hence the actual coarse quadratic remainder costs $O_*(u)$ per ordinary row. For both conditional means, the absolute sum of the exterior coefficients replacing one original odd generator is at most
\begin{equation}\label{e:oddhalf}
C L^{-1/2}+C L^{-3/2}+C_L R^k u\le\tfrac12 .
\end{equation}
The first term is \eqref{e:splineH} on the tangent components, the second the absolute row sum of $B_{\rm f}^*$ on the complement. Choose $L$ first. Within coarse distance $O(Q)$ of $D$, use the uniform bound $C_L$ on both substitutions. At most $C_L Q^2|D|$ sites require this bound.

There remains the difference $\Delta K_{ij}$ between the fine Dirac kernel at $P(z)$ and at the coarse projections pulled back to the fine blocks. For $i,j\notin E^f$ one has
\[
|\partial^\alpha\Delta K_{ij}|
\le C_{\alpha,L}q^{|\alpha|}\min\{1,u(R+|\xi_i|+|\xi_j|)\}.
\]
Subtract one endpoint projection at a time and use \eqref{e:taylorcancel} and smoothness of the projections, including the diagonal mass term. In the shell the projection derivatives vanish. The two fine generators in each term remain linear combinations of odd variables after substitution. Use the absolute coefficient norm with weight $w_0$ per internal generator, $w$ per external one, where $w_0^2\ge\max(1,\norm{\Gamma_{\rm f}})$, $w\ge2w_0$. At a fixed pair the exponential series terminates after a bounded number of terms because both endpoint generator lists have fixed length. Thus
\begin{equation}\label{e:oddexp}
\norm{\partial^\alpha(\ee^{-\bar\Psi_i\Delta K_{ij}\Psi_j}-1)}_{w_0,w}
\le C_{L,\alpha,\epsilon'}R^k u
\exp\big(\epsilon'(|\xi_i|^2+|\xi_j|^2)/n_*\big).
\end{equation}
Use the small bound on one factor of each nonempty power and the absolute bound on the others. The sum of the new diagonal terms has norm $O(\epsilon')$ by the endpoint count following \eqref{e:min-normal}.
The finite-range odd rows have the same order of
endpoint multiplicity. Terms with an exceptional endpoint are retained with at most $\exp(C_LQ^k|D|)$ total cost.

Multiply the original activities and all selected factors in their prescribed order before taking the odd integral. At fixed ordinary coordinates its value on $r$ internal rows and $r$ internal columns is the signed minor $\det(\Gamma_{\rm f})_{I',J'}$, and for unequal numbers it is zero. By the singular value bound on minors,
\begin{align}
|\det(\Gamma_{\rm f})_{I',J'}|&\le\norm{\Gamma_{\rm f}}^r\le w_0^{2r},\nonumber\\
|\partial\det(\Gamma_{\rm f})_{I',J'}|
&\le r^2 w_0^{2r-2}\max_{i,j}|\partial(\Gamma_{\rm f})_{ij}|,\nonumber\\
|\partial^\alpha\det(\Gamma_{\rm f})_{I',J'}|
&\le C_{\alpha,L}R^k(1+r)^{2|\alpha|} w_0^{2r} .
\label{e:minor}
\end{align}
For the first derivative remove one pair of legs and use its cofactor. Each successive derivative removes at most one further pair, or differentiates an entry already selected. This proves the last estimate even for a singular minor. For a skew ordering apply the same deletion rule to the Pfaffian and $\Pf(C)^2=\det C$ to each remaining block.

Estimate \eqref{e:oddhalf} gives $w_0+w/2\le w$ per ordinary input leg. At exceptional sites use the fact that the original supports are disjoint and that each site has a fixed number of generators before substitution. If $T'$ includes all odd positions read, the total input cost is bounded by
\begin{equation}\label{e:odd-total}
C_{\alpha,L}R^k (1+|T'|)^k \exp(C_L Q^2|D|)
\prod_{\gamma\in\mathcal A}\norm{K_\gamma}_w .
\end{equation}
The choices of differentiated legs cost powers of $|T'|$. In \eqref{e:minor} only the removed pairs are summed in absolute value. This is why no factorial in the number of untouched legs occurs.

\section{Supertranslations in the same integral}\label{s:super}
\subsection{Densities and ordered sources}
Introduce the graded coefficient algebra
\begin{equation}\label{e:CE}
\mathscr C=\C[a,b,\tilde a,\tilde b]\otimes\bigwedge(c,\tilde c),\qquad
d_Cc=-ab,\qquad d_C\tilde c=-\tilde a\tilde b .
\end{equation}
The first four variables commute, the last two anticommute, all have degree one, and the other generator differentials are zero. The degree of a $j$-vector density is $-j$. Work to any prescribed finite total parameter degree, with enough extra degrees for any subsequent coefficient extraction. We use the Batalin--Vilkovisky differential in flat density coordinates \cite{SchwarzBV}. For a form $\alpha$, write
\begin{align}
(\partial\rho)(\alpha)&=\rho(\dd\alpha),&
D(v\otimes\rho)&=d_Cv\otimes\rho+(-1)^{\deg v}v\otimes\partial\rho,\qquad D^2=0 .
\label{e:Ddef}
\end{align}
The sign here is the tensor product sign for the two degrees. Field parity is counted in the order of the factors. In ordinary coordinates $\partial$ on vector densities is negative divergence. For a noise map $F_\zeta$ its pushforward is $(\mathcal R\rho)(\alpha)=\int \rho(F_\zeta^*\alpha)\dd\rho_{\rm noise}(\zeta)$. Only the input is differentiated in the pullback. Hence $\dd F_\zeta^*=F_\zeta^*\dd$ implies $D\mathcal R=\mathcal R D$. Rescale the first four parameters by $L^{1/2}$ and the last two by $L$. This operation commutes with \eqref{e:CE} and is included in $\mathcal R$ on parameter-dependent densities.

We give the sign for an arbitrary insertion. The parity of $a,b,\tilde a,\tilde b$ is zero, that of $c,\tilde c$ is one. Both $d_C$ and the exterior differential are odd. A Leibniz sign in either of the two algebras uses parity. The sign in the tensor complex \eqref{e:Ddef} uses parameter degree. To pass to one ordered algebra, let $A=v\otimes\rho$ have parameter degree $q$, vector order $j$, degree $g=q-j$ and parity $p$ as a map from forms to $\mathscr C$. Introduce independent right sources $b_i,\eta_i$ of parities $|Y^i|,|Y^i|+1$ and degrees $0,-1$. Define
\begin{equation}\label{e:orderedall}
\begin{aligned}
E&=\exp\sum_i(Y^ib_i+\dd Y^i\eta_i),\qquad
\sigma(q,j,p)=(-1)^{j(j-1)/2+j(p+q-j)},\\
\mathcal G_A&=\sigma(q,j,p)\,A(E),\qquad
d_{\rm src}\eta_i=(-1)^{|Y^i|}b_i,\qquad d_{\rm src}b_i=0 .
\end{aligned}
\end{equation}
The $b_i$ are independent of $b$. The functional acts on the form component of each monomial with its source factors on the right. For a homogeneous form $\alpha$ and source monomial $s$,
\[
\begin{aligned}
d_{\rm src}\big(A(\alpha)s\big)
&=(-1)^{p+|\alpha|}A(\alpha)d_{\rm src}s
=(-1)^p A\big(d_{\rm src}(\alpha s)\big),\\
d_{\rm src}E&=-\dd E,\qquad
d_{\rm src}\big(A(E)\big)=(-1)^{p+1}(v\otimes\partial\rho)(E).
\end{aligned}
\]
Indeed $d_{\rm src}(\dd Y^i\eta_i)=-\dd Y^i b_i$. For the two parts of the differential the needed sign identities are
\[
\begin{aligned}
\sigma(q+1,j,p+1)&=\sigma(q,j,p),\\
(-1)^q\sigma(q,j-1,p+1)&=(-1)^{p+1}\sigma(q,j,p)\quad(j\ge1).
\end{aligned}
\]
Thus in every degree
\begin{equation}\label{e:ordered}
\mathcal G_{DA}=(d_C+d_{\rm src})\mathcal G_A,\qquad
DZ=0\ \Longrightarrow\ (d_C+d_{\rm src})\mathcal G_Z=0 .
\end{equation}
For an even degree-zero density $p=0$ and $q=j$, so \eqref{e:orderedall} gives $\sigma(j,j,0)=(-1)^{j(j-1)/2}$. We use the ordered coefficients, with the sign applied once, for multiplication, commutators and the bracket below. In these coordinates $D$ denotes the transported differential. Equivalently one may use compactly supported tests and integration by parts.

At fixed $u$, write the ordinary coordinates and their right sources in the same units on the two lattices. For a coarse scalar, and likewise for a fine scalar, we use
\[
\begin{gathered}
Y=y/u,\qquad b_Y=u b_y,\qquad \eta_Y=u\eta_y,\qquad
y b_y+\dd y\,\eta_y=Y b_Y+\dd Y\,\eta_Y,\\
\partial_y\partial_{\eta_y}
=u^{-1}\partial_Y\,u\partial_{\eta_Y}
=\partial_Y\partial_{\eta_Y},\qquad
\dd Y=d_u B_{\rm b}\,\dd Z \quad(\zeta\ \text{fixed}).
\end{gathered}
\]
Here $\dd$ acts on the fields. We retain the Lebesgue measure in $y,z$ in \eqref{e:density}. Its change for scale derivatives is given separately in \eqref{e:velscalar}.

For the coordinate formula take left derivatives. Write $\mathcal F(f)=\int f(Y,\eta)\exp(\sum_i Y^ib_i)\,\dd Y$ in the ordered coordinates. The number of integrated odd variables is even. With $\epsilon_i=|Y^i|$ and $f$ homogeneous, integration by parts gives
\[
\begin{aligned}
\mathcal F(\partial_{Y^i} f)
&=-(-1)^{\epsilon_i|f|}\mathcal F(f b_i)
=-b_i\mathcal F(f),\\
d_{\rm src}\mathcal F(f)
&=\sum_i(-1)^{\epsilon_i}b_i\mathcal F(\partial_{\eta_i} f)
=\mathcal F(\Delta f),\qquad
\Delta=-\sum_i(-1)^{\epsilon_i}\partial_{Y^i}\partial_{\eta_i}.
\end{aligned}
\]
The ordinary integrals here use compact support, with derivatives in the sense of distributions at a boundary. Thus $D=d_C+\Delta$, in particular $\Delta(Y^i\eta_j)=-(-1)^{\epsilon_i}\delta^i_j$. We use
\begin{equation}\label{e:BVsign}
\begin{aligned}
\{f,g\}&=(-1)^{|f|}\big(D(fg)-(Df)g\big)-fDg,\\
[D,\mu_f]_{\rm gr}g&=(Df)g+(-1)^{|f|}\{f,g\},\\
\{f,g\}&=-(-1)^{(|f|+1)(|g|+1)}\{g,f\}.
\end{aligned}
\end{equation}
The last equality follows by writing $gf=(-1)^{|f||g|}fg$ in the first. In particular, for an odd $H$ and an even $S$,
\begin{equation}\label{e:Hsign}
\begin{aligned}
[D,\mu_H]_{\rm gr}\ee^S
&= (DH)\ee^S-\{H,\ee^S\}
=\ee^S(DH+\{S,H\}),\\
[D,\mu_S]_{\rm gr}H&=(DS)H+\{S,H\}.
\end{aligned}
\end{equation}
Indeed the mixed derivatives in $\Delta$ give a first-order operator in each argument of the bracket. In one ordinary variable with $H=v(x)\eta$ and $f=f(x)$ this gives
\[
D=-\partial_x\partial_\eta,\quad
DH=-v',\quad \{H,f\}=vf',\quad
[D,\mu_H]_{\rm gr}f=-v'f-vf'=-(vf)' .
\]

\subsection{A quadratic contact term}
In an orthonormal tangent frame write $x=(x_1+\ii x_2)/\sqrt2$, $\psi_+,\psi_-$ for two odd variables, $F$ for an auxiliary even variable. Set $P=\partial_1-\ii\partial_2,\ \widetilde P=\partial_1+\ii\partial_2$. On one complex coordinate define odd derivations by
\begin{equation}\label{e:off}
\begin{array}{c|rrrr}
&x&\psi_+&\psi_-&F\\\hline
A&\psi_+&0&F&0\\
\widetilde A&\psi_-&-F&0&0\\
B&0&Px&0&P\psi_-\\
\widetilde B&0&0&\widetilde P x&-\widetilde P\psi_+
\end{array}
\end{equation}
On barred generators exchange $A,B$ and $\widetilde A,\widetilde B$, barring the fields in the entries and keeping the derivatives. Extend by the graded Leibniz rule and commute with derivatives. On the four columns one obtains
\[
\{A,B\}(x,\psi_+,\psi_-,F)=P(x,\psi_+,\psi_-,F),\qquad
\{\widetilde A,\widetilde B\}=\widetilde P .
\]
All squares vanish. The two possibly nonzero mixed sums on $x,F$ are $F-F$ and $-\widetilde P P x+P\widetilde P x$. On the odd generators the two possible cancellations are
\[
\begin{aligned}
(A\widetilde B+\widetilde B A)\psi_-
&=\widetilde P\psi_+-\widetilde P\psi_+=0,\\
(\widetilde A B+B\widetilde A)\psi_+
&=P\psi_- - P\psi_-=0 .
\end{aligned}
\]
The other mixed entries vanish term by term. Hence
\begin{align}
V&=aA+bB+\tilde a\widetilde A+\tilde b\widetilde B+cP+\tilde c\widetilde P,\nonumber\\
(d_C+V)^2&=(-abP-\tilde a\tilde b\widetilde P)
+(abP+\tilde a\tilde b\widetilde P)=0 .\label{e:super0}
\end{align}
The free action is
\begin{align}
S_{\rm fr}
&=\int A\widetilde A B\widetilde B(x\bar x)
=\int A\widetilde A(x\bar F)
=\int A(\psi_-\bar F-x\widetilde P\bar\psi_+)\nonumber\\
&=\int(F\bar F-\psi_-P\bar\psi_--\psi_+\widetilde P\bar\psi_+
-x\widetilde P P\bar x).
\label{e:freekin}
\end{align}
Each generator kills the integral by \eqref{e:off} and integration of total derivatives. For $\Psi=(\psi_+,\psi_-)^t,\ \bar\Psi=(-\bar\psi_-,-\bar\psi_+)$ the odd part is $\int\bar\Psi(\gamma_1\partial_1+\gamma_2\partial_2)\Psi$, where $\gamma_1,\gamma_2$ are the first two Pauli matrices. First impose a common nontrivial unitary phase and the inverse phase on barred variables, and cut to finitely many paired Fourier modes. The linear changes have zero supertrace. Thus for ${\rm ev}_V$ replacing $\dd U$ by $VU$ in the original order, \eqref{e:super0} gives
\begin{align*}
(d_C+V){\rm ev}_V(\alpha)&={\rm ev}_V(\dd\alpha),\\
d_C\langle{\rm ev}_V(\alpha)\rangle_{\rm fr}
&=\langle{\rm ev}_V(\dd\alpha)\rangle_{\rm fr}.
\end{align*}
The first equality holds on each field $U$ and $\dd U$, hence on products. The second uses integration by parts in the paired Gaussian. Explicitly, on a $j$-form take the untransformed functional to be
\[
Z_j(\alpha)=(-1)^{j(j-1)/2}\langle{\rm ev}_V(\alpha)\rangle_{\rm fr}.
\]
Then $d_C Z_j+(-1)^{j+1}Z_{j+1}\dd=0$, since the two signs have ratio $(-1)^j$ before the factor $(-1)^{j+1}$. Applying \eqref{e:orderedall} to $Z$ cancels the sign in $Z_j$. The ordered expectation is therefore $\langle{\rm ev}_V(E)\rangle_{\rm fr}$.

Let $\mathcal B$ convolve the physical fields with the centered spline of Fourier transform $W$ and sample at the lattice sites, omitting the auxiliary coordinates. Observe
\[
Y=\mathcal B U+\zeta,\qquad Y'=\mathcal B VU ,
\]
where $\zeta$ has the independent contact covariances $\kappa_e$ and does not enter $Y'$. In this subsection the prime denotes this formal variation only. The spline decay permits removing the mode cutoff in the moments, since each covariance contains at most two extra momentum factors. Let $\sharp$ indicate transposition in the ordered pairing, including reversal of Fourier momentum. Define
\begin{align*}
G&=\langle YY^t\rangle,\quad M=\langle Y'Y^t\rangle,\quad
M^\sharp=\langle Y(Y')^t\rangle,\quad N=\langle Y'(Y')^t\rangle,\\
T&=M G^{-1},\qquad R'=N-MG^{-1}M^\sharp .
\end{align*}
Then $Y'-TY$ pairs to zero with $Y$ and has covariance $R'$. Wick's formula gives the logarithm of the conditional source exponential at the frozen point $p$,
\begin{equation}\label{e:sourceexp}
V_p(Y,\eta)=\ip{TY}{\eta}+\tfrac12\ip{\eta}{R'\eta}.
\end{equation}
Both pairings are defined by retaining the order in the exponential of $Y'\eta$. A superscript $\sharp$ does not conjugate its scalar coefficients. On the additional ambient directions take $V_p=0$.

Write $T_{\rm ph}$ for the polynomial acting on the physical fields in $V$. In a neighborhood of zero momentum the zero alias in each pairing yields
\begin{align*}
M&=T_{\rm ph}G+D_1,\quad M^\sharp=G T_{\rm ph}^\sharp+D_2,\quad
N=T_{\rm ph}G T_{\rm ph}^\sharp+D_3,\\
T&=T_{\rm ph}+D_1 K,\quad
R'=D_3-D_1 T_{\rm ph}^\sharp-T_{\rm ph}D_2-D_1 K D_2 .
\end{align*}
Here $K=G^{-1}$ on the physical fields. All $D_i$ are regular. The auxiliary covariance is constant and the nonzero aliases converge normally with their momentum factors. Consequently both kernels of \eqref{e:sourceexp} decay exponentially, including after a fixed number of derivatives of the tangent frame. The first kernel kills constant scalar inputs because its physical scalar columns contain derivatives and $K_0(0)=0$. No corresponding exact lattice Leibniz rule is assumed for translations.

\subsection{Which source terms cancel}\label{s:source-cancel}
At a frozen point use $Y,Y'$ for the fine observation and its variation, $Z=BY+\nu,\ Z'=BY'$ for the coarse ones. In the fine variation include the parameter rescaling of \eqref{e:CE}. The weights of $x,\psi_+,\psi_-,F$ are $0,1/2,1/2,1$. Every supercharge in \eqref{e:off} increases the weight of the varied component by $1/2$, each translation by $1$. Since $\widehat q_L W=W(L\,\cdot)$, the computation of \eqref{e:freeblock} applies to the three ordered covariances $G,M,N$. More explicitly, a pairing of weights $d_1,d_2$ is homogeneous of degree $d_1+d_2-2$ in momentum. Its rescaling factor is
\[
L^{-2} L^{d_1+d_2} L^{2-d_1-d_2}=1 .
\]
Only $G$ receives contact noise. Write $B^\sharp$ with the ordered convention of \eqref{e:sourceexp} and let
\[
\Gamma=(K+B^\sharp S^{-1}B)^{-1},\qquad H=\Gamma B^\sharp S^{-1}.
\]
First work off zero momentum. The variables $\xi=Y-HZ$ and $\zeta'=Y'-T_fY$ pair to zero with $Z$ and with one another. Their covariances are $\Gamma,R'_f$. Thus $Z'=BT_f HZ+BT_f\xi+B\zeta'$ yields
\begin{equation}\label{e:threecond}
\begin{aligned}
T_c&=BT_f H,& J&=\langle\xi(Z')^t\rangle=\Gamma T_f^\sharp B^\sharp,\\
R'_c&= B R'_f B^\sharp+B T_f\Gamma T_f^\sharp B^\sharp .
\end{aligned}
\end{equation}
Each block matrix in these identities is regular, by Lemma~\ref{l:conditioned} and the explicit cancellation in \eqref{e:sourceexp}. They therefore extend to zero momentum. This proves the equalities on the full lattice without an inverse for the massless constant mode.

At finitely many sites set $L_\eta=\ip{BT_f\xi}{\eta}$. For $E_0=V_{p,f}(Y,B^\sharp\eta)-V_{p,c}(Z,\eta)$ the conditional expectation gives
\begin{align}
E_0&=L_\eta-\tfrac12\mathbb E_\Gamma L_\eta^2,\nonumber\\
\mathbb E_\Gamma\ee^{E_0}
&=\ee^{-\mathbb E_\Gamma L_\eta^2/2}
\sum_{j\ge0}\frac{(2j-1)!!}{(2j)!}
(\mathbb E_\Gamma L_\eta^2)^j=1 .\label{e:newzero}
\end{align}
All expressions are taken in the finite parameter quotient. $L_\eta$ has even total parity. In the Wick sum each pairing has the indicated sign because the order of external variables is included. Given a finite site set $A$, keep the new sources on $A$, put all other new sources equal to zero and apply
\begin{equation}\label{e:sitect}
[A]=\prod_{i\in A}(\id-e_i),\qquad
e_i:\eta_i\mapsto0,\qquad
[A]\mathbb E_\Gamma\ee^{E_0}=0\quad (A\ne\varnothing).
\end{equation}
This projects once per position, including all powers there. Keep old sources in independent variables until after this projection.

In the presence of an input $f$ the shift $J\eta$ remains. For the ordinary arguments, restricted to the coordinates read by $f$, its meaning is
\begin{equation}\label{e:weakshift}
\int f(x)
\left[\exp\!\big((J\eta)_{\rm b}\cdot\nabla_m\big)
p_{\Gamma_T}(x-m)\right]_{m=(HZ)_T}\dd x ,
\end{equation}
with direct substitution of the shifted odd means. To verify the formula multiply by a linear generating exponential and complete the square in the ordinary variables. Each coefficient is a polynomial times the same Gaussian density. Fourier uniqueness identifies these finite measures and hence their integrals against bounded measurable $f$. In particular no translation of the argument of a measurable function by a formal vector is required.

\subsection{Comparison on the variables actually integrated}
We now specify the reference in the curved problem. In \eqref{e:sourceexp} root a linear term at its source and divide a quadratic term equally between its two source positions. Write a scalar input in row $i$ by differences $(z_k-z_i)/u$ before truncation. Use the tangent frame at $\pi(z_i)$, cut off smoothly before leaving the fixed tube, and truncate the spatial kernels smoothly at a fixed multiple of $m_{\rm cut}$. The resulting sum $V_*$ is independent of the unitary frames since \eqref{e:off} and the pairings are equivariant. Write
\begin{equation}\label{e:curvedV}
\mathcal Z_*=\ee^{V_*}\mathcal Z,\qquad
E_*=V_*(z,\Psi;B_u^\sharp\eta,\gamma_L)
-V_*(y,\psi;\eta,\gamma),
\end{equation}
where $\gamma$ denotes all six parameters and $B_u$ is $d_u B_{\rm b}$ on scalar fields and $B_{\rm f}$ on the paired odd fields. This is the exponent that remains on extracting the coarse reference in the unmodified pushforward.

Make the following support convention. For an enlarged set $S$, use $s_{i,S}$ given by the formula for $s_i$ with only edges wholly inside $S$. Put
\begin{equation}\label{e:protect}
\chi_S=\prod_{i\in S}\vartheta_0(s_{i,S}^2/R^2),\quad
0\le\vartheta_0\le1,\quad \vartheta_0|_{[0,4]}=1,\quad
\vartheta_0|_{[9,\infty)}=0 .
\end{equation}
Take $\vartheta_0$ smooth and nonincreasing. Then $S'\subset S$ implies $\chi_S\le\chi_{S'}$ since $s_{i,S'}\le s_{i,S}$ on $S'$. For connected $S$ of diameter $O(Q)$ and $\chi_S\ne0$, a simple path in $S$ has at most $C Q^2$ steps, so
\[
\max_{i\in S}|y_i-\iota(\pi y_o)|\le C u Q^2 R
\quad(o\in S).
\]
In the following comparison fix $p=\iota(\pi y_o)$ at the configuration under study. Take all admissible radii on a common scale interval. Use the graph of possible readings, including the supports of covariance entries, whether or not the actual value happens to vanish. Reserve $Q/(100(d_*+1))$ for one such step, where $d_*$ bounds the number of new positions. A connected component of new positions then fits in one protected box. Disconnected components of the reference expectation factor, since the ordinary and odd covariances have zero cross blocks.

\begin{lemma}\label{l:sources}
In a component with no original activity, omitted site, displacement, long path or other selected factor, and with $A\ne\varnothing$,
\begin{equation}\label{e:purenew}
\norm{[A]\partial^\alpha\mathbb E_{*,y}\ee^{E_*}}_w\le C_L u R^k .
\end{equation}
The expectation is the normalized whole-space conditional integral with \eqref{e:finiteG} and \eqref{e:oddshift}. With one ordinary input $f$ in the central box, replacing the integral by the frozen one in \eqref{e:weakshift}, retaining the old-source substitution, has error at most $C_L u R^k\norm{f}_w$ in the same norm. Both assertions concern the protected region and its closure.
\end{lemma}

\begin{proof}
On the positions $T$ read, $\dim T\le C Q^k$. Write $Y^p=(y-p)/u$, extended by zero beyond a buffer of width $c_Lq^3$ for the frozen calculation. The actual and frozen means in coordinates $(z-p)/u$ are
\begin{align*}
m_1&=H Y^p+H(y'-y)/u+(B^*-H)n(y')/u,\\
m_0&=\big(H_L(\id-Q_p)+B^*Q_p\big)Y^p .
\end{align*}
Here $Q_p$ is normal projection at $p$ and $B=B_{\rm b}$. Taylor expansion at $p$ gives $n(y'_j)=Q_p(y'_j-p)+O(|y'_j-p|^2)$. The error after division by $u$ is $O_*(u)$. The difference $y'-y$ contributes $O(1/(u M_u))$. The covariance and both odd means are compared by \eqref{e:localfreeze}. Denote by $\Delta$ the actual value minus the frozen one, by $C$ the restricted ordinary covariance, and by $h_f,\bar h_f$ the two odd mean matrices. We obtain
\begin{equation}\label{e:TV-data}
\norm{\partial^\alpha\Delta m}+\norm{\partial^\alpha\Delta C}
+\norm{\partial^\alpha\Delta(h_f,\bar h_f,\Gamma_{\rm f})}
\le C_LuR^k,\qquad g\id\le C_0,C_1\le G\id .
\end{equation}
The differentiated bound follows by using $\mathcal D y_j=O(u)$ and $\dot y'_j=O(q/M_u)$ in the protected region. The comparison uses the same fixed $p$ on a neighborhood for taking derivatives. If $p$ moves with the base point, subtract the two Taylor expansions in its parallel frame. The linear terms from the change of $p$ cancel in the difference, since $n(p)=0$ and $Dn(p)=Q_p$.

Use a common variable $z^0$ for the two densities, $v=(\Phi_s(z^0)-p)/u$. Interpolate the data in \eqref{e:TV-data} linearly, for instance $C_\theta=C_0+\theta\Delta C$. Write $x=v-m_\theta$, $B_\theta=C_\theta^{-1}$, $p_\theta$ for the Gaussian density in $v$, and $J_s$ for the Jacobian from $z^0$ to $v$. Then
\begin{align}
\partial_\theta p_\theta&=p_\theta
\left(-\tfrac12\tr(B_\theta\Delta C)
+\tfrac12\ip{x}{B_\theta\Delta C B_\theta x}
+\ip{\Delta m}{B_\theta x}\right),\label{e:density-interp}\\
\int(1+\norm{v})^l
\big|\partial^\alpha\partial_\theta^i(p_\theta J_s)\big|\dd z^0
&\le C_{\alpha,l,L}u^i R^k\qquad (i=0,1).
\label{e:TV-dens}
\end{align}
Indeed the parenthesis in \eqref{e:density-interp} and its derivatives contain a difference from \eqref{e:TV-data}. The velocity of $v$ has norm at most $C q(\norm{v}+\sqrt{\dim T})$, since the ambient velocity vanishes at $p$ and is $Cq$-Lipschitz. Now use \eqref{e:score}, $\partial B_\theta=-B_\theta(\partial C_\theta)B_\theta$, and the moment estimate in Lemma~\ref{l:margin}. These estimates do not require a dimension-independent bound on a quotient of Gaussian densities.

Interpolate also the finite source kernels before restoring their tails. Denote the result after odd expectation by $a_\theta(v;z^0)$, leaving $f(z^0)$ in its original variables. The source coefficients differ by $O_*(u)(1+\norm{v})^k$. In fact a smooth projected coefficient changes by $A(p+uv_i)-A(p)=u\int_0^1 DA(p+tuv_i)v_i\,\dd t$, and each scalar argument of a linear source is a difference. The odd mean row sums are at most $1/2$ throughout the interpolation by convexity. The same holds for the covariance norm bound $w_0^2$. By \eqref{e:minor} one therefore obtains, for $i=0,1$,
\[
\norm{\partial^\alpha\partial_\theta^i a_\theta(v;z^0)}_w
\le C_L u^i R^k(1+\norm{v})^k\norm{f(z^0)}_w .
\]
Sum the input monomials at a single $z^0$ before taking its supremum. Combining this estimate with \eqref{e:TV-dens} in the integral of $\partial_\theta(p_\theta J_s a_\theta)$ over $0\le\theta\le1$ gives the asserted error. Restoring the full frozen kernels requires at least one tail of length $c_L q^3$. Its total contribution, with derivatives, is bounded by $C_L R^k(M_u/u)^{k'}\ee^{-c'_L q^3}\norm{f}_w$, using fixed moments for each newly read variable.

For $f=1$, \eqref{e:sitect} kills the frozen contribution, giving \eqref{e:purenew}. With an old input, \eqref{e:weakshift} gives the frozen value. A new position more than $Q/3$ from the output center cannot connect to the projected central input through $d_*$ short steps if $L$ is large. Its detached component contributes \eqref{e:purenew}. In the frozen expression a leg connecting such a position to the input uses a row of $J$ crossing $cQ$, whose absolute tail is $O_L(\ee^{-c_L Q})$ by \eqref{e:threecond}. This handles the extension of the central formula to its full source sum.
\end{proof}

\subsection{Real changes of the output variables}\label{s:change}
We use two different operations on \eqref{e:off}. The linear space reflection has pullback $r\mapsto(-r_1,r_2)$ and
\[
\Psi\mapsto\gamma_2\Psi,\quad \bar\Psi\mapsto\bar\Psi\gamma_2,\quad
(F,\bar F)\mapsto-(F,\bar F).
\]
The second operation $\mathfrak j$ is antilinear, preserves the order of factors, and fixes the world sheet coordinates. It acts by the following table, where an arrow in both directions indicates that the same multiplier is used both ways,
\[
x\longleftrightarrow\bar x,\quad
F\overset{-1}{\longleftrightarrow}\bar F,\quad
\psi_+\overset{\ii}{\longleftrightarrow}\bar\psi_-,\qquad
\psi_-\overset{-\ii}{\longleftrightarrow}\bar\psi_+ .
\]
In particular $\mathfrak j^2=1$. Substitution on the columns of \eqref{e:off} gives
\begin{equation}\label{e:invol}
\begin{array}{c|cccc|cc}
& A&B&\widetilde A&\widetilde B&P&\widetilde P\\\hline
{\rm refl}&-\ii\widetilde A&-\ii\widetilde B&\ii A&\ii B&-\widetilde P&-P\\
\mathfrak j&\ii\widetilde B&-\ii\widetilde A&-\ii B&\ii A&\widetilde P&P
\end{array}
\end{equation}
For instance $\mathfrak j A\mathfrak j(\psi_-) =\ii\widetilde P x$ and $\mathfrak j A\mathfrak j(F)=-\ii\widetilde P\psi_+$. Use the contragredient action on parameters. Both rows preserve \eqref{e:CE} and the quadratic action by integration by parts. Even the contact term is fixed, since $\mathfrak j(\bar\psi_-\psi_+)= -\psi_+\bar\psi_-=\bar\psi_-\psi_+$. The determinant of each exchange on odd fields for $\mathfrak j$ is one. The construction uses the unitary pairing on the tangent bundle.

Use also the rotations by $\varphi\in(\pi/2)\Z$, acting by pullback along the inverse rotation and by $\operatorname{diag}(\ee^{-\ii\varphi/2},\ee^{\ii\varphi/2})$ on $\Psi$, with the inverse on the right of $\bar\Psi$. The vector circle gives $\psi_\pm,F$ charges $1,2$, with opposite charges on barred fields. The block and noise kernels respect these actions by \eqref{e:blocks}, $\gamma_2\gamma_1\gamma_2=-\gamma_1$ and the spin action on $\gamma\cdot p$. Split each scalar square into its eight square-lattice images with weight $1/8$, use centered blocks and invariant cutoffs, and divide equally over ties when choosing a root. These choices make the expansion equivariant, with periods and twists transformed together. The two involutions commute up to the spin sign on odd fields. In particular the invariant real subspace has real scalar displacements. Reflection positivity of a functional will require a separate argument.

Let $H=H_0+H_+$ be an odd symbol of degree $-1$ where $H_0$ is a vector field $(V_b(Y),V_f(Y)\psi)$ and $H_+$ has positive parameter order. Use the ordered density coordinates of \eqref{e:ordered}. For left multiplication $\mu$, put
\begin{equation}\label{e:chainR}
\begin{aligned}
\mathcal C_H&=D\mu_H+\mu_HD,\quad
\varphi_V(Y,\psi)=(Y+V_b(Y),(1+V_f(Y))\psi),\\
R_h&=\exp(-\mathcal C_{H_+})\,\varphi_V^*\mathcal R,\qquad
R_{h,b_{\rm sc}}=\ee^{-U(b_{\rm sc})}R_h .
\end{aligned}
\end{equation}
Here $H,U$ are local sums linear in $h,b_{\rm sc}$, respectively. The even multiplier $U$ has degree zero. We first specify the estimates for the summands, then construct them in the next section.

\begin{lemma}\label{l:chain}
In the notation of Section~\ref{s:observe}, assume $V_b$ is real-valued on ordinary arguments,
vanishes row by row near the corresponding ball boundary and $\max(\norm{D_Y V_b}_\infty,\norm{V_f}_\infty)<1/2$, with row sum norms. Then
\begin{equation}\label{e:chain}
DR_h=R_hD,\qquad R_0=\mathcal R,\qquad
\left.\tfrac{\dd}{\dd\tau}\right|_0 R_{\tau h}
=-\mathcal C_H\mathcal R .
\end{equation}
Moreover $R_h$ preserves $(c,\tilde c)$ and $(c\tilde c)$, and its zero-parameter part preserves the integral. The assertion of commutation concerns $R_h$ before multiplication by $\ee^{-U}$.
\end{lemma}
\begin{proof}
The second-order part of $D$ has one field derivative and one multivector derivative. By \eqref{e:BVsign}, $\mathcal C_H=\mu_{DH}-\{H,\cdot\}$ with a first-order graded derivation in these variables alone. In particular where $d_C$ acts on the argument its two contributions cancel. Every term of $\mathcal C_{H_+}$ raises parameter order and preserves both ideals. Since
\[
D\mathcal C_H-\mathcal C_H D=D^2\mu_H-\mu_HD^2=0 ,
\]
its exponential, a finite sum on the quotient of order $q_{\rm bg}$, commutes with $D$.

Extend $V_b$ by evaluating on the nearest point in the product of balls. The fixed point equation $Y=Y'-V_b(Y)$ is contractive in the supremum of the site norms. If one site of a preimage were outside its ball that row would be unchanged. Thus the inverse maps the product into itself, and the odd inverse is the Neumann series. Use the pullback of multivector \emph{densities}, equivalently the pushforward by $\varphi_V^{-1}$. It multiplies by the Berezinian and acts by the inverse full differential on the legs, including its lower left block
\[
-(\id+V_f)^{-1}\big(D_Y V_f(\,\cdot\,)\psi\big)(\id+D_Y V_b)^{-1}.
\]
It commutes with $D$ by \eqref{e:Ddef}. On test forms the derivative of the inverse pullback at zero is $-\Lie_V=-(\dd\iota_V+\iota_V\dd)$. To take its transpose, put $(\iota_V^t A)(\alpha)=A(\iota_V\alpha)$. In the unconverted coefficient the contraction inserts $\sum_i V^i\eta_i$ on the left with sign $(-1)^p$, since this expression is odd. Each $V^i$ multiplies the density before evaluation. By \eqref{e:orderedall},
\[
(-1)^p\,\frac{\sigma(q,j+1,p+1)}{\sigma(q,j,p)}
=(-1)^p(-1)^{p+q}=(-1)^q .
\]
Thus before the conversion $\mu_{H_0}$ acts by $(-1)^q\iota_V^t$. Its anticommutator with $d_C$ vanishes, and the second sign $(-1)^q$ from \eqref{e:Ddef} leaves $(\Lie_V)^t$ in the anticommutator with the field part. The derivative is therefore $-\mathcal C_{H_0}$, giving $+\operatorname{div}(\rho V)$ on an ordinary scalar density $\rho$. Differentiating the two factors proves \eqref{e:chain}. At zero parameters the positive-order exponential is the identity. Pair with the constant one and apply the noise normalization.

\end{proof}

For the integral expansion apply $\varphi_V^*$ and all positive-order operations to the original kernel before completing any squares. In addition to \eqref{e:shiftnoise}, a cutoff at $i$ is replaced by
\[
\chi_i(\nu)+[\chi_i(\nu+W')-\chi_i(\nu)],
\qquad \chi_i(\nu)=\chi_0\big(u(A_u\nu)_i/\epsilon_0\big).
\]
The two summands are alternatives. Let $\widehat\eta$ be the ordered transpose of the full inverse differential applied to $\eta$. Replace every old leg as well as the legs of the fine reference. With \eqref{e:curvedV} the extra factor from that reference is
\[
\exp\big(V_*(z,\Psi;B_u^\sharp\widehat\eta,\gamma_L)
-V_*(z,\Psi;B_u^\sharp\eta,\gamma_L)\big).
\]
The number of differentiated source legs is bounded at the retained degree. Even dual variables of odd fields need no nilpotence assumption. The derivatives in $H_+$ act on the resulting smooth output factors. In particular they never act on a measurable input activity.

For the odd change set $\delta\psi=V_f\psi$, with $\psi$ here denoting the combined column. Denote its two parts by $\delta\psi,\delta\bar\psi$ in the following formula. Use
\begin{equation}\label{e:odd-noise-change}
\begin{aligned}
\zeta_f&=\psi-B_{\rm f}\Psi,\qquad
\bar\zeta_f=\bar\psi-\bar\Psi B_{\rm f}^*,\\
-(\bar\zeta_f+\delta\bar\psi)N_{\rm f}(\zeta_f+\delta\psi)
+\bar\zeta_f N_{\rm f}\zeta_f
&=-\delta\bar\psi N_{\rm f}\zeta_f-\bar\zeta_f N_{\rm f}\delta\psi
-\delta\bar\psi N_{\rm f}\delta\psi .
\end{aligned}
\end{equation}
Keep the original means in \eqref{e:oddshift}. Split the three terms by the endpoints of $N_{\rm f}$ and by each summand of the variation. If $X$ is one such term with $l=1,1,2$ varied factors respectively, the absolute row bounds and the bound $C_L$ on the two substitutions, including at exceptional sites, give
\[
\|\ee^X-1\|_{w_0,w}
\le \|X\|_{w_0,w}\exp(\|X\|_{w_0,w})
\le C_L R^k|h|^l .
\]
The fixed number of field derivatives preserves this estimate by the product rule. There are at most $C_L Q^k$ choices meeting a given ball. Thus the deformation adds local factors, and the bound $w_0+w/2\le w$ on every original leg remains valid independently of their number.

\subsection{Connected terms in the output}
For a nonempty finite set $S$ let $N_Q(S)$ be the least number of lattice balls of radius $Q$ covering $S$ with connected union, allowing adjacent balls to touch. Use the maximum coordinate distance. For two positive constants $a,b'$ set
\begin{equation}\label{e:acts}
\begin{aligned}
\norm{K_\alpha}_w&=\sup_{z_{S_\alpha}}\sum_{J,\rho}w^{|J|}
|K_{\alpha,J,\rho}(z_{S_\alpha})|,\\
\norm K_{a,b'}&=\sup_x\!\!\sum_{\alpha:\ d(x,S_\alpha)\le Q}
\exp\big(a N_Q(S_\alpha)+b'R^2|I_\alpha|\big)\norm{K_\alpha}_w .
\end{aligned}
\end{equation}
Here $J$ indexes ordered odd field monomials and $\rho$ indexes the source and parameter coefficients at the prescribed finite orders. We sum over $\alpha$ only after taking the separate supremum for each label. Keep the root $o_\alpha\in S_\alpha$ and, for a central square, the central index as part of the label. Combine only terms with identical indices. Different roots on the same support still exclude one another in a product. In particular the norm is on a presentation of the density. Countable coordinate families with finite norm form a Banach space, by completeness on each coordinate and Fatou's lemma.

Enlarge the output support of a fine label to $\bar S=\mathcal B_{Q/4}(b(S))$, where $b$ is the block index. The following two facts will be used in the counting,
\begin{equation}\label{e:shortcover}
\begin{aligned}
N_Q(\bar S)&\le C(1+N_Q(S)/L),\\
d(x,\bar S)\le Q&\ \Longrightarrow\
d(Lx,S)\le C L Q .
\end{aligned}
\end{equation}
Walk twice along a spanning tree of the centers of a minimal cover of $S$, using shortest lattice segments. Its length is at most $C Q N_Q(S)$. Shrink the walk by $L$, round the points at intervals $Q/4$, and use a ball of radius $Q$ about each. The extra distance to a site of $\bar S$ is at most $Q/L+Q/4+C$. This gives the first bound. The second follows from the definition of $b$. Both arguments hold on a quotient.

We now specify the sum defining $\Psi_{h,b_{\rm sc}}(K)$. Factor out the coarse reference \eqref{e:curvedV}, use \eqref{e:cores}, choose the radii and layers, shift the ordinary variables as in \eqref{e:S-split}, and use the normalized conditional expectations with finite range. Keep $\ee^{-\mathcal P}$ intact. For each exterior factor $F$ use the two choices $1,F-1$. At a fine square $\alpha$, put
\[
i_\alpha=\id_{\{r(\alpha)\in I\}},\quad
d_\alpha=\id_{\{(\{r(\alpha)\}\cup T_\alpha)\cap E^f\ne\varnothing\}},\quad
m_\alpha=i_\alpha+d_\alpha-i_\alpha d_\alpha .
\]
Its forced contribution to $\mathcal P$ in \eqref{e:S-split} is exactly
\begin{equation}\label{e:oneforce}
\tfrac12 m_\alpha\big((1-i_\alpha)\norm{V_\alpha a}^2-\norm{V_\alpha l}^2\big),
\qquad \id_{\{\alpha\in J_0\}}=m_\alpha .
\end{equation}
Only $m_\alpha=0$ permits an exterior choice at this square. In particular $i_\alpha=d_\alpha=1$ produces just $-\norm{V_\alpha l}^2/2$. At the coarse end,
\[
\prod_{i\in\mathcal C}(1-g_i^0)\prod_{j\notin\mathcal C}g_j^0
=
\left(\prod_{i\in\mathcal C}(1-g_i^0)\prod_{j\in D\setminus\mathcal C}g_j^0\right)
\prod_{k\notin D}g_k^0 .
\]
The last product and the output exponent $T_y$ give the common exterior factor of \eqref{e:density}. Thus the new omitted set is $D$.

Give each selected label a support containing all possible arguments for its value and all tests of incompatibility. Include the whole path of an inverse, the possible centers in a cutoff difference, the targets of derivatives, the group and layer tests, both readings of \eqref{e:oneforce}, and the buffers needed to evaluate means and covariances. Use a ball of radius $Q/4$ around each selected core. Attach a forced term to its causes and keep one layer weight for the group. By \eqref{e:fixedscales} and the choice of the constant in $Q$, each short reading and its buffer fit in a ball of radius $Q/100$, after reserving the fixed number of successive short readings. For a long matrix product retain the individual segments. For new sources label the set of positions, counting a repeated position only once as in \eqref{e:sitect}.

We make the choice of center explicit. Give the fine label a root $x\in S$, averaging equivariantly over ties. Before joining any labels choose the coarse root $j$ and one of the two adjacent radii $r$ with weight $L^2 q_{L,\{1,2\}}(x-Lj)p_r$, with the position law of \eqref{e:horizref} and the
radius probabilities from the switch in \eqref{e:finiteG}
as specified just before \eqref{e:Vl}. These weights
sum to one. Use
\[
S'=\begin{cases}
C_r(j),&\diam S\le Lr/4,\\
\mathcal B_{r/4}(b(S))\cup\{j\},&\diam S>Lr/4 .
\end{cases}
\]
Each choice contains the required readings, since $j$ is within fixed distance of $b(x)$. Both obey \eqref{e:shortcover} with a larger constant. Two choices for the same input always conflict. Use $r/4$ for the short labels above, with a common choice along any one path. For a cutoff difference involving the sum of two actual displacements use a single label containing both neighborhoods, of radius $3r$. Its exceptional estimate is paid only when this difference is selected. When one ordinary input has only new source labels contained in its output square, retain its chosen center. Make all other choices from the sets and roots, independently of vanishing coefficients.

Use the same rule for one summand of $H$ or $\mathcal U$ centered at $j$ with radius $r$. Assign the entire $C_r(j)$ to it, including its protection. Read a differentiated row starting on a leg in $C_{Q/8}(j)$ with its short buffer in this square. This is possible since $Q/8+Q/100<r$. In a term with one such summand and only new source labels supported in this square, keep $j,r$ as its index. In particular the linear terms from the Jacobian, the inverse differential and the noise exponent of one displacement have the same output index. A cutoff difference keeps its larger support. This convention permits addition of the linear terms at one index before taking a norm.

Join intersecting supports and take the union within each connected component. Several facts give exact factorization of the terms left inside the expectation. The two conditional covariances have zero blocks across components. The exponent in the new sources has no quadratic term straddling two components. The mixed derivatives have already joined the factors they hit. Finally the operators on disjoint components commute as even operators, and two lists of lengths $m,n$ give the factor
\[
\binom{m+n}m\frac1{(m+n)!}=\frac1{m!\,n!}.
\]
Conversely, disjoint components can be united without changing the local decisions, since a change of decision would require an intersection in one of the specified tests. This argument leaves the exterior factors outside the expectation, with no independence assertion about those factors.

For a component $S$ with $D=\varnothing$, replace its auxiliary internal protections by one and their positive derivatives by zero, and use just $\chi_S$ of \eqref{e:protect} at the end. Indeed, if $S_i(y)\ge2R$ for some $i\in S$, the exterior product contains $G_i=0$, which no disjoint component can remove. Otherwise each internal protection equals one, including $\chi_S$, because $s_{i,S}\le S_i(y)$. For $D\ne\varnothing$ retain the internal protections and all factors at $D\setminus\mathcal C$. Also multiply by
\begin{equation}\label{e:omitprotect}
\chi_{S,D}=\prod_{i\in S\setminus D}\vartheta_0(s_{i,S}^2/R^2)
\qquad(D\ne\varnothing).
\end{equation}
The replacement at $D=\varnothing$ also respects each distribution of the allowed terminal derivatives. Write $\Delta K$ for the difference of the new and old representatives. For any such assignment,
\[
(\partial_*\Delta K)\prod_{i\in S}\partial_i G_i=0 .
\]
Indeed if all $S_i<2R$, the difference vanishes in a neighborhood. Otherwise the cutoff at a site with $S_i\ge2R$ and its derivatives all vanish there, including at equality. This remains true if differentiating that cutoff places the site among the new omissions.

For $i\in S\setminus D$ the same exterior factor $G_i$ justifies this insertion. Include all neighbors of a tested site in the support before forming components. Thus on the sites needed in a buffer we either have a marked site of the component or $S_i\le3R$. The estimates of Lemma~\ref{l:boundary} hold with this bound in place of $2R$ at the unmarked sites since saturation starts above $9$ and the factor $9$ was allowed in the tails. Outside the buffer the bounded ball suffices. Differentiating \eqref{e:omitprotect} costs at most a fixed polynomial in $|S|,q$ by \eqref{e:selectder}. The resulting sum over one connected component, with the above convention for $D$, defines an activity of $\Psi_{h,b_{\rm sc}}(K)$. Thus, subject to the convergence proved below,
\begin{equation}\label{e:step-psi}
R_{h,b_{\rm sc}}\mathcal Z_*(K)=c_{u,\Lambda}\,
\mathcal Z_*(\Psi_{h,b_{\rm sc}}(K)).
\end{equation}
For clarity let $d_c=d_{\rm a}|\Lambda|$, $d_f=L^2d_c$. For $e={\rm b},{\rm f}$, let $T_e^0$ be $\id-A_e/b_0$ on the lift with the projections frozen at one point and the truncations retained. Take one elementary block $\mathcal C$ in the fine lattice and put
\[
t_e=\sum_{i\in\mathcal C}\tr\left((\log b_0)\id-
\sum_p w_p\sum_{1\le j<p}(T_e^0)^j/j\right)_{ii}.
\]
These two numbers are independent of the point by orthogonal and unitary conjugation. With Lebesgue measure in $z$, equations \eqref{e:truncnoise}, \eqref{e:change-precision} and \eqref{e:lng-log} give
\begin{equation}\label{e:blockscalar}
c_{u,\Lambda}
=\frac{(2\pi u^2)^{d_f/2}}{(u d_u)^{d_c}Z_u^{|\Lambda|}}\,
\frac{\det_{\R} A_u}{\det N_{\rm f}}\,
\exp\!\left(|\Lambda|(-t_{\rm b}/2+t_{\rm f})\right).
\end{equation}
Indeed $z=u(Z_*+\xi)$ contributes $u^{d_f}$. Each fine Gaussian supplies the inverse square root of its determinant and each paired odd integral the determinant itself. We have extracted just the constant short traces of these two factors. The two noise determinants in \eqref{e:blockscalar} are on the full twisted quotient. Hence this scalar is independent of $K,h,b_{\rm sc}$. The replacement of protections is an equality of full densities. Differentiate a component on its chosen representative, including its final protection.

We spell out how to use Proposition~\ref{p:oneD} on this representative. Retain all arguments in $S$, including the full $q_0$-buffers of the boundary tests, with one further layer for differences. Fill the complement in one period with $d_u p$ for any point $p$ of the embedded target and extend by transport. The added values have $n(y')=0$. Thus $\|v_o\|_\infty\le CR$, even at the outer edge of the buffer, by the one-site term of \eqref{e:omitprotect} or \eqref{e:protect}. Edges crossing the filling may be long in target distance. At the exterior positions where \eqref{e:outerS} is used, or at a boundary of $D,E$, their total cost per position with exponent $c$ is at most
\[
C(M_u/u)^2\sum_{l\ge q_0}(1+l)^3\ee^{-cl}
\le C_c\exp(2\lambda_0^2+2\lambda_0-cq_0/2)=o(1).
\]
The sum over the latter boundaries costs $o(|D|)$, as in Lemma~\ref{l:boundary}. We use the second line of \eqref{e:normal-size} only on the required exterior rows. Every entry of $\Gamma_T$ in Lemma~\ref{l:margin} is unchanged by the filling, by \eqref{e:finiteG} and the support convention, as are the rows of \eqref{e:DS}. Use the positive lower bound on the full filled lattice and then minimize as in \eqref{e:schur-marginal}. This proves the estimate for each component separately, also when the original exterior factors vanish.

\subsection{Summability with a fixed observation}
Write $\mathfrak x=(K,h,b_{\rm sc})$ and $X=\norm{K}_{a_0,b'_0}+|h|+|b_{\rm sc}|$. The norm on $h$ may include the first scaled derivative. Fix $j_0$ and $0<\alpha<1$. Use summands of $H,U$ centered at lattice sites with support in the $Q$-ball, source positions in its inner $Q/8$-ball and protection \eqref{e:protect}. Require bounds $O_*(|h|),O_*(|b_{\rm sc}|)$ for the local coefficients and the fixed number of derivatives used here, also when the protection is removed on its closed support. In each real row the bounds of Section~\ref{s:observe} follow by summing over $O(Q^2)$ centers. Take
\begin{equation}\label{e:weights-act}
0<a_0<a_1,\quad (a_1+4)C/L<a_0,\qquad
2C_*L^{-2}<b'_0<b'_1<b_*\rho/4 .
\end{equation}
The constants $C,C_*,b_*,\rho$ are those of \eqref{e:shortcover}, \eqref{e:oneD} and \eqref{e:interface}. In inequalities for a scale derivative fix the weights and covering radius on a small interval and retain the strict inequalities.

\begin{proposition}\label{p:sums}
For $X\le u^\alpha$ the sum in \eqref{e:step-psi} converges absolutely after integration. With $\norm{\cdot}_{\rm out}=\norm{\cdot}_{a_1,b'_1}$, $\mathcal D=1$ or the scale derivative at fixed input in the coordinates \eqref{e:moving}, and $P=C_L R^k$, one has
\begin{equation}\label{e:nonlin}
\begin{aligned}
\norm{\mathcal D\Psi(0)}_{\rm out}&\le Pu,\\
\norm{\mathcal D D_{\mathfrak x}^j\Psi(\mathfrak x)}_{\rm out}
&\le P\qquad(1\le j\le j_0),\\
\norm{\mathcal D(\Psi(\mathfrak x)-\Psi(0)-D\Psi(0)\mathfrak x)}_{\rm out}
&\le PX^2 .
\end{aligned}
\end{equation}
These estimates include the fixed orders of terminal field derivatives. A nonempty output omission gives a further factor $C\ee^{-cR^2}$, with adjusted constants. The estimates are uniform in the compatible periodic volumes.
\end{proposition}

\begin{proof}
\step{Integration on a component}
For a component let $T_0$ be the set of actual integration coordinates and enlarge it to $T$ for the quadratic estimates. In the extension just described,
\[
\mathbb E_{\Gamma_{T_0}} f(\xi_{T_0})
=\mathbb E_{\Gamma_T} f(\xi_{T_0}),\qquad
\sum_{\alpha\in J_0\cup J(\xi)}\|V_\alpha Q_{\rm n}\xi\|^2
\le\sum_{\alpha\in J_0\cup\mathcal S}\|V_\alpha Q_{\rm n}\xi\|^2 .
\]
Only the marginal on $T_0$ is needed for the first equality. We make the enlargement separately after factorization, even if the auxiliary sets of two components overlap. In the second inequality $J_0\cap\mathcal S=\varnothing$ by \eqref{e:oneforce}. Each row in the bound is used once. Thus the form \eqref{e:DS} can be chosen before the integral, without a sum over the possible values of $J(\xi)$.

Write $S'_\gamma$ for the enlarged support of a label, $n_\gamma\ge N_Q(S'_\gamma)$ for the covering bound in \eqref{e:shortcover} or \eqref{e:pathsum}, and $\mathcal N=\sum_\gamma n_\gamma$. Use a fixed bound for a short label. The number of real coordinates read is at most $C_LQ^2\mathcal N$, by counting the fine preimages of the cover. Let $D_{\rm path}$ denote the diagonal form from the long paths and let $F$ contain all other positive quadratic costs after \eqref{e:oneD}, including the selected linear terms, \eqref{e:exp-normal}, \eqref{e:rowtails}, \eqref{e:shiftcost} and \eqref{e:oddexp}.
Choose all $\epsilon'$ small, then $u$ small. By \eqref{e:pathsum} and the endpoint counts, on the enlarged set $T$ we may use \eqref{e:marginal} once, with
\[
\begin{aligned}
D_{\rm tot}&=D_{\mathcal S}+D_{\rm path},\qquad 0\le D_{\rm path},F\le c_L\id ,\\
\widehat A_{\rm b}-i_T D_{\rm tot} i_T^*&\ge(6c_L-c_L)\id\ge4c_L\id .
\end{aligned}
\]
The rank bound in \eqref{e:oneD} and the row counts cost at most a fixed factor per selected short label or path, and $\exp(C_L Q^k(|I|+|D|))$ on the exceptional sets. The same exceptional factor covers \eqref{e:odd-total}.

Include $\ee^{b'_0R^2|I_\gamma|}$ in the cost of each input. Since their omitted sets are disjoint, the remaining exponent satisfies, by \eqref{e:radii} and \eqref{e:weights-act},
\begin{align}
&-b_*E_D+(C_*L^{-2}-b'_0)R^2|I|+b'_1R^2|D|+C_LQ^k(|I|+|D|)\nonumber\\
&\quad\le-\tfrac12 b_*\beta R^2\sum_{x\in\mathcal C}w_{l_x}
-4cR^2(|I|+|D|) .\label{e:omission}
\end{align}
Indeed $Q^k=o(R^2)$. This leaves room for $\exp(Cq^2)$ from a fixed number of differentiated exceptional rows. Use \eqref{e:radii} before bounding the core-label sum. Each group's normalization is used once.

\step{Position sums}
For this count only, record a group by the individual triples $(x,l_x,k)$, repeating its layer $k$ at every core in the group. Keep also the local support radius $r_x\asymp Q$ chosen at $x$, distinct from the threshold $\delta R$. The triples recover the group by the connected components of the enlarged balls in \eqref{e:D0}, hence recover $D,E$. This is an injection. No order of the cores is recorded. The balls of radii $r_x/4$ attached to these cores intersect along every edge of the group graph, since $l_x=O(1+\lambda_0^2)=o(Q)$ and $N'$ is fixed. The same balls contain all the group tests in their union. A forced square in \eqref{e:oneforce} is determined by the triples and the incoming omissions. It gives no further choice. Thus the intersection graph stays connected when the group is replaced by its triples. We may drop the agreement of the repeated values of $k$ in an upper bound after \eqref{e:omission}. Indeed, for the constant covering bound $n_0$ of one such ball,
\[
\begin{aligned}
&\sup_z\sum_{r_x}\sum_{x:\,d(z,x)\le Q+r_x/4}\sum_{l\ge l_0}\sum_{k=0}^N
\exp\!\left((a_1+4)n_0-\tfrac12 b_*\beta R^2w_l\right)\\
&\hspace{18mm}\le C_L Q^2(N+1)\exp(-c'R^2)\le P u
\end{aligned}
\]
by \eqref{e:radii}. Only the positive bound has been split. The normalized layer weight and the integral in the exact expansion are still evaluated once for the whole group.

The preceding bounds have the following form after paying the output omission weight and before paying the covering weight,
\begin{equation}\label{e:weight-pre}
P(1+\mathcal N)^k\ee^{-cR^2(|I|+|D|)}
\prod_{\gamma} v_\gamma .
\end{equation}
Here and below $P$ can increase by a fixed power of $R$. Use three classes of labels. Their nonnegative bounds $v_\gamma$ satisfy
\begin{equation}\label{e:threeE}
\sup_x\sum_{\gamma\in i:\ d(x,S'_\gamma)\le Q}
\ee^{(a_1+4)n_\gamma}v_\gamma
\le E_i,\qquad (E_1,E_2,E_3)=(Pu,PX,P).
\end{equation}
\begin{enumerate}
\item
The first class comprises all terms present without inputs, multipliers or sources. There are at most $C_L Q^k$ short choices meeting a given ball. The normal remainder has the factor $u$ in \eqref{e:exp-normal}, and the linear error after \eqref{e:score} has the same factor. The nontrivial cutoff and core terms cost $O_*(\ee^{-cR^2})$ by \eqref{e:rowtails} and \eqref{e:omission}. The terms of $\mathcal E,U_s$ in \eqref{e:S-split} are smaller than any power of $u$. Apply \eqref{e:pathsum} with $v=1/2$ to the long contributions. For a short trace or a short odd row in a protected region use the frozen comparison, subtracting its constant trace or coarse row. The difference is $O_*(u)$ by the telescoping power identity in \eqref{e:localfreeze}. The unexpanded exceptional terms were included in \eqref{e:omission}. These estimates give $E_1$.

\item
The second class contains undifferentiated inputs, multipliers and displacement factors. For input locations the last ball in \eqref{e:shortcover} is covered by $C L^2$ fine balls. The exponential there is bounded by $\exp(C(a_1+4)+a_0 N_Q(S))$, so the sum is at most $C_L\norm K_{a_0,b'_0}$. A multiplier at one root costs at most $P|b_{\rm sc}|$ by $|\ee^z-1|\le |z|\ee^{|z|}$ in the coefficient algebra. For the displacements use \eqref{e:shiftcost}. A path of $r\ge1$ steps in the inverse or the Berezinian reads at most $Cr$ balls. After including the covering weight the sum from a specified ball is bounded by
\[
P\sum_{r\ge1}(1+r)^k(P|h|)^r
\le P^2|h|\sum_{j\ge0}(2+j)^k2^{-j}.
\]
Increase $P$ to obtain $E_2$.
\item
The third class consists of at most $d_0$ marked labels, where $d_0$ depends only on the fixed orders. They comprise new source positions, positive-order operations and terms on which a direction derivative removes a small factor. For $i$ prescribed steps of a path replace $(P|h|)^r$ by $P^i(Pu^\alpha)^{r-i}$ and increase $k$ by $i$. If an operation acts on another label, its possible targets number at most $C_L Q^k(1+\mathcal N)$. Use \eqref{e:score} and \eqref{e:marginal} for the mixed moments, \eqref{e:minor} for the specified odd legs. The derivatives of the selection weights are bounded in absolute value before the local sum. These give $E_3$ and the fixed polynomial in \eqref{e:weight-pre}. A scale derivative retains the original small factor at an unmarked location.
\end{enumerate}

\step{The counting argument}
Delete empty classes. For $\gamma$ of type $i$ put $v'_\gamma=v_\gamma/(6E_i)$, $w_\gamma=v'_\gamma\exp((a_1+2)n_\gamma)$. Write $\lambda\sim\gamma$ when the enlarged supports intersect. Every connected family touching the observed ball has a rooted spanning tree with root touching it. An upper bound for the sum of all descendants to depth $r$ is given by
\[
T_0(\gamma)=w_\gamma,\qquad
T_{r+1}(\gamma)=w_\gamma\exp\left(\sum_{\lambda\sim\gamma}T_r(\lambda)\right).
\]
Indeed in the expansion at a vertex with $j$ distinct children, their permutations cancel $j!$. An elementary factor is chosen at most once after writing it as $1+(F-1)$. The exponential may also count repeated labels and extra edges can be forgotten. Ordered operations on the fixed marked labels cost at most $d_0!$. Since $S'_\gamma$ has a cover with at most $n_\gamma$ balls, \eqref{e:threeE} gives
\[
\sum_{\lambda\sim\gamma} w_\lambda\ee^{n_\lambda}
\le n_\gamma\sum_{i:E_i>0}\frac{E_i}{6E_i}
\le n_\gamma/2,\qquad
T_r(\gamma)\le w_\gamma\ee^{n_\gamma}.
\]
The last inequality follows by induction, and the sum over roots is at most $1/2$. For a connected family $N_Q(\bigcup S'_\gamma)\le\mathcal N$. Use $(1+\mathcal N)^k\le C_k\ee^{\mathcal N}$ and retain the other exponential for a tail. Restoring the factors $6E_i$, with $6Pu^\alpha<1$, the sum in the output norm over families having at least $j_1,j_2$ labels of types $1,2$, $\mathcal N\ge m$, and $|I|+|D|\ge k_0$, is bounded by
\begin{equation}\label{e:tree-output}
C P(6P)^{d_0}(6Pu)^{j_1}(6PX)^{j_2}
\ee^{-m-cR^2 k_0}.
\end{equation}
This bound also proves the absolute integrability needed for \eqref{e:step-psi}. On a fixed finite lattice the sum over disjoint products is at most the exponential of the sum for a single component over all roots. Only this last statement uses a volume factor.

At the origin any nonempty component either admits $j_1=1$ or $k_0=1$, or contains only new sources. In the last case apply Lemma~\ref{l:sources} before taking the finite position sum. For variations take one further derivative and use \eqref{e:tree-output} uniformly for the tail. At bounded $\mathcal N$ the strong density derivatives follow from \eqref{e:score} and \eqref{e:TV-dens}. On a fixed lattice the continuous cutoff weights and the bounded coordinate integrals thus give the derivative of the full sum. The bounds for a fixed observed ball pass to the infinite lattice by the same tail. Finally use
\[
\Psi(\mathfrak x)-\Psi(0)-D\Psi(0)\mathfrak x
=\int_0^1(1-v)D^2\Psi(v\mathfrak x)[\mathfrak x,\mathfrak x]\,\dd v .
\]
This proves \eqref{e:nonlin} with a possibly larger $P$.
\end{proof}

For later use let $E_s$ be a linear map from a fixed finite-dimensional space to allowed directions. For a differentiable background $\mathfrak x(s)$ with $\|E_s\|+\|\dot E_s\|+\|\dot{\mathfrak x}\|\le P$, define
\[
\mathcal B_s o=[\epsilon]\Psi_s(\mathfrak x+\epsilon E_s o)
=D\Psi_s(\mathfrak x)[E_s o],\qquad\epsilon^2=0 .
\]
Use two allowed variations in \eqref{e:nonlin}, one of them the indicated column. If they hit the same label, count the loss of its small coefficient once. The summable bound \eqref{e:tree-output} gives
\begin{equation}\label{e:markedres}
\begin{aligned}
\frac{\dd}{\dd s}(\mathcal B_s o)-\mathcal B_s\dot o
&=(\partial_s D\Psi_s)[E_s o]+D^2\Psi_s[\dot{\mathfrak x},E_s o]
+D\Psi_s[\dot E_s o],\\
\|\mathcal B_s o\|+\left\|\tfrac{\dd}{\dd s}(\mathcal B_s o)
-\mathcal B_s\dot o\right\|&\le C R^{k'} |o| .
\end{aligned}
\end{equation}
At a zero of $o$ the derivative is still $\mathcal B_s\dot o$. This estimate applies to the coefficient of the specified variation. An unmarked contribution to $\Psi_s(0)$ still requires the separate bound in \eqref{e:nonlin}.

\section{Extraction from the conditional integrals}\label{s:extract}
\subsection{The scalar constant mode}
We next analyze the linearization on a whole square of bounded measurable inputs. Two variance identities will allow the use of ordinary Gaussian integrals. Write $\vartheta$ for the centered spline of transform $W$ in \eqref{e:blocks}, and $\vartheta_i(x)=\vartheta(x-i)$. On the tangent scalar block put
\begin{equation}\label{e:logG}
g_0=\frac1{2\pi},\qquad
h_c(x)=c-g_0\log|x|,\qquad
G^0_{ij}=\kappa_0\delta_{ij}+\ip{\vartheta_i}{h_c*\vartheta_j},\qquad
\mathbf J_{ij}=1 .
\end{equation}
The translation-invariant matrix $G^0$ represents the singular symbol $G_0$ with this choice of constant. In distributions $K_0G^0=\id$. Indeed $-(\partial_1^2+\partial_2^2)h_c=\delta_0$ and $K_0(p)$ is $|p|^2$ times an analytic function near zero. The term supported at the origin from changing $c$ is killed by $K_0$. Away from zero use the absolutely convergent alias sum.

For $b=L^m$ in the next formulas the exponent $m$ denotes a number of steps. Write $B=B_{b,0}$, $S=S_{b,0}$, $\sigma_b=g_0\log b$. Refinement of $\vartheta$ and $h_c(bx)=h_c(x)-\sigma_b$ give
\begin{equation}\label{e:logscale}
\begin{aligned}
BG^0B^*+S&=G^0-\sigma_b\mathbf J ,\\
G^0B^*&=H_b(G^0-\sigma_b\mathbf J),\\
\Gamma_b&=G^0-H_bG^0H_b^*+\sigma_b\mathbf J.
\end{aligned}
\end{equation}
For the last two equalities let $A=K_0+B^*S^{-1}B$. Then
\begin{align*}
AG^0B^*&=B^*S^{-1}(S+BG^0B^*)=AH_b(G^0-\sigma_b\mathbf J),\\
A(G^0-H_bBG^0)&=\id+B^*S^{-1}BG^0-B^*S^{-1}BG^0=\id .
\end{align*}
Use $H_b\mathbf1=\mathbf1$ and transpose the second equality of \eqref{e:logscale}. Exponential decay of $A^{-1}$ at fixed $b$ justifies multiplication on columns of logarithmic growth. Thus no product of singular distributions is used. For the odd tangent block use the locally integrable $G_{1/2}$, and for the extra blocks use $\kappa_e\id$, $H_b=B_{b,e}^*$. In those blocks the $\sigma_b$ terms are zero. Below $G,\mathbf J$ denote the joint matrices, extending the last matrix by zero off the scalar tangent block. The transpose on paired odd variables is ordered.

\begin{lemma}\label{l:twosigns}
Let $\mathcal H(x)_j=\sum_i(h_c*\vartheta_i)(x)K_0(i-j)$. There are constants $c$ and $C_c$ such that
\begin{equation}\label{e:twosigns}
\begin{aligned}
\mathcal H(x)G^0\mathcal H(x)^*&\le-2\qquad(x\in\R^2),\\
(G^0+\sigma_b\mathbf J)|_{C_Q}&\ge\kappa_0\id
\qquad(b\ge C_c(1+Q)),
\end{aligned}
\end{equation}
where $C_Q$ is the lattice square of radius $Q$ about the origin.
\end{lemma}
\begin{proof}
The row is independent of $c$, as $K_0\mathbf1=0$. Its Fourier expression has the regular term $W C_0 K_0$ at the origin with value one. The nonzero aliases vanish there. As in \eqref{e:splineH}, shifting a contour gives exponential decay in $|x-j|$, also for the fixed derivatives allowed by \eqref{e:orders}. Thus $\sum_j\mathcal H(x)_j=1$ and the first expression is $V_0(x)+c$ with $V_0$ continuous and lattice-periodic. Take $c=-2-\sup V_0$.

For real $a_i$ on $C_Q$ put $\mu=\sum_i a_i\vartheta_i$, $m_0=\sum_i a_i$. Take $r=C(1+Q)$ so that $\supp\mu$ lies in the disk of radius $r/2$, and use normalized circular measure $\omega_r$. The angular average of the logarithm gives
\[
h_c*\omega_r(x)=c-g_0\log\max\{r,|x|\}.
\]
Indeed average the real part of $\log(1-ze^{\ii\theta})$ for $|z|<1$ and take its integrable boundary limit. The potential $V=h_c*(\mu-m_0\omega_r)$ has gradient $O(|x|^{-2})$ at infinity and bounded one-sided gradients at the circle. Integrate by parts on both sides. The jump supplies $-m_0\omega_r$, whence
\begin{align*}
0\le\int_{\R^2}|\nabla V|^2
&=\ip{\mu}{h_c*\mu}-(c-g_0\log r)|m_0|^2,\\
\ip{a}{(G^0+\sigma_b\mathbf J)a}
&\ge\kappa_0\norm{a}^2+(c+g_0\log(b/r))|m_0|^2 .
\end{align*}
Take $b\ge r\exp(-c/g_0)$.
\end{proof}

\subsection{Jets with the ordered sources}\label{s:jet}
Fix a tangent frame. Denote the continuum covariances $C_e$ of \eqref{e:sym} by $C$, with $K^c=C^{-1}$ in the distributional convention of \eqref{e:logG}. For a lattice sequence $a$ write $(\vartheta*a)(x)=\sum_i\vartheta(x-i)a_i$. In this subsection $\xi_0$ denotes the testing source for $Y$. Use the joint interpolation
\begin{equation}\label{e:int}
\begin{aligned}
\xi_0&=K(Y-M^\sharp\eta),& \zeta&=\vartheta*\eta,\\
U&=C(\vartheta*\xi_0+T_{\rm ph}^\sharp\zeta),&
\vartheta*\xi_0&=K^c U-T_{\rm ph}^\sharp\zeta .
\end{aligned}
\end{equation}
Here the tangent scalar row on $Y$ is $\mathcal H$, including its constant value. Use ordinary spline interpolation on the extra fields. Denote the list of the values, parameters and required derivatives at $x$ by $J_x^\gamma$. Its random part $J_x$ acts on $Y$ only. The remaining term in $U$ is deterministic and linear in $\eta$ with coefficients linear in the parameters. The row on $\eta$ has regular zero alias, since
\[
C(T_{\rm ph}^\sharp-KM^\sharp)=-C K D_2 .
\]
Here $D_2$ is as in the expansion following \eqref{e:sourceexp}. The nonzero aliases, including $2N_*+6$ derivatives in $x$, are bounded on a fixed narrow strip by the summable majorant
\[
C\sum_{\ell\in\Z^2}\prod_{\mu=1}^2
(1+|\ell_\mu|)^{-m_{\rm spl}+2N_*+7}.
\]
One extra power accounts for $T_{\rm ph}^\sharp$. A shift of the contour in each coordinate gives $|\partial_x^j J_x^\gamma(i)|\le C_j\ee^{-a|x-i|}$ for the field rows. Constant inputs in the scalar component are preserved. In particular all fixed row moments are bounded.

The weights of the tangent fields are $e=0,1/2$. Extra fields and dual variables for an observation of weight $e$ have weight $2-e$. A derivative adds one. The four commuting parameters have weight $-1/2$, the other two weight $-1$. Let $D_b$ multiply the variable of weight $v$ by $b^{-v}$, and write $D_b^*$ for substitution. We retain polynomials of weight at most $h$, with bounded coefficient functions of the scalar value $X=U_{\rm b}$. The external power on transfer is $b^h$, in particular $h=2$ for a sum over sites.

For a monomial of degree $g$ with $l$ old dual legs and net parameter degree $q'=g+l$, let $j\le2$ count the translation letters. With an external degree shift count the corresponding net degree before expanding in the original letters. If $|g|\le G_0$, $h\le H_0^{\rm ord}$, then
\begin{equation}\label{e:jetbudget}
\begin{aligned}
d_*&=\sum_{i=1}^l(2-e_i)-(q'+j)/2,\\
h-d_*&\le h+(g+j)/2-l\le A_0^{\rm ord}-l,\\
v\le h&\ \Longrightarrow\
l\le A_0^{\rm ord},\qquad -G_0\le q'\le G_0+A_0^{\rm ord}.
\end{aligned}
\end{equation}
Thus the positive field weights and the additional derivative orders use at most $A_0^{\rm ord}$. Negative net degrees occur only with specified external shifts. In the actual operations on two specified factors a partner can lower the net degree by at most $G_0$. Reserve this amount once for the other specified factor and once in reading the background, and eight more for adjacent rows and the two extractions of a right letter. This accounts for $q_{\rm bg}$ in \eqref{e:orders}. The degrees are counted before changing the constant phases of the source letters.

Let $\mathcal D_\mu$ be total differentiation on jets. It replaces each variable by its next derivative and acts on scalar coefficient functions by $\sum_i X_\mu^i\partial_{X^i}$. Initially take smooth coefficients. Put $W_\partial=\int\vartheta(x)\ee^{x\cdot\mathcal D}\dd x$. On a finite jet its reciprocal is the finite Taylor expansion with constant term one. For a jet $\mathfrak j_0$ define the sequence $\mathcal L^\gamma(\mathfrak j_0)$ by
\begin{equation}\label{e:jets}
\begin{aligned}
(\mathcal L^\gamma_i)^{\rm tan}
&=\ee^{i\cdot\mathcal D}\big[W_\partial U+
\kappa W_\partial^{-1}(K^c U-T_{\rm ph}^\sharp\zeta)\big],\\
(\mathcal L^\gamma_i)^{\rm other}
&=\ee^{i\cdot\mathcal D}W_\partial^{-1}a ,
\end{aligned}
\end{equation}
where $a$ is the corresponding extra field or dual variable. The letter $i$ here denotes a lattice site. The contact term is needed even at weight two.

\subsection{Exact identities for one dilation}
Write $\mathbf B_b$ for the direct sum of the block maps. Let $\mathfrak H_b$ take $(Y,\eta,\gamma)$ on the coarse lattice to
\begin{equation}\label{e:jointmean}
\begin{aligned}
\eta'&=\mathbf B_b^\sharp\eta,\quad \gamma'=\gamma_b,\qquad
m'=H_bY+J_b^\eta\eta,\\
J_b^\eta\eta
&=M^\sharp(\gamma')\mathbf B_b^\sharp\eta
-H_bM^\sharp(\gamma)\eta
=\Gamma_b T_f^\sharp\mathbf B_b^\sharp\eta .
\end{aligned}
\end{equation}
The last equality is the conditional covariance in \eqref{e:threecond}. It specifies the difference including zero momentum. In the tangent block \eqref{e:int} gives
\begin{equation}\label{e:rowmean}
m'_i(x)=b^{-e_i}\int\vartheta(z)\,U^i((x+z)/b)\,\dd z
+\kappa_i(\mathbf B_b^\sharp\xi_0)^i(x).
\end{equation}
For extra fields take just $\mathbf B_b^\sharp Y$. To see the tangent formula substitute $Y=G\xi_0+M^\sharp(\gamma)\eta$ in \eqref{e:jointmean}. Off zero momentum the result is $G\mathbf B_b^\sharp\xi_0+M^\sharp(\gamma_b)\mathbf B_b^\sharp\eta$. In each component
\begin{equation}\label{e:dualref}
\begin{aligned}
\sum_x\vartheta(z-x)(B_{b,e}^*a)_x
&=b^e\sum_j\sum_x\vartheta(z-x)q_b(x-bj)a_j\\
&=b^{e-2}\sum_j\vartheta(z/b-j)a_j .
\end{aligned}
\end{equation}
This is Fourier inversion of $W\widehat q_b=W(b\,\cdot)$. The effective continuum source $K^c U$ has weight $2-e$, and $C_e$ has degree $2e-2$ in momentum. Scaling gives the power $b^{-e}$ in \eqref{e:rowmean}. The contact term couples only to $\xi_0$. All rows on the two sides of \eqref{e:rowmean} are continuous at zero by the regular expression for $J_b^\eta$ and the cancellation in \eqref{e:int}. The scalar row there has sum one.

\begin{lemma}\label{l:reproduce}
Up to the fixed jet orders, including the source parameters,
\begin{equation}\label{e:repro}
J_x^\gamma\mathcal L^\gamma(\mathfrak j_0)=\ee^{x\cdot\mathcal D}\mathfrak j_0,\qquad
J_x^{\gamma_b}\mathfrak H_b=D_bJ_{x/b}^\gamma,\qquad
\mathfrak H_b\mathcal L^\gamma(\mathfrak j_0)
=\mathcal L^{\gamma_b}(D_b\mathfrak j_0).
\end{equation}
The superscript on the last expression records the parameters supplied by $D_b$, counted once.
\end{lemma}
\begin{proof}
Use a lattice plane wave at $k$, with $\mathcal D=\ii k$. Near zero write
\begin{align*}
G&=W^2C+\kappa+E,\qquad M^\sharp=W^2 C T_{\rm ph}^\sharp+E_M,\\
\xi_*&=W^{-1}(K^c U-T_{\rm ph}^\sharp\zeta),\qquad
Y=WU+\kappa\xi_*,\qquad\eta=W^{-1}\zeta .
\end{align*}
Both $E,E_M$ vanish to order at least $2m_{\rm spl}$, since every nonzero alias has two spline factors. Subtract before expanding,
\begin{align}
G\xi_*+M^\sharp\eta-Y
&=W C(K^cU-T_{\rm ph}^\sharp\zeta)+W C T_{\rm ph}^\sharp\zeta-WU
+E\xi_*+E_M\eta\nonumber\\
&=E\xi_*+E_M\eta=:E_0,\nonumber\\
\xi_0&=\xi_*-K E_0,\qquad
C(W\xi_0+T_{\rm ph}^\sharp W\eta)=U-W C K E_0 .\label{e:regular}
\end{align}
The product $CK=(W^2\id+(\kappa+E)K^c)^{-1}$ is regular. The nonzero aliases in the readout now contain a factor vanishing to order $m_{\rm spl}$. All these errors therefore have zero Taylor polynomial through the required order. The extra and dual entries use $WW^{-1}=1$ at the same orders. The phase gives the translation in the first identity. For the second, apply \eqref{e:dualref} to both sources before interpolation and repeat the homogeneity calculation for \eqref{e:rowmean}. Each derivative contributes $b^{-1}$.

For the last identity one needs the values at the individual fine sites. Put $W(D)=\int\vartheta(z)\ee^{z\cdot D}\dd z$ for formal real $D$, so $W(\ii k)$ in this notation is the Fourier transform above. Project onto a fixed residue modulo $b$ in each coordinate. Every nontrivial character gives a zero of order at least $m_{\rm spl}$ by the $m_{\rm spl}$ independent uniform factors in that coordinate. Consequently
\begin{align}
(B_{b,e}^*\ee^{\,\cdot\,D})_x
&=b^e\ee^{x\cdot D/b}
\sum_{l\equiv x\bmod b}q_b(l)\ee^{-l\cdot D/b}\nonumber\\
&\equiv b^{e-2}\ee^{x\cdot D/b}\frac{W(D)}{W(D/b)}
\pmod{\deg D\ge m_{\rm spl}} .\label{e:dualgrid}
\end{align}
For the dual entries and $\xi_*$ the numerator cancels the original inverse. For the integral in \eqref{e:rowmean} use the first identity at $(x+z)/b$. This gives the three entries of \eqref{e:jets} with the indicated weights.
\end{proof}

\subsection{The integration center and the horizontal difference}
The weight at the center depends on the component of the horizontal form. For $S\subset\{1,2\}$, use the ordered basis $\dd x^S$ and
\begin{align}
o_{S,\mu}&=-\tfrac12\id_{\{\mu\notin S\}},\qquad
m_\mu=m_{\rm spl}-\id_{\{\mu\notin S\}},\nonumber\\
\vartheta_S(z)&=\prod_{\mu=1}^2\vartheta_{m_\mu}^{(1)}(z_\mu-o_{S,\mu}),&
W_S(D)&=\int\vartheta_S(z)\ee^{z\cdot D}\dd z ,\label{e:horizW}
\end{align}
where the superscript $1$ denotes the one-dimensional centered spline. For integer $b=L^r$, define $q_{b,S}$ as the product of the two convolution probabilities of orders $m_\mu$, shifted by $(b-1)o_S$. Centering each convolution uses integral translations since $b$ is odd. Then
\begin{align}
\sum_x q_{b,S}(x)\ee^{x\cdot D}
&=W_S(bD)/W_S(D),& \sum_j q_{b,S}(x-bj)&=b^{-2},\label{e:horizref}\\
(\ee^{D_\mu}-1)W_S(D)&=D_\mu W_{S\cup\{\mu\}}(D)
\qquad(\mu\notin S).\label{e:horizd}
\end{align}
The first line follows by the independent uniform residues. In the second, $(\ee^D-1)\ee^{-D/2}=2\sinh(D/2)$ supplies the missing interval. The corresponding identity on smooth functions follows by integrating the derivative of the spline. For the horizontal differential
\begin{align*}
\delta f&=\sum_{\mu\notin S}\big(f_S(j+e_\mu)-f_S(j)\big)
\dd x^\mu\wedge\dd x^S,\\
(\mathcal T_h f)_S(j)&=L^h\sum_x q_{L,S}(x-Lj)\mathcal R_1(f_S(x)),
\end{align*}
where $\mathcal R_1$ is the same linear transfer on each summand, the exact equality $\mathcal T_{h+1}\delta=\delta\mathcal T_h$ follows by multiplying the Laurent polynomials
\[
L(\ee^{D_\mu}-1)\frac{W_{S\cup\{\mu\}}(LD)}{W_{S\cup\{\mu\}}(D)}
=(\ee^{LD_\mu}-1)\frac{W_S(LD)}{W_S(D)} .
\]
In particular the top form uses the original centered probability and $\sum_j(\mathcal T_2 f)(j)=\mathcal R_1(\sum_x f(x))$. Rotation by a square-lattice symmetry $O$ sends the indexing site to $O(i+o_S)-o_{OS}$, an integer vector. This accounts for the anchor shift under reflections. Finally, as total differentiation increases weight by one,
\begin{equation}\label{e:horizop}
D_b^*\bigg(\sum_x q_{b,S}(x)\ee^{x\cdot\mathcal D}\bigg)W_S(\mathcal D)
=D_b^*W_S(b\mathcal D)=W_S(\mathcal D)D_b^* .
\end{equation}
It is the outer centering operator that changes with $S$. The physical rows of \eqref{e:jets} retain $W_\partial$.

\subsection{The lift and the extraction at a fixed point}\label{s:Wick}
For a symmetric or ordered covariance matrix $C'$ write $\mathcal W_{C'}=\exp(\frac12 C':\partial^2)$, where the contraction of an ordered quadratic monomial is its prescribed two-point value. A positive ordinary covariance on the nonpolynomial variables is interpreted by Gaussian integration. Every other term in the exponent differentiates at least one polynomial variable. Hence the remaining exponential is a finite sum, with possible ordinary derivatives on the already smoothed function. The following equivalent description is useful. For a positive value block $C_{bb}$ and polynomial variables $r$, integrate over the Gaussian value $b_0$ and use the ordered moments on $r$ with
\begin{equation}\label{e:formalwick}
m_{r\mid b}=C_{rb}C_{bb}^{-1}b_0,\qquad
C_{r\mid b}=C_{rr}-C_{rb}C_{bb}^{-1}C_{br}.
\end{equation}
To prove the equivalence, on $\ee^{\ii k b_0}$ with polynomial sources use the characteristic function of $b_0$, differentiate in those sources and use Fourier inversion. The kernels are integrable polynomials times the density, so equality extends to bounded measurable coefficients. This requires no positivity of $C_{r\mid b}$.

At a frozen point write $V_z=J_zG J_z^\sharp$, $C_b=G+\sigma_b\mathbf J$. Use $\mathsf H_\sigma$ for convolution of the common scalar variable by variance $\sigma\id$. On a square $C_Q$ and for $b\ge C_c(1+Q)$ set
\begin{equation}\label{e:freeAI}
\begin{aligned}
I_S^0 a&=\int\vartheta_S(z)(\mathcal W_{-V_z}a)(J_z^\gamma)\,\dd z,\\
\mathcal P_{b,S}f
&= W_S(\mathcal D)^{-1}
[(\mathcal W_{C_b|_{C_Q}}f)(\mathcal L^\gamma)]_{\le h},\\
F_{b,S}f
&=\sum_x q_{b,S}(x)
(\mathcal W_{\Gamma_b} f_x)(\mathfrak H_b).
\end{aligned}
\end{equation}
Here $f_x$ translates every input position by $x$. The subscript $\le h$ means Taylor expansion in the positive-weight variables with \eqref{e:jetbudget}, keeping $X$ as an argument. In the first and last lines substitute any formal scalar displacement after smoothing. In the middle line all derivatives in $W_S^{-1}$ are taken on the smoothed coefficients, before setting $X$ to zero in the later geometric extraction. We omit $S$ when it is fixed.

All derivatives at any fixed finite order of the extracted coefficients satisfy
\begin{equation}\label{e:extractnorm}
\sup_X|\partial_X^l\mathcal P_{b,S} f(X)|
\le C_l(1+Q)^{k_l}\norm f_w .
\end{equation}
For the ordinary variables use \eqref{e:twosigns}. A mean derivative of the density in direction $v$ is a Gaussian polynomial with $L^1$ norm at most $C_l\kappa_0^{-l/2}\norm v^l$ at order $l$, by scaling the one-dimensional Gaussian along $C_b^{-1/2}v$. Polarize and use the polynomial position bounds in \eqref{e:jets}. For the odd variables, $G_{1/2}$ has integrable norm on the torus. Write $G_{1/2}(p)=U(p)|G_{1/2}(p)|$. Every lattice matrix entry is an inner product of two vectors in $L^2$ with norms at most
\[
w_1=\left((2\pi)^{-2}\int_{\T^2}\norm{G_{1/2}(p)}\,\dd p\right)^{1/2}.
\]
The vectors are the corresponding columns of $|G_{1/2}|^{1/2}U^*$ and $|G_{1/2}|^{1/2}$ times unit phases. Their $r$-fold exterior powers bound every $r$-row minor by $w_1^{2r}$. Enlarge $w$ once to include this constant and the extra fields. Fixed derivatives select only a bounded number of legs, costing a power of $Q$. The untouched legs are covered by the minor bound and the input weight. This proves \eqref{e:extractnorm}.

\begin{lemma}\label{l:shortfree}
With compositions defined by pairing on the final arguments of the input, for $d=L^r$ and for $b$ as in \eqref{e:freeAI} one has
\begin{equation}\label{e:threefree}
F_d I^0= I^0 D_d^*\mathsf H_{\sigma_d},\qquad
\mathcal P_b F_d=D_d^*\mathsf H_{\sigma_d}\mathcal P_b,\qquad
\mathcal P_b I^0=\mathsf H_{\sigma_b}.
\end{equation}
In the first formula $d>1$. In the last two, only the indicated combined covariance is used on long rows.
\end{lemma}
\begin{proof}
Let $\mathbf j$ be the identity on the scalar value and zero on all other jet entries. Use \eqref{e:logscale}, $J_z\mathbf J J_z^\sharp=\mathbf j$, and Lemma~\ref{l:reproduce}. For any integral center translation $x$,
\begin{align}
J_{z+x}\Gamma_dJ_{z+x}^\sharp-V_z
&=-D_d V_{(z+x)/d}D_d^\sharp+\sigma_d\mathbf j,\nonumber\\
\Gamma_d+H_d C_b H_d^\sharp&=C_{bd},\qquad
J_z C_b J_z^\sharp-V_z=\sigma_b\mathbf j .
\label{e:threecov}
\end{align}
Indeed $V_{z+x}=V_z$. In the first line the variable $(z+x)/d$ under $\vartheta_S(z)\dd z\,q_{d,S}(x)$ has density $\vartheta_S$, by \eqref{e:horizref}. In the second composition use
\begin{align*}
W_S(\mathcal D)\mathcal P_b F_d f
&=D_d^*\bigg(\sum_x q_{d,S}(x)\ee^{x\cdot\mathcal D}\bigg)
W_S(\mathcal D)\mathcal P_{bd} f\\
&=W_S(\mathcal D)D_d^*\mathsf H_{\sigma_d}\mathcal P_b f .
\end{align*}
The last equality is \eqref{e:horizop} and addition of the common scalar variance. In the third composition $\ee^{z\cdot\mathcal D}$ in \eqref{e:repro} integrates to $W_S(\mathcal D)$, which cancels its inverse. The scalar value covariance in the first and third lines of \eqref{e:threefree} after composition is at least $2+\sigma_d$ and $\sigma_b$, respectively. The second uses $C_{bd}$ on the original square, with positive ordinary block by \eqref{e:twosigns}. Thus characteristic functions and coefficient extraction as in \eqref{e:formalwick} justify the calculation on all bounded inputs.
\end{proof}

\subsection{A variable point of evaluation}
Regard the jet monomials of each weight as a finite-rank bundle $\mathcal E_v$ over $M$, with the scalar value now the argument of the coefficient section. Use the projection connections and their induced tensor connections. For bounded Borel sections take the pointwise supremum norm. In a normal ball about $p$ put
\begin{align}
a_p(X)&=\chi_*(u|X|)\,\Pi_{\exp_p(uX)\to p} a(\exp_p(uX)),\nonumber\\
(\mathsf H_\sigma^M a)(p)&=\int_{T_pM}a_p(X)\,g_\sigma(X)\dd X,\quad
g_\sigma(X)=(2\pi\sigma)^{-\dim_{\R}M/2}\ee^{-|X|^2/(2\sigma)} .
\label{e:realheat}
\end{align}
Use parallel transport $\Pi$ on the radial geodesic and $0\le\chi_*\le1$, equal to one on a smaller ball and zero before the injectivity radius. Then $\norm{\mathsf H_\sigma^M}\le1$. This integral will be compared with the flat Gaussian convolution. No semigroup identity on $M$ is used.

Choose a smooth radial diffeomorphism $f$ of the real ambient space onto the open ball of radius $\delta$, with $\delta$ below the injectivity radius. Use $f(v)=v$ for $|v|\le\delta/3$, and radius $\delta-c/(1+|v|)$ for large $|v|$. Join the two radial derivatives by a positive smooth function with the prescribed integral. For $q'\in M$, tangent projection $P_{q'}$, inclusion $i_{q'}$, and ambient Gaussian variable $z$, set
\begin{align}
Z(z)&=\exp_{q'}(P_{q'} f(uz)),\qquad
B_z=(Df(uz))^{-1}i_{q'}
(\dd\exp_{q'}|_{P_{q'}f(uz)})^{-1},\nonumber\\
D_z Z\,B_z&=u\id,\qquad \norm{B_z}\le C(1+u|z|)^2 .\label{e:landing}
\end{align}
Indeed the derivative of the exponential in its initial velocity has bounded inverse there. The radial and transverse eigenvalues of $Df$ in the tail are $c/(1+|v|)^2$ and $|f(v)|/|v|$. Their inverses have only polynomial growth, as do their fixed derivatives.

\begin{lemma}\label{l:landing}
In a finite atlas consider
\[
\mathcal K a=\int a(Z(z))\,A(z)\,g_\sigma(z)\dd z ,
\qquad 0<c_0\le\sigma\le C(1+\log b),\qquad b\le L^2R^{\beta_*}.
\]
Here $g_\sigma$ uses the ambient dimension and the multiplier includes changes of tensor frame. Assume $|\partial q'|\le uP,\ |\partial u|\le Cu,\ P=C_LR^k$, with the corresponding bounds for the required higher variations, and polynomial bounds $P(1+|z|)^k$ for $A$ and the derivatives used below. Allow also a scale derivative of $\sigma$ bounded by $P$. Then
\begin{equation}\label{e:IBP}
\partial\mathcal K a
=\int a(Z(z))\big\{\partial(A g_\sigma)
-\operatorname{div}_z(B_z(\partial Z/u)\,A g_\sigma)\big\}\dd z
\end{equation}
in operator norm on bounded measurable $a$, with bound $O_*(1)$ for every retained derivative. Moreover, suppose $u^{-1}\exp_p^{-1}q'=X+O_*(u)$, $|X|=O_*(1)$, with these bounds also for the retained scaled variations. In parallel coordinates $z=(v,w)$ with $v$ tangent, replace this point of evaluation by $\exp_p(u(X+v))$ with the cutoff in \eqref{e:realheat}. If the aligned multipliers and their required derivatives agree up to $O_*(u)(1+|z|)^k$ in the common chart, the difference of the kernels and their indicated derivatives is $O_*(u)$ in operator norm.
\end{lemma}

\begin{proof}
For smooth $a$, \eqref{e:landing} gives
\[
\partial(a\circ Z)
=(\dd a)_Z\,\partial Z
=D_z(a\circ Z)\,B_z(\partial Z/u).
\]
Integration by parts gives \eqref{e:IBP}. All coefficients and their fixed derivatives after division by $u$ have polynomial growth as above. For instance $\partial_s f(uz)=Df(uz)uz$. Repetition of \eqref{e:IBP} costs only Gaussian moments and the fixed powers in the assumptions. For a compact cutoff in $z$, surjectivity of $D_z Z$ gives local coordinates with the first entries $Z$. In these coordinates the pushforward has a smooth density differentiable in $L^1$. For a tail beyond $T\ge1$, the $L^1$ norms after each fixed number of integrations by parts are bounded by
\[
C_L R^k\int_{|z|\ge T}(1+|z|)^j g_\sigma(z)\dd z
\le C'_L R^{k'}\exp\big(-cT^2/(1+\log b)\big).
\]
Consequently the differentiated densities converge in $L^1$ as $T\to\infty$, proving \eqref{e:IBP} for bounded inputs.

To check the moving frame put $v_0=\exp_p^{-1}q'$. In local coordinates,
\[
\partial q'=D_p\exp_p(v_0)\,\partial p+D_{v_0}\exp_p(v_0)\,\partial v_0,\qquad
D_p\exp_p(v_0)=1+O_*(u).
\]
The assumptions give $|\partial q'|+|\partial v_0|=O_*(u)$, so $\partial p=O_*(u)$. Differentiating again gives the same bound successively at the retained orders.
For comparison take $T=R^m$ with fixed large $m$ and a smooth partition at $T,2T$. Inside, $uT\to0$, so there is no radial change. In the chart at $p$ put
\begin{align*}
Y_1&=u^{-1}\exp_p^{-1}Z,\qquad Y_0=X+v,\qquad
Y_\theta=(1-\theta)Y_0+\theta Y_1,\\
Y_1-Y_0&=O_*(u),\qquad D_vY_\theta=\id+O_*(u).
\end{align*}
For the second line apply the integral second-order Taylor formula to
$\exp_p^{-1}\exp_{\exp_p a}(\Pi v')$ at $(a,v')=(0,0)$, where the differential is $a+v'$. The substituted $a,v'$ and their variations have size $O_*(u)$. For $Z_\theta=\exp_p(uY_\theta)$, the vector
\[
V_\theta=((D_vY_\theta)^{-1}(Y_1-Y_0),0)
\]
satisfies $D_z Z_\theta V_\theta=\partial_\theta Z_\theta$. It and its derivatives retain a factor $u$. Interpolate the aligned multipliers linearly and integrate \eqref{e:IBP} for $\partial_\theta$ from zero to one. The base derivative in the velocity of $Z_\theta$ costs $O_*(1)$ after division by $u$. The result is $O_*(u)$. Outside, estimate the two kernels separately, using \eqref{e:landing} for the first and the inverse in the support of $\chi_*$ for the second. The displayed tail with $T=R^m$ is $o(u^a)$ for every fixed $a>0$.
\end{proof}

In particular, in scaled norms
\begin{align}
\norm{a}_{C_u^l}&=\sum_{j=0}^l u^j\norm{\nabla^j a}_\infty,\qquad
s_0=g_0\log L,\nonumber\\
\norm{(\mathsf H_{s_0}^M)^r-\mathsf H_{r s_0}^M}_{\infty\to C_u^l}
&=O_*(u),\qquad 1\le r\le 2+\beta_*\log_L R .\label{e:almostheat}
\end{align}
In fact the two-step defect with variances $s_0,j s_0$ is $O_*(u)$ by the comparison just proved, using flat convolution after the first step. For each additional step use the first factor to take the output derivatives. In the telescoping sum of $r-1$ defects all other undifferentiated factors have norm at most one. One scale derivative designates at most one further factor, of norm $O_*(1)$. This proves the same estimate after that derivative.

\subsection{One interpolating field for all centers}\label{s:geo-lift}
Use $z$ now for a continuous position in $\R^2$. Truncate the rows on physical fields in \eqref{e:int} smoothly within distance $Q/16$ of $z$. Restore the scalar row sum to one by adding the deficit times $(\vartheta(z-i))_i$. Denote the rows on tangent scalar and odd observations by $\mathcal H_0^Q,\mathcal H_{1/2}^Q$. Define
\begin{align}
y_c(z)&=\sum_i\mathcal H_0^Q(z)_i y_i,\qquad q_c=\pi(y_c(z)),\nonumber\\
n_c&=Q_{\rm n}(q_c)\sum_i\vartheta(z-i)n(y_i)/u,\qquad
\psi_c=P(q_c)\sum_i\mathcal H_{1/2}^Q(z)_i\psi_i,\nonumber\\
\psi_\perp&=(1-P(q_c))\sum_i\vartheta(z-i)\psi_i,\qquad
\zeta_E=P_E(q_c)\sum_i\vartheta(z-i)\eta_i .\label{e:common}
\end{align}
Here $P_E$ is the appropriate dual projection and the barred fields use the paired rows. We identify points with their embedded images when evaluating projections. These formulas are needed only within the protected squares. For $z$ within the fixed spline range of their centers and $i_0$ nearest to $z$, one has
\[
|y_c(z)-y_{i_0}|
\le 3uR\sum_i|\mathcal H_0^Q(z)_i|\,|i-i_0|_1\le C uR,
\]
so $q_c$ is defined. Take the rows from $\eta$ to $U$ in \eqref{e:int} in the single frame at $q_c$, with the same smooth cutoff. Call their values $J_{\eta,0},J_{\eta,1/2}$. The deterministic change is
\begin{align}
q_1&=\exp_{q_c}(u J_{\eta,0}),\qquad
\psi_1=\Pi_{q_c\to q_1}(\psi_c+J_{\eta,1/2}),\nonumber\\
d_1&=\Pi_{q_c\to q_1}d\qquad(d=n_c,\psi_\perp,\zeta_E).
\label{e:detlift}
\end{align}
All increments of positive parameter degree are formal. In particular there is no change in the ordinary point of evaluation at degree zero.

We define the smoothing on a general jet of fields $(q',d')$. For each physical field use an ambient noise with the corresponding two-point kernel $-J_zGJ_{z'}^\sharp$. For the scalar displacement use the common scalar kernel times the identity in the real ambient space. For the extra fields use the white covariance interpolated by $\vartheta$, with the same minus sign. Use independent copies in different ambient directions, pairing the two sides of each odd field. Write $\lambda$ for all these variables, $b_0$ for the scalar displacement. If $C(z,z')$ is a prescribed kernel, the ordered two-point values of its derivatives at $z$ are
\begin{equation}\label{e:jetwick}
C_{\alpha\beta}(z)=
\left.\partial_z^\alpha\partial_{z'}^\beta C(z,z')\right|_{z'=z},
\quad
\partial_\mu C_{\alpha\beta}
=C_{\alpha+e_\mu,\beta}+C_{\alpha,\beta+e_\mu}.
\end{equation}
Give $b_0$ its positive Gaussian covariance from \eqref{e:twosigns} and use \eqref{e:formalwick} for every other variable, including the derivatives of $b_0$. Set
\begin{align}
q_2&=\exp_{q'}(P_{q'} f(ub_0)),&
d_2&=\Pi_{q'\to q_2}(d'+P_{E'}(q')\lambda^{E'}),\label{e:randomlift}
\end{align}
with $\lambda^{E'}=0$ on the dual entries. Obtain all higher derivatives by differentiating the displayed substitution, including $f$. Use $u^{-1}\partial_\mu q_2$ for the first scalar derivative, higher symmetrized covariant derivatives with the same single factor $u^{-1}$, and the induced connections for the other fields. Denote the expectation of $a$ on this table by $\mathfrak W_u a$. Substitution of \eqref{e:detlift} is performed on this smoothed expression, by Taylor expansion at zero positive increment. Equivalently take derivatives in independent real increments first and then substitute the formal coefficients in order.

For a center $j$, with square $C_r(j)$ of radius $r\asymp Q$, put
\begin{equation}\label{e:realI}
(I_{r,S}a)_j
=\chi_{C_r(j)}\int\vartheta_S(z-j)
(\mathfrak W_u a)(q_1,\psi_1,d_1,\ldots;z)\dd z .
\end{equation}
Use the same interior truncation in every $I_{r,S}$. Define the product to be zero off the protected square. For the two adjacent radii used below, take the corresponding weighted sum. The top components summed in $j$ define $H$ on the degree $-1$ input and $U$ on the degree-zero input of \eqref{e:chainR}.

\begin{proposition}\label{p:lift}
For any of the retained derivatives $\partial$, including the identity, scaled field derivatives, world sheet derivatives in the integrand and at most one scale derivative, the following bounds hold in the protected square, with $p$ fixed in the comparison and $Y_i^p=(y_i-p)/u=O_*(1)$,
\begin{equation}\label{e:lifterr}
\begin{aligned}
\norm{\partial I_{r,S}a}_w&\le C_L R^k\norm a_\infty,\\
\norm{\partial(I_{r,S}a-\chi_{C_r} I_S^0 a_p)}_w
&\le C_L u R^k\norm a_\infty.
\end{aligned}
\end{equation}
The frozen expression uses $Y^p$ and the corresponding ordered projections. Extend the arguments outside the square by zero in the $p$-coordinates. The estimates before multiplication by $\chi_{C_r}$ hold on its closed support. For degree $-1$ and weight at most two, the resulting $H$ satisfies all the row conditions in \eqref{e:chainR} and Proposition~\ref{p:sums} when $|h|\le u^\alpha$ and the ordinary displacement
is real, as it is for $h$ in the real form specified
by \eqref{e:invol}.
\end{proposition}
\begin{proof}
In a parallel frame write $y_c=p+uU_c$. Since the scalar row preserves constants and its derivatives kill them, $U_c$ and its retained derivatives are $O_*(1)$. For a smooth function $F$ on the tube use
\[
\frac{F(p+uV)-F(p)}{u}-DF(p)V
=u\int_0^1(1-\lambda)D^2F(p+\lambda uV)[V,V]\dd\lambda .
\]
Taking $F=\exp_p^{-1}\pi$ and $F=n$, and then comparing the projections in \eqref{e:detlift}, gives
\[
\begin{aligned}
u^{-1}\exp_p^{-1}q_c&=P_p U_c+O_*(u),\\
u^{-1}n(y_i)&=Q_{\rm n}(p)Y_i^p+O_*(u),\\
\Pi_{q_c\to p}u^{-1}\exp_{q_c}^{-1}q_1&=J_{\eta,0}^p+O_*(u).
\end{aligned}
\]
For the last line the row in the frame at $q_c$ changes by $O_*(u)$, including its projections, since $\dist(p,q_c)=O_*(u)$. Restoring each omitted row tail costs $O_*(\ee^{-cQ})$. At fixed $y$ one has $\partial_sY_i^p=-Y_i^p$ on this region. Thus the same comparison holds after the indicated derivatives. Position sums for a fixed number of field variations cost at most a fixed power of $Q$.

In \eqref{e:randomlift} the first differential of the exponential at zero velocity is addition in the tangent coordinates. The second-order remainder after dividing by $u$ is $O_*(u)(1+|b_0|)^k$ for $|b_0|\le 2R^m$, for any fixed $m$. Each connection term in a differentiated tensor has a factor $\partial_\mu q_2$ before scaling. For the scalar derivatives every additional connection term has at least two unscaled factors before the single division. Globally
\[
|f(ub_0)|/u\le C|b_0|,\qquad
\partial_{b_0}^\alpha(f(ub_0)/u)=
u^{|\alpha|-1}(\partial^\alpha f)(ub_0),\qquad |\alpha|\ge1 .
\]
After \eqref{e:formalwick} the multipliers have the bounds of Lemma~\ref{l:landing}, with the extra $u$ for their differences on the indicated ball. The terms of degree zero in $u$ there give exactly the linear substitution $J_z^\gamma$ and covariance $-V_z$. Apply that lemma, integrate the root spline and differentiate the final protection. This proves \eqref{e:lifterr}.

At parameter degree zero the degree $-1$ symbol has one dual leg. An ordinary leg uses weight two, hence only its scalar coefficient remains. An odd leg uses $3/2$, so parity leaves exactly one tangent odd variable. Normal ordering cannot contract a single odd variable. All legs lie within $Q/8$ of their root. Nonvanishing of a displaced row entails the full local bounds $S_i\le3R$ in its inner buffer, so that the ordinary displacement vanishes near its ball boundary. There are $O(Q^2)$ possible centers for each row and column. Thus their differentiated sums are $O_*(|h|)$, and reality follows by \eqref{e:invol}. The positive-degree part uses all terms of \eqref{e:detlift}, even when the original symbol has parameter degree at most one.
\end{proof}

\subsection{What survives an integrated derivative}\label{s:total}
Let $\mathcal D_u U=\sum_\mu D_\mu^{(u)}U^\mu$ be the total divergence on the geometric fields. In particular the contribution on a coefficient is $u\nabla_{X_\mu} U^\mu$. Before multiplying by any protection, let $B_U^\mu(z)$ denote the value of the integrand in \eqref{e:realI} without the center spline, for a vector density $U$. If $U$ is smooth then
\begin{equation}\label{e:divW}
B_{\mathcal D_u U}(z)=\sum_\mu\partial_\mu B_U^\mu(z).
\end{equation}
Indeed on the generating exponential for the noise variables, differentiation of a covariance gives the sum of the two terms in \eqref{e:jetwick}. These are precisely the two possibilities for increasing a derivative at an endpoint of a Wick pair. This gives $\partial_\mu \mathbb E_z F=\mathbb E_z D_\mu F$ after coefficient extraction. For smooth functions of $b_0$, first cut off in $b_0$, use Fourier inversion, and remove the cutoff by the Gaussian moments. Apply the chain rule to \eqref{e:randomlift} and \eqref{e:detlift}, including all derivatives of $f$ and the transports. This proves \eqref{e:divW}, and $C^1$ approximation extends it after integration to $C^1$ coefficient sections.

For bounded Borel coefficients we specify the meaning of the left side of \eqref{e:divW} before solving any equation. Write $\mathcal D_u=\mathcal D_0+u\mathcal A\nabla$ with the field contraction in $\mathcal A$. Let $K_z(y)$ be the coefficient kernel of the integrand at world sheet position $z$, in the target volume at $y$. Lemma~\ref{l:landing} and \eqref{e:randomlift} give
\[
\|K_z\|_{L^1}+\|u\nabla_y K_z\|_{L^1}
+\|\partial_z K_z\|_{L^1}=O_*(1).
\]
For the middle term apply \eqref{e:IBP} with a prescribed displacement $uV$ at the landing point, using $B_z V$ in the notation of \eqref{e:landing}. The derivatives of the frame and of the volume element have bounded coefficients. Thus we can set
\begin{equation}\label{e:weakdiv}
B_{[\mathcal D_u U]}(z)
=\int_M \ip{\mathcal D_0^*K_z-u\operatorname{div}_y(\mathcal A^*K_z)}
{U}\,\dd\operatorname{vol}_M
=\sum_\mu\partial_\mu B_U^\mu(z).
\end{equation}
The equality follows from \eqref{e:divW} by integration by parts on the closed target for smooth $U$, then by equality of the resulting $L^1$ kernels. The ordinary derivative on the right exists by strong $L^1$ differentiation.

For the two adjacent integer radii $r$ bracketing $Q_*=C_Lq^6$ use probabilities $p_r$ given by the smooth switch of \eqref{e:finiteG}, and put $\tau_j=\sum_r p_r\chi_{C_r(j)}$. The notation $\mathcal U$ denotes the sum of the top-form lifts. On a periodic lattice, cellwise integration by parts gives
\begin{align}
\mathcal U(\mathcal D_u U)&=\sum_l V_l(U),\nonumber\\
V_l(U)&=-\int_{l+[-1/2,1/2)^2}
\sum_{j,\mu}\tau_j(\partial_\mu\vartheta)(z-j)\, B_U^\mu(z)\,\dd z .
\label{e:Vl}
\end{align}
Use zero if no protected center contributes. All contributing centers read the same $B_U^\mu(z)$, by \eqref{e:common}. Since $\sum_j\partial_\mu\vartheta(z-j)=0$, nonvanishing of $V_l$ requires a contributing neighborhood containing $i$ with $S_i>2R$. Indeed otherwise every $\chi_{C_r(j)}=1$. This implies $G_i=0$. The support assigned to $V_l$ includes all possible such sites and is covered by $C$ balls of radius $Q$. Its norm is at most $O_*(1)\norm U_\infty$ by \eqref{e:lifterr}. This last assertion applies to the right side of \eqref{e:Vl} for merely bounded $U$.

Use the invariant degree-zero table of weight at most two modulo the double translation letter $c\tilde c$. There is a pointwise linear map $J_{\rm div}$ from this table to the invariant vector densities of weight at most one, with
\begin{equation}\label{e:Jdiv}
J_{\rm div}\mathcal D_u=1,\qquad P_u=1-\mathcal D_u J_{\rm div},
\qquad P_u^2=P_u,\qquad\im P_u=\ker J_{\rm div}.
\end{equation}
The last three identities are taken on the domain where $J_{\rm div}$ has one coefficient derivative. A vector $U$ represents the one-form $\iota_U(\dd x_1\wedge\dd x_2)$. Thus it transforms as a vector precisely when this form has the same reflection character as the top form. At zero parameters a field-free vector vanishes by quarter turns. For each tangent index the coefficient matrix $M$ in $U^\mu=M^\mu{}_\nu X_\nu$ satisfies
\[
\begin{aligned}
Q&=\begin{pmatrix}0&-1\\1&0\end{pmatrix},\quad
r=\operatorname{diag}(-1,1),\\
QM=MQ&\ \Longrightarrow\ M=a\,1+b Q,\\
rMr=M,\quad rQr=-Q&\ \Longrightarrow\ b=0 .
\end{aligned}
\]
Here $r$ is the complex-linear reflection of \eqref{e:invol}, which fixes the tangent scalar. Thus the last equation holds also for complex coefficients. Write $[P]_{X_{\nu\nu}^i}$ for the coefficient of the single second jet. With $U^\mu=a_i X_\mu^i$,
\[
\mathcal D_u U=\sum_{\mu,i}a_i X_{\mu\mu}^i
+u\sum_{\mu,i,j}(\nabla_j a_i) X_\mu^j X_\mu^i,\qquad
a_i=\tfrac12\sum_\nu[\mathcal D_u U]_{X_{\nu\nu}^i}.
\]
The two first-derivative variables in the second sum do not enter this reading. The other zero-parameter possibility is an odd bilinear,
\[
D_\mu^{(u)}\big(\tfrac12 f_{ij}^\mu\psi_i\psi_j\big)
=f_{ij}^\mu(\nabla_\mu\psi_i)\psi_j+
\tfrac12 u(\nabla_{X_\mu} f^\mu)_{ij}\psi_i\psi_j,\quad f_{ij}^\mu=-f_{ji}^\mu .
\]
Read the antisymmetric coefficient of the differentiated odd leg. With one parameter there is one dual leg. The only candidates are a supercharge times an odd-field dual, a translation times a scalar dual, or a translation times an odd-field dual with at most one undifferentiated physical odd field. Read the coefficient of $\nabla_\mu\zeta$. Two or more dual legs already give weight at least $q'-1/2>1$. None of these readings sees the coefficient derivative of $U$. This gives the left inverse in \eqref{e:Jdiv}. It is parallel and the other identities follow by multiplication.

We now specify the actual multiplier in \eqref{e:chainR}, for a coefficient $k=b_{\rm sc}$, by
\begin{equation}\label{e:red}
U_{\rm red}(k)=\mathcal U(k)-\sum_l V_l(J_{\rm div}k)
=\mathcal U(P_u k)\quad\text{if}\quad J_{\rm div}k\in C^1.
\end{equation}
For bounded inputs the first expression equals $\mathcal U[k-\mathcal D_u J_{\rm div}k]$ by \eqref{e:weakdiv}. It requires no bounded extension of $P_u$ to the sup norm. Expand $\ee^{V_l}-1$ as a label, retaining its possible witnesses $i$. A term survives only if every witness with $G_i=0$ is omitted, so in particular this component has $D\ne\varnothing$. On the complement of this condition its contribution to the full density vanishes. Apply \eqref{e:tree-output} with $k_0=1$. The map and its prescribed derivatives change by $O(\ee^{-cR^2})$. At $k=0$ the value and the $K$ derivative are unchanged. From here on $\Psi$ includes this correction. It is made before solving the equation.

\subsection{Differentiating a change of fields}\label{s:comm}
Use $\Delta$ for the divergence part of $D$ in the ordered coordinates. For the full frozen quadratic density $Z$ define
\begin{align}
\mathscr L f&=Z^{-1}[D,\mu_f]Z=\mathscr V f+\Delta f,\quad
\mathscr V=d_C+\{\log Z,\cdot\}_\Delta,\qquad
C_G=\tfrac12 G:\partial_Y^2 .\label{e:relD}
\end{align}
Indeed $Z$ is even, so $(-1)^{|f|}\{f,Z\}=\{Z,f\}=Z\{\log Z,f\}$ by \eqref{e:BVsign}. Only logarithmic derivatives of the quadratic symbol occur. For a polynomial insertion $f$ use the normalized generating function $\mathcal Q f$ with the source $\xi_0$ in \eqref{e:int}. At nonzero momenta \eqref{e:ordered} and Gaussian completion give
\begin{align}
\mathcal Q(\mathscr L f)&=\delta_{\rm src}(\mathcal Q f),&
\mathcal Q f&=(\ee^{C_G}f)(G\xi_0+M^\sharp\eta,\eta),
\qquad \delta_{\rm src}=d_C+d_{\rm src}.\label{e:Qcomm}
\end{align}
Indeed the denominator is killed by $\delta_{\rm src}$, with full covariance $N$ restored by $R'$ in \eqref{e:sourceexp}. The numerator is the pairing of $D(fZ)$ with the ordered exponential. Applied first to generators, \eqref{e:Qcomm} gives
\begin{equation}\label{e:linearV}
\mathscr V Y=\left.\delta_{\rm src}(M^\sharp\eta)\right|_{\xi_0=K(Y-M^\sharp\eta)},
\qquad \mathscr V\eta_i=(-1)^{|Y^i|}[K(Y-M^\sharp\eta)]_i .
\end{equation}
The differentiation precedes the substitution. Applied to $z_1z_2$ for generators $z_i$, the extra contraction in $\mathcal Q(z_1z_2)$ is constant. Comparing constant terms gives
\begin{equation}\label{e:crossC}
[C_G,\mathscr V]=-\Delta,\qquad [C_G,\Delta]=0 .
\end{equation}
For $Y^i\eta_j$ the surviving contraction is $(-1)^{|Y^i|+|Y^j|}C_G(Y^i(KY)_j)=(-1)^{|Y^i|}\delta^i_j$, using ordered transposition in the odd block. This is the negative of the divergence. On $YY$ the two contractions cancel by invariance of the free two-point function. On $\eta\eta$ both vanish. Since $\mathscr V$ has linear field coefficients, these tests determine the whole constant-coefficient second-order operator. The second commutator vanishes by constant coefficients. In the first test $GK=\id$ includes the zero mode by \eqref{e:logG}. In the $YY$ test a massless scalar contraction has a kernel killing constants at its other end. Its remaining singularity is locally integrable. This proves the identities on the entire lattice as identities of kernels.

Let $\mathfrak s$ denote the derivation on the flat jets obtained by applying $\delta_{\rm src}$ in \eqref{e:int} before substituting $\vartheta*\xi_0=K^cU-T_{\rm ph}^\sharp\zeta$. In particular
\[
\mathfrak s\zeta_i=(-1)^{|Y^i|}(K^cU-T_{\rm ph}^\sharp\zeta)_i,\qquad
\mathfrak s U=C\left.\delta_{\rm src}(T_{\rm ph}^\sharp\zeta)
\right|_{\vartheta*\xi_0=K^cU-T_{\rm ph}^\sharp\zeta}.
\]
In the term linear in the parameters on $U$, the ordered covariance identity from \eqref{e:freekin} moves $T_{\rm ph}^\sharp$ to the other end, giving $T_{\rm ph}U$. To see locality of the quadratic term, restore the auxiliary fields in \eqref{e:off}. Their block covariance is constant. The physical-to-physical block of $(d_C+V)^2=0$ gives $d_CT_{\rm ph}+T_{\rm ph}^2=-V_{{\rm ph},F} V_{F,{\rm ph}}$ in the ordered action. Moving $V_{F,{\rm ph}}$ to the other end of the covariance replaces $C$ by the auxiliary covariance. Thus the omitted block contributes only the pairing of the two auxiliary variations of the physical fields. These entries in \eqref{e:off} have no derivatives or translations. On an extra variable the pair consists of its dual and the inverse contact form applied to that variable. In particular $\mathfrak s^2=0$ by the source derivation and $\mathfrak s$ commutes with world sheet derivatives.

\begin{lemma}\label{l:heatcomm}
For the joint interpolation, $\mathscr L I_S^0a= I_S^0(\mathfrak s a)$. For bounded measurable coefficients on the right, interpret a scalar derivative by integration by parts in the heat kernel.
\end{lemma}
\begin{proof}
Fix the position $z$, write $J^*a=a(J_z^\gamma)$, $C_z=\tfrac12 V_z:\partial^2$ and $D_z'=-[C_z,\mathfrak s]$. Since the source displacement has no random legs, \eqref{e:linearV} and \eqref{e:crossC} give
\[
C_G J^*=J^*C_z,\qquad
\mathscr V J^*=J^*\mathfrak s,\qquad
\Delta J^*=-[C_G,\mathscr V]J^*=J^*D_z'.
\]
The field coefficients of $\mathfrak s$ are linear, so $D_z'$ has constant field coefficients and $[C_z,D_z']=0$. For $W_r=\ee^{-rC_z}$, $0\le r\le1$, ordinary convolution has variance $-rV_z$ on the scalar value. All other contractions form a finite sum. On smooth compactly supported scalar coefficients,
\begin{align*}
\frac{\dd}{\dd r}\big(W_{1-r}(\mathfrak s+rD_z')W_r\big)
&= W_{1-r}\big([C_z,\mathfrak s]+D_z'+r[C_z,D_z']\big)W_r=0,\\
\mathscr L J^* W_1
&=J^*(\mathfrak s+D_z')W_1=J^* W_1\mathfrak s .
\end{align*}
The endpoints follow by strong continuity on smooth coefficients. After moving scalar derivatives to the kernels, both sides at time one have $L^1$ kernels. Equality on smooth tests implies equality of the kernels almost everywhere. Integrate against $\vartheta_S$. Only nonnegative convolution times occurred.
\end{proof}

\subsection{The three projections}\label{s:projections}
One must distinguish the following maps on \eqref{e:CE}. Write $u_1=ab,\ u_2=\tilde a\tilde b$, and let
\[
\pi_{\le1}:\mathscr C\to\mathscr C/(c\tilde c),\quad
\pi_0:\mathscr C\to\mathscr C/(c,\tilde c),\quad
\pi_\circ:\mathscr C\to\mathscr C/(c,\tilde c,u_1,u_2)
\]
be the quotient maps. The last is a chain map. The first two are used in the scale and Ward equations, respectively. For $Y=R_h Z_{\rm f}-C Z_{\rm c}$, $F=D Z$ and a field-independent real factor $C$, \eqref{e:chain} implies
\begin{equation}\label{e:twoprojs}
\begin{aligned}
D_\circ\pi_\circ F&=0,\\
\pi_0 R_h F_{\rm f}-C\pi_0 F_{\rm c}
&=\pi_0 DY=\pi_0 D\pi_{\le1}Y .
\end{aligned}
\end{equation}
In the last expression take any lift, since $D$ removes at most one translation parameter. Also $\pi_0R_h F_{\rm f}$ depends only on $\pi_0 F_{\rm f}$.

\begin{lemma}\label{l:completion}
If $\pi_0 DZ=0$, there is a unique $\widehat Z$ with $D\widehat Z=0$ and $\pi_{\le1}\widehat Z=\pi_{\le1}Z$. If $\pi_{\le1}Y=0$ and the two densities satisfy this hypothesis, then $R_h\widehat Z_{\rm f}=C\widehat Z_{\rm c}$. For data through parameter degree $N$, keep $\pi_{\le1}\widehat Z=\pi_{\le1}Z$
through $N$ and require the part of $D\widehat Z$ with exactly one translation
letter to vanish through $N-1$. This determines $\widehat Z$ uniquely through
$N-2$. Closure and the stated transfer identity hold through $N-2$.
\end{lemma}
\begin{proof}
Write $DZ=c f+\tilde c\,g+c\tilde c\,h_2$, with translation-free coefficients. Then
\[
0=-\pi_0D^2Z=u_1 f+u_2 g
\quad\Longrightarrow\quad f=u_2 v,\quad g=-u_1 v,
\qquad d_C(c\tilde c)=c u_2-\tilde c\,u_1 .
\]
Indeed every monomial of $u_1f$ is divisible by $u_2$, whose variables are disjoint from those of $u_1$. This works coefficientwise for distributions. Hence
\[
\widehat Z=Z-c\tilde c\,v,\qquad D\widehat Z=c\tilde c\,w,\qquad
0=D^2\widehat Z\ \Longrightarrow\ u_1 w=u_2 w=0
\ \Longrightarrow\ w=0 .
\]
The last implication also gives uniqueness and applies to the closed difference $R_h\widehat Z_{\rm f}-C\widehat Z_{\rm c}$. For the truncated assertion, the coefficient of degree $j$ with one translation is determined using $D^2 Z$ through $j+1$. This treats $j\le N-1$. Applying the same argument to the remainder with two translations treats $j\le N-2$. The transfer preserves the parameter filtration.
\end{proof}

For the frozen symbol use weight at most two, first before taking the quotient by total derivatives. Write $E^g,P^g$ for the spaces of total degree $g$ with zero and one translation parameter, $J^g=(u_1,u_2)\cap E^g$, and $A^g=E^g/J^g$. For parameter count $q$ the number of dual legs is $q-g$. Each costs at least $3/2$. A charge parameter has weight $-1/2$ and a translation parameter weight $-1$. Hence
\[
w\ge\tfrac32(q-g)-\tfrac12(q+j)=q-\tfrac32g-\tfrac12 j,
\qquad j=\#\{c,\tilde c\}\ \text{present}.
\]
Thus $J^0,J^1$ have $q=2$ and $q\in\{2,3\}$, respectively. Each monomial here is divisible by precisely one of $u_1,u_2$, and only once. Replacing that factor by $-c$ or $-\tilde c$ in leftmost position gives inverse maps to
\begin{equation}\label{e:axisiso}
d_C:P^{-1}\xrightarrow{\sim}J^0,\qquad
d_C:P^0\xrightarrow{\sim}J^1 .
\end{equation}
Conversely $q\le1,2$ on the respective domains by the same bound. The substitution preserves weights, charges and spin and commutes with horizontal derivatives, so the isomorphisms descend to the quotient and the symmetry subspaces. Put
\begin{equation}\label{e:arrows}
\underbrace{E^{-1}\oplus P^{-1}}_{B^{-1}}
\xrightarrow{\ \pi_{\le1}\mathfrak s\ }
\underbrace{E^0\oplus P^0}_{B^0}
\xrightarrow{\ \pi_0\mathfrak s\ }
\underbrace{E^1}_{B^1}
\xrightarrow{\ \mathfrak s_\circ\pi_\circ\ }
\underbrace{A^2}_{B^2}.
\end{equation}
The first composition is $\pi_0\mathfrak s^2=0$, the second vanishes by the chain quotient. The kernel of $B\to A$ is
\[
0\longrightarrow P^{-1}\longrightarrow J^0\oplus P^0
\longrightarrow J^1\longrightarrow0 .
\]
It is exact. In the middle kernel first subtract the unique image accounting for the $J^0$ component, then use injectivity on $P^0$. This proves the identification in degrees zero and one. For a scalar multiplier $\lambda$ commuting with the arrows $\mathfrak s_B$, the same assertion holds for the corresponding two-row maps
\[
(z,h)\longmapsto
(\mathfrak s_B z,\lambda z-\mathfrak s_B h).
\]
Indeed a closed pair in the kernel has $z=\mathfrak s_B w$. Subtract the image of $(w,0)$, and use exactness once more on $h-\lambda w$. No division by $\lambda$ occurs.

\subsection{The two columns at the origin}
Use symmetric covariant jets with fixed order. In \eqref{e:arrows} replace the flat coefficient derivative by $u\nabla$, preserving the algebraic part and taking the symmetric ordering for the principal term. Let $r_u$ denote the resulting first arrow before taking the quotient by total derivatives. When two covariant derivatives are interchanged one has to include their curvature. The exact relation for the true densities is \eqref{e:twoprojs}. Put
\[
I_*a=\big(p_r I_{r,\{1,2\}}a\big)_r,\qquad
\|h\|_{C_u^1}=\|h\|_\infty+u\|\nabla h\|_\infty .
\]
Each component of $I_*$ is placed at every translate of the
corresponding central square without omissions. In this paragraph all output equations are read after $\pi_{\le1}$.

\begin{lemma}\label{l:two-columns}
In the activity norm, including one scale derivative at fixed inputs,
\begin{equation}\label{e:two-columns}
\begin{aligned}
D_h\Psi(0)h&=-I_* r_u h+O_{1,*}(u)\|h\|_{C_u^1},\\
D_{b_{\rm sc}}\Psi(0)k&=-I_* k+O_{1,*}(u)\|k\|_\infty .
\end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
For one center $j$ take $H_j$ in \eqref{e:realI}. Keep all contributions of that center together. With $\xi$ running over the field and dual coordinates, use left derivatives and write
\[
A_H=\mathcal C_{H_j}-\mu_{D H_j}=-\{H_j,\cdot\},\quad
a_\xi=A_H(\xi),\qquad A_H f=\sum_\xi a_\xi\partial_\xi f .
\]
The last equality holds because the difference is an even derivation acting on the coordinates only. In the ordinary part, with fine fields fixed denote the two noise kernels together by $\mathcal N_u$, the fine reference exponent with pulled-back dual variables by $V'_u$, and the exponent of the source comparison by $E_u$. Once divided by the output reference, the undifferentiated kernel and its first coordinate derivatives give
\begin{equation}\label{e:rawscore}
P_u^{\rm ker}=\mathbb E_{u,y}\ee^{E_u},\qquad
S_{u,\xi}=\mathbb E_{u,y}
\left[\ee^{E_u}\big(\partial_\xi\log\mathcal N_u+
\partial_\xi V'_u\big)\right].
\end{equation}
The logarithm denotes just the quadratic exponent. Physical derivatives act on the noise, dual derivatives on $V'_u$. These derivatives are taken before the division. In particular no derivative of the conditional mean, covariance or output denominator is added to \eqref{e:rawscore}.

At a fixed tangent point \eqref{e:newzero} gives $P_0^{\rm ker}=1$. Differentiation of the full Gaussian identity gives $S_{0,\xi}=\partial_\xi\log Z_{\rm fr}$. Thus $\sum_\xi a_\xi S_{0,\xi}=-\{H_j,\log Z_{\rm fr}\}=\{\log Z_{\rm fr},H_j\}$ by \eqref{e:Hsign}. For instance, with ordinary noise covariance $S$, interpolation $H$, and displacement $J\eta$, the linear part is
\[
-S^{-1}\big(y-B(Hy+J\eta)\big)
=-K_{\rm c}y+S^{-1}BJ\eta ,
\qquad S^{-1}(1-BH)=K_{\rm c}.
\]
For odd coordinates use the ordered transpose in \eqref{e:threecond}. For dual coordinates include the derivative of the quadratic dual term in $V'_0$, which restores the whole last covariance of \eqref{e:sourceexp}. The identities at nonzero frequency extend by the continuous, gapped kernel formulas. In the true ordinary term use the row preserving constants, $BH\id=\id$, to subtract the common center before multiplying by the noise precision. Its normal displacement and the extra derivative of the rescaling are covered by \eqref{e:TV-data}. The fluctuating term is one Gaussian row, the odd term has one extra leg and the dual term has a single differentiated row. Retain the position originally read by that row. Thus \eqref{e:TV-dens}, the Gaussian moment bounds and Lemma~\ref{l:sources} give
\[
\|P_u^{\rm ker}-1\|_w+\|S_{u,\xi}-S_{0,\xi}\|_w
\le C_L R^k u .
\]

For the cutoffs use the convention before \eqref{e:step-psi}. A derivative of an interior protection in a surviving configuration requires an omitted site. A derivative of the ordinary noise cutoff requires the large tail of that noise. These terms have the bound in \eqref{e:tree-output} with a strict gain. The same bound applies with $j_1=1$ if there is any further small label. For only new source positions outside $Q/3$, a detached nonempty component gives \eqref{e:purenew}. In the frozen expression a component joining them to a differentiated row inside $Q/8$ has a line crossing $cQ$ and hence costs $O_*(\ee^{-c'Q})$.

With the common final protection understood, the remaining first variation at $j$ is
\begin{align*}
-(D H_j)P_u^{\rm ker}-\sum_\xi a_\xi S_{u,\xi}
&=-\mathscr L I^0_{\{1,2\}} h_p
+O_*(u)\|h\|_{C_u^1}\\
&=-I^0_{\{1,2\}}(\mathfrak s h_p)+O_*(u)\|h\|_{C_u^1}.
\end{align*}
The first line uses \eqref{e:lifterr} and the second Lemma~\ref{l:heatcomm}. On returning to the manifold, the difference between the flat derivative and $u\nabla$ in the parallel frame is $O_*(u)\|h\|_{C_u^1}$. In taking a scale derivative compare the two kernels at fixed landing point as in Lemma~\ref{l:landing}, so $u\nabla h$ is not differentiated in space. The mixed displacement can add translation parameters and cannot remove them. Thus one may project $\mathfrak s h_p$ before lifting the result. Projecting $H_j$ before applying $D$ would lose the derivative of $c\tilde c$. Multiplication by $k$ gives only $-(I_{r,\{1,2\}}k)_j P_u^{\rm ker}$, apart from \eqref{e:red}. Multiplying by $p_r$ after grouping and taking both radii proves \eqref{e:two-columns}.
\end{proof}

At fixed $\sigma=b_{\rm sc}+r_u h$, the sum of the leading terms is $-I_*\sigma$. Hence the terms depending on $h$ cancel, including their scale derivatives. This cancellation takes place in the activity norm before the quotient by total derivatives.

\section{An inverse on all supports}\label{s:all-support}
We first work on the infinite lattice. In a neighborhood of a given $s$ use a fixed $Q$ in the covering norm, with $9/10\le r/Q\le11/10$ for each of the two radii $r$. Freeze the omission weight at the middle of a sufficiently small interval. Use supports, omissions and centers as indices throughout. At a switch the common index set contains every radius on either side. The weights of the two other radii are identically zero near the switch. The terms in the formula for the map vary through their scalar weights and the smooth truncations of the actual kernels. There is no differentiation of a choice of connected components.

Here are details about the change of norms. Use $Q_*(s)=C_L q^6$ in every smooth cutoff depending on $Q$, and the individual integer radius $r$ for the support decisions of Section~\ref{s:actual-density} and \eqref{e:step-psi}. For a short matrix row reserve the entire indicated buffer, whether or not some of its entries vanish. For a square in \eqref{e:lists} keep its specified stencil when its coefficient becomes zero. A central output has a separate center and radius index. A union that happens to have the same shape may be kept in the other columns. Dropping a zero coefficient then has no effect on a choice elsewhere.

Some individual factors read a sum over both radii. This occurs for the difference of noise cutoffs in Section~\ref{s:change} and for $\ee^{V_l}-1$ in \eqref{e:red}. For each such factor $F_i$ use an independent choice of support about its site $i$. Before testing intersections, use the identity
\begin{equation}\label{e:bufferchoice}
F_i=\sum_\rho p_\rho F_i,\qquad
\operatorname{supp}_{\rm assigned}(p_\rho F_i)=C_{3\rho}(i),
\qquad \max_r (2r+Q/10)<3\min_\rho \rho ,
\end{equation}
and keep the same $F_i$ in every summand. The last inequality follows from the ratios above. A displaced row reads centers at distance at most $r+Q/10$, then a square of radius $r$. For a flux the distance to a center is bounded by the fixed spline range. Both sets of arguments therefore fit, even when $\rho$ is the smaller radius. The choices exclude one another since they contain $i$. They preserve the absolute sum of the bounds for $F_i$, with a fixed increase in the number of covering balls. In particular one never tests intersections against the union of the two \emph{available} support labels when only one has positive weight.

In particular $q_0$ in \eqref{e:Fcancel} bounds path lengths in an estimate. Use the larger reserved neighborhood of radius $r/4$ in the intersection tests, including for a path whose first label has no incoming activity. Give such a label its own radius with weights $p_r$. A path uses this radius once. For $k$ separate choices write $\omega_{\mathbf i}=\prod_{\nu=1}^k p_{\nu,i_\nu}$, where each distribution can also be one of the switches in \eqref{e:finiteG} or \eqref{e:powav}. On a common interval,
\[
\sum_{\mathbf i}\omega_{\mathbf i}=1,\qquad
\sum_{\mathbf i}\dot\omega_{\mathbf i}=0,\qquad
\sum_{\mathbf i}|\dot\omega_{\mathbf i}|
\le\sum_{\nu=1}^k\sum_i|\dot p_{\nu,i}|\le C_L k q^5 .
\]
For the support choices $k\le C_L(1+\mathcal N)$, with $\mathcal N$ as in \eqref{e:weight-pre}. Before summing the choices take the common cover bound for both radii. Increasing the polynomial degree there by one still gives \eqref{e:tree-output}, since $(1+x)^{b+1}\ee^{-x}$ is bounded. For \eqref{e:finiteG} one differentiates a single matrix before using the derivative of the Gaussian density. No decomposition of that density into a mixture is used. No estimate divides by $p_r$.

Give the norm in \eqref{e:acts} the additional indices $Q,R$. On overlapping sufficiently short intervals we may arrange $9/10<Q'/Q<11/10$ and $(R'/R)^2<2$ in either order. Each ball of radius $Q'$ is covered by nine balls of radius $Q$ with connected union containing it. The same covering works for the ball in the outer supremum. Taking $a_1>9a_0,\ b'_1>2b'_0$ in \eqref{e:weights-act} gives
\[
\begin{aligned}
N_Q(S)&\le9N_{Q'}(S),\\
\|K\|_{a_0,b'_0;Q,R}
&\le9\|K\|_{a_1,b'_1;Q',R'}.
\end{aligned}
\]
The pullback between field balls preserves the supremum of the coefficients. Thus a solution that is a one-step output lies in both of the weaker spaces with the same order of smallness. To compare derivatives, pull back to one fixed field ball before comparing the two solutions.

\subsection{Eliminating the other supports}
We use the full norm \eqref{e:acts} for local estimates.
For the plane equation and its inverse we work in the closed
subspace
\[
\mathcal A_{\rm tr}
 =\{K:\|K\|_{a,b'}<\infty,\quad
 K_{\alpha+z}=\mathsf t_z K_\alpha\
 \text{for all }\alpha,\ z\in\Z^2\}.
\]
Here $\mathsf t_z$ translates all sites, including the root,
the omissions and the positions in the field and source
arguments. It carries along the central index and the order
of the odd factors. Translation is isometric by the change
of variable $x\mapsto x+z$ in \eqref{e:acts}, so the fixed
subspace is closed. This condition restricts only dependence
on the absolute lattice position and leaves the prescribed
degrees and symmetries in force. The fields themselves need
not be constant. The coefficient sections on the target
are used at every site.

Each orbit has exactly one label with $o_\alpha=0$.
Put $B_Q=\mathcal B_Q(\{0\})$ and
$m_Q(S)=|S+B_Q|$. For every $x$ the admissible shifts
are precisely $z\in x+B_Q-S$. Thus, by summing
nonnegative terms,
\[
\|K\|_{a,b'}=
\sum_{\alpha:\,o_\alpha=0}
m_Q(S_\alpha)
\ee^{aN_Q(S_\alpha)+b'R^2|I_\alpha|}
\|K_\alpha\|_w.
\]
Split off the central columns $c$ of the two radii without
omissions, keeping even a column of weight zero. Denote the
remaining columns by the subscript $n$. For the central
coefficients $f_r$ at zero, including any radius weights
already present, we obtain
\[
\|K_c\|_{a,b'}=
\sum_r (2r+2\lfloor Q\rfloor+1)^2
\ee^{aN_Q(C_r)}\|f_r\|_w
\asymp Q^2\sum_r\|f_r\|_w .
\]
Indeed $r\asymp Q$ and $1\le N_Q(C_r)\le9$.
This counts an entire orbit. A single isolated label
has no such multiplicity.

To see that the plane equation preserves this space,
shift fine sites by $Lz$ and coarse sites by $z$.
By \eqref{e:blocks} and \eqref{e:horizref},
\[
B_{L,e}\mathsf t_{Lz}=\mathsf t_z B_{L,e},
\qquad b(x+Lz)=b(x)+z,\qquad
(x+Lz)-L(j+z)=x-Lj ,
\]
where $b(x)$ is the block index. Make all support and
root choices in relative coordinates, averaging over ties.
The masks, cutoff tests and conditional kernels then agree
after relabelling the variables. Intersections and connected
components translate with their labels. The absolute bound
\eqref{e:tree-output} permits this change of indices also
in the differentiated sums. With the target data fixed,
\[
\begin{aligned}
\Psi(\mathsf t_{Lz}K)
&=\mathsf t_z\Psi(K),\\
D_K\Psi(\mathsf t_{Lz}K)[\mathsf t_{Lz}F]
&=\mathsf t_z D_K\Psi(K)[F].
\end{aligned}
\]
At fixed labels a scale derivative of $\Psi$ or of its
linearization obeys the same rule. Thus $\Psi$ maps its
domain in $\mathcal A_{\rm tr}$ into $\mathcal A_{\rm tr}$,
and its derivative preserves the corresponding directions
there. The central projection, the degree projections and
the changes of radius labels all preserve this condition.
Put
\begin{equation}\label{e:KK}
T_*=D_K\Psi(0)=
\begin{pmatrix}T&B\\ C&D\end{pmatrix},\qquad
I_*=\binom{I_c}0,\qquad
T_c=(p_r T_{rr'})_{r,r'} .
\end{equation}
Here $T_{rr'}$ is the one-input conditional integral with the input on $C_{r'}$ and output on $C_r$. Sum over its center using \eqref{e:horizop}, with $h=2$ for a summed density. Keep the full old dual substitution, restrict the new source positions to $C_{r/3}$ and multiply by one $\chi_{C_r}$. Use the ordinary term with no omissions or other labels. Then
\begin{equation}\label{e:KKerr}
T-T_c,\ C=O_{1,*}(u),\qquad B,\ D=O_{1,*}(1).
\end{equation}
Indeed $2r'\le Lr/4$ and the supports of the indicated new positions fit inside $C_r$. Omitted sites, any other ordinary label, and a group of new positions outside the inner region are estimated by \eqref{e:tree-output} and Lemma~\ref{l:sources} as in \eqref{e:two-columns}. The full estimate on one input gives the bounds on $B,D$.

Split $D=D_0+D_++E$. In $D_0$ use the ordinary single input without omissions or new sources. In $D_+$ allow a nonempty set of new sources and no other labels. Then $D_+$ strictly increases parameter degree, $D_+=O_{1,*}(1)$, $E=O_{1,*}(u)$. For $D_0$ we need a bound uniform in $u$. The ordinary marginal is a probability. For an odd generator the substituted mean costs at most $w/2$ and the random term at most $w_0\le w/2$, by the minor estimate before \eqref{e:odd-total}. The product costs at most the original weight. Each dual leg costs at most $L^{e_i-2}$ in row sum. The scalar factor for degree $q'$, including $j$ translation letters, obeys
\[
L^{h+(q'+j)/2}\prod_i L^{e_i-2}
=L^{h-d_*}\le L^{A_0^{\rm ord}}
\]
by \eqref{e:jetbudget}. Each residue sum of the mask is $L^{-2}$. The radii have total weight one. A contribution to $D_0$ requires
\[
C Q N_Q(S)\ge\diam S>Lr/4,\qquad N_Q(S)>c L .
\]
For a fixed output ball one needs at most $C L^2$ input balls by \eqref{e:shortcover}. Thus, with $a=a_0$ in \eqref{e:acts},
\[
\|D_0\|\le C L^{A_0^{\rm ord}+2}
\sup_{m>cL}\ee^{a C-a(1-C/L)m}
\le C' L^{A_0^{\rm ord}+2}\ee^{-c'L}<\tfrac13 .
\]
Here $L$ was chosen before $w$. We used the undifferentiated probability and minor bounds only in this inequality. With $d$ the last retained degree, define
\begin{equation}\label{e:other-inv}
\begin{aligned}
N_0&=(1-D_0)^{-1},&
N_1&=\sum_{i=0}^d(N_0D_+)^i N_0,\\
N&=(1-N_1E)^{-1}N_1=(1-D)^{-1},&
N-N_1&=N_1 E N=O_{1,*}(u).
\end{aligned}
\end{equation}
In fact $\|N_0\|\le3/2$, $N_1=O_*(1)$, $\|N_1E\|\le1/2$, and $\dot N=N\dot D N$. On a shifted degree interval take $d$ to be its length.

\subsection{A row on all supports}
Let $j$ take the two adjacent integer values bracketing $\beta_*\log_L R$ with smooth weights $\alpha_j$ chosen by the same switch as for the radii. Write an overline for their average. The weights have sum one, are nonnegative, and their first derivatives have bounded absolute sum. On the coefficient of engineering weight $v$ put
\begin{equation}\label{e:powav}
\begin{aligned}
b&=L^j,\qquad R^{\beta_*}/L\le b\le L R^{\beta_*},&
M_0&=L^{h-v}\mathsf H^M_{s_0},\\
S_{U,j}&=\sum_{i=0}^{j-1}U^i,&
(M_0-1)\bar S_{M_0}&=\overline{M_0^j}-1.
\end{aligned}
\end{equation}
In formulas with no bundle indicated write $M=M_0$. In this section the low coefficients are taken before the quotient by divergences.

For a root at zero and an input $f$, let $f^p$ denote the same function in the ambient variables $Y=(y-p)/u$ at the fixed point $p$. Extend the integrand by zero outside the field balls. Express its dual variables in the scaled convention of \eqref{e:jets}. Use a smooth function $\chi_{\rm d}$ with value one on $[0,1]$ and zero on $[2,\infty)$. Define
\begin{equation}\label{e:linear-row}
\begin{aligned}
A_{b,p}^0 f(X)&=\sum_{v\le h}b^{h-v}
[\mathcal P_{b,S} f^p(X)]_v,\\
(A_{*,j}K)(p)&=\sum_{\alpha:\,o_\alpha=0,\ I_\alpha=\varnothing}
\chi_{\rm d}\big(\diam S_\alpha/(c_0 Q_*^2)\big)
A_{b,p}^0 K_\alpha(0),\\
\bar A_*&=(\bar A_c,\bar A_n)=\sum_j\alpha_j A_{*,j}.
\end{aligned}
\end{equation}
The row reads the unique representative with root zero
in each retained orbit. Use $Q_*=C_L(1+|s|)^6$, with $c_0$ fixed and small. The row is a linear map on activities. A test of their densities will be defined separately. For each fixed $l$, in the norm $\|a\|_{C_u^l}=\sum_{m=0}^l\|u^m\nabla^m a\|_\infty$,
\begin{equation}\label{e:rowbound}
\|\bar A_*\|_{\rm act\to C_u^l}
+\|\bar S_M-1\|_{\infty\to C_u^l}=O_{1,*}(1).
\end{equation}
All tested supports fit in a square of radius $C Q^2$, so \eqref{e:twosigns} holds. Take derivatives of the kernel at fixed ordinary input coordinates. They act on its mean, covariance, frames and the finite coefficient table. The moment argument in \eqref{e:extractnorm} and \eqref{e:TV-dens} costs a polynomial in $Q,\log b$ before the factors $b^{h-v}$. The rooted sum is bounded by \eqref{e:acts}. In $\bar S_M-1$ each power contains at least one positive variance kernel. Differentiate its first factor, and use $\|M^i\|\le L^{i A_0^{\rm ord}}$ for the other steps. A scale derivative can select one further factor.

For $G_*=\left(\begin{smallmatrix}1-T_*&I_*\\\bar A_*&-\bar S_M\end{smallmatrix}\right)$, the equation $G_*(K,\sigma)=(F,a)$ is exactly
\begin{equation}\label{e:elim}
\begin{aligned}
K_n&=N(F_n+C K_c),& T_e&=T+BNC,\quad A_e=\bar A_c+\bar A_n N C,\\
G_e\binom{K_c}\sigma
&=\binom{F_c+B N F_n}{a-\bar A_n N F_n},&
G_e&=\begin{pmatrix}1-T_e&I_c\\ A_e&-\bar S_M\end{pmatrix}.
\end{aligned}
\end{equation}
In particular $\|T_e-T_c\|+\|A_e-\bar A_c\|_{\to C_u^l}=O_{1,*}(u)$ since $T-T_c=O_{1,*}(u)$ by \eqref{e:KKerr}, while $T_e-T=BNC$ and $A_e-\bar A_c=\bar A_nNC$ each contain $C$. The second entry of the right side has no such factor.

\subsection{Several steps at one tangent point}
We compare each product of \(1\le m\le j+1\) central steps with one frozen integral. In particular no intermediate choice of base point has to be differentiated. Use an arbitrary list of radii \(r_0,\ldots,r_m\). Fix \(p=\pi(y_0)\) from the final configuration and use one parallel frame there. Write \(P,Q_{\rm n}\) for its tangent and normal projections. On the protected square the ordinary variable \(U=(y-p)/u\) satisfies
\[
\|U\|_\infty\le C Q R,\qquad
\|\nabla U\|_\infty+\|Q_{\rm n} U\|_\infty\le C R .
\]
Use shortest coordinate paths for the first inequality. For the normal component use $\|u^{-1}n(y)-Q_{\rm n}U\|_\infty\le C u Q^2 R^2=o(R)$. Extend by nearest coordinate projection on the square for the following estimate. Put $b=L^k$ and choose a nearest lattice point $l(x)$ to $x/b$. The scalar tangent rows need not be positive. Since $\nabla_x H_b\id_{\rm const}=0$, \eqref{e:splineH} gives
\begin{align*}
|H_b U(x)|&\le \sum_i|H_b(x,i)|\,\|U\|_\infty\le C\|U\|_\infty,\\
|\nabla H_b U(x)|
&\le\sum_i|\nabla_x H_b(x,i)|\,|i-l(x)|_1\|\nabla U\|_\infty
\le (C/b)\|\nabla U\|_\infty .
\end{align*}
On the normal block the row sum in absolute value is at most $L^{-2k}$. Thus the mean $m_k$ of a translated intermediate square obeys
\begin{equation}\label{e:mid-mean}
\|m_k\|_\infty\le C Q R,\qquad
\|\nabla m_k\|_\infty+\|Q_{\rm n}m_k\|_\infty
\le C R(L^{-k}+L^{-2k}).
\end{equation}
Rows from the original protected square may instead be set to zero outside its inner third. The displacement after $k$ scales divided by $L^k$ is bounded by the fixed spline diameter. The input square has scaled radius at most $11Q/(10 L)$. The change is therefore at most $C_L^{1+k}QR\ee^{-c_L Q}$ by the exponential row estimates. Here and in \eqref{e:mid-mean} we take $k\ge1$.

Use $\sharp$ for the ordered opposite row. Independence of successive fluctuations gives
\begin{equation}\label{e:mid-G}
\Gamma_{L^k}=\sum_{i=0}^{k-1}H_{L^i}\Gamma_L H_{L^i}^{\sharp},
\qquad H_1=1 .
\end{equation}
On the ordinary block the first term bounds every marginal below by $c_L\id$, while each diagonal entry in the sum is at most $C_L k$. The two odd rows have absolute sums at most $2^{-i}$. Apply them to a Gram factorization of $\Gamma_L$ and take the orthogonal sum over $i$. Both squared lengths are bounded by $\|\Gamma_L\|\sum_{i<k}4^{-i}\le\tfrac43\|\Gamma_L\|$. Choose $w_0,w$ to include this bound. Use final lattice units for the exponential weight of a composite
row. Indeed, for sites $x_0,\ldots,x_k$ along a path,
\[
 |x_0/L^k-x_k|
 \le\sum_{i=0}^{k-1}L^{i+1-k}|x_i/L-x_{i+1}|.
\]
Thus a fixed small exponential rate in these units needs at most the
one-step rate in each factor. Use the same rescaling on the two paths
in \eqref{e:mid-G}, including the intervening covariance.
By \eqref{e:jointmean}, the cost for each designated row or displacement
is at most $C_L^{1+k}$, allowing for the choices of steps at fixed degree. Since $k=O(\log R)$, these costs are $O_*(1)$.

For a fixed small $\epsilon_0>0$, let $\mathcal E_k$ be the event that all intermediate variables in the square are within $\epsilon_0 R$ of their means. By the one-dimensional Gaussian tail bound applied to their coordinates,
\begin{equation}\label{e:midgood}
\Pr(\mathcal E_k^c)\le C_L Q^2\exp(-c_L R^2/k).
\end{equation}
By \eqref{e:mid-mean}, for large $L$, the nearest-neighbor differences and normal coordinates there are each bounded by $C(\epsilon_0+C/L)R+O(u Q^2 R^2)$. Choose the constants so the protections equal one on a neighborhood of the event. Any fixed polynomial moment on its complement is negligible to every fixed power of $u$, by Cauchy--Schwarz and \eqref{e:midgood}.

\begin{lemma}\label{l:outside-in}
Set $f_0=f$, $f_i=T_{r_i r_{i-1}} f_{i-1}$, and $\mathfrak F_{k,p}=L^{kh} F_{L^k,S,p}$ with the origin and frames just specified. The fixed-field coordinates for the scale derivative are those of \eqref{e:TV-dens}. Then
\begin{equation}\label{e:outside-in}
\|f_m\|_w=O_{1,*}(1)\|f\|_w,\qquad
\|f_m-\chi_{C_{r_m}}\mathfrak F_{m,p} f^p\|_w
=O_{1,*}(u)\|f\|_w .
\end{equation}
\end{lemma}
\begin{proof}
In the first bound the degree-preserving step costs $C_L$ on a square. The other steps cost $P=C_L R^a$ and can occur at most $d$ times. A derivative designates one more step. Consequently
\[
\|f_i\|_w+\|\partial_s f_i\|_w
\le C_L^{1+i}(1+i)^{d+1}(1+P)^{d+1}\|f\|_w .
\]
Set $Z_0=f_m$, $Z_k=\chi_{C_{r_m}}\mathfrak F_{k,p} f_{m-k}^p$ for $1\le k\le m$. The comparison in Lemma~\ref{l:sources} gives $Z_0-Z_1=O_{1,*}(u)\|f\|_w$. Inside $Z_k$, replace $f_{m-k}^p$ by one frozen step on $f_{m-k-1}^p$ at the same $p$, using zero outside the intermediate square and deleting its protection and ball indicator. The innermost function still vanishes outside its own balls.

Move the formal displacement onto the intermediate density as in \eqref{e:weakshift}. Take all its derivatives before dividing the estimates according to $\mathcal E_k$. On $\mathcal E_k$ use the comparison of \eqref{e:TV-dens} at the original $p$, since the entire intermediate square is within $C u Q R$ of $p$. Each derivative on the intermediate density costs a fixed Gaussian moment. The difference is bounded by $O_{1,*}(u)\|f_{m-k-1}\|_w$, with the derivative on this input bounded by the first estimate. On the complement the real step is bounded by that estimate. The frozen step is bounded by $P(1+\|U\|)^a\|f_{m-k-1}\|_w$, after increasing $P,a$, by the Gaussian normalization and the odd minor bound. Apply \eqref{e:midgood}. This comparison never differentiates an intermediate measurable function in its ordinary arguments.

Write $b=L^k$ and let $P_r$ restrict to the translated intermediate square. After the replacement, the mean row, covariance, displacement and dual row of the composite integral are
\begin{equation}\label{e:complete-P}
\begin{aligned}
&H_L P_r H_b,\qquad
\Gamma_L+H_L P_r\Gamma_b P_r^\sharp H_L^\sharp,\\
&H_L P_r J_b^\eta(\gamma)
+J_L^\eta(\gamma_b)P_r\mathbf B_b^\sharp,\qquad
\mathbf B_L^\sharp P_r\mathbf B_b^\sharp .
\end{aligned}
\end{equation}
These follow by testing against a plane wave and an odd monomial. The final ordinary density and its designated derivatives are integrable, so this test identifies their integrals against every bounded measurable input. Interpolate every $P_r$ simultaneously to $P_r+\theta(1-P_r)$, $0\le\theta\le1$. The covariance remains bounded below by the first term on the ordinary block. The odd Gram estimate still holds. In \eqref{e:complete-P} a $\theta$ derivative puts $1-P_r$ next to a
one-step row $H_L$, $J_L^\eta$ or $\mathbf B_L^\sharp$, or its opposite.
In intermediate lattice units the tested centers are within
$11Q/(10L)+O_L(1)$ of the square center, whereas even the inner
third has radius at least $3Q/10$. For fixed large $L$ and then large
$Q$, this one step therefore crosses a buffer of width $cQ$.
Use its exponential tail first, then the unweighted bounds for the
remaining factors. Equation \eqref{e:density-interp} gives a cost
$O_*(\ee^{-c_L Q})$. At $\theta=1$ the four expressions equal those of dilation $Lb$ by \eqref{e:mid-G} and \eqref{e:jointmean}. The translation is $Lx_b+x_L$, which has mask $q_{Lb,S}$ by \eqref{e:horizref}. We have proved $\|Z_k-Z_{k+1}\|_w=O_{1,*}(u)\|f\|_w$. Summing over $k$ proves the lemma. The same bound holds for the weighted sum of paths since their weights sum to one and the total variation of their derivatives is $O_*(1)$.
\end{proof}

\subsection{The contact term at an integer displacement}
In the next two arguments \(b=L^j\) is as in \eqref{e:powav}. We will use distinct splines for a physical row and for its center. In one coordinate let \(m=m_{\rm spl}\) be even, \(\chi_m\) the centered spline and \(q_{b,m}\) the law of the sum of \(m\) independent uniforms on \(\{0,\ldots,b-1\}\), centered at zero. Set
\[
W_m(z)=(2\sinh(z/2)/z)^m,\qquad p_k=[z^k]W_m(z)^{-1}.
\]
For $x\in\Z$ we claim the finite identity
\begin{equation}\label{e:physical-spline}
b q_{b,m}(x)=\sum_{k=0}^{m-2}p_k b^{-k}
\chi_m^{(k)}(x/b).
\end{equation}
In fact, with $w_i=x+b(m/2-i)$, expanding $(1-X^b)^m(1-X)^{-m}$ gives
\[
b q_{b,m}(x)=b^{1-m}\sum_{i=0}^m(-1)^i\binom mi
\id_{\{w_i\ge m/2\}}\binom{w_i+m/2-1}{m-1}.
\]
The binomial polynomial vanishes at the integers $0\le w_i<m/2$. Hence the indicator may be replaced by $\id_{\{w_i>0\}}$. Using $v=\ee^z-1$,
\begin{align*}
\sum_{k<m}p_k\frac{w^{m-1-k}}{(m-1-k)!}
&=[z^{m-1}]\ee^{wz} W_m(z)^{-1}
=\Res_{z=0}\frac{\ee^{(w+m/2)z}}{(\ee^z-1)^m}\dd z\\
&=[v^{m-1}](1+v)^{w+m/2-1}
=\binom{w+m/2-1}{m-1}.
\end{align*}
Since $p_{m-1}=0$, substitution and the convolution formula
\[
\chi_m(y)=\sum_{i=0}^m(-1)^i\binom mi
(y+m/2-i)_+^{m-1}/(m-1)!
\]
give \eqref{e:physical-spline}, including the knots. In two coordinates write $W(\partial)=W_m(\partial_1)W_m(\partial_2)$ in the real differential convention, and let $z=x/b$, $|l|\le C Q^2$ and $d\le m-3$. Taylor expansion along $l/b$ in the product of the two identities gives
\begin{equation}\label{e:spline-shift}
\begin{aligned}
b^2 q_b(x+l-bi)&=\sum_{k=0}^d b^{-k}
[\ee^{l\cdot\partial}W(\partial)^{-1}]_k\vartheta(z-i)+E_i,\\
\sum_i\ee^{a|z-i|}|E_i|
&\le C_{a,d,m}(1+|l|)^{d+1} b^{-d-1}.
\end{aligned}
\end{equation}
The maximum translation derivative is $d+1\le m-2$. As $|l|/b<1$, only a bounded number of supports meet the segment. The inverse spline in this formula is the one in the contact part of \eqref{e:jets}.

\subsection{Expansion on a positive ordinary marginal}
\begin{proposition}\label{p:large-read}
For a central column $f$, a fixed shift of the exterior degree, and the final protected configurations,
\begin{equation}\label{e:large-read}
\left\|\chi_{C_r}
(b^hF_{b,S,p}f^p-I_S^0 A_{b,p}^0 f)\right\|_w
\le C_LQ^a(1+R)^{2A_0^{\rm ord}+2} b^{-1/2}\|f\|_w .
\end{equation}
The bound includes one scale derivative with $j$ fixed. In $I_S^0$ we retain the entire function of the common tangent constant.
\end{proposition}
\begin{proof}
Polarize the original dual legs and parameters as in \eqref{e:jetbudget}. Extract their common factor $b^{-d_*}$ and put
\[
A=A_0^{\rm ord},\quad a_*=h-d_*\le A,\quad
\delta=b^{-1/2},\qquad z=x/b .
\]
First take $a_*\ge0$, $D=2a_*$. For an offset $l$ in the input square use \eqref{e:rowmean} and \eqref{e:spline-shift}. Replace the joint mean row for the physical field of weight $e_i$ by the following polynomial in $0\le\theta\le\delta$, truncated at degree $D$,
\begin{equation}\label{e:theta-row}
\begin{aligned}
&\theta^{2e_i}\big(\ee^{l\cdot\theta^2\partial}
W(\theta^2\partial)U^i\big)(z)\\
&\quad+\kappa_i\theta^{4-2e_i}
\big(\ee^{l\cdot\theta^2\partial}W(\theta^2\partial)^{-1}
(K^c U-T_{\rm ph}^\sharp\zeta)^i\big)(z).
\end{aligned}
\end{equation}
For extra fields use the second line with $\kappa_i$ removed and the corresponding field in place of the parenthesis. A dual leg with its prefactor already extracted uses only the translation and inverse spline. No new parameter in $U,T_{\rm ph}^\sharp\zeta$ receives a second scaling. At $\theta=\delta$ the error of each row, measured with a small exponential weight about $z$, is at most $C Q^a\delta^{D+1}$. Indeed the first line is the integral Taylor expansion at $z+(l+v)/b$, and the second uses \eqref{e:spline-shift}. The spline orders in \eqref{e:orders} cover the derivatives in this calculation.

Write $M_\theta$ for the part acting on the random coarse fields. With all fine rows expanded about the same $z$, use the covariance
\begin{equation}\label{e:sigtheta}
\Sigma_\theta=C_b|_{\rm in}-M_\theta G M_\theta^\sharp .
\end{equation}
With the exact rows this is the conditional covariance by \eqref{e:logscale}. At zero only the common tangent scalar value remains in the ordinary random mean. Its covariance is at most $-2$ in the convention of \eqref{e:twosigns}. All ordinary random rows start varying at order at least two. Hence, writing the superscript ${\rm b}$ for the ordinary block,
\[
\Sigma_0^{\rm b}\ge c_0\id,\qquad
\|\Sigma_\theta^{\rm b}-\Sigma_0^{\rm b}\|
\le C Q^a\delta^2=o(1),\qquad
\Sigma_\theta^{\rm b}\ge(c_0/2)\id .
\]
Here the logarithmic growth of $G$ is integrable against the exponential rows. The straight segment from the endpoint to the exact marginal has the same lower bound after decreasing $c_0$. This uses positivity only for the actual finite ordinary matrices. For odd $G$, put the square root of the absolute value of its Fourier symbol on each side of its polar decomposition. The singularity of the absolute value is integrable. This gives bounded Gram vectors at each site. Apply the rows of $M_\theta$ and take the direct sum with the vectors for $C_b$, putting the minus sign on one side. The odd random rows and untouched odd mean rows are bounded by $C Q^a\delta$. Thus \eqref{e:minor} applies with fixed $w_0,w$ also on these segments.

Denote the normalized conditional integral on these rows by $D_z(\theta)$. Move formal displacements onto the density. For an ordinary Gaussian density $P(m,C)$,
\[
\partial_C[H]P=\tfrac12(H:\partial_m^2)P,\qquad
\partial_\theta P=(\dot m\cdot\partial_m+
\tfrac12\dot C:\partial_m^2)P .
\]
The dots here denote \(\theta\)-derivatives. Each derivative brings at most one ordinary exterior field because the mean is linear and the covariance independent of that field. An untouched constant affects only the center of the density. Odd derivatives remove a bounded number of designated legs. The bounds on inverse covariance and Gaussian moments give
\[
\sup_{\theta\le\delta}\|\partial_\theta^{D+1}D_z(\theta)\|_w
\le C Q^a(1+R)^{D+1}\|f\|_w .
\]
The comparison to the exact rows introduces at most one additional ordinary field times $C Q^a\delta^{D+1}$. A scale derivative at fixed integration coordinates costs at most another $C Q^a(1+R)$ by \eqref{e:TV-dens}. Therefore for the chosen original type and the fixed displacement $x$,
\begin{equation}\label{e:long-taylor}
\left\|b^h F_{b,x}f^p-b^{a_*}\sum_{i=0}^D
\delta^i[\theta^i]D_z(\theta)\right\|_w
\le C Q^a(1+R)^{2A+2} b^{-1/2}\|f\|_w ,
\end{equation}
since $b^{a_*}\delta^{2a_*+1}=b^{-1/2}$. If $a_*<0$, use the empty sum. The same bound follows from $a_*\le-1/2$, \eqref{e:rowmean}, \eqref{e:spline-shift} and \eqref{e:mid-G}. In taking the coefficient sum the ordinary variables are fixed, so there is one minor bound for all untouched odd legs.

\step{Taking the weight before contraction}
At this input type write
\[
\widetilde P=(\mathcal W_{C_b|_{\rm in}} f^p)(\mathcal L^\gamma),
\qquad
G_t(z)=\big(\mathcal W_{-V_z}[\widetilde P]_{d_*+t}\big)(J_z^\gamma),
\qquad 2t=0,1,\ldots,2a_* .
\]
Here $t$ is a weight index. In these symbols the ordinary scalar value is kept as an argument. We have
\begin{equation}\label{e:beforeW}
[\theta^{2t}]D_z(\theta)=G_t(z),\qquad
\|\partial_z^\alpha G_t\|_w\le C Q^a
(1+R)^{\lfloor t\rfloor+|\alpha|}\|f\|_w .
\end{equation}
To prove the equality, test on a plane wave times an odd monomial and fixed old source terms. Contract first by $C_b|_{\rm in}$, then by $-V_z$ on the scaled jets. A second contraction of two random rows contributes $-M_\theta G M_\theta^\sharp$, so their sum gives \eqref{e:sigtheta}. The deterministic displacement contributes only to the mean. The power of $\theta$ is attached before contracting the two legs and survives the contraction. The scalar-value contraction is a positive-time convolution by \eqref{e:twosigns}. All other contractions use at least one polynomial leg. Both coefficient functionals are finite measures on the original ordinary arguments, so equality of the Fourier transforms proves the assertion.

There are at most $\lfloor t\rfloor$ ordinary factors of positive weight. A $z$-derivative differentiates both ends of each covariance and the shifts, hence acts by total differentiation before contraction and adds at most one ordinary factor. The moment bound proves \eqref{e:beforeW}. For one scale derivative add one to the exponent of $1+R$.

\step{Averaging the actual center}
Take $X_b$ with law $q_{b,S}$ and an independent $U$ with density $\vartheta_S$. Write $Z=X_b/b$. Equation \eqref{e:horizref} gives
\[
Z+U/b\ \stackrel{\rm law}=U,\qquad
W_S(D)^{-1}=\sum_{l\ge0} P_l(D)
\]
where the sum denotes the formal homogeneous expansion. For $k=\lfloor a_*-t\rfloor+1$,
\begin{equation}\label{e:inverse-center}
\mathbb E G_t(Z)=\sum_{l<k} b^{-l}\mathbb E(P_l(\partial)G_t)(U)
+O\big(b^{-k}\sup\|\nabla^k G_t\|_w\big).
\end{equation}
In each summand replace $U$ by $Z+U/b$ in law. Expand in $U/b$ through order $k-1-l$. The coefficient at order $a<k$ is
\[
\sum_{l=0}^a P_l(D)\frac{\mathbb E(U\cdot D)^{a-l}}{(a-l)!}
=[W_S^{-1}W_S]_a=\id_{\{a=0\}} .
\]
The remainder has the stated bound by compact support. When $\mu\notin S$, the coefficient of $\partial_\mu$ in $P_1$ is $+1/2$ from the mean $-1/2$. In particular the evenness of the physical spline in \eqref{e:physical-spline} does not cancel this term.

Multiply \eqref{e:inverse-center} by $b^{a_*-t}$. Then $a_*-t-k\le-1/2$, $\lfloor t\rfloor+k\le A+1$, and the retained powers are $b^{h-(d_*+t+l)}$. Summing by total weight recovers $W_S(\mathcal D)^{-1}\widetilde P$ followed by $I_S^0$, precisely \eqref{e:linear-row}. Combining \eqref{e:beforeW}, \eqref{e:inverse-center} and \eqref{e:long-taylor} proves \eqref{e:large-read}.
\end{proof}

\subsection{The four estimates for the central columns}
We distinguish the approximation of the long product from the three short compositions. For $|x|\le R^m$, $m$ fixed, put $p'=\exp_p(ux)$. In comparing the extractions at $p,p'$, keep the physical ambient coordinates of the input, including its odd variables. Parallel transport only the output tensor indices. At $U=(\Phi_s(z^0)-p)/u$, the two mean vectors of the ordinary variables are
\[
m_0=\id x,\qquad m_1=\id(p'-p)/u,\qquad
m_1-m_0=u\id\int_0^1(1-v)\,
\partial^2\exp_p(vux)[x,x]\,\dd v .
\]
Here the last derivative includes the isometric embedding. The equality for $m_0$ follows from preservation of constants and $K^c\id=0$ on tangent scalars. The differences of frame projections and covariance entries, including the common term $\sigma_b\mathbf J$, are $O_*(u)$. The bounds persist under any fixed number of $x$-derivatives and one scale derivative. On the straight interpolation of the ordinary data use \eqref{e:twosigns}, and on odd covariances take weighted direct sums of the two Gram systems. Derivatives select a bounded number of legs. By \eqref{e:density-interp}, including the differentiated moments on the same finite square, this proves
\begin{equation}\label{e:change-p}
\left\|\partial_x^\alpha\big(A_{b,p}^0 f(x)-
\Pi_{p'\to p} A_{b,p'}^0 f(0)\big)\right\|
\le C u R^a\|f\|_w .
\end{equation}
The estimate includes the multipliers $b^{h-v}$. In applying it under $I_S^0$, take $m$ larger than the growth exponent of the mean on the protected square. The positive scalar kernel absorbs the omitted tail, including any of the fixed polynomial moments. Equations \eqref{e:lifterr}, \eqref{e:outside-in} and \eqref{e:large-read} then give, writing $A_{j,c}=A_{*,j}|_c$,
\begin{equation}\label{e:long}
\begin{aligned}
\|T_c^j-I_c A_{j,c}\|
&\le C Q^a R^{2A_0^{\rm ord}+2-\beta_*/2}+C u R^k\\
&= C Q^a R^{-2A_0^{\rm ord}-22}+C u R^k=o(1).
\end{aligned}
\end{equation}
The sum over the two initial columns contributes a fixed factor. The intermediate weights sum to one, and each output takes its own weight.

For the other three estimates use \eqref{e:threefree}. To justify those identities with the actual finite windows, let $P$ restrict the intermediate lattice to its square. Use $C_b=G+\sigma_b\mathbf J$ as a matrix of entries only. In the order of the three compositions, the required covariances are, up to $O_*(\ee^{-c_L Q})$ per entry,
\begin{equation}\label{e:short-three}
\begin{aligned}
J_{z+x}P\Gamma_L P^\sharp J_{z+x}^\sharp-V_z
&=-D_L V_{(z+x)/L}D_L^\sharp+\sigma_L\mathbf j,\\
\Gamma_L+H_L P C_b P^\sharp H_L^\sharp
&=C_{bL}|_{\rm in},\\
J_z P C_b P^\sharp J_z^\sharp-V_z&=\sigma_b\mathbf j .
\end{aligned}
\end{equation}
Indeed setting $P=1$ gives \eqref{e:threecov}. Each difference has a row crossing the buffer, multiplied by at most a logarithm in distance and a polynomial in $\log b$. The same reasoning with a polynomial in positions works for the mean and designated jet rows. The first and last compositions integrate only the ordinary scalar value after contraction, with lower bounds $2+\sigma_L,\sigma_b$. All other ordinary arguments are polynomial. In the second composition the whole final ordinary marginal is positive by \eqref{e:twosigns}. Hence interpolation between the two endpoints costs the same exponential error by \eqref{e:density-interp}, even with the fixed derivatives.

For $T_c I_c$, use \eqref{e:midgood} at one step to compare the input lift to its frozen value, then compare the kernel at the final base point. For the other compositions keep the external variable $|x|\le1$.
Whenever the flat convolution translates it by $t$, apply \eqref{e:change-p}
at $x+t$ on $|t|\le R^m/2$, with $m$ fixed and sufficiently large.
Take the derivatives before the split. By \eqref{e:extractnorm}, \eqref{e:rowbound}
and the tail estimate in the proof of Lemma~\ref{l:landing}, the complementary
integral is bounded by $C_L R^k\exp(-cR^{2m}/(1+\log b))$, including
the retained derivatives and weights. At the extraction step all ordinary site variances are at most $C(1+\log b)$. Thus the part outside distance $\epsilon_0 R$ from the mean in any of the tested sites costs at most
\[
C Q^a R^k\exp(-c R^2/(1+\log b)).
\]
As for \eqref{e:midgood} take the derivatives before restricting the integral. On the remaining region the protections equal one and the single-step comparisons \eqref{e:lifterr} and \eqref{e:TV-dens} hold at the common $p$. In \eqref{e:threefree} replace each flat scalar convolution by \eqref{e:realheat} and use \eqref{e:almostheat} for the power $j$. The factor $b^{h-v}$ commutes with the single-step coefficient multiplier. The derivatives in $x$ at zero give the scaled covariant estimates, since lower orders in the change of frame cost nonnegative powers of $u$. After summing the intermediate radii we get
\begin{equation}\label{e:short}
\|T_c I_c-I_c M\|
+\|A_{j,c}T_c-M A_{j,c}\|_{\to C_u^l}
+\|A_{j,c}I_c-M^j\|_{\to C_u^l}=O_{1,*}(u).
\end{equation}

\subsection{A two-sided inverse}
\begin{proposition}\label{p:augment}
The map $G_*$ of \eqref{e:elim} is invertible on the
product of $\mathcal A_{\rm tr}$ and the space of
continuous low coefficients. For each fixed $l$ it satisfies
\begin{equation}\label{e:full-inv}
\begin{aligned}
\|G_*^{-1}\|&=O_{1,*}(1),\\
G_*^{-1}\binom0a&=\binom{I_* a}{(M-1)a}+O_{1,*}(u)\|a\|,\\
(0,1)G_*^{-1}\binom Fa&=(M-1)a+\mathcal B_e F+e,\\
\mathcal B_e F&=A_e F_c+\big(A_e B-(M-1)\bar A_n\big)N F_n,\\
\|\mathcal B_e\|_{\to C_u^l}&=O_{1,*}(1),\qquad
\|e\|_{C_u^l}=O_{1,*}(u)(\|F\|+\|a\|).
\end{aligned}
\end{equation}
All estimates other than the assertion of continuity also hold on bounded measurable low coefficients with sup norm.
\end{proposition}
\begin{proof}
The translation rules above apply separately to
$D_0,D_+,E$ by their label tests, hence also to the
series in \eqref{e:other-inv}. The lift $I_*$ repeats
its output at all translates, while \eqref{e:linear-row}
reads at zero. Thus \eqref{e:elim} acts on the stated
spaces. For a central product $U$ let $U_0$ be its
action on the two coefficients at zero, with the sum
norm. If $c_1Q^2$ and $c_2Q^2$ are the two comparison
factors above, then
\[
\|U K_c\|_{a,b'}
\le c_2 Q^2\|U_0\|\sum_r\|f_r\|_w
\le(c_2/c_1)\|U_0\|\|K_c\|_{a,b'} .
\]
We apply this comparison once to the whole product.
A central lift or a central row alone contributes at
most the corresponding factor $c_2 Q^2$ or
$(c_1 Q^2)^{-1}$ in converting norms.
Both factors are $O_*(1)$.
Choose $P=C R^a\ge1$ to bound the required powers $T_c^i$, their first scale derivatives, and $u^{-1}(T_e-T_c)$ with one scale derivative. This is possible by \eqref{e:outside-in} and \eqref{e:elim}. Group each product according to the number of appearances of $T_e-T_c$. Then for $m\le j+1$,
\[
\|T_e^m-T_c^m\|\le P\sum_{i=1}^m\binom mi (uP^2)^i
\le m uP^3\ee^{muP^2}=O_*(u).
\]
The derivative can select $2i+1$ factors, giving the same bound with a larger $P$. Thus \eqref{e:long}, \eqref{e:short} and \eqref{e:rowbound} give
\[
\begin{aligned}
U&=I_c A_e-\overline{T_e^j}=o(1),&
V&=A_e I_c-\overline{M^j}=O_{1,*}(u),\\
X&=T_e I_c-I_c M=O_{1,*}(u),&
Y&=A_e T_e-M A_e=O_{1,*}(u).
\end{aligned}
\]
For $V,Y$ the estimates use the output norm $C_u^l$. Define
\[
H_e=\begin{pmatrix}\bar S_{T_e}&I_c\\ A_e&M-1\end{pmatrix}.
\]
Direct multiplication gives
\begin{align}
G_e H_e-1&=
\begin{pmatrix}U&-X\\ A_e\bar S_{T_e}-\bar S_M A_e&V\end{pmatrix},
\nonumber\\
H_e G_e-1&=
\begin{pmatrix}U&\bar S_{T_e}I_c-I_c\bar S_M\\-Y&V\end{pmatrix}.
\label{e:two-products}
\end{align}
For the remaining two entries use, for example,
\[
A_e S_{T_e,j}-S_{M,j} A_e
=\sum_{i=1}^{j-1}\sum_{k=0}^{i-1}M^k Y T_e^{i-1-k}.
\]
The other entry has $T_e^k X M^{i-1-k}$ in the sum. In the average $A_e$ stays fixed with both step counts, so the double sum includes their mixed terms. Each averaged norm is $O_{1,*}(u)$. Both products in \eqref{e:two-products} are within $1/2$ of the identity for small $u$, giving a left and a right inverse. They coincide. The bound follows from $\|H_e\|=O_*(1)$, and $\partial_s G_e^{-1}=-G_e^{-1}\dot G_e G_e^{-1}$. If the low table is empty the same proof uses only the upper left blocks.

Apply the two identities separately to the required column and row. With $e_2=(0,1)^t$,
\begin{align*}
G_e^{-1}e_2-\binom{I_c}{M-1}
&=G_e^{-1}(1-G_eH_e)e_2=G_e^{-1}\binom{X}{-V},\\
e_2^tG_e^{-1}-(A_e,M-1)
&= e_2^t(1-H_e G_e)G_e^{-1}=(Y,-V)G_e^{-1}.
\end{align*}
In particular neither error contains $U$. To restore $K_n$ in the column use $NC I_c=O_{1,*}(u)$. In the row, \eqref{e:elim} gives exactly
\[
A_e(F_c+BNF_n)+(M-1)(a-\bar A_n N F_n)
=(M-1)a+\mathcal B_e F .
\]
The smooth error in \eqref{e:full-inv} follows by bounding $(Y,-V)G_e^{-1}$ on the two arguments on the left. The substitutions $A_e\mapsto\bar A_c$ and $N\mapsto N_1$ in $\mathcal B_e$ cost $O_{1,*}(u)$ by \eqref{e:other-inv}. In general the term $-a$ is only continuous.
\end{proof}

\subsection{Solving for the multiplier}
Here the background unknown and the output of $\Psi$ are both taken in $\pi_{\le1}$. Extend the input by zero on the discarded monomials. This is independent of the extension since $R_h$ preserves the ideal $(c\tilde c)$ and multiplication by the other factors preserves it as well. The $D$ in $\mathcal C_{H_+}$ is applied to the full symbol as in Lemma~\ref{l:two-columns}.
For finite changes of variables take the background
$h$ in the real form of Section~\ref{s:change}.
Differentiate first in real directions at such a
background, then extend those derivatives by complex
multilinearity. Increments of positive formal parameter
degree use the prescribed finite expansions. No finite
complex displacement of an ordinary argument of a
cutoff is used.
Use a continuous $a\in\ker J_{\rm div}$ and $h\in C_u^1(B^{-1})$, with
\[
d=\|a\|_\infty+\|h\|_{C_u^1}\le c u^\alpha,\qquad 0<\alpha<1,
\qquad y=(K,\sigma),\qquad b_{\rm sc}=\sigma-r_u h.
\]
\begin{proposition}\label{p:local-solve}
Among pairs $y=(K,\sigma)$ with
$K\in\mathcal A_{\rm tr}$ and
$\|y\|\le u^{\alpha/2}$ the equations
\begin{equation}\label{e:exactaug}
K=\Psi(K,h,b_{\rm sc}),\qquad
\bar A_*K-\bar S_M\sigma=a
\end{equation}
have a unique solution. It is real and equivariant for real equivariant data. Put $F_0=\Psi(0)$, $e=\sigma-(M-1)a$. For any of the fixed orders $l\ge1$,
\begin{equation}\label{e:local-read}
\begin{aligned}
\|K-I_*a\|+\|e\|_{C_u^l}&=O_{1,*}(u+d^2),\\
\|e-\mathcal B_e F_0\|_{C_u^l}&=O_{1,*}((u+d)^2),\\
\bar b:=P_u b_{\rm sc}
&=(M-1)a-P_u r_u h+P_u\mathcal B_e F_0+O_{1,*}((u+d)^2).
\end{aligned}
\end{equation}
A first derivative of each error with respect to the data is $O_{1,*}(u+d)$. The actual exponent in the multiplier on every sufficiently large compatible periodic lattice is $-\mathcal U(\bar b)$.
\end{proposition}
\begin{proof}
Define
\[
\mathcal N(y,h)=\Psi(K,h,\sigma-r_u h)-T_*K+I_*\sigma,\qquad
\mathcal F(y)=G_*^{-1}\binom{\mathcal N(y,h)}a .
\]

Since $\Psi$ and the lift preserve the plane condition,
Proposition~\ref{p:augment} implies that $\mathcal F$
takes values in the same product space.
Multiplication by $G_*$ gives $y=\mathcal F(y)$ if and only if \eqref{e:exactaug} holds. Set $r=\|y\|+\|h\|_{C_u^1}$. In \eqref{e:nonlin} choose the exponent strictly below $\alpha/2$. The derivative of $\mathcal N$ at zero is zero in $K$, $D_{b_{\rm sc}}\Psi(0)+I_*$ in $\sigma$ and $D_h\Psi(0)-D_{b_{\rm sc}}\Psi(0)r_u$ in $h$. By \eqref{e:two-columns} and integration along a segment,
\begin{align*}
\|\mathcal N-F_0\|&\le P(ur+r^2),&
\|D_{y,h}\mathcal N\|&\le P(u+r),\\
\|\mathcal F(0)\|&\le P'(u+d)\le u^{\alpha/2}/2,&
\|D_y\mathcal F\|&\le P'(u+2u^{\alpha/2})\le1/2 .
\end{align*}
Here $P,P'$ denote possibly different $C R^k$. The first line holds also after a scale derivative. The contraction theorem and implicit differentiation give
\[
\begin{aligned}
\|y\|&\le2\|\mathcal F(0)\|=O_*(u+d),\\
\|\dot y\|&\le \|(1-D_y\mathcal F)^{-1}\|\,\|\partial_s\mathcal F(y)\|
\le 2P''(u+d),\\
\mathcal N(y,h)-F_0&=O_{1,*}((u+d)^2).
\end{aligned}
\]

At each further differentiation the term containing the highest derivative of $y$ has the same left factor $1-D_y\mathcal F$. The other terms have norm $O_*(1)$ by \eqref{e:nonlin} and induction. This includes one mixed scale derivative. Uniqueness gives equivariance and reality. Since $K$ itself is a one-step output it belongs to the stronger space of Proposition~\ref{p:sums}. At a change of radii work on the common weaker space.

Let $P_\pm$ restrict either index set to their intersection and let $i_\pm$ be the two inclusions by zero extension from this intersection. In a neighborhood of the switch only the common radius is active. There Section~\ref{s:all-support} gives
\[
\begin{aligned}
(1-i_\pm P_\pm)\Psi_\pm(K_\pm)&=0,\\
P_+\Psi_+(i_+K)&=P_-\Psi_-(i_-K),&
\bar A_{*,+}i_+K&=\bar A_{*,-}i_-K .
\end{aligned}
\]
Indeed each output with an exclusive central label contains its own $p_r=0$. A union of the same shape in a different column is retained on both sides. For a common input, all nonzero terms therefore have the same support tests and weights. Applying the first identity to a fixed point and then using uniqueness on the common space identifies the two solutions throughout this neighborhood.

Now insert $(\mathcal N,a)$ in \eqref{e:full-inv}. The bounds for $K-I_*a$ and $e-\mathcal B_e F_0$ are, respectively,
\[
P\big(u\|a\|+\|F_0\|+(u+d)^2\big),\qquad
P\big(u(\|\mathcal N\|+\|a\|)+(u+d)^2\big).
\]
The data derivatives follow from $D_{a,h}(\mathcal N-F_0)=O_{1,*}(u+d)$. As $J_{\rm div}$ is parallel and respects weights, $J_{\rm div}(M-1)a=0$. The coefficient derivative in $r_u h$ multiplies a monomial of $h$ by the scalar variation $\mathfrak s X$. A monomial of degree $-1$ with $q$ parameters has $q+1$ dual legs. Its weight bound excludes a derivative of a dual leg, of an odd field or of a scalar field. Indeed already the lightest dual has weight $3/2$, and each additional pair of a parameter and a dual costs at least $1/2$. The scalar variation has either an undifferentiated odd field or one first scalar derivative. None of these terms contains a field derivative read in \eqref{e:Jdiv}. Thus $J_{\rm div}r_u$ has order zero and
\[
J_{\rm div}b_{\rm sc}=J_{\rm div}e-J_{\rm div}r_u h\in C_u^1 .
\]
Apply \eqref{e:red} and then $P_u=1-\mathcal D_u J_{\rm div}$ to obtain the assertions on the multiplier. This operation differentiates only $J_{\rm div}b_{\rm sc}$.
\end{proof}

\section{Passing to finite periods}\label{s:period}
Let $\Lambda_i=\Z^2/\Gamma_i$, $\Gamma_0\subsetneq\Gamma_1$, with compatible spin signs and target holonomies. The covering group acts equivariantly on all the data. Use the entire parameter table for periodic spin in both directions and the physical density for every spin structure. Write $L\Lambda_i=\Z^2/L\Gamma_i$, and put
\begin{equation}\label{e:new-period}
n=\min_{\gamma\in\Gamma_1\setminus\Gamma_0}|\gamma|_\infty,\qquad
\min_{\gamma\in\Gamma_1\setminus\{0\}}|\gamma|_\infty\ge P_{\min},
\qquad P_{\min}/(Q(1+|s|)^2)\longrightarrow\infty .
\end{equation}
For example $Q(1+|s|)^4$, rounded up, is allowed. For a cylinder closed in the time direction take
\[
\Gamma_0=\Z(N,0),\qquad
\Gamma_1=\Gamma_0+\Z(k,T),\qquad
n=\min_{\substack{a,b\in\Z\\ b\ne0}}\max\{|aN+bk|,|bT|\}\ge T .
\]
This bound holds even for $T>N$. It uses that the spatial period is already present on the cylinder.

\begin{lemma}\label{l:one-period}
For $0<\delta<1/20$ retain supports of diameter $<\delta n$ in $\Lambda_0$ and project once per orbit onto $\Lambda_1$. Denote this map by $P_{10}$ and its analogue with $Ln$ by $P_{10}^{\,f}$. For small data in the stronger norm of Proposition~\ref{p:sums},
\begin{equation}\label{e:new-period-step}
\|P_{10}K\|_{a,b'}\le\|K\|_{a,b'},\qquad
\|\Psi_{\Lambda_1}(P_{10}^{\,f}K)-P_{10}\Psi_{\Lambda_0}(K)\|_{\rm out}
\le C R^k\ee^{-c n/Q}.
\end{equation}
The second estimate includes the prescribed data derivatives and one scale derivative.
\end{lemma}
\begin{proof}
Every nonidentity deck transformation moves each point of $\Lambda_0$ by at least $n$. Choose a lift of a test ball. Since $2Q+\delta n<n$, a retained orbit meeting the ball has exactly one lift meeting the chosen ball. Its connected cover projects to a connected cover, and no points in the support are identified. In the embedding $\iota$ the target transport permutes the ambient blocks. With the spin sign it takes each ordered odd monomial to another such monomial up to sign. Thus the absolute coefficient sum and the ordinary supremum are unchanged. This proves the first estimate by \eqref{e:acts}.

For a connected term let $\mathcal N$ be its sum of output cover costs as in \eqref{e:tree-output} and $\mathcal M=\sum N_Q(S)$ the sum for its fine inputs. Suppose that
\[
C Q\mathcal N<\epsilon n,\qquad
C Q\mathcal M<\epsilon L n,\qquad
0<\epsilon<\delta/10 .
\]
Fix one lift and successively lift adjacent pieces along a spanning tree of intersections. Walks in the ball covers have lengths at most $C Q\mathcal N+C Q\mathcal M/L$ in coarse units, by \eqref{e:shortcover}. A disagreement between two lifts would give a closed walk representing a new period. Its length would be less than $n$. Thus the lifts are consistent, including the inverse paths, exclusion tests and witnesses of \eqref{e:Vl}. An old period can occur in the walk, with the same transport in each calculation. The covers only bound distances. They introduce no exclusions. The field-independent factor in \eqref{e:step-psi} is outside both expansions.

Match a term if either calculation supplies the short covers. Average any unspecified choice of a root over its local candidates. The matched terms then have equal coefficients. For the remaining terms use the spare exponential in \eqref{e:tree-output} for $\mathcal N$, and choose $\tau>0$ with
\[
(a_1+4)C/L+\tau<a_0 .
\]
This allows a further factor $\ee^{\tau\mathcal M}$ in the sum for the second class in \eqref{e:threeE}. The unpaired sums are bounded by $C R^k(\ee^{-c n/Q}+\ee^{-c L n/Q})$. The support tests are fixed at the actual periods. The same proof works after differentiation.
\end{proof}

\begin{proposition}\label{p:period-family}
There is a unique family exponentially close to the projections of the solution of \eqref{e:exactaug}, at each refinement, such that
\begin{equation}\label{e:period-solution}
K_\Lambda=\Psi_\Lambda(K_{L\Lambda}),\qquad
\|K_{\Lambda_1}-P_{10}K_{\Lambda_0}\|_{\rm der}\le C R^k\ee^{-c n/Q}.
\end{equation}
Here $\|\cdot\|_{\rm der}$ includes the prescribed derivatives. The solution satisfies, for $Z_\Lambda=\mathcal Z_*(K_\Lambda)$ and $U_\Lambda=\mathcal U_\Lambda(\bar b)$,
\begin{equation}\label{e:period-exact}
c_{u,\Lambda}^{-1}\pi_{\le1}R_h Z_{L\Lambda}
=\pi_{\le1}\ee^{U_\Lambda} Z_\Lambda .
\end{equation}
\end{proposition}
\begin{proof}
Start with a solution on the covering lattice. Set $U_j'=P_{10,j}K_{L^j\Lambda_0}$, $\Psi_j=\Psi_{L^j\Lambda_1}$, and $d_j=\Psi_j(U'_{j+1})-U'_j$. By Lemma~\ref{l:one-period}, $\|d_j\|_{\rm der}\le P\ee^{-cL^j n/Q}$. For a finite $m$ set $K_m^{[m]}=U_m'$, $K_j^{[m]}=\Psi_j(K_{j+1}^{[m]})$ for $j<m$. Then $E_j=K_j^{[m]}-U_j'$ satisfies
\[
E_j=d_j+\int_0^1D_K\Psi_j(U'_{j+1}+v E_{j+1})E_{j+1}\,\dd v .
\]
Every differentiated product in the integral contains $E_{j+1}$ or a derivative of it. While $\|E_{j+1}\|_{\rm der}\le1$ and the segment stays in the ball of \eqref{e:nonlin}, its norm is at most $P_1\|E_{j+1}\|_{\rm der}$ with $P_1=C R^k\ge P,1$. Since $P_1\ee^{-c(L-1)n/Q}\le 1/2$, descending induction gives
\[
\|E_j\|_{\rm der}
\le P\ee^{-c L^j n/Q}+2P P_1\ee^{-c L^{j+1} n/Q}
\le 2P\ee^{-c L^j n/Q}.
\]

By \eqref{e:new-period} this bound is $o(u^A)$ for each fixed $A>0$, so both restrictions hold at the preceding layer. Two successive depths differ by $d_m$ at depth $m$. Reusing the segment estimate gives
\begin{align*}
\|K_0^{[m+1]}-K_0^{[m]}\|_{\rm der}&\le P_1^{m+1}\ee^{-cL^m n/Q},\\
\sum_{i\ge m}P_1^{i+1}\ee^{-cL^i n/Q}
&\le P_1^{m+1}\ee^{-cL^m n/Q}\sum_{i\ge0}2^{-i}.
\end{align*}
The limit and all the prescribed derivatives therefore converge locally uniformly. It satisfies the recurrence and lies in the stronger space by one application of $\Psi$. For two solutions with the same exponential proximity the difference is bounded by $C P_1^m\ee^{-c' L^m n/Q}$ for all $m$, hence vanishes.

Apply this first to the plane and then to a cylinder. In either order projections coincide on sets of diameter less than $\delta$ times the shortest final period. The remaining discrepancy is bounded with $a_1-a_0>0$ in \eqref{e:acts}, since $\diam S\le C Q N_Q(S)$. Uniqueness on the final quotient identifies both results with the direct projection followed by the limit. Equation \eqref{e:period-exact} follows from \eqref{e:step-psi}, \eqref{e:red} and Proposition~\ref{p:local-solve}. The scalar $c_{u,\Lambda}$ is unchanged by data variations. This proof uses neither division by a partition function nor vanishing of $\bar b$.
\end{proof}

\subsection{One differentiation of the full density}
In \eqref{e:acts} first use the stronger weights and include up to $l$ final derivatives $u\partial_{y_j}$, taking the absolute sum over the differentiated positions. Denote this norm by $\|\cdot\|_{+,l}$. Applying \eqref{e:nonlin} once to \eqref{e:period-solution} gives, with $\mathcal D$ any of the fixed data and scale variations,
\begin{equation}\label{e:smooth-end}
\begin{aligned}
\|K_\Lambda\|_{+,l}&\le P(u+d),\\
\|\mathcal D K_\Lambda\|_{+,l}+
\ee^{\eta n/Q}\|\mathcal D(K_{\Lambda_1}-P_{10}K_{\Lambda_0})\|_{+,l}&\le P .
\end{aligned}
\end{equation}
For the difference insert $\Psi_{\Lambda_1}(P_{10}^f K_{L\Lambda_0})$. The comparison of lifts adds only a fixed polynomial in $\mathcal N$ to \eqref{e:tree-output}. In the other difference use \eqref{e:period-solution} at $Ln$, without final derivatives there. On reducing $a,b'$ slightly define the family norm
\begin{equation}\label{e:fam}
\|V\|_{\rm per}=\sup_\Lambda\|V_\Lambda\|_{a,b'}
+\sup_{10}\ee^{\eta n/Q}\|V_{\Lambda_1}-P_{10}V_{\Lambda_0}\|_{a,b'} .
\end{equation}
The first supremum includes the local limit, the second all indicated coverings. We reserve a smaller $\eta>0$ for each of a fixed number of operations. The cut on supports in the second term may also include $N_Q(S)<\tau_0 n/Q$ for fixed $\tau_0>0$, with an arbitrarily small loss of support weight and a corresponding choice of $\eta$.

Write $e^N$ for all common factors of \eqref{e:density}, including the source exponent. At a periodic spin define
\begin{equation}\label{e:mark-J}
\begin{aligned}
Z&=\ee^N\sum_{\mathcal A}^{\rm disj}
\prod_{\alpha\in\mathcal A}K_\alpha\prod_{i\notin I(\mathcal A)}G_i,
&\quad\mathcal J V&=\pi_0\mathcal Z_*'(K)V,\\
C_k&=[D,\mu_{\mathcal U(k)}],
& B_{k,U}&=[C_k,\mu_U],\qquad U=\mathcal U(\bar b).
\end{aligned}
\end{equation}
All operations use the ordered product, with an auxiliary letter on the left for an odd insertion. The commutator is graded. The latter $B_{k,U}$ is multiplication since $D$ has order two.

\begin{lemma}\label{l:marks}
There are families of activities $W,G(k)$, the second linear in $k$, satisfying
\begin{equation}\label{e:one-mark}
\begin{aligned}
\mathcal J W&=\pi_0 DZ,&
\mathcal J G(k)&=\pi_0(C_k+\tfrac12 B_{k,U})Z,\\
\|\mathcal D W\|_{\rm per}&\le P,&
\|\mathcal D G(k)\|_{\rm per}&\le P\|k\|_\infty .
\end{aligned}
\end{equation}
Here and below the derivative in the estimate on an operator holds its argument fixed.
\end{lemma}

\begin{proof}
The support estimate following \eqref{e:truncnoise} leaves a strip of width $1/2$ inside the boundary of the field ball. In this strip the corresponding component of the change $V_b$ vanishes by its protection. The positive-degree derivatives and multipliers do not enlarge support. Multiply \eqref{e:period-exact} by $\ee^{-U}$ in the quotient. The entire sum $\pi_{\le1}Z$ vanishes on the strip. Since $\pi_0 D=\pi_0 D\pi_{\le1}$, we can differentiate inside the balls and extend the result by zero with no boundary term. We make no support assertion here about the coefficient of $c\tilde c$. For the individual activities use \eqref{e:smooth-end} inside the balls.

The parameter derivative $d_C$ selects one summand of $N$ or one activity. In the divergence a derivative in a dual coordinate at $j$ is paired with one field derivative at the same $j$. The two derivatives can select at most two local summands of $N$. If both select activities, they select the same one by disjointness. Use the two rules separately. Apply $\pi_0$ only afterwards. In $C_k$, one derivative has already hit $\mathcal U(k)$, and in the second commutator the two local multipliers intersect.

If an ordinary field derivative hits $G_i$ require $i\notin I(\mathcal A)$. With $\nabla_j=u\partial_{y_j}$ use
\begin{equation}\label{e:new-om}
\nabla_j G_i=-(\nabla_j q_i)G_i+\ee^{-q_i}\nabla_j g_i^0 .
\end{equation}
In the first term leave $G_i$ in the product. In the second put $i$ in the omitted set. By \eqref{e:penalty}, $q_i\ge c_g s_i^2$. On the support of $\nabla_jg_i^0$ and its derivatives, $s_i\ge R$. Take $b'<c_g/4$ with $2C_* L^{-2}<b'$, possible by the order of choices in \eqref{e:weights-act}. Since $M_u=\ee^{s^2}$, even the whole-ball bounds give
\[
\ee^{b'R^2}\|\mathcal D\nabla^\beta(\ee^{-q_i}\nabla_jg_i^0)\|_\infty
\le C\exp\big(-(c_g-b')R^2+C(1+|s|)^2\big)
\le C\ee^{-c R^2}.
\]

Whenever an additional ball of size $C Q$ is used to define a support below, assign radius $C\rho$ and weight $p_\rho$ as in \eqref{e:bufferchoice}, increasing the fixed $C$ if necessary. Sum over $\rho$ after forming the insertion. An already registered central square keeps its own radius and weight. This rule concerns support decisions, not the norms.
Take such a ball $T$ about the selected position containing all the local roots involved, all possible $i$ in \eqref{e:new-om}, and the readings for their protections. In case only an activity was selected use its registered root, or a symmetric average over its sites. Include this choice in the label. Define
\[
\mathcal A_T=\{\alpha\in\mathcal A:S_\alpha\cap T\ne\varnothing\},\quad
S'=T\cup\bigcup_{\alpha\in\mathcal A_T}S_\alpha,\quad
I'=I_{\rm new}\cup\bigcup_{\alpha\in\mathcal A_T} I_\alpha .
\]
Here $I_{\rm new}$ is empty except in the last term of \eqref{e:new-om}. Form one insertion on $(S',I')$ from the selected local multipliers and the activities in $\mathcal A_T$, with their indicated derivatives. All other activities avoid $S'$ by their original disjointness. Conversely, every family avoiding $S'$ can be attached, with no change to any decision, in particular to the test $i\notin I(\mathcal A)$. This gives the desired bijection with terms of $\mathcal J$. It takes only one collection of intersecting activities.

With no old omissions in $T$ insert \eqref{e:protect} at the required interior positions. Outside that protection either a remaining $G_i$ or the differentiated cutoff in \eqref{e:new-om} vanishes. The gradients annihilate the common scalar mode and the normal terms are bounded on the protected set. Thus each specified root costs $P$, times $\|k\|_\infty$ if present. With an old omission use the spare omission weight $\ee^{-(b'_1-b')R^2}$ to absorb $\ee^{C(1+|s|)^2}$. The unselected activities meeting $T$ have sum bounded by
\[
\exp\!\left(\sum_{S_\alpha\cap T\ne\varnothing}
\ee^{aN_Q(S_\alpha)+b'R^2|I_\alpha|}\norm{K_\alpha}_w\right)
\le \exp\big(C\|K\|_{+,l}\big)\le \exp\big(P(u+d)\big).
\]
Here $T$ has a cover of bounded size. If the test ball meets the support through $S_\alpha$, sum first over that activity. At most $C Q^2N_Q(S_\alpha)$ choices of center remain, absorbed by the spare cover exponent. This proves the local bound since $N_Q(S')\le C+\sum_{\mathcal A_T}N_Q(S_\alpha)$. For \eqref{e:fam}, pair short terms as in Lemma~\ref{l:one-period}. Replace their factors one at a time by \eqref{e:smooth-end}, and estimate the long terms with the remaining cover exponent. A fixed number of derivatives selects only a fixed number of factors in these estimates.
\end{proof}

\subsection{What passes through the quotient}
Insert $Y=Y_0+cY_c+\tilde cY_{\tilde c}+c\tilde cY_{c\tilde c}$ with translation letters on the left. By \eqref{e:Ddef},
\[
\pi_0 DY=\partial Y_0-u_1Y_c-u_2Y_{\tilde c}.
\]
Here $\partial$ is the field part after the sign change \eqref{e:orderedall}, so the tensor sign in \eqref{e:Ddef} has already been included. Although $\pi_0$ is not a chain map, the right side depends only on $\pi_{\le1}Y$. The order of $D$ gives, by differentiating with respect to $v$,
\begin{align}
\ee^{-vU}D\ee^{vU}
&=D+v C_{\bar b}+\tfrac12 v^2 B_{\bar b,U},\nonumber\\
\ee^{-vU} C_k\ee^{vU}
&=C_k+v B_{k,U},&
\ee^{-U}(C_k-\tfrac12 B_{k,U})\ee^U
&=C_k+\tfrac12 B_{k,U}.
\label{e:half-sign}
\end{align}
Indeed the first derivative of each conjugation conjugates the commutator with $\mu_U$, and $[B_{k,U},\mu_U]=0$. Now put
\[
\mathscr T_\Lambda=\pi_0D_K\Psi_\Lambda(K_{L\Lambda}),\qquad
M_\Lambda f=\pi_0 c_{u,\Lambda}^{-1}\ee^{-U} R_h f .
\]
Here $D_K$ differentiates only the fine input. Since $R_h$ preserves the translation ideal, $M_\Lambda$ acts on the zero-translation component. Differentiate \eqref{e:step-psi}, holding $h,b_{\rm sc}$ fixed. Then
\begin{align}
\mathcal J_\Lambda\mathscr T_\Lambda V&=M_\Lambda\mathcal J_{L\Lambda}V,
\label{e:mark-push}\\
\mathcal J_\Lambda\mathscr T_\Lambda W_{L\Lambda}
&=\pi_0\ee^{-U}D\big(c_{u,\Lambda}^{-1}R_h Z_{L\Lambda}\big)
=\pi_0\ee^{-U} D\big(\ee^U Z_\Lambda\big)\nonumber\\
&=\mathcal J_\Lambda\big(W_\Lambda+G_\Lambda(\bar b)\big),&
D_\circ\pi_\circ\mathcal J_\Lambda W_\Lambda&=0 .
\label{e:mark-ward}
\end{align}
The first equality on the second line uses the chain identity before projecting. The next uses \eqref{e:period-exact}, and the last line uses \eqref{e:half-sign} and $D^2=0$.

For clarity, at a fixed finite period and parameter order, let $A_\Lambda$ denote the kernel of $M_\Lambda$ in the ordinary variables, with its finite matrix of odd and dual coefficients. By \eqref{e:truncnoise} and \eqref{e:chainR}, all output differentiations can be made on the smooth kernel before integration in the fine variable. For a bounded representative and a smooth test $\alpha$, this gives
\[
\ip{\mathcal J_\Lambda\mathscr T_\Lambda V}{\alpha}
=\ip{M_\Lambda\mathcal J_{L\Lambda}V}{\alpha}
=\ip{\mathcal J_{L\Lambda}V}
{\int A_\Lambda(y,\,\cdot\,)^{\rm gr\,t}\alpha(y)\,\dd y}.
\]
The transpose here uses the ordered pairing. The last test may be multiplied by a cutoff equal to one near the compact fine ball. Thus zero densities map to zero densities, even when the chosen representative has no ordinary derivatives. Denote the image under the same coarse \(\mathcal J_\Lambda\) by brackets and write \(\mathscr T_{0:j}=\mathscr T_\Lambda\cdots\mathscr T_{L^{j-1}\Lambda}\), with empty product one. Successive substitution gives
\begin{equation}\label{e:mark-m}
[W_\Lambda]=[\mathscr T_{0:m}W_{L^m\Lambda}]
-\sum_{j=0}^{m-1}[\mathscr T_{0:j}G_{L^j\Lambda}(\bar b)] .
\end{equation}
The terminal mark on the right is retained. Every source uses the same $\bar b$.

\subsection{Division on an open set}\label{s:avoid}
Use trivial holonomies and periodic spin in the tests. Choose a small fixed $0<\delta_1<1/2$ and put
\begin{equation}\label{e:small-set}
\mathcal O=\{\max_i s_i<\delta_1 R\},\quad
0\le q_i\le C\delta_1^2R^2<b'R^2/4,\quad
G_i=\ee^{-q_i},\qquad S_*=N-\sum_i q_i .
\end{equation}
Indeed, in the tube $n(z_i)/u=O(\delta_1 R)$ and $\mathcal V(z_i)=0$. The scalar squares act on nearest-neighbor differences with summable rows, and the normal squares have bounded row sums. Thus \eqref{e:penalty} gives the upper bound. Write
\[
q(I)=\sum_{i\in I}q_i,\qquad k_\alpha=\ee^{q(I_\alpha)}K_\alpha,\qquad
v_\alpha=\ee^{q(I_\alpha)}V_\alpha .
\]
The support used for disjointness is still $S_\alpha$. Only the set of arguments read is enlarged by $o(Q)$. Use the norms
\begin{align*}
|f|_{+,l}&=\sum_{r=0}^l\frac1{r!}\sum_{j_1,\ldots,j_r}
\sup_{\mathcal O}\|\nabla_{j_1}\cdots\nabla_{j_r}f\|_w,\\
|H|_{l,\gamma}
&=\sup_x\sum_{\lambda:\,d(x,T_\lambda)\le Q}
\ee^{\gamma N_Q(T_\lambda)}|H_\lambda|_{+,l},
\qquad H=\sum_\lambda H_\lambda .
\end{align*}
Here $T_\lambda$ records all arguments and $\nabla_j=u\partial_{y_j}$, with $j$ including the ambient component. The factorial makes the first norm submultiplicative. At a slightly reduced $a$, \eqref{e:smooth-end} implies
\begin{equation}\label{e:kappa}
\kappa:=\sup_x\sum_{d(x,S_\alpha)\le Q}\ee^{a N_Q(S_\alpha)}
|k_\alpha|_{+,l}\le P(u+d).
\end{equation}
In fact differentiation of the normalization for nonempty $I$ costs at most $P(1+|I|)^l$, absorbed by $\ee^{-3b' R^2|I|/4}$. The corresponding bound on $v$ at order zero is $C\|V\|$, with the extra factor $\ee^{-cR^2}$ on nonempty omissions.

\begin{lemma}\label{l:avoid}
On $\mathcal O$, $Z$ admits a logarithm $S$ continued from the empty configuration. For $\mathcal L V=Z^{-1}\mathcal Z_*'(K)V$, $V^0=\sum_{I_\alpha=\varnothing}V_\alpha$ and some $\gamma>0$,
\begin{equation}\label{e:avoid}
|S-S_*|_{l,\gamma}\le P(u+d),\qquad
|\mathcal L V-V^0|_{0,\gamma}\le P(u+d+\ee^{-c R^2})\|V\| .
\end{equation}
\end{lemma}
\begin{proof}
For a set $B$ of sites write $\Xi(B)$ for the sum of disjoint families of $k$'s avoiding $B$. Fix an order on $B$. When $S_\alpha$ meets $B$, let $B_\alpha^-$ be the part of $B$ strictly before its first point in $S_\alpha$. Decomposition according to the unique activity covering the first occupied point of $B$ gives
\begin{equation}\label{e:avoid-linear}
(1+\mathsf A)\Xi=\mathbf1\Xi(\varnothing),\qquad
(\mathsf A f)(B)=\sum_{\alpha:S_\alpha\cap B\ne\varnothing}
k_\alpha f(S_\alpha\cup B_\alpha^-) .
\end{equation}
Later points of $B$ may also be occupied. Use the norm $\sup_B\ee^{-\eta|B|/Q^2}|f(B)|_{+,l}$. For $j=|B|-|B_\alpha^-|$ we have
\[
|S_\alpha\cup B_\alpha^-|-|B|\le C Q^2 N_Q(S_\alpha)-j .
\]
Take absolute values and attach the factor $\ee^{\sigma N_Q(S_\alpha)}$ at each step. If $\sigma+C\eta<a$, summing first at each given point gives
\begin{equation}\label{e:thetaav}
\|\mathsf A\|_{\eta,\sigma}^{\rm abs}\le
\kappa\sum_{j\ge1}\ee^{-\eta j/Q^2}
=\frac{\kappa}{\ee^{\eta/Q^2}-1}\le Q^2\kappa/\eta=:\theta<1/4 .
\end{equation}
Put $F_r=(1+r\mathsf A)^{-1}\mathbf1$. For coefficients $r k$, $|r|\le2$, \eqref{e:avoid-linear} implies
\[
\Xi_r(B)=F_r(B)\Xi_r(\varnothing),\qquad
1=\Xi_r(\Lambda)=F_r(\Lambda)\Xi_r(\varnothing).
\]
This proves invertibility in the even algebra. Distinguishing one factor in $\Xi_r(\varnothing)$, and using $Z=\ee^{S_*}\Xi_1(\varnothing)$, gives
\begin{align}
S-S_*&=\int_0^1\Xi_r(\varnothing)^{-1}\partial_r\Xi_r(\varnothing)\,\dd r
=\int_0^1\sum_\alpha k_\alpha F_r(S_\alpha)\,\dd r,\nonumber\\
\mathcal L V&=\sum_\alpha v_\alpha F_1(S_\alpha).
\label{e:logint}
\end{align}

The Neumann series in \eqref{e:logint} has a distinguished first support. Each further support meets the preceding union by \eqref{e:avoid-linear}. Write $H$ for the sum of the cover numbers including the first one. The support read can be covered by $C H$ connected balls. If it meets a given test ball, the first support meets one of at most $C(1+H)^2$ balls at distance $\le C Q H$. For each first support the cost of $j$ further choices with the attached exponential is at most $\ee^{\eta|S_\alpha|/Q^2}\theta^j$, by \eqref{e:thetaav}. Attach the same exponential to the first support using \eqref{e:kappa}. Thus the sums in the two estimates are bounded by
\[
C\sum_{H\ge1}(1+H)^2\ee^{-(\sigma-C\gamma)H}
\begin{cases}
\kappa/(1-\theta),\\
(\theta+\ee^{-cR^2})\|V\|/(1-\theta).
\end{cases}
\]
Choose $C\gamma<\sigma$. In the second line either an omission occurs in the first support or $j\ge1$. For any fixed number of data derivatives, selecting $m$ differentiated activities costs at most $C_m P^m(1+j)^m\theta^{\max(0,j-m)}$ for the further choices. For a scale derivative at fixed coordinates retain the small bound on each differentiated background factor. Finally average over the order induced by independent continuous random ranks at the sites. Its restriction to each finite union has the same law under a short lift, and the estimates are unchanged.
\end{proof}

\subsection{The weak derivative at a marked site}\label{s:weak-mark}
Use the signed cross term $\{f,g\}=(-1)^{|f|}(D(fg)-(Df)g)-fDg$, so that for even $f$ we recover \eqref{e:relD}. On $\mathcal O$ put
\[
L_S f=Df+\{S,f\},\quad L_* f=Df+\{S_*,f\},\quad
F_Z=\pi_0 Z^{-1}DZ,\qquad E=u+d .
\]
We need two identities. A variation of the background $K$ will be denoted by $\delta K$.
\begin{equation}\label{e:weak-D}
\begin{aligned}
\pi_\circ L_S\mathcal L V&=0
&&(\mathcal J V=\pi_0 DZ),\\
\pi_0 L_S\mathcal L(\delta K)&=\delta F_Z .
\end{aligned}
\end{equation}
Write $F=Z^{-1}DZ$ before projection. For homogeneous $f$ and the even $g=\mathcal L(\delta K)$ we have
\begin{align*}
Z^{-1}D(Zf)&=L_S f+F f,\\
L_S F&=Z^{-1}D^2 Z-F^2=0,\\
\delta F&=-g F+Z^{-1}D(Zg)=-g F+L_S g+F g=L_S g .
\end{align*}
Here $F$ is odd. In the first test, $\pi_\circ\mathcal L V=\pi_\circ F$ and $L_S$ preserves the axis ideal. In the second test retain both single translation coefficients of $g$ through the differentiation. These formulas also hold for distributions by transposition on $\mathcal O$, since the other factors have the required derivatives. Write $V_{\rm sh}$ for the sum of the inputs without omissions and with $N_Q(S_\alpha)\le c_0 Q$. Equations \eqref{e:avoid-linear} and \eqref{e:logint} give
\begin{align}
H=\mathcal L V-V_{\rm sh}
&=V^0-V_{\rm sh}+\sum_{I_\alpha\ne\varnothing}v_\alpha
-\sum_\alpha v_\alpha(\mathsf A F_1)(S_\alpha),
\nonumber\\
L_S\mathcal L V-L_*V_{\rm sh}
&=L_*H+\{S-S_*,\mathcal L V\}.
\label{e:shortH}
\end{align}
In a slightly weaker norm, $|H|_{0,\gamma'}\le P(E+\ee^{-cQ})\|V\|$, by \eqref{e:avoid}. The first term uses the spare cover weight. This formula keeps a specified support in every summand.

Let $D_0^\nu$ range over the field and dual derivatives at site zero, including the scaled ordinary derivatives. Take $b=L^j$ as in \eqref{e:powav}. Use a square of radius $J_{\rm win}\asymp Q^2$, chosen so that $\diam S<J_{\rm win}/8$ in $V_{\rm sh}$. For testing take periods longer than $10 J_{\rm win}$. In this square use $\mathcal P_{b,\{1,2\}}$ of \eqref{e:freeAI} at $X=0$, inserting \emph{after} $D_0^\nu$ the factor
\[
\beta_{p,u}(y)=\prod_{i\ {\rm in\ window}}
\chi_{\rm in}\big((y_i-\iota(p))/(u R)\big) .
\]

Use a smooth radial cutoff equal to one for $|x|\le c_*$ and zero for $|x|\ge 2c_*$. For the exterior choose a locally finite partition in $s$ with centers $s_i$, bounded multiplicity, bounded first derivatives and $1/2<u/\ee^{s_i}<2$ on each support. For each $i$ use a partition on $M$ in balls of radius $\ee^{s_i}$ about fixed points $p_{i\lambda}$. A maximal separated set and rescaled bumps divided by their sum give uniformly bounded scaled derivatives. In each patch integrate each ordinary exterior variable against
\[
u^{-d_{\rm a}}\mu_0((y-\iota(p_{i\lambda}))/u)\,\dd y ,
\qquad \mu_0\in C^\infty_c,\quad \mu_0\ge0,\quad\int\mu_0=1 .
\]
Take $\mu_0$ radial. For a partition $\{\rho_\lambda,p_\lambda\}$ at one scale use
\[
\big\{|\Gamma|^{-1}\rho_\lambda\circ g^{-1},\,g p_\lambda
\big\}_{g\in\Gamma,\lambda} .
\]
The sum of the weights stays one and the overlap increases at most by $|\Gamma|$. This makes the entire exterior integral equivariant, including when two labels give the same center.
Set exterior odd fields and dual variables to zero after differentiation. For $c_*$ small and $u$ small, all tests have support in $\mathcal O$ because $u^{-1}d(y_i,\iota(M))\le 2 c_* R+C$ and all scaled nearest-neighbor differences are $\le4 c_* R+C$. Denote the resulting operation on the distribution by $\mathcal T_b$. For the partition $\{\vartheta_i(s)\}$ above choose a fixed integer radius $J_i\asymp Q(s_i)^2$ on each patch, large enough for the short supports throughout that patch. Use the weighted sum of the complete tests.
\[
\begin{aligned}
\mathcal T_b&=\sum_i\vartheta_i\,\mathcal T_{b,i},\qquad
\sum_i|\dot\vartheta_i|\le C,\\
\partial_s(\mathcal T_b F-D)
&=\sum_i\vartheta_i\,\partial_s(\mathcal T_{b,i}F-D)
+\sum_i\dot\vartheta_i(\mathcal T_{b,i}F-D).
\end{aligned}
\]
Here $D$ is any common comparison term. In \eqref{e:weakshort} freeze the split defining $V_{\rm sh}$ on a neighborhood of the scale in question. On its short arguments the uncut tests have the same marginal for all active radii. The second sum therefore costs at most $C$ times the largest undifferentiated error. The same convention applies at a specified cell.

\begin{lemma}\label{l:weakshort}
Write $\mathcal T_b^0$ for the window calculation without $\beta_{p,u}$, used only on short terms with prescribed extensions. For each $l$, in the $C_u^l$ norm,
\begin{align}
\|\mathcal T_bD_0^\nu\mathcal L V\|+
\|\mathcal T_bD_0^\nu L_S\mathcal L V\|
&\le P\|V\|,\nonumber\\
\|\mathcal T_bD_0^\nu\mathcal L V-\mathcal T_b^0 D_0^\nu V_{\rm sh}\|+
\|\mathcal T_bD_0^\nu(L_S\mathcal L V-L_*V_{\rm sh})\|
&\le P E\|V\|.
\label{e:weakshort}
\end{align}
For a family as in \eqref{e:fam}, the readings have infinite-volume limits with errors $\le P\ee^{-c n_\Lambda/Q}\|V\|_{\rm per}$ for shortest period $n_\Lambda>10J_{\rm win}$.
\end{lemma}
\begin{proof}
Let $\rho$ denote the Gaussian density in the ordinary window variables with mean $m_i=\iota(p)$, covariance $\Sigma=u^2 C$. Fourier transformation gives
\begin{equation}\label{e:gaussshift}
\delta\rho=-(\delta m)\cdot\nabla_y\rho+
\tfrac12(\delta\Sigma):\nabla_y^2\rho .
\end{equation}
By \eqref{e:twosigns}, $C\ge c\,\id$, including the fixed normal block. After standardization a prescribed derivative $u\partial_{y_i}$ has a direction of length $\le c^{-1/2}$. A product of $m'$ such derivatives gives a Hermite polynomial with squared $L^2$ norm $\le m'!\,c^{-m'}$, by the pairing formula. For $\delta=u\nabla_p,\partial_s$ the entries of $\delta m/u,\delta\Sigma/u^2$ are bounded by $C_l Q^k$, as are their fixed further scaled derivatives. Thus \eqref{e:gaussshift} costs a fixed power of $Q$, since the window has $O(Q^4)$ sites. The same argument handles the formal changes of the mean. If a cutoff is differentiated or removed on a short input, a union bound over the sites and Cauchy--Schwarz give the extra factor
\[
C Q^k\exp\!\left(-\frac{c R^2}{1+\log b}\right).
\]
Only the fixed number of selected odd pairings is differentiated. Bound the remaining minor by the Gram estimate following \eqref{e:freeAI}. Each unread exterior probability integrates to one, and its scale derivative to zero. Thus only the positions actually read cost a factor. The squared shell radius of the ordinary ball in units of $u$ is $\gg R^2$, so its moving boundary in a zero extension is covered by the same tail estimate, using the fixed coordinates of \eqref{e:moving}.

Discard terms not reading the origin before taking absolute values. Their distributional derivative is zero also for an ordinary leg. Move the outer ordinary derivative onto the test. In a divergence both legs act at the same site. In a bracket the two supports intersect, and at most one further ordinary derivative has to be transferred from a bounded input to a smooth factor and the test. Take the support containing the origin first. Summing the intersecting support costs at most the cover number of the first one. All choices of positions cost fixed powers of $Q^2N_Q$, absorbed by a small reduction of the cover exponent. For the background $S_*$, discard the constant term. Its remaining roots and their derivatives on $\mathcal O$ have norms $O_*(1)$ by \eqref{e:penalty} and \eqref{e:curvedV}. Consequently for a bounded sum $h'$ and smooth $A$,
\begin{align*}
\|\mathcal T_bD_0^\nu h'\|+\|\mathcal T_bD_0^\nu L_*h'\|
&\le P|h'|_{0,\gamma'},\\
\|\mathcal T_bD_0^\nu\{A,h'\}\|
&\le P|A|_{2,\gamma'}|h'|_{0,\gamma'} .
\end{align*}
Insert \eqref{e:shortH} and \eqref{e:avoid}, and use $\ee^{-cQ}=o(u^m)$ for every fixed $m$. This gives \eqref{e:weakshort}. For the limit, terms with total cover cost $H<c_1 n_\Lambda/Q$ that read the origin have unique lifts together with the window, for $c_1$ sufficiently small. Unused exterior positions integrate out. Replace each factor in turn by its lift, using \eqref{e:smooth-end} and \eqref{e:fam}. A polynomial in $H$ from this sum is absorbed by the margin of \eqref{e:thetaav}. The terms with $H\ge c_1 n_\Lambda/Q$ have the stated exponential tail by the same margin. The estimates of the differences allow one scale derivative at fixed input, by \eqref{e:gaussshift} and Lemma~\ref{l:avoid}.
\end{proof}

\subsection{A finite window and a continuous variation}
Write $\mathcal D^{(u)}$ for the true total derivatives on symmetric jets, with $u\nabla$ on coefficients. We evaluate the Euler variation $\mathcal E^{(u)}_a$ by first taking the variation of an ordered jet, then transferring all its derivatives by the product rule, and finally using symmetric jets. The transpose includes the sign for moving the varied leg to the front. Write \eqref{e:jets} as
\[
\mathcal L_i^\gamma(X)=\ee^{i\cdot\mathcal D}
C^\gamma(\mathcal D)X,\qquad
C^\gamma_{\phi\zeta}=-\kappa_\phi W_\partial^{-1}T_{\rm ph}^\sharp ,
\]
where $X$ in this display comprises all fields and dual variables. Put
\begin{equation}\label{e:test-M}
(\mathcal M_b f)_a=
\sum_\nu C^\gamma_{\nu a}(-\mathcal D^{(u)})^{\rm gr\,t}
W_{\mathcal D^{(u)}}\mathcal T_b D_0^\nu f .
\end{equation}
In particular the $a=\zeta$ column includes an ordinary mean derivative. All operators act before restriction to the output weight. Removing a leg of weight $v$ lowers the remaining budget by $v$. Retain enough derivatives in Lemma~\ref{l:weakshort} to carry out \eqref{e:test-M}.

Let $\iota_c$ include the two central columns, set $\mathsf D_b|_v=b^{2-v}$ and $\ell_{b,c}=\mathsf D_b^{-1} A_{j,c}$. Let $s^0_u,s^1_u$ be the next two arrows after $r_u$ in \eqref{e:arrows}, with the same covariant convention. We take $s^0_u$ before quotienting its output by divergences. In $s^1_u$ use the axis projection and retain the entire variational output in degree two.

\begin{proposition}\label{p:center-test}
For central inputs $V=\iota_c V_c$ of degree one modulo translation letters and $H=\iota_c H_c$ of degree zero modulo their product, we have
\begin{equation}\label{e:center-var}
\begin{aligned}
\mathcal M_b\pi_0\mathcal L V
&=\mathcal E^{(u)}\ell_{b,c} V_c+O_{1,*}(E)\|V_c\|,\\
\mathcal M_b\pi_\circ L_S\mathcal L V
&=\mathcal E^{(u)}_2 s_u^1\ell_{b,c} V_c+O_{1,*}(E)\|V_c\|,\\
\mathcal M_b\pi_0 L_S\mathcal L H
&=\mathcal E^{(u)} s_u^0\ell_{b,c} H_c+O_{1,*}(E)\|H_c\| .
\end{aligned}
\end{equation}
The third line holds with $H^0$ in place of $\mathcal L H$. The estimates are in $C_u^l$ for every fixed $l$.
\end{proposition}

\begin{proof}
Fix $p$, put $P_b=\mathcal P_{b,\{1,2\}}$ and $\widetilde P_b=W_\partial P_b$, and first take a single supported $f$ of diameter $<J_{\rm win}/2$. The constant and the other jet variables are retained. The difference $W_\partial^{-1}-1$ is a sum of total derivatives. Using the chain rule for the means and the invariance of finite marginals under shifts gives
\begin{align}
\mathcal E_a P_b f
&=\mathcal E_a\widetilde P_b f\nonumber\\
&=\sum_{\nu,i} C^\gamma_{\nu a}(-\mathcal D)^{\rm gr\,t}
\ee^{-i\cdot\mathcal D}\widetilde P_b(D_i^\nu f)\nonumber\\
&=\sum_\nu C^\gamma_{\nu a}(-\mathcal D)^{\rm gr\,t}
W_\partial P_b\Big(D_0^\nu\sum_x\tau_x f\Big).
\label{e:euler-flat}
\end{align}
Indeed the second line is a finite sum over $i$ in the support. The translation of the mean jet by $-i$ converts $\widetilde P_b(D_i^\nu f)$ to $\widetilde P_b(\tau_{-i}D_i^\nu f)$. All these shifts fit in the window after centering at the selected site. For distributions obtained by differentiating bounded coefficients, both sides use integration by parts against the same smooth marginal.

We need \eqref{e:euler-flat} also after a differential has acted. Return to a support $S$ of diameter $<J_{\rm win}/8$. In \eqref{e:relD} write $z$ for all lattice variables and
\[
X=\mathscr V-d_C=\sum_{i,k}(A_{ik}z_k)\partial_{z_i},\quad
X_r=\sum_{|i-k|\le r}(A_{ik}z_k)\partial_{z_i},\quad
r=\lfloor J_{\rm win}/8\rfloor,\quad
\mathscr L_r=d_C+\Delta+X_r .
\]
The derivative alone specifies the center of truncation. Consequently $\mathscr L_r f$ still commutes with translation of $f$ and has support of diameter $<J_{\rm win}/2$. With $C_\sigma=\tfrac12(G+\sigma_b\mathbf J):\partial^2$, denote Gaussian integration at mean $m$, including the ordered odd contractions, by $\mathcal W$. In the finite window
\begin{equation}\label{e:cut-X}
\mathcal W\mathscr L_r f
=(d_C+X_{r,m})\mathcal W f+
(\Delta+[C_\sigma,X_r])\mathcal W f .
\end{equation}
For one ordinary summand the calculation is
\[
\mathcal W(z_k\partial_i f)=m_k\partial_{m_i}\mathcal W f+
\sum_{\ell\in S}(G+\sigma_b\mathbf J)_{k\ell}
\partial_{m_\ell}\partial_{m_i}\mathcal W f .
\]
For odd $z_k$ move it in order to the contracted leg, with the sign of that permutation. The coefficient of $\partial_i$ is linear, so there is no further contraction. This proves \eqref{e:cut-X} for bounded coefficients by Gaussian integration by parts.

Only the block $SS$ of the operator of order two contributes. Extend the numerical row sums for its entries. Since the scalar column of $A$ annihilates constants, \eqref{e:crossC} gives
\begin{align*}
(\Delta+[C_\sigma,X_r])_{SS}&=-[C_\sigma,X-X_r]_{SS},\\
|[C_\sigma,X-X_r]_{i\ell}|
&\le C\!\!\sum_{|k-i|>r}\!\ee^{-c|k-i|}
(1+\log b+\log(2+|k-\ell|))+(i\leftrightarrow\ell)\\
&\le C Q^m\ee^{-c' r},\qquad i,\ell\in S .
\end{align*}
We used the exponential row bound after cancellation of contact terms in \eqref{e:linearV}. The same estimate holds for the tail on polynomial mean jets. Hence only finite-window positive covariances have been used as probabilities.

Let $\iota$ denote substitution of the polynomial means $\mathcal L^\gamma$ before applying the final inverse spline. On generators,
\[
\iota(d_C+X)=\mathfrak s\iota .
\]
Indeed applying the interpolating row $J^\gamma$ to the difference gives zero by \eqref{e:linearV}, the definition of $\mathfrak s$, and \eqref{e:repro}. Terms in which $d_C$ acts on the row coefficients agree on both sides and cancel. On polynomial sequences of the retained orders $J^\gamma$ has inverse $\mathcal L^\gamma$. Its zero-derivative matrix is triangular with identity diagonal in \eqref{e:jets}, and positive derivatives lower polynomial degree. The generator equality extends to smooth functions of the means by the chain rule. As $\mathfrak s$ commutes with total derivatives, the inverse spline may now be applied. Equations \eqref{e:cut-X} and \eqref{e:gaussshift} give
\[
\|P_b\mathscr L_r f-\mathfrak s P_b f\|_{\rm jet}
\le C Q^m\ee^{-c' r}\|f\|_w .
\]
The norm includes the finite number of derivatives required for $\mathcal E_a$. Thus \eqref{e:euler-flat} applied to $\mathscr L_r f$ gives the Euler variation of $\mathfrak s P_b f$ to this accuracy. This includes a mark on the new linear leg.

We compare the actual rows on the support of the test. By \eqref{e:tube} and \eqref{e:curvedV}, with $v_i=(y_i-\iota(p))/u$,
\[
u^{-1}n(y_i)=Q_{\rm n}(p)v_i+O(u|v_i|^2),\qquad
P(y_i)-P(p)=O(u|v_i|),\qquad |v_i|\le C R .
\]
The same comparisons after the needed scaled derivatives follow by Taylor's formula with integral remainder. The penalties cancel in $S_*$. Every change in the remaining difference, normal or source rows contains a displayed error, or the original truncation tail $O(\ee^{-c|s|^3})$. Summation over positions and \eqref{e:gaussshift} cost at most $P$. Truncate at $r$ before shifting any marked site and remove the cutoff only from this short expression, by Lemma~\ref{l:weakshort}.

Finally replace the derivatives in the constant $X$ by $u\nabla_p$. Apply \eqref{e:change-p} with $|x|\le1$ also to the means after moving ordinary derivatives to the kernel. For the additional scaled base derivatives one differentiates the same integral remainder. Every term retains the factor $u$. Covariant Taylor coefficients are symmetric, and reordering adds $u^2$ times curvature and its scaled derivatives. This gives an error $O_{1,*}(u)$ on the original input. The two projections in \eqref{e:center-var} now follow in order from \eqref{e:arrows}. For the alternative last line use $L_S H^0-L_*H^0=\{S-S_*,H^0\}$, estimated as in Lemma~\ref{l:weakshort}.
\end{proof}

\subsection{Recovering the degree-one quotient}\label{s:horizontal}
Consider a differential polynomial of total degree one with no translation letters. If it has no dual leg, it has just one supercharge parameter.
Its field coefficient is odd by the prescribed symmetry. Indeed a
$2\pi$ rotation fixes ordinary fields and world-sheet derivatives
and negates the spinors. It therefore negates the four supercharges
in \eqref{e:off} and their contragredient parameters. Invariance
forces the coefficient of a single such parameter to change sign.
For an odd insertion the odd field coefficient already has this property. In either case it has at least one leg which may occur undifferentiated. In the following lemma include all odd and dual legs of the extra fields. The form degree on the world sheet is distinct from the total degree.

\begin{lemma}\label{l:horiz}
The degree-one quotient by horizontal derivatives has a fixed parallel representative bundle $H_2$. Write $\mathrm d_u$ for the horizontal exterior derivative. There are finite differential operators $J_u,\Pi_{1,u}$ with
\begin{equation}\label{e:horiz}
\Pi_{1,u}=1-\mathrm d_u J_u,\qquad
J_u|_{H_2}=0,\qquad \im\Pi_{1,u}=H_2,\qquad
\ker\Pi_{1,u}=\im\mathrm d_u .
\end{equation}
On a monomial with $r>0$ dual legs put $\mathcal J_{\rm var}d=r^{-1}\sum_a\zeta_a d_{\zeta_a}$. For $r=0$ use the same formula on all odd legs with their positive multiplicity. Then
\begin{equation}\label{e:horiz-var}
\Pi_{1,u}\mathcal J_{\rm var}\mathcal E^{(u)}=\Pi_{1,u}.
\end{equation}
\end{lemma}
\begin{proof}
Fix the weight of the two-form, assigning weight $-1$ to each $\dd x^\mu$, and polarize. Count a differentiated tangent scalar as one leg, regardless of the derivative order. The differential $\mathrm d_0$ on the associated graded space increases one symmetric derivative and does not differentiate coefficients. In momentum variables it is exterior multiplication by the total momentum $(p_1,p_2)$. Replace the two momenta of the selected unrestricted leg by $p_1,p_2$. The positive-degree ideals for the other scalar legs do not involve these variables. On this module
\[
p_1 f=p_2 f=0\ \Longrightarrow\ f=0,\qquad
p_1 g_2=p_2 g_1\ \Longrightarrow\
(g_1,g_2)=(p_1 f,p_2 f).
\]
For the latter implication reduce modulo $p_1$ and then cancel $p_1$. Exactness in degrees zero and one passes to graded symmetric and invariant parts by averaging. Decompose the form bundles as
\[
E_1=\mathrm d_0 E_0\oplus H_1,\quad
E_2=\mathrm d_0 H_1\oplus H_2,\quad
j_0=(\mathrm d_0|_{H_1})^{-1}\text{ on }\mathrm d_0 H_1,\qquad j_0 H_2=0 .
\]

Use the orientation line throughout when identifying scalar densities with two-forms. Choose the inner products parallel, respecting leg number. Write $N_u=\mathrm d_u-\mathrm d_0$. Each differentiated coefficient contributes $u\nabla_{X_\mu}$, and each commuted derivative contributes a curvature $u^2\mathcal R(X_\mu,X_\nu)$ or one of its derivatives. Thus $N_u$ strictly increases leg number, which is bounded at fixed parameter degree and weight. Set
\[
J_u=\sum_{\nu\ge0}(-j_0N_u|_{H_1})^\nu j_0,\qquad
\Pi_{1,u}=1-\mathrm d_u J_u .
\]
The sum is finite. We have $J_u\mathrm d_u|_{H_1}=1$, $j_0\Pi_{1,u}=0$, and $\Pi_{1,u}|_{H_2}=1$. For a one-form subtract $\mathrm d_u f$ so as to cancel its lowest $\mathrm d_0 E_0$ component. Iteration in increasing leg number leaves a form in $H_1$. This leaves its exterior derivative unchanged since $\mathrm d_u^2=0$ on the contracted scalar expressions. Hence $\Pi_{1,u}\mathrm d_u=0$, proving \eqref{e:horiz}. The displayed finite sum also gives
\[
\|J_u f\|_{C_u^l}+\|\Pi_{1,u}f\|_{C_u^l}
\le C_l\|f\|_{C_u^{l+m}} .
\]
Scale all legs of the selected type by the same scalar and differentiate at one. In each term transfer the derivatives of the varied leg onto the other factors. Before division by its multiplicity $r$, this gives
\[
r f=\sum_{a,I}(\nabla_I z_a)
\frac{\partial f}{\partial(\nabla_I z_a)}
=\sum_a z_a\mathcal E^{(u)}_a f+\mathrm d_u U .
\]
Here $I$ is ordered and the derivatives are left derivatives. Apply \eqref{e:horiz} to prove \eqref{e:horiz-var}.
\end{proof}

Define
\begin{equation}\label{e:omega}
\omega_{j,\Lambda} V=\Pi_{1,u}\mathcal J_{\rm var}\mathcal M_b\pi_0\mathcal L V,
\qquad
\Omega_j\mathbf V=\lim_{\Lambda\nearrow\Z^2}\omega_{j,\Lambda}V_\Lambda,
\qquad \mathcal Z_u^{(2)}=\mathcal E^{(u)}_2 s_u^1 .
\end{equation}
Here the limit uses the trivial frame. Equation \eqref{e:weakshort} gives
\begin{align}
\|\omega_{j,\Lambda} V\|_{C_u^l}
&\le P\inf_{\mathcal J V'=\mathcal J V}\|V'\|,\nonumber\\
\mathsf D_b\Omega_j\iota_c V_c
&=\Pi_{1,u} A_{j,c}V_c+O_{1,*}(E)\|V_c\| .
\label{e:true-read}
\end{align}
The first line follows because equal densities give equal distributions after division on $\mathcal O$. For the second, apply \eqref{e:horiz-var} to \eqref{e:center-var}, including all the $u\nabla$ derivatives in $J_u$. In the second line of \eqref{e:center-var} one may replace $\ell_{b,c}V_c$ by $\Omega_j\iota_c V_c$ in the limit, with the same error. To see this use
\[
\mathcal Z_u^{(2)}(1-\Pi_{1,u})f
=\mathcal E^{(u)}_2[s^1_u,\mathrm d_u]_{\rm gr} J_u f ,
\qquad
\|\mathcal Z_u^{(2)}(1-\Pi_{1,u})f\|_{C_u^l}
\le C_l u\|f\|_{C_u^{l+m}} .
\]
Indeed Euler variation annihilates a total derivative. Move all coefficient derivatives to the right, then symmetrize. Each interchange uses one of the two identities
\[
[u\nabla_i,B]=u(\nabla_iB),\qquad
[u\nabla_i,u\nabla_j]-u^2\nabla_{[e_i,e_j]}
=u^2\mathcal R(e_i,e_j) .
\]
Here $B$ is a background bundle map and $e_i$ is a local frame. The terms without a commutator or a jet curvature cancel by the flat identity $[\mathfrak s,\mathrm d_h]_{\rm gr}=0$. In the remaining finite sum each term is $u^a B_I(u\nabla)^I f$, $a\ge1$, with smooth bounded coefficients. This proves the estimate, also with one scale derivative at fixed $f$. We use neither the square of a covariant replacement as an exact differential nor an inverse of degree-two Euler variation on purely ordinary legs.

\subsection{A common space of representatives}
In the rest of this section use degree one after $\pi_0$. A family $\mathbf V$ consists of an equivariant plane activity
$V_\infty\in\mathcal A_{\rm tr}$ and activities $V_\Lambda$ on the compatible tori with periodic spin, including trivial target holonomy. Choose $P_0>\max(P_{\min},10J_{\rm win})$ growing polynomially in $1+|s|$. Write $n_\Lambda$ for the shortest period, $P_\Lambda$ for the short projection from the plane and put
\begin{equation}\label{e:family}
\begin{aligned}
e_\Lambda(\mathbf V)&=V_\Lambda-P_\Lambda V_\infty ,\\
\|\mathbf V\|_{\mathbb V}
&=\|V_\infty\|_\sharp+
\sup_{n_\Lambda\ge P_0}\ee^{\xi n_\Lambda/Q}\|e_\Lambda(\mathbf V)\|_- .
\end{aligned}
\end{equation}
Here the minus norm uses slightly decreased weights, still admitting \eqref{e:weights-act}. The sharp norm below differs by a factor at most $P$ in either direction from the ordinary norm. It is important that $e_\Lambda$ is a difference of representatives. The plane restriction applies to $V_\infty$.
The periodic differences are estimated separately
on their respective quotients. These coordinates identify the space isometrically with a Banach direct sum. Restrict to the symmetries by the corresponding closed subspace.

In a neighborhood of a fixed scale, freeze the lower bound $P_0$, the tests for a short lift and the weights in the norm. Choose $P_0$ above the supremum of the two required bounds there. When differentiating the equation at $\Lambda$ only the periods $L^i\Lambda$, $i\ge0$, enter. They stay above the frozen threshold. Restriction to a larger threshold preserves the equations and, by the uniqueness below, the solution at every period retained.

Write $\mathbf T$ for $\mathscr T$ on the plane and $\mathscr T_\Lambda V_{L\Lambda}$ at $\Lambda$. Denote by $\mathbf I f$ the insertion representing multiplication by $\mathcal U(f)$, and by $\boldsymbol{\mathcal V}z$ the insertion for the sum of fluxes $V_l(z)$ in \eqref{e:Vl}. Use the family $\mathbf G(k)$ of \eqref{e:one-mark}. Set
\[
\mathcal N=\bigcap_\Lambda\ker(\mathcal J_\Lambda\operatorname{pr}_\Lambda),
\qquad \mathbf N z=\mathbf I\,\mathrm d_u z-\boldsymbol{\mathcal V}z ,
\qquad \mathcal O_b=\sum_j\alpha_j\mathsf D_{L^j}\Omega_j .
\]
We use $\mathcal O_b$ for the average over the two step counts. The space $\mathcal N$ is closed since each fixed-volume pairing with a smooth test is continuous. By \eqref{e:mark-push}, \eqref{e:Vl}, \eqref{e:omega} and Lemma~\ref{l:weakshort},
\begin{equation}\label{e:kernel}
\mathbf T\mathcal N\subset\mathcal N,\quad
\mathbf N z\in\mathcal N,\quad
\Omega_j\mathcal N=0,\qquad
\|\Omega_j\|_{\mathbb V\to C_u^l}\le P .
\end{equation}
For the third identity it suffices to take the limit along tori with trivial target holonomy. All other components remain in the definition of the kernel.

\begin{lemma}\label{l:central-source}
The representatives can be chosen to satisfy
\begin{align}
\|\mathbf I-\iota_c I_c\|&\le P E,&
\|\boldsymbol{\mathcal V}z\|_{\mathbb V}&\le P\ee^{-cR^2}\|z\|_\infty ,
\nonumber\\
\mathbf G(k)&=\iota_c g_c(k)+g_e(k),&
\|g_c(k)\|&\le P\|k\|_\infty,\qquad
\|g_e(k)\|_{\mathbb V}\le P E\|k\|_\infty .
\label{e:Gsplit}
\end{align}
Here $\iota_c$ includes the original short lifts in the periodic components. The estimates allow one scale derivative at fixed data. For positive orders of background variation omit $E$.
\end{lemma}
\begin{proof}
Collect the activities meeting the original square of the multiplier as in Lemma~\ref{l:marks}. For $\mathbf I$ the empty collection gives exactly $\iota_c I_c$. All other collections have at least one factor bounded by \eqref{e:smooth-end}. For the fluxes retain all possible witnesses in the support. By \eqref{e:Vl}, a nonzero term needs at least one old omission. The spare omission weight gives the second estimate.

For $\mathbf G$ write the lift at a fixed center $i$ as $p_r\chi_C U_{i,r}^{\rm in}(k)$, $C=C_r(i)$. Choose
\[
g_c(k)_{i,r}=p_r\chi_C\,\pi_0 L_* U_{i,r}^{\rm in}(k).
\]
This reads only $C$, since the interior derivatives use $C_{r/8}(i)$ and the intersecting reference rows have range $o(r)$. On the protected set \eqref{e:lifterr} and the difference bounds on those rows give $P\|k\|_\infty$. If no activity meets $C$, a derivative of $\chi_C$ needs a site $j\in C$ with $s_j>2R$. The product still contains $G_j=0$, as the other derivative is a dual derivative. The remaining terms of the first commutator are precisely $g_c$ times the unaltered product, except for the last term in \eqref{e:new-om}.

Assign the second commutator and each new omission to the error first. They cost $P\|\bar b\|_\infty\|k\|_\infty$ and $P\ee^{-cR^2}\|k\|_\infty$, respectively. If an old activity meets $C$, enlarge the test ball to include the reference rows across its boundary and collect as in Lemma~\ref{l:marks}. The old intersection is still decided inside this ball. Its required factor costs $P E$ by \eqref{e:smooth-end}. This proves the estimates on the plane. For the periodic differences combine the lift comparison in that lemma with \eqref{e:smooth-end}. Leave a fixed part of the old omission weight in the flux estimate. Taking $\xi$ smaller than half the resulting exponential rate leaves enough decay to absorb every power of $R$ and an additional factor $u$ by \eqref{e:new-period}.
\end{proof}

\subsection{Contraction modulo zero densities}
Give parameter degree $q'$ the norm weight $\delta^{q'}$, $\delta=R^{-p}$. At fixed degree this does not change operator norms on the diagonal. Use
\[
\|V_i\|_\delta=\sum_{q'}\delta^{q'}\|V_{i,q'}\|,\quad
\|V_\infty\|_\sharp=\|V_{\infty,c}\|_\delta+R^{p'}\|V_{\infty,n}\|_\delta ,
\qquad i=c,n .
\]
\begin{proposition}\label{p:quotient}
One can choose fixed $p,p'$ and $\xi>0$ in \eqref{e:family} so that
\begin{align}
\mathbf R_j\mathbf V&=\mathbf T^j\mathbf V-
\mathbf N J_u A_{j,c}V_{\infty,c}
-\mathbf I\mathsf D_b\Omega_j\mathbf V,\qquad b=L^j,
\nonumber\\
\mathbf R_j\mathcal N&\subset\mathcal N,\qquad
\max_j\|\mathbf R_j\|_{\mathbb V}\le\theta_u=o(1),\qquad
\max_{i\le j}\|\mathbf T^i\|_{\mathbb V}\le P.
\label{e:Rfamily}
\end{align}
In the quotient by $\mathcal N$, denote equality by $\equiv$ and the norm by $q_{\mathcal N}$. Set $\mathbf R=\sum_j\alpha_j\mathbf R_j$. Then $(1-\mathbf T)\mathbf Y\equiv\mathbf F$ implies
\begin{align}
(1-\mathbf R)\mathbf Y&\equiv\bar S_{\mathbf T}\mathbf F+
\mathbf I\mathcal O_b\mathbf Y,
\nonumber\\
(1-\theta_u)q_{\mathcal N}(\mathbf Y)&\le
P\big(q_{\mathcal N}(\mathbf F)+\|\mathcal O_b\mathbf Y\|\big).
\label{e:Qest}
\end{align}
\end{proposition}
\begin{proof}
By \eqref{e:nonlin}, \eqref{e:KKerr}, \eqref{e:other-inv} and \eqref{e:local-read}, on the plane
\[
\mathscr T=T^0+O_*(E),\quad
T^0=\begin{pmatrix}T_c&B\\0&D_0+D_+\end{pmatrix},
\qquad \|D_0+D_+\|_\delta\le \tfrac13+C R^{k-p}\le 5/12 .
\]
Select $p>k+1$, since $D_+$ strictly raises degree. The diagonal entries of $T_c$ preserve degree with a fixed one-step bound $C_L$ in the central-square norm by the probability and minor argument of \eqref{e:other-inv}. Each product of $i\le j$ steps changes degree at most $d$ times. Thus its norm in those columns is bounded by $C_L^i(1+i)^d P^d\le P'$. The conversion to the activity norm is made at both ends only. The upper right entry of $(T^0)^i$ is $\sum_{h=0}^{i-1} T_c^{i-1-h}B(D_0+D_+)^h$. Expansion in $\mathscr T-T^0$ as in Proposition~\ref{p:augment} therefore gives
\[
\mathscr T^i=(T^0)^i+O_*(E),\qquad i\le j .
\]

On the central columns the two subtractions in \eqref{e:Rfamily} have plane sum, by \eqref{e:true-read} and \eqref{e:Gsplit},
\[
\iota_c I_c(\mathrm d_u J_u+\Pi_{1,u})A_{j,c}
+O_*(E)=\iota_c I_c A_{j,c}+O_*(E).
\]
On the other columns the first subtraction vanishes and the noncentral component of the second costs $P E$. Hence the four norm bounds before applying $R^{p'}$ are
\[
\begin{pmatrix}
\gamma_u+P E&P\\ P E&(5/12)^j+P E
\end{pmatrix},\qquad
\gamma_u\le C Q^m(R^{-2A_0^{\rm ord}-22}+b^{-1/2})+P u .
\]
Here the first term in $\gamma_u$ is \eqref{e:long}. When the low terms vanish by symmetry, restrict that same estimate to the invariant subspace. When $d_*>2$ we have $d_*\ge5/2$. In \eqref{e:jetbudget} the power on a degree-preserving input then already gives $b^{-1/2}$ after the ordinary probability and the odd minor bound. A strictly raising term is bounded either by \eqref{e:long} or by increasing $p$ to absorb its polynomial bound before fixing $P$. Take $P=C R^m$ large enough for these four estimates and $p'>m+2$. Now both $R^{-p'}P$ and $R^{p'}P E$ tend to zero.

It remains to estimate the independent periodic differences. By the differentiated version of \eqref{e:new-period-step} and the background estimate \eqref{e:smooth-end},
\begin{align*}
e_\Lambda(\mathbf T\mathbf V)
&=\mathscr T_\Lambda e_{L\Lambda}(\mathbf V)
+(\mathscr T_\Lambda P_{L\Lambda}-P_\Lambda\mathscr T)V_\infty,\\
\|\mathscr T_\Lambda P_{L\Lambda}-P_\Lambda\mathscr T\|_{\sharp\to-}
&\le P\ee^{-c n_\Lambda/Q}.
\end{align*}
The same bound with arguments $f,z,k$ and their required norms holds for the differences of $\mathbf I,\mathbf N,\mathbf G$ by their construction. Iterating the first identity with $1\le i\le j$, using a bound $P$ per step, gives
\[
\ee^{\xi n_\Lambda/Q}\|e_\Lambda(\mathbf T^i\mathbf V)\|_-
\le (1+i)P^{i+1}\Big(\ee^{-\xi(L^i-1)n_\Lambda/Q}
+\ee^{-(c-\xi)n_\Lambda/Q}\Big)\|\mathbf V\|_{\mathbb V} .
\]
Since $P^{j+1}\le\exp(C(1+|s|))$, these costs, including those of the two corrections, are $o(u^m)$ for each fixed $m$ by \eqref{e:new-period}. This proves the norm assertions. The inclusion follows from \eqref{e:kernel}. Finally
\[
(1-\mathbf R)\mathbf Y\equiv
\sum_j\alpha_j(1-\mathbf T^j)\mathbf Y+\mathbf I\mathcal O_b\mathbf Y
\equiv\bar S_{\mathbf T}\mathbf F+\mathbf I\mathcal O_b\mathbf Y .
\]
The induced norm of $\mathbf R$ on the quotient is $\le\theta_u$. Taking the reverse triangle inequality proves \eqref{e:Qest}.
\end{proof}

\subsection{An auxiliary equation on representatives}
Use the positive weight multiplier $D^b=\sum_j\alpha_j\mathsf D_{L^j}$, with
\[
\|D^b\|+\|(D^b)^{-1}\|\le P,\qquad
C^{-1}\le (D^b|_v)^{-1}(L^j)^{2-v}\le C
\quad(\alpha_j>0).
\]
Write $\Pi=\Pi_{1,u}$. For prescribed continuous $k\in\ker J_{\rm div}$, $w\in H_2$, seek a family $\mathbf W=\mathbf W^{\rm a}(k,w)$, an $H_2$ section $a_1$ and a full low section $c$ of degree one. In this subsection $c$ denotes a section, and $c_r=\Pi c$. Use the three equations
\begin{equation}\label{e:auxeq}
\begin{aligned}
(1-\mathbf T)\mathbf W+\mathbf I c-\boldsymbol{\mathcal V}J_u c&=-\mathbf G(k),\\
\bar A_* W_\infty-\bar S_M c&=a_1,\\
\mathcal O_b\mathbf W-\bar S_M c_r&=D^b w .
\end{aligned}
\end{equation}

\begin{proposition}\label{p:aux}
Equations \eqref{e:auxeq} have a unique solution. For $d_e=\|k\|+\|w\|$,
\begin{equation}\label{e:auxbounds}
\begin{aligned}
\|\mathbf W\|_{\mathbb V}+\|a_1\|+\|c\|+\|c_r\|+\|J_u c\|_{C_u^l}
&\le P d_e,\\
\|\mathbf W-\iota_c W_{\infty,c}\|_{\mathbb V}
&\le P E d_e .
\end{aligned}
\end{equation}
Both estimates hold after one scale derivative at fixed inputs. For positive orders of background variation the right sides can both be taken to be $P d_e$.
\end{proposition}

\begin{proof}
Fix $a_1$ first. The second equation determines the only differentiated part of $c$. Since the rightmost factor in $J_u$ is $j_0$, with $j_0 a_1=0$, use
\begin{equation}\label{e:smoothc}
J_u c=J_u\big(\bar A_* W_\infty-(\bar S_M-1)c\big).
\end{equation}
This is a bounded operator to every required $C_u^l$ by \eqref{e:rowbound}. With this substitution the first two equations on the plane differ from $G_*$ of \eqref{e:elim} by a perturbation $E_0=O_{1,*}(E)$ confined to the first row. Indeed the derivative at the true background differs from $T_*$ by $O_{1,*}(E)$ by \eqref{e:nonlin}, and the two other terms are controlled by \eqref{e:Gsplit}. All the estimates for $G_*$ hold with degree one and zero translation letters by restriction in \eqref{e:jetbudget}. Thus
\[
\binom{W_\infty}c=(1+G_*^{-1}E_0)^{-1}
G_*^{-1}\binom{-G_\infty(k)}{a_1},\qquad
\|G_*^{-1}E_0\|\le P E<1/2 .
\]

For $k=0$, apply the column and smooth row of \eqref{e:full-inv} to this solution. The correction to $G_*^{-1}(0,a_1)^t$ comes from a first-row input only. Consequently
\begin{align*}
W_\infty&=\iota_c I_c a_1+O_{1,*}(E)\|a_1\|,\\
c&=(M-1)a_1+O_{C_u^l,1,*}(E)\|a_1\|,\qquad
c_r=(M-1)a_1+O_{C_u^l,1,*}(E)\|a_1\|.
\end{align*}
The last equality uses that $H_2$ is parallel, so $M$ preserves $H_2$. Since $\Omega_j$ depends only on $V_\infty$, \eqref{e:true-read} and \eqref{e:short} show that on $H_2$
\[
\mathcal O_b\mathbf I=\overline{M^j}+O_{C_u^l,1,*}(E),\qquad
\overline{M^j}-\bar S_M(M-1)=1 .
\]

Thus the third equation has coefficient $1+O_{1,*}(E)$ on $a_1$, invertible with norm of the inverse $\le2$. For general $k,w$ its right side after moving the $k$ contribution is bounded by $P d_e$. This proves the first estimate on the plane, including \eqref{e:smoothc}.

For a torus subtract the short projection of the first equation on the plane. The only remaining unknown on the right is $\mathscr T_\Lambda e_{L\Lambda}(\mathbf W)$ and its norm as an operator on the periodic differences is at most $P\ee^{-\xi(L-1)P_0/Q}<1/2$. By the last estimates in the proof of Proposition~\ref{p:quotient} the remaining terms in that norm are $\le P\ee^{-c'P_0/Q}d_e$. This determines all the periodic components, with error bounded by $2P\ee^{-c'P_0/Q}d_e$.

In the noncentral plane equation, move $D W_{\infty,n}$ to the left, where $D$ is the lower right block of \eqref{e:KK}. Using $N=(1-D)^{-1}$ gives
\begin{align*}
\|W_{\infty,n}\| \le \|N\|\big(&
\|C W_{\infty,c}\|+\|(\mathscr T-T_*)W_\infty\|
+\|(\mathbf I-\iota_c I_c)c\|_{\mathbb V}\\
&+\|\boldsymbol{\mathcal V}J_u c\|_{\mathbb V}
+\|g_e(k)\|_{\mathbb V}\big)
\le P E d_e .
\end{align*}
Here $C=O_*(u)$, the perturbation is $O_*(E)$, and the last three terms use Lemma~\ref{l:central-source}. This proves the second estimate. Differentiate these inverses at fixed input, always using \eqref{e:smoothc} first. Each small term in the last display retains its small factor under one scale derivative. A positive-order background variation can remove this factor. The periodic comparison retains its spare exponential in either case.
\end{proof}

We record why the auxiliary solution is unchanged by an integer switch. On the overlap use the common indices of Section~\ref{s:all-support}, including the marks. Denote either inclusion into the two larger spaces by $i$. If $\mathbf L$ is any of $\mathbf I,\boldsymbol{\mathcal V},\mathbf G$, then
\[
\mathbf T_{\rm ext}i=i\mathbf T,\qquad
\mathbf L_{\rm ext}=i\mathbf L,\qquad
\bar A_{*,{\rm ext}}i=\bar A_*,\qquad
\mathcal O_{b,{\rm ext}}i=\mathcal O_b .
\]
The first relation follows by differentiating the transfer on common inputs. In the second, each additional central label has zero weight and the remaining supports agree by \eqref{e:bufferchoice}. The last two relations follow from \eqref{e:linear-row} and equality of the inserted densities. The first line of \eqref{e:auxeq} forces all exclusive central coordinates of a solution to vanish. Its other coordinates solve the common equations. Thus uniqueness identifies the solutions on the overlap, and hence also their derivatives. The same argument works with a specified position, since recording that position does not change the radius probabilities.

\subsection{Comparison with the true Ward density}
Use $\mathbf W^{\rm tr}$ for the family $W$ of Lemma~\ref{l:marks}. Define
\[
w^b_\infty=(D^b)^{-1}\mathcal O_b\mathbf W^{\rm tr},\qquad
\mathfrak Q=\mathcal O_b\mathbf T-M\mathcal O_b .
\]
\begin{proposition}\label{p:true-W}
For $k=\bar b,\ w=w^b_\infty$ the solution of \eqref{e:auxeq} satisfies
\begin{equation}\label{e:exact-W}
c_r=0,\qquad
\mathbf W^{\rm a}(\bar b,w^b_\infty)\equiv\mathbf W^{\rm tr}.
\end{equation}
In particular $(w^b_\infty,\bar b)=0$ implies $\pi_0 D Z_\Lambda=0$ at every included period.
\end{proposition}
\begin{proof}
Let $\mathbf Y=\mathbf W^{\rm a}-\mathbf W^{\rm tr}$. Since
\[
\mathbf I c-\boldsymbol{\mathcal V}J_u c=\mathbf I c_r+\mathbf N J_u c ,
\]
subtracting \eqref{e:mark-ward} from \eqref{e:auxeq} gives
\begin{equation}\label{e:WY}
(1-\mathbf T)\mathbf Y\equiv-\mathbf I c_r,\qquad
\mathcal O_b\mathbf Y=\bar S_M c_r .
\end{equation}
On $H_2$, put $D_I=\mathbf T\mathbf I-\mathbf I M$, $H_I=(1-M)\bar S_M+\mathcal O_b\mathbf I$. The first estimate in \eqref{e:short}, \eqref{e:Gsplit} and the proof of Proposition~\ref{p:aux} give
\[
\|D_I\|+\|H_I-1\|_{\to C_u^l}
=\|D_I\|+\|\mathcal O_b\mathbf I-\overline{M^j}\|_{\to C_u^l}\le P E .
\]

By \eqref{e:Qest} and \eqref{e:WY}, telescoping the powers gives
\begin{align*}
(1-\mathbf R)\mathbf Y
&\equiv(\mathbf I\bar S_M-\bar S_{\mathbf T}\mathbf I)c_r\\
&=-\sum_j\alpha_j\sum_{i=1}^{j-1}\sum_{h=0}^{i-1}
\mathbf T^{i-1-h}D_I M^h c_r,\\
(1-\theta_u)q_{\mathcal N}(\mathbf Y)&\le P E\|c_r\|.
\end{align*}
Here every $M^h c_r$ remains in $H_2$. On the other hand $\mathfrak Q\mathcal N=0$ by \eqref{e:kernel}. A second use of \eqref{e:WY} gives
\begin{align*}
\mathfrak Q\mathbf Y
&=(1-M)\mathcal O_b\mathbf Y-\mathcal O_b(1-\mathbf T)\mathbf Y
=H_I c_r,\\
\|c_r\|&\le2\|\mathfrak Q\mathbf Y\|
\le 2P q_{\mathcal N}(\mathbf Y)
\le \frac{2P^2 E}{1-\theta_u}\|c_r\| .
\end{align*}
The last factor is less than one for small $u$. Thus $c_r=0$ and $q_{\mathcal N}(\mathbf Y)=0$. Closedness of $\mathcal N$ proves \eqref{e:exact-W}. At zero data the auxiliary solution vanishes by linearity. Along a $C^1$ curve with $k=\bar b,\ w=w^b_\infty$, fix an allowed period and pair $\mathcal J_\Lambda Y_\Lambda=0$ with an arbitrary smooth test in the fixed coordinates. Differentiate this equality, keeping the test fixed,
\begin{equation}\label{e:moving-density}
\dot c_r=0,\qquad
\mathcal J_\Lambda\dot Y_\Lambda
=-\dot{\mathcal J}_\Lambda Y_\Lambda .
\end{equation}
The operator varies with the background density. This calculation requires no derivative of the quotient norm or choice of a minimizing representative.
\end{proof}

\subsection{Both readings of the same solution}
Give each variational row the original weight including its removed leg. For $b_j=L^j$, set
\begin{align}
\mathsf H^b&=(D^b)^{-1}\sum_j\alpha_j\mathsf D_{b_j}
\mathsf H_{\sigma_{b_j}}^M,\qquad
\mathcal H^b=\Pi s_u^0\mathsf H^b,\nonumber\\
\mathcal M^b\mathbf V
&=(D^b)^{-1}\sum_j\alpha_j\mathsf D_{b_j}
\lim_{\Lambda\nearrow\Z^2}\mathcal M_{b_j}
\pi_\circ L_S\mathcal L V_\Lambda .
\label{e:rows}
\end{align}
The limit in \eqref{e:rows} uses only the testing tori. It exists by Lemma~\ref{l:weakshort}.

\begin{proposition}\label{p:two-rows}
For the solution of \eqref{e:auxeq} one has, for each fixed $l$,
\begin{equation}\label{e:2rows}
\begin{aligned}
\mathcal M^b\mathbf W-\mathcal Z_u^{(2)}(D^b)^{-1}\bar S_M c_r
&=\mathcal Z_u^{(2)} w+e_1,\\
(D^b)^{-1} c_r&=(M-1)w-\mathcal H^b k+e_2,\\
\|e_1\|_{C_u^l}+\|e_2\|_{C_u^l}+\|a_1-D^b w\|_{C_u^l}
&\le P E d_e .
\end{aligned}
\end{equation}
The first equation holds as a distribution. For the data of Proposition~\ref{p:true-W} both left sides vanish identically. The error bounds allow one scale derivative at fixed arguments.
\end{proposition}
\begin{proof}
First, for smooth $f$, if $m$ is the order of $\Pi$,
\begin{equation}\label{e:Pih}
\|[\Pi,M]f\|_{C_u^l}\le C_l u\|f\|_{C_u^{l+m+1}} .
\end{equation}
In the $u$-scaled normal coordinates of \eqref{e:realheat} compare $\Pi$ to its constant-coefficient value at the center in parallel frames. Constant derivatives commute with convolution. For a derivative of a coefficient or of a transport matrix the scaled chain rule supplies $u$, and evaluation at $X$ instead of the center costs $C u|X|$ by integration along the segment. The coordinate change in a derivative costs at most $C u(1+|X|)^m$ after increasing $m$ in this polynomial. Its Gaussian moment is bounded, proving \eqref{e:Pih}. The argument also applies with one scale derivative and one further derivative of $f$. For powers $M^i$, $i\le j$, insert one commutator into a sum of $i$ terms. Each scaled smooth norm of a fixed one-step kernel costs a fixed constant, so the right side then acquires at most a factor $P$.

For the central input, substitute \eqref{e:true-read} first and use \eqref{e:short} before \eqref{e:Pih}. Then
\begin{align*}
\mathfrak Q\iota_c V_c
&=\Pi\bar A_c T_c V_c-M\Pi\bar A_c V_c+O_*(E)\|V_c\|\\
&=\big(\Pi(\bar A_c T_c-M\bar A_c)+[\Pi,M]\bar A_c\big)V_c
+O_*(E)\|V_c\|\\
&=O_*(E)\|V_c\| .
\end{align*}
Use only boundedness on the remainder of $\mathbf W$ in \eqref{e:auxbounds}. This gives
\[
\|\mathfrak Q\mathbf W\|_{C_u^l}
+\|\mathcal O_b\mathbf W-\Pi\bar A_* W_\infty\|_{C_u^l}
\le P E d_e .
\]

Apply $\Pi$ to the second equation in \eqref{e:auxeq}, using \eqref{e:smoothc} on $c-c_r$. The desired estimate for $a_1-D^b w$ follows from
\begin{align*}
a_1-D^b w
&=\Pi\bar A_* W_\infty-\mathcal O_b\mathbf W-
\Pi\bar S_M\mathrm d_u J_u c\\
&=\Pi\bar A_* W_\infty-\mathcal O_b\mathbf W-
[\Pi,\bar S_M]\mathrm d_u J_u c .
\end{align*}
Only the smooth flux is differentiated in the last term. In particular the estimate does not require smoothness of $a_1$ and $w$ separately.

The source has an exact normalization on $\mathcal O$. Equations \eqref{e:one-mark} and \eqref{e:relD} give
\[
\pi_0\mathcal L G(k)
=\pi_0\big(L_S\mathcal U(k)
+\tfrac12\{\mathcal U(k),\mathcal U(\bar b)\}\big).
\]
The second term costs $P E\|k\|$ by the intersection estimate in Lemma~\ref{l:weakshort}. For the first term apply the $H^0$ version of \eqref{e:center-var} to the lift. Since $\mathsf D_{b_j}^{-1} A_{j,c} I_c=\mathsf H_{\sigma_{b_j}}^M+O_{1,*}(u)$ by \eqref{e:short} and \eqref{e:almostheat}, and the arrows preserve weight, this yields
\begin{equation}\label{e:OG}
\mathcal O_b\mathbf G(k)
=D^b\mathcal H^b k+O_{C_u^l,1,*}(E)\|k\|.
\end{equation}
By \eqref{e:auxeq} and $\mathcal O_b\mathbf N=0$,
\begin{align*}
-\mathcal O_b\mathbf G(k)
&=(1-M)(D^b w+\bar S_M c_r)
-\mathfrak Q\mathbf W+\mathcal O_b\mathbf I c_r,\\
c_r&=(M-1)D^b w-\mathcal O_b\mathbf G(k)
+\mathfrak Q\mathbf W-(H_I-1)c_r .
\end{align*}
The estimate for $H_I-1$ in the proof of Proposition~\ref{p:true-W} and \eqref{e:OG} give the second line of \eqref{e:2rows} upon multiplication by $(D^b)^{-1}$.

For the first line the central calculation \eqref{e:center-var} with the replacement following \eqref{e:true-read}, and \eqref{e:auxbounds} on the other columns, give
\begin{align*}
\mathcal M^b\mathbf W
&=\mathcal Z_u^{(2)}(D^b)^{-1}\mathcal O_b\mathbf W+e_1\\
&=\mathcal Z_u^{(2)}\big(w+(D^b)^{-1}\bar S_M c_r\big)+e_1 .
\end{align*}
The first error is a smooth section with the stated bound. When the two summands in parentheses are only continuous, separate their derivatives in the sense of distributions. For the true data \eqref{e:exact-W} gives $c_r=0$ and the first identity of \eqref{e:weak-D} gives $\mathcal M^b\mathbf W=0$ before passage to the limit. All errors used above have the asserted differentiated bounds by the original estimates on fixed inputs and \eqref{e:smoothc}.
\end{proof}

\section{The equations on the target}\label{s:target}
\subsection{Operators with a small length scale}
We use the following convention for real cotangent variables $\zeta$. For a matrix symbol $a(p,\zeta)=a_\infty(p)+a_s(p,\zeta)$, with $a_s$ rapidly decreasing in $\zeta$, use the same cutoff and transport as in \eqref{e:realheat}. For $N=\dim_\R M$ set
\begin{equation}\label{e:quant}
\begin{aligned}
K_a(p,v)&=(2\pi)^{-N}\int\ee^{-\ii\langle\zeta,v\rangle}
a_s(p,\zeta)\,\dd\zeta,\\
Q_u(a)f(p)&=a_\infty(p)f(p)+\int K_a(p,v) f_p(v)\,\dd v .
\end{aligned}
\end{equation}
Here $f_p$ includes the radial cutoff. In this notation $\mathsf H_\sigma^M=Q_u(\exp(-\sigma|\zeta|^2/2))$. A polynomial symbol stands for its symmetrically ordered differential operator with $\ii\zeta$ replaced by $u\nabla$.

\begin{lemma}\label{l:Q}
For symbols as in \eqref{e:quant} with any required finite set of smooth and Schwartz seminorms bounded by $P$,
\begin{equation}\label{e:comp}
\|Q_u(a)\|_{\infty\to\infty}\le P',\qquad
Q_u(a)Q_u(b)=Q_u(ab)+O_{\infty\to C_u^l,*}(u).
\end{equation}
The second formula includes a polynomial symbol on one side of a rapidly decreasing one, with right derivatives interpreted on distributions. It holds with one scale derivative when the seminorms of the derivatives satisfy the same bounds.
For the order-zero symbols in \eqref{e:quant}, let $a_h(p,\zeta)=a(p,h\zeta/u)$ and use the same convention for $b$. For $h_1,h_2>0$ sufficiently small, in either order,
\begin{equation}\label{e:twokernel}
\|Q_{h_1}(a)Q_{h_2}(b)-Q_u(a_{h_1}b_{h_2})\|_{\infty\to\infty}
\le P'\max(h_1,h_2).
\end{equation}
This bound includes one logarithmic derivative in either length.
\end{lemma}
\begin{proof}
For a rapidly decreasing symbol use $y=\exp_p(uv)$ as the variable of integration. The absolute kernel and each fixed scaled derivative, including a scale derivative at fixed $y$, have bounds
\[
C_m P u^{-N}\big(1+\dist(p,y)/u\big)^{-m}
\]
for arbitrary prescribed $m$. This follows by moving $(1-\sum_i\partial_{\zeta_i}^2)^r$ onto the symbol in \eqref{e:quant}, with $2r$ larger than $m$ plus the degree from differentiated coefficients. Integral norms are $O_*(1)$. Multiplication terms are immediate.

Transport the second vector back to the first tangent space. For the resulting displacements $V=h_1v,\ W=h_2w$, let
\[
F_p(V,W)=\exp_p^{-1}\big(\exp_{\exp_p V}(\mathsf P_{p\to\exp_p V}W)\big),
\qquad \xi=\frac{F_p(V,W)-V}{h_2}.
\]
As $F_p(V,0)=V,\ F_p(0,W)=W$, integration of the mixed derivative on the rectangle gives
\[
\begin{aligned}
F_p(V,W)-V-W&=\int_0^1\!\!\int_0^1
(\partial_1\partial_2 F_p)(rV,tW)[V,W]\,\dd r\,\dd t,\\
|\xi-w|&\le C h_1|v||w|,\qquad
\|\partial_w\xi-\id\|\le C h_1|v|.
\end{aligned}
\]
Work first with $|v|+|w|\le h^{-\epsilon}$, $h=\max(h_1,h_2)$, $0<\epsilon<1/4$. There $|w|\asymp|\xi|$. The tail in either kernel is $O_*(h^A)$ for every fixed $A$, by increasing the decay exponent. Change $w$ to $\xi$ before taking the difference. The final point is now $\exp_p(h_1v+h_2\xi)$ in both integrals. Freezing the second kernel at $p$, replacing $w$ by $\xi$, and removing the Jacobian and the transport around the triangle cost at most $P'h$ in integral norm by the two bounds above and the first absolute moments of the kernels and their derivatives. The resulting convolution has Fourier symbol $a_{h_1}b_{h_2}$. Differentiating a kernel with respect to $\log h_i$ at fixed landing point replaces its symbol by $\zeta\cdot\partial_\zeta$ applied to that symbol, with the same moment bounds. This proves \eqref{e:twokernel}.
For $h_1=h_2=u$ put $z=v+\xi$. Each fixed scaled derivative at fixed final point preserves the factor $u$ in the errors by the same integral formula, since the scaled derivatives of $z$ are polynomially bounded in $z$.
Every error costs $P u$ times integrable moments of the two kernels or their derivatives. For a multiplication factor use the same estimate with one displacement zero. For a polynomial on the left differentiate the scaled kernel. On the right integrate by parts in the landing variable first. Frozen derivatives give the factors $\ii\zeta$ in both cases. Hitting the Jacobian, the frame, or a coefficient gives $O_*(u)$ in row integral norm. This proves \eqref{e:comp}, including the derivatives at fixed input.
\end{proof}

For each weight $v$ write
\begin{equation}\label{e:heatcut}
\begin{aligned}
\lambda_v(\zeta)&=L^{2-v}\ee^{-s_0|\zeta|^2/2}-1,&
\tau_v^b(\zeta)&=\frac{\sum_j\alpha_j L^{j(2-v)}
\ee^{-j s_0|\zeta|^2/2}}{\sum_j\alpha_j L^{j(2-v)}},\\
j_v^b&=\beta/\tau_v^b+1-\beta,&
\omega_v^b&=j_v^b\tau_v^b=\beta+(1-\beta)\tau_v^b .
\end{aligned}
\end{equation}
Take a smooth radial $0\le\beta\le1$, equal to one on $|\zeta|\le K$ and zero for $|\zeta|\ge2K$, where $(2-v)\log L<s_0 K^2/4$ on every table. For $|\zeta|\le2K$,
\[
1\ge\tau_v^b\ge\ee^{-2s_0 K^2\max j}\ge C^{-1}R^{-m}.
\]
In fact $\tau_v^b$ is a convex combination with weights proportional to $\alpha_j L^{j(2-v)}$. Hence $j_v^b-1,(j_v^b)^{-1}-1$ are compactly supported with seminorms $O_{1,*}(1)$. On $|\zeta|\ge K$ each differentiated Gaussian is bounded by a polynomial in $j,|\zeta|$ times $\ee^{-js_0|\zeta|^2/2}$. Thus $\omega_v^b$ has uniformly bounded Schwartz seminorms. Acting by weight, \eqref{e:comp} gives
\begin{equation}\label{e:Jb}
J_b=Q_u(j^b),\qquad
J_b^{-1}=Q_u(1/j^b)+O_{1,*}(u),\qquad
\|J_b^{\pm1}\|=O_{1,*}(1) .
\end{equation}
Indeed both products differ from the identity by $O_{1,*}(u)$, so both Neumann series converge. In particular the inverse is on continuous sections.

\subsection{Exact compatibility before solving the equations}
Let $A=\ker J_{\rm div}$, $U=B^{-1}$, $W=H_2$, and let $Z_{\rm var}$ be the space of variational rows in degree two. The background balls here and in
Theorem~\ref{t:compat} are taken in the corresponding
real form for the finite changes of ordinary variables,
with variations complexified as in
Proposition~\ref{p:local-solve}. In particular the
cutoff in $Q_u(\beta)$ is chosen real and even in
the cotangent variable. Independent linear inputs
may be complex.
For a coefficient $x=(x_A,x_U)$ set
\begin{equation}\label{e:Fdef}
a=x_A,\qquad h=Q_u(\beta)x_U,\qquad
\mathcal F_u(x)=\big(J_b w_\infty^b(a,h),\bar b(a,h)\big).
\end{equation}
Given independent data $e=(w',k)\in C^0(W\oplus A)$, use $w=J_b^{-1}w'$, $k$ in \eqref{e:auxeq} at this background. Define
\begin{equation}\label{e:Bdef}
\mathscr B_{u,x} e =
\binom{Q_u(\beta j^b)\big(\mathcal M^b\mathbf W-
\mathcal Z_u^{(2)}(D^b)^{-1}\bar S_M c_r\big)}
{J_b(D^b)^{-1} c_r} .
\end{equation}
The derivative in the first row acts by transposition onto the outer kernel. For each of
\[
P_u r_u,\qquad \Pi_{1,u}s^0_u,\qquad\mathcal Z_u^{(2)}
\]
write $\mathsf u,\mathsf v,\mathsf z$, respectively, for the polynomials obtained in parallel frames by using $\ii\zeta$ for $u\nabla$, dropping derivatives of background tensors and commutation curvatures. Here $P_u$ is the divergence projection of \eqref{e:Jdiv}. Let $D_0,D_1$ be the symbols defined in \eqref{e:D01}.

\begin{theorem}\label{t:compat}
For $0<\alpha<1$, on $\|x\|\le c u^\alpha$ the following identities and estimates hold in the supremum norm,
\begin{equation}\label{e:Breal}
\begin{aligned}
\mathscr B_{u,x}\mathcal F_u(x)&=0,\qquad
\|\mathcal F_u(0)\|=O_{1,*}(u),\\
\|\mathcal F_u'(x)-Q_u(D_0)\|+\|\mathscr B_{u,x}-Q_u(D_1)\|
&= O_{1,*}(u+\|x\|).
\end{aligned}
\end{equation}
All the prescribed higher data variations are $O_{1,*}(1)$. If $\mathcal F_u(x)=0$, the actual periodic densities satisfy the scale and Ward equations through the retained degrees, with the completion of Lemma~\ref{l:completion} for periodic spin.
\end{theorem}

\begin{proof}
For $e=\mathcal F_u(x)$ the two inputs to \eqref{e:auxeq} are exactly $w^b_\infty,\bar b$. Thus \eqref{e:2rows} makes both rows in \eqref{e:Bdef} zero. If $e=0$, \eqref{e:Jb} gives $w^b_\infty=0$. Proposition~\ref{p:true-W}, \eqref{e:period-exact} and Lemma~\ref{l:completion} now apply. No norm error occurs in these statements.

In detail, for periodic spin with $P_{\min}\le n_\Lambda<P_0$, take $m$ minimal with $L^m n_\Lambda\ge P_0$. Since $\bar b=0$, the sum of sources in \eqref{e:mark-m} vanishes and
\[
\pi_0 D Z_\Lambda
=\mathcal J_\Lambda\mathscr T_{0:m}W_{L^m\Lambda}
=M_\Lambda M_{L\Lambda}\cdots M_{L^{m-1}\Lambda}
\pi_0 D Z_{L^m\Lambda}=0 .
\]
The final zero follows at the larger period with its original transports. This argument uses the projected maps of \eqref{e:mark-push}. We complete the two translation letters only after descent.
Here the retained degrees for this completion are those of
Lemma~\ref{l:completion}. Data through parameter degree $N$ give
the completed identities through $N-2$.

We verify the bound at the origin. For $S$ even, the order-two product rule gives
\begin{equation}\label{e:BV-square}
F(S)=\ee^{-S}D\ee^S=DS+\tfrac12\{S,S\},\qquad
L_S^2 f=\{F(S),f\}.
\end{equation}
In the first equality the operator acts on the density alone. For the second square $L_S+\mu_{F(S)}=\ee^{-S}D\ee^S$ as an operator. Use $F(S)^2=0$, $L_S F(S)=0$ from evaluation at $1$, and the cross term in the product rule for the odd first factor $F(S)$.

At $x=0$, Lemma~\ref{l:avoid} gives $|S-S_*|_{l,\gamma}\le P u$ for every required order. In the test of a derivative at the origin, the terms containing this difference cost $P u$ by Lemma~\ref{l:weakshort}. Terms from $S_*$ involve at most two intersecting reference rows. As in the proof of Proposition~\ref{p:center-test}, the cost of replacing them by the frozen rows is $O_{1,*}(u)$. For the latter use only the linear generators $z=Y,\eta$ at nonzero momentum. By \eqref{e:linearV}, with $b'=K(Y-M^\sharp\eta)$,
\begin{align*}
\mathscr V b'&=K(\mathscr V Y-\mathscr V(M^\sharp\eta))=0,\qquad
\mathscr V\eta_i=(-1)^{|Y^i|}b'_i,\\
\mathscr L^2 z&=\mathscr V^2 z=0 .
\end{align*}

For the final equality on $Y$ apply $\mathscr V$ twice to $Y=K^{-1}b'+M^\sharp\eta$. On $M^\sharp\eta$ this is the square of $\delta_{\rm src}$ at fixed $b'$. By \eqref{e:BV-square} all field and dual derivatives of the frozen $F$ vanish. Their kernels are products and convolutions of the regular rows of \eqref{e:sourceexp}, hence are continuous at zero momentum as well. A field-independent part is annihilated by the marked derivative. This gives $\|w_\infty^b(0)\|_{C_u^l}\le P u$. For $\bar b(0)$ use \eqref{e:local-read}.

In a data direction $\delta x$ at the given background, \eqref{e:local-read} and \eqref{e:period-solution} give
\[
\delta K_\Lambda=\iota_c I_c\delta x_A+O_{1,*}(E)\|\delta x\| .
\]
Use the second identity of \eqref{e:weak-D}, so the full ratio is differentiated, including its denominator. Apply \eqref{e:weakshort} to the error and the last line of \eqref{e:center-var} to the central term. The latter has the same leading term as \eqref{e:OG}, without its second commutator. Pass to the limit using the differentiated periodic estimate. For the second row differentiate \eqref{e:local-read}. Thus
\begin{align}
\delta w_\infty^b&=\mathcal H^b\delta x_A+O_{C_u^l,1,*}(E)\|\delta x\|,\nonumber\\
\delta\bar b&=(M-1)\delta x_A-P_u r_u Q_u(\beta)\delta x_U
+O_{1,*}(E)\|\delta x\| .
\label{e:response}
\end{align}
Apply \eqref{e:comp} to \eqref{e:response} and \eqref{e:2rows}. On the first line of the latter equation we first transfer the derivatives onto the left kernel and only then use the inverse estimate in \eqref{e:Jb}. The resulting compositions are
\begin{align*}
J_b\mathcal H^b&=Q_u(j^b\mathsf v\tau^b)+O_{1,*}(u)
=Q_u(\omega^b\mathsf v)+O_{1,*}(u),\\
P_u r_u Q_u(\beta)&=Q_u(\beta\mathsf u)+O_{1,*}(u),\\
Q_u(\beta j^b)\mathcal Z_u^{(2)}J_b^{-1}
&=Q_u(\beta\mathsf z)+O_{1,*}(u),\\
J_b(M-1)J_b^{-1}&=Q_u(\lambda)+O_{1,*}(u).
\end{align*}
Here $J_b(-1)J_b^{-1}=-1$ exactly. Both occurrences of a negative identity in the symbols are therefore retained. As $E\le C(u+\|x\|)$, this gives \eqref{e:Breal}. The variation bounds follow from Propositions~\ref{p:local-solve} and \ref{p:aux} and Lemma~\ref{l:weakshort}. In particular along a differentiable choice of data one has the exact identity
\[
\mathscr B_{u,x}\frac{\dd}{\dd s}\mathcal F_u(x)
=-\left(\frac{\dd}{\dd s}\mathscr B_{u,x}\right)\mathcal F_u(x).
\]
\end{proof}

\subsection{The symbol complex and descent}\label{s:descent}
We compute at a tangent plane over $\C$, allowing an ordinary scalar without derivatives only in the common factor $\ee^{\ii\langle k,X\rangle}$. Write $k$ for a real cotangent vector. In the coefficient at $k=0$ even a divergence must be taken within the algebra without undifferentiated scalars. Denote by $g$ the total degree before adjoining horizontal forms, by $v$ the weight excluding the exponential, and retain the symmetries of \eqref{e:invol} and the charge and rotation restrictions. First compute with complex coefficients and the linear reflection, then take the real form.

Use the full parameter algebra for now. Introduce anticommuting $\xi_L,\xi_R$ of degree one, chiral weights $(-1,0),(0,-1)$, with $\mathrm d_h=\xi_L P+\xi_R\widetilde P$. The total differential is $\mathfrak s+\mathrm d_h$. Reflection sends $\xi_L$ to $-\xi_R$ and $\xi_R$ to $-\xi_L$. Thus a reflection-invariant density times $\xi_L\xi_R$ is reflection-odd.

\begin{lemma}\label{l:desc}
For $g=-1,0,1$ and either $k\ne0,\ v<2$ or $k=0,\ v=2$, the symbol cohomology of $(\mathsf u,\mathsf v,\mathsf z)$ equals the reflection-odd total cohomology at degree $g+2$ and weight $v-2$, with the other symmetries imposed.
\end{lemma}
\begin{proof}
First compute horizontal cohomology below form degree two. For $k\ne0$ the part increasing the field count multiplies by
\[
z_L\xi_L+z_R\xi_R,\qquad
z_L=\ii k\cdot P X,\qquad z_R=\ii k\cdot\widetilde P X .
\]
The two linear forms are independent polynomial variables. As in the proof of Lemma~\ref{l:horiz}, their exterior product complex is exact in degrees zero and one. In a closed form eliminate the part of highest field count first. The remaining jet derivative preserves the count, so the elimination terminates. Indeed every differentiated scalar has weight at least one, every odd field at least $1/2$, and a further dual together with a parameter costs at least $1/2$.

At $k=0$, if there is any unrestricted leg, the proof of Lemma~\ref{l:horiz} applies. Otherwise polarize the differentiated scalar legs. Each contributes the ideal $I_j=(p_{j,L},p_{j,R})$ in its two-variable ring $R_j$. In
\[
0\longrightarrow I_1\otimes B\longrightarrow R_1\otimes B
\longrightarrow B\longrightarrow0,\qquad
B=\bigotimes_{j>1} I_j ,
\]
the middle module has a free leg. Its horizontal cohomology in degrees zero and one vanishes. The connecting map identifies $H_h^1(I_1\otimes B)$ with $H_h^0(B)$. Multiplication by the total first momentum is injective if $B$ has any leg. Thus only one scalar leg can contribute, and its class is $\mathrm d_h X$. This is even under reflection. At weight zero there can be no extra parameter in this class. With no legs the only possible weight-zero term in horizontal degrees zero and one is the constant in degree zero, also even. Averaging preserves the exactness on each required summand.

Consequently if the top form $f_2$ is closed modulo horizontal derivatives, solve in turn
\[
\mathfrak s f_2=-\mathrm d_h f_1,\qquad
\mathfrak s f_1=-\mathrm d_h f_0,\qquad
\mathfrak s f_0=0 .
\]
The second identity follows since $\mathrm d_h\mathfrak s f_1=0$, and the last by injectivity in degree zero. Conversely after subtracting a total boundary with a prescribed exact top form, any closed remainder in form degrees one and zero is a boundary. Subtract the differential of a horizontal primitive of its degree-one part and use the same injectivity.

We check that the three actual symbol arrows implement this computation. On the quotient by horizontal derivatives first pass from the full algebra to the axis quotient. Factor each parameter monomial uniquely as
\[
u_1^i u_2^j c^r\tilde c^{\,l}m,\qquad
u_1=ab,\quad u_2=\tilde a\tilde b,\qquad m\notin(u_1,u_2)
\]
where $m$ contains no translation. At $d=i+j+r+l>0$ put $h_C=-(c\partial_{u_1}+\tilde c\partial_{u_2})/d$, acting only on the displayed factors. Multiplication shows
\[
d_C h_C+h_C d_C
=\frac{u_1\partial_{u_1}+u_2\partial_{u_2}
+c\partial_c+\tilde c\partial_{\tilde c}}d=1 .
\]
Filter by parameter weights $1,1,1,1,2,2$ in \eqref{e:CE}. The part preserving this filtration is $d_C+\mathfrak s_0$, with $\mathfrak s_0$ the free equation differential. The second summand anticommutes with $h_C$, which respects the horizontal quotient. In the kernel of the projection subtract the differential of $h_C$ applied to the lowest component of a cocycle, and iterate. The filtration is finite by \eqref{e:jetbudget}. This proves acyclicity of the kernel. Returning to \eqref{e:arrows} adds only the exact kernel in \eqref{e:axisiso}, also exact at $P^{-1}$. The weight bound gives no term of degree $-2$ and no vector density of degree $-1$ and weight $\le1$.

Finally the Euler test in the last arrow kills precisely divergences in the required places. For terms with unrestricted legs use the multiplicity calculation in \eqref{e:horiz-var}, also for ordinary extra legs. For the purely scalar part at $k\ne0$, vanishing of every Euler derivative gives
\[
0=\mathcal E_i f=\ii k_i f+
\sum_{|I|\ge1}(-\mathcal D)^I\partial_{X_I^i}f
\quad\Longrightarrow\quad
f=\frac{\ii}{|k|^2}\sum_{i,I:\,|I|\ge1} k_i
(-\mathcal D)^I\partial_{X_I^i}f .
\]
At $k=0,\ v=2$ a purely tangent scalar term of degree two in the axis quotient has two supercharge parameters. Neutrality leaves $a\tilde b,b\tilde a$, both of spin zero. The remaining weight three requires three scalar derivatives, whose spin is odd and cannot be a multiple of four. This excludes the last case. Equations \eqref{e:Jdiv} and \eqref{e:horiz} implement the other two quotients.
\end{proof}

\subsection{The nonzero real frequencies}\label{s:eqpairs}
Filter the total complex by the number of parameter and horizontal letters together. Its first differential sends each dual leg to its free equation and is zero on the fields. Each scalar mixed derivative $P^i\widetilde P^j x$ with $i,j\ge1$ is paired with the corresponding derivative of its dual of orders $i-1,j-1$. Each $\widetilde P$ derivative of $\psi_+$ and each $P$ derivative of $\psi_-$ is paired similarly, as are their barred partners. Extra variables pair through the invertible matrix $\kappa_e^{-1}$. For a pair $\mathfrak s_0 z=y$, $\mathfrak s_0 y=0$,
\[
\mathfrak s_0(z\partial_y)+(z\partial_y)\mathfrak s_0
=y\partial_y+z\partial_z .
\]
Divide the sum of the homotopies by the total number of paired variables on every nonempty such monomial. Only the variables satisfying the free equations remain. At filtration $p$ they have total degree $p$. A further differential of filtration increment $i>1$ would have total degree $p+1$ and filtration $p+i$, so it vanishes. The first induced differential is precisely the action of \eqref{e:off} on the remaining variables, with $F=\bar F=0$, together with $d_C+\mathrm d_h$.

Now replace $c,\tilde c$ by $c+\xi_L,\tilde c+\xi_R$. The independent horizontal letters are closed. After removing the common exponential the two chiral algebras form a graded tensor product with the same fixed $k$ on each side. For the left side write $\mathscr P_k$ for the polynomials in $P^j x,P^j\bar x$ for $j\ge1$ and $P^j\psi_+,P^j\bar\psi_+$ for $j\ge0$. Its parameter differential, renaming the shifted letter $c$, is
\[
a A_k+b B_k+c P_k-ab\partial_c,\qquad
P_k=P+\ii k\cdot P X .
\]
Here the second term of $P_k$ acts by multiplication. The projection to $c=ab=0$ is a quasi-isomorphism by the one-pair calculation with $h_C$. The remaining chains of positive degrees $p$ are the two axes $a^p\mathscr P_k\oplus b^p\mathscr P_k$. Therefore
\begin{equation}\label{e:singlecoh}
\begin{aligned}
H^0 &=\ker A_k\cap\ker B_k,\\
H^1 &=(a\ker A_k\oplus b\ker B_k)/
\{a A_k f+b B_k f:f\in\mathscr P_k\},\\
H^p &= a^p H(A_k)\oplus b^p H(B_k),\qquad p\ge2 .
\end{aligned}
\end{equation}

In degree one this gives, for every $k$,
\begin{equation}\label{e:onecoh}
0\longrightarrow \frac{\mathscr P_k}{\ker A_k+\ker B_k}
\xrightarrow{\ f\mapsto [a A_k f]\ } H^1
\longrightarrow aH(A_k)\oplus bH(B_k)\longrightarrow0 .
\end{equation}
The last map takes the two classes separately and is onto. In its kernel
\[
\begin{aligned}
[a A_k f_1+b B_k f_2]&=[a A_k(f_1-f_2)],\\
[a A_k f]=0
&\iff \exists h\in\mathscr P_k,\quad A_k(f-h)=B_k h=0 .
\end{aligned}
\]
The first map preserves weight since $a$ offsets the increase by $1/2$ under $A_k$. For $k\ne0$ real,
\[
A_k=A+\ii k^{1,0}\cdot\psi_+,\qquad
B_k=B+\ii k^{0,1}\cdot\bar\psi_+ .
\]
Both linear factors are nonzero. Contract the first by a constant odd derivative $\iota$ with $\iota(\ii k^{1,0}\cdot\psi_+)=1$. As $A$ on these jets never produces an undifferentiated $\psi_+$, we obtain
\[
A_k\iota+\iota A_k=1,\qquad H(A_k)=0 .
\]
The barred derivative proves $H(B_k)=0$. Also $P_k$ is injective since its highest field-count term is multiplication by a nonzero ordinary linear form. We obtain $H^0=0$ from $\{A_k,B_k\}=P_k$. Since both single-charge cohomologies vanish, the first map in \eqref{e:onecoh} is an isomorphism.

\begin{corollary}\label{c:nonzero}
For $k$ real and nonzero, $v<2$, one has
\[
U=0,\qquad \ker\mathsf v(k)=0,\qquad
\ker\mathsf z(k)=\im\mathsf v(k).
\]
\end{corollary}
\begin{proof}
In degree $-1$ weight $\le2$, zero parameters allow one scalar dual or one odd dual times an odd field, by parity. With parameters the only possibility is one translation and two odd duals. All have weight two. For the other two degrees use Lemma~\ref{l:desc} and \eqref{e:singlecoh}. The two sides must both have parameter degree one. Let $e_L,e_R\in\{0,1\}$ record the independent horizontal letters and $h_L,h_R$ the nonnegative oscillator weights of the two preimages just computed. Then
\[
g=e_L+e_R,\qquad v-2=h_L+h_R-e_L-e_R,\qquad
h_L-h_R-e_L+e_R\in4\Z .
\]
If $g=0$, then $v\ge2$. If $g=1,\ v<2$, then $|h_L-h_R|\le h_L+h_R<1$, so the spin lies in $(-2,0)$ or $(0,2)$. Neither contains a multiple of four.
\end{proof}

\subsection{Cohomology at the origin}
Write $T=T^{*1,0}M$ and $E_{\rm mix}=T\otimes\bar T$. In this calculation $T$ denotes a coefficient bundle. Let
\[
D^0=\C,\qquad D^r=\bigwedge^r T\oplus\bigwedge^r\bar T\quad(r>0),\qquad
\mathcal D^r=\big((D_L\otimes D_R)^r\big)_{\sigma=-1},
\]
where multiplication of opposite types of positive degree vanishes in $D$, and $\sigma(\alpha\otimes\gamma)=(-1)^{ij}\gamma\otimes\alpha$ in bidegree $(i,j)$.

\begin{proposition}\label{p:origin}
At $v=2,\ k=0$, the cohomology in the three consecutive degrees is
\begin{equation}\label{e:classes}
U_H=\mathcal D^1,\qquad A_H=\mathcal D^2\oplus E_{\rm mix},\qquad
W_H=\mathcal D^3\oplus(E_{\rm mix}\otimes D^1).
\end{equation}
Here cohomology is represented by the orthogonal complement of the image in the kernel. One can take the identifications to be parallel. The first variation in frequency on the $\mathcal D$ summands is left multiplication by $\theta_L(k)+\theta_R(k)$, where each $\theta$ has components $\ii k^{1,0},\ii k^{0,1}$ on its side. On $E_{\rm mix}$ represented on the left it is $H\mapsto H\otimes\theta_R(k)$.
\end{proposition}
\begin{proof}
On $\mathscr P_0$, $P$ has kernel the constants. The coefficients of the highest next derivatives in $P f$ are the derivatives of $f$ in the highest jet variables. If $P f=0$, remove those variables and descend. Thus $H^0=\C$. At zero frequency $A$ pairs
\[
P^j x\longmapsto P^j\psi_+\quad(j\ge1),\qquad
P^j\bar\psi_+\longmapsto P^{j+1}\bar x\quad(j\ge0).
\]
The counting homotopy leaves exactly the exterior algebra on $\psi_+$ at order zero. Similarly $B$ leaves the exterior algebra on $\bar\psi_+$.

At $k=0$ the quotient $\mathscr P_0/(\ker A+\ker B)$ in \eqref{e:onecoh} vanishes at oscillator weight zero. At weight one $P x,P\bar x$ and both same-type pairs of lowest odd fields belong to one of the kernels. On mixed pairs,
\[
\begin{aligned}
A(\psi_+^i\bar\psi_+^j)&=-\psi_+^i P\bar x^j,&
B(\psi_+^i\bar\psi_+^j)&=(P x^i)\bar\psi_+^j .
\end{aligned}
\]
Each list is linearly independent of all images of the other weight-one generators. The quotient is therefore $E_{\rm mix}$. A representative in the total complex is $\xi_L a A f$ after the axis projection, for $f$ of this mixed type.

We list the possibilities in total degrees $r=g+2=1,2,3$. If a side has oscillator weight $h$, parameter degree $p$, and $e=0,1$ independent horizontal letters, its net weight is $\rho=h-p/2-e$. Then
\[
\rho_L+\rho_R=0,\qquad \rho_L-\rho_R\in4\Z,\qquad
p_L+p_R+e_L+e_R\le3 .
\]
If either weight is nonzero, one is at most $-2$. This forces $p=2,e=1,h=0$ on that side. The other side then has $p=e=0$ and is the vacuum by $H^0=\C$, giving a contradiction. Thus $h=p/2+e$. At $e=0$, the exterior classes have exactly $p$ generators of one type and give $D^p$, including the vacuum for $p=0$. At $e=1,p=0$ there is no class. For $e=1,p\ge1$ a single-charge exterior class would have $p+2$ odd factors, hence charge $2$ or $-2$ after including the parameters. A second such class would cost total degree at least four. Neutrality leaves precisely $e=p=1$ with the mixed-pair kernel just computed.

The contragredient action in \eqref{e:invol} sends $a\psi_+$ to $(\ii\tilde a)(-\ii\psi_-)=\tilde a\psi_-$, with the identical rule on $b\bar\psi_+$. This is the graded interchange on $D_L\otimes D_R$. A mixed class and its reflected copy contribute one free left entry by subtracting its reflection. The same argument with the remaining degree-one entry on the right yields $E_{\rm mix}\otimes D^1$. Thus Lemma~\ref{l:desc} gives \eqref{e:classes}. All changes of basis commute with unitary frame changes. The invariant inner products give parallel representatives.

For the first variation work over $\C[\epsilon]/(\epsilon^2)$ and multiply coefficients by $\ee^{\ii\epsilon k\cdot X}=1+\ii\epsilon k\cdot X$. A closed vector $f$ at zero has lift $f+\epsilon f_1$. For $d_0+\epsilon d_1$ its boundary is $\epsilon(d_1 f+d_0 f_1)$, so its class is independent of $f_1$. The horizontal reductions and the elimination of equation pairs above are compatible with this operation. In fact the horizontal complex below the top degree is still exact here by reducing first modulo $\epsilon$ and then on its multiple, and the parameter contraction preserves the factor $\epsilon$. This includes the derivative of the quotient coordinates.

Conjugation adds multiplication by $\ii\epsilon k\cdot(\mathfrak s+\mathrm d_h)X$. After the change of translation letters, passage to the equations and restriction to the parameter axes, its coefficient of $\epsilon$ is
\[
\ii k^{1,0}\!\cdot(a\psi_++\tilde a\psi_-)
+\ii k^{0,1}\!\cdot(b\bar\psi_++\tilde b\bar\psi_-).
\]
For $\xi_L a A f$, the left $b$ term is zero since $ab=0$, and the left $a$ term has coefficient $\psi_+ A f=-A(\psi_+ f)$, exact in the $a^2$ column. Only the right term survives. The calculation with a right degree-one factor is identical, yielding $E_{\rm mix}\otimes D^2$ in the next degree. The exterior part maps into $\mathcal D^4$.
For clarity, let $s^1_\epsilon,\mathrm d_{h,\epsilon},\mathcal E_{2,\epsilon}$ denote the flat operators at frequency $\epsilon k$. If $w\in\ker\mathsf z(0)$, Lemma~\ref{l:desc} gives $s^1_0 w=\mathrm d_{h,0}\nu$. Thus
\[
\begin{aligned}
s^1_\epsilon w-\mathrm d_{h,\epsilon}\nu&=\epsilon f,\\
\mathsf z(\epsilon k) w
&=\mathcal E_{2,\epsilon}(s^1_\epsilon w-\mathrm d_{h,\epsilon}\nu)
=\epsilon\mathcal E_{2,0}f .
\end{aligned}
\]
The coefficient belongs to $\im\mathsf z(0)$ exactly when $f\in\im s^1_0+\im\mathrm d_{h,0}$, by the same Euler test. This distinguishes the indicated subspaces in the next degree, the only ones we need.
\end{proof}

\section{Finite expansions of the actual equations}\label{s:shapes}
The expansion parameter $\eps$ will denote geometric displacement, with the radii, integer counts, mixing weights and truncated matrix lengths at the actual scale $u$. A coefficient in $\eps$ can therefore depend on $s=\log u$. The comparison is made by substitution at $\eps=u$, including the derivative with respect to $s$.

\subsection{Polynomials on connected sets}
Work in a small scale interval with a fixed covering radius. Use connected sets $S$ with no omissions, of diameter $\le D Q$, anchored at $o\in S$, considered up to translation. Take the neighborhoods in the construction of \eqref{e:step-psi} to be edge-connected squares. If $S$ is edge-connected its block image is edge-connected after adjoining its one-step neighborhood. Consecutive pieces of any selected path intersect. These choices preserve the covering bounds in \eqref{e:shortcover}.

At $p\in M$ write $P_T,P_\perp$ for the tangent and normal projections and $Y_i=(y_i-\iota(p))/u$. Use the independent coordinates
\begin{equation}\label{e:shape-coord}
P_T(Y_i-Y_o)\quad(i\ne o),\qquad P_\perp Y_i\quad(i\in S).
\end{equation}

In parameter degree $q'$ allow at most $m'+q'$ ordinary and odd field factors together and exactly $q'-g$ dual factors. Take $g=0$ with $\pi_{\le1}$ and $g=1$ with $\pi_0$, discarding negative multiplicities. Use the absolute sum of coefficients in \eqref{e:acts} and the full low coefficients before horizontal quotient. Write $\|\cdot\|_{\rm pol}$ for the resulting norm. Denote by $T_g^p,I_g^p,A_g^p$ the frozen linear input transfer, lift, and averaged extraction row on these polynomials. The first uses the finite conditional matrices at $\eps=0$ with all the new source positions, respecting their grouping. The lift uses the inner polynomial of \eqref{e:realI}, and the last row uses \eqref{e:linear-row} on all retained shapes. Put
\begin{equation}\label{e:polG}
G_g^p=\begin{pmatrix}1-T_g^p&I_g^p\\ A_g^p&-\bar S_{M_{\rm alg}}\end{pmatrix},
\qquad M_{\rm alg}|_v=L^{2-v}.
\end{equation}

Choose $D$ so $D/L+C<D$, with $C Q$ an upper bound on the added diameter for one input and the fixed number of source positions. Then $T_g^p$ gives diameter at most $DQ/L+C Q$. Each new parameter adds at most one physical field by \eqref{e:sourceexp}. Without omissions, setting $d_u=1$ in the polynomial coefficients as in \eqref{e:geotail}, the frozen mean in \eqref{e:normalcent} is $H P_TY+B^*P_\perp Y$. By the row correction preceding \eqref{e:gramerr}, $H\mathbf1=\mathbf1$ even at finite cutoff. Thus $Y_i\mapsto Y_i+\tau$, $P_T\tau=\tau$, adds the same $\tau$ to every fine mean and leaves \eqref{e:shape-coord} unchanged. Taking $m'$ large enough for the low lifts makes \eqref{e:polG} a finite square matrix. In parallel orthonormal frames it is formed only from the constant flat data, so the induced bundle morphism is parallel.

\begin{lemma}\label{l:polG}
For any such fixed $D,m'$, the matrices \eqref{e:polG} are invertible for small $u$, with
\[
\|(G_g^p)^{-1}\|_{\rm pol}+
\|\partial_s(G_g^p)^{-1}\|_{\rm pol}\le C R^k.
\]
\end{lemma}
\begin{proof}
Before imposing any finite target group symmetry, extend coefficients over a fixed chart at $p$ in smooth orthonormal frames, unitary on the tangent part. Use a smooth cutoff equal to one on an inner chart. For each input set evaluate the extension at $p'=\pi(y_o)$, use \eqref{e:shape-coord} at $p'$, and multiply by $\chi_S$ of \eqref{e:protect}. Extend the low table as a section. Denote this operation by $E_p$. Since $\chi_S\ne0$ implies $|Y_i|\le C_D Q^2 R$ in those coordinates, $\|E_p\|\le P$.

For the reverse bound take $p'$ on the inner chart and use in its frame
\[
y_o=\iota(p')+u\xi_o^\perp,\qquad y_i=\iota(p')+u\xi_i\quad(i\ne o),
\qquad |\xi|_\infty\le c .
\]
Here $c>0$ is fixed and small. Then $\chi_S=1$ and \eqref{e:shape-coord} gives exactly the variables $\xi$. Let $H$ be the polynomial at this label and $m$ the maximum retained degree. For any coefficient $H_\nu$ set the coordinates outside $J=\operatorname{supp}\nu$ equal to zero. Interpolate in each remaining variable at the same $m+1$ distinct points of $(-c,c)$. If $C_m\ge1$ bounds the absolute row sums of the inverse Vandermonde matrix, then
\[
\|H_\nu\|_w\le C_m^{|J|}\sup_{|\xi|_\infty\le c}\|H(\xi)\|_w,\qquad
|J|\le m,\qquad \#\{\nu\}\le C(1+|S|)^m .
\]
Only the continuous extension $E_p H$ is tested. Its essential supremum controls these values by continuity in the tube coordinates. Sum with the original weights, using $|S|\le C_D Q^2$. The low table is unchanged on the inner chart. Thus for the full polynomial vector $Y$,
\begin{equation}\label{e:RE}
\|Y\|_{\rm pol}\le C Q^{2m}\|E_pY\|.
\end{equation}

We claim, on the same space of polynomials, that the operator $G_{*,g}$ of Proposition~\ref{p:augment} satisfies
\begin{equation}\label{e:pol-inter}
\|G_{*,g} E_p-E_pG_g^p\|\le P u .
\end{equation}
We check the four entries. In the single-input transfer, any omission, exceptional group or additional small label costs $P u$ by \eqref{e:tree-output}. On every remaining output use the one final protection. In its support the coefficients may be frozen at the projection of the output anchor. The tangent part of \eqref{e:normalcent} has constant row sum one, and the normal part has mean $B^*v$ to first order. Each input ordinary site is read with the entire buffer for its conditional row. In that buffer extend the local Lipschitz bound $3u R$ from \eqref{e:protect} along the coordinate paths from the site. For the mean difference of two neighboring fine sites use the row difference of \eqref{e:mid-mean} at one step. This gives

\[
\sup_{i\sim i'}|m_i-m_{i'}|+\sup_i|P_\perp m_i|
\le C L^{-1}R+C u Q^k R^2 < R/8
\]
for the indicated means in scaled coordinates about that anchor. Here $C$ in the first term is independent of $L$. Only the quadratic error uses the larger displacement $O(Q^2 R)$ from the anchor. The normal projection at a new point changes by $O(u Q^2 R)$, so a nonconstant input protection requires a fluctuation at least $c R$. Its contribution, also with a fixed power of the variables, is $O_*(\ee^{-c_LR^2})$ by \eqref{e:mid-G} at one step. This uses the local row buffer whether or not $S$ is a square.

Apply \eqref{e:TV-dens} with the fixed polynomial moments of the input. Changes of chart cutoff, frame and anchor cost $P u$ since all three are smooth and the displacement is $O_*(u)$ in those moments. Keep the new source positions together as in Lemma~\ref{l:sources}. At fixed input the number of possible positions contributes a fixed power of $Q$ by the parameter bound. This proves the transfer comparison after summing at one ball. The lift entry follows from \eqref{e:lifterr} and the same displacement estimate. In $\bar A_*$ the diameter cutoff is identically one on these sets for small $u$, since $D Q=o(Q^2)$. Use \eqref{e:change-p} in its finite Gaussian integral and the tail estimate following \eqref{e:gaussshift}. Finally on the smooth extension
\[
M^i E_p-E_p M_{\rm alg}^i
=\sum_{r=0}^{i-1}M^{i-1-r}(M E_p-E_p M_{\rm alg})M_{\rm alg}^r
=O_*(u)\qquad(i\le j),
\]
by the first moment of \eqref{e:realheat}. Summing proves \eqref{e:pol-inter}.

By \eqref{e:RE}, Proposition~\ref{p:augment} and \eqref{e:pol-inter},
\begin{align*}
\|Y\|_{\rm pol}
&\le C Q^{2m}\|G_{*,g}^{-1}\|\,\|G_{*,g}E_pY\|\\
&\le P\big(\|G_g^pY\|_{\rm pol}+u\|Y\|_{\rm pol}\big).
\end{align*}
Absorb $P u<1/2$. The matrix is finite and square, so injectivity gives invertibility. On fixed shapes the derivatives of the finite moment rows, the radius weights, the two step weights and the powers are $O_*(1)$. Hence
\[
\|\partial_s(G_g^p)^{-1}\|_{\rm pol}
\le \|(G_g^p)^{-1}\|_{\rm pol}^2\,\|\partial_s G_g^p\|_{\rm pol}\le P' .
\]
On overlapping intervals embed both closed tables in a larger closed table. If the added rows have zero source, zero extension is the unique solution there. Uniqueness also preserves the real structure and the finite group symmetries.
\end{proof}

\subsection{A bounded equation for approximate inputs}
The third equation of \eqref{e:auxeq} is useful on exact solutions. When testing errors of substitution we need a square operator on the full space. Write $Y=(V,c)$ on the plane, $i_2 f=(0,f)$, and use
\begin{equation}\label{e:bound-square}
\begin{aligned}
q_s(Y)&=\bar A_* V-(\bar S_M-1)c,\qquad
\widehat c_r=c-\mathrm d_u J_u q_s(Y),\\
C_sY&=(\mathcal O_b-\Pi\bar A_*)V+\Pi\bar S_M\mathrm d_u J_u q_s(Y),\\
G_sY&=\binom{(1-\mathscr T)V+\mathbf I_\infty c-
\boldsymbol{\mathcal V}_\infty J_u q_s(Y)}
{\bar A_* V-\bar S_M c}.
\end{aligned}
\end{equation}
In this calculation $\mathcal O_b$ acts on the plane
component. Indeed, with that component fixed, the
difference of two families decays exponentially in
\eqref{e:family}. By \eqref{e:true-read} its contribution
to the limit in \eqref{e:omega} vanishes (see also
Lemma~\ref{l:weakshort}). All terms are bounded on continuous low coefficients and bounded activities by \eqref{e:rowbound}. The equation
\begin{equation}\label{e:bound-real}
(G_s+i_2 C_s)Y=(-G_\infty(k),D^b w)
\end{equation}
is equivalent to the plane part of \eqref{e:auxeq}. Indeed $a_1=q_s(Y)-c=D^b w-C_sY$ belongs to $H_2$, whence $J_u q_s(Y)=J_u c$ and $\widehat c_r=c_r$. Applying $\Pi$ to $a_1$ gives
\[
a_1+C_sY=\mathcal O_b V-\bar S_M c_r .
\]

The same identity gives the converse. As in the proof of Proposition~\ref{p:aux}, $U_s=G_s^{-1}=O_{1,*}(1)$, and on $H_2$
\[
\begin{aligned}
(1,0)U_s i_2 a&=\iota_c I_c a+O_{1,*}(E)\|a\|,\\
\|C_s U_s i_2\|_{H_2\to H_2}&\le P E .
\end{aligned}
\]
For the second estimate use \eqref{e:true-read} for the leading column and $\Pi\bar S_M\mathrm d_u=[\Pi,\bar S_M]\mathrm d_u$ on the smooth flux as in \eqref{e:Pih}. Hence
\begin{equation}\label{e:bounded-inv}
(G_s+i_2 C_s)^{-1}
=U_s-U_s i_2(1+C_s U_s i_2)^{-1} C_s U_s=O_{1,*}(1) .
\end{equation}
Multiplying on each side cancels the last two terms using the inverse on $H_2$. The formula applies even if the error in the second row of \eqref{e:bound-real} does not belong to $H_2$.

On the polynomial spaces of Lemma~\ref{l:polG} the constant geometric coefficient satisfies
\begin{equation}\label{e:correct0}
\mathcal O_{b,0}=\Pi_{1,0}\bar A_{*,0},\qquad
\Pi_{1,0}\bar S_{M_{\rm alg}}\mathrm d_0=0,\qquad C_{s,0}=0 .
\end{equation}
Here and below we use the full frozen moments for the coefficients, with the differences estimated at substitution. For the first identity, root each term at the original anchor. After moving the variation site to zero, all sites still fit in the region of constant window weight since $D Q=o(Q^2)$. Apply \eqref{e:euler-flat} to its polynomial and then the free-leg recovery in \eqref{e:true-read}. A common tangent shift fixes every coordinate in \eqref{e:shape-coord}, hence the constant-mode heat integral acts as the identity. This proves the first equality on each retained column. For the second use preservation of total weight by the horizontal differential, scalar action of $M_{\rm alg}$ in that weight and $\Pi_{1,0}\mathrm d_0=0$. Equation~\eqref{e:bound-square} now gives the third equality. We will keep all higher coefficients of $C_s$.

\subsection{Taylor coefficients at the inner positions}
We use $P=C R^k$, allowing the constants to increase finitely often. For every fixed $m,k$, and $b\le L^2 R^{\beta_*}$,
\begin{equation}\label{e:geotail}
u^{-k} P\big(\ee^{-c q^3}+\ee^{-s^2}
+\ee^{-c R^2/(1+\log b)}\big)=o(u^m).
\end{equation}
Indeed the negatives of the three exponents divided by $|s|$ tend to infinity. The same estimate holds for one $s$-derivative of the tails below, by the bounds on the differentiated integrals.

\step{Location of cutoffs}
Before any expansion keep the external $\chi_S$, with its derivatives, on the output. Nonempty omissions cost $\ee^{-cR^2}$ in \eqref{e:tree-output}, or in \eqref{e:kappa} for a marked observation. For all other positions use
\[
h_i+q_i=g_i+m_i,\qquad
\partial(h_i+q_i)=\partial(g_i+m_i).
\]
This combines even the differentiated terms of the density on the transition interval of \eqref{e:Hsmooth}. The nonconstant part of $g_i^0$ in a fine integral costs the tail of \eqref{e:tree-output}. An inner protection on a retained shape can be removed by the row estimate in the proof of \eqref{e:pol-inter}. For a row of $\bar A_*$ or $\mathcal O_b$ use the tail following \eqref{e:gaussshift}. This also allows the ordinary Gaussian moments to be taken on the full space. The error from the inner factor $d_u$ in scaled displacements is at most $P\ee^{-s^2}/u$. The tube extension agrees with the original germ on the region kept for Taylor expansion.

For the terms of $\mathbf I$ and $\mathbf G$ made by collecting intersecting activities there is also a choice of representative on the new support $S$. In the absence of omissions, let $S_i$ denote the full local size at $i$. If all $S_i\le2R$ on $S$, each interior protection and $\chi_S$ is one, and all their positive derivatives vanish by smoothness. If some $S_i>2R$, the exterior product contains $G_i=0$ and a disjoint activity cannot remove this factor. A differentiated cutoff at that site is also zero. Thus one takes the interior protections to be one, their positive derivatives to be zero, and restores a single $\chi_S$. This choice agrees with the representative in \eqref{e:Gsplit}. It is made on densities before estimating the coefficients in the activity norm.

\step{Powers of finite range matrices}
On the region retained, $\abs{Y_i}\le P$ by \eqref{e:protect} and the restriction of the Gaussian fluctuations to $\abs{\xi_i}\le Q^kR$. Put $y_i=\iota(p)+\eps Y_i$. If $T=\id-A/b_0$ as in \eqref{e:finiteG}, write $T_i$ for its $i$-th Taylor coefficient at a point $0\le\eps_0\le u$, with factorial included. Multiplication in the given order gives
\begin{equation}\label{e:powertaylor}
[(\eps-\eps_0)^j]T^v
=\sum_{\substack{i_1+\cdots+i_l=j,\ i_\nu\ge1\\
r_0+\cdots+r_l=v-l,\ r_\nu\ge0}}
T_0^{r_0}T_{i_1}T_0^{r_1}\cdots T_{i_l}T_0^{r_l}.
\end{equation}
Here the empty list contributes just $T_0^v$ for $j=0$. Each positive $i_\nu$ costs $P$ in the weighted matrix norm by smoothness of the projection multipliers and the summable kernels in $A$. Apply \eqref{e:powerbound} to each whole intervening power. With $j$ fixed this gives, for $j>0$,
\begin{align}
\big|[\!(\eps-\eps_0)^j\!]T^v\big|_a
&\le\sum_{l=1}^{\min(j,v)}\binom{j-1}{l-1}\binom vl
C^{l+1}\theta^{v-l} P^l
\le P'(1+v)^j\theta^{v-j} .\label{e:powergeo}
\end{align}
At zero, $T_0$ is independent of $Y$, so this proof applies to the absolute polynomial coefficient sum as well. A scale derivative selects at most one further position, or a length weight. Thus all the retained sums converge with these bounds. The paths in \eqref{e:lng-log} and the long corrections to the precision are estimated by \eqref{e:pathsum} before expanding at zero.

\step{Moments}
For the normal displacement use $n(\iota(p))=0$ to write
\begin{equation}\label{e:normal-integral}
\frac{n(\iota(p)+\eps Y)}{\eps}
=\int_0^1 Dn(\iota(p)+v\eps Y)Y\,\dd v .
\end{equation}
The constant part in each ordinary linear difference vanishes by its row sum. Hence differentiating in $\eps$ costs polynomial moments of the displacements. The number of arguments in any fixed collection of short factors is bounded by a power of $Q$. In the ordinary Gaussian integrals, apply \eqref{e:gaussshift} repeatedly with the lower bound $\Gamma_T\ge g\id$ obtained by
restriction just before Lemma~\ref{l:margin}, and with
\eqref{e:twosigns}. For the corresponding moment bounds
see \eqref{e:marginal}. For a multi-index $\alpha$ of fixed order and a polynomial weight $(1+\abs{\xi})^h$, the resulting bound is
\[
\int (1+\abs{\xi})^h\abs{\partial_\xi^\alpha\rho(\xi)}\,\dd\xi
\le \big(\mathbb E(1+\abs{\xi})^{2h}\big)^{1/2}
\sqrt{|\alpha|!}\,c^{-|\alpha|/2}\le P .
\]
The last inequality follows by expanding the even power and using the upper covariance bound. Exponents left in a Taylor remainder are integrable with the precision reserved in \eqref{e:tree-output}. At zero the ordinary means are affine and the covariances are constant. All polynomial moments then follow by pairing. For the odd variables the number of fields in the retained coefficients is bounded, so only finitely many pairings occur. At prescribed new source positions the constant geometric term with no other input vanishes by \eqref{e:sitect}, up to \eqref{e:geotail} from truncating the free kernels. The ordinary constant is included in $c_{u,\Lambda}$. Thus the unmarked coefficient of order zero in \eqref{e:exactaug} at zero data can be taken to be zero with this error.

For the actual derivative at fixed ordinary input coordinates, $p$ stays fixed in the inner region and $Y$ has derivative $-Y$. A Taylor remainder evaluated at $\eps=v u$ also receives $v u\,\partial_\eps$. On the complementary region use the differentiated density \eqref{e:score}. The varying integer weights and the derivative of $\chi_S$ are kept at the actual $s$. These rules prove the same moment bounds for one actual derivative.

For clarity, suppose a term already has the factor $u^j$ and $d=4-j>0$. In the unmarked expansion through degree three its integral remainder and total derivative are
\begin{equation}\label{e:actualTaylor}
\begin{aligned}
\mathfrak r_j
&=\frac{u^4}{(d-1)!}\int_0^1(1-v)^{d-1}
(\partial_\eps^d A_s)(vu,Y_s)\,\dd v,\\
\dot{\mathfrak r}_j-4\mathfrak r_j
&=\frac{u^4}{(d-1)!}\int_0^1(1-v)^{d-1}
\left[(\partial_s-Y_s\cdot\partial_Y+v u\,\partial_\eps)
\partial_\eps^d A_s\right](vu,Y_s)\,\dd v .
\end{aligned}
\end{equation}
The derivative $\partial_s$ holds $\eps,Y$ fixed. It includes transport of the internal integration density, as in \eqref{e:score}. The variables $Y_s$ are only the remaining external coordinates. The fifth derivative, when present, carries $v u$. The bound from \eqref{e:powertaylor} for a power of length $l$ with $\delta=0,1$ explicit variations is $P(1+l)^{d+\delta}\theta^{l-d-\delta}$, with $\theta<1$, after taking the required displacement moments. This is summable in $l$. For the successive heat averages retain a uniform one-step moment bound $C_d$ before summing. At most $m=O(1+\log R)$ steps occur. With $M$ the step operator,
\[
\partial_s M^l=\sum_{i=0}^{l-1} M^i(\partial_s M)M^{l-1-i},\qquad
\sum_{l<m}(1+l)^h C_d^{l+1}\max_{a\ {\rm retained}}(1,L^{l(2-a)})\le P .
\]
Indeed each derivative selects a step or one of the transported factors and only a fixed number of selections is made. These estimates bound both lines of \eqref{e:actualTaylor} by $Pu^4$ in the integrated rooted norm. In the large field region a fixed cost $\ee^{C s^2}$ is charged only against the strong tails $\ee^{-c q^3},\ee^{-cQ},\ee^{-cR^2/(1+\log b)}$. The displacement error $P\ee^{-s^2}/u$ occurs in the inner region.

\subsection{Errors for one or two independent variations}
Let $x=\sum_{j=1}^3 u^j x^{(j)}$, with smooth $x^{(j)}$ and all required derivatives $O_{1,*}(1)$. Use $\eps$ instead of $u$ in the powers in this sum when extracting coefficients. For a smooth section $f$ put
\[
|f|_{N,l}=\max_{0\le a\le l}N^{-a}\|\nabla^a f\|_\infty,\qquad
1\le N,\quad uN\le C_0 .
\]
Use commuting indeterminates $z_1,z_2$ with $z_i^2=0$ for independent even directions. If an odd parameter occurs, retain its prescribed exterior order. A mark is an occurrence selected by differentiation. For $z_I=\prod_{i\in I}z_i$ the product rule sums over ordered disjoint partitions of $I$, allowing empty parts. In particular,
\begin{equation}\label{e:twomarks}
[z_1z_2]\phi(B)=D\phi(B_\varnothing)B_{12}
+D^2\phi(B_\varnothing)[B_1,B_2].
\end{equation}
Both derivatives can thus act at the same position.

\begin{proposition}\label{p:expansion}
At this background let $f=(w',k)$ in \eqref{e:Bdef} be independent. Denote by $F^{[r]}$ the sum of the coefficients through geometric order $r$, evaluated at $\eps=u$. For sufficiently large fixed $l$, the following bounds include one actual derivative with $N,f$ fixed,
\begin{equation}\label{e:Ftrunc}
\begin{aligned}
\|\mathcal F_u(x)-\mathcal F^{[3]}\|_\infty&\le P u^4,\\
\|\mathscr B_{u,x}f-\mathscr B^{[r]} f\|_\infty
&\le P(uN)^{r+1}|f|_{N,l}\qquad (0\le r\le3).
\end{aligned}
\end{equation}
With a total of one or two marked inputs including variations of $x$, the corresponding bound is $P(uN)^{r+1}\prod_i |f_i|_{N_i,l}$, $N=\max_i N_i$, through orders three and one respectively. An order $j$ coefficient uses at most $j$ target derivatives in total on the inputs.
\end{proposition}

\begin{proof}
\step{Finite recursion}
Normalize $|f_i|_{N_i,l}\le1$. Let $\mathfrak H_0,\mathfrak H_1$ be the left side minus the right side of \eqref{e:exactaug} and \eqref{e:bound-real}, respectively, the first row for $g=0$ being $K-\Psi$. Start with the unmarked order-zero background zero. In increasing order of $(j,|I|)$ solve first for $g=0$, then for $g=1$,
\begin{equation}\label{e:recur-shape}
G_g^p Y^g_{j,I}
=-[\eps^j z_I]\mathfrak H_g\big|_{Y^g_{j,I}=0},\qquad
Y^0=(K,\sigma),\quad Y^1=(V,c).
\end{equation}
The independent input of $\mathfrak H_1$ counts as a mark. The unknown of the current degree can meet only factors of order zero with no marks. In degree zero the linear term in $\sigma$ is the lift with the sign in \eqref{e:polG}. For $g=1$ use \eqref{e:correct0}, the isolated lift in \eqref{e:Gsplit}, and the absence of a flux witness without omissions. Thus both matrices are precisely those of Lemma~\ref{l:polG} up to the tails of \eqref{e:geotail}. A translation parameter is discarded only after $D$ has acted.

For the activity at anchor $o$ take $p=\pi(y_o)$ in the recursion. Then $P_T Y_o=0$. A coefficient already found at a different anchor $l$ is re-expanded at $p$ before the next extraction. In tangent coordinates,
\[
\begin{aligned}
p_l(\eps)&=\pi(\iota(p)+\eps Y_l),\\
\eps^{-1}\big(\iota(p_l(\eps))-\iota(p)\big)
&=\int_0^1 D(\iota\pi)(\iota(p)+a\eps Y_l)Y_l\,\dd a
=P_TY_l+O(\eps |Y_l|^2),\\
\Pi_{p_l(\eps)\to p} f(p_l(\eps))
&= f(p)+\eps\nabla_{P_TY_l} f(p)+O(\eps^2|Y_l|^2\|f\|_{C^2}).
\end{aligned}
\]
Thus the constant substitution changes no scalar difference and no normal coordinate. The higher terms are polynomials in \eqref{e:shape-coord} at the new anchor. Once a coefficient has been found, restore its dependence on $\pi(y_o)$ before taking any terminal field derivatives.

\step{Substitution}
An unmarked short factor of positive order costs $Pu$ by \eqref{e:tree-output} and the preceding moment estimates, whereas a prescribed mark costs $P$. For $d$ unmarked factors the tail beginning at $d=r+1$ is bounded, after fixing the marked positions, by
\[
P'\sum_{d\ge r+1}(Pu)^d\le 2P' P^{r+1}u^{r+1}.
\]
To obtain this estimate from the tree bound one can multiply just the unmarked small weights by $(C R^h u)^{-1}$, choosing $h,C$ so the absolute sum at a ball stays below the convergence threshold. For \eqref{e:thetaav} use $Q^2\kappa/\eta\le Pu$ in the geometric series. A differentiated small factor retains its $u$ by \eqref{e:nonlin} and the cancellations in \eqref{e:normal-integral}. If the derivative acts on a weight, apply \eqref{e:powergeo} with the extra designated factor. The resulting finite collections have diameter $\le D_r Q$ and bounded polynomial degrees at each order. Enlarge $D,m'$ successively to contain their right sides before applying Lemma~\ref{l:polG}. At each stage \eqref{e:polG} closes on that same enlargement.

When a section is evaluated at a displaced point, parallel transport to the common base point first. One derivative of a coefficient costs one order in the expansion, since at $\eps=0$ the evaluation point is the base point and each explicit differential is scaled by $\eps$. The inverse in Lemma~\ref{l:polG} is parallel. Induction, the product rule, and Taylor's formula with integral remainder therefore give
\begin{align}
\|\nabla^a Y^g_{j,I}\|_{\rm pol}&\le P N^{j+a},\nonumber\\
u^j\|\mathrm{Rem}_{r-j}\|&\le
P u^j N^j(uN)^{r+1-j}(1+uN)^h
\le P'(uN)^{r+1} .\label{e:subre}
\end{align}
Here $\mathrm{Rem}_{r-j}$ is the remainder in further displacing a coefficient of degree $j$. For a product, the sum of the derivative counts is used in the first inequality. The second follows by integrating the bound $P N^{j+r+1-j}$ against $(u-\eps)^{r-j}/(r-j)!$ and taking the displacement moments. The last factor allows extra scaled derivatives, including $v u\partial_\eps$. Take $N=1$ for the background. With one external protection restored and the omitted coordinates set to zero in the approximate solution, \eqref{e:recur-shape} cancels all the retained terms. The resulting defect is $O_{1,*}((uN)^{r+1})$ in the two original rows. The second row of $\mathfrak H_0$ has this estimate in every required $C_u^a$ norm, by \eqref{e:gaussshift}.

\step{The solution error}
For the unmarked solution $Y=Y^0$ let $\Delta Y=Y-Y^{[r]}$. The fundamental theorem of calculus gives
\begin{align*}
T_{\rm av}&=\int_0^1 D_Y\mathfrak H_0(Y^{[r]}+v\Delta Y,x)\,\dd v
=G_{*,0}+O_{1,*}(u),\\
T_{\rm av}\Delta Y&=-\mathfrak H_0(Y^{[r]},x),\qquad
\|\Delta Y\|\le \|T_{\rm av}^{-1}\|\,P u^{r+1}\le P' u^{r+1}.
\end{align*}
Both endpoints have norm $O_{1,*}(u)$ by \eqref{e:local-read} and \eqref{e:subre}. The inverse estimate follows from Proposition~\ref{p:augment} and \eqref{e:nonlin}. Differentiating the identity costs the same order since $\partial_s\Delta Y=T_{\rm av}^{-1}(-\partial_s\mathfrak H_0(Y^{[r]},x)-\dot T_{\rm av}\Delta Y)$. For the marked components the highest unknown is multiplied by the same linearization at the exact background. Every other difference contains a lower marked error, by \eqref{e:twomarks}. Induction gives the bound \eqref{e:subre} on all solution differences. For scaled derivatives of $\Delta\sigma$ use the second row defect $r_2$ and the exact identity
\[
\Delta\sigma=\bar A_*\Delta K-(\bar S_M-1)\Delta\sigma+r_2 .
\]
Both operators on the right have the smoothing bound \eqref{e:rowbound}.

For field derivatives use the whole output $K^\natural(Y)=\Psi(K,h,\sigma-r_u h)$. In the norm of \eqref{e:smooth-end},
\begin{align*}
K-K^{[r]}&=K^\natural(Y)-K^\natural(Y^{[r]})
+K^\natural(Y^{[r]})-K^{[r]},\\
\|(K-K^{[r]})_I\|_{+,l}
&\le P\sum_{J\subset I}\|(\Delta Y)_J\|+P(uN)^{r+1}
\le P'(uN)^{r+1}.
\end{align*}
The first difference uses the derivative of the output map, the second uses substitution with terminal derivatives in \eqref{e:subre}. This recovers the needed derivatives without differentiating any bounded input. In the normalized observation use
\[
F_1-\widehat F_1
=(1+\mathsf A)^{-1}(\widehat{\mathsf A}-\mathsf A)
(1+\widehat{\mathsf A})^{-1}\mathbf1 .
\]
Equation~\eqref{e:thetaav} bounds both inverses even with the reserved exponential weight. In $\mathbf G(k)$, the logarithmic density and the tests of \eqref{e:bound-square}, use this same background. Move any field derivative on $V$ to the test by \eqref{e:gaussshift}. This proves \eqref{e:subre} for the defect of $\mathfrak H_1$ with the true background. Now multiply by \eqref{e:bounded-inv} and use the bounded expression for $\widehat c_r$ in \eqref{e:bound-square}.

Finally solve $J_bw=w'$ by ordered kernel moments. Its coefficient of order zero is $j^b(0)=1$. After substitution use \eqref{e:Jb}. In the first component of \eqref{e:Bdef} move the differentials in $\mathcal Z_u^{(2)}$ onto the kernel of $Q_u(\beta j^b)$ when acting on an error. The polynomial case of Lemma~\ref{l:Q} bounds the resulting operator. Only the retained terms need to be differentiated directly. Applying \eqref{e:Fdef} and \eqref{e:Bdef} proves \eqref{e:Ftrunc}. Multilinearity restores the normalization factors.
\end{proof}

We shall also use the estimate for an input $x^{(j)}$ with
\begin{equation}\label{e:budget4}
\|\nabla^a x^{(j)}\|_\infty\le P u^{-(a-4+j)_+}
\end{equation}
including one scale derivative. In a term of degree $m=\sum j_i+r\le4$ the total number of derivatives of the $x^{(j_i)}$ is at most $r\le4-j_i$ for each $i$. Another $4-m$ derivatives still respect this bound $4-j_i$. Every further scaled derivative has a factor $u$, paying for the excess in \eqref{e:budget4}. This gives the same fourth-order remainder. A pre-existing bounded error is passed only through the bounded maps and inverses just used.

\section{The comparison point from the metric}\label{s:intrinsic}
Here we work through degree three in the displacement $\eps$ and reserve $u$ for the actual lattice parameter. Positions, finite cutoffs and the coefficients depending on $s=\log u$ are held fixed while taking these coefficients. All sums below are per lattice translate. A rooted coefficient has finite moments if its absolute sum with weight $(1+\diam)^l$ is finite for every required $l$, after fixing one site. Constants are read per unit area.

\subsection{Removing a common scalar translation}
At $p\in M$ write the ordinary and odd ambient variables as
\begin{equation}\label{e:tubular}
\begin{aligned}
q_i&=\exp_p(\eps X_i),\qquad y_i=\iota(q_i)+\eps n_i(q_i),\\
\psi_i&=\iota_f(q_i)\psi_{T,i}(q_i)+\psi_{\perp,i}(q_i) .
\end{aligned}
\end{equation}
Use parallel frames along radial segments. Choose $\iota_f$ on $T^{1,0}M$ from the complexified differential of the isometric embedding $\iota$. The projection of the ambient connection is the complexified Levi-Civita connection, preserving type by $\nabla J=0$. The orthogonal complements carry their projection connections. Changing the base point to $\exp_p(\eps h)$ and comparing the frames gives
\[
X'_i=X_i-h+O(\eps^2),\qquad
(n_i,\psi_{T,i},\psi_{\perp,i})'=(n_i,\psi_{T,i},\psi_{\perp,i})+O(\eps^2).
\]
The geodesic equation in normal coordinates gives the first estimate. The holonomy of a small triangle differs from the identity by its area times a bounded matrix, giving the second. Differentiation gives the corresponding changes of density and dual legs. For a geometric sum $\eps^j a_j+\eps^{j+1}a_{j+1}+\cdots$ comparing the two expressions yields
\begin{equation}\label{e:commonX}
a_j(X+h)=a_j(X),\qquad
a_{j+1}(X+h)-a_{j+1}(X)=\nabla_h a_j(X).
\end{equation}
The vanishing of the previous coefficients is essential in the second formula.

\begin{lemma}\label{l:diff}
For invariant lattice sums of bounded polynomial degree in the reflected axis quotient, in degrees $-1,0,1$, there is a linear choice of rooted densities in which every $X$ occurs as $X_i-X_o$ with $o$ the root. Each required moment is bounded by finitely many input moments.
\end{lemma}
\begin{proof}
If there is a leg other than $X$, mark such a leg at the origin. Differentiating the sum in this leg commutes with common translation. Subtract $X_o$ from all scalar arguments, then multiply back by the leg and sum, dividing by its multiplicity. In the remaining case there are only ordinary tangent legs, in degree zero and with no parameters.

Polarize the $n$ legs. A constant needs no change, and an invariant linear sum vanishes. Put $m=n-1\ge1$. On the torus of momenta with zero sum use coordinates $(x_i,y_i)$ for $1\le i\le m$ and the inverse products for the last leg. Set
\[
A=\prod_{i=1}^m x_i-1,\qquad B=\prod_{i=1}^m y_i-1,\qquad
I_i=(x_i-1,y_i-1),\qquad I_n=(A,B).
\]
Write $E_i$ for setting the $i$th pair equal to $(1,1)$ and extending constantly. Translation invariance, polarized with one argument constant, says $E_i f=0$ on the coefficient $f$, including the corresponding last restriction. Thus $f=\prod_{i=1}^m(1-E_i)f$ lies in $\prod_{i=1}^m I_i$. Replace one pair of coordinates by the total products. Subtract the value with these products equal to one and divide in succession to get
\[
f=A g+B h .
\]
Each division on $z^r-1$ uses $\abs r$ terms of coefficient $\pm1$, also for negative $r$, and costs at most one additional moment. We need both $g$ and $h$ in the product of the first $m$ ideals. For $m=1$ the half turn forces both first derivatives of $f$ at the identity to vanish, giving $g(1)=h(1)=0$. If $m\ge2$ then
\[
(E_i g,E_i h)=((E_i B)b_i,-(E_i A)b_i).
\]
Indeed fixing the second remaining product at one forces $E_i g$ to vanish there, so divide it by $E_i B$. Substitution gives $E_i h$ and uniqueness by continuity. If $m\ge3$, one independent pair remains after any two restrictions, hence $E_j b_i=E_i b_j$. If $m=2$, average $(g,h)$ with $(-(g\circ S)/(1+A),h\circ S)$ under the reflection $S:x_i\mapsto x_i^{-1}$ on every pair. It preserves $f$ and $A g+B h$ since $A\circ S=-A/(1+A)$. Then
\[
b_i=-\frac{b_i\circ S}{1+E_i A},\qquad b_i(1)=0,
\]
which is the missing compatibility. For every nonempty $J\subset\{1,\dots,m\}$ choose $i\in J$, and set
\[
b=\sum_{\varnothing\ne J}(-1)^{|J|+1}
\Big(\prod_{k\in J\setminus\{i\}}E_k\Big)b_i .
\]
Inclusion and exclusion give $E_i b=b_i$ for all $i$. Now $g-B b,h+A b$ vanish on each of the first $m$ restrictions and still give $f$. Thus $f\in\prod_{i=1}^n I_i$. Inverting the Fourier series supplies a difference on every leg. Split differences through one common root and average over leg permutations and lattice symmetries. All changes of Fourier variables have bounded linear distortion and there are finitely many divisions.
\end{proof}

Replace $X_i-X_o$ by $\eps^{-1}\exp_{q_o}^{-1}q_i$ and transport the other legs to $q_o$. This gives a geometric lift. A different representative may change the higher coefficients, so in each subsequent variation we expand this chosen lift.

We also need the corresponding statement in the continuum horizontal quotient through weight two. Enlarge it by allowing polynomial dependence on $X$ itself. A marked non-scalar leg $\phi$ of multiplicity $q>0$ gives
\[
f\equiv q^{-1}\sum_a\phi_a E_{\phi_a}f,\qquad
E_{\phi_a}f=\sum_\alpha(-\partial)^\alpha
\frac{\partial f}{\partial(\partial^\alpha\phi_a)}
\pmod{\text{total derivatives}} .
\]
Use left derivatives for odd variables. The Euler derivative kills total derivatives and commutes with common translation. An invariant class therefore has Euler derivatives independent of $X$. Recovering by this formula gives a representative in the smaller quotient. If the original representative was already independent of $X$, the integration by parts also stays there. For pure tangent scalars, rotation, reflection and integration by parts leave only
\[
f_0(X)+h_{ij}(X)\sum_{\alpha=1}^2
(\partial_\alpha X^i)(\partial_\alpha X^j),\qquad h_{ij}=h_{ji}.
\]
Constant maps determine $f_0$. The second variation at a constant map after subtracting $f_0$ determines $h$ by polarization. Invariance makes both constant. A linear trace of second derivatives with constant coefficient already vanishes in the smaller quotient. Thus the smaller quotient injects, and its image is the invariant part in the indicated degrees. For a class invariant up to an error, all these recovery operations on bounded jets are fixed finite matrices, so the same reasoning applies after projection to the kernel of the translation derivatives. We never set $X=0$ in an arbitrary class.

\subsection{The joint free homotopy}
Write $L_{\rm fr}=\mathscr L$ for the relative differential at the free density and $T$ for its insertion transfer. We use $L>1$ for the block size in this subsection. Let $p_a$ be extraction in weight $a$ by algebraic Wick pairing with covariance $G$ with no common added constant. Denote the normal-ordered lift summed over roots by $i$. On polynomials of bounded degree the logarithmic growth of $G$ costs only finitely many moments. Moving a root by $h$ acts after extraction by $\exp(h\cdot\mathcal D)$, whose difference from the identity is a horizontal derivative. Thus $p_a$ acts on the sum. Conversely $i$ kills total derivatives, since the translated splines sum to one. On classes invariant under common scalar translation the heat operator in the reproduction formula is the identity. For $P_a=i p_a$, $a\le2$, we obtain
\begin{equation}\label{e:projectfree}
P_aP_b=\delta_{ab}P_a,\qquad
L_{\rm fr}P_a=P_a L_{\rm fr},\qquad
TP_a=P_aT=L^{2-a}P_a.
\end{equation}
Here are the intertwining calculations. The first and last identities follow from \eqref{e:threefree} on polynomials by taking the extraction covariance $G$, and summing the refinement identity over centers. For the middle identity let $p=\sum_{a\le2}p_a$. Write $\xi_*=W_\partial^{-1}(K^cU-T_{\rm ph}^\sharp\zeta)$ as in \eqref{e:regular}. Up to the retained weights, substitution of $\mathcal L^\gamma$ gives $\xi_0=\xi_*$, $\eta=W_\partial^{-1}\zeta$ at the origin, and their translates at the other sites. In \eqref{e:linearV} the testing source is fixed by $\delta_{\rm src}$, so $\mathfrak s\xi_*=0$. On the tangent field the same substitution gives
\[
(\mathscr V Y)_0\circ\mathcal L^\gamma
= W_\partial C\,\delta_{\rm src}(T_{\rm ph}^\sharp\zeta)
=\mathfrak s(W_\partial U+\kappa\xi_*).
\]
The nonzero aliases vanish to the orders in \eqref{e:regular}. For dual and extra legs the common factor $W_\partial^{-1}$ commutes with $\mathfrak s$. Thus by \eqref{e:crossC} and Lemma~\ref{l:heatcomm},
\[
\ee^{C_G}L_{\rm fr}=\mathscr V\ee^{C_G},\qquad
p L_{\rm fr}=\mathfrak s p,\qquad L_{\rm fr}i=i\mathfrak s .
\]
We used that the nonconstant terms in $W_\partial^{-1}$ on a whole density are total derivatives and that $\mathfrak s$ preserves weight.

We give the decay estimate needed for the infinite sum in the complement. If $\|\cdot\|_l$ denotes the rooted moment of order $l$, then
\begin{equation}\label{e:freegap}
\left\|T^m\left(1-\sum_{a\le2}P_a\right)f\right\|_l
\le C_l L^{-m/2}\|f\|_{l'}
\end{equation}
for some fixed $l'$ depending also on the polynomial degree. Indeed let $B=L^m$. In the iterated mean all intermediate source shifts cancel. Conjugate by Wick pairing using
\[
\Gamma_B+H_B G H_B^\sharp=G+g_0\log B\,\mathbf J,\qquad
m_B^i(x)=B^{-e_i}\int\vartheta(z)U^i((x+z)/B)\,\dd^2z
+\kappa_i(\mathbf B_{B}^\sharp\xi_0)^i(x).
\]
For the summed insertion, with $f_x$ the translate of a density, the conjugation reads
\[
\mathcal W_G T^m f
=\sum_x (\mathcal W_{G+g_0\log B\,\mathbf J} f_x)(\mathfrak H_B).
\]
The $\mathbf J$ term acts by common heat averaging on the entire sum. The dual and additional legs use the transposed spline rule. Put $y=x/B$. Equations \eqref{e:physical-spline} and \eqref{e:spline-shift} with $b=B$, $l=i=0$ and $d=7$ give
\[
B^2 q_B(x)=\sum_{j=0}^{3} B^{-2j}
\mathfrak p_{2j}(\partial)\vartheta(y)+O(B^{-8}) .
\]
Here $\mathfrak p_{2j}(\partial)=[W(\partial)^{-1}]_{2j}$ in the real differential convention. The odd degrees vanish by symmetry, and the rescaled supports lie in a fixed box. We take $m\ge1$ here, since \eqref{e:freegap} at $m=0$ follows from boundedness of the projections in the indicated moments.

For $q$ dual legs and degree $g$ the parameter count is $q+g$. In the axis quotient $g\le3$ the initial weight is at least $\tfrac32q-\tfrac12(q+g)\ge-3/2$. The same bound applies in degree one before the axis quotient, with translations removed. Expand at $x/B$ with relative offsets divided by $B$. Each added derivative raises the weight by one. At most four are needed to retain all weights through two. Every omitted term therefore costs at most $C B^{-5/2}$ before summing the root. Taylor remainders contribute fixed powers of the relative offsets. For output offsets, use the triangle inequality through $x/B$ and through each shifted interpolation center. This costs at most a fixed higher input moment times the uniform moments of the interpolation rows.

A term with no remaining field or dual leg is read per unit area. Its sum over a fine period of side $Bn$, divided by $n^2$, gives exactly $B^2$ times its density. For the other terms the area factor is again $B^2$. For a retained term the replacement of $B^{-2}\sum_x$ by integration costs at most $C B^{-6}\sum_{|\alpha|=6}\|\partial^\alpha f_{\rm int}\|_1$ by Poisson summation, where $f_{\rm int}$ is its interpolated integrand with a fixed output anchor. These norms with the output weights obey the same moment bound. Even at weight $-3/2$ the resulting error is $O(B^{-5/2})$. The integrals give $B^{2-a}i p_a$ after applying $\mathcal W_{-G}$. Indeed the Taylor coefficients of the mean at a relative offset are those of \eqref{e:jets} and $\mathcal W_{-G}$ on the interpolated polynomial gives $\mathcal W_{-V_z}$. This proves \eqref{e:freegap} using a single expansion at scale $B$.

Define
\begin{equation}\label{e:Jfree}
J=\sum_{a<2}\frac{P_a}{L^{2-a}-1}
-\sum_{m\ge0}T^m\left(1-\sum_{a\le2}P_a\right).
\end{equation}
By telescoping, $(T-1)J=J(T-1)=1-P_2$. Also $J$ commutes with $L_{\rm fr}$. Let $k$ be the inverse from boundaries to the orthogonal complement of cycles in the weight-two complex, extended by zero. Choose the splitting invariant under the compact frame and lattice symmetries. With $\mathcal P$ the two harmonic projections after $p_2$ and $\mathcal I$ their lifts, set
\begin{equation}\label{e:jointK}
\begin{aligned}
\mathbb D(f,h)&=(L_{\rm fr}f,(T-1)f-L_{\rm fr}h),\\
K(f,h)&=(J h+i k p_2 f,-i k p_2 h),\\
\mathbb D K+K\mathbb D&=1-\mathcal I\mathcal P .
\end{aligned}
\end{equation}
We use the last identity on pairs of degrees $(1,0)$ in the axis quotient. Here $J$ acts only in degrees zero and one. The only extraction needed on $L_{\rm fr}f$ is $p_2$. In degree two at weight two, a purely scalar monomial with any number of undifferentiated scalars still requires three derivatives after the two neutralizing charge parameters are included. A half turn negates it. Thus every remaining monomial has an unrestricted leg. Its Euler derivative recovers the translation-invariant class in the smaller quotient, as after Lemma~\ref{l:diff}.

On the complement of $P_2$ the identity follows from $L_{\rm fr}J=J L_{\rm fr}$ and the telescoping identity. On $P_2$ it is the orthogonal splitting identity for $s_*$ and $-s_*$. In particular, $\mathbb D(f,h)=0$ and $\mathcal P(f,h)=0$ imply $\mathbb D K(f,h)=(f,h)$, with the same moment property.

\subsection{The intrinsic density and transfer}
For this computation use the axis quotient. Use $D$ of \eqref{e:Ddef} on multivector densities. In a fixed coordinate frame, include the full volume coefficient in the density. Thus the ordinary part of the divergence on a vector density with coefficient $\rho v$ is $-\partial_i(\rho v^i)$, and the Jacobian enters $\log Z$ below exactly once. Let $F_{\rm in}$ take the center of a block to the unique nearby solution of
\begin{equation}\label{e:centerM}
\sum_i q_L(i-Lj)\exp_{q'_j}^{-1}q_i=0 .
\end{equation}
At constant input the derivative in $q'_j$ is $-1$ by the row sum. The implicit function theorem applies uniformly on a common small ball. Transport each fibre to $q'_j$ along the short geodesic before applying its averaging coefficients. Use the full differential of this map on multivectors and include parameter scaling.

Use the connection splitting into horizontal and vertical vectors. Denote by $e_r$ the $\eps$-scaled horizontal lifts and the unit vertical frame vectors, and by $\nabla^{\rm sp}$ the direct sum connection acting also on densities. Let $\Sigma^{rs}$ be the free noise matrix with transport between the respective fibres. Pair only matching bundles. If the flat divergence has signs $\epsilon_r$ in front of $\partial_{Y^r}\partial_{\eta_r}$, set
\begin{equation}\label{e:intrinsicK}
K_{\rm in}=\tfrac12\sum_{r,s}\epsilon_r\Sigma^{rs}
(e_r\wedge)\nabla^{\rm sp}_{e_s},\qquad
R_{\rm in}=\exp([D,K_{\rm in}]) (F_{\rm in})_* .
\end{equation}
For left derivatives use the order $\Sigma^{rs}=\langle\nu^s\nu^r\rangle$ in this differential operator. Thus, with $p_i=|Y^i|$ and only pairs of equal parity,
\[
\tfrac12\sum_{r,s}\Sigma^{rs}\partial_{Y^r}\partial_{Y^s}(Y^iY^j)
=\tfrac12(\Sigma^{ji}+(-1)^{p_i p_j}\Sigma^{ij})
=\langle\nu^i\nu^j\rangle .
\]
In flat coordinates the graded product rule gives
\[
[D,K_{\rm flat}]
=\tfrac12\sum_{r,s}\Sigma^{rs}\partial_{Y^r}\partial_{Y^s}
=A_0,\qquad [D,[D,K_{\rm in}]]=0 .
\]
In the first equality the terms with three derivatives cancel and $\partial_{\eta_r}\eta_r$ supplies the second derivative. The second equality uses $D^2=0$. The exponential in \eqref{e:intrinsicK} is used only through finitely many coefficients. To see why short intermediate heat times cause no singularity, put $V=[D,K_{\rm in}]-A_0$ and use
\begin{align*}
\mathcal C_a Y^i&=Y^i+a[A_0,Y^i],\qquad
\mathcal C_a\partial_i=\partial_i,\qquad
\ee^{aA_0} P=(\mathcal C_a P)\ee^{aA_0},\\
\ee^{A_0+V}
&=\left(1+\sum_{k\ge1}\int_{0<a_1<\cdots<a_k<1}
(\mathcal C_{a_1}V)\cdots(\mathcal C_{a_k}V)\,
\dd a_1\cdots\dd a_k\right)\ee^{A_0}.
\end{align*}
The automorphism fixes dual variables and their derivatives. The first identity follows from $[A_0,[A_0,Y^i]]=0$. The second moves each free segment to the right in Duhamel's formula. Only nonnegative powers of the $a_i$ occur. The total conditional covariance is used only once. For a distinguished insertion include it once in each possible ordered position. Taking a logarithm, or dividing a marked sum by the unmarked one, cancels every disconnected component disjoint from all marks. Each remaining connected graph of fixed order has a spanning tree of covariance, differential or input links with bounded rooted moments. For a tree with edge lengths $d_e$,
\[
(1+\diam)^l\le(1+\sum_e d_e)^l\le\prod_e(1+d_e)^l .
\]
Summing from its leaves therefore gives the required moment bound. A differential link identifies a site. Integrals over the ordered times have volume at most one. This reasoning is coefficientwise on a period before taking the rooted limit.

Let $\pi_*$ forget the additional fibres by density integration and discard their vertical multivectors. The physical output of $F_{\rm in}$ is independent of these fibres. Terms of $K_{\rm in}$ starting with an additional vertical vector disappear under $\pi_*$. All other coefficients are independent of the eliminated variables and the connection derivative passes through integration in a parallel frame. It follows that
\begin{equation}\label{e:pushK}
\pi_*D=D\pi_*,\qquad
\pi_*K_{\rm in}=K_X\pi_*,\qquad
\pi_*R_{\rm in}=R_X\pi_* .
\end{equation}
Here $K_X,R_X$ involve only the geometry of $M$ and the physical variables. We specify the scalar convention when passing to these coefficients. In scaled coordinates the extra frozen density has one-site mass
\[
m_N=(2\pi\kappa_0)^{(\dim_\R N)/2}
\det_{\psi_\perp}(\kappa_{1/2}^{-1}\id).
\]
Here $N$ is the real normal space, and the determinant counts each ordered odd pair once. Indeed the normal precision is $K_0+D_{\rm b}=\kappa_0^{-1}\id$ and the odd precision on the extra space is $\kappa_{1/2}^{-1}\id$. For $d_\Lambda$ ordinary ambient coordinates let $a_\Lambda=u^{-d_\Lambda}m_N^{-|\Lambda|}$ when the starting volume is Lebesgue measure in the original coordinates. This removes the constant change of volume and gives unit mass in the extra variables. For the fine and coarse lattices the replacements are
\begin{equation}\label{e:freeconst}
\begin{aligned}
Z_\Lambda^\natural&=a_\Lambda Z_\Lambda,\qquad
R^\natural=(a_{\rm c}/a_{\rm f})R,\\
(Z_{\rm c}^\natural)^{-1} R^\natural Z_{\rm f}^\natural
&=Z_{\rm c}^{-1}R Z_{\rm f},\qquad
(Z_\Lambda^\natural)^{-1}D Z_\Lambda^\natural=Z_\Lambda^{-1} D Z_\Lambda .
\end{aligned}
\end{equation}
Here $R$ includes division by \eqref{e:blockscalar}. These identities on formal densities also hold after a scale derivative. From now on in this comparison we omit $\natural$, and use the same free scalar at every point of the interpolation. We retain the variable Jacobian in the logarithm.

Here is the scalar explicitly. Write $n_f,n_c$ for the numbers of fine and coarse sites. Use scaled ordinary coordinates on a periodic lattice. At zero displacement let $R_{\rm a}^0,R_X^0$ be the ambient and physical transfers with normalized noise, before division by a block scalar. Use unnormalized extra Gaussian densities in $Z_{\rm a}^0$. Conditional completion, including \eqref{e:threecond}, gives
\[
\begin{aligned}
R_{\rm a}^0 Z_{{\rm a},f}^0&=c_{\rm a}^0 Z_{{\rm a},c}^0,\qquad
\pi_* Z_{{\rm a},i}^0=m_N^{n_i} Z_{X,i}^0 \quad(i=f,c),\\
m_N^{n_f} R_X^0 Z_{X,f}^0
&=\pi_*R_{\rm a}^0 Z_{{\rm a},f}^0
=c_{\rm a}^0 m_N^{n_c} Z_{X,c}^0,\qquad
c_X^0=c_{\rm a}^0 m_N^{n_c-n_f}.
\end{aligned}
\]
Only the gapped conditional matrices enter $c_{\rm a}^0$. In \eqref{e:intrinsicK} and throughout the interpolation below, divide the transfer by $c_X^0$ once. Indeed the scalar multiplying the bare transfer in \eqref{e:freeconst} is $(u^{d_c-d_f} c_{u,\Lambda} m_N^{n_c-n_f})^{-1}$. In its logarithm per coarse site, replacing $u^{d_c-d_f} c_{u,\Lambda}$ by $c_{\rm a}^0$ costs
\[
C_L\big(\ee^{-s^2}+\ee^{-c_L/u^2}
+\ee^{-c_Lq^3}+\ee^{-c_L n}\big)
\]
for shortest period $n$. The terms come from $d_u$, the noise normalization, the truncated kernels and logarithms, and paths returning by a nonzero period. For the last bound sum the exponential entry estimates of \eqref{e:powerbound} over nonzero translates and all lengths with the logarithmic weights. One scale derivative costs a polynomial in $q$ by \eqref{e:powerder}. The scalar is common to the path, so its derivative in the interpolation variable is zero.

Construct $Z_{\rm geo}$ with the Riemannian volume divided by $\eps^{\dim_\R M}$ at each base point and the ordered unitary volume in odd directions. Use as ordinary quadratic expression
\[
\frac1{4\eps^2}\sum_{i,j}K_0(i-j)\dist_g(q_i,q_j)^2
=-\tfrac12\sum_{i,j}K_0(i-j)\ip{X_i}{X_j}+O(\eps^2).
\]
Here $\sum_j K_0(i-j)=0$. Transport the two legs of the odd pairing to a common end. In the two physical source kernels use $\eps^{-1}\exp_{q_i}^{-1}q_j$ for an ordinary difference, transport the remaining legs, and lift ordinary multivectors by the scaled horizontal splitting. Use the same choice of root in all subsequent orders.

\begin{lemma}\label{l:intrinsic23}
The intrinsic joint error can be canceled through order two by corrections of order two. For the corrected pair both errors of order three have zero critical harmonic projection.
\end{lemma}
\begin{proof}
In radial gauge the connection one-form satisfies
\[
\begin{aligned}
x^j A_j(x)&=0,\qquad (x^j\partial_j+1)A_i=x^j F_{ji},\\
A_i(x)&=\int_0^1 a x^j F_{ji}(a x)\,\dd a
=\tfrac12 x^j F_{ji}(0)+\tfrac13 x^j x^k \nabla_k F_{ji}(0)+O(|x|^3).
\end{aligned}
\]
For the coordinate connection the linear and quadratic coefficients are likewise linear in curvature and its derivative. Indeed torsion freeness gives symmetry in the two lower indices, the geodesic identity $\Gamma^i_{jk}(x)x^j x^k=0$ gives zero full symmetrization, and the antisymmetric derivative is determined by the curvature formula. At zero both $\Gamma\Gamma$ and its first derivative vanish. A difference tensor with zero antisymmetric derivatives would be fully symmetric, hence zero. The metric coefficients then follow from $\nabla g=0$. In the scaled geodesic equation the connection is $\eps\Gamma(\eps X)$, so its first two corrections are of orders two and three. Integrating this equation, and the parallel transport equation with $\eps A(\eps X)$, gives at those orders expressions linear in $\mathrm{Rm}$ and $\nabla\mathrm{Rm}$ respectively. The implicit center \eqref{e:centerM} has the same property since its linearized inverse at the constant configuration is $-1$. This argument also applies to the volume, horizontal lifts and covariance pairings.

For an intrinsic density $Z$ and a degree $-1$ transformation $h$ put
\[
\begin{aligned}
R^h&=\ee^{-[D,\mu_h]}R_X,\qquad S=\log Z,\qquad
F=Z^{-1}DZ,\qquad B=\log(R^h Z/Z),\\
\ell&=D+\{S,\cdot\},\qquad \mathcal T f=(R^h Z)^{-1}R^h(Z f).
\end{aligned}
\]
Apply $D$ twice to $Z$, and apply $D R^h=R^h D$ to $Z$ using $R^h Z=Z\ee^B$. The two results are
\begin{equation}\label{e:jointclosed}
\ell F=0,\qquad
\ell B+\tfrac12\{B,B\}=(\mathcal T-1)F.
\end{equation}
At the first surviving order $j$ these are $\mathbb D(F_j,B_j)=0$. Both entries are translation-invariant by \eqref{e:commonX}. Adding $\eps^j(f,h')$ to $(S,h)$ adds $\mathbb D(f,h')$ to that coefficient.

At $(Z_{\rm geo},0)$ both errors start at order two. If $Q_2$ is the second coefficient of $\log Z_{\rm geo}$ and $l_{X,2}$ that of the relative log transfer on the free density, then
\[
F_2=L_{\rm fr}Q_2,\qquad
B_2=(T-1)Q_2+l_{X,2} .
\]
These are unitary equivariant linear functions of the Kähler curvature. The two harmonic outputs have three and two indices respectively by free descent. The first is zero by the central element $-1$. The second requires at least one pairing of curvature indices by the unitary invariant theorem \cite{Weyl}, hence a Ricci trace. This gives $\mathcal P(F_2,B_2)=0$. Take
\begin{equation}\label{e:Zin}
(f_2,h_2)=-K(F_2,B_2),\qquad
Z^{\rm i}=Z_{\rm geo}\exp(\eps^2\widetilde f_2),\qquad
h^{\rm i}=\eps^2\widetilde h_2 .
\end{equation}
The tildes denote the lifts of Lemma~\ref{l:diff}. Equation \eqref{e:jointK} cancels order two. The first variation of a lifted second coefficient differentiates its curvature coefficient in the direction of the chosen root. Indeed scaled short logarithms and the changes of frame have no linear correction. All contraction matrices are parallel. Thus the new $F_3,B_3$ are linear in $\nabla\mathrm{Rm}$, since products of two nonconstant geometric terms start at order four.

For $B_3$ a map from five indices to two is zero by $-1$. For $F_3$ at least two of the five input indices must pair. A curvature trace gives $\nabla\operatorname{Ric}=0$. Pairing the derivative with a curvature index gives, up to the curvature symmetries and complex conjugation,
\[
g^{i\bar k}\nabla_i R_{j\bar k l\bar m}
=g^{i\bar k}\nabla_j R_{i\bar k l\bar m}
=\nabla_j\operatorname{Ric}_{l\bar m}=0 .
\]
The first equality is the Kähler differential Bianchi identity. This proves $\mathcal P(F_3,B_3)=0$. The frame group here is the full unitary group because the construction uses no choice of the phase of a holomorphic volume form.
\end{proof}

\subsection{From the intrinsic to the ambient variables}
First lift the entire density $Z^{\rm i}$ by horizontal lifts of its base vectors and multiply by normalized white noise in the additional fibres. Lift $h^{\rm i}$ by the same splitting. Use hats for these lifts. Then
\[
\pi_*\widehat Z=Z^{\rm i},\qquad
\pi_*\mu_{\widehat h}=\mu_{h^{\rm i}}\pi_*,\qquad
\pi_* \ee^{-[D,\mu_{\widehat h}]}R_{\rm in}
=\ee^{-[D,\mu_{h^{\rm i}}]}R_X\pi_* .
\]
The last equality follows from \eqref{e:pushK}. Terms with a vertical multivector in an eliminated direction can be added to $\widehat h$ without changing it. Write $P_N$ for the frozen projection and $I_N$ for inclusion. Let $\nu$ denote the additional fields, $\zeta_N$ their duals and $\kappa$ their sitewise covariance. Under conjugation by Wick pairing $\mathcal W_\kappa$ their differential is the derivation $\delta_N$ with $\delta_N\nu=0,\ \delta_N\zeta_N=C\nu$ for an invertible matrix $C$. Set
\[
\begin{aligned}
\epsilon_N(C\nu)&=\zeta_N,\qquad \epsilon_N\zeta_N=0,\qquad
\delta_N\epsilon_N+\epsilon_N\delta_N=n_N,\\
K_N&=\mathcal W_{-\kappa}\epsilon_N n_N^{-1}\mathcal W_\kappa,\qquad
L_{\rm fr}K_N+K_N L_{\rm fr}=1-I_N P_N .
\end{aligned}
\]
The first anticommutator is the number operator on both kinds of generators, hence on their algebra, with its inverse taken as zero on constants. The physical differential anticommutes with the odd homotopy. Also $P_N T=T_X P_N$ by \eqref{e:pushK}. Now $P_N\widehat F_2=P_N\widehat B_2=0$ by the preceding pushforward equations since lower errors vanish. Put
\[
f_N=-K_N\widehat F_2,\qquad b_N=\widehat B_2+(T-1)f_N,\qquad
h_N=K_N b_N .
\]
Then $L_{\rm fr}f_N=-\widehat F_2$ and
\[
L_{\rm fr} b_N=(T-1)(\widehat F_2+L_{\rm fr}f_N)=0,\quad
P_N b_N=0,\qquad L_{\rm fr}h_N=b_N .
\]
Every nonzero output of $K_N$ has a vertical dual leg, since the inverse Wick pairing leaves that leg in place. Use it as the root when lifting by Lemma~\ref{l:diff}. Add $\eps^2(f_N,h_N)$ with these lifts to the logarithm and transformation. The resulting $Z_0,h^+$ have both errors zero through order two and $\pi_*Z_0=Z^{\rm i}$ through order three. Projection of a relative insertion is $(Z^{\rm i})^{-1}\pi_*(Z_0 f)$. It is $P_N+O(\eps^2)$ and intertwines the two differentials and transfers through order two by the same density identities.

\step{The homotopy used in the interpolation}
Interpolate the base output by a short geodesic, the fibres affinely after transport and $K_\lambda$ affinely, from the intrinsic to the ambient data. Use the coordinates of \eqref{e:tubular} on multivector densities throughout. A change of coordinates acts by substitution, by its Berezinian on volume and by its full inverse differential on the dual legs. Write $C_h=[D,\mu_h]$, and split the actual lift of $v$ into the vector $V=(V_b,V_f\psi)$ and the remaining part $v_+$ of positive parameter order, as in \eqref{e:chainR}. Denote the deterministic map by $F_\lambda$ and take
\begin{equation}\label{e:midchain}
R_\lambda=
\ee^{-\lambda C_{v_+}}\varphi_{\lambda V}^*
\ee^{-(1-\lambda)C_{h^+}}\ee^{[D,K_\lambda]}(F_\lambda)_* .
\end{equation}
In each term of $J_\lambda$ replace one of the five factors by its indicated insertion. For the pushforward use the transpose of the $\dd\lambda$-coefficient of pullback on test forms, with the Cartan sign. It contains one $\partial_\lambda F_\lambda$ leg. For the heat and the first and third exponentials, respectively, use
\[
\begin{aligned}
J_\lambda^{\rm heat}
&=\int_0^1\ee^{(1-a)[D,K_\lambda]}(\partial_\lambda K_\lambda)
\ee^{a[D,K_\lambda]}\,\dd a,\\
J_{\lambda,h}&=\dot b\int_0^1\ee^{(1-a)b C_h}\mu_h\ee^{ab C_h}\,\dd a,
\qquad (b,h)=(-\lambda,v_+),(\lambda-1,h^+).
\end{aligned}
\]
Here a dot denotes $\partial_\lambda$ only in this interpolation. The pullback insertion is $-\mu_{W_\lambda}\varphi_{\lambda V}^*$, since $\varphi_{(\lambda+\delta)V}=\varphi_{\lambda V}\circ(1+\delta W_\lambda)+O(\delta^2)$, where
\[
\begin{aligned}
W_\lambda&=(1+\lambda\,dV)^{-1}V, &
dV&=\begin{pmatrix}
\partial V_b&0\\ (\partial V_f)\psi&V_f
\end{pmatrix},\\
[W_\lambda]_1&=V_1,&
[W_\lambda]_2&=V_2-\lambda\,dV_1 V_1 .
\end{aligned}
\]
In particular the odd component includes $-\lambda(\partial_{V_{b,1}}V_{f,1})\psi$. The unmarked factors commute with $D$. By the Cartan and Duhamel formulas, $\partial_\lambda R_\lambda=[D,J_\lambda]$. For a degree $-1$ sum $k$ independent of $\lambda$ use the corresponding sum on each lattice and set
\begin{equation}\label{e:conjR}
\begin{aligned}
U_\lambda&=\exp(\lambda[D,\mu_k]),\qquad R'_\lambda=U_\lambda^{-1}R_\lambda U_\lambda,\\
J'_\lambda&=U_\lambda^{-1}(J_\lambda+R_\lambda\mu_k-\mu_k R_\lambda)U_\lambda,
\qquad \partial_\lambda R'_\lambda=[D,J'_\lambda].
\end{aligned}
\end{equation}
Both $k$ and $v$ start at first order. For $j=1,2$ we claim
\[
[J'_\lambda]_0=0,\qquad
\deg_\lambda[R'_\lambda]_j\le j,\qquad
\deg_\lambda[J'_\lambda]_j\le j-1 .
\]
In scaled coordinates the two output points differ by $O(\eps)$ and the scaled connection is $O(\eps^2)$. Thus the interpolating acceleration is $O(\eps^4)$ and the transport along this segment differs from the identity by $O(\eps^3)$. Through order two each interpolation is affine. Each positive-order vertex of the heat expansion contributes at most one power of $\lambda$, and each power from the output transformations or $U_\lambda$ comes with a positive displacement order. The marked vertex differentiates one of these factors, lowering the degree by one. The two terms with $\mu_k$ already contain one positive order without a factor of $\lambda$.

In increasing order $j=1,2$, initially set $k_j=v_j=0$, and compute
\[
a_j=\left[\frac{J'_{1/2}Z_0}{R'_{1/2}Z_0}\right]_j,
\qquad k_j=-J a_j,\qquad v_j=p_2 a_j .
\]
To see precisely what this division means, write $C_k=\mu_{D k}+X_k$ where $X_k$ is the even derivation in the second order product formula. Thus $U_\lambda^{-1}\mu_fU_\lambda=\mu_{\exp(-\lambda X_k)f}$. On a finite period, putting $Z_\lambda=U_\lambda Z_0$, we find
\begin{equation}\label{e:midratio}
\frac{J'_\lambda Z_0}{R'_\lambda Z_0}=
\ee^{-\lambda X_k}
\left(
\frac{J_\lambda Z_\lambda+R_\lambda(k_{\rm fine} Z_\lambda)}
{R_\lambda Z_\lambda}-k_{\rm coarse}
\right).
\end{equation}
In the fraction every component disjoint from the distinguished insertion cancels. Indeed, when two ordered lists of times act on disjoint components, their order-preserving interleavings partition the product of the two time simplices. Their contribution therefore factors. The derivation outside the parentheses adds only terms meeting the differentiated component. The tree diameter bound and leaf summation preceding
\eqref{e:pushK} give finite rooted moments here as well. Take the large-period limit only after division. Periodizing the answer back to a finite lattice can give winding errors controlled by the unused moments.

The first surviving term is translation-invariant by \eqref{e:commonX}. The correction $k_j$ may use higher weights. For $v_j$, a degree $-1$ monomial with $q$ parameters in the axis quotient has $q+1$ dual legs. Its weight is at least $3(q+1)/2-q/2=q+3/2$. At weight two this forces $q=0$, and leaves only an ordinary dual leg or an odd dual leg with one odd field. These are exactly the allowed vector generators. The prescribed lift adds the terms of positive parameter order in \eqref{e:midchain}. At the current order the change in the ratio is
\[
(T-1)k_j-i v_j=-(1-i p_2)a_j-i p_2 a_j=-a_j .
\]
Indeed the new terms in \eqref{e:conjR} give the first difference, and the instantaneous output pullback gives the minus sign. All other terms contain an additional positive order. The first coefficient is constant in $\lambda$, so after the first choice it vanishes on the full interval. This justifies applying \eqref{e:commonX} again at $j=2$. The second coefficient is affine in $\lambda$. Hence, modulo $\eps^3$,
\begin{equation}\label{e:mid}
\mathcal H=J'_{1/2}=\int_0^1 J'_\lambda\,\dd\lambda,\qquad
\mathcal H Z_0=0,\qquad R'_1-R'_0=[D,\mathcal H].
\end{equation}
It follows from $DZ_0=0$ through order two that $Z^\sharp=U_1 Z_0$, $v^\sharp=v$ solve the ambient equations through that order. With $\ell_+=Z_0^{-1}D(Z_0\,\cdot\,)$, $H f=Z_0^{-1}\mathcal H(Z_0 f)$, and $\mathcal T'_i$ the normalized insertions at both endpoints, \eqref{e:mid} yields
\begin{equation}\label{e:midmark}
\mathcal T'_1-\mathcal T'_0=\ell_+ H+H\ell_+
\pmod{\eps^3}.
\end{equation}
For this last division the endpoint densities agree with $Z_0$ through order two. At the midpoint one first divides by $R'_{1/2}Z_0$ to cancel disconnected terms. Since $[J'_\lambda Z_0]_1=0$ along the path and $D Z_0=0\bmod\eps^3$, integration of \eqref{e:conjR} gives $R'_{1/2}Z_0/Z_0=1+O(\eps^2)$. Multiplication by this ratio changes $H f$ only at order three. The part of $\mathcal H(Z_0 f)$ disjoint from $f$ vanishes by $\mathcal H Z_0=0$. In particular both rows transform together,
\begin{equation}\label{e:coneH}
\begin{aligned}
d_a(f,l)&=(\ell_+ f,(\mathcal T'_a-1)f-\ell_+l),\quad
G_H(f,l)=(f,l+Hf),\\
d_1G_H(f,l)&=(\ell_+ f,(\mathcal T'_0-1)f-\ell_+l+H\ell_+ f)
=G_H d_0(f,l)\pmod{\eps^3}.
\end{aligned}
\end{equation}
The first coefficient $H_1$ reverses normal parity. In \eqref{e:tubular} the ordinary change at first order in scaled coordinates has components $-A_n X$ and $\mathrm{II}(X,X)/2$, where $A_n$ is the shape operator and $\mathrm{II}$ the second fundamental form. The fibre changes are off diagonal by the projection connections. Conjugation by normal reversal negates each of these vector fields and hence its Lie action on multivector densities. The initial intrinsic change has no such term. Both $J$ and $p_2$ preserve normal parity, so the first correction in \eqref{e:conjR} has the same sign. This proves the assertion. We use the full cubic coefficient of $U_1$ when taking the next density difference. Equation \eqref{e:mid} was needed only through order two.

\subsection{The two rows of the actual coefficient equations}\label{s:match}
Write $a\simeq b$ for a coefficient difference $O_{1,*}(u^{M})$ in the reserved position and target derivative norms. Here $M$ is fixed above the order needed for the expansion. This notation never includes the Taylor remainder after substitution $\eps=u$.

Let $K^p,\rho^p=\sigma^p$ denote the coefficients of \eqref{e:exactaug} given by \eqref{e:recur-shape} through degree three for $x=\sum_{j=1}^3 u^j x_j$. Re-expand at the common center each retained activity without omissions, with its original support, obtaining $k_\alpha^p$. Let $S_*^p$ denote the reference logarithm in the same coordinates with convention \eqref{e:freeconst}. With $\mathsf A^p$ the exclusion operator, set
\begin{equation}\label{e:Sp}
\begin{aligned}
S^p&= S_*^p+\sum_\alpha k_\alpha^p
\sum_{j=0}^2\frac{(-1)^j}{j+1}
((\mathsf A^p)^j\id)(S_\alpha),\\
h^p&=[Q_u(\beta)x_U]^p,\qquad
b_*^p=[P_u^{\rm hor}(\rho^p-r_u h^p)]^p .
\end{aligned}
\end{equation}
Here $P_u^{\rm hor}=P_u$ denotes the horizontal representative projection. The terms $1/(j+1)$ come from integrating the exclusion formula with all activities multiplied by the same $r\in[0,1]$. Since the activities begin at degree one, $j\le2$ suffices. On a finite period the exclusion sum $\Xi^p$ satisfies, modulo $\eps^4$,
\[
\exp(S^p-S_*^p)=\Xi^p,\qquad
\delta(S^p-S_*^p)=
\sum_\alpha(\delta k_\alpha^p)(1+\mathsf A^p)^{-1}\id(S_\alpha) .
\]
For a degree-zero variation, differentiate the untruncated expression first. The second formula is the exclusion of all labels conflicting with the differentiated one. The first follows by integrating that identity from zero activities.

Let $\pi_{\le1}$ retain at most one translation parameter, let $\pi_0$ set both translations to zero and let $\pi_\circ$ be the axis quotient. The finite coefficient equations give
\begin{equation}\label{e:retlog}
\pi_{\le1}\left(\log\frac{\mathscr R_{h^p}\ee^{S^p}}{\ee^{S^p}}
-\mathcal U^p(b_*^p)\right)\simeq0 .
\end{equation}
Here $\mathscr R$ is the expansion of the ambient transfer including the actual output transformation, with the prescribed field-independent normalization removed. We detail the order of this comparison. On a period larger than the retained diameters, label each occurrence of an input activity and each positive parameter position. Their supports determine the same conflict graph before and after regrouping. The exponential in \eqref{e:Sp} restores all disjoint input groups. On the output the fixed point row gives the same logarithm. Sum the cell divergences before taking horizontal classes. Opposite edges have identical interior fields for either registered radius, so their contributions cancel. Transferring the factor $\exp(-\mathcal U^p(b_*^p))$ to the other side gives the displayed sign.

In replacing finite integration rows by the complete frozen ones, take the logarithm first. A contraction with $b$ connected components occurs in all partitions of those components with total coefficient
\[
\sum_{\pi\in\operatorname{Part}([b])}(-1)^{|\pi|-1}(|\pi|-1)!
=[z^b]\, b!\log\left(\sum_{j\ge0}\frac{z^j}{j!}\right)=\id_{\{b=1\}} .
\]
Thus only one rooted connected term remains. The replacement includes the normalization determinant. Insert
\[
\delta A^{-1}=-A^{-1}(\delta A)A^{-1},\qquad
\delta\log\det A=\Tr(A^{-1}\delta A)
\]
and telescope the bounded number of changes in each Wick contraction. Each difference contains a tail row and a marked starting point in a trace. The moment bound along a tree absorbs the finitely many additional lengths, including the one from a scale derivative. Under the retained-row tail estimates the result is $\simeq0$ uniformly in the period. In particular one never multiplies this accuracy by the area of the period.

Throughout this subsection and the proof of Proposition~\ref{p:match},
$M_0$ in a frozen coefficient equation denotes $M_{\rm alg}|_v=L^{2-v}$
at $\eps=0$. In these equations
$\bar S=\sum_\ell\alpha_\ell\sum_{h=0}^{\ell-1}M_{\rm alg}^h$ and
$D^b=\sum_\ell\alpha_\ell M_{\rm alg}^\ell$.
The positive-order terms of the target average are retained on the known
side of \eqref{e:recur-shape}, where they act on lower-order coefficients.

An addition $(a',h')$ to the input coefficient $x_j$ changes that coefficient of the output by
\begin{equation}\label{e:newcolumn}
\delta S_j^p\simeq i a',\qquad
\delta b^p_{*,j}\simeq(M_0-1)a'-\mathsf u_0h' .
\end{equation}
To verify this before taking the horizontal quotient, let $I$ lift to both registered radii. At the current order each new coefficient occurs once. For fixed input and output radii the scaled transfer of $I a'$ is the corresponding lift of $M_0 a'$ times their two weights, and the observation with $j'$ steps gives $M_0^{j'}a'$ times the input weight. This follows by the joint reproduction at constant momentum. The tail row bound applies separately at each pair of radii. Summing the unit weights and using the averaged observation with probabilities $\alpha_\ell$ gives
\[
\begin{aligned}
D^b-\bar S(M_0-1)
&=\sum_{\ell}\alpha_\ell
\left(M_0^\ell-\sum_{h=0}^{\ell-1}M_0^h(M_0-1)\right)=1,\\
\begin{pmatrix}1-T&I\\ \bar A&-\bar S\end{pmatrix}
\binom{I a'}{(M_0-1)a'}&\simeq \binom0{a'} .
\end{aligned}
\]
The identity in the first line has zero derivative even with varying weights. At fixed scale source, the derivative of the field transformation is $-[D,\mu_{\mathcal U(h')}]$ on the free output. This cancels the change of the unprojected source in the activity equation. The horizontal projection then gives $\mathsf u_0h'$. The bounded inverse on the retained shapes takes the displayed residual to $\simeq0$, also under one derivative. This proves \eqref{e:newcolumn}.

Define $F^p=\pi_0(\ee^{-S^p}D\ee^{S^p})$. If both $F^p,b_*^p$ vanish below degree $j$ to the retained accuracy, put $f=[F^p]_j$, $k=[b_*^p]_j$. Apply $D$ to the density difference before using $\pi_0$. Since $D$ can remove at most one translation, \eqref{e:retlog} suffices. Its degree $j$ difference is the free density times $i k$. Using the chain equation first and $D^2=0$ in the axis quotient second gives
\[
(T-1)f\simeq\pi_0 L_{\rm fr}i k=i\mathsf v_0 k,\qquad
L_{\rm fr}\pi_\circ f\simeq0 .
\]
There is a small issue of invariance since the lower coefficients vanish only to the reserved accuracy. Let $g$ be a first unmatched sum, of degree one with translations removed or of degree zero in the axis quotient. Work with polynomials of bounded degree allowing a common scalar variable. Denote common translation derivatives by $\partial_{\rm cm}$. In the proof of \eqref{e:commonX} all lower terms and their required derivatives are $ \simeq0$. Taking the linear term in the change of base point gives $\partial_{\rm cm}g\simeq0$. Set
\[
H_a^{\rm cm}=\exp(a\,\partial_{\rm cm}\cdot\partial_{\rm cm}/2),\qquad
\widetilde T=H_{-g_0\log L}^{\rm cm}T,\qquad P=\sum_{a\le2}P_a .
\]
The exponential is a finite sum on these polynomials. Since the conditional mean preserves constants, $T$ commutes with common translation. Thus $(\widetilde T-T)g\simeq0$, and the undifferentiated and differentiated errors satisfy the same moment bounds. In $\widetilde T^m=H_{-g_0\log(L^m)}^{\rm cm}T^m$ this finite inverse cancels exactly the common covariance $\mathbf J$ in the proof of \eqref{e:freegap}. The remaining Taylor calculation is unchanged since an undifferentiated scalar has weight zero. On the enlarged horizontal quotient we obtain
\begin{equation}\label{e:approxinv}
\begin{aligned}
\widetilde T P=P\widetilde T&=iM_0p_{\le2},\qquad
\|\widetilde T^m(1-P)g\|_l\le C_l L^{-m/2}\|g\|_{l'},\\
(T-1)g\simeq i d\quad&\Longrightarrow\quad
(1-P)g=-\sum_{m\ge0}\widetilde T^m(1-P)
((\widetilde T-1)g-i d)\simeq0 .
\end{aligned}
\end{equation}
Here $d$ is a retained column. The constant term in the exponential was removed before estimating the difference, so this proof applies without an inverse heat operator on sections. To select a genuinely invariant class let $A_{\rm cm}$ record common derivatives of the extracted finite table. Then
\[
(1-A_{\rm cm}^\dagger A_{\rm cm})p_{\le2}g
\simeq p_{\le2}g,\qquad A_{\rm cm}(1-A_{\rm cm}^\dagger A_{\rm cm})=0 .
\]
Recover the smaller quotient as after Lemma~\ref{l:diff}. Apply this to $g=f,\ d=\mathsf v_0 k$.
Thus $w=p_{\le2} f$ satisfies
\begin{equation}\label{e:firstF}
f\simeq i w,\quad \mathsf z_0 w\simeq0,\quad
(M_0-1)w\simeq\mathsf v_0 k,\qquad
\mathcal F_u(x)=u^j(w,k)+O_{1,*}(u^{j+1}).
\end{equation}
For the last equality, mark a variational leg of the entire sum and move it to the origin. Recentring, transposition and reconstruction are linear on the relative insertion. Their positive-order terms act only on lower errors. At observation width $L^\ell$ the original bounded shape fits inside the window, since $DQ=o(Q^2)$. For the full lift retain its exponential tail estimate. The constant heat average fixes the invariant class. By the Euler reconstruction in \eqref{e:true-read}, the unweighted observation at order $j$ therefore gives $w$ at either width. For weight difference $\nu$ the actual weighted combination has coefficients
\[
c_{\ell\nu}=\frac{\alpha_\ell L^{-\ell\nu}}{D_\nu^b},\qquad
D_\nu^b=\sum_\ell\alpha_\ell L^{-\ell\nu},\qquad
\sum_\ell c_{\ell\nu}=1,\quad \sum_\ell\partial_s c_{\ell\nu}=0 .
\]
As the two widths are adjacent, one differentiates this fraction even at a zero individual weight. The Ward row uses $J_b$ itself, with $j_\nu(0)=1$ and $\partial_s j_\nu(0)=0$. On $w$ subtract its value at the kernel base point. Each remainder contains a displacement $u v$ and is $O_{1,*}(u)$ by the first kernel moment. On the error use the bounded kernel and its derivative at fixed landing point. This proves the last equality by \eqref{e:Ftrunc}, also with one total derivative.

In these comparisons an infinite moment sum, such as $J a$ in \eqref{e:Jfree}, is taken at fixed $u$. More precisely, a rooted coefficient $a$ with moment $l+h$ has
\[
\sum_{\diam\ge n/2}(1+\diam)^l |a|
\le (1+n/2)^{-h}\|a\|_{l+h}.
\]
After summing along a tree, this bounds the error of lifting a connected term at period $n$ by the same power of $n$ times a product of higher moments. Take $n\to\infty$ first. No estimate $Q^{-h}=O(u^M)$ is used. The errors denoted by $\simeq$ for the lattice coefficients come from the separate row estimates of \eqref{e:geotail} or from already estimated lower coefficients. The moment estimates in \eqref{e:freegap} then propagate those errors.

\subsection{Matching through the third order}
\begin{proposition}\label{p:match}
For the equations of Proposition~\ref{p:expansion} there is a comparison point $x_3$ with
\begin{equation}\label{e:matched}
x_3=O_{1,*}(u),\qquad
\mathcal F_u(x_3)=O_{1,*}(u^4).
\end{equation}
\end{proposition}
\begin{proof}
For the cutoff in $h^p$, \eqref{e:quant} gives
\[
\int v^\alpha K_\beta(p,v)\,\dd v
=\ii^{-|\alpha|}\partial^\alpha \beta(0)=\id_{\{\alpha=0\}} .
\]
The tail beyond the inner coordinate ball is $O_{1,*}(u^N)$ for every fixed $N$ by rapid decay. Thus $Q_u(\beta)$ acts as the identity to every retained order on these smooth comparison coefficients.

In increasing order $j=1,2$ match the two projected inputs to $\log Z^\sharp$ and $v^\sharp$. Take the new transformation coefficient equal to that of $v^\sharp$ in the axis quotient. For $\delta=[\pi_\circ S^p-\log Z^\sharp]_j$ and $k=[b_*^p]_j$, subtract the endpoint scale equation from \eqref{e:retlog}. Since the lower coefficients match, \eqref{e:commonX} applies and
\[
(T-1)\delta\simeq i\pi_\circ k,\qquad
\delta\simeq i p_{\le2}\delta .
\]
The second equality follows from \eqref{e:approxinv} with $g=\delta$, $d=\pi_\circ k$. Choose $a'$ lifting $-p_{\le2}\delta$ and use \eqref{e:newcolumn}. Recomputing the rows gives $\pi_\circ k\simeq\pi_\circ w\simeq0$. To correct the axis kernel, first choose $a''\in P^0$ with $d_C a''=-w$ on that kernel. Write $b=k+(M_0-1)a''$. Then
\[
\mathsf v_0 b\simeq (M_0-1)(w+\mathsf v_0 a'')\simeq0.
\]
Take $h''\in P^{-1}$ with $d_C h''=b_{J^0}$. The residual $b-\mathsf u_0h''$ has only a $P^0$ part up to the same accuracy, and $d_C$ kills it. By the two axis-kernel isomorphisms it vanishes to that accuracy. This proves both row identities through order two, with the projected density and transformation matched. Denote this point by $x_2$.

At $x_2$ use \eqref{e:firstF} with $j=3$. On a finite period first pull back the difference of the densities, taking
\[
Z^{\rm ret}=\pi_* U_1^{-1}\pi_\circ\ee^{S^p},\qquad
r=\big[\log(Z^{\rm ret}/Z^{\rm i})\big]_3 .
\]
Write $\mathfrak k$ for the degree $-1$ generator in \eqref{e:conjR}, reserving $k$ for the scale coefficient in \eqref{e:firstF}. We retain the products with lower order errors. Let $Z=\ee^{S^p}$, $\delta=\pi_\circ S^p-\log Z^\sharp$, $P^+(a)=(Z^{\rm i})^{-1}\pi_*(Z_0 a)$ and
\[
\beta=\ee^{-X_{\mathfrak k}}\delta,\qquad
V=\ee^{-X_{\mathfrak k}}\pi_\circ(Z^{-1} D Z),\qquad
\eta=\log(Z^{\rm ret}/Z^{\rm i}).
\]
By the conjugation used in \eqref{e:midratio}, $U_1^{-1}\pi_\circ Z=Z_0\ee^\beta$. Since $[D,U_1]=0$ and $\pi_*D=D\pi_*$,
\begin{equation}\label{e:connectedratio}
\ee^\eta=P^+(\ee^\beta),\qquad
(Z^{\rm ret})^{-1}D Z^{\rm ret}
=\frac{P^+(\ee^\beta V)}{P^+(\ee^\beta)} .
\end{equation}
Here the ratio for the marked term is formed after differentiating the density. Use \(P^+=P_N+\eps^2P^{(2)}+\cdots\), \(P^+(1)=1\) through degree three. Denote the joint cumulants of \(P_N\) by \(\kappa_m\), obtained by differentiating \(\log P_N\exp(\sum t_i a_i)\) once in each \(t_i\) at zero, with an external odd variable for an odd mark. Then
\begin{equation}\label{e:thirdcumulant}
\begin{aligned}
\beta_1&=\delta_1,\qquad \beta_2=\delta_2-X_1\delta_1,\qquad X_j=[X_{\mathfrak k}]_j,\\
\beta_3&=\delta_3-X_1\delta_2+(\tfrac12X_1^2-X_2)\delta_1,\\
r&=P_N\beta_3+P^{(2)}\beta_1+\kappa_2(\beta_1,\beta_2)
+\tfrac16\kappa_3(\beta_1,\beta_1,\beta_1),\\
[(Z^{\rm ret})^{-1}D Z^{\rm ret}]_3
&=P_N V_3+P^{(2)}V_1+\kappa_2(V_1,\beta_2)+\kappa_2(V_2,\beta_1)\\
&\hspace{11mm}+\tfrac12\kappa_3(V_1,\beta_1,\beta_1).
\end{aligned}
\end{equation}
The terms $P^{(2)}a$ are connected too. If $B_2$ denotes the second coefficient of $Z_0/(Z^{\rm i}Z_N)$, with $Z_N$ the normalized vertical noise density, then $P_N B_2=0$ and $P^{(2)}a=\kappa_2(B_2,a)$. For $m=2,3$,
\[
\|\kappa_m(a_1,\ldots,a_m)\|_l\le C_l\prod_i\|a_i\|_{l'},\qquad
\|X_j a\|_l\le C_l\|\mathfrak k_j\|_{l'}\|a\|_{l'} .
\]
The first bound follows by the partition sum after \eqref{e:retlog} and a tree of same-site pairings. In the second, the differentiated legs share a site. A scale derivative hits one factor at a time. Now $\delta_1,\delta_2,V_1,V_2\simeq0$, so $\eta_1,\eta_2\simeq0$ without any volume factor. Moreover $V_3\simeq\pi_\circ i w$. Finally the second order product rule gives
\[
(Z^{\rm ret})^{-1}D Z^{\rm ret}
=(Z^{\rm i})^{-1}D Z^{\rm i}
+(Z^{\rm i})^{-1}[D,\mu_\eta]Z^{\rm i}
+\tfrac12\{\eta,\eta\}.
\]
The commutator at zeroth order in the density is $L_{\rm fr}\eta$, and the bracket requires an intersection. Consequently
\begin{equation}\label{e:retF}
\begin{aligned}
r&\simeq P_N [\pi_\circ S^p-\log Z^\sharp]_3,\\
P_N\pi_\circ i w
&\simeq[(Z^{\rm ret})^{-1}D Z^{\rm ret}]_3\\
&\simeq[(Z^{\rm i})^{-1}D Z^{\rm i}]_3+L_{\rm fr}r .
\end{aligned}
\end{equation}
It remains to exhibit a primitive in the quotient without an undifferentiated scalar. Let $j_g$ denote the inclusion of this quotient in the enlarged one in degree $g$, and $s_{\rm sm},s_{\rm big}$ their differentials. At weight two in the reflected quotient, the calculation after Lemma~\ref{l:diff} gives $\im j_g=\ker A_{\rm cm}$ and $j_g$ is injective for $g=0,1$. By the base point change in \eqref{e:commonX}, $A_{\rm cm}\rho\simeq0$ for $\rho=p_2r$. Write
\[
\begin{aligned}
a&=j_0^\dagger(1-A_{\rm cm}^\dagger A_{\rm cm})\rho,\\
j_1^\dagger p_2 L_{\rm fr}r-s_{\rm sm}a
&=j_1^\dagger s_{\rm big}(\rho-j_0a)
=j_1^\dagger s_{\rm big} A_{\rm cm}^\dagger A_{\rm cm}\rho\simeq0 .
\end{aligned}
\]
This uses $s_{\rm big}j_0=j_1s_{\rm sm}$ and $j_1^\dagger j_1=1$. Thus the second term of \eqref{e:retF} contributes a boundary to the stated accuracy. Lemma~\ref{l:intrinsic23} treats the first.

Write $B$ for the physical harmonic coordinate after the projection $j_1^\dagger p_2P_N\pi_\circ i$. In the fixed splitting \eqref{e:splitU}, $B(W_E\oplus W_D)=0$ and $B_H=B|_{W_H}$ is an isomorphism. Thus \eqref{e:firstF} and \eqref{e:retF} give separately
\[
P_{W_D}w=\mathsf z_0^\dagger\mathsf z_0w\simeq0,\qquad
P_{W_H}w=B_H^{-1}Bw\simeq0 .
\]
For the scale row let $\mathfrak p$ negate the fluctuation, odd and dual variables, leaving the six parameters fixed. On coefficient series set $\mathfrak P f(\eps)=\mathfrak p f(-\eps)$, with $u$ and the radii fixed. In the coordinates of \eqref{e:tubular},
\[
\begin{aligned}
(-\eps)(-X)&=\eps X,\qquad (-\eps)(-n)=\eps n,\\
\mathfrak p\,\partial_{Y^i}\partial_{\eta_i}\,\mathfrak p
&=\partial_{Y^i}\partial_{\eta_i},\qquad
\mathfrak p\,\mathcal W_G\,\mathfrak p=\mathcal W_G .
\end{aligned}
\]
The base points and transports are unchanged. A scaled difference changes sign, a pairing removes two legs, and the full derivative of a change of variables transforms by conjugation. For the target convolution change the integration variable $v$ to $-v$. The centered kernels of $\mathsf H_\sigma^M$ and $Q_u(\beta)$ are even. In a horizontal derivative the coefficient term contains $\eps X_\mu$, which is fixed. Thus the two equations for the coefficient of order $j$ intertwine $(-1)^j\mathfrak p$ on the input and output. In particular $G_g^p$ at order zero commutes with $\mathfrak p$.
The intrinsic reference is fixed by $\mathfrak P$. In \eqref{e:midratio} the parameter $\lambda$ is unchanged, and the variation has its differentiated leg restored by the insertion. The same transformation rule therefore holds for the marked quotient. Choose the splittings in the first two orders invariant by averaging over $1,\mathfrak p$. The recursions for $\mathfrak k_j,v_j$ and \eqref{e:recur-shape} now preserve this rule by induction. In particular the order-three scale coefficient at $x_2$ satisfies $\mathfrak p k\simeq-k$.
On physical cohomology $\mathfrak p$ is the central frame change $-1$. On extra legs the contraction to physical cohomology removes only pairs or sets the remaining variables to zero. By \eqref{e:classes} both summands of $A_H$ have two indices. Hence
\[
P_{A_H}\mathfrak p=P_{A_H},\qquad
2P_{A_H}k=P_{A_H}(1+\mathfrak p)k\simeq0 .
\]
On $W_H$ the action is $-1$, which is why \eqref{e:retF} was needed.

Let $D_i=D_i(0)$ be the zero-frequency matrices of \eqref{e:D01}. For $E_3=(w,k)$, \eqref{e:firstF} gives $D_1E_3\simeq0$. In weight $a<2$, $\lambda_a=L^{2-a}-1\ne0$, and
\[
(w,k)-D_0(k/\lambda_a,0)
=\big((\lambda_a w-\mathsf v_0 k)/\lambda_a,0\big)\simeq0 .
\]
At weight two the orthogonal decomposition gives
\[
(1-D_0D_0^\dagger)E_3
=(P_{W_H} w,P_{A_H}k)+D_1^\dagger D_1E_3\simeq0 .
\]
All these inverses are fixed matrices on coefficients. Combining \eqref{e:newcolumn} and \eqref{e:firstF} gives
\[
\begin{aligned}
x_3&=x_2-u^3 D_0^\dagger E_3,\\
\mathcal F_u(x_3)&=u^3(1-D_0(0)D_0^\dagger)E_3+O_{1,*}(u^4)
=O_{1,*}(u^4).
\end{aligned}
\]
More explicitly, let a dot denote the total derivative in $s=\log u$ and $R_3=(1-D_0 D_0^\dagger)E_3$. With the coefficient accuracy $u^M$ fixed above,
\[
\begin{aligned}
\dot x_3&=\dot x_2-u^3D_0^\dagger(3E_3+\dot E_3),\\
\|u^3R_3\|+\|\partial_s(u^3R_3)\|
&\le4u^3(\|R_3\|+\|\dot R_3\|)\le C R^b u^{M+3},\\
\|\mathcal F_u(x_3)\|_\infty+
\left\|\frac{\dd}{\dd s}\mathcal F_{\ee^s}(x_3(s))\right\|_\infty
&\le C'R^{b'}(u^{M+3}+u^4).
\end{aligned}
\]
The $u^4$ term comes from \eqref{e:actualTaylor} and the passage through the actual inverse in Proposition~\ref{p:expansion}. The matrices at zero frequency are parallel and independent of $s$. Averaging their inner products gives all choices compatible with the real structure and finite symmetries.
\end{proof}

\section{An inverse estimate on continuous sections}\label{s:band}
We give a common argument for the two linear inverses used below. In particular the estimate of the parameter derivative will cost the same two powers of $u$ as that of the inverse.

Write $p(s)=C R^k$, with fixed exponents allowed to increase in a finite sequence of estimates. Here $\partial$ denotes $\partial_s$ or the derivative in a unit direction of an additional finite-dimensional parameter. The notation $O_{1,*}$ includes those derivatives separately.
On a smooth Hermitian bundle over the closed Riemannian target let $\Delta_c$ be a nonnegative self-adjoint operator of Laplace type with principal symbol $|\xi|^2\id$. This includes the connection Laplacian and the normalized Hodge Laplacians used below. Put
\[
|f|_{N,l}=\max_{0\le j\le l}N^{-j}\|\nabla^j f\|_\infty,\qquad
P_u=\varrho(u^2\Delta_c),\qquad
\|z\|_{(u)}=\|P_u z\|_{C^2}+u^{-2}\|(1-P_u)z\|_\infty .
\]
Here $\varrho$ is smooth, compactly supported and equal to one near zero. This is an equivalent complete norm for each $u>0$. Fix a smooth radial cutoff $\chi$ of the same kind and set $\psi(r)=\chi(r)-\chi(2r)$. Use the low piece and the dyadic pieces $\psi(\sqrt{\Delta_c}/N)$ for $N=2,4,\dots$.

\begin{lemma}\label{l:gain2}
Let $\mathscr L=L_2+K$ be an invertible smooth strongly elliptic system of order two with a smoothing finite-rank term $K$. If $J$ is a fixed smooth bundle homomorphism and $g_N=\psi(\sqrt{\Delta_c}/N)f$, then for every fixed $l$
\begin{equation}\label{e:gain2}
|g_N|_{N,l}+N^2|\mathscr L^{-1}Jg_N|_{N,l}
\le C_l\|f\|_\infty .
\end{equation}
The same bound holds at the low piece with $N=1$.
\end{lemma}
\begin{proof}
Write $m=\dim_{\R}M$, $h=N^{-1}$ and $P_N=\psi(h\sqrt{\Delta_c})$. Smooth functional calculus \cite{Zworski} gives, for every fixed $a,j$,
\[
|(h\nabla_x)^j(P_N-Q_h(\psi(|\cdot|)))(x,y)|
\le C_{a,j}h^{1-m}(1+\dist(x,y)/h)^{-a}.
\]
Indeed the principal symbol is obtained by integrating $(z-|\xi|^2)^{-1}$ against the almost analytic extension formula for $\psi(\sqrt{\cdot})$. Each subsequent coefficient contains a positive power of $h$. Expanding past order $a+j+m+1$ and integrating by parts in momentum gives the stated bound. It applies to the low cutoff as well. Integration in $y$ proves the first bound of \eqref{e:gain2}.

For the second bound decompose into dyadic bands. A classical parametrix for $\mathscr L$ differs from its inverse by a smoothing operator, by elliptic regularity \cite{Taylor}. Decompose the order $-2$ operator $\mathscr L^{-1}J=\sum_{r\ge1}K_r$ in local frequency bands $r=2^i$, including the smooth remainder at $r=1$. Rescaling $\xi=r\zeta$ and integrating by parts in $\zeta$ gives
\[
\begin{aligned}
|\nabla_y^j K_r(x,y)|&\le C_{a,j}r^{m-2+j}(1+r\dist(x,y))^{-a},\\
\|K_r\|&\le C r^{-2},\qquad \|K_r\Delta_c^2\|\le C r^2 .
\end{aligned}
\]
For the last estimate transfer all four derivatives to $y$. On the annulus use $\widetilde\psi(v)=v^{-4}\psi(v)$, extended by zero at the origin. Then
\[
\begin{aligned}
P_N&=N^{-4}\Delta_c^2\widetilde\psi(h\sqrt{\Delta_c}),\\
\|\mathscr L^{-1}JP_N\|
&\le C\left(N^{-4}\sum_{r<N}r^2+\sum_{r\ge N}r^{-2}\right)\le C'N^{-2}.
\end{aligned}
\]
Apply the interior estimates to $L_2 z=Jg_N-Kz$ on balls of radius $h$ after scaling them to unit size. The right side then has the factor $h^2$ and bounded scaled derivatives. This proves \eqref{e:gain2} without interchanging the spectral cutoff and $\mathscr L^{-1}$. For the low piece use regularity on fixed balls.
\end{proof}

\begin{proposition}\label{p:twoinverse}
Let $\mathscr L$ be as in Lemma~\ref{l:gain2} and independent of the parameters. Suppose $A$ acts on continuous sections and is continuously differentiable in operator norm. Take $\partial$ to be one of the parameter derivatives specified above. Suppose, for some $\sigma>0$,
\begin{equation}\label{e:tworeg}
\begin{aligned}
A&=Q_u(H)+O_*(u^\sigma),\qquad \partial A=O_*(1),\\
\|(A-u^2\mathscr L)f\|_\infty
+\|(\partial(A-u^2\mathscr L))f\|_\infty
&\le p(s)(uN)^3 |f|_{N,l},\qquad 1\le N\le u^{-1}.
\end{aligned}
\end{equation}
Here $l$ is fixed and sufficiently large. The fixed smooth symbol $H$ equals one outside a fixed ball, is invertible off zero and satisfies
\[
\|\nabla_x^a\partial_k^\gamma H^{-1}\|
\le C_{a,\gamma}|k|^{-2-|\gamma|},\qquad 0<|k|\le1 .
\]
Then for all small $u>0$ the inverse exists and
\begin{equation}\label{e:inv-cost}
\begin{aligned}
\|A^{-1}\|&\le Cu^{-2},\qquad
\|(\partial A)A^{-1}\|\le p(s),\\
\|A^{-1}f\|_{(u)}+\|(\partial A^{-1})f\|_{(u)}
&\le p(s)u^{-2}\|f\|_\infty .
\end{aligned}
\end{equation}
\end{proposition}
\begin{proof}
Fix $b$ and put $\tau=R^{-b}$, $\Lambda=\tau/u$, $P_\Lambda=\chi(\sqrt{\Delta_c}/\Lambda)$. For the low and high parts take
\[
U_l=u^{-2}\mathscr L^{-1}P_\Lambda,\qquad
U_h=Q_u\bigl(H^{-1}(1-\chi(|k|/\tau))\bigr).
\]
Write $P_\Lambda=\sum_{N\le C\Lambda}P_N$ for the dyadic decomposition ending at $\Lambda$. The top band need not be at an integral scale. Set $U_N=u^{-2}\mathscr L^{-1}P_N$. Apply \eqref{e:tworeg} to
the smooth section $U_N g$, estimating its scaled derivative norms
by Lemma~\ref{l:gain2}. This requires no restriction on the spectral support of $U_N g$,
and $\mathscr L^{-1}$ need not commute with $P_N$. We obtain
\begin{align*}
\| A U_N-P_N\|+\|(\partial A)U_N-2(\partial s)P_N\|
&\le C R^{k_0}(uN)^3(uN)^{-2}= C R^{k_0}uN.
\end{align*}
Here $\partial$ acts only on $A$ and $2(\partial s)P_N=(\partial u^2)\mathscr L U_N$. The term is present for the scale derivative even on a fixed band. Summing before taking the norm of the leading term gives
\begin{align*}
\|U_l\|&\le C u^{-2}\sum_{N\le C\Lambda}N^{-2}\le C'u^{-2},\\
\|A U_l-P_\Lambda\|+\|(\partial A)U_l-2(\partial s)P_\Lambda\|
&\le C R^{k_0}\sum_{N\le C\Lambda}uN
\le C' R^{k_0-b}.
\end{align*}
For the high part, the required seminorms of its symbol minus the identity are bounded by $C\tau^{-m}$ for some fixed $m$. Using symbol multiplication and comparing $Q_{1/\Lambda}(\chi)$ to $P_\Lambda$ gives
\[
\|U_h\|\le C\tau^{-m},\qquad
\|A U_h-1+P_\Lambda\|
\le p(s)(u^\sigma+u)\tau^{-m}+C u/\tau .
\]
Choose $b>k_0+1$ and then $u$ small. At fixed $u$, $U_l$ has finite rank and $U_h-1$ has smooth kernel by \eqref{e:quant}. Thus $U=U_l+U_h$ has index zero by the Fredholm alternative. We will also use the following implication in Section~\ref{s:compress},
\begin{equation}\label{e:fredU}
\|1-AU\|<1/2
\ \Longrightarrow\ AU\ \text{invertible}
\ \Longrightarrow\ \ker U=0
\ \Longrightarrow\ \im U=\text{the whole space}.
\end{equation}
Thus $A=(AU)U^{-1}$ is invertible and
\[
A^{-1}=U(AU)^{-1},\qquad
\|A^{-1}\|\le 2\|U\|\le C u^{-2},\qquad
\|(\partial A)A^{-1}\|\le2\|(\partial A)U\|\le p(s) .
\]
To prove the other bound, decompose $A^{-1}f=z_l+z_h$ by applying $U_l,U_h$ to $(AU)^{-1}f$. Then
\[
\|z_l\|_{C^2}\le C u^{-2}(1+|\log u|)\|f\|_\infty,\qquad
\|z_h\|_\infty\le p(s)\|f\|_\infty .
\]

For $B=P_u$ or $\partial_s P_u$ the spectral kernel bounds yield
\begin{align*}
\|Bz\|_{C^j}&\le C_j u^{-j}\|z\|_\infty,\\
\|Bz\|_{C^j}&\le C_j(1+|\log u|)u^{-(j-2)_+}\|z\|_{C^2},\\
\|(1-P_u)z\|_\infty+\|(\partial_s P_u)z\|_\infty
&\le C u^2\|z\|_{C^2}.
\end{align*}
For the second bound apply the multiplier $N^2\Delta_c^{-1}$ on each annulus to $\Delta_c z$. For the third, factor out $u^2\Delta_c$ and sum the remaining multipliers over $uN\gtrsim1$ with bounds $C(uN)^{-2}$. More generally for a cutoff equal to one near zero and $2a\le l$ the same argument gives
\begin{equation}\label{e:tailB}
\|(1-P_u)z\|_\infty+\|(\partial_s P_u)z\|_\infty
\le C_a (uN)^{2a}|z|_{N,2a}.
\end{equation}
Use the first estimate on $z_h$ and the next two on $z_l$. This proves the bound on $\|A^{-1}f\|_{(u)}$. Finally, in the fixed space of continuous sections,
\[
\|(\partial A^{-1})f\|_{(u)}
=\|A^{-1}((\partial A)A^{-1})f\|_{(u)}
\le p(s)u^{-2}\|f\|_\infty .
\]
Only $A$ was differentiated. There is no derivative of the number of dyadic pieces.
\end{proof}

\section{Solving the augmented equation}\label{s:aug}
Write $Q_u$ for quantization in the target variables. The star in $Q_u(a^*)$ takes the adjoint of a matrix symbol. All estimates on an operator with no spaces indicated use continuous sections in the supremum norm.

\subsection{The frozen matrices}
Write $U,A,W,Z$ for the fibres of the four successive free tables, with $Z$ the variational test space. Use $\mathsf u,\mathsf v,\mathsf z$ for their polynomial arrows in the scaled real cotangent variable $k$. Put $X_0=A\oplus U$, $X_1=W\oplus A$. At weight $w$ set
\begin{equation}\label{e:D01}
\begin{aligned}
\lambda&=L^{2-w}\ee^{-s_0|k|^2/2}-1,\quad
\omega=\beta+(1-\beta)\tau_w^b,\\
D_- r&=(\beta\mathsf u r,\lambda r),\\
D_0(f,g)&=(\omega\mathsf v f,\lambda f-\beta\mathsf u g),\\
D_1(w',b)&=(\beta\mathsf z w',\lambda w'-\omega\mathsf v b).
\end{aligned}
\end{equation}
The cutoff $\beta$ is one on a fixed ball containing all the zeros of $\lambda$ in its interior. Here $\tau_w^b$ is the normalized heat multiplier. By $\mathsf v\mathsf u=\mathsf z\mathsf v=0$ we have $D_0D_-=D_1D_0=0$. At $\lambda\ne0$,
\[
\begin{aligned}
D_0(f,g)=0&\ \Longrightarrow\ (f,g)=D_-(g/\lambda),\\
D_1(w',b)=0&\ \Longrightarrow\ (w',b)=D_0(b/\lambda,0).
\end{aligned}
\]
At $\lambda=0$, $k\ne0$ one has $w<2$, $U=0$, $\omega=\beta=1$. Corollary~\ref{c:nonzero} gives $\ker\mathsf v=0$ and $\ker\mathsf z=\im\mathsf v$. Thus the only exception to exactness is $w=2,k=0$. Use parallel orthogonal splittings there,
\begin{equation}\label{e:splitU}
\begin{aligned}
U&=U_1\oplus U_H,& U_H&=\ker\mathsf u_0,\\
A&=A_E\oplus A_H\oplus A_D,&
A_E&=\im\mathsf u_0,\quad A_D=(\ker\mathsf v_0)^\perp,\\
W&=W_E\oplus W_H\oplus W_D,&
W_E&=\im\mathsf v_0,\quad W_D=(\ker\mathsf z_0)^\perp .
\end{aligned}
\end{equation}
Here is a simultaneous choice of the splittings. In each fibre let $B$ denote the physical harmonic coordinate obtained by projecting out the extra legs and passing to the axes. Extend this coordinate to the whole physical table by the orthogonal splitting there. On the cycle space $Z_g$ of the original table we have $\ker B\cap Z_g=\operatorname{im}d_{g-1}$, where $d_{g-1}$ is the incoming arrow of \eqref{e:arrows} at zero and $d_{-2}=0$. Indeed use \eqref{e:axisiso} and the counting homotopy on the extra equation pairs at the
opening of Section~\ref{s:eqpairs}. Choose a right inverse $J_g$ on the harmonic coordinate with image in the physical cycles. This is possible since the equation pairs with extra legs contract independently and the translation-letter reduction preserves their number. Given any complement $D_g$ of $Z_g$, replace it by
\[
D'_g=(1-J_g B)D_g\subset\ker B,\qquad
Z_g\oplus D'_g=\operatorname{im}d_{g-1}\oplus J_g B Z_g\oplus D'_g .
\]
The change is the identity modulo $Z_g$. Make the last three summands orthogonal, giving the middle one the metric of its physical coordinate. Use invariant initial splittings for the unitary frame groups and the finite symmetries, including reversal of the extra legs. The choices then extend by parallel transport. Thus the harmonic coordinate of a vector is defined even before we know it is a cycle.

The subscript $0$ indicates $k=0$. Write $P_H$ for projection onto $U_H$, $C:X_0\to A_H$ and $C_b:X_1\to A_H$ for the two coordinate projections. Take $0\le\chi_0\le1$ smooth radial, equal to one near zero, supported in a small ball where $\beta=1$. This term is used at weight two only. Define
\begin{equation}\label{e:augmat}
G r=(\beta\mathsf u r,\lambda r-\chi_0 P_H r),\qquad
\mathbb A=\begin{pmatrix}
D_0^*D_0+C^*\chi_0 C&G\\ G^*&0
\end{pmatrix}.
\end{equation}
\begin{lemma}\label{l:augmat}
The inverse of $\mathbb A$ is uniformly bounded, and is a constant matrix plus a symbol with uniformly bounded Schwartz seminorms of each required order.
\end{lemma}
\begin{proof}
Suppose $\mathbb A(\xi,r)=0$. Pair the upper equation with $\xi$ and use the lower equation. Then
\[
0=|D_0\xi|^2+\chi_0|C\xi|^2,\qquad G^*\xi=0 .
\]
At exact frequencies $\xi=D_-a$. When $U\ne0$ the weight is two and $k\ne0$, hence $\lambda<0$ and
\[
G^*D_-=\beta^2\mathsf u^*\mathsf u+\lambda^2-\lambda\chi_0 P_H>0 .
\]
This gives $\xi=0$. At the exceptional frequency $D_0\xi=0$ leaves $A_E,A_H,U_H$. The equation $C\xi=0$ removes $A_H$. The two orthogonal parts of $G^*\xi=0$ remove $A_E,U_H$. Finally $G$ is injective by its second component for $k\ne0$ and by $\ker\mathsf u_0=U_H$ at zero. Thus $r=0$. On the inner ball all matrices are fixed. On a compact outer annulus $\lambda$ is separated from zero, and the same proof works at any limit of $\omega$, including zero. At infinity the matrix tends uniformly to its invertible constant term. The inverse derivative formula proves the seminorm assertion.
\end{proof}

\subsection{The bounded inverse and the remaining variable}
Let $B_\chi$ denote the smooth spectral multiplier of the reference connection Laplacian $\Delta_c$ with radial profile $\chi$ at scale $u$. For $\chi(k)=\varrho(|k|^2)$, this means $B_\chi=\varrho(u^2\Delta_c)$. Write $B_0=B_{\chi_0}$. Choose $\eta$ equal to one near zero with support where $\chi_0=1$ and $0\le\eta\le1$. For a section of $A_H$ let $\Pi$ be the target harmonic projection specified below. Put $x_3$ equal to the third-order comparison point. For $\zeta=(\xi,r)$ and $y\in C^0(M,A_H)$ set
\begin{equation}\label{e:aug}
\begin{aligned}
e&=\mathcal F_u(x_3+\xi),\\
\mathfrak P_u(\zeta,y)&=
\binom{Q_u(D_0^*)e+Q_u(G)r+C^*B_0(C\xi-y)}
{Q_u(G^*)\xi} .
\end{aligned}
\end{equation}
The constraint is on the displacement $\xi$. Theorem~\ref{t:compat} and Proposition~\ref{p:match} give the following estimates for $\mathcal F_u$ and its compatibility operator. On the balls $\|x\|\le c u^\alpha$, $0<\alpha<1$, they are
\begin{equation}\label{e:reginput}
\begin{aligned}
\mathscr B_{u,x}\mathcal F_u(x)&=0,\qquad
\|\mathcal F_u(x_3)\|+\|\partial_s(\mathcal F_u(x_3))\|
\le p(s)u^4,\\
\|\mathcal F_u'(x)-Q_u(D_0)\|+
\|\mathscr B_{u,x}-Q_u(D_1)\|&\le p(s)(u+\|x\|).
\end{aligned}
\end{equation}
We use bounds $p(s)$ on the finite number of input derivatives and one scale variation. The composition estimate for $Q_u$ gives
\[
T=D_\zeta\mathfrak P_u=Q_u(\mathbb A)+O_*(u^\alpha),
\qquad
TQ_u(\mathbb A^{-1}),\ Q_u(\mathbb A^{-1})T
=1+O_*(u^\alpha) .
\]
The two norm series give one inverse $T^{-1}=Q_u(\mathbb A^{-1})+O_*(u^\alpha)$. In particular $T^{-1}$ is bounded independently of $u$. On a ball of radius $c u^\alpha$ the map
\[
\zeta\longmapsto\zeta-
T(0,0)^{-1}\mathfrak P_u(\zeta,y)
\]
has derivative bounded by $p(s)u^\alpha<1/2$. Its value at zero has norm at most $C\|B_0 y\|+p(s)u^4$, below half the radius if $\|y\|\le c' u^\alpha$ with $c'$ sufficiently small. Thus a unique solution $Z_u(y)=(\xi_u(y),r_u(y))$ in this ball exists. Differentiation gives
\[
D_y Z_u=T^{-1}\binom{C^*B_0}0,\qquad
D_y^2 Z_u[f,g]=-T^{-1}D_\zeta^2\mathfrak P_u
[D_y Z_u f,D_y Z_u g] .
\]
At every higher derivative the highest unknown occurs with the same $T$. At $y=0$ the explicit $s$-derivatives of $\mathfrak P_u$ at $Z_u(0)$ and at zero differ by at most $p(s)\|Z_u(0)\|$. Hence \eqref{e:reginput} controls the derivative as well as the value. Define
\begin{equation}\label{e:Scal}
\begin{aligned}
e(y)&=\mathcal F_u(x_3+\xi_u(y)),\\
\mathcal S_u(y)&=y-C\xi_u(y)-B_\eta C_b e(y)+u^2\Pi C\xi_u(y),\\
Z_u(0),\ e(0),\ \mathcal S_u(0)&=O_{1,*}(u^4),\qquad
D_y^j(\mathcal S_u-1)=O_{1,*}(1),\quad 1\le j\le3 .
\end{aligned}
\end{equation}
Here $1$ stands for the identity map. The dependence of $\mathcal S_u-1$ on $y$ is through $B_0 y$. This multiplier has finite rank for each fixed $u$. The derivative $A=D_y\mathcal S_u(0)$ is therefore the identity plus a finite-rank operator. Its symbol comparison is
\begin{equation}\label{e:firstsymbol}
\begin{aligned}
\binom{Z(k)}{R_0(k)}&=\mathbb A(k)^{-1}\binom{C^*\chi_0(k)}0,\qquad
H(k)=1-C Z(k)-\eta(k) C_bD_0(k) Z(k),\\
A&=Q_u(H)+O_*(u),\qquad \partial_s A=O_*(1).
\end{aligned}
\end{equation}
Indeed at $y=0$ one has $\|x_3+\xi_u(0)\|=O_*(u)$, so the error in $T^{-1}$ improves to $O_*(u)$. On the support of $\chi_0$ the symbols are independent of the integer observation steps. Outside it $H=1$.

\subsection{The transition annulus}
Let $\xi=Z(k)z$, $r=R_0(k)z$, $e=D_0\xi$, $|z|=1$ and $q=|k|$. The arrows induced on the free classes by the degree-one parts of $\mathsf u,\mathsf v$ are denoted by $d_U(k),d_A(k)$. At zero one has $(\xi,r,e)=(C^*z,0,0)$. In the first-order equation $D_1(0)e_{[1]}=0$. The $A_D,U_1$ components of the upper equation in \eqref{e:augmat} kill the $W_E,A_E$ components of $e_{[1]}$. Hence
\[
e_{[1]}=(d_A(k)z,0),\qquad r_{[1]}=0,\qquad C\xi_{[1]}=0 .
\]
In fact the scale component is $-\mathsf u_0(\xi_U)_{[1]}$, so its vanishing also gives $(\xi_U)_{[1]}\in U_H$. Projecting $G^*\xi=0$ to $U_H$ gives $(\xi_U)_{[1]}=d_U(k)^*z$. Consequently
\begin{equation}\label{e:Hzsmall}
\begin{aligned}
C_b e&=-\tfrac12s_0q^2 z-d_U(k)d_U(k)^*z+O(q^3),\\
z-C\xi&=C D_0^*e+C G r=d_A(k)^*d_A(k)z+O(q^3).
\end{aligned}
\end{equation}
In the second line $CG(0)=0$, $r=O(q^2)$ and $\lambda C_b e=O(q^4)$. Choose the support of $\eta$ so that $-\Re\ip z{C_b e}\ge s_0 q^2/4$ there. Pair the equation in \eqref{e:firstsymbol} with $\xi$ where $\chi_0=1$. Then
\[
\Re\ip z{Hz}
=|z-C\xi|^2+|D_0\xi|^2-\eta\Re\ip z{C_b e}
\ge |z-C\xi|^2+|D_0\xi|^2+\eta s_0 q^2/4
\]
on the support of $\eta$. For $\eta=0$, $Hz=0$ would give $z=C\xi$, whence $D_0^*D_0\xi+G r=0$ and $G^*\xi=0$. For $k\ne0$ the proof of Lemma~\ref{l:augmat} then gives $\xi=0$. Thus $H(k)$ is invertible for $k\ne0$ even where $\eta$ approaches zero. At the origin \eqref{e:Hzsmall} gives
\[
\|\partial_k^\alpha H(k)^{-1}\|
\le C_\alpha |k|^{-2-|\alpha|}.
\]

\subsection{Inserting a section of the free cohomology}
Work on the physical axis quotient in weight two. Choose a parallel linear section of the quotient by total derivatives. For its polynomial representative $a$, let $i_o(a)$ be the summand rooted at $o$ of $i(a)$ in \eqref{e:projectfree}. In particular the spline weight in this summand is $\vartheta(z-o)$. Under translation of every lattice scalar by $h$, the row $J_z^\gamma$ translates only the scalar value by $h$. Since Wick contraction commutes with constant translations this gives
\[
i_o(P)(\{X_i+h\})=i_o(P(X+h))(\{X_i\}) .
\]
For $q_o$ the field at $o$, compute the polynomial below at $q_o$, taking the indicated substitution after the Wick operations,
\begin{equation}\label{e:Iinsert}
I_\eps a=\sum_o\sum_{j=0}^3\frac{\eps^j}{j!}\,
i_o\!\big(X^{\otimes j}\cdot\nabla_{(j)}a(q_o)\big)
\big|_{X_i=\eps^{-1}\exp_{q_o}^{-1}q_i}.
\end{equation}
Read the other legs by short parallel transport and use the horizontal and vertical splitting of \eqref{e:intrinsicK} for multivectors. In the flat calculation the coefficient of $\eps^m$, $m\le3$, is
\begin{align*}
&\sum_o\sum_{j=0}^m
\frac{i_o\big((X-X_o)^{\otimes j}X_o^{\otimes(m-j)}
\cdot\nabla_{(m)}a\big)}{j!(m-j)!}
=\frac1{m!}i\big(X^{\otimes m}\cdot\nabla_{(m)}a\big).
\end{align*}
In this line $X_o$ is an external value until the contraction has been made. Lemma~\ref{l:intrinsic23} shows that the changes of the difference and of the splitting start in order two and are linear there in curvature. At order two only $j=0$ can meet such a correction. It follows, in the notation of \eqref{e:jointclosed}, that
\begin{align}
I_\eps a&=i(a)+\eps i(X\cdot\nabla a)
+\eps^2\left(\tfrac12 i(X^{\otimes2}\cdot\nabla_{(2)}a)
+U_2(\mathrm{Rm},a)\right)+O(\eps^3),\nonumber\\
(\mathcal T-1)I_\eps a&=O(\eps^2),\qquad
\ell I_\eps a-I_\eps(s_*a)=\eps i(b_1)+O(\eps^2).\label{e:insertest}
\end{align}
Indeed \eqref{e:threefree} on sums acts by common heat averaging in weight two, fixing the constant and affine terms. For the differential, Lemma~\ref{l:heatcomm} applies to polynomials. If $\mathfrak s a-\widetilde{s_*a}=\sum_\mu\mathcal D_\mu v^\mu$ with a parallel choice of primitives, the affine term is represented by
\[
b_1\equiv
\sum_i(\mathfrak s X^i)\nabla_i a
-\sum_{\mu,i}(\mathcal D_\mu X^i)\nabla_i v^\mu .
\]
The second term comes from integrating $X^i\mathcal D_\mu\nabla_i v^\mu$ by parts. In particular this representative has no undifferentiated value $X$. If $s_*a=0$, then $s_* b_1=0$ by $\ell^2=O(\eps^3)$ and $p_2 i=1$. The first-frequency calculation of Proposition~\ref{p:origin} now gives $[b_1]=d_1(\nabla)[a]$. This also describes the derivative of the quotient coordinates.

\subsection{The commutator at third order}
For the actual low-frequency comparison we need the curvature terms, including the block from endomorphisms to mixed forms. Work first in the intrinsic coefficients through order three, with formal displacement $\varepsilon$. Let $Z$ be the intrinsic density matched through order two and $R$ the normalized transformation including the output change of variables. Write
\[
F=Z^{-1}DZ,\qquad B=\log(RZ/Z),\qquad
\ell=D+\{\log Z,\cdot\},\qquad
\mathcal T f=(RZ)^{-1}R(Zf).
\]
Here $F,B$ start at order three. On a finite period apply $DR=RD$ to $Z f$ and place $F$ to the left of $f$. Since the output differential is $\ell+\{B,\cdot\}$ and the output residual is $\mathcal T F$,
\begin{equation}\label{e:thirdcomm}
[\ell,\mathcal T]f=\mathcal T(Ff)-(\mathcal T F)(\mathcal T f)-\{B,\mathcal T f\}.
\end{equation}
Write $L=L_{\rm fr}$ in this calculation, $T$ for the free transfer, and take the ordered covariance
\[
C_T(f,g)=T(fg)-(Tf)(Tg).
\]
For a frozen closed invariant sum $a$, $La=0,\ Ta=a$, the coefficient of order three is $C_T(F_3,a)-\{B_3,a\}$. It suffices that this combination vanish in the critical cohomology. The third-order equations and the vanishing of their harmonic projections give, by the joint free contraction,
\[
\begin{aligned}
LF_3&=0,\qquad (T-1)F_3=L B_3,\\
F_3&=L p,\qquad B_3=(T-1)p-L q,\qquad |p|=0,\ |q|=1\pmod2 .
\end{aligned}
\]
With $p$ on the left the BV product formula gives
\begin{align*}
L C_T(p,a)&=C_T(Lp,a)+T\{p,a\}-\{Tp,a\},\\
L\{q,a\}&=\{Lq,a\},\\
C_T(F_3,a)-\{B_3,a\}
&=L\big(C_T(p,a)+\{q,a\}\big)-(T-1)\{p,a\}.
\end{align*}
The bracket fixes one common site, and the covariance contains a line between the two sums. Their moments are finite. Each term is invariant under common translation of the tangent variables. On these sums $p_2(T-1)=0$ and $p_2L=s_*p_2$. Thus the desired cohomology class is zero.

Let $I_\varepsilon$ be the compatible lift. For a closed class $a$ use the coefficients
\[
\begin{aligned}
(\mathcal T-1)I_\varepsilon a&=\varepsilon^2 P_\varepsilon,\qquad
P_0=A_2(a),\\
\ell I_\varepsilon a&=\varepsilon I_\varepsilon b_1+
\varepsilon^2 Q_\varepsilon,\qquad
[b_1]=d_1(\nabla)[a].
\end{aligned}
\]
The order-two part of \eqref{e:thirdcomm} yields $s_*p_2A_2(a)=0$ on a closed representative and $s_*p_2 A_2(a)=p_2 A_2(s_*a)$ on the adjacent degrees. Indeed subtract the lift of $s_*a$ and the compatible first-order term in the second line. The remaining order-two term is hit by $T-1$ and killed by $p_2$. Denote the induced operator in degree $g$ by $A_H^g$. At the next order, division by $\varepsilon^2$ gives
\begin{align*}
\ell P_\varepsilon
&=(\mathcal T-1) Q_\varepsilon+\varepsilon A_2(b_1)
+\varepsilon\big(C_T(F_3,a)-\{B_3,a\}\big)
\pmod{\varepsilon^2}.
\end{align*}
For a compatible sum $P$ the first coefficient satisfies
\[
P_1(X+v)-P_1(X)=\nabla_v P_0 .
\]
Apply $p_2$ before taking a representative. A second common translation difference kills the resulting class. Common heat averaging therefore fixes it, so $p_2(T-1)P_1=0$ and likewise for $Q_1$. Let $c$ represent $p_2P_0$ by the fixed parallel splitting. The difference $p_2P_1-X^i\nabla_i c$ is invariant in the enlarged quotient, hence has a representative $w$ without $X$ by Section~\ref{s:intrinsic}. Choose $v^\mu$ with $\mathfrak s c=\sum_\mu\mathcal D_\mu v^\mu$, possible because $s_*p_2P_0=0$. The calculation in \eqref{e:insertest} gives
\begin{align*}
p_2 L P_1
&\equiv \mathfrak s w+\sum_i(\mathfrak s X^i)\nabla_i c
+\sum_{i,\mu}X^i\mathcal D_\mu\nabla_i v^\mu\\
&\equiv \mathfrak s w+\sum_i(\mathfrak s X^i)\nabla_i c
-\sum_{i,\mu}(\mathcal D_\mu X^i)\nabla_i v^\mu ,\\
[p_2 L P_1]&=d_1(\nabla)[c].
\end{align*}
Only the last line passes to cohomology. We did not need $LP_0=0$. In normal coordinates $\ell$ and $\mathcal T$ have no first-order intrinsic term. Substitution in the order-three identity now gives
\begin{equation}\label{e:commcurv}
d_1(\nabla)A_H^g=A_H^{g+1}d_1(\nabla),\qquad g=-1,0 .
\end{equation}

\subsection{Identification of the curvature endomorphisms}\label{s:curv}
Put $T=T^{*1,0}M$, $E=T\otimes\bar T$. In this paragraph $T$ denotes a bundle. The parallel identifications from descent are
\begin{equation}\label{e:descent3}
U_H=\cD^1,\qquad A_H=\cD^2\oplus E,\qquad
W_H=\cD^3\oplus(E\otimes D^1),\qquad D^1=T\oplus\bar T.
\end{equation}
Recall the three restrictions on $\cD^r$. On the two equal-sign restrictions decompose into the sum and the difference of the two sets of generators. The interchange has eigenvalue $-1$, so the number $j$ of differences is odd. On the third restriction use left positive and right negative generators. This gives
\[
\begin{aligned}
F_+^r&=\bigoplus_{j\le r,\ j\text{ odd}}\Omega^{r-j,0}(\Lambda^j T),
& F_-^r&=\overline{F_+^r},& I^r&=\bigoplus_{\substack{a+b=r\\a,b>0}}\Omega^{a,b},\\
\Gamma\cD^r&\hookrightarrow F_+^r\oplus F_-^r\oplus\Omega^r_{\C},
&d_{\cD}&=(\partial,\Dol,d).
\end{aligned}
\]
For $r>0$ the two pure components of the last entry equal the corresponding one-sided terms of the first two entries. These are the only relations. Every monomial using both sides belongs to just one restriction up to interchange. Thus the kernel of projection onto $F_+^r\oplus F_-^r$ is $I^r$. Use the pullback of the sum metric. On the other summand the complex in question is
\begin{equation}\label{e:Ecomplex}
\Gamma E\xrightarrow{\nabla}
\Omega^{1,0}(E)\oplus\Omega^{0,1}(E)
\xrightarrow{(\partial_E,\Dol_E)}
\Omega^{2,0}(E)\oplus\Omega^{0,2}(E).
\end{equation}

Use $\Delta_\partial,\Delta_{\Dol},\Delta_d/2$ on the three restrictions. To check compatibility put $a_i=e^i\wedge$ and $b_j=\iota_j$ in a unitary normal frame. On the first restriction the identity $b_j a_i+a_i b_j=\delta_{ij}$ gives
\[
\Delta_\partial=-\sum_i\nabla_{\bar i}\nabla_i+
\sum_{i,j}a_i b_j[\nabla_{\bar j},\nabla_i]
=\tfrac12\nabla^*\nabla+
\sum_{i,j}a_i b_j[\nabla_{\bar j},\nabla_i] .
\]
The Hessian trace changes by the contracted curvature, zero by Ricci flatness. Compose the last sum with exterior multiplication of all the indices. The curvature acting on the contracted leg gives a Ricci contraction. On any other leg, antisymmetrization with $i$ kills the symmetric pair of holomorphic curvature indices. Hence the composition agrees with $\Delta_d/2$ on $(r,0)$-forms. Conjugation deals with the second restriction. The resulting nonnegative self-adjoint operator $\Delta_{\cD}$ commutes with $d_{\cD}$ since all three operators commute with the corresponding differentials. On \eqref{e:Ecomplex} use
\[
\Delta_{E,0}=\partial_E^*\partial_E=\Dol_E^*\Dol_E=\tfrac12\nabla^*\nabla,
\qquad \Delta_{E,1}=\Delta_{\partial_E}\oplus\Delta_{\Dol_E}.
\]
The equality on zero-forms follows by taking the curvature trace on each factor of $E$. Thus $\Delta_{E,1}\nabla=\nabla\Delta_{E,0}$. Denote the combined operators by $\Delta^g$, and $\Delta^0,\Delta^1$ also by $\Delta_{\cA},\Delta_{\mathcal W}$.

\begin{proposition}\label{p:curvature}
For the intrinsic density \eqref{e:Zin}, with the lift \eqref{e:Iinsert} and the parallel identifications of Proposition~\ref{p:origin},
\begin{equation}\label{e:curvature}
A_H^g=-s_0\Delta^g,\qquad -1\le g\le1 .
\end{equation}
\end{proposition}
\begin{proof}
In normal coordinates the covariant Taylor terms of the lift have the form
\[
i(a)+\eps i(X^j\nabla_j a)
+\eps^2\big(\tfrac12 i(X^j X^k\nabla_{(j}\nabla_{k)}a)
+U_2(\mathrm{Rm},a)\big) .
\]
Common heat averaging adds $s_0 g^{jk}$ to $X^j X^k$. All other contributions of order two are linear in curvature and contain no derivatives of $a$. Consequently
\[
\begin{aligned}
p_2 A_2(a)&=-\tfrac12s_0\nabla^*\nabla a+\mathcal B_g(\mathrm{Rm})a,\\
C^g&=A_H^g+s_0\Delta^g,\qquad
d_1 C^g=C^{g+1}d_1\quad(g=-1,0).
\end{aligned}
\]
The last equation is \eqref{e:commcurv}. Each $C^g$ is an equivariant zero-order map linear in curvature. For $g=-1$ the only unitary contractions give Ricci or scalar curvature, hence $C^{-1}=0$. Varying the complexified covector, the symbols on $\cD^1$ span $\cD^2$. A positive sum times a positive difference generates $T\otimes T$ on the first restriction, the conjugates generate the second, and a positive sum times a negative difference spans $I^2$. Comparing symbols gives
\[
C^0|_{\cD^2}=0,\qquad
C^1|_{G^3}=0,\qquad
G^3=\ker\big(\cD^3\longrightarrow
\Lambda^3T\oplus\Lambda^3\bar T\big).
\]
Indeed the degree-two symbols into degree three span precisely $G^3$. Multiply a $j=1$ term by another sum, and a mixed term by either type of covector.

Let $B_0=C^0_{EE}$, and let $B_1$ be the analogous block on the middle term of \eqref{e:Ecomplex}. For arbitrary values and first derivatives of $H$,
\[
B_1\nabla H=(\nabla B_0)H+(1\otimes B_0)\nabla H
\quad\Longrightarrow\quad
\nabla B_0=0,\qquad B_1=1\otimes B_0.
\]
In a unitary frame any contraction internal to $\mathrm{Rm}$ gives Ricci. Consequently both indices of $H$ must contract against curvature, and the two Kähler symmetries leave a single coefficient,
\[
(B_0H)_{i\bar j}=\gamma\sum_{a,b}R_{i\bar j a\bar b}H_{b\bar a},
\qquad \nabla B_0=0\ \Longrightarrow\ \gamma\nabla\mathrm{Rm}=0 .
\]
If $\gamma\ne0$, the complete simply connected factor would be symmetric by $\nabla\mathrm{Rm}=0$, hence homogeneous \cite{Besse}. It would admit a nonzero Killing field $Z$. But the Killing equation and compactness give
\begin{equation}\label{e:nokill}
\nabla^*\nabla Z=\operatorname{Ric}^{\sharp}Z,\qquad
\int_M|\nabla Z|^2=\int_M\operatorname{Ric}(Z,Z)=0 .
\end{equation}
Irreducibility excludes a nonzero parallel field. Thus $\gamma=0$ and $B_0=B_1=0$. The central circle excludes the two same-sign outputs from $E$. This leaves
\begin{equation}\label{e:JR}
J_R:E\longrightarrow I^2,\qquad C^1(H\otimes\theta)=\theta\wedge J_R H .
\end{equation}
The last identity follows by comparing the coefficients of $\nabla H$ and fixes both types of one-form separately.

We test at a point $x$, with the background matched to order two. In holomorphic coordinates centered at $x$, set
\[
H=\chi(z)\,\theta_i z^i\,\eta_{\bar j}\bar z^j\,\widetilde H_0,\qquad
v=(\partial_E H,0),\qquad
\chi=1\ \text{near }x,\qquad \widetilde H_0(x)=H_0 .
\]
Then $d_1v=0$ by $\partial_E^2=0$, $v(x)=0$, and $\nabla v(x)=\eta\otimes\theta\otimes H_0$ in the first component. Use the parallel representative $a$ of $v$. The first coefficient $b_1$ of $\ell I_\eps a$ is closed since $\ell^2=O(\eps^3)$, and has class $d_1v=0$. Choose a smooth preimage $s_*a_1=b_1$ by the fixed orthogonal splitting. Put
\[
U_\eps= I_\eps a-\eps I_\eps a_1,\qquad
P_\eps=\eps^{-2}(\mathcal T-1)U_\eps,\qquad
Q_\eps=\eps^{-2}\ell U_\eps .
\]
The correction leaves $P_0$ unchanged. Both third-order errors in \eqref{e:thirdcomm} vanish at $x$ because the marked term is $i(a(x))=0$ at frozen order. The bracket in that coefficient acts on the fibre. At $x$ this gives
\[
\ell P_\eps=(\mathcal T-1)Q_\eps+O(\eps^2),\qquad
s_*p_2P_0=0,\quad p_2 LP_1=0 .
\]
The first of the two zero identities holds on the whole chart. The translation difference of $P_1$ is $\nabla P_0$ even at $x$. Recover $p_2P_1-X\cdot\nabla c$ as above. In the next degree the small horizontal quotient still injects. For a free leg of multiplicity $q>0$ the Euler identity $f\equiv q^{-1}\sum_a\phi_a E_{\phi_a}f$ gives the recovery by integration by parts. With no such leg a neutral parameter pair would require three world-sheet derivatives, of odd spin. This also excludes that term in the enlarged quotient. The mixed component $\Lambda^2 T\otimes\Lambda^2\bar T$ is a direct summand by the two independent chiral exterior powers. Thus $d_1 A_H^1v(x)=0$. On the mixed restriction, \eqref{e:JR} yields
\[
\begin{aligned}
0&=\eta\wedge\theta\wedge J_R H_0,\\
0&=\sum_{k,l}\|\bar e^l\wedge e^k\wedge J_R H_0\|^2
=(n-1)^2\|J_R H_0\|^2 .
\end{aligned}
\]
Indeed each unit basis element $e^i\wedge\bar e^j$ survives for precisely $(n-1)^2$ pairs, with orthogonal images for fixed $(k,l)$. This gives $J_R=0$ for $n\ge2$ and in dimension one curvature vanishes. Both types of derivatives were varied before taking invariants under any finite group.

Finally let $P_p$ read the $j=3$ parts and $I_p$ lift orthogonally to $\ker P_p$. On $\Lambda^3T$, $C^1 I_p$ has three holomorphic output indices by the central circle. In each unitary contraction either an antiholomorphic curvature leg pairs with a holomorphic curvature leg, giving Ricci, or both pair with alternating input legs, giving zero by symmetry. Conjugating proves the same assertion on $\Lambda^3\bar T$. This proves \eqref{e:curvature}.
\end{proof}

Let $d_U,d_A$ be the two arrows in \eqref{e:descent3} and let $\Pi,Q_W$ be the orthogonal projections onto $\ker\Delta_{\cA},\ker\Delta_{\mathcal W}$. In particular, $Q_W$ acts on the entire scale space. The two elliptic operators are
\begin{equation}\label{e:fixedL}
\begin{aligned}
\mathscr L&=d_A^*d_A+d_Ud_U^*+s_0\Delta_{\cA}+\Pi,\\
\mathscr L_W&=d_A d_A^*+s_0\Delta_{\mathcal W}+Q_W .
\end{aligned}
\end{equation}
Indeed the $j=3$ part is already included in \eqref{e:curvature}. For $d_p=\partial_{\Lambda^3T}\oplus\Dol_{\Lambda^3\bar T}$ we have
\[
P_p\Delta_{\mathcal W}=d_p^*d_p P_p,\qquad
d_p^*d_p=\tfrac12\nabla^*\nabla,\qquad P_p d_A=0 .
\]
These follow by restriction to the two equal signs, the vanishing of the curvature trace and the fact that only $j=1$ occurs in degree two. Each restriction of a harmonic section has zero energy. Pairing with the images of $d_U$ and $d_A$ there and using \eqref{e:Ecomplex} gives
\[
d_A\Pi=d_U^*\Pi=0,\qquad d_A^*Q_W=0,\qquad Q_W d_A=0.
\]
By the first positive eigenvalues,
\[
\begin{aligned}
\ip z{\mathscr L z}
&=\|d_A z\|_2^2+\|d_U^*z\|_2^2+
s_0\|\Delta_{\cA}^{1/2}z\|_2^2+\|\Pi z\|_2^2\ge c\|z\|_2^2,\\
\ip w{\mathscr L_W w}
&=\|d_A^*w\|_2^2+s_0\|\Delta_{\mathcal W}^{1/2}w\|_2^2
+\|Q_W w\|_2^2\ge c\|w\|_2^2 .
\end{aligned}
\]
The principal symbols dominate $s_0|k|^2/2$ times the identity. Both inverses have order $-2$ and
\begin{equation}\label{e:fixedQ}
\mathscr L^{-1}\Pi=\Pi,\qquad
\mathscr L_W^{-1}Q_W=Q_W .
\end{equation}

\subsection{First variation of the actual equation}\label{s:displ}
We now specify the coefficient comparison needed to apply Proposition~\ref{p:twoinverse}. In the following calculations a coefficient is taken in the expansion of the rooted sums, before evaluating at $u$. We use Proposition~\ref{p:expansion} for one or two marked entries, of frequencies $N_i$ and $|z_i|_{N_i,l}\le1$. In a calculation through degree $m$ this estimate is
\begin{equation}\label{e:markbound}
\begin{aligned}
\|\nabla^a b_j\|_\infty&\le p(s) N^{j+a}\quad (0\le j\le m),\\
\|\mathrm{remainder}\|_\infty+
\|\partial_s\mathrm{remainder}\|_\infty
&\le p(s)(uN)^{m+1},\qquad
N=\max_i N_i\le C/u .
\end{aligned}
\end{equation}
Here $b_j$ is the coefficient of $u^j$. The first bound also applies after an explicit scale variation. We need $m=2$ for one mark and $m=1$ for two marks, and retain $m=3$
on fixed smooth columns. In coefficient identities we use the full
frozen moments, with the convention $\simeq$ of
Section~\ref{s:match}. Take the reserved order $M\ge4$.
A discarded coefficient error with up to $j$ derivatives on the
marked inputs costs at most
\[
 p(s)u^M(uN)^j\le C p(s)(uN)^{m+1}
 \qquad(0\le j\le m\le3,\quad 1\le N\le C/u),
\]
also with one explicit scale variation. This is part of the
remainder on substitution, separate from the Taylor error. To propagate this estimate through the bounded inverse in \eqref{e:aug}, let $T_j$ denote the coefficient of order $j$ of that linearized equation and $g_j$ the forcing. Solve successively
\[
h_j=\mathbb A(0)^{-1}
\left(g_j-\sum_{a=1}^j T_a h_{j-a}\right).
\]
Each $T_a$ takes at most $a$ derivatives, so induction gives the first bound. Substitution leaves at most $\sum_{j=0}^m p(s)(uN)^j(uN)^{m+1-j}$, including one scale variation. Apply $T^{-1}$ and $\partial_s T^{-1}=-T^{-1}(\partial_s T)T^{-1}$. The same reasoning works at the second variation with the first variations inserted in the forcing. The cutoff tails are covered by \eqref{e:tailB} with $2a+j\ge m+1$ on the $j$th term. This argument needs the expansion of the actual operators on smooth columns, including the bound on the difference from the finite expansion.

Differentiate \eqref{e:aug} at $y=0$ in direction $z$, and write $\xi,r,(w',b)$ for the three variations. Replacing the base point by $x_3$ costs $O_{1,*}(u^4)$ by \eqref{e:Scal}. We use the relative logarithmic derivative $f=\delta S$ and the variation $l$ of the output transformation. For a factor $\exp K$ with $K=-[D,\mu_h]$ the identity
\[
(\delta\ee^K)\ee^{-K}
=\int_0^1\ee^{aK}(-[D,\mu_{\delta h}])\ee^{-aK}\,\dd a
\]
gives a commutator with multiplication. Indeed $K$ is a derivation plus multiplication and commutes with $D$. Sum the conjugated terms and the instantaneous coordinate vector to obtain $\delta R=-[D,\mu_l]R$. Differentiation of $Z^{-1}DZ$ and $\log(RZ/Z)$ gives the two rows through order two,
\[
\delta F=\ell f,\qquad
\delta B=(\mathcal T-1)f-\ell l .
\]
Here the output differential may be replaced by the input differential since the two backgrounds agree through order two. The term involving $DZ$ in the commutator also vanishes to this order. Retain single translations until the differential has been applied.

The constant equation and the first compatibility equation give
\[
\begin{aligned}
(\xi_0,r_0,w'_0,b_0)&=(C^*z,0,0,0),\qquad f_0=i C^*z,\quad l_0=0,\\
(\delta B)_1&=i b_1,\quad (T-1)(\delta F)_1=L i b_1,
\qquad L(\delta F)_1=0 .
\end{aligned}
\]
For $g=(\delta F)_1$ retain the full $\pi_0$ row in
$(T-1)g=L i b_1$, using the axis quotient $\pi_\circ$ for the closedness
equation. The constant Ward variation vanishes, so
\eqref{e:commonX} gives $\partial_{\rm cm}g\simeq0$.
The right side $L i b_1$ is retained by the free intertwining.
Thus \eqref{e:approxinv} gives $(1-P)g\simeq0$ for the free
projection $P$ there. Project the finite table onto $\ker A_{\rm cm}$
and mark a variational leg of the sum as
in \eqref{e:firstF}. The two observation weights add to one and
their derivatives add to zero. This gives $(\delta F)_1=i w'_1$
as a whole sum at the stated coefficient accuracy, before passing
to the physical cohomology. Hence $D_1(0)(w'_1,b_1)=0$. In weights below two the intersection with $\ker D_0(0)^*$ is zero. In weight two one obtains as in \eqref{e:Hzsmall}
\[
r_1=C\xi_1=0,\qquad (w'_1,b_1)\in W_H\oplus A_H .
\]
Use \eqref{e:midmark} through order two. By \eqref{e:coneH},
\[
((\mathcal T'_1-1)f-\ell l)-H\ell f
=(\mathcal T'_0-1)f-\ell(l-H f).
\]
After the inverse coordinate change push $f,l-Hf$ to the physical variables and call the result $f',l'$. The first coefficient $H_1$ reverses normal parity, while $f_0$ is even in the normal variables. Thus $H_1 f_0$ has zero pushforward. Compare $f'$ with $I_\eps a$, for $a$ the representative of $z$. Their first difference is translation-invariant and contributes a boundary to the first Ward coefficient and zero to the first scale class. Therefore
\begin{equation}\label{e:vari1}
w'_1=d_Az,\qquad b_1=0,\qquad s_*p_2l'_1=0,\qquad
[p_2l'_1]=d_U^*z .
\end{equation}
The last equality is the $U_H$ component of $Q_u(G^*)\xi=0$. The linear momentum coefficient of a parallel adjoint symbol gives the covariant formal adjoint. We use no Hilbert adjoint of an operator on continuous sections.

At order two the extra output term $H_1 i w'_1$ again has odd normal parity. This is why the whole first sum was needed. The coefficient of $(\mathcal T'_0-1)(f'-I_\eps a)$ has zero $p_2$ by common heat averaging of the affine extension. The scale class of $\ell l'$ is $d_U d_U^*z$. In the splitting \eqref{e:splitU}, $B(A_E\oplus A_D)=0$, so $C_b(w',b)=(B|_{A_H})^{-1}B b$ for arbitrary $b$. The intrinsic scale coefficient is closed since $\ell((\mathcal T'_0-1)f'-\ell l')$ reduces to $(\mathcal T'_0-1)\ell f'$ through order two and its $p_2$ is zero. By \eqref{e:curvature} and the first equation of \eqref{e:aug} projected by $C$,
\begin{equation}\label{e:vari2}
C_b e_2[z]=-s_0\Delta_{\cA}z-d_Ud_U^*z,\qquad
-C\xi_2[z]=d_A^*d_A z .
\end{equation}
Indeed $C G(0)=0$, $r_1=0$, $C D_0(0)^*=0$, leaving just the first-order adjoint on $w'_1$. By \eqref{e:Scal}, \eqref{e:fixedL} and \eqref{e:markbound} this proves
\begin{equation}\label{e:actualA}
A z=u^2\mathscr L z+O_{1,*}((uN)^3)|z|_{N,l},
\qquad 1\le N\le u^{-1}.
\end{equation}
Together with \eqref{e:firstsymbol} and \eqref{e:Hzsmall} this gives \eqref{e:inv-cost} for $A$. The estimates are in each chart with its coefficient bounds, so also hold on invariant real sections.

One more coefficient will be needed on $q=\Pi q$. Reverse simultaneously the formal displacement, tangent and normal fields, and their duals. The base point of a field is unchanged, each scaled difference changes sign, and each Wick contraction removes two legs. Differentiation pairs a field derivative with its dual derivative. When a target derivative occurs it adds one field and one displacement factor. These checks give the signs $-,+,-$ on $U_H,A_H,W_H$ respectively. The inverses of the constant matrices and the even spectral cutoffs preserve the signs. Hence each odd coefficient on $A_H\to A_H$ vanishes. With $\mathscr L q=q$ this yields
\begin{equation}\label{e:Aq}
A q=u^2 q+O_{1,*}(u^4)|q|.
\end{equation}

\subsection{The quadratic term and the modulus derivative}\label{s:quadratic}
Write $P_W$ for projection on $W_H$ in the first component of $X_1$, and $W(y)=Q_W P_W e(y)$.

We use the same covariance in the second variation of the scale equation and the first variation of the independent Ward insertion. Let $P_N$ here denote integration over the additional fields and write $\rho_g=\operatorname{pr}^g_{\rm ax}p_2 P_N$ for the harmonic coordinate of degree $g$ at weight two on the axes.
\begin{lemma}\label{l:covtwo}
For $a,b\in A_H$ and $v\in W_H$ the frozen transfer satisfies
\begin{align}
\rho_0 C_T(ia,ib)&=0,\label{e:cov0}\\
\rho_1 C_T(ia,iv)&=0.\label{e:cov1}
\end{align}
\end{lemma}
\begin{proof}
For weight-two lifts $Tf=f,\ Tg=g$ set $\mathfrak D(f,g)=L(fg)-(Lf)g-(-1)^{|f|}f Lg$. Using $LT=TL$ before and after multiplication gives
\[
LC_T(f,g)=C_T(Lf,g)+(-1)^{|f|}C_T(f,Lg)
+(T-1)\mathfrak D(f,g).
\]
Both derivatives in $\mathfrak D$ meet at one site. Its sum is invariant under a common translation of the tangent fields. Thus $p_2(T-1)\mathfrak D=0$. Closed inputs give a closed coefficient. Replacing $f$ by a boundary $Lk$ with $Tk=k$ and $Lg=0$ gives $p_2 C_T(Lk,g)=s_*p_2 C_T(k,g)$. Interchanging the inputs gives the other replacement. The degree-two recovery used here was proved in Proposition~\ref{p:curvature}.

The linear free differential and horizontal derivatives preserve the leg count before normal ordering. Use the two-leg and three-leg physical representatives of \eqref{e:descent3} for $A_H,W_H$, respectively. Write their monomials as
\[
\gamma^\alpha\prod_b\partial^{l_b}Z_b,\qquad
-|\alpha|/2+\sum_b(e_b+|l_b|)=2 .
\]
In $C_T$ there must be a conditional pairing between the two insertions. Count also any pairings in normal ordering and extraction. For one pairing, first sum the centers using $\sum_x\vartheta(v'-x)=1$. Write each field as $m_i+\xi_i$ with conditional mean $m_i$ and centered fluctuation $\xi_i$. A dual leg is deterministic. On each side move the paired leg $i$ to the left with its graded sign and integrate by parts on the period. The resulting factor and its mean substitution are
\[
\begin{gathered}
\pm(-1)^{|l_i|}\gamma_L^\alpha\!
\int\xi_i(v')\,\partial^{l_i}
\left(\prod_{b\ne i}\partial^{l_b}m_b(v')\right)\dd^2v',\\
\partial^l m_b(v')\big|_{\mathcal L^\gamma(\mathfrak j)}
=L^{-e_b-|l|}\exp((v'/L)\cdot\mathcal D)\mathcal D^l\mathfrak j_b .
\end{gathered}
\]
The second line is the joint reproduction formula including the dual shift, to the required order. The connecting covariance has finite relative moments. The product rule distributes exactly $|l_i|$ additional derivatives among the other legs. The two random legs have weights $e_i,e_{i'}\le1/2$, so
\[
w_{\rm side}\ge-|\alpha|/2+\sum_{b\ne i}(e_b+|l_b|)+|l_i|=2-e_i,
\qquad w_{\rm out}\ge4-e_i-e_{i'}\ge3 .
\]
For two pairings in \eqref{e:cov0} there is no remaining leg or parameter. The constant has weight zero. In \eqref{e:cov1} one leg remains. If it has dual degree $q$, there are $1+q$ parameters. With $\zeta$ denoting a dual variable, the required derivative counts are
\[
\begin{array}{c|cccc}
Z_b& X &\psi&\zeta_X&\zeta_\psi\\ \hline
2-e_b+(1+q)/2&5/2&2&1&3/2 .
\end{array}
\]
Only the middle entries are integers. Both are positive derivatives of free legs with constant coefficients, hence vanish in the small horizontal quotient.
\end{proof}

\begin{lemma}\label{l:joint2}
Under the marked estimates \eqref{e:markbound} and the free reproduction identities, for $\|f\|_{(u)},\|g\|_{(u)}\le1$ and $q=\Pi q$, $|q|\le1$,
\begin{equation}\label{e:joint2}
\begin{aligned}
\|D^2\mathcal S_u(0)[f,g]\|&\le p(s)u^2,\\
\|(C D_y\xi_u(0)-1)f\|+|DW(0)f|&\le p(s)u^2,\\
|D^2W(0)[f,g]|&\le p(s)u,\qquad |DW(0)q|\le p(s)u^3 .
\end{aligned}
\end{equation}
The estimates include an explicit scale derivative with inputs fixed.
\end{lemma}
\begin{proof}
In the frozen second variation the $C$ row kills $D_0(0)^*$ and $G(0)$. Hence $C D_y^2\xi$ has zero constant coefficient. In the scale projection the unknown second logarithmic and coordinate variations are hit by $T-1$ and $-L$. Each first coordinate variation vanishes at order zero. Thus the remaining mixed term is precisely \eqref{e:cov0}. The parity on $A_H$ also kills order one. On $W_H$ it kills order zero. For a single variation use $C\xi_1=0$ from the
calculation preceding \eqref{e:vari1}, $w'_1=d_Az$
from \eqref{e:vari1} and $Q_W d_A=0$ from the identities
following \eqref{e:fixedL}. On $q$ parity kills order
two of the Ward output as well.

The continuous remainders $(1-P_u)f,(1-P_u)g$ are at most $u^2$ by the norm, so use the ordinary derivative bounds on terms containing them. Decompose the remaining inputs into dyadic bands. Moving $\Delta_c$ onto $P_u f$ on a nonzero annulus gives $|f_N|_{N,l}\le C_l N^{-2}$, including the low piece with $N=1$. Apply \eqref{e:markbound} to the normalized bands. Since the sums here are dyadic,
\[
\begin{aligned}
\sum_{N,M\le C/u}\frac{\max(N,M)^2}{N^2M^2}
&\le 2\sum_{N\le C/u}1\sum_{M\ge1} M^{-2}
\le C'(1+|\log u|),\\
\sum_{N,M\le C/u}\frac{\max(N,M)}{N^2M^2}
&\le 2\sum_{N\ge1}N^{-1}\sum_{M\ge1}M^{-2}<\infty .
\end{aligned}
\]
These bounds prove \eqref{e:joint2}. The cancellations hold at each parameter and therefore under one derivative at fixed inputs.
\end{proof}

Let $\Pi\mu=\mu$, $|\mu|\le2R^K$, with $K$ fixed. Set
\begin{equation}\label{e:actualroot}
\begin{aligned}
\mathcal N(y)&=\mathcal S_u(y)-\mathcal S_u(0)-A y,\\
f_0&=u^4\mu-\mathcal S_u(0),\qquad
f=f_0-\mathcal N(A^{-1} f),\qquad y=A^{-1}f .
\end{aligned}
\end{equation}
Take $h=R^m u^4\ge4\|f_0\|_\infty$ for a fixed $m$. On $\|f\|_\infty\le h$, \eqref{e:inv-cost} gives $\|y\|_{(u)}=O_*(u^2)$. Taylor's formula, \eqref{e:joint2}, and the third derivative bound in the continuous norm imply
\[
\begin{aligned}
\|\mathcal N(y)\|&\le p(s)(u^2\|y\|_{(u)}^2+\|y\|_\infty^3)=O_*(u^6),\\
\|(D\mathcal N(y))A^{-1}\|&\le
p(s)(u^2\|y\|_{(u)}+\|y\|_\infty^2)u^{-2}=O_*(u^2).
\end{aligned}
\]
For small $u$ these are at most $h/4$ and $1/2$. With $f$ held fixed, $\|(\partial_s A^{-1})f\|_{(u)}=O_*(u^2)$, so the explicit derivative of the nonlinear term is $O_*(u^6)$. The contraction theorem followed by implicit differentiation on the fixed continuous space gives
\begin{equation}\label{e:actualroot2}
\begin{aligned}
\mathcal S_u(y)&=u^4\mu,\qquad f=f_0+O_{1,*}(u^6),\\
\|y\|_{(u)}+\|\partial_s y\|_{(u)}&=O_*(u^2),\\
\|\partial_\mu y[q]-u^2 q\|_{(u)}
&=\|A^{-1}(\partial_\mu f[q]-u^2 A q)\|_{(u)}
\le p(s)u^{-2}O_*(u^6)=O_*(u^4).
\end{aligned}
\end{equation}
In the last line $A$ is independent of $\mu$ and we used \eqref{e:Aq}. Retain the full norm on this difference. Define
\begin{equation}\label{e:obspw}
p=u^2(\Pi C\xi_u(y)-u^2\mu),\qquad w=W(y),\qquad o=(p,w).
\end{equation}
By \eqref{e:joint2},
\[
\begin{aligned}
\|DW(y)\|_{(u)\to\im Q_W}
&\le p(s)(u^2+u\|y\|_{(u)}+\|y\|_\infty^2)=O_*(u^2),\\
|DW(y)q|&\le p(s)(u^3+u\|y\|_{(u)}+\|y\|_\infty^2)=O_*(u^3),\\
\partial_\mu w[q]&=u^2 DW(y)q+O_*(u^6)=O_*(u^5),\\
\partial_\mu p[q]&=u^2\Pi\big((C D_y\xi_u(y)-1)u^2 q+O_*(u^4)\big)
=O_*(u^6).
\end{aligned}
\]
At $y=0$ both values are $O_{1,*}(u^4)$. Integration on $[0,y]$, including the explicit derivatives from \eqref{e:joint2}, therefore gives
\begin{equation}\label{e:obscost}
|o|+|\partial_s o|=O_*(u^4),\qquad
|u^{-2}\partial_\mu o[q]|=O_*(u^3).
\end{equation}
There is no fifth-order estimate for the value in this argument. Even a cubic remainder on each normalized band leads to $u^2\sum_{N\le C/u}N^{-2}(uN)^3=O(u^4)$.

For the second inverse we need the common moving background. Define
\[
b_{\rm c}=-u^{-2}P_u A^{-1}\mathcal S_u(0),\qquad b_{\rm tar}=b_{\rm c}+\mu .
\]
Apply the three bounds preceding \eqref{e:tailB} to $z=P_u z+(1-P_u)z$, using the $C^2$ norm on the first term and the supremum norm on the second. This gives
\[
\begin{aligned}
\|(1-P_u)z\|+\|(\partial_sP_u)z\|&\le C u^2\|z\|_{(u)},\\
\|\nabla^j P_u z\|+\|\nabla^j(\partial_sP_u)z\|
&\le p(s)u^{-(j-2)_+}\|z\|_{(u)} .
\end{aligned}
\]
Apply this to $A^{-1}\mathcal S_u(0)$ and its derivative. By \eqref{e:Aq} and \eqref{e:actualroot2},
\begin{equation}\label{e:commonb}
\begin{aligned}
\nabla^j b_{\rm tar}&=O_{1,*}(u^{-(j-2)_+}),\qquad
\partial_\mu b_{\rm c}=0,\\
y&=u^2 b_{\rm tar}+O_{1,*}(u^4),\\
x=x_3+\xi_u(y)
&=x_3+u^2 C^* b_{\rm tar}+u^3 X_3(b_{\rm tar})+O_{1,*}(u^4).
\end{aligned}
\end{equation}
Here $X_3$ is the first coefficient of $D_y\xi_u(0)$, including its coordinate row. It has order at most one. In the last line the constant and nonlinear terms are $O_{1,*}(u^4)$. The error of the linear substitution is bounded by $p(s)u^2\sum_{N\le C/u}N^{-2}(uN)^2=O_*(u^4)$. The same calculation applies to one derivative, with the smooth harmonic part treated directly. In particular $u^{-2}\partial_\mu x[q]=C^*q+O_*(u)$. These are estimates at positive $u$ and require no limit of $u^{-4}\mathcal S_u(0)$.

\section{Recovering both residuals from independent inputs}\label{s:recon}
Retain $x=x_3+\xi_u(y)$ with \eqref{e:actualroot2}. We first construct two independent columns. The identity $\mathscr B_{u,x}\mathcal F_u(x)=0$ will only be used on the actual error.

\subsection{The bounded complementary equation}
For $a=(e,r)$, $e=(w',b)$, put $P a=P_W w'$ and $\mathcal J_u p'=(C^*B_0p',0)$. Write $\mathscr B_1,\mathscr B_2$ for the two rows of $\mathscr B_{u,x}$. On weights below two in $\mathscr B_1$ apply $Q_u(\vartheta)$, with $\vartheta$ zero on a ball around zero and one outside a slightly larger ball. On the larger ball $\lambda\ne0$ at these weights. Leave the other entries unchanged. Denote the operation by $\mathscr D$ and its symbol by $D$. Define
\begin{equation}\label{e:indM}
\begin{aligned}
\mathscr M_x a&=
\binom{Q_u(D_0^*)e+Q_u(G)r-C^*B_\eta C_b e}{\mathscr D\mathscr B_{u,x} e},
\\
M a&=\binom{D_0^*e+G r-C^*\eta C_b e}{D D_1 e}.
\end{aligned}
\end{equation}
From \eqref{e:actualroot2} we have $C\xi_u-y=p-B_\eta C_b e$. Since $B_0B_\eta=B_\eta$, the actual $a^\dagger=(e(y),r_u(y))$ satisfies the exact equations
\begin{equation}\label{e:indM0}
\mathscr M_x a^\dagger=-\mathcal J_u p,\qquad
\mathscr B_{u,x}e(y)=0 .
\end{equation}
We retain the full second equation separately.

To compute $\ker M$, first take weight two and $k\ne0$. Write $\ell=-\lambda>0$ and $J=\ell+\chi_0 P_H$. If $Ma=0$ then
\[
\begin{aligned}
\omega\mathsf v^*w'-\ell b+\beta\mathsf u r-\eta C^* C b&=0,\\
-\beta\mathsf u^*b-Jr=0,\qquad
-\ell w'-\omega\mathsf v b&=0 .
\end{aligned}
\]
Here $C$ on $b$ means its restriction to $A$. Insert $r=-\beta J^{-1}\mathsf u^*b$ and $w'=-\omega\ell^{-1}\mathsf v b$ and pair the first equation with $-b$. This yields
\[
\ell\|b\|^2+\eta\|Cb\|^2+\beta^2\|J^{-1/2}\mathsf u^* b\|^2
+\omega^2\ell^{-1}\|\mathsf v b\|^2=0 .
\]
Hence $b=w'=r=0$. For weight two at zero we also use $\mathsf z_0 w'=0$. Now $\mathsf v_0 b=0$, and the two summands of $\mathsf u_0^*b+P_Hr$ are orthogonal. In the first equation $\mathsf v_0^* w',\mathsf u_0 r,-C^* C b$ lie in $A_D,A_E,A_H$, respectively. Thus $b=r=0$ and $w'\in W_H$.

In the lower weights $U=0$. The equations give $(\lambda^2+\omega^2\mathsf v^*\mathsf v)b=0$ and $\lambda w'=\omega\mathsf v b$. These suffice for $\lambda\ne0$. At resonance the first compatibility row is retained, so $b=0$ by injectivity of $\mathsf v$, and $w'\in\ker\mathsf z\cap\ker\mathsf v^*=\{0\}$ by Corollary~\ref{c:nonzero}. Consequently
\[
\ker M(0)=P^* W_H,\qquad
N_0=M^*M+P^*\chi P\ge c\,\id .
\]
Here $\chi\ge0$ is one near zero, compactly supported in the fixed inner ball. The lower bound follows on compact annuli as in Lemma~\ref{l:augmat} and at infinity by the constant limit. Form the actual operators
\begin{equation}\label{e:VU}
\begin{aligned}
\mathscr N_x&=Q_u(M^*)\mathscr M_x+P^*B_\chi P,\\
V_x v&=\mathscr N_x^{-1}P^* B_\chi v,\qquad
U_x p'=\mathscr N_x^{-1}Q_u(M^*)\mathcal J_u p'.
\end{aligned}
\end{equation}
In fact $\mathscr N_x=Q_u(N_0)+O_*(u)$ by \eqref{e:reginput} and $\|x\|=O_*(u)$. Multiplication on both sides by $Q_u(N_0^{-1})$ and the inverse derivative formula give
\[
\mathscr N_x^{-1}=Q_u(N_0^{-1})+O_*(u),\qquad
\|V_x\|+\|U_x\|\le C,\qquad \|\partial V_x\|+\|\partial U_x\|\le p(s).
\]
The derivative $\partial$ is $\partial_s$ or a unit $\mu$-derivative. On taking $v^\dagger=P a^\dagger$, \eqref{e:indM0} gives
\begin{equation}\label{e:Vexact}
\begin{aligned}
a^\dagger&=V_x v^\dagger-U_x p,\qquad Q_W v^\dagger=w,\\
(1-P V_x)v^\dagger&=-P U_x p,\qquad
\mathscr B_{u,x} V_x v^\dagger=\mathscr B_{u,x} U_x p .
\end{aligned}
\end{equation}
In this notation $\mathscr B_{u,x}$ ignores $r$. We next compute $V_x v$ and $U_x p'$ for arbitrary inputs, directly from \eqref{e:VU}.

\subsection{The independent insertion}
For $e=(w',b)$ use the degree-one insertion $\mathbf W$ with sources $J_b^{-1}w'$ and $b$. The subscript of $J_b$ denotes the averaging parameter. Put $U_*=\mathcal U(\bar b)$, $C(b)=[D,\mu_{\mathcal U(b)}]$, $c_r=c-\mathrm d_u J_u c$. On a period the source equation and its density map $\mathcal J$ give
\begin{equation}\label{e:source}
\begin{aligned}
\mathcal J(\mathbf T\mathbf W-\mathbf W)
&=\mathcal J(\mathbf G(b)+\mathbf I c-\boldsymbol{\mathcal V}J_u c)\\
&=\pi_0\left(C(b)+\tfrac12[C(b),\mu_{U_*}]
+\mu_{\mathcal U(c_r)}\right)Z .
\end{aligned}
\end{equation}
Use a left odd parameter. The half commutator comes from conjugation by the output density, with the positive sign. The identity is between densities, so it does not divide by $Z$ on regions with missing sites. For the retained coefficients, blocks disjoint from the mark cancel against the background. The divergence of the cell correction contributes $\mathrm d_u J_u c$. Writing $f$ for the relative insertion there, we obtain
\begin{equation}\label{e:rsource}
(\mathcal T_x-1) f
=\pi_0\left(L_S\mathcal U(b)+\tfrac12\{U_*,\mathcal U(b)\}
+\mathcal U(c_r)\right)
\end{equation}
at each retained order up to the truncation error. The half bracket first contributes above order two at $x_3$ and at $x_3+u^2 C^* b_{\rm tar}$, since $D_0(0)C^*=0$. This assertion concerns the coefficients in the rooted expansion.

At order zero the right side is a free low-weight lift. By the complement inverse $f_0=i\alpha$. With $M_0$ the diagonal free transfer, $D^b=\sum_j \alpha_j M_0^j$ and $\bar S=\sum_j \alpha_j\sum_{h<j,\ h\ge0}M_0^h$, the two equations are
\[
\begin{aligned}
(M_0-1)\alpha&=\mathsf v_0 b_0+(c_r)_0,\\
D^b\alpha-\bar S(c_r)_0&=D^b w'_0 .
\end{aligned}
\]
Substitution and $D^b-\bar S(M_0-1)=1$ give
\begin{equation}\label{e:alphav}
\alpha=D^b w'_0-\bar S\mathsf v_0 b_0,\qquad
(c_r)_0=D^b\big((M_0-1)w'_0-\mathsf v_0 b_0\big).
\end{equation}
At zero momentum $V_0 v=P^*v$ and $U_0p'=-I_b p'$, where $I_b p'=((0,C_b^*p'),0)$. Indeed $M(0)U_0p'=(C^*p',0)$ while $P U_0p'=0$. Thus $(c_r)_0=0$ for both columns, and the complete insertions are respectively $i v$ and zero. An assertion $f_0=i w'_0$ for all sources would omit the term in $\bar S$.

At $x_3$ let $a$ be $V_xv$ or $U_xp'$ and $Y$ be $\mathscr M_x a$ or $\mathscr M_x a-\mathcal J_u p'$ respectively. Then $Y_0=0$. Since $M(0)P^*=0$, the linear part of \eqref{e:VU} gives
\begin{equation}\label{e:normal1}
M(0)^*Y_1+P^*P a_1=0
\quad\Longrightarrow\quad P a_1=0,\qquad
Y_1\perp\im M(0).
\end{equation}
In lower weights the retained rows form a square invertible matrix, so the corresponding part of $Y_1$ vanishes. In weight two the first group of rows can be prescribed independently by $w'_E,b_E,r_{U_1},r_{U_H},b_H$. The two remaining images are $\mathsf z_0 W_D,\mathsf v_0 A_D$. Thus the first group vanishes as well, and on the $V$ column its $A_H$ coordinate gives $C_b e_1=d_A^*v$.

Work on the $V$ column in the axis quotient. Pull \eqref{e:rsource} back by the homotopy, writing $\widetilde f$ for the pulled back insertion and $g$ for the pulled back $\mathcal U(b)$ minus $H\widetilde f$. At order one
\[
[(\mathcal T_+-1)\widetilde f]_1
= L g_1+i\,\pi_\circ(c_r)_1,\qquad
g_1=i\,\pi_\circ b_1-H_1\widetilde f_0 .
\]
For the retained coefficients in this calculation the equalities are understood up to $\simeq$ in the preceding comparisons. At weight two the left side is killed by $p_2$ by affine averaging. To return to the original complex put $a=[(c_r)_1]_{w=2}$ and lift the axis primitive by any linear section $\sigma$ in degree zero. By \eqref{e:axisiso} and \eqref{e:arrows} we have
\[
\begin{aligned}
\pi_\circ a&=-s_* p_2 g_1,\qquad b_*=-\sigma(p_2 g_1),\\
a-\mathsf v_0 b_*&\in J^1=d_C P^0,\quad
a=\mathsf v_0(b_*+\delta)\quad(\delta\in P^0).
\end{aligned}
\]
Thus $a\in\mathsf v_0 A_D$. The multiplier in $\mathscr B_2=J_b(D^b)^{-1}c_r$ is one at weight two and zero momentum, and $(c_r)_0=0$. Equation \eqref{e:normal1} gives $a\perp\mathsf v_0 A_D$. For lower weights use invertibility on the retained rows. This proves
\[
(c_r)_1=0,\qquad s_*p_2g_1=0,\qquad
[p_2g_1]=d_A^*v.
\]
In the last identity $H_1\widetilde f_0$ is odd under reversal of the normal fields. Put $l_1=[\ell_+\widetilde f]_1$. Applying $\ell_+$ gives
\[
(T-1)l_1=0,\qquad l_1=i p_2 l_1,\qquad
s_* p_2 l_1=0 .
\]
The second equality uses the complement inverse on translation-invariant sums. Let $a=p_2 l_1$ and let $\mathcal E$ denote the complete Euler table. If $\mathcal R_\eps$ is the variational test and $l_\eps$ the differential of the insertion in the original frame, then
\[
[\mathscr B_1 V]_1 v=[\mathcal R_\eps l_\eps]_1
=\mathcal R_0 l_1+\mathcal R_1 L i v
=\mathcal R_0 i a=\mathcal E a .
\]
Indeed $(c_r)_0=(c_r)_1=0$, $Liv=0$ on the whole axis sum, and the constant heat average on the translation-invariant term has multiplier one. The last equality uses the ordered derivative on every leg, with its original weight. Reverse the normal fields and their dual legs by $\nu$, including the tested leg. For $a_-=(1-\nu)a/2$, the normal contraction gives
\[
a_-=s_*p_2 K_N i a_- ,\qquad
\mathcal E a_-\in\mathsf z_0 W_D,\qquad
\mathcal E a\perp\mathsf z_0 W_D.
\]
The first equality uses $P_N i a_-=L i a_-=0$. For the second lift the primitive to the original degree-one table and discard its component in $\ker\mathsf z_0$. The last assertion follows from \eqref{e:normal1}. Since the Euler table includes the tested leg, $\mathcal E a_-=(1-\nu)\mathcal E a/2$ is its orthogonal odd projection. Hence
\[
\|\mathcal E a_-\|^2=\ip{\mathcal E a_-}{\mathcal E a}=0,\qquad
a_-=0,\qquad \nu l_1=l_1 .
\]
The second equality follows by Euler recovery as in Proposition~\ref{p:curvature}. Since $H_1$ reverses normal parity,
\begin{equation}\label{e:EulerV}
P_N H_1 l_1=P_N \nu H_1 l_1=-P_N H_1 \nu l_1=-P_N H_1 l_1=0 .
\end{equation}
In particular the order-two term of $H\ell_+\widetilde f$ has zero physical projection. To see the sign in the remaining terms, write $\widetilde c$ for the pullback of $\mathcal U(c_r)$. Apply \eqref{e:midmark} to \eqref{e:rsource}, with $g$ as above. Through order two,
\[
\begin{aligned}
\widetilde c
&\simeq(\mathcal T_+-1)\widetilde f+\ell_+H\widetilde f
+H\ell_+\widetilde f-\ell_+(g+H\widetilde f)\\
&=(\mathcal T_+-1)\widetilde f-\ell_+g+H\ell_+\widetilde f .
\end{aligned}
\]
The first two coefficients of $c_r$ vanish, so its second-order reading uses only the zeroth-order frame and multiplier. The difference of the physical image of $\widetilde f$ and $I_\eps v$ begins at order one. Its order-two term is affine along common translations by \eqref{e:commonX}, and common heat averaging fixes it. Thus the first term has harmonic coordinate $A_H^1v$. For the second term, apply the first-variation calculation following \eqref{e:insertest} to the leading coefficient $g_1$. It gives $d_A[p_2g_1]$ before the minus sign. Consequently, on the whole of $W_H$,
\begin{equation}\label{e:secondV}
P_W[\mathscr B_2 V]_2 v=-s_0\Delta_{\mathcal W}v-d_A d_A^*v .
\end{equation}
For the $U$ column take a smooth $p'$ and use $f_0=0$, $b_0=-C_b^*p'$ from \eqref{e:alphav}. After the pullback in \eqref{e:rsource} the first coefficient of $f$ is invariant under common translations. Thus $p_2(T-1)f_1=0$. The first correction to the lifted source, after subtracting $-I_\eps p'$, is also invariant. Its differential has zero harmonic coordinate, as $P_W\mathsf v_0=0$. Since $(c_r)_0=0$, \eqref{e:insertest} gives
\[
P_W[\mathscr B_2 U]_1 p'
=-d_A(-p')=d_A p' .
\]
Now restrict to $p'\in\im\Pi$. Then $d_Ap'=0$ by \eqref{e:fixedL} and the harmonic identities following it. From an even input to $W_H$ only odd orders occur by reversal. On this finite-dimensional space we obtain
\begin{equation}\label{e:secondU}
P_W\mathscr B_2 U p'=O_{1,*}(u^3)|p'| .
\end{equation}

\subsection{A second inverse on continuous sections}
Take $0\le\theta\le1$ equal to one near zero with support in a small ball where $\chi=1$. In \eqref{e:VU} both compatibility rows enter the normal equation. For the final inverse use \eqref{e:secondV} on all components,
\begin{equation}\label{e:secondB}
\begin{aligned}
\mathscr R_x&=-P_W\mathscr B_2,\\
B_x&=(1-B_\theta)(1-PV_x)+B_\theta\mathscr R_x V_x+u^2 Q_W .
\end{aligned}
\end{equation}
All factors and their first parameter derivatives on continuous sections have norms at most $p(s)$. The operator $B_x-1$ has finite rank by the input multiplier of $V_x$ and the output multipliers $B_\theta,Q_W$. For $R(k)(w',b,r)=-P_W(\lambda w'-\omega\mathsf v b)$ the symbol estimates give
\[
\begin{aligned}
V(k)&=N_0(k)^{-1}P^*\chi(k),\\
K(k)&=(1-\theta(k))(1-PV(k))+\theta(k)R(k)V(k),\\
B_x&=Q_u(K)+O_*(u).
\end{aligned}
\]
For $\chi>0$ pair $N_0 V z=P^*\chi z$ with $V z$. Then
\[
\chi\Re\ip z{(1-PV)z}=|M V z|^2+\chi|(1-PV)z|^2 .
\]
For $k\ne0$ equality to zero implies $z=0$ by injectivity of $M$. When $\chi=0$, $V=0$. At small $q=|k|$, the constant and linear terms of the frozen equation give $V(0)=P^*$, $b_{H,[1]}=d_A(k)^*z$ and $b_{E,[1]}=b_{D,[1]}=0$. Indeed the first group of \eqref{e:normal1} eliminates $b_E$, and the second compatibility row at order one is $-\mathsf v_0 b_{D,[1]}$, orthogonal to its own image. Thus $\omega=1$ and $P_W\mathsf v_0=0$ give
\[
\begin{aligned}
R(k)V(k)z&=-\lambda z+P_W\mathsf v_{[1]}(k)b_{H,[1]}+O(q^3)|z|\\
&=\tfrac{s_0}2 q^2 z+d_A(k)d_A(k)^*z+O(q^3)|z|.
\end{aligned}
\]
Shrink the support of $\theta$ so the real part of the pairing with $z$ is at least $s_0 q^2|z|^2/4$ on that support. By the two estimates $K$ has positive real part off zero. Near zero $K=R V$, so $\partial_k^\alpha K^{-1}=O(q^{-2-|\alpha|})$. Outside a fixed ball $K=1$.

At $x_3$ let $|v|_{N,l}\le1$ with $uN\le1$. By \eqref{e:tailB} the $j$th term of $(1-B_\theta)(1-PV)v$, $0\le j\le2$, costs at most $p(s)(uN)^{2a+j}$ with $2a+j\ge3$. For the scale row use \eqref{e:secondV} and the same tail estimate on its second-order term. Thus
\[
B_{x_3}v=u^2(s_0\Delta_{\mathcal W}+d_A d_A^*+Q_W)v
+O_{1,*}((uN)^3)=u^2\mathscr L_Wv+O_{1,*}((uN)^3).
\]

For the change of background use the second identity of Lemma~\ref{l:covtwo}. Here $P_N$ in \eqref{e:cov1} refers to the physical projection.
Move first to $x^{\rm a}=x_3+u^2 C^* b_{\rm tar}$. Decompose $b_{\rm tar}$ into bands $b_M$ with $|b_M|_{M,l}\le p(s)M^{-2}$ by \eqref{e:commonb}. The high-pass output in the first variation gains $u\max(M,N)$ by its zero constant symbol. In the scale row the variation of the numerator of the relative insertion gives $T((i C^*b_M)(i v))$, and the denominator subtracts $(T i C^*b_M)(T i v)$. The unknown column variation is killed by the constant scale projection. Thus \eqref{e:cov1} kills the frozen contribution. The mixed estimate \eqref{e:markbound} and the continuous bound on the quadratic remainder give
\[
\|(B_{x^{\rm a}}-B_{x_3})v\|\le p(s)
\left(u^3\sum_{M\le C/u} M^{-2}\max(M,N)+u^4\right)
\le p(s)u^3 N .
\]
The smooth harmonic term is estimated directly. The same calculation holds for one derivative. From $x^{\rm a}$ to $x$, \eqref{e:commonb} costs $O_{1,*}(u^3)$ in operator norm. Consequently Proposition~\ref{p:twoinverse} applies and gives
\begin{equation}\label{e:secondinv}
\begin{aligned}
B_x v&=u^2\mathscr L_W v+O_{1,*}((uN)^3)|v|_{N,l},\\
\|B_x^{-1}\|&\le C u^{-2},\qquad
\|(\partial B_x) B_x^{-1}\|\le p(s),\qquad
\|\partial B_x^{-1}\|\le p(s) u^{-2}.
\end{aligned}
\end{equation}

\subsection{An exact right inverse of the finite-dimensional observation}
Let $\mathcal H_p=\im\Pi$, $\mathcal H_w=\im Q_W$, $\mathcal H_{\rm obs}=\mathcal H_p\oplus\mathcal H_w$ and $\mathcal Y=C^0(M,X_1\oplus U)$. Recall $o=(p,w)$ from \eqref{e:obspw} and $a^\dagger=(\mathcal F_u(x),r_u(y))$ from \eqref{e:indM0}.

\begin{proposition}\label{p:recover}
For the backgrounds of \eqref{e:actualroot2} there are uniformly bounded linear maps
\[
\mathcal H_{\rm obs}\xrightarrow{\mathcal I_u}\mathcal Y
\xrightarrow{\mathcal E_u}\mathcal H_{\rm obs},\qquad
\mathcal E_u\mathcal I_u=1,\qquad \mathcal I_u o=a^\dagger .
\]
For $\partial=\partial_s$ or a unit modulus variation,
\[
\|\partial\mathcal I_u\|\le p(s)u,\qquad
\|\partial a^\dagger-\mathcal I_u(\partial o)\|\le p(s)u|o| .
\]
\end{proposition}
\begin{proof}
For $q=(p',w')\in\mathcal H_{\rm obs}$ put
\begin{equation}\label{e:Jread}
\begin{aligned}
f_x(q)&=u^2 w'-(1-B_\theta)P U_x p'+B_\theta\mathscr R_x U_x p',\\
z(q)&=B_x^{-1}f_x(q),\qquad
\mathcal L q= V_x z(q)-U_x p' .
\end{aligned}
\end{equation}
By \eqref{e:Vexact}, $B_x v^\dagger=f_x(o)$, whence $z(o)=v^\dagger$ and $\mathcal L o=a^\dagger$ exactly. To compute the first correction we record how many target derivatives are available before applying $B_x^{-1}$.

Write $h\in\mathcal D_j^{\rm reg}$ if $\|\nabla^l h\|=O_{1,*}(u^{-(l-j)_+})$ for the required finite range of $l$. In the bounded operations use expansions
\[
h=\sum_{j=0}^3 u^j h_j+O_{1,*}(u^4),\qquad
h_j\in\mathcal D_{4-j}^{\rm reg}.
\]
These coefficients may depend on $s$. This rule holds in \eqref{e:commonb}. It is preserved by the marked formulas with the derivative estimates used in \eqref{e:markbound}. Indeed a term with $r$ explicit displacements and input orders $j_i$ has $m=r+\sum_i j_i$. It uses at most $r$ derivatives. For an additional $l$ derivatives distributed as $l_i$ and the original derivatives distributed as $r_i$,
\[
\sum_i(l_i+r_i+j_i-4)_+\le(l+m-4)_+ .
\]
In the first omitted order $m=4$ no extra loss occurs. The bounded equations use the algebraic inverse at zero in each retained coefficient. The true bounded inverse then controls the remainder. For $\chi_u=\chi(u\sqrt{\Delta_c})$ equal to one near zero in frequency and $h\in\mathcal D_j^{\rm reg}$, take $2a\ge j$ in \eqref{e:tailB} to obtain
\[
\|(1-\chi_u)h\|+\|\partial_s((1-\chi_u)h)\|
\le p(s)u^{2a}u^{-(2a-j)}=p(s)u^j,\qquad 1\le j\le4 .
\]
On the background of \eqref{e:commonb} use the same full scale row in $B_x$ and $f_x$. Put
\[
T_j^{D'}=P_W[\mathscr B_2D']_j\quad(D'=U,V),\qquad
F_{pw}=-T_3^U\in\mathcal D_1^{\rm reg}.
\]
On the $V$ column the input and the output have the same sign under reversal, so $T_3^V=0$. The background change of order two gives zero constant contribution by \eqref{e:cov1}. On the $U$ column the signs are opposite, and $T_1^U=0$ on harmonic inputs by \eqref{e:secondU}. The reversal applies at each parameter value without an expansion of $b_{\rm tar}$ in $u$. Every high-pass term in the expansion through degree three is $O_{1,*}(u^4)$. In \eqref{e:secondB} the second-order coefficient is $-T_2^V+Q_W=\mathscr L_W$ by \eqref{e:secondV}. In \eqref{e:Jread} the third-order coefficient is $-T_3^U$, since $\mathscr R_x=-P_W\mathscr B_2$. As $\mathscr L_W w'=w'$,
\begin{equation}\label{e:nextpw}
B_x w'=u^2 w'+O_{1,*}(u^4)|w'|,\qquad
f_x(q)=u^2 w'+u^3 F_{pw}p'+O_{1,*}(u^4)|p'|.
\end{equation}

Put $Z_1=\mathscr L_W^{-1}F_{pw}$. Decompose $F_{pw}=\sum_N g_N$ first and then set $z_N=\mathscr L_W^{-1}g_N$. Moving one derivative onto the annular kernel and using \eqref{e:gain2} with a slightly wider multiplier equal to one on the band gives
\[
|g_N|_{N,l}\le p(s)N^{-1},\qquad |z_N|_{N,l}\le p(s)N^{-3}.
\]
The same estimates hold for parameter derivatives. We have not interchanged the elliptic inverse with a spectral cutoff. At low frequency apply \eqref{e:secondinv} to each $u z_N$ and at high frequency use the boundedness of $B_x$. This gives
\[
\begin{aligned}
\|B_x(u Z_1)-u^3 F_{pw}\|
&\le p(s)\left(u^4\sum_{N\le 1/u}1+
\sum_{N>1/u}(u N^{-3}+u^3 N^{-1})\right)=O_*(u^4),\\
z(q)&= w'+u Z_1p'+O_{1,*}(u^2)|q|.
\end{aligned}
\]
For the derivative first differentiate the full expression, then split the sum. The second line follows from \eqref{e:nextpw} and \eqref{e:secondinv}.

Let $\mathscr M_{x,1}$ be the first group of rows of \eqref{e:indM}. For $B_{\rm h}=\Pi B_0|_{\mathcal H_p}$ define
\[
\mathcal E_u a=(-B_{\rm h}^{-1}\Pi C\mathscr M_{x,1} a,\ Q_W P a),
\qquad N_u=\mathcal E_u\mathcal L .
\]
The estimate \eqref{e:tailB} on smooth harmonic inputs gives $B_{\rm h}=1+O_{1,*}(u^j)$ for any fixed $j$. By \eqref{e:indM0} and \eqref{e:Vexact}, $\mathcal E_u a^\dagger=o$ and $N_u o=o$. To compute $N_u$ on all inputs, pair \eqref{e:normal1} with $M(0)(-I_b a')=(C^*a',0)$ for arbitrary $a'$. This gives zero first correction of the first coordinate. Since $P V_1=P U_1=0$, we get
\begin{equation}\label{e:readfull}
\begin{aligned}
N_u q&=q+u(0,Q_W Z_1p')+O_{1,*}(u^2)|q|,\\
\mathcal I_u&=\mathcal L N_u^{-1},\qquad
\mathcal E_u\mathcal I_u=1,\qquad \mathcal I_u o=a^\dagger,\\
\mathcal I_u q&=I_b p'+P^*w'
+u\big(V_1 w'+P^*(1-Q_W)Z_1 p'-U_1 p'\big)+O_{1,*}(u^2)|q| .
\end{aligned}
\end{equation}
For the replacement $V_x Z_1=P^* Z_1+O_{1,*}(u)$, the low bands cost $\sum p(s)u N N^{-3}$, and the remaining tail costs at most $p(s)u^3$. Inverting $N_u$ removes just the harmonic part of $Z_1$. The leading two images are orthogonal. Thus
\begin{equation}\label{e:sizeexact}
c|o|\le\|a^\dagger\|\le C|o|,\qquad
o=0\quad\Longrightarrow\quad \mathcal F_u(x)=0 .
\end{equation}
The bound for $\mathcal E_u$ follows from the first row of \eqref{e:indM} and the bound on $B_{\rm h}^{-1}$. The leading maps $I_b,P^*$ in \eqref{e:readfull} are constant. Differentiating the expansion there gives $\|\partial\mathcal I_u\|\le p(s)u$, and the product rule gives the last estimate.
\end{proof}

For $X_q=u^{-2}\partial_\mu[q]$, $|q|\le1$, and $X=\partial_s+\partial_\mu[\dot\mu]$, $|\dot\mu|\le p(s)$, set $E_Y=\|Y e\|+|o|(|Ys|+\|Y x\|)$. By \eqref{e:readfull} and \eqref{e:commonb},
\[
\begin{aligned}
Y a^\dagger&=\mathcal I_u(Yo)+(Y\mathcal I_u)o,\qquad
(N_u^{-1}-1)Yo=-(YN_u^{-1})o,\\
\|X_q\mathcal I_u\|+\|X_qx\|&\le p(s)/u,\qquad
\|X\mathcal I_u\|+\|Xx\|\le p(s)u .
\end{aligned}
\]
The second equality follows by differentiating $N_u^{-1}o=o$. Now \eqref{e:obscost} gives
\begin{equation}\label{e:EX}
\begin{aligned}
E_{\partial_s}&=O_*(u^4),\qquad
E_{X_q}\le p(s)(|X_q o|+u^{-1}|o|)=O_*(u^3),\\
E_X&\le p(s)(|o|+|Xo|).
\end{aligned}
\end{equation}
In the last inequality the norm is taken after the two terms in $Xo$ have been added. The formula holds almost everywhere on any locally absolutely continuous curve with the stated speed bound. It assumes no relative estimate for $Xo$.

\section{Compression without a square-zero hypothesis}\label{s:compress}
There are two different projections in the argument. The first is a parallel projection on a finite-rank bundle. The second selects harmonic sections of that bundle. Confusing them would remove the elliptic problem at zero frequency.

\subsection{The lowering operator}
Work in the supremum norm on continuous sections, with each degree needed below and its adjacent degrees. Let $D$ be the actual degree-one map. Denote by $d_\nu(k)$ the frozen symbol at effective weight $\nu\le0$, in a parallel frame. The two rows have adjacent degrees. In their order
\begin{equation}\label{e:dnu}
d_\nu(k)=
\begin{pmatrix}\omega_\nu s_\nu(k)&0\\
\lambda_\nu(k)&-\omega_\nu s_\nu(k)\end{pmatrix},
\quad \lambda_\nu(k)=L^{-\nu}\ee^{-s_0|k|^2/2}-1,\quad s_\nu(k)^2=0 .
\end{equation}
Here $s_0>0$ in the exponent is the scalar variance per step. The cutoff $\omega_\nu$ equals one on a neighbourhood of every zero of $\lambda_\nu$. The same argument applies with the horizontal differential included in $s_\nu$.

For $\nu<0$ assume the single row is exact on the real resonance sphere $\lambda_\nu=0$. Away from this sphere,
\[
h_\nu=\begin{pmatrix}0&\lambda_\nu^{-1}\\0&0\end{pmatrix},
\qquad d_\nu h_\nu+h_\nu d_\nu=1 .
\]
On the sphere the two rows are separate exact complexes. Write $d_j$ for the arrow out of degree $j$ and put
\[
A_j=d_{j-1}d_{j-1}^*+d_j^*d_j,\qquad
p_j=d_{j-1}d_{j-1}^* A_j^{-1},\qquad q_j=d_{j-1}^*.
\]
On each compact set $A_j$ has a uniform positive lower bound by exactness and continuity. At infinity $A_j$ tends to $1$. Since the two summands in $A_j$ annihilate each other in both orders,
\[
p_j^2=p_j=p_j^*,\qquad \im p_j=\im d_{j-1},\qquad
q_j=(1-p_{j-1})q_j p_j .
\]
The quantization $Q_u$ need not preserve products. Define $P_j^0=Q_u(p_j)$ and $E_j=(P_j^0)^2-P_j^0$. For $4\|E_j\|<1/2$ set
\begin{equation}\label{e:exactp}
P_j=\tfrac12\bigl(1+(2P_j^0-1)(1+4E_j)^{-1/2}\bigr),
\qquad B_j^-=(1-P_{j-1})Q_u(q_j)P_j .
\end{equation}
The binomial series converges in norm. The two factors in $2P_j-1$ commute and $(2P_j^0-1)^2=1+4E_j$, whence
\[
P_j^2=P_j,\qquad B_{j-1}^- B_j^-=0,\qquad
P_j-P_j^0=O_{1,*}(u),\qquad B_j^--Q_u(q_j)=O_{1,*}(u).
\]
The last two estimates use $E_j=O_{1,*}(u)$ and the product estimate for $Q_u$. Here $O_{1,*}$ includes one actual variation at a fixed input. Differentiating the $l$th power in the binomial series produces at most $l$ terms. The two adjacent arrows use the same $P_{j-1}$.

At $\nu=0$ let $s_\circ=s_{\nu=0}(0)$, $b_0=s_\circ^*$, and write $i_0,\pi_0$ for inclusion and projection of the algebraic harmonic subbundle $\ker s_\circ\cap\ker b_0$. Its first differential is denoted by $d_0$. It is a constant multiple of $\partial$ with coefficients in a bundle whose curvature has type $(1,1)$, so $d_0^2=0$. Use the Hodge Laplacian on this subbundle and the connection Laplacian on its complement, with constant factors chosen to make both principal symbols $|k|^2$. Call the resulting operator $\Delta_c$. For a smooth even cutoff $0\le\psi\le1$, equal to one near zero and supported in a small ball where $\omega_0=1$, put
\begin{equation}\label{e:lower0}
J_0=\psi(u\sqrt{\Delta_c}),\quad
C=(b_0+u i_0 d_0^*\pi_0)J_0,\qquad
B^0=\begin{pmatrix}C&J_0-1\\0&-C\end{pmatrix}.
\end{equation}
The parallel map $b_0$ commutes with the connection Laplacian on the complement. On the harmonic subbundle $d_0^*$ intertwines the Hodge Laplacians in adjacent degrees. The same $J_0$ occurs in both rows. Thus $C^2=0$, $CJ_0=J_0 C$, and $(B^0)^2=0$. Let $i,\pi$ denote the two-row versions of $i_0,\pi_0$, extended by zero off the critical weight. Let $P_+$ project onto the kernel of the induced Hodge Laplacian $\Delta_+$. It follows that
\begin{equation}\label{e:lower}
\mathcal I=i\big|_{\im P_+},\qquad \cP=P_+\pi,\qquad B=B^0\oplus B^-,
\qquad B^2=0,\quad B\mathcal I=\cP B=0,\quad\cP\mathcal I=1 .
\end{equation}
The last identities follow from $J_0\mathcal I=\mathcal I$ and $\cP J_0=\cP$. In the two charts for charges of equal sign, conjugate $B$ by the exterior action of $U\mapsto U+zV$ in one chart, and exchange $U,V$ in the other. The calculation in Section~\ref{s:commonharm} shows that these changes commute with harmonic projection. They are uniformly bounded with bounded inverses on $|z|\le2$. They act here on $B$, without any assertion that the actual $D$ arises by the same conjugation.

\subsection{The transition annulus}
Write $\Lie=DB+BD$. On the negative weights its symbol is $A_j$. For weight zero put $r=|k|$, $p=\psi(r)$, $s=s_{\nu=0}(k)$ and $c=b_0+i_0\vartheta(k)^*\pi_0$, where $\vartheta$ is the symbol of $d_0$. The two off-diagonal blocks of the symbol of $\Lie$ vanish by multiplication in \eqref{e:dnu} and \eqref{e:lower0}. Both diagonal blocks have the form
\[
T=p(sc+cs)+\delta_r,\qquad
\delta_r=(1-p)(1-\ee^{-s_0r^2/2}) .
\]
Split each row into the algebraic harmonic part $H$ and its complement $F$. Let $s=s_\circ+v(k)+O(r^2)$, with $v$ linear, $\pi_0 v i_0=\vartheta$. Then
\[
\begin{aligned}
T_{HH}&=\delta_r+p(\vartheta\vartheta^*+\vartheta^*\vartheta)+O(pr^3),\\
T_{HF}&=p v_{HF} b_0+O(pr^2),\quad
T_{FH}=p b_0 v_{FH}+O(pr^2),\\
T_{FF}&=A_p+O(pr),\qquad
A_p=p(s_\circ b_0+b_0s_\circ)|_F+\delta_r .
\end{aligned}
\]
For $0\le p,r\le1$ we have $p+(1-p)r^2\ge(p+r^2)/2$. For sufficiently small $r$,
\[
\Re T_{FF}\ge c(p+r^2)-Cpr\ge \tfrac c2(p+r^2),\qquad
\|T_{FF}^{-1}\|\le \frac{2}{c(p+r^2)} .
\]
The exact block $T_{FF}=\delta_r+p(s_{FF}b_0+b_0s_{FF})$ preserves $\im b_0$ since $b_0^2=0$. Its inverse preserves this finite-dimensional subspace as well. Thus
\[
\begin{aligned}
b_0T_{FF}^{-1}b_0&=0,\\
\|T_{HF}T_{FF}^{-1}T_{FH}\|
&=\|T_{HF}T_{FF}^{-1}T_{FH}
-p^2v_{HF}b_0T_{FF}^{-1}b_0v_{FH}\|\\
&\le Cp^2 r^3/(p+r^2)\le Cpr^3 .
\end{aligned}
\]
The real part of the Schur complement is therefore bounded below by
\[
\delta_r+cpr^2-C'pr^3\ge c' r^2\qquad(0<r\le r_0).
\]
Here $r_0$ is chosen before the support of $\psi$, and $\vartheta\vartheta^*+\vartheta^*\vartheta$ is a positive multiple of $r^2$. The two outer factors in block inversion are bounded since $pr/(p+r^2)\le r$. When $p=0$ the whole matrix is the scalar $1-\ee^{-s_0r^2/2}$.

Denote the resulting full symbol by $a$. Near zero, where $p=1$, multiply $T(r\zeta)$ on both sides by $\operatorname{diag}(r^{-1},1)$ in the $H,F$ splitting. The rescaled matrix extends smoothly to $r=0$ with invertible limit for $1/2\le|\zeta|\le4$. Differentiation of its inverse gives
\begin{equation}\label{e:annular}
\sup_{1/2\le|\zeta|\le4}
\|\nabla_x^\beta\partial_\zeta^\alpha
(r^2 a(x,r\zeta)^{-1})\|\le C_{\alpha\beta}.
\end{equation}
The same estimate holds after one variation provided the symbol bounds hold with that variation. At small $r$ the step weights have already dropped out.

\subsection{An inverse with a finite-rank correction}
We state the analytic hypotheses used in the passage from symbols to continuous sections. All estimates below are in the supremum norm. The same estimates are required for one variation at fixed input. With $F=1-i\pi$ on the two rows, $b=B_0$, $D_\circ=D_0$, write
\[
A=(D_\circ b+bD_\circ)|_{\im F},\quad
\Delta_+=d_+d_+^*+d_+^*d_+,\quad K=d_+^*\Delta_+^\dagger .
\]
Stars after a chart change mean conjugates of the original adjoints. The dagger is zero on harmonic sections. Suppose $A$ is parallel and invertible, $b A^{-1} b=0$, and for $T=D,B,\Lie$,
\begin{align}
\biggl\|\biggl(T-\sum_{j<l}u^j T_j\biggr)f\biggr\|_\infty
&\le C R^k u^l\|f\|_{C^l},\qquad 1\le l\le3,\label{e:tay3}\\
\|\Lie-Q_u(a)\|&\le C R^k u^{3/4}.\label{e:c0high}
\end{align}
Here $T_j$ has order at most $j$ and its coefficients have the $C^{3-j}$ bounds $O_*(1)$. We need only the following blocks, with $R_1,S_1$ the off-diagonal blocks of $D_1$,
\begin{equation}\label{e:lowblocks}
\begin{gathered}
B_1 i=i d_+^*,\qquad \pi B_1=d_+^*\pi,\qquad
\Lie_0=FAF,\qquad \pi\Lie_1 i=0,\\
\pi\Lie_1 F=R_1 b,\qquad F\Lie_1 i=b S_1,\qquad
\pi\Lie_2 i=\Delta_+ .
\end{gathered}
\end{equation}
Here are the two uses of the linear term of the lowering map. On the critical weight \eqref{e:lower0} gives $B_1=i d_+^*\pi$, since $J_0-1$ has no linear coefficient. On the other weights $i,\pi$ vanish and $B$ preserves weights. With $D_\circ i=\pi D_\circ=b i=\pi b=0$, $\pi D_1 i=d_+$ and $R_1=\pi D_1 F,\ S_1=FD_1 i$, we obtain
\begin{align*}
F\Lie_1 i&=F D_\circ i d_+^*+b S_1=b S_1,\\
\pi\Lie_1 F&=R_1 b+d_+^*\pi D_\circ F=R_1 b,\\
\pi\Lie_2 i
&=\pi(D_1B_1+B_1 D_1)i
=d_+d_+^*+d_+^*d_+ .
\end{align*}
The other four products in $\Lie_2$ contain $b$ or $D_\circ$ at an outer end. Thus the second-order change of background does not enter this compression. It still enters the complementary equation. The bound \eqref{e:tay3} is used only on the displayed test columns.

\begin{proposition}\label{p:small-circle}
Under \eqref{e:annular}--\eqref{e:lowblocks} put
\[
\mathcal T=\Lie+u^2\mathcal I\cP,\qquad
G_\sharp=(\Delta_++P_+)^{-1}=\Delta_+^\dagger+P_+ .
\]
For all sufficiently small $u>0$, $\mathcal T$ is invertible and
\begin{equation}\label{e:cont-resolvent}
\begin{aligned}
u^2\mathcal T^{-1}&=iG_\sharp\pi+O_{1,*}(u^{1/8}),\\
u B\mathcal T^{-1}&=i d_+^* G_\sharp\pi+O_{1,*}(u^{1/8}).
\end{aligned}
\end{equation}
\end{proposition}
\begin{proof}
Near each $u_*>0$ fix $\Lambda=u_*^{-7/8}$, let $\tau=u\Lambda$, and keep the spectral bands fixed when taking a variation. For $\|f\|_\infty\le1$ split $P_\Lambda f=\chi(\sqrt{\Delta_c}/\Lambda)f=\sum_N g_N$ into dyadic bands down to unit frequency. On each band put
\begin{equation}\label{e:band3}
\begin{aligned}
z_N&=G_\sharp\pi g_N,&
v_N&=-A^{-1} b S_1 z_N,\\
w_N&=A^{-1}F(g_N-\Lie_2 i z_N-\Lie_1 v_N),&
U_N f&=u^{-2}i z_N+u^{-1}v_N+w_N .
\end{aligned}
\end{equation}
Use Lemma~\ref{l:gain2} with $J=\pi,\ L_2=\Delta_+$ and finite-rank term $P_+$. The eigenvalue of the sum on harmonic sections is one, and on their complement the first positive eigenvalue is bounded away from zero. The highest bands have an extra factor $\chi(N\,\cdot/\Lambda)$ with $N\le C\Lambda$, so all fixed symbol bounds remain uniform. Apply the lemma to $z_N$, then differentiate the remaining two formulas to obtain
\[
\|\nabla^j z_N\|_\infty\le C N^{j-2},\quad
\|\nabla^j v_N\|_\infty\le C R^k N^{j-1},\quad
\|\nabla^j w_N\|_\infty\le C R^k N^j
\]
for $0\le j\le3,2,1$, respectively. In the last estimate only one derivative of the coefficient of $\Lie_2$ occurs. The terms of orders $-2,-1,0$ in $\mathcal T U_N f$ are determined by
\[
\begin{aligned}
\Lie_0 i z_N&=0,\\
\Lie_0v_N+\Lie_1 i z_N&=A v_N+b S_1 z_N=0,\\
F(\Lie_0 w_N+\Lie_1 v_N+\Lie_2 i z_N)&=F g_N,\\
\pi(\Lie_1 v_N+\Lie_2 i z_N+i P_+ z_N)
&= (\Delta_++P_+)z_N-R_1 b A^{-1}b S_1 z_N
=\pi g_N .
\end{aligned}
\]
Here $\cP v_N=\cP w_N=0$, so $u^2\mathcal I\cP U_Nf=iP_+z_N$ exactly. The middle product $b A^{-1}b$ vanishes before the outer derivative is applied. With all three cancellations made, \eqref{e:tay3} on the three columns in \eqref{e:band3} yields
\begin{align*}
\|\mathcal T U_N f-g_N\|_\infty
&\le CR^k\big(u^{-2}u^3N+u^{-1}u^2N+u N
\big)\le C'R^k uN,\\
\|u^2 U_N f-i z_N\|_\infty&\le CR^k(u/N+u^2),\\
\|uB U_N f-i d_+^* z_N\|_\infty&\le CR^k u .
\end{align*}
The last line uses $b i=b v_N=0$. The identities hold throughout the neighbourhood of $u_*$, so the estimates for one variation follow by differentiating the same sums of remainders. Summing the first inequality costs at most $CR^k u\Lambda$.

For the remaining frequencies take
\[
U_{\rm hi}=Q_u\bigl(a^{-1}(1-\chi(k/\tau))\bigr).
\]
For the variation estimate it suffices to have the bound on $\Lie-Q_u(a)$ in \eqref{e:c0high} after right multiplication by $U_{\rm hi}$, with the additional factor $\tau^{-2}$. Decompose the symbol on the right into a fixed outer part and bands $r=2^j\tau$. By \eqref{e:annular} a band is $b_r(k)=r^{-2}g_r(k/r)$, with $g_r$ uniformly smooth and supported in a fixed annulus. Thus
\[
\begin{aligned}
Q_u(b_r)&=r^{-2}Q_{u/r}(g_r),&
\|Q_u(b_r)\|&\le Cr^{-2},\\
\|Q_u(a)Q_u(b_r)-Q_u(ab_r)\|&\le C u r^{-3}.
\end{aligned}
\]
For the second estimate apply \eqref{e:twokernel} at $h_1=u,\ h_2=u/r$. The error is bounded by $C r^{-2}(u/r)$. A logarithmic derivative at fixed bands preserves this estimate, since the innermost cutoff and its derivative have the same rescaled bounds.

The spectral cutoff differs from $Q_u(\chi(k/\tau))$ by $O(\Lambda^{-1})$. Summing in $r$ gives
\[
\begin{aligned}
\|U_{\rm hi}\|&\le C\tau^{-2},\\
\|\mathcal T U_{\rm hi}-1+P_\Lambda\|
&\le CR^k\big(u^{3/4}\tau^{-2}+u\tau^{-3}
+u^2\tau^{-2}+\Lambda^{-1}\big).
\end{aligned}
\]
At the chosen center $\tau=u^{1/8}$. Adding the low bands and substituting this value bounds the total right error by
\[
C R^k\big(u^{1/8}+u^{1/2}+u^{5/8}+u^{7/4}+u^{7/8}\big)
\le C'R^k u^{1/8}.
\]
With $U=U_{\rm hi}+\sum_N U_N$ this gives
\[
E=\mathcal T U-1=O_{1,*}(u^{1/8}),\qquad
\mathcal T^{-1}=U(1+E)^{-1}.
\]
Indeed each $U_N$ has finite rank. At fixed $u$ the symbol of $U_{\rm hi}-1$ is smooth at zero and rapidly decreasing at infinity, since $a-1$ is rapidly decreasing there. Thus $U-1$ is compact. Apply \eqref{e:fredU} to $\mathcal T U$ and sum the norm series for $(1+E)^{-1}$. The tails of $G_\sharp\pi$ and $d_+^*G_\sharp\pi$ above $\Lambda$ are respectively $O(\Lambda^{-2})$ and $O(\Lambda^{-1})$ by summing the same band estimates. Since $u\|B U_{\rm hi}\|=O_*(u\tau^{-2})$, the last two estimates for $U_N$ prove \eqref{e:cont-resolvent}. For the derivative use $\partial(1+E)^{-1}=-(1+E)^{-1}(\partial E)(1+E)^{-1}$ after the cancellations.
\end{proof}

\subsection{The exact remainder}
We now use only the invertibility of $\mathcal T$ and \eqref{e:lower}. The finite-rank correction yields all three maps from the same inverse. Put
\begin{equation}\label{e:proj}
\begin{aligned}
H&=\mathcal T^{-1}B,\qquad
J=u^2\mathcal T^{-1}\mathcal I,\qquad
L^\flat=u^2\cP\mathcal T^{-1},\\
\Pi&=J L^\flat,\qquad M=L^\flat D J .
\end{aligned}
\end{equation}
By \eqref{e:cont-resolvent}, $G_\sharp P_+=P_+G_\sharp=P_+$ and $d_+^*P_+=0$,
\begin{equation}\label{e:continuous-lower}
\begin{aligned}
uH&=iK\pi+O_{1,*}(u^{1/8}),\\
J&=\mathcal I+O_{1,*}(u^{1/8}),\qquad
L^\flat=\cP+O_{1,*}(u^{1/8}) .
\end{aligned}
\end{equation}

\begin{lemma}\label{l:hom}
The operator $\Pi$ is a projection, $\Lie\Pi=\Pi\Lie=0$ and $\im H=\im B$. Without any assumption on $D^2$ one has
\begin{equation}\label{e:curved}
\begin{gathered}
H^2=H\mathcal I=\cP H=\Pi H=H\Pi=0,\quad BDH=B,\quad
\Pi D H=H D\Pi=0,\\
1-\Pi=DH+HD-HD^2H,\qquad
J=\mathcal I-HD\mathcal I,\quad L^\flat=\cP-\cP D H,\\
J L^\flat=\Pi,\qquad L^\flat J=1,\qquad M^2=L^\flat D^2 J,\\
DJ=JM+HD^2J,\qquad L^\flat D=M L^\flat+L^\flat D^2 H .
\end{gathered}
\end{equation}
\end{lemma}
\begin{proof}
Since $B^2=B\mathcal I=\cP B=0$, we have
\begin{align*}
B\mathcal T&=BDB=\mathcal TB,\qquad
H=B\mathcal T^{-1}=\mathcal T^{-1}B,\qquad
H\Lie=\Lie H=B,\\
H^2&=H\mathcal I=\cP H=BJ=L^\flat B=HJ=L^\flat H=0,\\
BDH&=BDB\mathcal T^{-1}=B,\qquad HDB=\mathcal T^{-1}BDB=B .
\end{align*}
In particular $\im H=\im B$. Multiply $\mathcal T=DB+BD+u^2\mathcal I\cP$ on the left by $\mathcal T^{-1}$ and on the right by $\mathcal I$. For the second formula multiply instead on the left by $\cP$ and on the right by $\mathcal T^{-1}$. This gives
\[
\mathcal I=HD\mathcal I+J,\qquad
\cP=\cP DH+L^\flat,\qquad
\cP J=L^\flat\mathcal I=L^\flat J=1 .
\]
Thus $\Pi^2=\Pi,\ \Pi\mathcal I=J,\ \cP\Pi=L^\flat$. Moreover
\begin{align*}
\Lie J &=u^2\mathcal I(1-\cP J)=0,&
L^\flat\Lie&=u^2(1-L^\flat\mathcal I)\cP=0,\\
HDJ&=\mathcal T^{-1}(\Lie-DB)J=0,&
L^\flat DH&=L^\flat(\Lie-BD)\mathcal T^{-1}=0 .
\end{align*}
For $Bx=0$, multiplying $\mathcal T x=BDx+u^2\mathcal I\cP x$ by $\mathcal T^{-1}$ gives $x=HDx+J\cP x$. Apply this to $x=(1-DH)y$, using $B(1-DH)=0$. We get
\[
1-DH=HD(1-DH)+J\cP(1-DH)=HD-HD^2H+\Pi .
\]
Right multiplication of $1-\Pi$ by $DJ$ and left multiplication by $L^\flat D$ now give
\[
\begin{aligned}
(1-\Pi)DJ&=HD^2J,& L^\flat D(1-\Pi)&=L^\flat D^2 H,\\
L^\flat D^2J&=L^\flat D(JM+HD^2J)=M^2 .
\end{aligned}
\]
\end{proof}

To identify $\Pi$ with the spectral projection at zero, put $G=(1-\Pi)\mathcal T^{-1}(1-\Pi)$. The identities just proved give
\[
\begin{aligned}
\Lie\mathcal T^{-1}&=1-\mathcal I L^\flat,&
\mathcal T^{-1}\Lie&=1-J\cP,\\
\Lie G&=G\Lie=1-\Pi,&
G\Pi&=\Pi G=0,\qquad BG=GB=H .
\end{aligned}
\]
In particular $u^2\|G\|\le C$ by \eqref{e:cont-resolvent}. For $0<|z|<u^2/(2C)$, direct multiplication gives
\[
(\Lie-z)^{-1}=-z^{-1}\Pi+G(1-zG)^{-1}.
\]
The pole is at most simple and the negative of its residue is exactly the projection in \eqref{e:proj}.

For a derivative $D_\lambda$ of a family of degree-one maps at the given parameter write $E=L^\flat D_\lambda J$, keeping both outside maps fixed. For a degree-zero map $V$ with $D'V=VD$ use primes for the target data. Direct multiplication of \eqref{e:curved} gives two identities that will be used with the two charts,
\begin{equation}\label{e:intertwine}
\begin{aligned}
EM+ME
&=L^\flat(D_\lambda D+D D_\lambda)J
-L^\flat D_\lambda H D^2 J-L^\flat D^2 H D_\lambda J,\\
M' U-U M&=-{L^\flat}'(D')^2H' V J+{L^\flat}'V H D^2 J,\qquad
U={L^\flat}' V J .
\end{aligned}
\end{equation}
In particular no parameter derivative of a Riesz projection occurs in the first line.

We record how the endpoints vary in this computation. Let $D=\bar D+V_1$ at fixed $B,u,\mathcal I,\cP$. Bars denote all maps computed for $\bar D$. Since $\bar H B=B\bar H=0$,
\begin{align*}
\mathcal T&=(1+V_1\bar H)\bar{\mathcal T}(1+\bar H V_1)
=\bar{\mathcal T}+V_1 B+B V_1 .
\end{align*}
For $\|\bar H\|\,\|V_1\|<1$, set $P=(1+\bar H V_1)^{-1},\ Q=(1+V_1\bar H)^{-1}$. Invert the product and use $Q\mathcal I=\mathcal I,\ \cP P=\cP,\ QV_1=V_1P$. This gives
\begin{equation}\label{e:pert-compress}
\begin{aligned}
\mathcal T^{-1}&=P\bar{\mathcal T}^{-1} Q,\quad
H=P\bar H=\bar H Q,\quad J=P\bar J,\quad
L^\flat=\bar L^\flat Q,\\
M-\bar M
&= L^\flat V_1\mathcal I+(L^\flat-\bar L^\flat)\bar D\mathcal I\\
&= L^\flat V_1(1-\bar H\bar D)\mathcal I
=L^\flat V_1\bar J=\bar L^\flat V_1 J .
\end{aligned}
\end{equation}
Here $M=L^\flat D\mathcal I$ by $L^\flat DH=0$. Only $D$ varies in the derivative $\delta M=L^\flat(\delta D)J$ obtained this way. On an actual scale curve put $C=L^\flat\dot J=-\dot L^\flat J$. The two end terms follow from \eqref{e:curved},
\begin{equation}\label{e:scale-compress}
\begin{aligned}
\dot M-L^\flat\dot D J
&=\dot L^\flat DJ+L^\flat D\dot J\\
&=MC-CM+\dot L^\flat H D^2 J+L^\flat D^2 H\dot J .
\end{aligned}
\end{equation}

\subsection{Smooth and continuous inputs}
For a section $f$ assume, up to a fixed order at least four,
\begin{equation}\label{e:control}
\|\nabla^j f\|_\infty\le C R^k u^{-(j-1)_+}.
\end{equation}
Let $z=\Delta_+^\dagger\pi f$. We claim that $\|z\|_{C^3}\le C R^{k'}$. For $N\ge2$ the norm of the band $g_N$ of $f$ is at most $C R^k\min(N^{-1},u^{-1}N^{-2})$. The first estimate follows by subtracting the transported value at the centre of a band kernel of mean zero, up to an $O(N^{-1})$ remainder. The second uses the band multiplier $N^2\Delta_c^{-1}$ on $\Delta_c f$. Apply Lemma~\ref{l:gain2} with an enlarged band equal to one on this band. In $\Delta_+^\dagger=G_\sharp-P_+$ the second term has smooth kernel. Moving $\Delta_c^m$ onto this kernel and applying the bounded band multiplier $N^{2m}\Delta_c^{-m}$ gives $\|P_+\pi g_N\|_{C^3}\le C_m N^{-2m}\|g_N\|_\infty$ for each $m$. Hence
\[
\|z\|_{C^3}
\le C R^k\left(1+\sum_{2\le N\le u^{-1}}1+
\sum_{N>u^{-1}}(uN)^{-1}\right)
\le C R^{k'} ,
\]
where both sums are dyadic. Define $v,w$ as in \eqref{e:band3} with $z,f$ in place of $z_N,g_N$. They have $C^2,C^1$ norms bounded by $O_*(1)$. With $U=u^{-2}i z+u^{-1}v+w$ the same computation, using $\mathcal I\cP U=0$ and $\Delta_+z=(1-P_+)\pi f$, gives
\[
\Lie U=f-\mathcal I\cP f+O_*(u),\qquad u B U=iK\pi f+O_*(u).
\]
Apply $L^\flat$ and $uH$ to the first equality. Since $L^\flat\Lie=0$, $L^\flat\mathcal I=1$ and $H\Lie=B$, we obtain
\begin{equation}\label{e:strong-lower}
L^\flat f=\cP f+O_*(u),\qquad uHf=iK\pi f+O_*(u).
\end{equation}
When \eqref{e:control} also holds for one variation the two remainders are $O_{1,*}(u)$. For a merely continuous input we use \eqref{e:continuous-lower}.

\section{Recovering an insertion from a density}\label{s:recovery}
We need the equation of a single insertion in the space of activities. An identity between their densities need not imply this equation. The extra terms are second and third derivatives of the density. We treat the derivatives before making any quotient by the kernel of the first derivative.

\subsection{Ordered derivatives}
Fix the background $K_{\rm bg}$ on a finite period and abbreviate
\[
Z=\cZ_*(K_{\rm bg}),\qquad [A]=\cZ_*'A,\qquad
m(A,B)=\cZ_*''[A,B],\qquad n(A,B,F)=\cZ_*'''[A,B,F].
\]
An insertion is a direction of variation in the ordered coordinates of \eqref{e:orderedall}. To compute a mixed derivative, attach independent square-zero letters to the directions, so that each tagged direction is even. Place the letter for the marked point on the right. All formulas with even directions can then be read in the indicated order. If the letters are removed, use the Koszul sign for each permutation. For example, for a fixed graded operator $P$ and an activity $\Phi(P)$ with $[\Phi(P)]=P Z$ in a neighbourhood of $K_{\rm bg}$, the untagged left derivative gives
\begin{equation}\label{e:leftlaw}
m(A,\Phi(P))+[\partial_A\Phi(P)]=(-1)^{|A||P|}P[A].
\end{equation}
Indeed, expand $[\Phi(P)]$ at $K_{\rm bg}+\eta A$ with $\eta$ on the left and $|\eta|=|A|$. The sign comes from $P\eta=(-1)^{|P||A|}\eta P$.

For a field derivative these statements first hold in the open product of balls, for each period. In particular they require no boundary condition on an arbitrary direction $A$. If one extends by zero, the criterion used below is
\[
a|_{\mathcal U}=0\quad\Longrightarrow\quad
P(\operatorname{ext}_0 a)=\operatorname{ext}_0(Pa)
\]
for a differential operator $P$ and a neighbourhood $\mathcal U$ of the boundary. It follows by testing with a cutoff equal to one off $\mathcal U$. Apply it to the entire density to which $P$ is applied. For example, in \eqref{e:g-sol} we have $[F]=\cR[F]-[S_F]$. The first summand vanishes on a boundary strip by \eqref{e:truncnoise}, and the second is a differential operator on the axes applied to $\pi_\circ Z$, which vanishes there by \eqref{e:period-exact}. The same strip works locally in the parameters after reducing its width. In \eqref{e:kernel-source}, the vector density used for $J_i$ is supported in the same noise ball. Thus $[G_i]$, and then $[Y_-]$ from its transfer equation, satisfy the same criterion. We never differentiate a zero extension of a general activity across the boundary.

For a fixed multiplier $a$ write $P=\mathbf P(a)=\Phi(\mu_a)$ and $P_A=\partial_A P$, $P_{AB}=\partial_A\partial_B P$. Only the background varies. In even directions \eqref{e:leftlaw} and its derivative give
\begin{equation}\label{e:mult-law}
\begin{aligned}
m(A,P)&=a[A]-[P_A],\\
n(A,B,P)&=a\,m(A,B)-[P_{AB}]-m(A,P_B)-m(B,P_A).
\end{aligned}
\end{equation}
To see these formulas directly, group with $a$ every old activity meeting its support. The other old activities avoid the entire union. In each disjoint family the group is unique. A new insertion either belongs to it or avoids it. For two insertions the four possibilities give exactly the second identity. This argument holds where a reference factor vanishes.

More generally, if the recorded support of a specified activity $A$ is enlarged from $S$ to $S^+$ without changing its original missing set $I$, one must replace it by the sum
\[
\cE_K A=\sum_{\mathcal B}
\left(S^+\cup\bigcup_{\beta\in\mathcal B}S_\beta,\
I\cup\bigcup_{\beta\in\mathcal B}I_\beta,\
A\prod_{\beta\in\mathcal B}K_\beta\right),
\]
where $\mathcal B$ runs over disjoint families with $S_\beta\cap S=\varnothing$, $S_\beta\cap S^+\ne\varnothing$, including the empty family. Uniqueness of the split and a further derivative imply
\begin{equation}\label{e:enlarge}
[\cE_K A]=[A],\qquad
m(A,F)-m(\cE_K A,F)=[(\partial_F\cE_K)A].
\end{equation}
In the last term $F$ occupies an old position meeting the added part only. This is the contact term created by changing a support.

\subsection{Retaining the site of divergence}
For a root on a cell of type $I\subset\{1,2\}$, $h=|I|$, use the shifted splines of \eqref{e:horizref}. In one direction their Laurent polynomials satisfy
\begin{equation}\label{e:masks}
\begin{aligned}
Q_{I\cup\{a\}}(z)&=L^{-1}(1+z+\cdots+z^{L-1})Q_I(z),\qquad a\notin I,\\
L(z-1)Q_{I\cup\{a\}}(z)&=(z^L-1)Q_I(z),\\
L^{|I|}\sum_j q_I(i-Lj)&=L^{|I|-2}.
\end{aligned}
\end{equation}
Here $I\subset\{1,2\}$, $q_I$ is the product mask and the last sum is in two dimensions. The last equality follows by uniformity in each residue class. The first equality needs the extra shift $-(L-1)/2$ in the direction missing from $I$. Thus the first root in a product can be summed with weight $1$ in degree two.

Let $\cR Z=Z$ denote the normalized density transfer from a fine period to its coarse period, including $\ee^{-U}$, $U=\mathcal U(\bar b)$, as in \eqref{e:period-exact}. The symbol $Z$ includes its period. This identity is in the quotient retaining at most one translation letter. Whenever we apply $D$ to it, we read the result with $\pi_0$ or $\pi_\circ$. For a family of densities $\rho$, put
\begin{equation}\label{e:root-mask}
(\cR_h\rho)_I(j)=L^h\sum_i q_I(i-Lj)\cR\rho_I(i),\qquad
\delta\cR_h=\cR_{h+1}\delta .
\end{equation}
We make the support convention for a specified cell precise. Its index is an integer, but the centre and the incident sites are
\begin{equation}\label{e:cellcentre}
\begin{aligned}
c_I(i)&=i+o_I,\quad
D_I(i)=\Big\{i-\sum_{\mu\notin I}t_\mu e_\mu:t_\mu\in\{0,1\}\Big\},\\
C_{r,I}(i)&=\{k:\|k-c_I(i)\|_\infty\le r\}.
\end{aligned}
\end{equation}
For a specified input register $D_I(i)$ in its support. If some sites are absent, use the collection in \eqref{e:enlarge}, retaining the original exclusions inside each collected term. This adds at most a fixed number of balls when the support already contains $i$. In a simultaneous operation make this collection with the other marks present. We use $C_{r,I}(i)$ in the marked lift \eqref{e:realI}, its protection and its central output, abbreviating this square by $C_r(i)$ when $I$ is understood. It lies between the two integer-centred squares of radii $r-1,r+1$. All the buffers used in \eqref{e:outside-in} and \eqref{e:short} still have width at least $c_L Q$. At top degree the definition is unchanged.
For a square symmetry $O$, put $i'=Oc_I(i)-o_{OI}$ and similarly $j'$. Then
\[
\begin{aligned}
D_{OI}(i')&=O D_I(i),& C_{r,OI}(i')&=O C_{r,I}(i),\\
i'-Lj'-(L-1)o_{OI}&=O\big(i-Lj-(L-1)o_I\big).
\end{aligned}
\]
After subtracting its centre each one-dimensional mask is even. Hence $q_{OI}(i'-Lj')=q_I(i-Lj)$, with the orientation sign carried by the form. Decisions between central and other supports use only diameters and distances to these centres. Thus the action commutes with the marked transfer on representatives. In particular no error of one lattice unit occurs under a reflection.

Here $\delta$ is the oriented sum of forward differences. Its commutation follows by applying the second equality of \eqref{e:masks} to each oriented edge. At the activity level record $i$ with its original support $S\ni i$. Sum the absolute weights over all sites recorded in each $S$ in \eqref{e:acts}, also in the periodic differences of \eqref{e:family}. Before combining intersecting factors give this input the output root $j$ and radius $r$ with weight
\[
\lambda_{ji,r}=p_r L^h q_I(i-Lj),\qquad
\sum_{j,r}\lambda_{ji,r}=L^{h-2}\le1 .
\]
All roots on the quotient are given by periodic summation with their original transports. In a single ordinary term of diameter $\le Lr/4$ the selected output fits in $C_r(j)$. For larger inputs $j$ is in the buffer of the block of $i$, so \eqref{e:shortcover} is unchanged. This defines $\mathbf T_h$ satisfying $[\mathbf T_h A]=\cR_h[A]$ by \eqref{e:mark-push}. The central columns have $S=C_r(i)$ and no omissions. If $E_\#$ forgets the specified point and combines equal labels, then
\begin{equation}\label{e:forget}
E_\#\mathbf T_2 V\equiv\mathbf T E_\# V,\qquad
\mathcal O_\#=\mathcal O_b E_\# .
\end{equation}
Indeed $\sum_{j,r}\lambda_{ji,r}=1$ at $h=2$. Equality in the first formula is in all the periodic densities. The operation $E_\#$ preserves the supports and commutes with short projection.

For a plane column with a specified cell we impose
$V_{i+z}=\mathsf t_z V_i$, translating also the
recorded cell. Indeed $D_I(i+z)=D_I(i)+z$,
$C_{r,I}(i+z)=C_{r,I}(i)+z$ and
$\lambda_{j+z,i+Lz,r}=\lambda_{ji,r}$.
Substituting $i+Lz$ for the fine site in the sum
for output $j+z$ therefore gives
$(\mathbf T_h V)_{j+z}=\mathsf t_z(\mathbf T_h V)_j$.
The marked lift has the same covariance.
With several marks we shift all of them together,
keeping their relative positions and order.

More generally, mark a finite ordered set of factors by distinct letters and fix the extra sites for each. In a disjoint selection first use the old supports to test admissibility. Then form the graph of intersections of enlarged supports, with unmarked supports unchanged. In a component carry the ordered product, the union of the omissions and the coefficient of its letters. Different components are disjoint. Expanding their products recovers the original selection exactly once, by uniqueness of the graph components. For two marked factors the terms lost from the product of the two separate collections are precisely the terms where their components join. This proves the simultaneous version of \eqref{e:enlarge} and preserves the ordering sign at every number of marks.

For later use let $K$ be the actual background, $\kappa=\|K\|_{a,b'}\le P u$ on \eqref{e:actualroot2}. If the enlargement in \eqref{e:enlarge} uses $N_Q(S^+)\le N_Q(S)+C_0$ and lies within $C_0 Q$ of the old support, the factors for this operation and for its derivative, at fixed old position, are bounded by
\[
\sum_{j\ge0}\frac{(c_S\kappa)^j}{j!}=\ee^{c_S\kappa},\qquad
c_S\|F\|\ee^{c_S\kappa},\qquad c_S=C(1+N_Q(S)).
\]
Cover the added part by $c_S$ balls and sum independently after dropping disjointness in the upper bound. If the ball used in the norm first hits a collected factor $\beta$, mark that factor and choose one of its $C N_Q(S_\beta)$ balls meeting the added region to sum the old support. A fixed decrease of the exponent $a$ absorbs this number, $c_S$, and the exponential. The omission weights multiply exactly. Short lifts make the same choices, while the long tail in \eqref{e:new-period-step} absorbs the change in periodic norm. Hence, with $\rho_F=[F]/Z$ where defined and $g_2=(\log\cZ_*)''$, for two such enlargements
\begin{equation}\label{e:two-enlarge}
g_2(\cE_K A,\cE'_K F)=g_2(A,F)
-\rho_{(\partial_{\cE'_K F}\cE_K)A}
-\rho_{(\partial_A\cE'_K)F}.
\end{equation}
This follows by using \eqref{e:enlarge} twice with the letters attached. Each correction is bounded by $P\|A\|\|F\|$. Even at $K=0$ the derivative of a one-element collection contributes.

For example, let the original supports be disjoint and the two enlarged supports disjoint as well. A term can still be lost if an old activity meets both enlargements. It must join both components. In \eqref{e:two-enlarge} the first correction then collects the entire family once, since the second enlargement has already absorbed every such activity. The bound on this part improves to $P\kappa\|A\|\|F\|$ by summing one distinguished intersecting activity first. Its derivative need not retain $\kappa$.

The density $G(k)$ of Lemma~\ref{l:marks} was collected at the multiplier. Now mark the site $j$ where the field divergence $D_j$ acts. Write $V(k)=\mathcal U(k)=\sum_{i,r}p_r\chi_{C_r(i)}U_{i,r}^{\rm in}(k)=\sum_i V_i(k)$. The coefficient derivative $d_C$ keeps its old root. Define
\begin{equation}\label{e:hit}
\begin{aligned}
C_{j,k}&=[D_j,\mu_{V(k)}]+\mu_{d_C V_j(k)},\\
[G_{\#,j}(k)]&=\pi_0\left(C_{j,k}+\tfrac12[C_{j,k},\mu_U]\right)Z .
\end{aligned}
\end{equation}
For $k=\bar b$, projection onto the axes gives $\pi_\circ\ee^{-U}[D_j,\mu_{\ee^U}]Z$, since the third commutator vanishes. A central representative at $j$ is
\begin{align}
g_{j,r}(k)=p_r\chi_{C_r(j)}\pi_0\bigg(
d_C U_{j,r}^{\rm in}(k)
+\sum_{|i-j|_\infty\le r/8}
\big(D_j U_{i,r}^{\rm in}(k)+\{S_*,U_{i,r}^{\rm in}(k)\}_j\big)
\bigg) .\label{e:hitcentral}
\end{align}
The bracket uses only derivatives at $j$. In the sum, $C_{r/8}(i)\subset C_{r/4}(j)$. Expand both terms to be compared on a common square containing both protection regions and all their buffers by \eqref{e:enlarge}, retaining each original exclusion. If no old activity hits that square, every $G_l$ in it remains. A value $S_l>2R$ or a derivative of a protection forces the product to vanish. Otherwise both protections are one, and the derivatives give exactly the displayed terms, apart from the new omissions in \eqref{e:new-om}. This also covers hits on a protection outside the inner sum.

An old intersection costs $P u$ by \eqref{e:smooth-end}. The new omissions cost $P\ee^{-cR^2}$, and the double commutator costs $P\|\bar b\|_\infty$. There are $O(Q^2)$ possible $i$ for each $j$. Using the same support comparison on short lifts, we obtain a representative
\[
\mathbf G_\#(k)=\iota_c g(k)+g_{\rm rem}(k),\quad
\|g\|\le P\|k\|_\infty,\qquad
\|g_{\rm rem}\|_{\mathbb V}\le P u\|k\|_\infty.
\]
The estimates include the explicit scale derivative. A unit variation of the background may remove the $u$ in the last estimate, since it can select the only intersecting activity.

\begin{proposition}\label{p:hit}
There is a choice of rooted representatives $W,N$ at the actual data such that
\begin{equation}\label{e:rootward}
\begin{aligned}
(1-\mathbf T_2) W&=-\mathbf G_\#(\bar b)+N,\qquad
\sum_j[W_j]=\pi_0 D Z,\\
[N_j]&=n_j Z,\qquad \sum_j n_j=0,\qquad
\|W\|+\|N\|&\le P|o|,\qquad
\|XW\|+\|XN\|\le P E_X .
\end{aligned}
\end{equation}
Here $X$ is a parameter direction of \eqref{e:EX}. The norm bounds include the required final field derivatives with a fixed decrease of the exponential weights.
\end{proposition}
\begin{proof}
Use \eqref{e:auxeq} with $\mathbf T_2,\mathbf G_\#,\mathcal O_\#$, with each multiplier and flux marked at its original root. The second row still uses the plane extraction $\bar A_*$ at the recorded root. The estimate for the noncentral diagonal in Proposition~\ref{p:quotient} applies since the root weights sum to one. On the central columns the shift is zero for $I=\{1,2\}$. Thus the blocks of \eqref{e:elim} have the same bounds. In the notation of \eqref{e:bound-square} the first correction to the plane operator is $O_*(u)$, and
\begin{align*}
(1,0)G_\#^{-1}i_2 a&=\iota_c I_c a+O_*(u)\|a\|,\\
\|C_\# G_\#^{-1}i_2\|_{H_2\to H_2}&\le P u .
\end{align*}
For the second line use \eqref{e:forget} on the leading column and \eqref{e:Pih} on the smooth flux. Hence \eqref{e:bounded-inv} and the periodic difference inverse in Proposition~\ref{p:aux} give a solution operator $\mathcal Y^\#_{u,x}$ on independent inputs $e=(w',k)$. It returns $W,c,J_u c,c_r$. One has
\[
\|\mathcal Y^\#_{u,x}\|+\|\partial_s\mathcal Y^\#_{u,x}\|
+\|D_x\mathcal Y^\#_{u,x}\|\le P .
\]
The true derivatives use the inverse formula, differentiating the radius weights before summing. For final derivatives take $W=\mathbf T_2 W-\mathbf I c+\boldsymbol{\mathcal V}J_uc-\mathbf G_\#(k)$ once, with \eqref{e:nonlin}, \eqref{e:lifterr} and \eqref{e:hitcentral}.

Now take $e=e(y)$ of \eqref{e:Scal}. Subtract the direct variation $W^{\rm tr}$ of Lemma~\ref{l:marks} after summing the roots. By \eqref{e:forget} and \eqref{e:hit}, $E_\# W-W^{\rm tr}$ satisfies \eqref{e:WY}. The last two estimates in the proof of Proposition~\ref{p:true-W} imply
\[
c_r=0,\qquad E_\# W-W^{\rm tr}\in\mathcal N .
\]
Set $N=-\mathbf I c+\boldsymbol{\mathcal V}J_uc$ with the roots retained. Its density at each site is multiplication and the sum of these multipliers is $-\mathcal U(c_r)=0$ by \eqref{e:Vl}. Apply \eqref{e:sizeexact} and \eqref{e:EX} to the solution operator to obtain \eqref{e:rootward}. For all mixed variations we use this $W$, including its original labels.
\end{proof}

\subsection{The two rows at a specified cell}
Use the parameter axes and the finite orders of \eqref{e:orders}. In a cell $I$ of degree $h$, a coefficient in total degree $r$ has degree $g=r-h$, a term with $l$ dual legs has net parameter count $q'=g+l$, and the retained weights are $\nu=v-h\le0$. The lifted multiplication $I_h$ uses \eqref{e:realI} with the spline of $I$ at the specified cell. Let $\mathbf I_h$ be its representative, obtained by collecting the intersecting terms in \eqref{e:mult-law}. For the reading $A_{j,h}$, keep the cell at zero. At that cell integrate the local ratio $[F]/Z$ on the test region by \eqref{e:linear-row} with $b=L^j$, the full shifted mean in \eqref{e:jets} and the outer $W_I(\mathcal D)^{-1}$. Take the limit over the testing tori. This reading retains each jet before taking total derivatives modulo sums. Define
\begin{equation}\label{e:cellG}
\begin{aligned}
A_h&=\sum_j\alpha_j A_{j,h},\qquad M_h|_v=L^{h-v}\mathsf H_{s_0}^M,\qquad
S_h=\sum_j\alpha_j\sum_{m=0}^{j-1}M_h^m,\\
\mathbb G_h&=\begin{pmatrix}1-\mathbf T_h&\mathbf I_h\\ A_h&-S_h\end{pmatrix},
\qquad \bar M_h=\sum_j\alpha_j M_h^j=1+(M_h-1)S_h .
\end{aligned}
\end{equation}
The second row has only one set of low coefficients on $M$, common to all periods.

For an exactly equivariant reading, average the test over the finite square group acting on the cell indices by \eqref{e:cellcentre} and on the tensor indices by its lifts. Use the same group element on all components of a difference. If $U_O,V_O$ are the actions on activities and low coefficients, this means replacing a reading $A$ by $|G|^{-1}\sum_O V_O^{-1} A U_O$. It still vanishes on the kernel of the density map. The estimate for $S^j-IA$ is preserved by averaging that difference since $U_OS=SU_O,\ U_OI=IV_O$, with $S$ the corresponding transfer. The same holds for $AS-MA$ and $AI-M^j$. Equivalently one can average the full two approximate inverse products, whose terms in the reading are linear. For the frozen rows, the shift of the test origin by an integer $a$ multiplies both the jet substitution and the spline moment by $\ee^{a\cdot\mathcal D}$. These cancel in the reading with the outer inverse. The window losses are those of \eqref{e:short}.

We give the version of Lemma~\ref{l:weakshort} needed here. Write $A_{j,h}^0$ for the short test with the window cutoff removed, $V_i$ for a direction at a fixed cell and $V_{i,\mathrm{sh}}$ for its short part. Use the test also on ratios, with $L_S,L_*$ restricted to the parameter axes. For $i$ at zero or an incident site,
\begin{equation}\label{e:weakcell}
\begin{aligned}
\|A_{j,h}\rho_{V_i}\|_{C_u^l}
+\|A_{j,h} L_S \rho_{V_i}\|_{C_u^l}&\le P\|V\|,\\
\|A_{j,h}\rho_{V_i}-A_{j,h}^0 V_{i,\mathrm{sh}}\|_{C_u^l}
+\|A_{j,h}(L_S\rho_{V_i}-L_* V_{i,\mathrm{sh}})\|_{C_u^l}
&\le P u\|V\|.
\end{aligned}
\end{equation}
In fact, omit $D_0^\nu$ when testing \eqref{e:shortH}. In each term the first support contains $i$ by \eqref{e:cellcentre}. If a bracket adds a support it meets the union already counted. With $H$ the total cover number, the sum for a chosen first support in \eqref{e:thetaav} thus costs at most
\[
C Q^k\sum_{H\ge1}(1+H)^k\ee^{-cH}
\sum_{m\ge0}(1+m)^k\theta^m\le P
\]
after absorbing the site and derivative counts into the exponential bound. In particular there is no sum over translates of the first cell. Transfer a weak ordinary derivative to the test and, in a bracket, also to the smooth multiplier. The inverse spline uses only a fixed number of the mean derivatives in \eqref{e:gaussshift}. This proves the first bound. In the second, \eqref{e:shortH} contributes $O_*(u)$ on the actual background, and removing the cutoff costs $P\exp(-cR^2/(1+\log b))$. The proof by unique lifting in Lemma~\ref{l:weakshort} gives the same periodic error, also for the differences of neighbouring cells. The estimates persist under a scale or unit modulus variation at fixed input, since the differentiated background is still $O_*(u)$.

\begin{proposition}\label{p:cellG}
In the family norm of \eqref{e:family} with the recorded sites, one can choose the two extra weights of Proposition~\ref{p:quotient} so that
\begin{equation}\label{e:cell-inv}
\begin{aligned}
R_{j,h}&=\mathbf T_h^j-\mathbf I_h A_{j,h},&
\|R_{j,h}\|&\le\theta_u=o(1),\qquad
\max_{i\le j}\|\mathbf T_h^i\|\le P,\\
\|\mathbb G_h^{-1}\|+\|\partial_s\mathbb G_h^{-1}\|
+\|D_x\mathbb G_h^{-1}\|&\le P,&
\mathbb G_h^{-1}\binom0z&=\binom{\mathbf I_h z}{(M_h-1)z}
+O_{1,*}(u)\|z\| .
\end{aligned}
\end{equation}
The inverse estimates may also be used in the original norms. Both step counts use the same representatives.
\end{proposition}
\begin{proof}
By \eqref{e:weakcell} and its proof the test converges and vanishes on the subspace $\mathcal N_h$ of families with zero density at every specified point on every period. In \eqref{e:avoid-linear} the first term at a central input has no background activity. Every other term has an extra $P u$ by \eqref{e:thetaav}, or a tail from the window. Using \eqref{e:gaussshift} and \eqref{e:Gsplit} at the given cell gives
\begin{align*}
\|A_{j,h}\|_{\to C_u^l}+\|S_h-1\|_{\to C_u^l}&\le P,\\
\|A_{j,h}|_c-A_{j,c}\|_{\to C_u^l}
+\|\mathbf I_h-\iota_c I_c\|&\le P u .
\end{align*}
Here $A_{j,c}$ has the same outer spline as the marked input. In particular the term linear in the inverse translation of its center in \eqref{e:horizref} is present on every missing direction. By \eqref{e:long}, \eqref{e:short} and \eqref{e:root-mask}, the proof of \eqref{e:Rfamily} now gives the following matrix of bounds before the noncentral weight is applied,
\[
\begin{pmatrix}
C Q^m(R^{-2A_0^{\rm ord}-22}+L^{-j/2})+Pu &P\\
P u &(5/12)^j+P u
\end{pmatrix}.
\]

Indeed the upper left subtraction is the entire $I_c A_{j,c}$ in this case. An ordinary noncentral return still requires a cover of size at least $c L$ and the sum of its output root weights is at most one. Apply first $\delta^{q'}$ and then $R^{p'}$ as in the proof of Proposition~\ref{p:quotient}. The periodic difference block is $O(P\ee^{-\xi(L-1)P_0/Q})$ by \eqref{e:new-period-step}. This proves the first line of \eqref{e:cell-inv}. In particular the inverse of $1-\mathbf T_h$ on $\mathcal N_h$ equals
\[
\sum_{m<j,\ m\ge0}\mathbf T_h^m(1-R_{j,h})^{-1},
\]
since this subspace is invariant and $R_{j,h}=\mathbf T_h^j$ there.

On the plane eliminate the noncentral row by \eqref{e:elim}, keeping the true noncentral reading. Apply Proposition~\ref{p:augment} with the two occurrences of $S_h$ and the powers in the transfer averaged with the same $\alpha_j$. Restoring the change in the central reading and in the lift costs $Pu$ in norm, absorbed by the Neumann series. The periodic equation with fixed low coefficients is solved by the difference block above. The inverse derivative formula and the bounds on the differentiated integrals give the second line, whose last estimate also follows by inserting the displayed column and using
\[
\|\mathbf T_h\mathbf I_h-\mathbf I_h M_h\|+
\|A_h\mathbf I_h-1-S_h(M_h-1)\|\le P u .
\]
\end{proof}

\subsection{The second derivative of the logarithmic density}
With the original recorded supports let $w_\alpha,f_\alpha$ be the normalized entries of $W,F$ on the open set of \eqref{e:small-set}. For $R_k=(1+\mathsf A_k)^{-1}$ as in \eqref{e:avoid-linear}, differentiation with a fixed external order gives
\begin{equation}\label{e:av2}
\begin{aligned}
\partial_F R_k&=-R_k\mathsf A_f R_k,\\
g_2(W,F)&=-\sum_\alpha w_\alpha
(R_k\mathsf A_fR_k\mathbf1)(S_\alpha),\\
g_{20}(W,F)&=-\sum_{\substack{S_\alpha\cap S_\beta\ne\varnothing\\
I_\alpha=I_\beta=\varnothing}}W_\alpha F_\beta .
\end{aligned}
\end{equation}
The third line is the term with no intervening activities and no omissions. It includes the diagonal even if the displayed functions depend on disjoint subsets of the recorded supports. For $i,j$ steps in the two geometric series around $\mathsf A_f$, the absolute sum after fixing the first label is bounded by
\[
C\ee^{\eta|S_\alpha|/Q^2}\theta^{i+j}Q^2\|F\|/\eta ,
\qquad \theta\le Pu<\tfrac14
\]
by \eqref{e:thetaav} with one designated factor. Each further support intersects the preceding union. If $F$ is fixed at a point, the first support lies within $C Q H$ of it at total cover number $H$. The same is true for an observation at a specified point of a sum. Thus the first label can be summed over $C(1+H)^2$ balls, paid for by the remaining exponential in $H$. Since $(1-\theta)^{-2}-1\le4\theta$, in the local norm of \eqref{e:avoid},
\begin{align}
|g_2(W,F)|_{0,\gamma}&\le P\|W\|\|F\|,\nonumber\\
|g_2(W,F)-g_{20}(W,F)|_{0,\gamma}
&\le P(u+\ee^{-cR^2})\|W\|\|F\| .\label{e:av2bound}
\end{align}
The omission term uses the spare omission weight of the two normalized entries. For weak derivatives treat the product in \eqref{e:av2} as one bounded coefficient and use \eqref{e:gaussshift} on the test. A bracket with the smooth background uses the intersecting first derivatives as in \eqref{e:weakshort}. For the derivative along $X$, vary both resolvents in \eqref{e:av2}. The first bound after differentiation becomes
\[
P\left(\|XW\|\|F\|+\|W\|\|XF\|+
(|Xs|+\|Xx\|)\|W\|\|F\|\right).
\]
Using \eqref{e:rootward} this is at most $P'(E_X\|F\|+|o|\|XF\|)$. If a multiplier representative depends on $K$, its derivative must be included separately by \eqref{e:two-enlarge}.

\subsection{Two insertions}
Let $T$ act on activities and $\cR$ on densities, with $[TA]=\cR[A]$. We suppress the masks on the different roots. In the product of two variations, first assign each input its own output root. Intersecting enlarged supports must then be grouped. For $q$ steps this gives
\begin{equation}\label{e:two-T}
\begin{aligned}
\cR^q m(A,F)&=m(T^q A,T^q F)+[C_q(A,F)],\\
C_q(A,F)&=\sum_{i=0}^{q-1}T^{q-1-i}C_1(T^i A,T^i F).
\end{aligned}
\end{equation}
In the first line the two roots are in separate components or in a common component. Sorting the latter by the first step at which they meet proves the second line. A conflict of the original supports remains a conflict after enlargement. Thus separation factors exactly, even when the masks differ.

Assume $[A]=0$ after summation on every period. Write
\[
A_+=T^q A-\mathbf N z,\qquad
F_+=T^q F-\mathbf I y,\qquad
[\mathbf N z]=0,\qquad [\mathbf I y]=a_y Z .
\]
The last two identities hold for nearby backgrounds at fixed $z,y$, and $[A_+]=0$ at the given background. Apply \eqref{e:mult-law} first to the entire $T^q F$, then to $A_+$. We obtain
\begin{equation}\label{e:two-correct}
\cR^q m(A,F)=m(A_+,F_+)
+[C_q(A,F)-\partial_{T^q F}(\mathbf N z)-\partial_{A_+}(\mathbf I y)] .
\end{equation}
With letters attached, the common contribution is
\[
[\partial_{\mathbf I y}(\mathbf N z)]
=-m(\mathbf N z,\mathbf I y)
=[\partial_{\mathbf N z}(\mathbf I y)] .
\]
It occurs once in \eqref{e:two-correct}. Removing the letters introduces $(-1)^{|A||F|}$ in the first derivative. For the step counts of \eqref{e:cell-inv}, $\|C_q(A,F)\|\le P\|A\|\|F\|$ by \eqref{e:two-T}, the power bounds and \eqref{e:tree-output} with two specified inputs. We will recover both double and triple insertions by the same argument, without requiring the first direction to contract.

\subsection{A single auxiliary square}
For the recovery step only, take a square torus $\Lambda_*$ with periodic spin structure and trivial frame. Use an admissible side length $D_*$ with
\[
D_*\ge P_0,\qquad D_*>10 J_{\rm win},\qquad
(1+|s|)^2=o(D_*/Q),\qquad D_*\le C R^a ,
\]
where $P_0$ is the minimum period and $J_{\rm win}$ the radius of the test window. The bounds on these two parameters allow a fixed $a$. Let $q$ be one of the two integral step counts in the test. Denote its single-root test by $A_q$, the corresponding lift by $\mathbf I$, and put
\[
B_* X=\operatorname{Test}_{q,\Lambda_*}(X_{\Lambda_*}/Z_{\Lambda_*}),
\qquad R_*=T^q-\mathbf I B_*[\cdot] .
\]
The denominator is fixed. Use the protected test region with the same shifts, ordinary integral and odd contractions as for $A_q$. The lift still takes values in the entire family. In its norm the single-root comparison gives
\begin{equation}\label{e:point-block}
\begin{aligned}
\|A_q-B_*[\cdot]\|&\le p(s)\ee^{-cD_*/Q},\\
\|R_*\|&\le\|T^q-\mathbf I A_q\|
+\|\mathbf I\|p(s)\ee^{-cD_*/Q}\le\tfrac12,\qquad
\max_{0\le i\le q}\|T^i\|\le p(s).
\end{aligned}
\end{equation}
Indeed the periodic difference costs $\ee^{-\xi D_*/Q}$ before testing. If the cover number of groups meeting the window is smaller than $c_0 D_*/Q$, for sufficiently small $c_0$ their connected lifts are unique and all exclusions agree. For the other groups use the exponential margin of the cover estimate. The argument also applies to a marked cell, translating the window with its root.

For $1\le j\le3$, let $v_{i,\alpha}$ denote the normalized activity of the $i$th insertion $V_i$. Write $F_{\rm av}(S)$ for the ratio of the sum of configurations avoiding $S$ to the full sum. On the test region of $\Lambda_*$, with the prescribed order of the letters,
\begin{equation}\label{e:square-multi}
\begin{aligned}
\frac{\cZ_*^{(j)}(V_1,\ldots,V_j)}{Z}
&=\sum_{\alpha_1,\ldots,\alpha_j}^{\rm disj}
v_{1,\alpha_1}\cdots v_{j,\alpha_j}\,
F_{\rm av}\big(\textstyle\bigcup_i S_{\alpha_i}\big),\\
|F_{\rm av}\big(\textstyle\bigcup_i S_{\alpha_i}\big)|
&\le 2\exp\big(C\eta\textstyle\sum_i N_Q(S_{\alpha_i})\big),\\
\|B_*\cZ_*^{(j)}(V_1,\ldots,V_j)\|
&\le p(s)D_*^{2j+c_l}\prod_i\|V_i\|
\le p'(s)\prod_i\|V_i\| .
\end{aligned}
\end{equation}
The first equality follows by choosing the $j$ specified occurrences. The second line is the avoidance estimate with $\eta$ small enough to use the cover margin. In the third each root costs at most $D_*^2$ positions. Moving the derivatives to the test costs at most $c_l$ further powers of $D_*$ for the fixed order $l$. This estimate is used on one square only.

\subsection{Three insertions and a summed null relation}
The point variation requires only the third identity in \eqref{e:three-zero} after summation over the unspecified root. This detail allows us to keep the term coming from the two different representatives of the scale derivative.

Use tagged even directions in a fixed order. The letters $B,F,H$ in this paragraph include the marked point. The symbols $A,C,K$ carry sums. Suppose
\begin{gather}
[A]=0,\qquad [B]+m(A,F)=0,\qquad [C]+m(A,K)=0,
\label{e:three-zero}\\
\mathscr W=m(A,H)+m(B,K)+m(C,F)+n(A,K,F),\notag\\
X=[Z_0]+\mathscr W,\qquad (1-\cR)X=[S].\label{e:three-X}
\end{gather}
On the region where the scalar part of $Z$ is invertible write $\rho_A=[A]/Z$ and $g_j=(\log\cZ_*)^{(j)}$. The three relations and the ordinary derivative of the exponential yield
\[
\begin{aligned}
&\rho_A=0,\qquad \rho_B=-g_2(A,F),\qquad \rho_C=-g_2(A,K),\\
&\frac{n(A,K,F)}Z=g_3(A,K,F)+g_2(A,K)\rho_F+g_2(A,F)\rho_K,\\
&\frac{\mathscr W}Z=g_2(A,H)+g_2(B,K)+g_2(C,F)+g_3(A,K,F).
\end{aligned}
\]
In particular the factors $\rho_F,\rho_K$ have disappeared before summing the connected terms.

For the transport of \eqref{e:three-X} use the five partitions of $\{A,K,F\}$. Write $C(X,Y)$ and $C(X,Y,Z')$ for the common component of all the indicated roots in a single step. Define
\[
\begin{aligned}
A'&=TA,& K'&=TK,& F'&=TF,\\
B'&=TB+C(A,F),&
C'&=TC+C(A,K),&
H'&=TH+C(K,F).
\end{aligned}
\]
Each identity in \eqref{e:three-zero} for the primed variables is $\cR$ applied to the original one. The three partitions of type $2+1$ enter $B',C',H'$ exactly once. Thus
\[
\begin{aligned}
\cR\mathscr W&=\mathscr W'+[L_0],\\
L_0&=C(A,H)+C(B,K)+C(C,F)+C(A,K,F).
\end{aligned}
\]
Starting from the primed variables, subtract a separate multiplier $P$ in each row of the following table. Each right side uses the values at the start of its row.
\begin{equation}\label{e:extract}
\begin{array}{c|lll|l}
&\multicolumn{3}{c|}{\text{update}}&
\mathscr W_{\rm old}-\mathscr W_{\rm new}\\ \hline
F&F-P&B-P_A&H-P_K&-[P_C+P_{AK}]\\
K&K-P&C-P_A&H-P_F&-[P_B+P_{AF}]\\
H&H-P&&&-[P_A]
\end{array}
\end{equation}
For example, $F-P$ and $B-P_A$ preserve the second relation since $[P_A]+m(A,P)=a[A]=0$. The change in $\mathscr W$ is
\[
\begin{aligned}
&m(A,P_K)+m(P_A,K)+m(C,P)+n(A,K,P)\\
&\hspace{12mm}=a([C]+m(A,K))-[P_C+P_{AK}]=-[P_C+P_{AK}].
\end{aligned}
\]
In the second row the corresponding multiplier is applied to $[B]+m(A,F)$ with the updated $B,F$, and in the last row to $[A]$. Each result is zero. Adding the three bracket contents with their displayed signs to $L_0$ gives $\cR\mathscr W=\mathscr W_++[L]$. All these identities hold without taking a logarithm.

There is no small factor on the summed direction $A$. For $E=F,K,H$ extract only the part of $TE$ without missing sites. Keep its full occupied support, root and mask, and collect it as a multiplier $P^E$. In particular $P^H$ uses $TH$ alone. Choose four pairs of support exponents in \eqref{e:family}, increasing by $\eta>0$ in both the plane and the difference norm, keeping the latter exponents smaller. Call the norms $\|\cdot\|_i$, $0\le i\le3$. By the strict inequalities in \eqref{e:weights-act}, the primed terms and $L_0$ are bounded in norm $3$ from inputs in norm $0$, by \eqref{e:tree-output}. In the three rows use $i=3,2,1$, respectively. For $0<\alpha<1$ the estimates are
\begin{equation}\label{e:subtract}
\begin{aligned}
\norm{TE-P^E}_{i-1}&\le p(s)u^\alpha\norm E_0,\\
\norm{(P^E)_{X_1\ldots X_j}}_{i-1}&\le p(s)\norm E_0\prod_{\ell=1}^j\norm{X_\ell}_i,
\qquad 0\le j\le2 .
\end{aligned}
\end{equation}
Indeed, a missing output contributes at most $p(s)\ee^{-cR^2}\|E\|$. The part with no intersecting neighbour is exactly the original unmarked multiplier. Put $m_0=1+N_Q(S)$, where $N_Q$ counts covering balls of radius $Q$ for the occupied support $S$. If $\eta>0$ is the exponent margin and $\delta_u\le p(s)u$ is the background norm in the stronger space, the sum for nonempty families of neighbours is bounded by
\[
\ee^{-\eta m_0}\sum_{i\ge1}\frac{(C Q^k m_0\delta_u)^i}{i!}
\le C Q^k m_0\delta_u\ee^{-(\eta-CQ^k\delta_u)m_0}
\le C_\eta Q^k\delta_u .
\]
The factorial counts orderings of a disjoint set. If the testing ball hits a specified neighbour first, sum from it to the original support. With $m_\ell=1+N_Q(S_{X_\ell})$ for particular labels, both directions of summation are covered by
\[
\sup_{m_0,\ldots,m_j\ge1}
(1+\textstyle\sum_{\ell=0}^j m_\ell)^4
\exp\!\left(-\eta\sum_{\ell=0}^j m_\ell+CQ^k\delta_u m_0\right)\le C_\eta .
\]
Indeed each of at most two contacts costs one choice of a ball at either end. When the first hit is at an ordinary neighbour, mark it and retain its small norm. For the periodic difference, telescope matched lifts one input at a time. The fine difference, the background difference and all unmatched lifts, respectively, cost after weighting at most
\[
p(s)\left(\ee^{-\xi(L-1)n_\Lambda/Q}
+\ee^{-(\eta'-\xi)n_\Lambda/Q}+\ee^{-(c-\xi)n_\Lambda/Q}\right)
=o(u^\alpha).
\]
Here $\eta'>\xi$ is the rate in \eqref{e:smooth-end} and $c>\xi$ follows from the unused part of the support margin as in \eqref{e:new-period-step}. Differences of already updated $X_\ell$ are estimated in norm $i$ without a small factor. They enter only the second line of \eqref{e:subtract}. This proves the two estimates. The next transfer takes inputs in norm $0$ again.

Write $a,b,c,f,k,h$ for the respective norms of $A,B,C,F,K,H$ and put $r=akf$, $v=ah+bk+cf$, $w=r+v$. With $M=p(s)$ large enough, \eqref{e:extract} and \eqref{e:subtract} imply
\[
\begin{array}{lll}
a_+\le Ma,& k_+\le Mu^\alpha k,& f_+\le Mu^\alpha f,\\
b_+\le M(b+af),& c_+\le M(c+ak),&
h_+\le M(u^\alpha h+kf),\\
\multicolumn{3}{l}{\norm L\le Mw,\qquad |B_*\mathscr W|\le Mw .}
\end{array}
\]
The estimate for $B_*$ uses only \eqref{e:square-multi}. Take $M\ge1$, $M^3u^\alpha\le1/4$ and put $\widetilde w=v+12M^2r$. Multiplying the preceding bounds gives
\[
\begin{aligned}
r_+&\le M^3u^{2\alpha}r\le r/4,\\
v_+&\le M^2\big(u^\alpha v+(1+2u^\alpha)r\big)\le v/4+3M^2 r,\\
\widetilde w_+&\le v/4+6M^2r\le \widetilde w/2 .
\end{aligned}
\]

We now recover $X$ on all periods. We use the one-step subtractions on each period and test on the single square torus. Put
\begin{equation}\label{e:direct-recovery}
S_q=\sum_{i=0}^{q-1}T^iS,\qquad
V=(1-R_*)^{-1}(S_q+\mathbf I B_* X),\qquad
Y=X-[V] .
\end{equation}
The series converges by \eqref{e:point-block}. The equations for $V,X$ give
\[
\begin{aligned}
V-T^qV&=S_q+\mathbf I B_*Y,& X-\cR^q X&=[S_q],\\
Y&=\cR^q Y-[\mathbf I B_* Y].
\end{aligned}
\]
Iterate the last equality. With $b_0=Z_0-V$ we obtain by induction
\[
\begin{aligned}
Y&=[b_j]+\mathscr W_{jq},\\
b_{j+1}&=R_* b_j+
\sum_{i=0}^{q-1}T^{q-1-i}L_{jq+i}-\mathbf I B_*\mathscr W_{jq},\\
\|b_{j+1}\|&\le\tfrac12\|b_j\|+p(s)\sum_{i<q}w_{jq+i}.
\end{aligned}
\]
Indeed the sum of $L$'s is the single insertion in $\cR^q\mathscr W_{jq}-\mathscr W_{(j+1)q}$. Since $q\ge1$,
\[
\sum_{i=0}^{q-1}w_{jq+i}\le 2^{1-j}\widetilde w_0,\qquad
2^j\|b_j\|\le\|b_0\|+4j p(s)\widetilde w_0 .
\]
Thus $b_j\to0$. On each fixed period the first three variations are continuous on tests, with a constant that may depend on the period. As $w_{jq}\to0$, we get $Y=0$ on that period. This also holds at zeros of the ordinary density, since no division was used in the iteration. Hence $(1-T^q)V=S_q$. For $E=(1-T)V-S$ we have
\[
[E]=0,\qquad\sum_{i=0}^{q-1}T^i E=0
\quad\Longrightarrow\quad T^q E=E=R_*E
\quad\Longrightarrow\quad E=0 .
\]
Consequently, writing $V=N_1$ for a triple insertion, we have
\begin{equation}\label{e:triple-end}
[N_1]=X,\qquad (1-T)N_1=S,\qquad
\|N_1\|\le p(s)\big(\|Z_0\|+\|S\|+w_0\big).
\end{equation}
The bound follows directly from \eqref{e:direct-recovery} and \eqref{e:square-multi}. For two insertions set $B=C=K=F=0$ and take $H$ to be the marked second insertion. Allowing an absolutely summable family gives in particular
\begin{equation}\label{e:single}
\begin{gathered}
X=[Z_0]+\sum_\nu m(A_\nu,H_\nu),\quad [A_\nu]_\Sigma=0,\quad
\sum_\nu\|A_\nu\|\,\|H_\nu\|<\infty,\quad (1-\cR)X=[S]\\
\Longrightarrow\
[V]=X,\qquad (1-T)V=S .
\end{gathered}
\end{equation}
For the difference of two solutions $V-V'=T^q(V-V')=R_*(V-V')$. This proves uniqueness and independence of the auxiliary square and step count. No contraction of $A_\nu$ as a separate activity is required.

\section{The defect of the actual differential}\label{s:square}
We reserve $D$ for the operator on the retained coefficients. Write $\partial_{\!B}$ for the odd divergence on densities, including the charge variables, in the quotient by the translation relations. On this quotient $\partial_{\!B}^2=0$. Use $\delta$ for the oriented difference on the cells. Write $\mathbf T_h,\cR_h$ for the two operators $T,\cR$ of Section~\ref{s:recovery} for a root on an $h$-cell. The masks intertwine $\delta$ by \eqref{e:masks}.

\subsection{The equation before compression}
For an operator $P$ on densities, denote a chosen representative by $\Phi(P)$ as in \eqref{e:leftlaw}. All unspecified roots in the following identities are summed. Write $U$ for the even normalizing multiplier, $W$ for the designated Ward insertion, and $N$ for its flux term. The identities used here are
\begin{equation}\label{e:ward-act}
\begin{aligned}
Q_U&=[\partial_{\!B},\ee^{-U}]\ee^U
=-[\partial_{\!B},\mu_U]-\tfrac12[[\partial_{\!B},\mu_U],\mu_U],\\
L_K&=\Phi(Q_U)+N,\qquad [L_K]=Q_U Z,\qquad [N]_\Sigma=0,\\
W&=\mathbf T_2 W+L_K,\qquad [W]=\partial_{\!B}Z .
\end{aligned}
\end{equation}
The minus sign of the second commutator follows by expanding $\partial_{\!B}-\ee^{-U}\partial_{\!B}\ee^U$. Commutators are graded. The last line is \eqref{e:rootward} restricted to the axes, since \eqref{e:hit} gives $\Phi(Q_U)=-\pi_\circ\mathbf G_\#(\bar b)$. In the second line the multiplier and the flux coefficients are fixed during an activity variation. In particular $\partial_F L_K$ includes $\partial_F N$.

Indeed write $V_j(c)$ for the $j$-th summand of $\mathcal U(c)$ and $V^{\rm fl}_j$ for the flux in \eqref{e:Vl}. At fixed $c$ the representative $N_j$ is a multiplier representative in the sense of \eqref{e:mult-law}. Its value, including the site of the flux, is
\[
\begin{aligned}
n_j&=-V_j(c)+V^{\rm fl}_j(J_uc),&
\sum_j n_j&=-\mathcal U(c-\mathrm d_uJ_uc)=-\mathcal U(c_r)=0,\\
m(F,N_j)+[\partial_F N_j]&=(-1)^{|F|}n_j[F],&
\sum_j[\partial_F N_j]&=-\sum_jm(F,N_j).
\end{aligned}
\]
The second line follows by differentiating $[N_j]=n_j Z$ before summing. In particular $m(N,F)+(-1)^{|F|}[\partial_F N]$ vanishes after summation, with no such conclusion for its individual summands.

Put $\mathcal B(H)=\partial_{\!B}[H]-m(W,H)$ and $(\mathcal B_{\rm tot}H)_h=\delta[H_{h-1}]+(-1)^h\mathcal B(H_h)$. For operators set $(\mathfrak d P)_h=\delta P_{h-1}+(-1)^h[\partial_{\!B},P_h]$. We have
\begin{equation}\label{e:ward-product}
\mathfrak d^2=0,\qquad
\mathcal B(\Phi(P))=[\partial_{\!B},P]Z+[\partial_W\Phi(P)] .
\end{equation}
Indeed the cross terms with $\delta$ have opposite signs. For the second identity take $A=W$ in \eqref{e:leftlaw}. It is important that the representative of $W$ inside $m$ remains the original one.

Write $\mathbb G=\bigoplus_I\mathbb G_{|I|}$ at the indicated degrees. At weight $\nu=v-h$ put
\begin{equation}\label{e:S-point}
\begin{aligned}
\mu_\nu(k)&=L^{-\nu}\ee^{-s_0|k|^2/2},&
m_\nu(k)&=\sum_j\alpha_j\mu_\nu(k)^j,\\
j_\nu&=\beta/m_\nu+1-\beta,&
\omega_\nu&=\beta+(1-\beta)m_\nu,\\
\mathscr S_r&=Q_u\big(\operatorname{diag}(j_\nu^{-r},j_\nu^{1-r})\big).
\end{aligned}
\end{equation}
The point test retains the factor $\sum_j\alpha_jL^{-j\nu}$ divided out in \eqref{e:heatcut}. Choose $K$ there to cover the finitely many new weights. On the ball $|k|\le 2K$ the upper bounds on $m_\nu,m_\nu^{-1}$ are $P$, by the same minimum estimate. Moreover $j_\nu\ge\min(1,1/m_\nu)$. Thus $j_\nu^{\pm1}-1$ are compactly supported with seminorms bounded by $P$. On $|k|\ge K$ use $\mu_\nu^j\le\ee^{-js_0|k|^2/4}$, so $\omega_\nu$ has uniform Schwartz seminorms. By \eqref{e:comp} the quantization of the reciprocal diagonal is an inverse up to $O_{1,*}(u)$ on both sides. Use the exact inverse in each change of basis.

In the original coordinates $(x',y)=\mathscr S z$, solve
\begin{equation}\label{e:g-sol}
\begin{aligned}
\mathbb G\binom{F}{c}
&=\begin{pmatrix}1-\mathbf T&\mathbf I\\ A&-S\end{pmatrix}
\binom F c=\binom{-\fC(Iy)}{x'},\\
\mathbf I c&=\Phi(\mu_{Ic}),\qquad
\fC(Iy)=\Phi(\mathfrak d\mu_{Iy}),\qquad
S_F=\mathbf I c+\fC(Iy).
\end{aligned}
\end{equation}
Here $A$ is the test at the marked point and $S$ is the sum of powers in the second row. Both are block diagonal in $h$. Write $F(z)$ and $c(z)$ for the two outputs. The estimate on the last integration and the bound on $\mathbb G^{-1}$ give
\begin{equation}\label{e:last}
\|F\|_{+,l+2}+|c|\le p(s)|z|,\qquad
\|W\|_{+,l+2}+\|U\|_{l+2}+\|N\|_{+,l+2}\le p(s)d_o,\qquad d_o=|o|.
\end{equation}
Use \eqref{e:rootward} and \eqref{e:cell-inv} for these bounds. In fact, after bounding $F$ in the undifferentiated norm, use $F=\mathbf T F-S_F$ once. All derivatives of $\mathbf T F$ fall on the last kernel. For the commutator of $\partial_{\!B}$ with a multiplication, at most two derivatives fall on the multiplier. The remaining single derivative, if present, meets the support of the multiplier. This accounts for the two additional derivatives in \eqref{e:last}. No derivative of the latest continuous input is taken.

\begin{lemma}\label{l:actual-square}
Let $F'(z)$ denote the insertion obtained below by one application of $\mathcal B_{\rm tot}$, and define
\begin{equation}\label{e:actual-D}
D z=\mathscr S^{-1}\binom{A F'(z)}{c(z)},\qquad
\bar D z=\mathscr S^{-1}\binom{A\mathfrak l\rho_{F(z)}}{c(z)} .
\end{equation}
In the second column of formulas we use $A$ also for the corresponding test of a ratio. On the open sets used in that test write
\[
\begin{aligned}
f&=\rho_W,\qquad
\ell=\partial_{\!B}+\{\log Z,\cdot\},\qquad
(\mathfrak l q)_h=\delta q_{h-1}+(-1)^h\ell q_h,\\
(\Gamma F)_h&=(-1)^h g_2(W,F_h).
\end{aligned}
\]
For each adjacent pair of arrows in use, and a variation $X$ of the actual parameters, we have
\begin{equation}\label{e:actual-square}
\begin{aligned}
\rho_{F'(z)}&=\mathfrak l\rho_F-\Gamma F,\\
\|D^2\|+\|\bar D^2\|+\|D-\bar D\|&\le p(s)d_o,\qquad
\|X(D-\bar D)\|\le p(s)E_X ,
\end{aligned}
\end{equation}
where $E_X=|X e|+d_o(|Xs|+\|Xx\|)$, $e$ the uncompressed error and $x$ the parameter of the actual background.
\end{lemma}
\begin{proof}
Let $g_h$ be the parity of $F_h$. Apply \eqref{e:leftlaw} with $P=Q_U$. All parts of $\cR_h$ before normalization commute with $\partial_{\!B}$, so
\[
\begin{aligned}
\partial_{\!B}\cR_h[F_h]-\cR_h\partial_{\!B}[F_h]
&=Q_U[\mathbf T_hF_h]\\
&=m(L_K,\mathbf T_hF_h)+(-1)^{g_h}[\partial_{\mathbf T_hF_h}L_K].
\end{aligned}
\]
Adding the two-root formula \eqref{e:two-T} and subtracting $m(W,\mathbf T_hF_h)$ cancels the two terms containing $m$, by \eqref{e:ward-act}. Applying \eqref{e:ward-product} to the source gives
\begin{equation}\label{e:first-E}
\begin{aligned}
J_h(F_h)&=C_1(W,F_h)+(-1)^{g_h}\partial_{\mathbf T_hF_h}L_K,\\
\mathcal B(\mathbf T_hF_h)-\cR_h\mathcal B(F_h)&=[J_h(F_h)],\\
(\mathcal B_{\rm tot} S_F)_h&=[\fC(Ic)_h]+(-1)^h[\partial_W(S_F)_h],\\
(1-\cR)\mathcal B_{\rm tot} F&=[-\fC(Ic)+E(F)],\\
E(F)_h&=(-1)^h(J_h(F_h)-\partial_W(S_F)_h).
\end{aligned}
\end{equation}
In particular $E(F)_1=-J_1(F_1)+\partial_W(S_F)_1$. In $\partial_W$ the two coefficients $c,y$ are held fixed. The other derivative acts on the entire $L_K$, including the representative of the flux. Each term contains one of $W,N,U$ and one input bounded by $p(s)|z|$, so $\|E\|\le p(s)d_o|z|$. For \eqref{e:single} put
\[
V=\Phi(\partial_{\!B}),\quad A_0=V-E_\# W,\quad
[A_0]=\partial_{\!B}Z-\sum_j[W_j]=0 .
\]
Here $E_\#$ only sums labels, keeping the original supports. Equation \eqref{e:leftlaw} gives
\[
(\mathcal B_{\rm tot} F)_h
=\delta[F_{h-1}]+(-1)^{h+g_h}[\partial_{F_h}V]
+(-1)^h m(A_0,F_h).
\]
The first term has a single representative by \eqref{e:enlarge}. Formula \eqref{e:single} now gives, in the activity space,
\begin{equation}\label{e:raise}
[F']=\mathcal B_{\rm tot} F,\qquad
(1-\mathbf T)F'=-\fC(Ic)+E(F),\qquad \|F'\|\le p(s)|z|.
\end{equation}
The densities to which a field derivative is applied in \eqref{e:ward-act} and \eqref{e:g-sol} vanish near the boundary. The identities therefore extend by zero as in Section~\ref{s:recovery}.

Dividing on the test region, use $m(W,F_h)/Z=g_2(W,F_h)+f\rho_{F_h}$ to obtain the first line of \eqref{e:actual-square}. For $(\widetilde F,\widetilde c)=(F(Dz),c(Dz))$, the middle change of basis cancels and
\[
\binom{\widetilde F-F'}{\widetilde c}
=\mathbb G^{-1}\binom{-E(F)}0,\qquad
\|\widetilde F-F'\|+|\widetilde c|\le p(s)d_o|z| .
\]
On ratios, $Z^{-1}\partial_{\!B} Z=\ell+\mu_f$ as an operator. Its square is zero and $\ell f=f^2=0$, so $\ell^2 q=\{f,q\}$ by the second-order product rule. Hence
\[
\rho_{F'(Dz)}
=\{f,\rho_F\}-\mathfrak l\Gamma F
+\mathfrak l\rho_{\widetilde F-F'}-\Gamma\widetilde F .
\]
The bracket uses a common site, so its absolute sum is bounded by the product of the two first derivative bounds in \eqref{e:last} times the covering multiplicity. In the next two terms move the divergence onto the test, including its factor $Z$. The final term has one $W$ and $\|\widetilde F\|\le p(s)|z|$. These four bounds prove the estimate on $D^2$. The exact difference
\[
(D-\bar D)z=-\mathscr S^{-1}\binom{A\Gamma F}0 .
\]
Its derivative acts either on $W$, at cost $p(s)E_X$, or on a remaining factor, at cost $p(s)(|Xs|+\|Xx\|)$ with $W$ still present. Expansion of $\bar D^2$ proves the remaining assertion.
\end{proof}

\subsection{Principal symbol on continuous point inputs}
On the unintegrated jet table the horizontal differential $\mathrm d_u$ is total differentiation, with $u\nabla$ on a coefficient and one jet derivative on the fields. Let $s_u$ be the covariant version of the free differential of Section~\ref{s:comm}. Write
\[
\mathfrak s_u=\mathrm d_u+(-1)^h s_u,\qquad
s_\nu(k)=\mathfrak s_u\big|_{u\nabla\mapsto\ii k,\ {\rm flat},\ v-h=\nu}.
\]
At a point omit the horizontal operation. Both summands preserve $v-h$. The horizontal ones commute with the vertical operators before the sign, so $s_\nu(k)^2=0$ in the flat calculation.

\begin{proposition}\label{p:dsymbol}
The two operators in \eqref{e:actual-D} satisfy
\begin{equation}\label{e:dactual}
\|D-Q_u(d)\|+\|\bar D-Q_u(d)\|\le P u^{4/5},\qquad
d=\bigoplus_\nu d_\nu\ \text{of }\eqref{e:dnu}.
\end{equation}
The bound includes one scale or unit modulus variation at fixed input. At every fixed $u$, both operators equal $(x',y)\mapsto(0,-x')$ modulo compact operators.
\end{proposition}
\begin{proof}
First choose the representatives in \eqref{e:g-sol}. For one edge $I'=I\cup\{\mu\}$, suppress its orientation sign, put $B_y$ equal to the unprotected integrand in \eqref{e:realI}, and use the same interpolation and noise at both ends. By \eqref{e:horizd} and \eqref{e:divW},
\[
\begin{aligned}
\int\big(\vartheta_I(z-e_\mu)-\vartheta_I(z)\big)B_y(z)\,\dd z
&=-\int(\partial_\mu\vartheta_{I'})(z)B_y(z)\,\dd z\\
&=\int\vartheta_{I'}(z) B_{D_\mu^{(u)}y}(z)\,\dd z .
\end{aligned}
\]
The equality holds wherever the three inner expressions are defined. The total derivative includes the curvature terms of Section~\ref{s:horizontal}. Keep the representative $\mathbf I_{h+1}\mathrm d_u y$ on its own support. Collect only the difference between the protected left and right sides on the union of the three supports. It vanishes unless some $S_i>2R$ there. Then $G_i=0$, so a contributing collection requires an omission there. The spare omission weight in \eqref{e:Gsplit} bounds this representative by $P\ee^{-cR^2}\|y\|_{C_u^1}$. This choice agrees with the commutator on densities for every nearby background. Differentiate the whole choice, with the collection terms of \eqref{e:enlarge}, when varying the background.

For the vertical commutator first take the inner multiplier and its cross term with $S_*$, then multiply by $p_r\chi_C$ as in Lemma~\ref{l:central-source}. The only other terms have an old intersection, a new omission or a protection derivative at a vanishing $G_i$. The first two cost $P u\|y\|_\infty$, and the last is zero in the absence of an omission. On the inner square use \eqref{e:lifterr} for the multiplier with up to two field derivatives. Lemma~\ref{l:heatcomm} identifies its frozen differential. A change in the coefficient connection or the point of evaluation is bounded by \eqref{e:IBP} in the same chart. This proves
\begin{equation}\label{e:cellvert}
\|\fC(Iy)-\mathbf I\mathfrak s_u y\|
\le P u\,\|y\|_{C_u^1}.
\end{equation}
This bound is used before any independent background variation. For a continuous $y$ the horizontal representative just chosen has a separate meaning in each of its two terms. Use \eqref{e:weakdiv} in the first and subtract that same integrated expression from the protected difference in the second. Thus the only kernels in the two terms, apart from the collections, are those of $B_y$ and $\partial_\mu B_y$.

For $K_u y=\fC(Iy)$ or $K_u y=Q_u(m_\nu s_\nu)y$, fix an interior chart cutoff $\tilde\chi$. We claim that, with $X=1,\partial_s$ or a unit modulus derivative,
\[
\|(X K_u)(\tilde\chi\partial^\alpha g)\|\le P u^{-4}\|g\|_\infty
\qquad(|\alpha|=4).
\]
Indeed let $E_i$ be the $i$-th coordinate vector near the support of $\tilde\chi$, extended smoothly by a cutoff. Put the chart cutoff and the density in the multiplier $a$. In the first kernel write $z$ for the displacement noise in \eqref{e:landing}. For a smooth component $g$,
\[
\begin{aligned}
u\int (E_i g)(Z)a\,\dd z
&=\int D_z(g\circ Z)B_z E_i(Z)a\,\dd z
=\int g(Z)\mathcal L_i a\,\dd z,\\
\mathcal L_i a&=-\operatorname{div}_z\big(B_z E_i(Z)a\big).
\end{aligned}
\]
Apply this four times. The four new divergences act only on the landing integral of the marked multiplier. Its field and position derivatives have already been moved to the same kernel by \eqref{e:IBP} and \eqref{e:weakdiv}. Each resulting multiplier is bounded by a polynomial times the Gaussian as in Lemma~\ref{l:landing}. A scale derivative of $u^{-4}$ costs a factor four, and a variation of $g(Z)$ is transferred once more using \eqref{e:IBP}, since $XZ/u=O_*(1)(1+|z|)^k$ for a derivative $X$. The collections are summed by the same bounds as in \eqref{e:cellvert}. In \eqref{e:quant} use $Z=\exp_p(uv)$ and $B_v=(\dd\exp_p|_{uv})^{-1}$ on the radial cutoff. Here $m_\nu s_\nu$ has no constant part at infinity, so the same four integrations use only Schwartz kernels.
For each part $v$ of a partition of $y$, take $\tilde\chi=1$ near its support. Use an even smooth compactly supported kernel $\rho$ of integral one. With $m=\dim_\R M=2n$ and $\rho_a(z)=a^{-m}\rho(z/a)$, put $\phi=(4\rho-\rho_2)/3$. Its moments of orders one to three vanish. Set $\epsilon=u^{6/5}$ and $y_l=\sum\tilde\chi(\phi_\epsilon*v)$. For smooth $v$ Taylor's formula gives
\[
\phi_\epsilon*v-v=
\sum_{|\alpha|=4}\frac{4\epsilon^4}{\alpha!}\!
\int \phi(z)z^\alpha\int_0^1 (1-r)^3
\partial^\alpha v(\cdot-r\epsilon z)\,\dd r\,\dd z .
\]
Apply $K_u\tilde\chi$ before taking norms, then use uniform approximation at fixed $u$ for continuous inputs. This gives the two estimates,
\begin{equation}\label{e:cellmoll}
\|y_l\|_{C_u^1}\le C u^{-1/5}\|y\|_\infty,\qquad
\|K_u(y-y_l)\|\le P(\epsilon/u)^4\|y\|_\infty=P u^{4/5}\|y\|_\infty .
\end{equation}
Write $S=\bigoplus S_h$, $M=\bigoplus M_h$, $\bar M=1+(M-1)S$, $Y=\mathfrak s_u y_l$. In the original coordinates set $v=x'-SY$, $F^0=\mathbf I v$ and $c^0=(M-1)v-Y=(M-1)x'-\bar M Y$. Direct substitution gives
\[
\mathbb G\binom{F^0}{c^0}-\binom{-\fC(Iy)}{x'}
=\binom{(\mathbf I M-\mathbf T\mathbf I)v+\fC(Iy)-\mathbf I Y}
{(A\mathbf I-\bar M)v}.
\]
By \eqref{e:cell-inv}, \eqref{e:cellvert} and \eqref{e:cellmoll}, the norm of this pair is at most $P(u\|v\|+u^{4/5}\|y\|_\infty)$, with $\|v\|\le P u^{-1/5}\|(x',y)\|$. Applying the inverse gives
\begin{equation}\label{e:Fcell}
\|F-F^0\|+\|c-c^0\|_\infty\le P u^{4/5}\|(x',y)\|.
\end{equation}

We need an estimate with no derivative on $v$. On the test region put $a^I=Ia$. Then $\rho_{\mathbf I a}=a^I$ and, for a homogeneous component,
\[
\begin{aligned}
Z^{-1}[\partial_{\!B},\mu_{a^I}]Z
&=\ell a^I+f a^I-(-1)^{|a^I|}a^I f=\ell a^I,\\
A\mathfrak l\rho_{\mathbf I a}&= A\fC(Ia).
\end{aligned}
\]
In the first line $f=\rho_W$ is odd. For the second use also the ordinary difference in the horizontal row. Freeze at the output $p$. Replacing $\log Z$ by $S_*$ costs $Pu\|a\|_\infty$ by \eqref{e:avoid} and \eqref{e:weakcell}. Replace its field derivatives by the frozen rows as in Proposition~\ref{p:center-test} and the lifted multiplier by $I^0 a_p$ using \eqref{e:lifterr} through two field derivatives. On removing the window cutoff the total further cost is at most
\[
P\big(u+\ee^{-c|s|^3}+\ee^{-c R^2/(1+\log b)}\big)\|a\|_\infty .
\]
Now \eqref{e:horizd} and Lemma~\ref{l:heatcomm} apply to the frozen multiplier. For a block $I\to I'$ of weight $\nu$, denote its flat differential on $a_p(v)$ by $s_\nu(\partial_v)$, replacing $\ii k$ by $\partial_v$. The third composition of \eqref{e:threefree} and \eqref{e:short-three} gives, up to the preceding error,
\begin{align*}
(A_{j,|I'|}\fC(Ia))(p)
&=L^{-j\nu}\big(\mathsf H_{j s_0}s_\nu(\partial_v)a_p\big)(0)\\
&=L^{-j\nu}\int\big(s_\nu(-\partial_v)g_{j s_0}\big)(v)a_p(v)\,\dd v
= Q_u(\mu_\nu^j s_\nu)a(p).
\end{align*}
The output power is $L^{j(|I'|-v_{\rm out})}=L^{-j\nu}$, also when both indices increase by one. The middle kernel has integral norm at most $C(1+(j s_0)^{-1/2})$ before the power. Thus the equality extends to continuous $a$. For a scale derivative use \eqref{e:IBP} and differentiate the last integral at fixed landing point. No derivative of $a$ occurs. Summation gives
\begin{equation}\label{e:cellread}
A\mathfrak l\rho_{\mathbf I a}
= Q_u(m_\nu s_\nu)a+O_{1,*}(u)\|a\|_\infty .
\end{equation}
First compose the left kernel with $S$, including the identity step in $S$. By \eqref{e:comp}, writing $\sigma_S=\sum_j\alpha_j\sum_{i<j}\mu_\nu^i$,
\begin{align*}
Q_u(m_\nu s_\nu)S Y
&= Q_u(m_\nu\sigma_S s_\nu^2)y_l+
O_*(u)\|y_l\|_{C_u^1}
=O_*(u^{4/5})\|y\|_\infty,\\
\bar M Y
&=Q_u(m_\nu s_\nu)y_l+O_*(u)\|y_l\|_{C_u^1}
=Q_u(m_\nu s_\nu)y+O_*(u^{4/5})\|y\|_\infty.
\end{align*}
For powers of $M$ use the product formula at most $j=O(1+\log R)$ times. The fixed one-step bounds to this power and the resulting sum are at most $P$. Use the weak estimate \eqref{e:weakcell} on $F-F^0$. The two diagonal symbols before changing bases are $m_\nu s_\nu,-m_\nu s_\nu$, and the lower left one is $\mu_\nu-1$. Left multiplication by $\operatorname{diag}(j_\nu^{r+1},j_\nu^r)$ and right multiplication by $\operatorname{diag}(j_\nu^{-r},j_\nu^{1-r})$ therefore give \eqref{e:dnu}. The error of the basis change is $O_*(u)$ by \eqref{e:comp}. By \eqref{e:actual-square} and \eqref{e:obscost}, the difference of the two operators costs $P u^4$.

For a scale derivative at a fixed scale center hold the smoothing length in \eqref{e:cellmoll} fixed. The differentiated remainder has the same estimate there by \eqref{e:IBP} with one additional derivative. For \eqref{e:Fcell} use
\[
\partial\binom{F-F^0}{c-c^0}
=\mathbb G^{-1}
\left(\partial d_{\rm sub}-(\partial\mathbb G)
\binom{F-F^0}{c-c^0}\right),
\qquad
d_{\rm sub}=\mathbb G\binom{F-F^0}{c-c^0}.
\]
Each term of the explicit defect has the same differentiated bound by \eqref{e:short}, \eqref{e:gaussshift} and \eqref{e:rootward}. Both the background and its scale or unit modulus variation have norm $O_*(u)$. In particular $\|Y\|+\|\partial Y\|+\|v\|+\|\partial v\|\le P u^{-1/5}$ at unit input. Before the change of basis the terms in the two rows are thus bounded, after differentiation, by
\[
P\big(u\,u^{-1/5}+(\epsilon/u)^4+u^{4/5}\big)\le P' u^{4/5}.
\]
The three contributions are the change of kernels, the discarded part of the input, and the error in \eqref{e:Fcell}. Each basis factor and its derivative cost at most $P$ by \eqref{e:Jb}. The difference of the two operators after variation costs $P E_{\partial}=O_*(u^4)$ by \eqref{e:actual-square} and \eqref{e:EX}. On an annulus of radius $r_*$ this yields the differentiated composition bound $P(u^{4/5}r_*^{-2}+u r_*^{-3})$ by \eqref{e:annular} and the two-scale kernel estimate in Proposition~\ref{p:small-circle}.

Finally the first output is smoothed by the test and $c+x'=A F-(S-1)c$ is smoothed in the second output. At fixed $u$ the compact embedding of $C^1$ into $C^0$ and compactness of $\mathscr S_r-1$ prove the last assertion.
\end{proof}

\subsection{The three different remainder orders}
\begin{lemma}\label{l:ctaylor}
For $D,\bar D$, the lowering operator $B$ of Section~\ref{s:compress} and $DB+BD$ or $\bar D B+B\bar D$, the estimate \eqref{e:tay3} holds for $l=1,2,3$ in each of the charts verified below. It includes one scale or unit modulus variation.
\end{lemma}
\begin{proof}
First normalize $|z|_{N,a}\le1$ for a sufficiently large fixed $a$ with $1\le N\le C/u$. In Lemma~\ref{l:polG} fix the specified root at zero and use the appropriate cell mask in both the transfer and the lift. The count $q'$ can be negative. Increase $m'$ by the largest possible negative shift before imposing the upper bound $m'+q'$. In the transfer of a single input, each increase in $q'$ still adds at most one physical field. The new mask has bounded total mass for a fixed output, the displacement of its center is bounded, and \eqref{e:root-mask} does not change the support bound $D Q/L+C Q$. With the extraction of \eqref{e:cellG} we obtain
\begin{align*}
\|\mathbb G_{h,\infty}E_p-E_pG_h^p\|&\le P u,\\
\|Y\|_{\rm pol}&\le C Q^{2m}\|\mathbb G_{h,\infty}^{-1}\|\,
\|\mathbb G_{h,\infty}E_pY\|\\
&\le P'\big(\|G_h^p Y\|_{\rm pol}+u\|Y\|_{\rm pol}\big).
\end{align*}
The comparison uses \eqref{e:pol-inter} on the isolated input and \eqref{e:thetaav} on every additional intersection in the point ratio. Use the recorded root as $o$ in \eqref{e:RE}, with $m$ the enlarged degree bound. Absorption gives the inverse estimate for the square matrix $G_h^p$.

Use \eqref{e:recur-shape} for \eqref{e:g-sol} with this inverse. In the horizontal difference each of the two translations has a bounded coefficient. A commutator in the vertical operation uses at most two derivatives in \eqref{e:lifterr}. In the first output use the weak derivative on the common test and the geometric series \eqref{e:thetaav}. Thus all three operations use the moment estimates of \eqref{e:subre}. The calculation initially gives $\bar D$. Equations \eqref{e:EX} and \eqref{e:actual-square} bound $D-\bar D$ by $O_{1,*}(u^4)$ for these variations. By \eqref{e:commonb} and \eqref{e:budget4} the background correction through second order enters only in the coefficient
\[
D_2=D_2|_{x_3}+[D_x\bar D]_0(C^*b_{\rm tar},\,\cdot\,).
\]
The added term is multiplication, with $C^1$ norm at most $P$. No derivative is taken on the error in \eqref{e:commonb}.

When choosing $T_j$ in \eqref{e:tay3} we may use the frozen coefficients modulo $\simeq$ from the comparison of \eqref{e:newcolumn}. Indeed a discarded coefficient of order $j<l\le3$, with up to $j$ derivatives on the input, costs at most
\[
P u^{M}(uN)^j\le C P (uN)^l
\qquad (1\le N\le C/u,\quad M\ge3).
\]
The same holds for one variation. Thus the identities for the chosen coefficients below are exact. The estimates of the difference with the original operators include this error throughout.

For a change of basis in \eqref{e:S-point} solve the coefficients in increasing order starting with the inverse of the diagonal at zero, then apply the actual bounded inverse to the defect. For $B^-$ expand $(1+4E_j)^{-1/2}$ through the second power of $E_j$. The remaining terms and one variation are $O_*(u^3)$, since $\|E_j\|+\|\partial E_j\|\le P u$. All retained products are quantizations with the moments of \eqref{e:quant}. For $B^0$ use \eqref{e:tailB} and $u d_0^*$ on its smoothed input. For a product $T T'$ expand $T$ to order $l-1-i$ on each retained $u^i T_i' z$, and use boundedness of $T$ on the last error of $T'$. The coefficients occurring before the new background term are smooth with all required derivatives bounded by $P$. In the product of order two, the added term is used only at order zero by the other factor, with a first-order error bounded by $P u\|\cdot\|_{C^1}$. This latter estimate follows directly by taking the first moment of \eqref{e:quant}, or by the $l=1$ argument below for a single operator. Thus the coefficients have order at most $j$ with the asserted $C^{3-j}$ bounds, and the remainder on $z$ is at most $P(uN)^l$.

To pass to $f\in C^l$, use the dyadic decomposition of Section~\ref{s:band}, here with the auxiliary connection Laplacian $\Delta_c=\nabla^*\nabla$. On every band $N>1$,
\[
|f_N|_{N,a}\le C_a N^{-l}\|f\|_{C^l}.
\]
For even $l$ move $\Delta_c^{l/2}$ onto $f$. For odd $l$ move $\Delta_c^{(l-1)/2}$ onto $f$ and write the remaining factor on the band as $N^{-2}\varphi(\sqrt{\Delta_c}/N)\nabla^*\nabla$, where $\varphi(r)=\psi(r)/r^{l+1}$, accounting for $N^{-(l-1)}$ already extracted. Move $\nabla^*$ to the kernel. The derivative of the kernel costs $C N$ in the scaled output norm. Summation now gives
\begin{align*}
\left\|\left(T-\sum_{j<l}u^j T_j\right) f\right\|_\infty
&\le P\|f\|_{C^l}
\left(\sum_{N\le1/u}(uN)^l N^{-l}
+\sum_{N>1/u}N^{-l}\left(1+\sum_{j<l}(uN)^j\right)\right)\\
&\le P'\big(1+|\log u|\big)u^l\|f\|_{C^l} .
\end{align*}
Here only the first sum uses the expansion on normalized bands. For $j<l$ all the series for the differentiated terms converge uniformly. At a fixed scale center use the same split after differentiating with fixed input. This proves \eqref{e:tay3}.
\end{proof}

\subsection{The two phase conventions}\label{s:twocharts}
Put $T=T^{*1,0}M$, $E^r=\Lambda^r(T\oplus T)$. On the positive axes put $b=\tilde b=0$. The two operations on the parameter algebra that we need are as follows.
\begin{enumerate}
\item At a point, discard the horizontal forms, set $\tilde a=za$, and allow $z$ to range over a disc containing zero. Keep total charge zero. A quarter turn acts on the parameter as well as on the table. In the second chart write $a=z'\tilde a$.
\item In the sum over cells, retain horizontal degrees $h=0,1,2$, set $\tilde a=za,\ z^4=1$, and impose quarter-turn invariance and odd reflection on the total forms. The phase transforms by $z\mapsto\ii z$ under a choice of generator and $z\mapsto-1/z$ under reflection.
\end{enumerate}
On a linear insertion of total degree $r$ with $l$ dual legs the reference parameter has power $j=r-h+l$. In the second operation the coefficient ring at this power is $a^j\C[z]/(z^4-1)$. Negative powers apply only to the specified insertion. Indeed a background term increases $j$ by its nonnegative parameter degree. To read through power $J$ from $j\ge-b_*$ one keeps the background through $J+b_*$ before substitution, as in \eqref{e:jetbudget}. The estimate $2(v-h)\ge 3l-j-2h=2l-r-h$ bounds $l$ at $v-h\le0$. This gives finite tables with the budgets \eqref{e:orders}.

\begin{lemma}\label{l:axes}
At $k=0$, the algebraic harmonic spaces in a single critical row, identified by taking the class of a cocycle, are respectively
\begin{equation}\label{e:axi}
E^r,\qquad
E_-^r=\bigoplus_{j\ {\rm odd}}\Lambda^{r-j}T\otimes\Lambda^jT .
\end{equation}
In the second expression the copies are the sum and the difference. At $k\ne0$ real the single row is exact for every retained weight. The induced differential of first order on the critical row is
\begin{equation}\label{e:daxes}
d_z=\sum_i(U^i+zV^i)\wedge\nabla_i,\qquad
d_{\rm sum}=\sum_i(U^i+V^i)\wedge\nabla_i .
\end{equation}
The second point chart uses $z'U^i+V^i$. In these formulas $U^i,V^i$ denote the two copies of a local unitary coframe.
\end{lemma}
\begin{proof}
Each dual leg carries at most one unit of charge. Every remaining unit costs weight at least $1/2$. At $h=0$ we obtain
\[
0\ge2v\ge 3l-j+\max(0,|j|-l)\ge 2l-j+|j|\ge0 .
\]
Thus $l=0,\ j=r\ge0,\ v=0$. Equality requires precisely $r$ undifferentiated positive tangent fermions. The two letters are $a\psi_+$ and $a\psi_-$ in the first chart. This is the entire table, with zero differential at $k=0$. The differential on the exponential at nonzero $k$ is exterior multiplication by $\ii k^{1,0}\cdot(U+zV)$. Contraction in the first copy by a vector $\zeta$ with $\ii k^{1,0}(\zeta)=1$ has anticommutator one with it, including at $z=0$.

In the second convention first cancel the equation pairs as at the opening of
Section~\ref{s:eqpairs}, filtering here by $j+h$. The first page has $l=0$, so $r=j+h$ there, and only filtration increment one remains. Filter the resulting complex by $h$. At $k\ne0$ use $a^{-1}\iota_\zeta$ on the lowest $\psi_+$. The part acting on the higher jets has zero anticommutator with this contraction. This proves exactness before the horizontal differential and hence after it. The prescribed finite symmetry projection is exact by averaging.
At $k=0$, for $m\ge1$ the left pairs and their right counterparts are
\[
P^m x\longmapsto aP^m\psi_+,\quad
P^{m-1}\bar\psi_+\longmapsto aP^m\bar x,\qquad
(P,a,\psi_+)\longleftrightarrow(\widetilde P,\tilde a,\psi_-) .
\]
Both parameters are invertible on this table. The remaining classes, with any independent horizontal letters, lift as products of
\[
U=a\psi_++\xi_L P x,\qquad V=\tilde a\psi_-+\xi_R\widetilde P x .
\]
For example the terms $\xi_L aP\psi_+$ and $-\xi_L aP\psi_+$ cancel and the mixed derivatives vanish by the equations. These lifts exhaust the page, so there are no higher differentials. Neutrality uses up the reference power. Each extra horizontal letter has effective weight $-1$, hence none remains at weight zero. Rotation removes every nonconstant Fourier mode in $z$ and reflection interchanges the two copies. Its negative eigenspace is exactly \eqref{e:axi}. Acting on a coefficient in a parallel frame now gives \eqref{e:daxes}, since the two horizontal terms complete the vertical letters to $U,V$.
\end{proof}

\subsection{The projection common to both charts}\label{s:commonharm}
There is a useful distinction between the adjoint for a positive inner product and the holomorphic family of lowering maps. We give the calculation. Give the two copies of $T$ the same metric, orthogonally. In the sum complex use the induced metric in \eqref{e:axi}. One may prescribe this metric on the algebraic harmonic representatives by a parallel change of inner product.
Write $e_A^i$ for exterior multiplication in copy $A=1,2$, $\iota_{Ai}$ for its adjoint and $d_A=\sum_i e_A^i\nabla_i$ in this calculation. Then
\begin{equation}\label{e:twocolours}
\{d_A,d_B\}=0,\qquad \{d_A,d_B^*\}=\delta_{AB}\Delta,\qquad
[\Delta,\Lambda(g\otimes1_T)]=0\quad(g\in{\rm GL}_2(\C)).
\end{equation}
The first identity follows from $R^{2,0}=0$. At a point choose a unitary frame parallel there and write the curvature on covectors in the convention
\[
[\nabla_{\bar j},\nabla_i]=
\sum_{C,k,l}R_{i\bar j k\bar l}e_C^k\iota_{Cl}.
\]
Using $d_B^*=-\sum_j\iota_{Bj}\nabla_{\bar j}$, the anticommutation relations and the vanishing of both Ricci traces gives
\begin{align*}
\{d_A,d_B^*\}
&=-\delta_{AB}\sum_i\nabla_{\bar i}\nabla_i
+\sum_{i,j}e_A^i\iota_{Bj}[\nabla_{\bar j},\nabla_i]\\
&=\tfrac12\delta_{AB}\nabla^*\nabla
-\sum_{i,j,k,l,C}R_{i\bar j k\bar l}
e_A^i e_C^k\iota_{Bj}\iota_{Cl}.
\end{align*}
The curvature is symmetric in $i,k$ and in $j,l$ separately. Consequently the last summand vanishes after summation if $C=A$ or $C=B$. For $A\ne B$ these exhaust $C$. For $A=B$ the other value of $C$ gives the same term in both diagonal entries, by exchanging the two pairs. After summation the exterior pair is alternating in its copy indices, and so is the contraction pair. The factors under change of basis are $\det g$ and $(\det g)^{-1}$. This proves \eqref{e:twocolours}.
In particular the genuine Hodge Laplacian of $d_z$ is $(1+|z|^2)\Delta$. The change $G_z$ induced by $U\mapsto U+zV,\ V\mapsto V$ gives instead
\begin{equation}\label{e:hollower}
d_z=G_zd_{(1)}G_z^{-1},\quad b_z=G_zd_{(1)}^*G_z^{-1}=d_{(1)}^*,\quad
\{d_z,b_z\}=\Delta,\quad [G_z,\id_{\{0\}}(\Delta)]=0 .
\end{equation}
Here $d_{(1)}$ denotes the operator for the first copy alone. The equality $b_z=d_{(1)}^*$ holds since $\iota_{1i}$ takes the same values on $U^j+zV^j,V^j$ as on $U^j,V^j$, and $G_z$ is parallel. The second chart exchanges the copies. Both changes and their inverses are polynomial on the finite exterior algebra. The common projection $P_+$ therefore commutes with the transition. In the sum convention $d_{\rm sum}$ and its adjoint preserve $E_-^r$ in the appropriate degrees, with Laplacian $2\Delta$ there. In the two rows use $d_+=\operatorname{diag}(d,-d)$ with the indicated $d$, and the same signs for lowering.

\subsection{Verification of the hypotheses of compression}
\begin{proposition}\label{p:actual-comp}
For both phase conventions, on the background of \eqref{e:commonb}, the conclusions \eqref{e:cont-resolvent}, \eqref{e:continuous-lower}, \eqref{e:curved}, \eqref{e:strong-lower} hold for both operators of \eqref{e:actual-D}. The point estimates are uniform on the closed discs of radius two in the two charts.
\end{proposition}
\begin{proof}
At each negative weight the resonance has positive radius. Lemma~\ref{l:axes} gives the required exactness. At weight zero use \eqref{e:hollower} on the point rows and the sum restriction of \eqref{e:twocolours} on the others. These give the principal symbol and the gap needed in Section~\ref{s:compress}. The change in a point chart conjugates the whole frozen symbol at weight zero because its only jet letters are the two lowest fermions and the lower left block is scalar. Equivalently the symbol estimates there can all be made before conjugation.
By \eqref{e:exactp}, \eqref{e:lower0}, Proposition~\ref{p:dsymbol} and the composition estimate \eqref{e:comp},
\[
\|\Lie-Q_u(a)\|\le P\big(u^{4/5}+u\big)\le 2P u^{3/4}.
\]
For a variation use the differentiated products on the same annuli as in Proposition~\ref{p:small-circle}. This gives \eqref{e:c0high} in the required form. Lemma~\ref{l:ctaylor} gives \eqref{e:tay3}.

It remains to verify the first coefficient on the actual background. At the center of a radial parallel frame prescribe the value and first derivative of the input separately. For a harmonic input with derivative zero, let $\sigma$ act by $(\nu,\zeta_N)\mapsto(-\nu,-\zeta_N)$ on all additional fields, even and odd, and their duals, leaving the physical fields fixed. Choose the parallel inner products invariant under this involution. The zeroth order equation of \eqref{e:g-sol} commutes with $\sigma$. At first order the geometric terms in the equation anticommute with $\sigma$. Indeed the only changes of the embedding are $-A_n X,\mathrm{II}(X,X)/2$ as computed after
\eqref{e:coneH} from \eqref{e:tubular}, the moving-frame entries are off diagonal, and the linear volume change is a trace of the shape operator linear in the normal coordinate. The first background correction has the same sign by the construction of \eqref{e:mid}. The radial heat multiplier and the scalar change \eqref{e:S-point} have no linear geometric term. Thus with $G^p$ the frozen matrix, $v_j$ the successive solutions and $r_j$ the successive right sides,
\[
\sigma v_0=v_0,\qquad
\sigma v_1=(G^p)^{-1}\sigma(r_1-G_1 v_0)=-v_1 .
\]
The output test has the same parity rule. Both algebraic harmonic slots are even under $\sigma$, so the projected multiplication term is zero.
For the derivative part freeze the geometry and take an affine coefficient. Equations \eqref{e:threefree} and the free commutator of Lemma~\ref{l:heatcomm} give the flat calculation of \eqref{e:Fcell} exactly through degree one, by applying the heat averages to the constant and linear terms. At the critical weight
\[
m_0(0)=j_0(0)=1,\quad
\dd m_0(0)=\dd j_0(0)=\dd\lambda_0(0)=0,\qquad
\pi D_1 i=\begin{pmatrix}d&0\\0&-d\end{pmatrix}.
\]
The last identity uses \eqref{e:daxes} and the cancellation of the upper right entry by $s_\nu(k)^2=0$. Also $D_\circ i=\pi D_\circ=0$. On the complement, $A$ is the algebraic Laplacian at zero, hence parallel and invertible. Since $b^2=0$, $A$ intertwines $b$ and $b A^{-1}b=0$. Equations \eqref{e:lower0} and \eqref{e:tailB} give $B_1=i d_+^*\pi,\ B_2=0$ on the critical weight in the reference frame. In the first point chart this reads $B_1=i\operatorname{diag}(b_z,-b_z)\pi$ by \eqref{e:hollower}. Taking the positive-metric adjoint of $d_z$ here would introduce $\bar z$. This proves all blocks in \eqref{e:lowblocks} and completes the verification.
\end{proof}

\section{A velocity on the same family of densities}\label{s:vel}
Let $X$ be a tangent vector in the variables $s,\mu$, with $s=\log u$ and $\mu$ the harmonic parameter in the scale equation. Put $b_X=|Xs|+\|Xx\|$. The ordinary fields are held fixed before differentiating a density. In rescaled coordinates this convention contributes the generator $\Gamma_o$ of the change of ordinary units. Denote the finite set of sites by $\Lambda$ in this section.

For the derivatives in Sections~\ref{s:vel}--\ref{s:propagation} we express the ordinary volume in units of $u$. Write $Z_\Lambda^{\rm L}$ for the density in the Lebesgue convention of \eqref{e:density}, $d_\Lambda=d_{\rm a}|\Lambda|$, and $\tau=Xs$. With the same convention on every insertion put
\begin{equation}\label{e:velscalar}
\begin{aligned}
Z_\Lambda&=u^{-d_\Lambda} Z_\Lambda^{\rm L},\qquad
c_\Lambda=u^{d_\Lambda-d_{L\Lambda}}c_{u,\Lambda},\\
c_\Lambda^{-1}\ee^{-U}R_h Z_{L\Lambda}
&=u^{-d_\Lambda} c_{u,\Lambda}^{-1}\ee^{-U}R_h Z_{L\Lambda}^{\rm L}
=Z_\Lambda,\\
|\Lambda|^{-1} X\log c_\Lambda
&=|\Lambda|^{-1} X\log c_{u,\Lambda}-(L^2-1)d_{\rm a}\tau .
\end{aligned}
\end{equation}
The second line uses \eqref{e:period-exact} in the axis quotient and through the retained parameter degrees. It makes no assertion on an uncompleted two-translation coefficient. The explicit power $u^{d_{L\Lambda}-d_\Lambda}$ in \eqref{e:blockscalar} thus drops out of $c_\Lambda$. Its effect is already present in the derivative of $u^{-d_\Lambda}$ on each lattice. The change preserves every relative insertion.

\subsection{Variation of the kernel}
Write the unnormalized transfer as $R_h=E A\mathcal R$, where $A=\varphi^*$, $C=[\partial_{\!B},\mu_{H_+}]$ and $E=\ee^{-C}$. In the ordinary average let $y=d_u(Bz+u\nu)$, $A_u\nu=\zeta$. The input $z$ and the independent coordinates $\zeta$ are fixed. With $\tau=Xs$,
\[
X y=(X d_u)(Bz+u\nu)+d_u u(\tau\nu-A_u^{-1}(X A_u)\nu).
\]
At the point $u_0$ of differentiation, put $F=y/u_0$, $w=XF$. On test forms $\alpha$, insertion of $w$ in the first argument gives
\[
X(F^*\alpha)=\dd_z\iota_w\alpha+\iota_w\dd\alpha,\qquad
\dd_z w=(X d_u)B\,\dd z/u_0 .
\]
The identity holds on functions and on the coordinate one-forms, hence on their products. By \eqref{e:rate-noise}, the variation of the probability at $i$ adds $\tau d_u(u/u_0)(A_u^{-1})_{ji}J_u(\zeta_i)$ to the vector density at $j$. This term is independent of $z$ and $\dd_z F$ is independent of $\zeta$. No further Jacobian occurs in the independent variables. For odd noise of covariance $C_u$, set $M=(X C_u) C_u^{-1}$ and vary only the first variable by $M\zeta_f$. In each ordered minor
\[
X\det (C_u)_{I,J}=\sum_{i\in I,k} M_{ik}
\det(C_u)_{I(i\to k),J}.
\]
This follows by multilinearity in the rows without division by the minor. Write $J_{\rm av}$ for the transpose of the resulting insertions with the signs of \eqref{e:orderedall}. For $\varphi(y,\psi)=(f(y),M_f(y)\psi)$, the velocity $k=(\dd\varphi)^{-1}X\varphi$ satisfies
\[
k_b=(\dd f)^{-1}X f,\qquad k_f=M_f^{-1}(X M_f-\partial_{k_b} M_f)\psi .
\]
By Lemma~\ref{l:chain}, $XA=-[\partial_{\!B},\mu_k] A$. In the finite exponential use the ordered derivative of each power and $\int_0^1(1-r)^a r^b\dd r=a!b!/(a+b+1)!$. This gives
\begin{equation}\label{e:kernel-speed}
\begin{aligned}
J_X&=EA J_{\rm av}-E\mu_{(\dd\varphi)^{-1}X\varphi} A\mathcal R
-\int_0^1\ee^{-(1-r)C}\mu_{X H_+}\ee^{-rC}A\mathcal R\,\dd r,\\
X R_h&=[\partial_{\!B},J_X] .
\end{aligned}
\end{equation}
For a matrix entry connecting sites at distance $l$ the enlargement of support costs at most $\exp(aC(1+l/Q))$. For $Q\ge 2aC/c$ the path bound is
\[
\sum_{l\ge0}(1+l)^k\ee^{-cl+aC(1+l/Q)}
\le\ee^{aC}\sum_{l\ge0}(1+l)^k\ee^{-cl/2}.
\]
Treat the path as one marked group. In the outer part of \eqref{e:Jsmall}, on ordinary sites $\nu=\nu_*-B\xi$, $|(A_u\nu_*)_i|\le P$, and the row sums are bounded. Thus
\[
\epsilon_0/(8u)\le |(A_u B\xi)_i|\le C\max_{k\ {\rm read}}|\xi_k| .
\]
By \eqref{e:rowtails} the union bound costs $P u^{-m}\ee^{-c/u^2}$. If both ends use the same exceptional group with $n\ge1$ exceptional labels, charge their combined cost once,
\[
(1+n)^m\exp(C_m(1+|s|)^2-cR^2 n)\le C'_m\exp(-c R^2 n/2).
\]
For separate groups apply the bound to each. Thus \eqref{e:tree-output} applies with one designated path and the prescribed other inputs in the same component. Use $J_u$ without division by $r_u$. Write $J_X=\sum_i J_i$, keeping all outputs of a varying probability together. With $Z_{\rm f}$ the density on the finer period put
\[
\cK_i=c_\Lambda^{-1}\ee^{-U}J_i,\quad
[G_i]=\cK_i Z_{\rm f},\qquad
[P_i]=c_\Lambda^{-1}\ee^{-U}[\partial_{\!B},J_i]Z_{\rm f}.
\]
Here $c_\Lambda$ is the normalization in the transfer. For odd left letters $\alpha,\beta$,
\[
(\alpha\cK_i)(\beta[W]_{\rm f})=-\alpha\beta\cK_i[W]_{\rm f},
\quad m(G_i,\mathbf T_2W)=-m(\mathbf T_2 W,G_i).
\]
The separated pair has the same first sign. Cancelling that sign and applying \eqref{e:leftlaw} to $Q_U$ gives
\begin{align*}
[P_i]&=\partial_{\!B}[G_i]+\cK_i\partial_{\!B} Z_{\rm f}-Q_U[G_i],\\
\cK_i\partial_{\!B} Z_{\rm f}&=-m(\mathbf T_2 W,G_i)+[C_i^X],\\
Q_U[G_i]&=m(L_K,G_i)-[\partial_{G_i}L_K],\\
[P_i]&=\mathcal B(G_i)+[C_i^X+\partial_{G_i} L_K].
\end{align*}
In particular $[\partial_{G_i}N]_\Sigma=-m(G_i,N)=m(N,G_i)$, although $[N]_\Sigma=0$. Both roots in $C_i^X$ lie in one component. Using $XU=\mathcal U(X\bar b)+(X\mathcal U)(\bar b)$ gives
\begin{equation}\label{e:kernel-source}
\begin{aligned}
\mathbf P_X&=P-\mathbf P(XU),&
S_X&=C^X+\partial_G L_K-\mathbf P(XU),\\
[\mathbf P_X]_i&=\mathcal B(G_i)+[S_X]_i,&
\|C^X\|+\|\partial_G L_K\|&\le p(s)d_o b_X,\quad
\|S_X\|\le p(s)E_X .
\end{aligned}
\end{equation}

\subsection{Differentiation at fixed field}
Take the derivative at fixed physical field. By \eqref{e:period-exact} and the support bound after \eqref{e:truncnoise}, the sum $\pi_{\le1} Z$ extended by zero vanishes throughout a strip along the moving boundary. Its derivative has no surface term. This argument applies to the sum before splitting it into activities. For the latter use \eqref{e:smooth-end} on the last integration. Write $\check K_\alpha$ for the pullback to the moving ball of Section~\ref{s:measure}, and $n_\vee$ for the number of ordinary dual legs in the monomial being differentiated. The change from $y/u$ to $y/u_0$ multiplies each such leg by $u/u_0$ and the ordinary volume at each site by $(u_0/u)^{d_{\rm a}}$. These factors intertwine the divergences. With $I_\alpha$ the set of omissions, use
\begin{equation}\label{e:fixed-der}
\mathfrak x K_\alpha=X\check K_\alpha+\tau n_\vee K_\alpha
-\tau\sum_{i\in I_\alpha}v_s(y_i)\cdot\nabla_{y_i}K_\alpha .
\end{equation}
The chain rule at first gives the sum over $S_\alpha$. But if $i\in S_\alpha\setminus I_\alpha$, disjointness forces the factor $G_i$ in the same collection. Where $v_s\ne0$, $|y_i|\ge M_u/2$ and $G_i$ vanishes on a neighbourhood. This proves \eqref{e:fixed-der} inside every collection, also with other labels present. The cost of each surviving derivative in scaled units satisfies, for any fixed loss $\epsilon>0$ in the omission exponent,
\[
\frac{\|v_s\|_\infty}{u}\ee^{-\epsilon R^2}
\le 4|s|\exp(s^2-s-\epsilon\ee^{2\sqrt{-s}})=o(1).
\]
The sum over positions uses a fixed power of the cover size and $Q$. Thus $\|\mathfrak x K\|\le P b_X$ with the spare weights. The same argument for a marked input $F$ with one more field derivative gives
\[
\|\mathfrak x F\|_l\le P(\|X\check F\|_l+|\tau|\,\|F\|_{l+1}).
\]
For the common exponent $N$ insert the local terms of $X_{\rm fix}N$, including the dual units. Add $a_\Lambda-d_{\rm a}\tau$ at each site, for the scalar $a_\Lambda$ determined below. At sites with $G_i$ use
\[
X_{\rm fix}G_i=-(X_{\rm fix}q_i)G_i+\ee^{-q_i}X_{\rm fix}g_i^0 .
\]
The first term keeps the factor. The second omits $i$ and has $s_i\ge R$, so $q_i\ge c s_i^2$ pays for this omission. The ordinary difference rows of $N$ kill constants and normal terms contain $n(y)/u$, as in \eqref{e:penalty}. Collect the indicated terms by the rule for one mark, writing their sum as $B_X(K)$. By the same estimates on short projections and on the remaining covers in \eqref{e:family},
\begin{equation}\label{e:Hdir}
H^{\rm dir}=\mathfrak x K+B_X(K),\qquad
\|H^{\rm dir}\|_{\mathbb V}\le P\left(b_X+|a_\infty|+
\sup_\Lambda\ee^{\xi n_\Lambda/Q}|a_\Lambda-a_\infty|\right).
\end{equation}
In particular the ordinary volume contribution is made once per site, independently of the number of labels.

\subsection{The constant coefficient of a sum}
Return to the original axes without negative powers. At form degree two and coefficient degree zero write
\[
J=J_{\rm div},\qquad P_0=1-\mathcal D_uJ,\qquad
\mathcal N_0=\{H:[H_\Lambda]_\Sigma=0\ \text{on each period}\}.
\]
Here $J$ is from \eqref{e:Jdiv}. For $E=u+\|x\|$, the analogue of \eqref{e:true-read} is a test $O=\sum_j\alpha_j O_j$ with values in $\ker J$, satisfying
\begin{equation}\label{e:Ozero}
O_j\mathcal N_0=0,\quad \|O_j\|_{\mathbb V\to C_u^l}\le P,\quad
\|O_j\iota_c-P_0 A_{j,c}\|_{\to C_u^l}\le P E .
\end{equation}
Here and below $l$ ranges over the fixed orders needed for the readings. Euler variation alone would lose the field-independent constant in this degree.

First take the ratio of the sum to $Z_\Lambda$ on the open test region of a torus with trivial transport. Take the zero-parameter coefficient, set the external odd variables to zero and use the smooth independent exterior variables from Section~\ref{s:weak-mark}. For the interior use the protected expectation at $b=L^j$, with zero mean jet at the chosen base point and normalization to one. Let $E_{a,b'}(r)$ use the rectangle with $a,b'$ sites on the two sides and upper right corner $r$. Use the same exterior variables in all four terms before averaging. With $m\asymp Q^2$ use
\begin{equation}\label{e:fourwin}
\frac1{|\Lambda|}\,\mathbf E_{\rm ext}
\left[E_\varnothing+\sum_r
(E_{m,m}-E_{m-1,m}-E_{m,m-1}+E_{m-1,m-1})(r)\right].
\end{equation}
Each term is a smooth test on the original open set. Thus a zero distribution gives exactly zero at each period.

For a summand reading a set $S$ of both spans $<m-1$, first use the common unprotected marginals. Translate the summation index in the three smaller rectangles so the removed edges are at the top and right. A nonzero mixed difference must meet $S$ on both removed edges. On a short lift of $S$, write $p(i,l)$ for the marginal with the sites of $S$ in $x_1\le i,\ x_2\le l$ inside and all others outside. The opposite edges never remove such sites when the two edges meet $S$. Hence summing the mixed difference gives
\[
\sum_{i,l}\big[p(i,l)-p(i-1,l)-p(i,l-1)+p(i-1,l-1)\big]
=p(+\infty,+\infty)-p(-\infty,-\infty).
\]
The empty term restores the full expectation. The number of translates meeting $S$ is at most $4m^2|S|$ for the four original rectangles. Lemma~\ref{l:weakshort} bounds the total error of protection by this number times $P\exp[-cR^2/(1+\log b)]$ times the norm of the summand. If a span is too long the cover size is at least $cQ$. Use the same count on the original protected tests, giving a total tail $P\exp(-c'Q)$ after reducing the cover exponent. No estimate uses a sum over subsets of $S$.

For the ratio use \eqref{e:shortH}. The derivatives on unread exterior variables integrate to zero, and odd integration obeys the same Gram bound in each original rectangle. Divide by the area before summing over the starting root. Equations \eqref{e:family} and \eqref{e:new-period} then allow the limit of testing tori. The inverse outer spline is one on the constant jet. Including $\mathsf D_b$, this gives the zero-field component of \eqref{e:Ozero}, with the error $P E$ on central input from the remaining terms in \eqref{e:shortH}.
For a variation use the full transpose in \eqref{e:test-M}. In particular $C^\gamma_{\phi\phi}$ includes $\kappa_\phi W_\partial^{-1}K_\phi^c$, and $C^\gamma_{\phi\zeta}$ contributes even when the distinguished leg is dual.
For terms containing dual, odd or ordinary normal legs use \eqref{e:test-M}, taking the first available species in this list. At degree zero every parameter term has a dual leg. The corresponding first identity in \eqref{e:center-var} follows verbatim with this leg distinguished, since the proof transfers only its ordered derivatives. Restore it with the factor $1/r$ of \eqref{e:horiz-var} and apply $P_0$. This operation does not change the purely ordinary tangential part. The latter has form
\[
f+h_{ij}\sum_\mu X_\mu^i X_\mu^j+
V_i\sum_\mu X_{\mu\mu}^i
\ \equiv\ f+h'_{ij}\sum_\mu X_\mu^i X_\mu^j,\qquad
h'_{ij}=h_{ij}-u\nabla_{(i}V_{j)} ,
\]
where $\equiv$ means modulo total derivatives and the parentheses denote symmetrization with factor $1/2$. Rotation and reflection impose the displayed contractions. The coefficient of the single second derivative in the Euler variation with respect to $X^i$ is
\[
\left[\mathcal E_i^{(u)}
\left(f+h'_{kl}\sum_\mu X_\mu^k X_\mu^l\right)\right]_{X_{\mu\mu}^j}
=-2h'_{ij}.
\]
Indeed derivatives of $h'$ multiply two first-order jets and the variation of $f$ has none. This recovers $P_0$ of the remaining two-jet. The extra scaled derivative in $P_0$ is taken on the same smooth test. This proves \eqref{e:Ozero}.

Let $\boldsymbol{\mathcal V}$ represent the flux \eqref{e:Vl}, $\mathbf N_0=\mathbf I\mathcal D_u-\boldsymbol{\mathcal V}$, and $A_c=\sum_j\alpha_j A_{j,c}$. We shall use
\begin{equation}\label{e:rzero}
\begin{aligned}
R_0&=\sum_j\alpha_j\mathbf T^j
-\mathbf N_0 J A_c\operatorname{pr}_{\infty,c}-\mathbf I O,\\
R_0\mathcal N_0&\subset\mathcal N_0,\qquad
\|R_0\|_{\mathbb V}\le\theta_u=o(1).
\end{aligned}
\end{equation}
The first assertion follows from \eqref{e:mark-push}, \eqref{e:Vl} and \eqref{e:Ozero}. For the bound, the two subtractions on central input add up to
\[
\mathbf I(\mathcal D_u J+P_0) A_c
-\boldsymbol{\mathcal V}J A_c+O_*(E)
=\mathbf I A_c+O_*(E+\ee^{-cR^2})
\]
by \eqref{e:Gsplit}. Thus the central and periodic difference bounds in the proof of \eqref{e:cell-inv} are unchanged up to $O_*(E)$. On noncentral input only the upper right block changes, by at most $P$ before weighting. Increase its weight as in Proposition~\ref{p:quotient}, with the same power in the lower left $O_*(E)$ bound. This proves \eqref{e:rzero}.

\subsection{A representative at each cell}
For the factor $c_\Lambda$ of \eqref{e:velscalar} put $\vartheta_\Lambda=|\Lambda|^{-1} Xc_\Lambda/c_\Lambda$. Local scalar factors have equal logarithmic derivative per site on the torus and plane. For a determinant use $\partial\log\det B=\Tr B^{-1}\partial B$. In the constant trace expansions any discrepant path winds round the period, with length at least $c n_\Lambda$. Summing with the exponential row weight of Lemma~\ref{l:one-period} gives
\[
|\vartheta_\infty|\le P|\tau|,\qquad
|\vartheta_\Lambda-\vartheta_\infty|\le
P|\tau|\ee^{-c n_\Lambda/Q}.
\]
In particular both the series below and its multiple by the periodic difference weight after subtracting the constant term converge absolutely,
\[
a_\Lambda=\frac{\vartheta_\infty}{1-L^2}
+\sum_{j\ge0}L^{2j}(\vartheta_{L^j\Lambda}-\vartheta_\infty),
\quad a_\Lambda-L^2 a_{L\Lambda}=\vartheta_\Lambda .
\]
In fact $\sum_{j\ge0}L^{2j}\exp(-c L^j n_\Lambda/Q)\le C\exp(-c n_\Lambda/(2Q))$. Take $\xi<c/2$ in \eqref{e:family}. Differentiation of \eqref{e:period-exact} at fixed field gives
\[
XZ_\Lambda-\cR XZ_{L\Lambda}=[\mathbf P_X]_\Sigma-
|\Lambda|\vartheta_\Lambda Z_\Lambda .
\]
Since $\cR Z_{L\Lambda}=Z_\Lambda$ and $|L\Lambda|=L^2|\Lambda|$, substitution in \eqref{e:Hdir} gives $\|H^{\rm dir}\|_{\mathbb V}\le P b_X$ and
\begin{equation}\label{e:direct-total}
[H^{\rm dir}]_\Sigma=(X+|\Lambda|a_\Lambda)Z,\qquad
(1-\cR)[H^{\rm dir}]_\Sigma=[\mathbf P_X]_\Sigma .
\end{equation}
As a check, let $a_\Lambda^{\rm L}$ be the same series formed with $c_{u,\Lambda}$. Only its constant term changes. By \eqref{e:velscalar},
\[
\begin{aligned}
a_\Lambda-a_\Lambda^{\rm L}
&=\frac{-(L^2-1)d_{\rm a}\tau}{1-L^2}=d_{\rm a}\tau,\\
(X+|\Lambda|a_\Lambda)Z_\Lambda
&=u^{-d_\Lambda}(X+|\Lambda|a_\Lambda^{\rm L})Z_\Lambda^{\rm L}.
\end{aligned}
\]
We now pass to a representative at each cell. With \eqref{e:Ozero} and \eqref{e:rzero} put
\[
\begin{aligned}
Y&=(H,c),\qquad q=AH-(S-1)c,\qquad z=Jq,\qquad i_2 a=(0,a),\\
G_0Y&=((1-\mathbf T)H+\mathbf I c-\boldsymbol{\mathcal V}z,\ q-c),\\
C_0Y&=(O-P_0 A)H+P_0 S\cD_u z .
\end{aligned}
\]
In fact put $c_r=c-\mathcal D_u z$ even off the solution set. By $P_0\mathcal D_u=0$ and $q-P_0 q=\mathcal D_u z$,
\[
\begin{aligned}
((G_0+i_2 C_0)Y)_2
&=OH+q-c-P_0 q-P_0(S-1)c+P_0(S-1)\mathcal D_u z\\
&=OH-c_r-P_0(S-1)c_r .
\end{aligned}
\]
Here $A,S$ are as in \eqref{e:g-sol} for $h=2$. Only $q$ needs a derivative, and $A,S-1$ are smoothing. Thus $\|C_0\|\le P$. Removing the flux in $G_0$ gives $\mathbb G_2$. By \eqref{e:Gsplit} the cost of putting it back is $P\ee^{-cR^2}$, so \eqref{e:cell-inv} gives $\|G_0^{-1}\|\le P$. On $a\in\ker J$, write $(H,c)=G_0^{-1}i_2 a$. Substituting the approximate column in \eqref{e:cell-inv} gives
\begin{align*}
(H,c)&=(\mathbf I a,(M-1)a)+O_*(E)|a|,\\
q&=\big[1+S(M-1)-(S-1)(M-1)\big]a+O_*(E)|a|\\
&=Ma+O_*(E)|a|\quad\text{in } C_u^1 .
\end{align*}
The error in the second line uses the smoothed equation for $q$. Parallelism and preservation of weights give $JMa=0$. Combining \eqref{e:Ozero} with the central approximation in \eqref{e:Gsplit} yields
\[
\|C_0G_0^{-1}i_2 a\|
\le\|(O-P_0 A)\mathbf I a\|+P\|Jq\|_{C_u^1}+P E|a|
\le P' E|a| .
\]
Since $\im C_0\subset\ker J$, the inverse of $1+C_0 G_0^{-1}i_2$ on $\ker J$ has norm at most $(1-P'E)^{-1}$. Substitution in \eqref{e:bounded-inv} with $G_0,C_0$ gives $\|(G_0+i_2 C_0)^{-1}\|\le P''$.
Apply this inverse to $(\mathbf P_X,O H^{\rm dir})$ and call the result $(H^\natural,c)$. Taking $J$ of the second equation gives $J c_r=0$, since $JO=JP_0=0$. Then $J c=z$ and $(S-1)c_r\in\ker J$. With $Y_0=H^\natural-H^{\rm dir}$, the row just computed gives $OY_0=S c_r$. By the first row and \eqref{e:direct-total}, modulo $\mathcal N_0$ we obtain
\begin{align*}
(1-\mathbf T)Y_0&\equiv-\mathbf I c_r,\\
(1-R_0)Y_0&\equiv(\mathbf I S-\bar S_{\mathbf T}\mathbf I)c_r,\\
(O\mathbf T-MO)Y_0&=(1+O\mathbf I-\textstyle\sum_j\alpha_j M^j)c_r .
\end{align*}
Here $\bar S_{\mathbf T}=\sum_j\alpha_j\sum_{l<j}\mathbf T^l$, with $0\le l<j$. For the second identity apply this sum to the first and use \eqref{e:rzero}. For the last use $O\mathcal N_0=0$ and $(1-M)S=1-\sum_j\alpha_j M^j$. The two required coefficient estimates follow from
\begin{align*}
\mathbf T^l\mathbf I-\mathbf I M^l
&=\sum_{a=0}^{l-1}\mathbf T^{l-1-a}
(\mathbf T\mathbf I-\mathbf I M) M^a=O_*(E),\\
O\mathbf I|_{\ker J}
&=P_0\left(\sum_j\alpha_j M^j\right)\big|_{\ker J}+O_*(E)
=\left(\sum_j\alpha_j M^j\right)\big|_{\ker J}+O_*(E) .
\end{align*}
The powers are bounded by $P$ over the indicated range. Taking the quotient norm in the second identity and applying the bounded inverse of $1+O_*(E)$ to the last gives
\[
(1-\theta_u)\|Y_0\|_{\rm quot}\le p(s)(u+\|x\|)|c_r|,\qquad
|c_r|\le p(s)\|Y_0\|_{\rm quot}.
\]
Since $p(s)^2E=o(1)$, we have $c_r=0$ and $[H^\natural]_\Sigma=[H^{\rm dir}]_\Sigma$. Only the flux in the first equation still needs to be redistributed. Put
\[
m_{jl}=-\int_{l+[-1/2,1/2)^2}\sum_\mu
\tau_j(\partial_\mu\vartheta)(w-j) B_z^\mu(w)\,\dd w .
\]
By \eqref{e:divW}--\eqref{e:Vl} its row sum is the original multiplier at $j$ for $\mathcal D_u z$, and the column sum is $V_l(z)$. For each pair take a shortest lattice path $e_{jl}$ with $\delta e_{jl}=\id_l-\id_j$, averaging over ties and projecting the lift to the given torus. Let $B_1$ represent $\sum_{jl}m_{jl}e_{jl}$. The spline has fixed support, so the path lengths are bounded. The integrand estimate of \eqref{e:Vl} gives $\|B_1\|\le P b_X$, without requiring an omission for a single $m_{jl}$. The difference of column and row sums gives the pointwise density equation
\begin{equation}\label{e:cell-vel}
(1-\cR_2)[H^\natural]_i
=\mathcal B(G_i)+(\delta[B_1])_i+[S_X]_i .
\end{equation}

\subsection{The four tests in degree three}
With the block inverses of \eqref{e:g-sol} define
\[
\binom{Y_-}{u_-}=\mathbb G_2^{-1}\binom{G}0,\qquad
\binom{V}{v_-}=\mathbb G_1^{-1}\binom{B_1}0 .
\]
Subtract the transfer equations of $\mathcal B(Y_-)$ and $\delta[V]$ from \eqref{e:cell-vel}. The term $\delta[B_1]$ cancels, leaving $+\delta[\mathbf I v_-]$. Equation \eqref{e:first-E} for $\mathcal B(Y_-)$ leaves $-[\partial_{\!B},\mu_{Iu_-}]Z$ on its right. Using \eqref{e:single} for the resulting difference gives
\begin{equation}\label{e:Fa}
\begin{aligned}
[F^a]&=[H^\natural]-\mathcal B(Y_-)-\delta[V],\\
E_Y&=J_2(Y_-)-\partial_W(\mathbf I_2 u_-),\qquad S_z=S_X-E_Y,\\
(1-\mathbf T_2)F^a&=-\fC(I\widehat y)_2+S_z,\qquad
\widehat y_2=-u_-,\quad\widehat y_1=-v_-,\qquad
\widehat x_2=A_2 F^a .
\end{aligned}
\end{equation}
Here $\|\widehat x_2\|+|\widehat y|\le p(s)b_X$ and $\|S_z\|\le p(s) E_X$. The minus sign in $\widehat y_1$ is needed even though its difference vanishes under summation.

Before restriction to the positive axes write the total degree as $r=g+h+l$, where $g$ is coefficient degree, $h$ is horizontal degree and $l=0,1$ indexes the rows $x,y$. Here is the entire array in the three relevant degrees, with each entry restricted to $\nu=v-h\le0$,
\[
\begin{array}{c|ccc}
g\backslash r&2&3&4\\ \hline
-1& y_2&0&0\\
0&x_2,y_1&y_2&0\\
1&x_1,y_0&x_2,y_1&y_2\\
2&x_0&x_1,y_0&x_2,y_1\\
3&0&x_0&x_1,y_0\\
4&0&0&x_0
\end{array}
\]
In \eqref{e:g-sol} the two-row solve preserves $g$ in a fixed component. Only the vertical part in the source and in the output raises $g$, while $\delta$ preserves it. Hence $D_{gj}=0$ for $j>g$. In degree three put $P_3=0$ on $g=0$ and use the projections defined below for $g\ge1$. For the last test take $O=\mathcal O_b$ from \eqref{e:kernel} in coefficient degree one. Let $\chi$ be a compactly supported radial cutoff equal to one near all resonance sets. With $\Pi_{\rm hor}=\Pi_{1,u}$ of \eqref{e:horiz} and its frozen symbol $\Pi_1(k)$ put
\[
U_u=Q_u(\chi j_\nu^3),\qquad
P_{\rm hor}(k)v=\chi(k)\Pi_1(k)(v_1)_{x_2}.
\]
The four tests are
\begin{equation}\label{e:fourtests}
\begin{aligned}
\mathscr B v&=(v_0,P_3 v,Dv,P^\sharp v),\\
P^\sharp v&=U_u\big(O F(v)_2-\Pi_{\rm hor}S_2 c(v)_2\big),\\
P^\sharp v&=Q_u(P_{\rm hor})v+O_*(u^{4/5})|v| .
\end{aligned}
\end{equation}
To obtain the last line, use \eqref{e:Fcell} and \eqref{e:Gsplit} to write $F(v)_2=\iota_c I_c a+R$, with $|a|\le p(s)u^{-1/5}|v|$, $\|R\|\le p(s)u^{4/5}|v|$. For the first term use \eqref{e:true-read} and for the second the two individual operator bounds. This gives
\[
\|(O-\Pi_{\rm hor}A_2)F(v)_2\|
\le p(s)(u|a|+\|R\|)\le p_1(s)u^{4/5}|v| .
\]
In $U_u\Pi_{\rm hor}S_2c$ transfer the derivatives of the unsmoothed term in $S_2$ onto the kernel of $U_u$. For $\widehat v=\mathscr S_3 v$, the second row of \eqref{e:g-sol} now gives
\[
\begin{aligned}
P^\sharp v&=U_u\Pi_{\rm hor}(A_2F(v)_2-S_2c(v)_2)+O_*(u^{4/5})|v|\\
&=U_u\Pi_{\rm hor}(\widehat v_1)_{x_2}+O_*(u^{4/5})|v|\\
&=Q_u(\chi j_\nu^3\Pi_1 j_\nu^{-3})(v_1)_{x_2}
+O_*(u^{4/5})|v| .
\end{aligned}
\]
In particular the $S_2c(v)_2$ term is essential on arbitrary input.

For $g\ge1$ the two consecutive blocks preserving $g$ have symbols
\[
L_r(k)(x,y)=(\omega_\nu d(k)x,\lambda_\nu x-\omega_\nu d(k)y)
\quad(r=2,3),
\]
where $d(k)$ is only the horizontal differential. Thus $L_3L_2=P_{\rm hor}L_2=0$. A closed pair has preimage $(y/\lambda_\nu,0)$ when $\lambda_\nu\ne0$. When $\lambda_\nu=0$, $\omega_\nu=1$. At $g=1$, the top row modulo horizontal derivatives is read by $P_{\rm hor}$. The other rows require horizontal exactness only in form degrees zero and one. For $k\ne0$ this follows by eliminating the highest field count as in Lemma~\ref{l:desc}. At $k=0$ the only exceptions in the absence of a free leg are a constant, a constant one-form and a multiple of $\mathrm d_h X$. Their effective weights are respectively $-g/2,-1-g/2,-g/2$, all strictly negative, whereas $\lambda_\nu(0)=0$ requires $\nu=0$. This proves $\ker L_3\cap\ker P_{\rm hor}=\im L_2$ throughout. Near resonance the symbols are fixed. Away from it the off-diagonal terms in $L_2L_2^*+L_3^*L_3$ cancel and the scalar part is $\lambda_\nu^2$. Thus for a uniform $c>0$,
\[
\begin{aligned}
G_g&=L_2L_2^*+L_3^*L_3+P_{\rm hor}^*P_{\rm hor}\ge c\,1,\\
P_g^0&=L_2 L_2^*G_g^{-1},\qquad
1-P_g^0=G_g^{-1}(L_3^*L_3+P_{\rm hor}^*P_{\rm hor}) .
\end{aligned}
\]
The last formula uses $L_3 L_2=P_{\rm hor}L_2=0$. Quantize $P_g^0$ and correct it by \eqref{e:exactp} to obtain $P_3$. Given the four entries $(a,r,y,w)$ in \eqref{e:fourtests}, set
\begin{align*}
v'_0&=a,\qquad
v'_g=r_g+Q_u(G_g^{-1}L_3^*)\bigg(y_g-\sum_{j<g}D_{gj}v'_j\bigg)
+Q_u(G_g^{-1}P_{\rm hor}^*) w_g,\\
N^0(a,r,y,w)&=v',\quad
\mathcal N=(N^0\mathscr B)^{-1}N^0,\qquad
\mathcal N\mathscr B=1 .
\end{align*}
Indeed on $\mathscr B v$ the error at each step is at most $p(s)(u^{4/5}|v|+\sum_{j<g}|v'_j-v_j|)$. The number of steps is fixed, so the error norm tends to zero. For $\bar{\mathcal N}$ replace $D$ at both occurrences by $\bar D$. By \eqref{e:actual-square} and the inverse identity, $\mathcal N-\bar{\mathcal N}=O_*(d_o)$.

Complete the three entries of \eqref{e:Fa} by zero and apply $\mathscr S^{-1}$ to obtain $z_b$. Let $\mathscr H$ have diagonal blocks $Q_u(L_2^*G_g^{-1})$ for $g\ge1$ and vanish on $g=0$. The diagonal blocks of $1-P_3+P_3D\mathscr H P_3$ are $1+o(1)$ and the strictly triangular part has fixed length. Put
\begin{equation}\label{e:zX}
\begin{aligned}
z_X&=z_b-\mathscr H(1-P_3+P_3D\mathscr H P_3)^{-1}P_3Dz_b,\qquad P_3Dz_X=0,\\
\binom{\eta^z}{c(z_X)_2}
&=\mathbb G_2^{-1}\binom{-S_z}0,\qquad \eta^z=F(z_X)_2-F^a .
\end{aligned}
\end{equation}
Only $g=1,2$ can occur in the range of $P_3$. The compensation changes only $x_1,y_0,x_0$. Thus the top equation with the given $\widehat x_2,\widehat y_2,\widehat y_1$ is unchanged, which proves the second line by subtracting \eqref{e:Fa}. The lower component $F(z_X)_1$ can change. Its difference $\delta[F(z_X)_1]$ disappears only upon summing over the period.

From here through \eqref{e:z-ratio} sum the indicated cell labels on each period. Since $X$ is even and preserves the divergence in fixed units,
\[
X f=Z^{-1}\partial_{\!B}(XZ)-f(XZ/Z)=\ell(XZ/Z).
\]
Divide only on the test region. Equations \eqref{e:direct-total}, \eqref{e:Fa} and \eqref{e:actual-square}, with $\ell^2 k=\{f,k\}$, give
\begin{equation}\label{e:z-ratio}
\begin{aligned}
\rho_{F(z_X)_2}&=XZ/Z+|\Lambda|a_\Lambda-\ell\rho_{Y_-}+\gamma_{Y_-}+\rho_{\eta^z},\\
\rho_{F'(z_X)_2}&=X f-\{f,\rho_{Y_-}\}
+\ell(\gamma_{Y_-}+\rho_{\eta^z})-\gamma_{F(z_X)_2},\qquad
\gamma_H=g_2(W,H).
\end{aligned}
\end{equation}
Use $O$ on these ratios with the same convention as in \eqref{e:actual-D}. Since $c_r=0$ for the actual Ward solution, writing $e=(w',\bar b)$ gives
\[
O f=D^b J_b^{-1}w',\qquad
\|O(Xf)\|=\|X(D^b J_b^{-1}w')-(X O) f\|\le P E_X .
\]
For the varied test use $W$ of \eqref{e:rootward} with norm $P d_o$. For the bracket the common site of differentiation costs at most $C Q^2(1+H)^2$ choices at total cover number $H$. Both sides have one last derivative by \eqref{e:last} and the equation $Y_-=\mathbf T_2Y_-+G-\mathbf I_2u_-$. Treat the two $\gamma$'s by \eqref{e:av2bound} and put all derivatives of $\ell$ acting on a bounded term onto the test. This gives
\[
\|O F'(z_X)_2\|\le P\big(E_X+d_o b_X+\|\eta^z\|\big)\le P' E_X .
\]
Put $q_X=D z_X$. The second solve in Lemma~\ref{l:actual-square} gives $\|F(q_X)-F'(z_X)\|+|c(q_X)|\le P d_o b_X$. Thus on this input the subtraction in \eqref{e:fourtests} is controlled,
\[
\begin{aligned}
|P^\sharp q_X|&\le |U_u O F'(z_X)_2|+
P(\|F(q_X)-F'(z_X)\|+|c(q_X)|)\le P'E_X,\\
|(q_X)_0|&\le P|c(z_X)_2|\le P'E_X,\qquad
P_3q_X=0,\qquad |D q_X|\le P d_o b_X .
\end{aligned}
\]
Apply $\mathcal N$ to the four entries. Since $c(z_X)$ is the second column of $\mathscr S_3q_X$, this proves
\begin{equation}\label{e:zbound}
|z_X|\le P b_X,\qquad
|D z_X|+\|F'(z_X)\|+|c(z_X)|\le P E_X .
\end{equation}

\subsection{The radial coefficient}
From now on restrict the summed complex to the two positive charges. Its degree-one harmonic sections are parallel. Indeed, the zero-form Weitzenböck formula for $T=T^{*1,0}M$ gives $\partial^*\partial=\Dol^*\Dol$ since the mean curvature is zero. Thus $\partial f=0$ implies $\Dol f=0$. The holonomy of a nonflat irreducible factor has no invariant vector. The zero-degree row is empty. In degree two the only remaining target is therefore $\HH_+^2$, the harmonic part of $T\otimes T$. Let $\operatorname{res}_+$ be restriction of a real harmonic parameter to this row. We use a fixed equivariant real right inverse $J_x$. To construct it, prescribe the conjugate on the negative charges, use the alternating parts on the two pure types of the mixed restriction, and set the middle type and the endomorphism row to zero. Alternation here is a sum of the exterior actions preserving harmonic forms. Averaging over the finite stabilizer preserves the right inverse.

Use $X_s=\partial_s|_\mu$, $Y_q=\partial_\mu[q]$ and $z_s=z_{X_s}$. The background expansion with $b_{\rm tar}=b_{\rm c}+\mu$ is
\begin{equation}\label{e:vel-exp}
\begin{aligned}
x&=x_3+u^2 C^* b_{\rm tar}+O_{1,*}(u^3),\\
X_s x&=X_s x_3+u^2 C^*(2 b_{\rm tar}+\partial_s b_{\rm c})+O_*(u^3),\\
Y_q x&=u^2 C^*q+O_*(u^3)|q| .
\end{aligned}
\end{equation}
Here $b_{\rm c}$ is independent of $\mu$. In \eqref{e:Fa} we need only $A_2 F^a$. It is obtained from the first line on densities, so no expansion of the inverse in \eqref{e:direct-recovery} is needed. In \eqref{e:kernel-speed} the two terms from varying the basic noise vanish for $Y_q$. Terms multiplied by $W$ or by $E_{X_s}$ have order at least four. Thus the bounded equations \eqref{e:g-sol}, \eqref{e:cell-vel}, \eqref{e:zX} give
\begin{equation}\label{e:zexp}
\begin{aligned}
z_s&=z_0+u z_1+u^2 z_2+O_*(u^3),&
\pi z_0&=\pi z_1=0,\\
z_{Y_q}&=u^2 z_{q,0}+O_*(u^3)|q|,&
\pi z_{q,0}&=(\operatorname{res}_+ q,0).
\end{aligned}
\end{equation}
More explicitly, for a bounded equation $T F=P$ occurring here, compute $F_0=T_0^{-1}P_0$, $F_1=T_0^{-1}(P_1-T_1F_0)$ and $F_2=T_0^{-1}(P_2-T_1F_1-T_2F_0)$. Substitution bounds the remainder by $\|T^{-1}\|$ times the residual. The quadratic increment of the background in \eqref{e:vel-exp} enters only $F_2$ by multiplication. Moving its base point costs at most $p(s)u^3\|b_{\rm tar}\|_{C^1}$. Thus $z_0,z_1$ are independent of $\mu$ and $z_2$ satisfies \eqref{e:control}. The frozen $z_0$ is parallel and invariant under unitary changes of tangent frame. The two target rows have nonzero central weight. The first-order change $z_1$ is odd under reversal of the normal frame, whereas the target rows are even. These two actions prove the first projection identities. For $z_{q,0}$ only the change $C^*q$ of the multiplier survives. Its top horizontal class is $\operatorname{res}_+q$ and its second row vanishes.
To spell this out, write $C^*q=(a,0)$ in the
splitting of \eqref{e:splitU}. Thus $Ja=0$ and $a$
has weight two. At fixed $u$, $Y_qs=0$ and
$Y_q x_U=O_*(u^3)|q|$ by \eqref{e:vel-exp}.
The basic noise and scalar normalization do not vary.
The variation preceding \eqref{e:response} gives
\[
 H^{\rm dir}=u^2\mathbf I_2 a+O_*(u^3)|q|
\]
in \eqref{e:Hdir}, since collecting intersections in
the marked lift costs another $O_*(u)$ on $a$.
The kernel terms $G,\mathbf P_{Y_q}$ are
$O_*(u^3)|q|$ by \eqref{e:kernel-speed},
\eqref{e:kernel-source} and \eqref{e:EX}, with
$Y_q=u^2X_q$.

Insert $(u^2\mathbf I_2 a,0)$ in $G_0+i_2 C_0$
above \eqref{e:cell-vel}. By the lift and reading
estimates in the proof of \eqref{e:cell-inv},
$A_2\mathbf I_2 a=a+O_*(u)|q|$ also in scaled
$C^1$, since $(M_2-1)a=O(u^2)|q|$ on this fixed
smooth space. Thus $z=Jq$ in that system has no term
of order two. The two residuals against
$(\mathbf P_{Y_q},O H^{\rm dir})$ are $O_*(u^3)|q|$.
Its bounded inverse gives the same leading term for
$H^\natural$ and no order-two flux. The two solves
preceding \eqref{e:Fa} now give
$\widehat x_2=u^2a+O_*(u^3)|q|$ and
$\widehat y_2,\widehat y_1=O_*(u^3)|q|$.
At $\nu=0,k=0$ one has $\lambda_0=0$ and $j_0=1$.
The frozen correction in \eqref{e:zX} then preserves
the two rows separately and leaves the top entry fixed.

Use $A,b$ as in \eqref{e:lowblocks}. Since $bA^{-1}z_0$ is parallel and even under reversal of the normal frame, $\pi\Lie_1 A^{-1}z_0=0$ by the same argument. Put
\begin{equation}\label{e:eliminate}
\begin{aligned}
q_0&=A^{-1}z_0,\qquad q_1=A^{-1}(z_1-\Lie_1 q_0),\\
U_2&=z_2-\Lie_2 q_0-\Lie_1 q_1,\qquad
z_s=\Lie(q_0+u q_1)+u^2 U_2+O_*(u^3).
\end{aligned}
\end{equation}
For $K_X=L^\flat z_X$, \eqref{e:strong-lower} applied to $U_2,z_{q,0}$, and \eqref{e:continuous-lower} applied to the remainders give
\begin{equation}\label{e:radial}
\begin{aligned}
K_{X_s}&=u^2\kappa_2(\mu)+O_*(u^3),&
\kappa_2&=\cP U_2,\\
H z_s&=h_0+u h_1+O_*(u^2),&
h_0&=b q_0,\quad h_1=B_1 q_0+b q_1+i K\pi U_2,\\
K_{Y_q}&=u^2\operatorname{res}_+q+O_*(u^3)|q|,&
H z_{Y_q}&=O_*(u^2)|q| .
\end{aligned}
\end{equation}
We used $L^\flat\Lie=0$, $H\Lie=B$ and $K\pi z_{q,0}=0$. In particular the leading term of $Hz_s$ may be nonzero.

\begin{lemma}\label{l:radial}
For $\mu=J_x\alpha$ in the parameter ball we have, at the same $u$,
\begin{equation}\label{e:twice}
\kappa_2(\mu)-\kappa_2(0)=2\alpha+O_*(u).
\end{equation}
\end{lemma}
\begin{proof}
Use $[\,\cdot\,]_\mu$ for subtraction at these two parameters. Set $F_s=z_s-Dh_0$. From \eqref{e:actual-square}, \eqref{e:zbound} and $E_{X_s}=O_*(u^4)$,
\[
\|D F_s\|\le p(s)u^4,\qquad
D_\circ z_0=O_*(u),\qquad
z_0-D_\circ h_0=b A^{-1}D_\circ z_0=O_*(u).
\]
In the last equality $A^{-1}$ acts in the next degree. Thus $F_s=O_*(u)$. In \eqref{e:eliminate} only $z_2$ and $\Lie_2$ depend on $\mu$ and $\cP b=0$. Consequently
\[
[\kappa_2]_\mu=\cP([z_2]_\mu-[D_{[2]}]_\mu b q_0)
=u^{-2}\cP[F_s]_\mu+O_*(u).
\]
Write $D(\mu)$ for the operator at parameter $\mu$, $D_{[2]}$ for the second expansion coefficient. The operators $D(\mu)-D(0)$ and the corresponding difference for $F$ are $O_*(u^2)$. Set
\[
a=u^{-2}[F_s]_\mu,\qquad a_2=[z_2]_\mu-[D_{[2]}]_\mu h_0.
\]
We have $a-a_2=O_*(u)$ in the continuous norm and $\|a_2\|_{C^1}\le p(s)$ by \eqref{e:vel-exp} and \eqref{e:zexp}. Hence
\begin{align*}
\|D(\mu)a\|
&\le u^{-2}\big(\|[DF_s]_\mu\|+\|[D]_\mu\|\,\|F_s(0)\|\big)
\le p(s)u^{-2}(u^4+u^2u),\\
\|D_\circ a\|
&\le\|D(\mu)a\|+\|(D(\mu)-D_\circ)a_2\|
+\|D(\mu)-D_\circ\|\,\|a-a_2\|\le p_1(s)u .
\end{align*}
Here \eqref{e:tay3} acts on $a_2$ only. Replacing $a$ by $(1-D_\circ^\dagger D_\circ)a$ costs $O_*(u)$ in the frozen coefficient space.

To compute its class, let $M$ be a real endomorphism anticommuting with the complex structure. Write $X_M$ for the derivative of pushforward by $1+\epsilon M$ on ordinary fields and their duals, leaving the fermions fixed. For a spatial covariance $C$ define
\begin{equation}\label{e:noise}
\begin{aligned}
H_C&=\tfrac12\sum_{i,j,a}C_{ij}\partial_{ia}\partial_{ja},\\
P_M(C)&=[H_C,X_M]
=-\tfrac12\sum_{i,j,a,b} C_{ij}(M+M^{\mathsf T})_{ab}
\partial_{ia}\partial_{jb},\\
A_M&=X_M+P_M(\kappa_0\,1)
= X_M+[\partial_{\!B},J_M].
\end{aligned}
\end{equation}
For the ordinary source $\eta_i$ of \eqref{e:orderedall}, pullback by $U=1+\epsilon M$ replaces $\eta_i$ by $U^{\mathsf T}\eta_i$. Since $\Tr M=0$, the Jacobian has zero derivative. Hence
\[
X_M=\sum_i\left(-(MY_i)\cdot\partial_{Y_i}
+(M^{\mathsf T}\eta_i)\cdot\partial_{\eta_i}\right).
\]
Replacing the first derivative in $P_M$ by multiplication by the corresponding dual leg with the divergence sign gives $J_M$. The two summands commute with $\partial_{\!B}$. Let $B_{\rm av}$ be the averaging matrix, $S=\kappa_0(1-B_{\rm av}B_{\rm av}^*)$ the observation noise and $E_S$ its convolution. Pushing forward an ordinary derivative multiplies it by $B_{\rm av}$. Moreover,
\[
\begin{aligned}
E_S X_M-X_M E_S&=P_M(S)E_S,\\
E_S(B_{\rm av})_* A_M
&=\big(X_M+P_M(S)+P_M(\kappa_0 B_{\rm av} B_{\rm av}^*)\big)
E_S(B_{\rm av})_*\\
&=A_M E_S(B_{\rm av})_* .
\end{aligned}
\]
The first equality follows from $[H_S,P_M(S)]=0$, by differentiating $\ee^{tH_S}X_M\ee^{(1-t)H_S}$ for $0\le t\le1$. These identities are tested on densities with compactly supported output tests before reading polynomial moments. The remaining factors of the free transformation commute with $A_M$. At the free closed density $Z_0$ with normalization $c_{\rm fr}$ we obtain
\[
\begin{aligned}
f_M&=Z_0^{-1}A_M Z_0,\qquad
L_{\rm fr} f_M=Z_0^{-1}A_M\partial_{\!B}Z_0=0,\\
T f_M&=(c_{\rm fr}Z_0)^{-1}\cR_{\rm fr}A_MZ_0
=(c_{\rm fr}Z_0)^{-1}A_M(c_{\rm fr}Z_0)=f_M .
\end{aligned}
\]
The scalar translation derivative commutes with $P_M$ and its commutator with $X_M$ is another common translation derivative. Thus $f_M$ is translation invariant. By \eqref{e:projectfree} and \eqref{e:freegap}, for $a<2$,
\[
\begin{aligned}
(1-L^{2-a})P_a f_M&=0,\\
\|f_M-P_2f_M\|_l
&=\left\|T^m\left(1-\sum_{a\le2}P_a\right)f_M\right\|_l
\le C_l L^{-m/2}\|f_M\|_{l'}\longrightarrow0 .
\end{aligned}
\]
Here $P_a$ and the normal-ordered lift are those of Section~\ref{s:intrinsic}. The moments of $f_M$ are finite because the two derivatives on the free exponential give one Hessian and products of two gradient rows with a common site.

We detail why this describes the whole chosen real subspace. Test one charge, one ordinary dual leg in direction $\dd\bar x$ and the corresponding fermion $\psi$ at zero relative momentum. Before the variation this charge has zero $\dd\bar x$ coefficient. Its $\dd x$ coefficient is
\[
\operatorname{pr}_{\psi}(G_{1/2}-\kappa_{1/2}1)K_{1/2}
=\operatorname{pr}_{\psi}(1-\kappa_{1/2}K_{1/2})
\longrightarrow\operatorname{pr}_{\psi}.
\]
Only transport of the dual leg can create the missing coefficient. It reads $M_{\bar x x}$, which determines the antilinear map even when $M+M^{\mathsf T}=0$. A horizontal difference has zero value in this test. The centre of the unitary tangent group acts on both physical fields, trivially on all extra fields. The vector circle acts on the fermions and the charge parameters, trivially on the ordinary fields. Project a possible primitive to central weights $\pm2$ and vector charge zero. It needs at least two physical legs. At weight two and coefficient degree $-1$, a primitive with $q$ parameters has $q+1$ dual legs. For $q=0$ an ordinary dual leg exhausts weight two and has central weight of absolute value at most one. A fermionic dual leg paired with a fermion is neutral in central weight when the vector charge vanishes. For $q=1$ a supercharge parameter costs at least $3-1/2>2$ with the two dual legs. A translation parameter permits only two fermionic dual legs, again of total central weight zero at vector charge zero. For $q\ge2$ the lower bound is $q+1/2>2$. Thus no boundary in this subspace has central weight $\pm2$. Both the space of antilinear maps and the pair of conjugate cohomology rows determined by $T\otimes T$ have real dimension $2n^2$. Thus the map $M\mapsto[P_2 f_M]$ is a real isomorphism. With equal classes the two weight-two representatives coincide, since their difference would be a boundary in these weights. The same lift then gives $C^*\mu=f_{M(\mu)}$ in the frozen summed quotient. The inverse is unitary equivariant and bounded in each orthonormal frame.

Set $k=\rho_{Y_-}+\rho_{F(h_0)_2}$, with the original labels on both summands. By \eqref{e:raise}, \eqref{e:actual-square} and \eqref{e:z-ratio}, in the local summed tests we have
\[
\rho_{F(F_s)_2}
=(X_s+|\Lambda|a_\Lambda)Z/Z-\ell k+O_*(u^4).
\]
Let $k_*$ be the summed coefficient of order zero in the finite polynomial equations. Write $c_u$ for its accompanying scalar per site, which may depend on the truncation. In identities of summed densities, $c_u$ denotes multiplication by $|\Lambda|c_u$ on the period $\Lambda$. In identities of coefficients we read the empty coefficient per site. In the coordinates of \eqref{e:fixed-der} the generator includes the ordinary volume derivative,
\[
\Gamma_o=\sum_{i\in\Lambda}
\left(-Y_i\cdot\partial_{Y_i}+\eta_i\cdot\partial_{\eta_i}-d_{\rm a}\right),
\qquad Y_i=(y_i-\iota(p))/u .
\]
Here $\eta_i$ denotes the ordinary dual variable. We claim that, in every fixed moment needed below,
\begin{equation}\label{e:weakunit}
(\Gamma_o+c_u)Z_0=\partial_{\!B}(k_*Z_0)+e_0 Z_0,\qquad
\|e_0\|_l\le p_l(s)u .
\end{equation}
We recover the coefficients before choosing a curve. Fix a trivial torus and use ordinary coordinates \(Y_i=(y_i-\iota(p))/u\). Let \(m\) bound the total polynomial degree in the two rows. Choose a smooth probability density \(\phi\) on a small ball in the common inner region and distinct \(\lambda_0,\ldots,\lambda_m\in[1/2,1]\). Write \(\phi_\lambda\) for the density of \(\lambda Y\) if \(Y\) has density \(\phi\). For an ordered discrete coefficient \(\vartheta\) and ordinary multi-index \(\alpha\) use
\begin{equation}\label{e:sharedlambda}
\mathcal B_{\alpha,\vartheta}H=
\frac{(-1)^{|\alpha|}}{\alpha!}
\sum_{j=0}^m\left(\prod_{i\ne j}\frac{-\lambda_i}{\lambda_j-\lambda_i}\right)
\left\langle [\vartheta]H,\,
\partial_Y^\alpha\prod_{x\in\Lambda}\phi_{\lambda_j}(Y_x)
\right\rangle .
\end{equation}
For a polynomial $P$ this is interpolation at zero of
\[
\lambda\longmapsto
\frac{1}{\alpha!}\mathbf E\,
(\partial_Y^\alpha[\vartheta]P)(\lambda Y),
\qquad
\mathcal B_{\alpha,\vartheta}P=[Y^\alpha\vartheta]P .
\]
All sites use the same dilation. Integration by parts was used only for the polynomial. For a distribution we leave all derivatives on the tests. For a nonempty coefficient mark a leg at the origin. A component missing this leg gives zero, either by coefficient extraction or by integrating a derivative of a probability density. For the empty coefficient divide by $|\Lambda|$. Thus the rooted estimates of \eqref{e:shortH} apply with a constant independent of the period. A divergence acting on $k$ costs a further marked test derivative and the choice of its site. In fact $u\partial_y=\partial_Y$, and the sum over sites costs a fixed power of the cover size. The product with a derivative of the reference is taken in the same weak pairing.

Pass to large periods with the positions fixed. For each short coefficient the preceding density identity, $F_s=O_*(u)$, and the comparison in the proof of Lemma~\ref{l:ctaylor} give an error $\le Pu$. Indeed $h_0$ is parallel and $\mu$ first enters at order two. For each system $\mathcal M F=g$ with polynomial system $\mathcal M_p F_p=g_p$, use $\mathcal M^{-1}(g-\mathcal M E_p\mathcal M_p^{-1}g_p)$ for the difference from the extended polynomial solution. The first unfrozen displacement costs $Pu$ in the inner tests. The tails of the interior protections satisfy \eqref{e:geotail}. No assertion about a sum of absolute values over individual shapes is needed here.

The resulting difference $e_0$ involves only the frozen polynomials. Their initial diameters are $\le D_0 Q$. The free gradient and the single transfer used below have exponential rows. A diameter $>D Q$, for sufficiently large fixed $D$, therefore requires a new shift of length $\ge c Q$. An ordinary logarithmic contraction only pairs existing sites. With at most $m$ legs the count of relative positions of diameter $\le D Q$ is $\le C(1+DQ)^{2m}$. Consequently
\[
\|e_0\|_l
\le C Pu(1+DQ)^{l+2m}+P_l\ee^{-c'Q}
\le p_l(s)u .
\]
The same bound holds for two ordinary derivatives of $e_0$. Put $R_M=A_M-\mu_{f_M}$, so $R_M Z_0=0$, and write $\Gamma_o^{\rm rat}f=[\Gamma_o,\mu_f]1$. Since $[\Gamma_o,\partial_{\!B}]=[\Gamma_o,X_M]=0$, equations \eqref{e:noise} and \eqref{e:weakunit} give
\[
\begin{aligned}
(\Gamma_o^{\rm rat} f_M)Z_0
&=[\Gamma_o,A_M]Z_0+R_M(\Gamma_o+c_u)Z_0\\
&=\partial_{\!B}(k' Z_0)+[\partial_{\!B},\mu_{f_M}](k_*Z_0)
+[A_M,\mu_{e_0}]Z_0,\\
k'Z_0&=\big([\Gamma_o,J_M]+[A_M,\mu_{k_*}]\big)Z_0 .
\end{aligned}
\]
Indeed $[R_M,\partial_{\!B}]=[\partial_{\!B},\mu_{f_M}]$. The last commutator in the second line has only terms with a shared site,
\[
\begin{aligned}
Z_0^{-1}[A_M,\mu_{e_0}]Z_0
&=X_M e_0+P_M(\kappa_0\,1)e_0\\
&\quad-\kappa_0\sum_{i,a,b}(M+M^{\mathsf T})_{ab}
(\partial_{ia}e_0)(\partial_{ib}\log Z_0)=O_*(u).
\end{aligned}
\]
Each term in $X_M e_0$ replaces one leg at the same site, with at most $m$ choices. Thus $\|X_M e_0\|_l\le C m |M|\|e_0\|_l$. By the product rule and $L_{\rm fr} f_M=0$,
\[
\Gamma_o^{\rm rat}f_M
=L_{\rm fr}k'+(L_{\rm fr}f_M)k_*+\{f_M,k_*\}+O_*(u)
=L_{\rm fr}k'+\{f_M,k_*\}+O_*(u).
\]
Let $k''$ be the order-two coefficient of $[k]_\mu$. At fixed $u$ we have $[a_\Lambda]_\mu=0$, since \eqref{e:blockscalar} is independent of $\mu$. By \eqref{e:vel-exp} the relative change of the rescaled density begins with $u^2 f_M$ and its derivative at fixed $\mu$ with $2u^2 f_M$. Thus
\begin{align*}
u^{-2}[\rho_{F(F_s)_2}]_\mu
&=2 f_M+\Gamma_o^{\rm rat}f_M-L_{\rm fr}k''
-\{f_M,k_*\}+O_*(u)\\
&=2f_M+L_{\rm fr}(k'-k'')+O_*(u).
\end{align*}
For the zeroth coefficient the velocity kernels also commute with common tangent translation. In \eqref{e:kernel-speed} the derivative of the contraction $d_u$ on a common centre contributes only
\[
u^{-1}|\partial_s d_u|=2|s|\exp(-s^2-s)=O(u^m)
\quad\text{for each fixed $m$}.
\]
The remaining ordinary velocity of the noise is independent of the input centre. A change of origins in the frozen equation for $Y_-$ therefore gives the same equation, and the frozen solution is unique. The insertion from the parallel $h_0$ is invariant for the same reason. Thus common derivatives kill $k_*$ in the summed quotient.
Both primitives can be read in the translation-invariant quotient. In fact, if $t$ is any common tangent derivative, then
\[
\begin{aligned}
k'&=Z_0^{-1}\big([A_M,\mu_{k_*}]+[\Gamma_o,J_M]\big) Z_0,\\
tZ_0&=t k_*=0,\quad [t,A_M]=[t,X_M],\quad
[t,J_M]=0,\quad [t,\Gamma_o]\in\R t .
\end{aligned}
\]
The commutator $[t,X_M]$ is another common tangent derivative, so the Jacobi identity gives $t k'=0$. For $k''$, the two coefficients of $[k]_\mu$ below order two vanish because the two backgrounds first differ in order two. Thus \eqref{e:commonX} gives $t k''=0$. Equivalently the frozen equations for this difference have the invariant input $C^*\mu$, with all other factors of order zero. For the summed ratios the commutator in the first line has only one shared site in its second-order cross term. The moment bound therefore follows by convolution. Use the marked-leg argument of Lemma~\ref{l:diff} at each phase. In coefficient degree $-1$ a term with no dual leg has reference power $-1$, hence has nonzero field charge and contains a fermion. Thus there is always a leg other than the tangent scalar to mark.

We justify extraction on the left. Write $\mathscr L_\mu b=\rho_{F^\mu(b)_2}$ in these summed tests, with $F^\mu$ evaluated at the background with parameter $\mu$. The inverse identity for $\mathbb G_2$, \eqref{e:shortH} and \eqref{e:vel-exp} give $\|\mathscr L_\mu-\mathscr L_0\|\le p(s)u^2$ on continuous inputs in each fixed test. Here the subscript $0$ means parameter zero, at the same $u$. Let $a_c=(1-D_\circ^\dagger D_\circ)a_2$. The estimate on $D_\circ a$ gives $\|a-a_c\|_\infty\le p(s)u$. Consequently
\begin{align*}
u^{-2}[\rho_{F(F_s)_2}]_\mu-\mathscr L_\mu a_c
&=\mathscr L_\mu(a-a_c)
+u^{-2}(\mathscr L_\mu-\mathscr L_0)F_s(0)\\
&=O_*(u)+u^{-2}O_*(u^2)O_*(u)=O_*(u).
\end{align*}
Since $\|a_c\|_{C^1}\le p(s)$, the order-zero comparison in Lemma~\ref{l:ctaylor}, with the tests \eqref{e:sharedlambda} on the first output, costs $O_*(u)$. The frozen second output $c$ is zero by $D_\circ a_c=0$. Thus \eqref{e:g-sol} gives $A_2 F_2=x'_2$ at order zero. At critical weight $m_0(0)=j_0(0)=1$. The inverse spline contributes only total derivatives beyond its constant term, and the common heat average fixes the summed class. Hence the top horizontal class of $x'_2$ is the class extracted by $p_2$.
This class determines the first slot. Indeed in total degree two a horizontal form of degree $h<2$ has coefficient degree $2-h>0$. With no unrestricted leg its parameter power $2-h$ violates charge neutrality. With an unrestricted leg, \eqref{e:horiz} and its momentum calculation give horizontal exactness below degree two. Subtract a total boundary first at the top degree and then at degree one, as in Lemma~\ref{l:desc}. The second slot has no harmonic sections in this degree. Finally $p_2 L_{\rm fr}=s_*p_2$ by \eqref{e:projectfree}. The term $L_{\rm fr}(k'-k'')$ thus gives zero on projection, and the remaining class is $2\operatorname{res}_+\mu=2\alpha$, proving \eqref{e:twice}.
\end{proof}

\subsection{A curve on a full half-line}
Define $C_u v=u^{-2}K_{Y_{J_x v}}$ for $v\in\HH_+^2$. Equations \eqref{e:radial} and \eqref{e:twice} give
\begin{equation}\label{e:curve}
C_u=1+O_*(u),\qquad
\dot\alpha=-C_u^{-1}u^{-2}K_{X_s}
=-2\alpha-\kappa_2(0)+O_*(u).
\end{equation}
Use the exact middle expression for the differential equation. We take $\mu=J_x\alpha$ in these formulas. For the finite stabilizer restrict to the real space underlying $(\HH_+^2)^\Gamma$. At invariant parameters the density, the equations for $z_X$ and both projections intertwine $\Gamma$. Thus $K_{X_s}$ is fixed and $C_u$ preserves this subspace, where its inverse has norm at most two for small $u$. First take $|\kappa_2(0)|\le C R^{k_0}$ at $\mu=0$, next choose $k_1>k_0+2$, and finally use the parameter ball of exponent $K>k_1+2$. On $|\alpha|=R^{k_1}$, $R=\exp\sqrt{-s}$, its outward derivative satisfies
\[
\frac{\dd}{\dd s}(|\alpha|-R^{k_1})
\le\left(-2+\frac{k_1}{2\sqrt{-s}}\right)R^{k_1}+CR^{k_0}+1<0
\qquad(s\le s_*)
\]
for a fixed sufficiently negative $s_*$. The vector field is continuous on this region by the bounded inverses and the interpolation between neighbouring integer choices. Start at $\alpha(s_j)=0$ with $s_j\to-\infty$. Peano's theorem and the first-exit estimate give a solution up to $s_*$. On each compact subinterval both $\alpha$ and $\dot\alpha$ are uniformly bounded. Take a diagonal subsequence converging uniformly there and pass to the integral equation. This gives a $C^1$ curve on the entire half-line. For a zero target take the zero curve.

Put $X=X_s+Y_{J_x\dot\alpha}$, $z=z_X$, $v=\dot o$ and $\theta=d_o+|v|$. Write $\mathcal I_u^e=\operatorname{pr}_e\mathcal I_u$ for the first coordinate in $(e,r_u(y))$ in \eqref{e:readfull}. Thus $e=\mathcal I_u^e o$ and
\[
\begin{aligned}
X e&=(X\mathcal I_u^e)o+\mathcal I_u^e v,& E_X&\le p(s)\theta,\qquad
\theta=O_*(u^4),\\
L^\flat z&=K_{X_s}+u^2 C_u\dot\alpha=0,& \Pi z&=0 .
\end{aligned}
\]
Define $h=Hz,\ r=z-Dh,\ Y=Dr$. From \eqref{e:radial}, $h=h_0+u h_1+O_*(u^2)$. By Lemmas~\ref{l:hom} and \ref{l:actual-square},
\begin{equation}\label{e:rY}
\begin{aligned}
Y&=Dz-D^2(h_0+u h_1)+O_*(u^2 d_o), &\|Y\|&\le p(s)\theta,\\
Br&=(B-BDH)z=0,\qquad\Pi r=0, &
r&=HY,\qquad \Pi Y=\Pi D H Y=0 .
\end{aligned}
\end{equation}
The two homotopies for $D,\bar D$ have the same image $\im B$. Therefore $\bar H\bar D r=r$ and $\bar\Pi\bar D r=0$. In particular
\begin{equation}\label{e:barY}
\begin{aligned}
\|r\|&\le p(s)u^{-1}\theta,\\
\|\bar\Pi Y\|&=\|\bar\Pi(D-\bar D)r\|
\le p(s)u^{-1}d_o\theta=O_*(u^3d_o),\\
\|r-\bar H Y\|&=\|\bar H(D-\bar D)r\|
\le p(s)u^{-2}d_o\theta=O_*(u^2d_o).
\end{aligned}
\end{equation}
Only the factor $\theta$ is replaced by its absolute estimate. The factor $d_o$ is retained even at a point where it vanishes.

\section{Separating the derivative of the error}\label{s:rel}
The bound $\|r\|\le p(s)\theta/u$ in \eqref{e:barY} loses a power of $u$. A test applied to $r$ will also multiply $v=\dot o$, for which we have no bound by $d_o$. We separate the coefficient of an arbitrary vector $v'$ before setting $v'=v$.

\subsection{The two tests of the same source}
Unpack the lift of $o$ by writing $U=\mathcal U(l o)$ and $\mathcal E_s f=w o$. Here $l$ extracts the scale multiplier, $w$ the summed Ward test after undoing its normalization, and $\mathcal E_s$ acts on ratios. Put $\omega(H)=\mathcal E_s\rho_H$. For $b'=0,h$ set
\begin{align*}
z_{b'}&=z-Db',&
K_{b'}&=Y_-+F(b')_2,\qquad k_{b'}=\rho_{K_{b'}},\\
S_{b'}&=S_X-E_Y-E(F(b'))_2,&
\eta_{b'}&=F(z_{b'})_2-F^a+F'(b')_2 .
\end{align*}
Subtract \eqref{e:raise} from \eqref{e:Fa} and apply \eqref{e:g-sol}. The result in the original coordinates is
\[
\binom{\eta_{b'}}{c(z_{b'})_2}=\mathbb G_2^{-1}\binom{-S_{b'}}0 .
\]
For every $v'$ solve once more, with the same inverse,
\begin{equation}\label{e:psi}
\begin{aligned}
B(v')&=\mathbf P(\mathcal U(l v')),\qquad
\binom{\zeta(v')}{c_*(v')}=\mathbb G_2^{-1}\binom{B(v')}0,\\
\psi(v')&=w v'+\mathcal E_s\ell\rho_{\zeta(v')},\qquad
U_d=(X\mathcal U)l o+\mathcal U((X l)o).
\end{aligned}
\end{equation}
Since $XU=U_d+\mathcal U(l v)$ and $\mathcal E_s X f=w v+(X w)o-(X\mathcal E_s)f$, subtraction in the source and then in the test gives
\begin{equation}\label{e:removev}
\begin{aligned}
s_{b'}&=-S_{b'}-B(v)
=\mathbf P(U_d)-C^X-\partial_G L_K+E_Y+E(F(b'))_2,\\
\eta_{b'}^d&=\eta_{b'}-\zeta(v)
=\operatorname{pr}_1\mathbb G_2^{-1}(s_{b'},0),\\
\omega(F'(z_{b'})_2)-\psi(v)
&= (X w)o-(X\mathcal E_s)f\\
&\quad+\mathcal E_s\bigl(-\{f,k_{b'}\}+
\ell(\gamma_{K_{b'}}+\rho_{\eta_{b'}^d})-\gamma_{F(z_{b'})_2}\bigr).
\end{aligned}
\end{equation}
The last line uses $\ell^2 k_{b'}=\{f,k_{b'}\}$. Every term on the right of the first line contains one of $o,W,N,U$. The same holds in the last line after applying the inverse to $s_{b'}$. By the bounds for \eqref{e:first-E} and \eqref{e:kernel-source}, all three differences are $O_*(d_o)$.

We specify a test $\cT$ also on nonclosed inputs. Let $T_x,T_y$ extract the two critical top classes at zero frequency, and let $\Lambda_0 v=(T_x(v_x)_2,T_y(v_y)_2)$. On $\ker D_\circ$ in degree three it equals $\pi$. Hence, for $Z_3=(\pi-\Lambda_0)D_\circ^\dagger$, $Z_3D_\circ=\pi-\Lambda_0$ on every input. Put $S_\circ=\sum_j\alpha_j j$. The frozen second row gives
\[
T_x\omega(F_\circ(v)_2)
=T_x(v_x)_2+T_x S_\circ(D_\circ v)_{y_2}.
\]
It follows that
\begin{equation}\label{e:Tread}
\begin{aligned}
\cT p&=\big(T_x\omega(F(p)_2),T_y(\mathscr S p)_{y_2}\big)
+Z_3 Dp-\big(T_x S_\circ(Dp)_{y_2},0\big),\\
\|\cT\|&=O_{1,*}(1),\qquad
\|(\cT-\pi)j\|\le p(s)u\|j\|_{C^l}
\end{aligned}
\end{equation}
for a fixed integer $l$. The second bound uses one displacement in the frozen comparison and holds also for a variation on a fixed smooth input. The term $Z_3D p$ is needed because the value part extracted below need not be closed.

Let $D^b$ denote the normalization in $O=D^b\omega$, and $\mathcal R_+$ restriction to the two positive charges. Define
\begin{align*}
\mathscr U(v')&=\big((\mathscr S^{-1}(0,c_*(v')))_{y_2},0,0,
U_uD^b\psi(v')\big),\\
\mathcal V&=\mathcal R_+\bar{\mathcal N}\mathscr U,\qquad
\mathcal W^\sharp=(T_x\psi,T_y c_*),\qquad
\lambda_d=\mathscr B(Dz)-\mathscr U(v).
\end{align*}
In $\lambda_d$ the test is made before restricting $Dz$. Its first and fourth components use \eqref{e:removev} with $b'=0$. In the fourth one the extra terms are $U_u O(F(Dz)_2-F'(z)_2)$ and $-U_u\Pi_{\rm hor} S_2 c(Dz)_2$, each $O_*(d_o)$ by \eqref{e:raise}. The second component vanishes and the third is $D^2z$. Applying the left inverse and then using \eqref{e:removev} with $b'=h$ gives
\begin{equation}\label{e:two-tests}
\begin{aligned}
Y^d&=Y-\mathcal V v\\
&=\mathcal R_+\bigl(\mathcal N\lambda_d+
(\mathcal N-\bar{\mathcal N})\mathscr U(v)\bigr)-D^2 h,\\
a^d&=\cT Y-\mathcal W^\sharp v\\
&=\big(T_x(\omega(F'(r)_2)-\psi(v)),
T_y(c(r)_2-c_*(v))\big)+O_*(d_o\|r\|),\\
\|Y^d\|+\|a^d\|&\le p(s)d_o .
\end{aligned}
\end{equation}
In the second difference $DY=D^2r$. The change of the left inverse in the first difference costs $O_*(u^4d_o)$ because $|v|\le p(s)u^4$.

\subsection{The leading terms of the two tests}
Write $\mathfrak r(v_p,v_w)=(\rho_3v_w,\rho_2v_p)$ for restriction followed by the harmonic identification. On the degree-three harmonic target set
\begin{equation}\label{e:B3}
\mathbb B=B_3\oplus0,\qquad
B_3=-1\big|_{\Lambda^2 T\otimes T}\ \oplus\
3\big|_{\Lambda^3 T}.
\end{equation}
We compute this action on the free classes in \eqref{e:unitderive}. In particular $\max\Re\Spec(-\mathbb B)\le1$. We verify the passage to the free classes, including the terms involving two insertions.

\step{The free change of units}
We work in the coordinates of Lemma~\ref{l:radial}. Write $k_*$ for the finite polynomial coefficient of the summed primitive in that lemma and $\gamma=\Gamma_o^{\rm rat}$. On fixed polynomial tests, all the formulas of this paragraph may have errors $O_*(u)$ in the required moments. Since $\Gamma_o$ commutes with the density divergence, the relative product rule gives, for $l=(\Gamma_o+c_u)Z_0/Z_0$,
\[
\begin{aligned}
[L_{\rm fr},\gamma]P&=-\{l,P\},\\
L_{\rm fr}\{P,k_*\}-\{L_{\rm fr}P,k_*\}
&=(-1)^{|P|+1}\{P,L_{\rm fr}k_*\}=-\{L_{\rm fr}k_*,P\},\\
\mathcal A_*P&=\gamma P-\{P,k_*\},\qquad
[L_{\rm fr},\mathcal A_*]P=\{L_{\rm fr}k_*-l,P\}=O_*(u) .
\end{aligned}
\]
We prove the two-leg bound after summing. Use the four phases in Section~\ref{s:twocharts}. Put $a_*=(Iy(h_0)_2)_{\Sigma,[0]}$, $j_*=(\rho_G)_{[0]}$, where the bracket denotes the frozen coefficient. In the original coordinates the $y_2$ row of $z_s-Dh_0$ is $-u_--c(h_0)_2=O_*(u)$ by \eqref{e:Fa}, \eqref{e:zX} and Lemma~\ref{l:radial}. Adding the first equations for $Y_-,F(h_0)_2$ gives
\begin{equation}\label{e:legred}
\begin{aligned}
(1-\mathbf T_2)(Y_-+F(h_0)_2)
&=G-\mathbf I(u_-+c(h_0)_2)-\fC(Iy(h_0))_2,\\
(1-T)k_*&=j_*-L_{\rm fr}a_*+e,\qquad \|e\|_l\le p_l(s)u .
\end{aligned}
\end{equation}
In the second line the horizontal term sums to zero. Use the untruncated free rows in $T,j_*,a_*$. The tails in \eqref{e:geotail} absorb the fixed higher moments of the frozen polynomials. In \eqref{e:kernel-speed} the change of the scalar contraction has zero leading term and the changes of $\varphi,H_+$ have positive order. The noise variation has one dual leg and a linear conditional mean, since a derivative of a Gaussian density is a linear factor times that density. Thus $j_*$ has at most two legs.

Here is a check on the constant in \eqref{e:weakunit}. For the second line of \eqref{e:legred}, use \eqref{e:sharedlambda} with the same coefficient $k_*$. Its support before the step has diameter $\le D_0Q$. Every new displacement comes from a row of the conditional mean, of the multiplier or of the differentiated free kernel. The bound on the tail in the proof of \eqref{e:weakunit} thus applies to $e$ as well. Put $l_{\rm o}=Z_0^{-1}\Gamma_o Z_0$ and let $b_*>1$ be the block size. Since $T1=b_*^2$ on sums per unit area, $L_{\rm fr}^2=0$ and $[T,L_{\rm fr}]=0$, we have
\[
\begin{aligned}
(1-T)(l_{\rm o}+c_u-e_0)
&= (1-T)L_{\rm fr} k_* = L_{\rm fr}(j_*+e),\\
(1-b_*^2)c_u
&= L_{\rm fr}j_*-(1-T)l_{\rm o}
+ L_{\rm fr}e+(1-T)e_0 .
\end{aligned}
\]
Compute the first difference directly. Let $D_t$ dilate the ordinary variables by $\ee^t$, including the pushforward of multivectors. Let $R_t^0$ be the full frozen kernel with ordinary output $BY+\ee^t\nu$ and unchanged odd noise. Pointwise in the two noises,
\begin{equation}\label{e:dilfree}
\begin{aligned}
R_t^0(D_{t,{\rm f}})_*&=(D_{t,{\rm c}})_* R_0^0,\\
[\partial_{\!B},J^0]&=\Gamma_{o,{\rm c}} R_0^0-R_0^0\Gamma_{o,{\rm f}},
\qquad J^0=J_{\rm av}\big|_{\dot\nu=\nu},\\
L_{\rm fr}j_*&=(1-T)l_{\rm o}.
\end{aligned}
\end{equation}
The second line differentiates at zero by \eqref{e:kernel-speed}, with only the ordinary noise varied. For the third, apply the second to the closed free density and divide by its free output. The insertion is exactly $j_*$ in \eqref{e:legred}. These operations use compactly supported output tests, with the input Gaussian controlled by the conditional precision in \eqref{e:freeblock}. Thus one need not normalize the free scalar constant mode. It follows that
\begin{equation}\label{e:unitarea}
(1-b_*^2)c_u=L_{\rm fr}e+(1-T)e_0,\qquad |c_u|\le p(s)u .
\end{equation}
Only fixed moments of the two errors enter this equality. The sign of $e_0$ follows from its position on the right of \eqref{e:weakunit}. This argument also applies if $X_s,h_0$ are replaced by $X,h$ since the extra terms are $O_*(u)$ by \eqref{e:zexp} and \eqref{e:radial}.

We explain the cutoff in the number of legs. The zeroth-order polynomial matrix commutes with the full unitary group of the tangent frame. Indeed every retained total degree includes all tensor indices, the masks do not depend on these indices and all contractions at this order use invariant tensors. In particular no volume insertion occurs here. The inverse intertwines by uniqueness, even though the estimate in \eqref{e:RE} used a cube. Its two sources, the noise and $h_0$, are invariant. Thus $k_*,j_*,a_*$ are invariant under the central circle as well as under common tangent translation. The same holds for $e$.

Let $Q_{>2}$ project to monomials with more than two field or dual legs and $P_{\le}=\sum_{v\le2}P_v$. For coefficient degree $g=-1,-2$, a term of the extracted table with $d$ dual and $m$ other legs satisfies
\[
2\ge v\ge\tfrac32d-\tfrac12(d+g)+\tfrac12m
=d+\tfrac12(m-g).
\]
Indeed $d+g$ is the signed reference power. When $d=0$, the negative reference power forces a charged leg. With this leg or a dual leg marked, every tangent scalar in the sum can be taken differentiated as in Lemma~\ref{l:radial}. At $g=-2$ we get $d+m\le2$. At $g=-1$ the only further possibility is $d=0,\ m=3$ with three lowest tangent fermions. Their central weight is odd. Wick lifting does not increase the count. Thus $a_*,L_{\rm fr}a_*$ have at most two legs and $Q_{>2}P_{\le}k_*=Q_{>2}P_{\le}e=0$.

In a relative Gaussian transfer a mean replaces one leg by one leg and a contraction removes two. Hence $T\ker Q_{>2}\subset\ker Q_{>2}$. The single expansion at $b_*^N$ in \eqref{e:freegap} applies in the four phases. Negative reference powers improve its lower bound for the weight, and the common heat operator acts trivially on the sums. In particular $l'$ below can be chosen independently of $N$. Multiplying \eqref{e:legred} by $\sum_{j<N}T^j$ and projecting last gives
\begin{equation}\label{e:highleg}
\begin{aligned}
Q_{>2}k_*&=Q_{>2}T^N(1-P_{\le})k_*+
\sum_{j=0}^{N-1}Q_{>2}T^j(1-P_{\le})e,\\
\|Q_{>2}k_*\|_l
&\le C_l\left(b_*^{-N/2}\|k_*\|_{l'}
+\frac{\|e\|_{l'}}{1-b_*^{-1/2}}\right).
\end{aligned}
\end{equation}
At fixed $u$, let $N\to\infty$. We get $\|Q_{>2}k_*\|_l\le p_l(s)u$. This uses no commutation of $T$ with $Q_{>2}$.

Consequently the part of $\mathcal A_*$ preserving the number of legs is a linear substitution acting on one leg at a time. Write it as $A_{\rm lat}$. Conjugation by Wick ordering leaves this part unchanged, since every nonidentity contraction removes two legs. On an input of central weight $r$ with $r$ legs every lower part has zero projection to this weight, as each leg has absolute central weight at most one. Read $A_{\rm lat}$ between the substitutions $J^\gamma_x,\mathcal L^\gamma$ of \eqref{e:repro} and take the part $A_0$ of weight change zero. On an untouched leg the composition is the original Taylor jet by \eqref{e:repro}. On the changed leg it is a translation-invariant linear operator. In fact a wave $\ee^{\ii q x}$ acquires the multiplier of the convolution in $A_{\rm lat}$ before interpolation, and each nonzero alias vanishes to the required order by Lemma~\ref{l:reproduce}. In taking a variational derivative in the bracket one transposes the derivatives on the contracted leg before setting the total momentum to zero. Thus
\[
\begin{aligned}
A_0(PQ)&=(A_0P)Q+P(A_0Q),&
[\mathrm d_h,A_0]&=0,\qquad [\mathfrak s,A_0]=O_*(u),\\
p_2\mathcal A_*i(P)&=[A_0P]_{\rm hor}+O_*(u)
&&\text{in the indicated central weight}.
\end{aligned}
\]
The commutator estimate uses Lemma~\ref{l:heatcomm} on the two substitutions. For the last equality sum the base splines to one and discard the positive derivatives of the inverse averaging polynomial in the horizontal quotient.

Temporarily allow a single undifferentiated tangent scalar $x$. In degree zero and weight zero its only linear term in $A_0 x$ is $-x$. This is the change $\gamma x=-x$ in fixed units. The bracket has no such term by common translation invariance. A dual leg accompanied by a parameter costs at least $3/2-1/2>0$, and the other differentiated or odd legs also have positive weight. Put $U=a\psi_+,\ V=\tilde a\psi_-$ at horizontal degree zero, $S=U+V,\ D'=U-V$. From $\mathfrak s x=S$ it follows that $A_0 S=-S+O_*(u)$. On the two lowest odd legs, unitary equivariance makes each entry scalar. Quarter turns permute the four phases transitively while fixing $U,V$ as combined letters. Reflection exchanges them. Thus
\[
A_0\binom UV=\begin{pmatrix}a_0&b_0\\ b_0&a_0\end{pmatrix}\binom UV,
\qquad a_0+b_0=-1+O_*(u),\qquad A_0D'=(a_0-b_0)D'.
\]
For clarity, to use the leg count on a critical summed class $C$ choose its representative $C_0$ by lifting the products in \eqref{e:axi}. In central weight $r$ each of these products has $r$ legs. In the critical horizontal quotient $C-C_0=L_{\rm fr}B$, with $B$ given by a fixed splitting on the finite table followed by the normal-ordered lift. Hence
\[
h_2p_2\mathcal A_*(C-C_0)=h_2p_2 L_{\rm fr}\mathcal A_* B
+O_*(u)\|C-C_0\|=O_*(u)\|C-C_0\|.
\]
Here $h_2$ projects the critical horizontal quotient to its cohomology coordinate and $p_2$ commutes with the free differential. Horizontal differences stay differences. No restriction on the leg count of the original representative is needed.

On total cohomology take the lifts of \eqref{e:axi}. They are distinguished by their lowest letters. The top horizontal form detects the class by the descent argument of Lemma~\ref{l:desc}, since the possible exceptions in degrees zero and one have no central weight two or three at the required weight. The classes $S^iD'{}^j$ span $T\otimes T$. Their eigenvalue is $2a_0$. But the same classes are the positive part of the $f_M$ in Lemma~\ref{l:radial}, and \eqref{e:noise} with its primitive calculation gave $\mathcal A_* f_M=L_{\rm fr}k'+O_*(u)$. Taking a fixed nonzero class gives $2a_0=O_*(u)$ and $b_0=-1+O_*(u)$. Therefore on the point and summed classes, respectively,
\begin{equation}\label{e:unitderive}
\begin{aligned}
A_0&=-\sum_i(V^i\partial_{U^i}+U^i\partial_{V^i})+O_*(u),\\
A_0|_{\Lambda^{r-j}T\otimes\Lambda^jT}
&=(2j-r)\id+O_*(u)\qquad
(r=2,3,\ j\ \text{odd}).
\end{aligned}
\end{equation}
The second line uses the sum and difference copies. It gives zero at $r=2$ and the two constants of \eqref{e:B3} at $r=3$, to the stated precision. The derivation calculation separates the two summands even when both contain a copy of $\Lambda^3T$.

\begin{lemma}\label{l:two-leads}
There exist smooth frozen columns $f_*$ and $Y_*$, the first a map on independent inputs and the second of size $O_*(d_o)$ in each required fixed derivative, with
\begin{equation}\label{e:two-leads}
\begin{aligned}
\mathcal V&=f_*+O_{1,*}(u),&
\mathcal W^\sharp&=\mathfrak r+O_{1,*}(u),& \pi f_*&=\mathfrak r,\\
Y^d&=Y_*+O_*(u d_o),&
a^d&=\mathbb B\mathfrak r o+O_*(u d_o).
\end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
For a fixed $v'$ set $\xi=i_Av'_p$, $\eta=i_Wv'_w$, the two free lifts. The leading source of \eqref{e:psi} is $\mathbf I\xi$. Denote by $a_\zeta$ the extracted low coefficients of the first output at the specified cell. Use \eqref{e:cellG} at zero frequency and suppress only the tails estimated by \eqref{e:geotail}. In these coordinates, with $M=M_2(0)$, $S=S_2(0)$ and $\bar M=\bar M_2(0)$,
\[
\begin{aligned}
(1-M)a_\zeta+c_{*,[0]}&=\xi,\qquad \bar M a_\zeta-S c_{*,[0]}=0,\\
a_\zeta&=(\bar M-S(M-1))a_\zeta=S\xi=S_\circ\xi,\\
c_{*,[0]}&=\xi+(M-1)S\xi=\xi,\qquad S_\circ=\sum_j\alpha_j j .
\end{aligned}
\]
We used $M\xi=\xi$ in the critical row. These equalities concern the extraction of the activity. After summing, the remaining part of the first output has zero low extraction and solves the free homogeneous equation. It vanishes by \eqref{e:freegap}, up to the finite tails. The differential of the lifted $\xi$ is a horizontal difference. Neither $S_\circ$ nor its derivative contributes to the summed test. Thus $\psi_{[0]}=\eta$ and $\mathcal W^\sharp_{[0]}v'=\mathfrak r v'$.

On the original axes complete the two classes to a closed descent. In increasing coefficient degree $g\ge1$, subtract the full differential of a preimage under $L_2(0)$ of the $P_g^0(0)$ part. The change at degree $g$ removes this part and changes the critical top form only by a horizontal derivative. Retain all changes at higher degrees. Lower degrees are unchanged and closedness is preserved at each step. Call the resulting column $f_{\rm ax}v'$ and put $f_*=\mathcal R_+ f_{\rm ax}$. By \eqref{e:fourtests} its frozen tests are the scale entry $\xi$, two zero entries and the horizontal class of $\eta$. They give $\mathscr U_{[0]}(v')$, and $\pi f_*=\mathfrak r$. Applying the inverse to the difference gives
\[
\begin{aligned}
(\mathcal V-f_*)v'
&=\mathcal R_+\bar{\mathcal N}
(\mathscr U-\bar{\mathscr B} f_{\rm ax})v',\\
\|(\mathscr U-\bar{\mathscr B} f_{\rm ax})v'\|
+\|X(\mathscr U-\bar{\mathscr B} f_{\rm ax})v'\|
&\le p(s)u|v'| .
\end{aligned}
\]
Here $\bar{\mathscr B}$ uses $\bar D$. The last estimate uses one displacement on the smooth column and the same expansion in the solve \eqref{e:psi}. Changes of the background cost $O_*(u)$ by \eqref{e:readfull} and the estimates following it. In the inverse $\bar{\mathcal N}=A^{-1}C$ we need only the bounded derivative $A^{-1}(XC-(XA)\bar{\mathcal N})$. This proves the first line with the input held fixed.

For the value terms one needs the following detail about cutoffs. A product of the two original cutoffs can differ from the cutoff on the union. Keep the original support and write $J_e$ for the difference, with no omitted site. It vanishes if all the local sizes on this support are at most $2R$. No disjoint insertion can remove the protecting factor at a witnessing site. Consequently
\begin{equation}\label{e:edgeJ}
\begin{aligned}
[J_e]&=m(J_e,F)=0,\qquad A J_e=0,\\
\|\mathbf T J_e\|&\le p(s)(u+\ee^{-cR^2})d_o,\\
\mathbb G^{-1}\binom{J_e}0
&=\binom{J_e}0+\mathbb G^{-1}\binom{\mathbf T J_e}{-A J_e}.
\end{aligned}
\end{equation}
For the second line the first background insertion or omitted site pays $p(s)u$. On the remaining ordinary patches a witness requires a fluctuation of size at least $cR$ at one of at most $p(s)$ sites. Use the Gaussian tail there. In \eqref{e:edgeJ} the original input has size $O_*(d_o)$, as every term in $s_{b'}$ does. Hence after the inverse the error in a test of one or two insertions is $O_*(u d_o)$. The first summand of the last line cannot be discarded in the activity norm.

For later use consider the same discrepancy on an independent input $v$. Assume that its size and its first variation in the terminal norms are bounded by $p(s)\|v\|$. The witness is held on its original support. Write $E=(J_e,0)$ and $r_e=(\mathbf T J_e,-A J_e)$. Since $\mathbb G^{-1}E=E+\mathbb G^{-1}r_e$, differentiation gives
\[
\begin{aligned}
(\mathbb G^{-1}E)^{\boldsymbol{\cdot}}
&=\dot E+\mathbb G^{-1}\big(\dot r_e-
\dot{\mathbb G}\,\mathbb G^{-1}r_e\big),\\
\|r_e\|+\|\dot r_e\|&\le p(s)u\|v\| .
\end{aligned}
\]
The test of the discrepancy vanishes on the common inner region together with its total variation. In the transfer a derivative on the witness or its kernel leaves the same Gaussian tail with a fixed polynomial weight. On a term with a background change use the actual variation in \eqref{e:curve} on the difference from the frozen term. This retains the factor $u$. In particular one differentiates the full pairing with the background, including all normalization factors. The individual term $\dot E$ can still have size $p(s)\|v\|$.

We record how the factor $d_o$ passes through a frozen solve. Write $\mathcal I_u^e$ for the $e$-component in \eqref{e:readfull}, and $\mathcal I_0^e$ for the corresponding component of $I_b p'+P^*w'$. For a fixed vector $v'$ the latter is a smooth section. Use the rooted version $\mathcal G_\#$ of $G_s+i_2C_s$ in \eqref{e:bound-real}, with right side $b_\#(v')$ for $e=\mathcal I_u^e v'$. Superscript $p$ denotes its polynomial comparison at the root, and $E$ restores the coefficients at the projection of that root as in \eqref{e:recur-shape}. Put $Y_\#^p=(\mathcal G_\#^p)^{-1}b_\#^p$, using $\mathcal I_0^e v'$ in $b_\#^p$. Then
\begin{equation}\label{e:root-approx}
\begin{aligned}
\mathcal G_\#^{-1}b_\#-E Y_\#^p
&=\mathcal G_\#^{-1}\big((b_\#-E b_\#^p)
+(E\mathcal G_\#^p-\mathcal G_\# E)Y_\#^p\big),\\
\|b_\#-E b_\#^p\|+
\|(E\mathcal G_\#^p-\mathcal G_\# E)Y_\#^p\|
&\le p(s)u|v'| .
\end{aligned}
\end{equation}
Indeed \eqref{e:readfull} and \eqref{e:hitcentral} give the first bound. For the second, \eqref{e:correct0} still holds after forgetting the specified site by \eqref{e:forget}. The polynomial inverse of Lemma~\ref{l:polG} with the top mask thus gives $\|Y_\#^p\|_{C^1}\le p(s)|v'|$, with derivatives on its coefficients. Now use \eqref{e:pol-inter} on these coefficients and \eqref{e:subre} at order zero. Apply the bounded inverse of Proposition~\ref{p:hit} and set $v'=o$. The error in $W,c$ is $O_*(u d_o)$. The last equation for $W$ in that proof gives the same comparison in the terminal tests. The flux is recovered from $c$ on the same supports. This also proves the comparison for $N$ and $U$ by \eqref{e:lifterr} and the flux row of \eqref{e:bound-square}. All frozen polynomials here depend on the ordinary fields through \eqref{e:shape-coord}, so a common tangent translation fixes each one before summation.

For an independent $v'$, keep it fixed under $X=\partial_s+\partial_\mu[\dot\mu]$ of \eqref{e:EX}. Denote the expression inside the large parentheses of \eqref{e:root-approx} by $r_\#$. The differentiated bounds of \eqref{e:pol-inter} and \eqref{e:subre} give
\begin{equation}\label{e:rootdiff}
\begin{aligned}
\|Xr_\#\|&\le p(s)\big(\|X\mathcal I_u^e\|\,|v'|
+u\|Y_\#^p\|_{C^1}+u\|X Y_\#^p\|_{C^1}+u|v'|\big)
\le p'(s)u|v'|,\\
X(\mathcal G_\#^{-1}r_\#)
&=\mathcal G_\#^{-1}
\big(Xr_\#-(X\mathcal G_\#)\mathcal G_\#^{-1}r_\#\big)
=O_*(u)|v'| .
\end{aligned}
\end{equation}
Indeed $\|X\mathcal I_u^e\|\le p(s)u$ by \eqref{e:readfull}, and the polynomial inverse has the same $C^1$ bound after one variation, by Lemma~\ref{l:polG}. The variation includes the displacement in $E$. For a difference of cutoffs take the terminal test as in \eqref{e:edgeJ}. Neither $c_r=0$ nor the Ward identity for the sum over roots is required on $v'$.

For the value column we give the computation on all four entries. In \eqref{e:removev} take $b'=0$ and write $L_z=\omega(F'(z)_2)-\psi(v)$ using its right side. Put
\[
\binom{\eta_0^d}{c^d}=\mathbb G_2^{-1}\binom{s_0}0,\qquad
\binom{\delta F_z}{c_z}=\mathbb G^{-1}\binom{-E(F(z))}0 .
\]
Here $s_0=s_{b'=0}$ and the second inverse acts on all the cell degrees. In particular $\delta F_z=F(Dz)-F'(z)$. Let $[\,\cdot\,]_{\rm fr}$ denote the frozen comparison retaining the designated site of $W$ in every $g_2$. Define
\begin{equation}\label{e:valuefour}
\begin{aligned}
\Lambda_*&=\left[
\begin{pmatrix}
(\mathscr S^{-1}(0,c^d))_{y_2}\\
0\\
D^2 z\\
U_u(D^b L_z+O(\delta F_z)_2-\Pi_{\rm hor}S_2(c_z)_2)
\end{pmatrix}\right]_{\rm fr},\\
Y_*&=\mathcal R_+\mathcal N_{\rm fr}\Lambda_*-[D^2 h_0]_{\rm fr}.
\end{aligned}
\end{equation}
In the third entry and in the last subtraction use the four terms following \eqref{e:raise}. They contain respectively $f,\Gamma,E,\Gamma$, each with one factor $d_o$ in the estimates. In particular, replacing $z,h$ by $z_0,h_0$ costs $O_*(u d_o)$. In the fourth entry retain the term $-\gamma_{F(z)_2}$ of $L_z$. The two corrections from the second solve have size $O_*(d_o)$ before freezing. Use \eqref{e:edgeJ} in the multiplier and in the weak test, and put the derivatives of $S_2$ on the left kernel as in \eqref{e:fourtests}. One displacement now gives
\[
\|\lambda_d-\Lambda_*\|\le p(s)u d_o,\qquad
\|\Lambda_*\|_{C^j}\le p_j(s)d_o .
\]
The second estimate holds at each required fixed order since the retained coefficients are smooth columns times components of $o$. The data $\Lambda_*$ need not lie in the range of the frozen four tests. Use
\[
\begin{aligned}
(\mathcal N-\mathcal N_{\rm fr})\Lambda_*
&=(N^0\mathscr B)^{-1}N^0(1-\mathscr B\mathcal N_{\rm fr})\Lambda_*,\\
N^0_{\rm fr}(1-\mathscr B_{\rm fr}\mathcal N_{\rm fr})\Lambda_*&=0 .
\end{aligned}
\]
Expand only the expression after $N^0$ has been applied. Each step of the finite triangular recursion uses one displacement on a smooth column for its error. The result is $O_*(u d_o)$. On $\lambda_d-\Lambda_*$ use the norm bound alone. Equation \eqref{e:two-tests} proves the estimate for $Y^d$ without identifying $\pi Y_*$ with the leading term of $a^d$.

To calculate $a^d$, abbreviate $K_h$ by $K'$ and write $k=\rho_{K'}$, $j=\rho_G$, $a=(Iy(h)_2)_\Sigma$ and $\beta=(Iy(r)_2)_\Sigma$. From the activity equations, with $L=L_K$,
\[
\begin{aligned}
B'&=\mathbf I u_-+\mathbf I c(h)_2+\fC(Iy(h))_2,
& (1-\mathbf T_2)K'&=G-B',\\
[B']_\Sigma&=(-\mu_\beta+[\partial_{\!B},\mu_a])Z,
& \rho_{B'}&=-\beta+\ell a .
\end{aligned}
\]
For an odd $H$ the first identity below follows from \eqref{e:leftlaw} since $Q_U(qZ)=(Q_U Z)q-Z\{U,q\}$. The second follows from \eqref{e:ward-product},
\[
\begin{aligned}
\rho_{\partial_H L}&=\{U,\rho_H\}+g_2(L,H),\\
\rho_{\partial_W B'}&=\ell(-\beta+\ell a)-\gamma_{B'}+\ell\beta
=\{f,a\}-\gamma_{B'},\\
s_h&=\mathbf P(U_d)-C^X+C_1(W,K')
-\partial_{G+\mathbf T_2 K'}L-\partial_W B'.
\end{aligned}
\]
The last line uses the sign $(-1)^{|K'|}=-1$ in \eqref{e:first-E}. In particular $\ell\beta$ has cancelled before taking any estimate.

Only now take the zeroth coefficient. Let $T$ be the free relative transfer and $\mathcal J_X$ the normalized odd variation kernel. Add and subtract the two separated products. Suppressing the subscripts of frozen entries gives
\[
\begin{aligned}
C_J(f)&=Z_{\rm c}^{-1}\mathcal J_X(fZ_{\rm f})+(Tf)j,\qquad
C_T(f,k)=T(fk)-(Tf)(Tk),\\
\rho_{C^X}&=C_J(f)+g_2(\mathbf T_2 W,G),\\
\rho_{C_1(W,K')}&=C_T(f,k)+T\gamma_{K'}-g_2(\mathbf T_2 W,\mathbf T_2 K').
\end{aligned}
\]
All the connected corrections together are
\begin{equation}\label{e:g2cancel}
\begin{aligned}
T\gamma_{K'}-g_2(\mathbf T_2W+L,G+\mathbf T_2 K')+\gamma_{B'}
&=T\gamma_{K'}-g_2(W,K'+B')+\gamma_{B'}\\
&=(T-1)\gamma_{K'} .
\end{aligned}
\end{equation}
Here $g_2$ uses the original supports in both identities $\mathbf T_2W+L=W$ and $G+\mathbf T_2 K'=K'+B'$. For a change of support as in \eqref{e:two-enlarge}, the correction to
$g_2(\cE_K H,F)$ relative to $g_2(H,F)$ is $-\rho_{(\partial_F\cE_K)H}$
with both letters attached. For the untagged left derivative of
\eqref{e:leftlaw} it is $-(-1)^{|H||F|}\rho_{(\partial_F\cE_K)H}$,
since differentiation of $[\cE_K H]=[H]$ places $F$ first. Thus \eqref{e:edgeJ} is used only for two cutoffs on the same support. The final difference in \eqref{e:g2cancel} disappears after summing, since the common tangent derivative kills the frozen conflict term and $p_2(T-1)=0$ there.

Write $f_{\rm fr}$ for the frozen sum with its original labels combined, $f_0=i_W o_w$, $u_0=i_A o_p$. We use the critical horizontal readings $[\,\cdot\,]_j$ in degree $j$. By the power sum identity of \eqref{e:cellG} after forgetting the root,
\[
\begin{aligned}
(1-T)f_{\rm fr}&=-L_{\rm fr}u_0+O_*(u d_o)=O_*(u d_o),\\
P_2 f_{\rm fr}&=f_0+O_*(u d_o),\qquad
f_{\rm fr}-f_0=J(T-1)f_{\rm fr}+P_2 f_{\rm fr}-f_0=O_*(u d_o).
\end{aligned}
\]
The first line uses that $L_{\rm fr}u_0$ is a total difference. The last bound follows from \eqref{e:Jfree}, with the finite moments supplied by \eqref{e:sharedlambda}. The output $\delta c=c(r)_2-c_*(v)$ of $\mathbb G_2^{-1}(s_h,0)$ has positive sign in its first equation. Taking the ratio, summing and using the critical extraction gives
\[
\begin{aligned}
(1-T)(\rho_{\eta_h^d})_{\rm fr}+i(\delta c)_{\rm fr}
&=(\rho_{s_h})_{\rm fr}+O_*(u d_o),\\
T_y\delta c&=[(\rho_{s_h})_{\rm fr}]_2+O_*(u d_o),\\
(\rho_{\mathbf P(U_d)})_{\rm fr}&=\Gamma_o^{\rm rat}u_0+O_*(u d_o).
\end{aligned}
\]
In the last line $(Xl)o$ has order $O_*(u d_o)$ by \eqref{e:readfull}. The same holds for $(Xw)o$ since $J_b$ equals one at critical zero frequency. With $H=\gamma_{K'}+\rho_{\eta_h^d}$, one obtains
\[
\begin{aligned}
T_x(X\mathcal E_s) f&=-[\Gamma_o^{\rm rat} f_0]_3+O_*(u d_o),\\
T_x\mathcal E_s\ell H&=[L_{\rm fr}H_{\rm fr}]_3+O_*(u d_o)
=O_*(u d_o),\\
\|\gamma_{F(r)_2}\|_{\rm loc}&\le p(s)d_o\|r\|\le p_1(s)u^3 d_o .
\end{aligned}
\]
For the first equality, a monomial of ordinary degree $m$ with $b'$ ordinary duals has unit derivative $b'-m$. The moved test contributes $m-b'$, since the weights at the different steps sum to one and their derivatives sum to zero. The second equality uses $p_2 L_{\rm fr}=\mathfrak s p_2$ on the whole sum. For the bracket, with $k_{\rm a}=\rho_{K'}$ before freezing, split its difference as
\[
\{f,k_{\rm a}\}-\{f_0,k\}=\{f,k_{\rm a}-k\}+\{f-f_0,k\}.
\]
Move the derivative onto the test and the other factor, respectively the actual $f$ of size $O_*(d_o)$ in the terminal bounds or the polynomial $k$ of size $O_*(1)$. The errors are $O_*(u)$ and $O_*(u d_o)$ in this order, so the tested difference is $O_*(u d_o)$. Combining \eqref{e:removev} and \eqref{e:g2cancel} gives
\[
\begin{aligned}
(a^d)_x&=[\Gamma_o^{\rm rat} f_0-\{f_0,k\}]_3+O_*(u d_o),\\
(a^d)_y&=[\Gamma_o^{\rm rat} u_0-\{u_0,j+Tk\}]_2\\
&\quad+[C_T(f_0,k)-C_J(f_0)-\{f_0,a\}]_2+O_*(u d_o).
\end{aligned}
\]
Here $\Gamma_o^{\rm rat}$ acts on ratios. The entries $j,k,a$ are invariant under the centre of the unitary frame group. The last bracket has odd central weights and cannot contribute to the weight-two row. The remaining coefficients satisfy
\[
L_{\rm fr} k=Z_0^{-1}\Gamma_o Z_0+O_*(u),\qquad
j+Tk=k+L_{\rm fr}a+O_*(u).
\]
The first equation uses \eqref{e:unitarea} and follows from \eqref{e:z-ratio} after subtracting $F'(h)_2$, since $\|r\|=O_*(u^3)$. The second follows from $(1-\mathbf T_2)K'=G-B'$ and $\beta=O_*(u^3)$. A change by $L_{\rm fr}a$ in a bracket with a closed input is a boundary. Thus \eqref{e:unitderive}, with $2j-r=-1,3$ for $r=3$ and $2j-r=0$ for $r=2$, gives \eqref{e:B3} on the left of the equation. The $O_*(u)$ errors in the last two identities each multiply a factor of size $O_*(d_o)$.
\end{proof}

\subsection{Cancellation of the inverse power}
Use $F_{\rm c}=1-i\pi$ and $A=\Lie_0|_{\im F_{\rm c}}$. For $\nu=V,d$ take respectively
\[
(p,l,j,g)=(\mathcal V,\mathcal W^\sharp,f_*,\mathfrak r),
\qquad(Y^d,a^d,Y_*,\mathbb B\mathfrak r o).
\]
The following differences are divided only after they have been formed in the continuous norm,
\begin{equation}\label{e:Gv}
\begin{aligned}
q^\nu&=A^{-1}F_{\rm c} j,&
\chi^\nu&=(l-g+(\pi-\cT)p)/u,\\
G^\nu&=F_{\rm c}(p-j)/u+i\chi^\nu-(\Lie-\Lie_0)q^\nu/u .
\end{aligned}
\end{equation}
For $(\pi-\cT)p$ split $p=j+(p-j)$. Use \eqref{e:Tread} on $j$ and the operator bound on $p-j$. By \eqref{e:tay3} on $q^\nu$ and Lemma~\ref{l:two-leads},
\[
\|G^V\|+\|\dot G^V\|\le p(s),\qquad
|G^d|\le p(s)d_o .
\]
For the derivative, apply the same argument to the differentiated expressions with the independent input fixed. In particular the difference $\dot p-\dot j$ already has a factor $u$. We have the exact identity
\[
\begin{aligned}
\Lie q^\nu+i g+uG^\nu
&=F_{\rm c}j+i g+F_{\rm c}(p-j)+i(l-g+(\pi-\cT)p)\\
&=p+i(l-\cT p).
\end{aligned}
\]
Multiply the first copy by $v$ and add the second. By \eqref{e:two-tests} the two terms with $l-\cT p$ add to zero. The remaining $g$ terms are harmonic, so \eqref{e:rY} and $L^\flat\mathcal I=1$, $H\mathcal I=0$ give
\begin{equation}\label{e:rv}
\begin{aligned}
Y&=\Lie(q^V v+q^d)+i(\mathfrak r v+\mathbb B\mathfrak r o)
+u(G^V v+G^d),\\
\mathfrak r v+\mathbb B\mathfrak r o
&=u(U^V v+U^d),\qquad U^\nu=-L^\flat G^\nu,\\
r&=R^V v+R^d,\qquad R^\nu=Bq^\nu+uH G^\nu .
\end{aligned}
\end{equation}
We obtain $\|r\|\le p(s)(d_o+|v|)$ without a negative power. In the velocity coefficient keep the full value $U^V=-L^\flat G^V$. Its definition uses the background at $(s,\mu)$ and an independent input. It involves no derivative of $\mu$. Thus
\[
\dot U^V=(\partial_s+\partial_\mu[\dot\mu])U^V,\qquad
\|U^V\|+\|\dot U^V\|\le p(s),\qquad |U^d|\le p(s)d_o .
\]
An approximation in this coefficient would have its error multiplied by $v$, even at a zero of $o$. Put $a=(\mathfrak r-u U^V)o$. By \eqref{e:rv},
\begin{equation}\label{e:aeq}
\begin{aligned}
\dot a&=(\mathfrak r-u U^V)v-u(U^V+\dot U^V)o,\\
\dot a+\mathbb B a&=u\big[U^d-(U^V+\dot U^V+\mathbb B U^V)o\big],\\
|a-\mathfrak r o|+|\dot a+\mathbb B a|&\le p(s)u d_o .
\end{aligned}
\end{equation}

\begin{lemma}\label{l:removek}
Let $U_\gamma$ be a linear test, with weight $\omega_\gamma\ge1$. Suppose, for $\partial=1,\dd/\dd s$ acting only on the test, and some integer $l\ge1$,
\begin{equation}\label{e:test-van}
\|\partial U_\gamma\|\le p(s)\omega_\gamma,\qquad
\|(\partial U_\gamma)i w\|\le p(s)\omega_\gamma u^{1/8}\|w\|_{C^l}.
\end{equation}
Then, for $\delta=1/(32l)$,
\begin{equation}\label{e:combine}
\begin{aligned}
U_\gamma r&=U_\gamma b(q^V v+q^d)+E_\gamma v+b_\gamma,\\
\|E_\gamma\|+\|\dot E_\gamma\|&\le p(s)\omega_\gamma u^\delta,\qquad
|b_\gamma|\le p(s)\omega_\gamma u^\delta d_o .
\end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
In \eqref{e:rv} apply \eqref{e:tay3} on $q^\nu$ and \eqref{e:continuous-lower} on $G^\nu$,
\[
R^\nu=b q^\nu+i K\pi G^\nu+\eps^\nu,\qquad
\eps^V=O_{1,*}(u^{1/8}),\qquad \eps^d=O_*(u^{1/8}d_o).
\]
Use the dyadic pieces $P_N$ of Lemma~\ref{l:gain2}, including the low one. Since $K=d_+^*G_\sharp$, that lemma gives, for $j\ge0$,
\[
\|\nabla^j KP_N\|_{\infty\to\infty}\le C_j N^{j-1},\qquad
\|KP_N\|_{C^0\to C^{0,1/2}}\le C N^{-1/2}.
\]
The second estimate interpolates $j=0,1$. Thus $K=\sum_N KP_N$ in this last norm, first on smooth inputs by spectral expansion and then by density. For $K_\lambda=\sum_{N\le\lambda^{-1}} KP_N$, $0<\lambda\le1$,
\begin{equation}\label{e:dyadicK}
\begin{aligned}
\|K-K_\lambda\|&\le C\sum_{N>\lambda^{-1}}N^{-1}\le C'\lambda,\\
\|\nabla^j K_\lambda\|&\le C_j\sum_{N\le\lambda^{-1}}N^{j-1}
\le C'_j\lambda^{1/2-j}\qquad(j\ge1),\qquad \cP K_\lambda=0 .
\end{aligned}
\end{equation}
The last sum for $j=1$ costs at most $C(1+|\log\lambda|)$. Split only after taking $\partial U_\gamma$. With $\lambda=u^{1/(16l)}$, \eqref{e:test-van} gives
\[
\|(\partial U_\gamma)iK\|
\le p(s)\omega_\gamma(\lambda+u^{1/8}\lambda^{-l})
\le 2p(s)\omega_\gamma u^\delta .
\]
Now put $E_\gamma=U_\gamma(iK\pi G^V+\eps^V)$ and $b_\gamma=U_\gamma(iK\pi G^d+\eps^d)$. The product rule proves the derivative estimate. No derivative of the frequency cutoff or of $G^d$ occurs.
\end{proof}

\section{The differential at a marked point}\label{s:point}
The point complex has horizontal degree zero. In degree $r$ the two coefficient spaces at the critical weight are $\Lambda^r(T\oplus T)$ and $\Lambda^{r-1}(T\oplus T)$. The negative exterior powers are zero. Write $U^a,V^a$ for the two sets of exterior generators. The two parameter charts have first differentials
\[
d_z=(U+zV)\cdot\nabla^{1,0},\qquad
d'_{z'}=(z'U+V)\cdot\nabla^{1,0},\qquad z'=1/z.
\]
Here a fixed common normalization of $d_+$ is implicit. With $T_r(z)=\operatorname{diag}(z^{-r},z^{1-r})$ the actual differentials satisfy
\begin{equation}\label{e:transition}
D'_{1/z}T_r(z)=T_{r+1}(z)D_z .
\end{equation}
On the overlap write a monomial with $l$ dual legs at degree $q$ as
\[
a^{q+l} f(z)=\tilde a^{q+l} z^{-q-l} f(z).
\]
Apply this substitution in the activity, the source and both rows of \eqref{e:g-sol}. A field divergence raises $q$ and lowers $l$ by one, preserving the exponent. The solution transforms by uniqueness. On the retained point table $l=0$ by Lemma~\ref{l:axes}, giving the powers in $T_r$. For the first output one may use directly
\[
A F'= A\ell\rho_F-A g_2(W,F)
\]
by \eqref{e:actual-square}. Thus no choice in recovering a representative affects \eqref{e:transition}. Before inversion the operators in the point equation and the tests of these two ratios are polynomial in $z$ at each retained order, by \eqref{e:jetbudget} and \eqref{e:av2}. The locally convergent series for the inverse at an invertible operator proves holomorphy on each chart. For the lowering operator take the adjoint before the conjugation of \eqref{e:hollower}. The same inverse argument applies to the compression. We use $D$ and the notation of Section~\ref{s:compress} for the point complex unless the summed complex is indicated.

\subsection{One extra point in the Ward insertion}
Give the chosen column a square-zero letter on the right, making its total parity even. Write $F,c$ for the solution of \eqref{e:g-sol} with that letter, $Y=Iy$, $V=Ic$. In this section $Y$ is an odd multiplier and $V$ is even. Put
\begin{equation}\label{e:e-def}
\begin{aligned}
C_Y&=[\partial_{\!B},\mu_Y],&
M_e&=\mu_V+C_Y,\qquad S=\Phi(M_e),\qquad F=\mathbf T_0 F-S,\\
Z_e&=Z+[F],&
R_e&=(1-M_e)R,\qquad R_e Z_{e,{\rm f}}=Z_e .
\end{aligned}
\end{equation}
The subscript $e$ means retaining the constant and point coefficients, denoted by subscripts $0,1$. In $R$ the point mask is used only on terms containing the letter. For a summed insertion $H$ write $\widehat H=\mathbf T_2 H$. Since $M_e$ is even, $M_e[\widehat H]=m(\widehat H,S)+[\partial_{\widehat H}S]$. Hence
\begin{equation}\label{e:e-transfer}
\begin{aligned}
\mathcal J_F H&=C_1(H,F)-\partial_{\widehat H}S,\\
\mathbf T_e(H+H_1)&=\widehat H+\mathcal J_F H+\mathbf T_0 H_1,\\
R_e[H+H_1]_{e,{\rm f}}&=[\mathbf T_e(H+H_1)]_e .
\end{aligned}
\end{equation}
Indeed the separated product remaining in the second coefficient is $m(\widehat H,\mathbf T_0F-S)=m(\widehat H,F)$.

Write $Q=Q_U$ and $L=L_K$ as in \eqref{e:ward-act}. Using $M_e^2=0$ and the common term $m(L,S)$ in both products gives
\[
\begin{aligned}
[\partial_{\!B},R_e]&=Q_eR_e,\qquad
Q_e=Q+[Q,M_e]-[\partial_{\!B},\mu_V],\\
[Q,M_e]Z&=[\partial_S L-\partial_L S],\\
L_e&=L+\partial_F L+\partial_S L-\partial_L S-\fC(V),
\qquad [L_e]_e=Q_e Z_e .
\end{aligned}
\]
At the given background $F+S=\mathbf T_0 F$. This equality is used for evaluation only. For a subsequent derivative in the activity variable hold $F$ fixed and differentiate the preceding expression for $L_e$, including its flux term. Thus
\begin{equation}\label{e:point-ward}
\begin{aligned}
E_F&=(L_e)_1+\mathcal J_F W+\fC(V)
=C_1(W,F)+\partial_{\mathbf T_0 F}L-\partial_W S,\\
W_1&=F',\qquad W_e=W+W_1,\\
(1-\mathbf T_e)W_e&=L_e,\qquad [W_e]_e=\partial_{\!B} Z_e .
\end{aligned}
\end{equation}
The last line uses \eqref{e:raise} with $h=0$. In particular $[W_1]+m(W,F)=\partial_{\!B}[F]$ at every fixed point.

\subsection{The square on regular inputs}
The zeroth algebraic differential on the point table vanishes. A column $a$ satisfying \eqref{e:control} gives at leading order the free normal-ordered point lift $P$ and lower multiplier $Y_0$, with
\[
TP=P,\quad L_{\rm fr}P=L_{\rm fr}Y_0=0,\quad V_0=0 .
\]
Here $T$ incorporates the point mask. Let $p_0$ extract the free critical point coefficients. On polynomials invariant under common tangent translation,
\[
p_0 T=p_0,\qquad p_0L_{\rm fr}=\mathfrak s p_0=0 .
\]
Indeed in \eqref{e:threefree} the constant-mode heat operator fixes these polynomials. In the calculation of \eqref{e:projectfree} keep the outer inverse spline at the point. The differential preserves weight and acts by zero on the entire point table by Lemma~\ref{l:axes}.

We verify the domain of these identities for both divergence terms in the square. Write
\[
\binom{\delta F}{\widetilde c}=\mathbb G_0^{-1}\binom{-E_F}0,\qquad
H_1=g_2(W,F),\qquad H_2=\rho_{\delta F}.
\]
Here $\delta F=F(Da)-F'(a)$. By \eqref{e:root-approx} and the order-zero solve of Lemma~\ref{l:ctaylor}, the comparisons of the two inputs $W,F$ cost $O_*(u d_o),O_*(u)$, respectively. For $F$ use just the first displacement bound in \eqref{e:control}. In \eqref{e:av2} each retained product uses intersecting supports and the same tangent shift in both factors. Its error is bounded by
\[
p(s)\big(u d_o\cdot 1+d_o\cdot u
+(u+\ee^{-cR^2})d_o\big)\le p'(s)u d_o ,
\]
where the last summand bounds the discarded terms by \eqref{e:av2bound}. For $H_2$ apply the same substitution to the three terms of $E_F$ in \eqref{e:point-ward}. For $C_1$ use the connected two-input expansion \eqref{e:two-T}. For the two derivatives keep the differentiated multiplier on its original support. On that support remove a cutoff discrepancy only by \eqref{e:edgeJ}. The remaining polynomial source has coefficient $C^1$ norm at most $p(s)d_o$. Apply the inverse identity in \eqref{e:root-approx} with the point matrix of Lemma~\ref{l:ctaylor} and this source. Both frozen ratios $H_{j,[0]}$ thus have the common translation invariance of \eqref{e:shape-coord}. Moving the final divergence onto the Gaussian test with its density factor, as in Lemma~\ref{l:actual-square}, gives
\begin{equation}\label{e:point-dvg}
\|A\ell H_j-p_0L_{\rm fr}H_{j,[0]}\|_\infty\le p(s)u d_o,
\qquad j=1,2 .
\end{equation}
The three terms in the first line of \eqref{e:point-ward} now give at order zero, to within $O_*(u d_o)$,
\[
\begin{aligned}
\rho_{C_1(W,F)}&=C_T(P,f_0)+T g_2(W,F)-g_2(\mathbf T_2 W,\mathbf T_0 F),\\
\rho_{\partial_{\mathbf T_0F} L}&=-\{u_0,TP\}-g_2(L,\mathbf T_0 F),\\
-\rho_{\partial_W S}&=\{Y_0,f_0\}+g_2(W,S).
\end{aligned}
\]
We used \eqref{e:leftlaw} with the even point input and $C_Y(qZ)=(\ell Y)qZ-Z\{Y,q\}$. In the sum, $L+\mathbf T_2 W=W$ and $\mathbf T_0F-S=F$. Thus
\begin{equation}\label{e:point-cov}
\rho_{E_F,[0]}=C_T(P,f_0)-\{u_0,TP\}+\{Y_0,f_0\}
+(T-1)g_2(W,F)_{[0]} .
\end{equation}
Here $u_0=i_Ao_p,\ f_0=i_Wo_w$ as in Section~\ref{s:rel}. Only the summed terms outside $g_2$ admit these replacements. In particular $g_2(W,F)$ still uses the original supports.

On $|z|=1$, $P,Y_0$ have central weights $r,r-1$. The weights of $u_0$ belong to $\{0,\pm2\}$ and those of $f_0$ to $\{\pm1,\pm3\}$. The scale output of the square is $-p_0\rho_{E_F,[0]}$ by \eqref{e:raise}. Its weight is $r+1$. The brackets in \eqref{e:point-cov} would require weights $1,2$ respectively, so neither contributes. Only $f=(f_0)_1$ can contribute to $C_T(P,f_0)$.

Use the horizontal descent of the free class, before imposing the finite symmetry in Lemma~\ref{l:axes}. For each fixed $|z|=1$ the contractions of the two derivative pairs divide by $1,z$ respectively. The only remaining critical products in degree three have central weight three. Thus the weight-one component is exact. Take its primitive in the finite table and lift the top horizontal component by \eqref{e:projectfree}. Horizontal differences sum to zero. This gives
\[
L_{\rm fr}a_{\rm pr}=f,\quad T a_{\rm pr}=a_{\rm pr},\quad
\|a_{\rm pr}\|_l\le C_l d_o .
\]
These are identities for the full free lifts. Their finite tails cost $O_*(u d_o)$ by \eqref{e:geotail}. The free product rule gives
\[
\begin{aligned}
L_{\rm fr}C_T(P,a_{\rm pr})
&=T(P f+\{P,a_{\rm pr}\})-(P f+\{P,a_{\rm pr}\})\\
&=C_T(P,f)+(T-1)\{P,a_{\rm pr}\}.
\end{aligned}
\]
The connected covariance and bracket are invariant under the common translation. Thus $p_0 C_T(P,f)=0$. This eliminates the leading part of $\widetilde c$. In the first row of the square the bracket from $r$ to $r+2$ requires weight two in $f_0$. Use \eqref{e:point-dvg} for the two divergences. Finally \eqref{e:tay3} gives $Da=O_*(u)$, whence
\[
\|A\Gamma F(Da)\|\le p(s)\|W\|\|F(Da)\|\le p'(s)u d_o .
\]
Combining the four terms after \eqref{e:raise} and the bound on the inverse change of coordinates, we obtain
\begin{equation}\label{e:strongsquare}
\sup_{|z|\le2}\|D_z^2 a\|\le p(s)u d_o .
\end{equation}
Indeed the argument gave the estimate on $|z|=1$. For an input independent of $z$, apply the maximum principle to each scalar test of $D_z^2a$. On the outer annulus use \eqref{e:transition} in the opposite chart, whose change of coordinates and inverse are bounded there. This avoids continuing the primitive through $z=0$.

For the point complex $i,\pi$ are the identity on the critical coefficients. We first bound the compression without computing a second coefficient. As $d_z\mathcal I=0$, \eqref{e:tay3} gives $D\mathcal I=O_{1,*}(u^2)$. Equations \eqref{e:curved} and \eqref{e:continuous-lower} imply
\begin{equation}\label{e:Jpoint}
\begin{aligned}
J-\mathcal I&=-HD\mathcal I=O_{1,*}(u),\\
M&=L^\flat D J=L^\flat D\mathcal I=O_{1,*}(u^2),\\
D^2J&=D^2\mathcal I+D^2(J-\mathcal I)=O_*(u d_o).
\end{aligned}
\end{equation}
In the second line $L^\flat DH=0$. Only the right endpoint was replaced. In the last line apply \eqref{e:strongsquare} to the fixed smooth columns of $\mathcal I$ and Lemma~\ref{l:actual-square} on continuous inputs to $J-\mathcal I$. Put
\begin{equation}\label{e:Mr}
\begin{gathered}
M_r(z)=\begin{pmatrix}P_r&B_r\\ K_r&C_r\end{pmatrix},\quad
m=(P_r(1),K_r(1))_{r=0}^n,\\
N=\max_{\substack{0\le r\le n,\ |z|\le2\\\text{both charts}}}
\|M_r(z)\|,\qquad \rho=N+d_o .
\end{gathered}
\end{equation}
In particular $N=O_*(u^2)$. Let $w=K(u^{-1}D^2J)$. Then
\begin{equation}\label{e:point-w}
\begin{aligned}
DJ&=JM+HD^2J=\mathcal I M+w+O_*(u^{1/8}\rho),\\
\cP w&=0,\qquad \|w\|_{C^{0,1/2}}\le p(s)d_o,\\
\dot L^\flat H D^2J&=-(L^\flat-\cP)\dot H D^2J
=O_*(u^{1/8} d_o).
\end{aligned}
\end{equation}
The error in the first line is $(J-\mathcal I)M+(u H-K)(u^{-1}D^2J)$. In the last line differentiate $(L^\flat-\cP)H=0$ and use $u\dot H=(uH)^{\boldsymbol{\cdot}}-uH$.

\begin{lemma}\label{l:endpoint}
Along \eqref{e:curve}, at fixed chart parameter and in the notation of \eqref{e:Mr},
\begin{equation}\label{e:pointends}
\begin{aligned}
\|D^2K\|&\le p(s)\sqrt u\,d_o,&
\|D^2(uH)\|&\le p(s)u^{1/8}d_o,\\
\|\dot M-L^\flat\dot D J\|
&\le p(s)u^{1/8}\rho .
\end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
Use $K_u$ of \eqref{e:dyadicK} in the point complex. Then $\sqrt u K_u$ takes the unit ball into \eqref{e:control}, since $\|\nabla^j(\sqrt u K_u)\|\le C_j u^{1-j}$ for $j\ge1$. By \eqref{e:strongsquare}, \eqref{e:actual-square} and \eqref{e:continuous-lower},
\[
\begin{aligned}
\|D^2 K\|
&\le u^{-1/2}\|D^2(\sqrt u K_u)\|+\|D^2\|\|K-K_u\|
\le p(s)(\sqrt u+u)d_o,\\
\|D^2(uH)\|&\le \|D^2 K\|+\|D^2\|\|uH-K\|
\le p(s)(\sqrt u+u^{1/8})d_o .
\end{aligned}
\]
Since $\mathcal I$ is fixed, $\dot J=O_*(u)$ by \eqref{e:Jpoint}. Thus $C=L^\flat\dot J=O_*(u)$. Equations \eqref{e:scale-compress} and \eqref{e:point-w} give
\[
\begin{aligned}
\|\dot M-L^\flat\dot D J\|
&\le 2N\|C\|+\|\dot L^\flat H D^2J\|
+\|L^\flat\|\|D^2(uH)\|\|\dot J/u\|\\
&\le p(s)(uN+u^{1/8}d_o)\le p'(s)u^{1/8}\rho .
\end{aligned}
\]
Both endpoint terms have been estimated without differentiating $D^2J$.
\end{proof}

For a fixed first column $J(\eta,0)$,
\begin{equation}\label{e:ptbounds}
F=O_{1,*}(1),\qquad Y=O_{1,*}(u),\qquad c=O_{1,*}(u^2),
\qquad |c|+\|W_1\|\le p(s)\rho .
\end{equation}
Indeed the input in the original coordinates is $(\eta,0)+O_{1,*}(u)$. Use \eqref{e:g-sol} for $Y,F$. For the absolute estimate on $c$ write $a=D_{[2]}\mathcal I$ in \eqref{e:tay3}. Then
\[
\begin{aligned}
D\mathcal I&=u^2 a+O_{1,*}(u^3),\qquad
J=\mathcal I-uKa+O_{1,*}(u^2),\\
DJ&=D\mathcal I-uDKa+O_{1,*}(u^2)=O_{1,*}(u^2).
\end{aligned}
\]
Here $a$ has the bounds \eqref{e:control} by \eqref{e:commonb}, including the term from multiplication by $b_{\rm tar}$. For $p>\dim_{\R}M$ and fixed $j$,
\[
\|Kf\|_{C^j}\le C_j\|\Delta_+^\dagger f\|_{W^{j+2,p}}
\le C'_j\|f\|_{W^{j,p}}\le C''_j\|f\|_{C^j}.
\]
Apply \eqref{e:strong-lower} on $a$ and \eqref{e:tay3} to $Ka$. The second component of $\mathscr S DJ$ gives $c$. For the relative bound on values use only \eqref{e:point-w} and
\[
W_1=F(DJ)+\operatorname{pr}_1\mathbb G_0^{-1}(E_F,0),\qquad
\|W_1\|+|c|\le p(s)(\|DJ\|+d_o)\le p(s)\rho .
\]
In particular no relative bound for $\dot c$ enters the argument.

\subsection{One column in one fibre}
Multiply the fine point transfer by $1+\lambda$ with $\lambda^2=0$ and keep the test and the sum of powers fixed. A superscript $\natural$ denotes the coefficient of $\lambda$. It does not differentiate $W$ or the geometric parameter. In the coordinates before the basis change, for the fixed input $a=(x,y)$,
\begin{equation}\label{e:natural}
\begin{aligned}
\mathbb G_0\binom{F^\natural}{c^\natural}
&=\binom{\mathbf T_0 F}0,\qquad S^\natural=\Phi(\mu_{I c^\natural})=\mathbf I c^\natural,\\
F^\natural&=\mathbf T_0F^\natural+\mathbf T_0 F-S^\natural .
\end{aligned}
\end{equation}
The last transfer gives \eqref{e:last} for $F^\natural$. Apply $\mathcal B$ to the second line and use \eqref{e:first-E}. For $\cR_0\mathcal B F$ use the insertion $F'$ already recovered in \eqref{e:raise}. With $J_0$ denoting the contact in \eqref{e:first-E}, this gives
\[
\begin{aligned}
(1-\cR_0)\mathcal B F^\natural
&=[\mathbf T_0 F'-\fC(Ic^\natural)+E^\natural],\\
E^\natural&=J_0(F^\natural)+J_0(F)-\partial_W S^\natural,\qquad
\|E^\natural\|\le p(s)d_o |a|.
\end{aligned}
\]
The right side now has a single marked representative. The initial representation of $\mathcal B F^\natural$ uses the same $A_0$ as before \eqref{e:raise}. A second application of \eqref{e:single} gives $(F')^\natural$ with
\[
[(F')^\natural]=\mathcal B F^\natural,\qquad
(1-\mathbf T_0)(F')^\natural
=\mathbf T_0 F'-\fC(Ic^\natural)+E^\natural.
\]
Define $D^\natural a$ by the two outputs $A(F')^\natural,c^\natural$, with the original changes of basis. For the next solve vary the input as well. Write $\Delta=\widetilde F-F'$. Then
\[
\begin{aligned}
\mathbb G_0\binom{\widetilde F^\natural}{\widetilde c^\natural}
&=\binom{\mathbf T_0\widetilde F-\fC(Ic^\natural)}{A(F')^\natural},
&\mathbb G_0\binom{\Delta^\natural}{\widetilde c^\natural}
&=\binom{\mathbf T_0\Delta-E^\natural}0 .
\end{aligned}
\]
In particular $\|\Delta^\natural\|+|\widetilde c^\natural|\le p(s)d_o|a|$. The first output is the test of
\[
\ell\rho_{\widetilde F^\natural}-\Gamma\widetilde F^\natural
=\{f,\rho_{F^\natural}\}-\ell\Gamma F^\natural
+\ell\rho_{\Delta^\natural}-\Gamma\widetilde F^\natural .
\]
Apply the four estimates of Lemma~\ref{l:actual-square}, with the divergence on the final test in the two middle terms. Since the intermediate bases cancel,
\[
\|D^\natural D+D D^\natural\|\le p(s)d_o .
\]
In the critical fibre of \eqref{e:natural}, this produces $x$ in the scale row from the first column. The other three entries vanish by the central weights of the input and output. Thus, writing $\mathcal N_0(x,y)=(0,x)$,
\begin{align*}
D^\natural\mathcal I&=\mathcal I\mathcal N_0+O_*(u),\\
L^\flat D^\natural J&=\mathcal N_0+O_*(u),\qquad
H D^\natural J=O_*(1).
\end{align*}
In \eqref{e:intertwine} use $\|H D^2J\|\le p(s)d_o$ on the first error term and the continuous bound on $D^2$ on the second. For $1\le r\le n$ this gives
\begin{equation}\label{e:secondcol}
M_r\mathcal N_{0,r-1}+\mathcal N_{0,r} M_{r-1}
=\begin{pmatrix}B_r&0\\ C_r+P_{r-1}& B_{r-1}\end{pmatrix}
=O_*(d_o+uN).
\end{equation}
There is no second column in degree zero. We used the derivative of the arrow with both compressing maps held fixed.

On $1/2\le|z|\le2$ put $A=L^{\flat\prime}T J$ with $T$ from \eqref{e:transition}. Write $T^h$ for the induced change on harmonic coefficients. Since $T\mathcal I=\mathcal I'T^h$ and $\cP'T=T^h\cP$,
\[
\begin{aligned}
A&=T^h+L^{\flat\prime}T(J-\mathcal I)=T^h+O_*(u),&
\cP'TH&=T^h\cP H=0,\\
H'TJ&=(uH')v=K'v+O_*(u^{1/8}),&
v&=T(J-\mathcal I)/u=O_*(1).
\end{aligned}
\]
Here $H'T\mathcal I=0$. Apply Lemma~\ref{l:endpoint} to the primed chart. With \eqref{e:Jpoint},
\[
\begin{aligned}
\|(D')^2 H'TJ\|&\le\|(D')^2(uH')\|\|v\|\le p(s)u^{1/8}d_o,\\
\|L^{\flat\prime}TH D^2J\|
&=\|(L^{\flat\prime}-\cP')T(uH)(u^{-1}D^2J)\|
\le p(s)u^{1/8}d_o .
\end{aligned}
\]
In \eqref{e:intertwine} replacing $A$ by $T^h$ on both sides costs at most $p(s)u N$. Reading the first column gives
\[
|P_r(z)-zP'_r(1/z)|+|K_r(z)-K'_r(1/z)|
\le p(s)(uN+u^{1/8}d_o)=:\delta_0 .
\]
Here is a direct reconstruction from the value at $1$. Write $(F,\widetilde F,d)=(P_r,P'_r,1)$ or $(K_r,K'_r,0)$ and $F_l=[z^l]F$. In either direction the overlap error is at most $2\delta_0$. Cauchy's formula on the circles of radius two and one gives
\[
\begin{aligned}
|F_l|+|\widetilde F_l|&\le 4\delta_0\,2^{-l} &&(l>d),\\
|F_l-\widetilde F_{d-l}|&\le\delta_0 &&(0\le l\le d).
\end{aligned}
\]
Indeed the Laurent series of $z^d\widetilde F(1/z)$ has no term above degree $d$. Let $\mathcal R_l$ retain entries with $j_{\rm out}-j_{\rm in}\equiv l\bmod4$. A quarter turn acts by $\ii^j$ on $j$ right legs and by $\ii^{-1}$ on $z=\tilde a/a$ for this choice of generator. Equivariance gives $\mathcal R_l F_h=\id_{\{l=h\}}F_h$ for $0\le l,h\le d$. In particular
\[
\begin{aligned}
|F_l-\mathcal R_l F(1)|&\le\sum_{h>d}|F_h|\le 4\,2^{-d}\delta_0,\\
\sup_{|z|\le2}\left|F(z)-\sum_{l=0}^d z^l\mathcal R_l F(1)\right|
&+\sup_{|w|\le2}\left|\widetilde F(w)-
\sum_{l=0}^d w^{d-l}\mathcal R_l F(1)\right|\le C\delta_0 .
\end{aligned}
\]
For radii at most one, sum the two tails. At larger radii use the opposite chart at the reciprocal point and multiply by a factor of modulus at most $2$. The same bound on the tails gives $|Qm|\le C\delta_0$, with $Q$ as in \eqref{e:forbidden}. By \eqref{e:secondcol} the other column costs at most the preceding first column plus $p(s)(d_o+uN)$. Thus $N\le C|m|+p(s)d_o+p(s)uN$. Taking $p(s)u\le1/2$ gives
\begin{equation}\label{e:Ncontrol}
N\le C|m|+p(s)d_o,\qquad |Qm|\le p(s)u^{1/8}\rho .
\end{equation}

\section{Differentiating a marked point}\label{s:ordered}
We work at $z=1$ with the input $J(\eta,0)$ of \eqref{e:ptbounds}. Dot denotes differentiation along \eqref{e:curve} in the fixed ordinary fields. To distinguish the point and summed equations, write $F_{\Sigma}(a)$ for the latter solution. We use $K=Y_-+F_{\Sigma}(h)_2$ for the summed insertion in this section. The elliptic operator $d_+^*\Delta_+^\dagger$ will be written out when needed.

\subsection{Transport of two roots in the presence of the point}
In the next calculation use auxiliary letters making the two inputs $A,B$ even. The point letter stays on the right. For any two independent directions $P,Q$ the second derivative of $[S]=M_e Z$ is
\[
M_e m(P,Q)=n(P,Q,S)+m(P,\partial_Q S)
+m(\partial_P S,Q)+[\partial^2_{P,Q}S].
\]
Apply the five partitions of $A,B,F$ to the fine density and subtract this formula for the separated pair $\widehat A,\widehat B$. The fully separated term changes to $n(\widehat A,\widehat B,F)$, the three pairs give $m(C_1(A,B),F)$ and the two terms involving $\mathcal J_F$. Therefore
\begin{equation}\label{e:Ce}
\begin{aligned}
R_e m_{e,{\rm f}}(A,B)&=m_e(\mathbf T_e A,\mathbf T_e B)+[C_e(A,B)]_e,\\
(C_e)_0&=C_1(A,B),\\
(C_e)_1&=C_1(A,B,F)-\partial_{C_1(A,B)}S-\partial^2_{\widehat A,\widehat B}S .
\end{aligned}
\end{equation}
Here $C_1(A,B,F)$ places all three roots in one component. Inputs already having a point part contribute $C_1(A_1,B)+C_1(A,B_1)$ in addition.

For the variation kernel put $\cK=c_\Lambda^{-1}\ee^{-U}J_X$ and $\cK_e=(1-M_e)\cK-\mu_{\dot Y}R$. Apply the preceding calculation to the coefficient of a left odd letter $\xi$ in
\[
(1-M_e-\xi\mu_{\dot Y})(R+\xi\cK)=R_e+\xi\cK_e .
\]
Write $C^X(A)$ for the connected part of $\cK[A]_{\rm f}$, with the kernel first. The term $-\mu_{\dot Y}[\widehat A]$ contributes a separated part and a derivative of $\mathbf P(\dot Y)$. Thus
\begin{equation}\label{e:Xe}
\begin{aligned}
[G_e]_e&=\cK_e Z_{e,{\rm f}},\qquad
G_1=C^X(F)-\partial_G S-\mathbf P(\dot Y),\\
\cK_e[A]_{e,{\rm f}}&=m_e(G_e,\mathbf T_e A)+[C_e^X(A)]_e,\\
(C_e^X(A))_1&=C^X(A,F)-\partial_{C^X(A)} S-\partial^2_{G,\widehat A}S
-\partial_{\widehat A}\mathbf P(\dot Y).
\end{aligned}
\end{equation}
Here $A$ still includes its auxiliary letter. In particular, on removing that letter from an odd input one must also move it through the variation kernel. The term involving $\dot Y$ then gives
\[
\begin{aligned}
-\dot Y[\widehat W]+m(\mathbf P(\dot Y),\widehat W)
&=[\partial_{\widehat W}\mathbf P(\dot Y)],\\
m_e(A,L_e)+[\partial_A L_e]_e&=(-1)^{|A|}Q_e[A]_e .
\end{aligned}
\]
For the second identity take the coefficient of a left letter $\xi$ in $[L_e]_e=Q_e Z_e$ with background increment $\xi A$, holding the fields of the multipliers fixed. The sign is that of $Q_e$ crossing $\xi$. All derivatives on the left use the full flux representative in \eqref{e:point-ward}.
An input $A_1$ adds $C^X(A_1)$. Remove the auxiliary letters. In particular $m(G,\widehat W)=-m(\widehat W,G)$. Define $\mathcal B_e(A)=\partial_{\!B}[A]_e-m_e(W_e,A)$ and
\[
U_e=U+V-[C_Y,\mu_U]1,\qquad
R_{h,e}=(1-C_Y)R_h,\quad
J_{h,e}=(1-C_Y)J_X-\mu_{\dot Y}R_h .
\]
The commutator $[C_Y,\mu_U]$ is a multiplication, so commuting $1-C_Y$ through $\ee^{-U}$ gives $R_e=c_\Lambda^{-1}\ee^{-U_e}R_{h,e}$. Since $[\partial_{\!B},C_Y]=0$, we have $\dot R_{h,e}=[\partial_{\!B},J_{h,e}]$. Using \eqref{e:point-ward} to cancel the separated terms of \eqref{e:Ce} and \eqref{e:Xe}, for $A$ odd we get
\begin{equation}\label{e:two-exchanges}
\begin{aligned}
\mathcal B_e(\mathbf T_e A)-R_e\mathcal B_e(A)
&=[C_e(W_e,A)-\partial_{\mathbf T_e A}L_e]_e,\\
c_\Lambda^{-1}\ee^{-U_e}[\partial_{\!B},J_{h,e}]Z_{e,{\rm f}}
-\mathcal B_e(G_e)
&=[C_e^X(W_e)+\partial_{G_e}L_e]_e .
\end{aligned}
\end{equation}
The first line moves the divergence past the transfer with an odd input. The second uses $[\partial_{\!B},\cK_e]-Q_e\cK_e$. This accounts for the opposite signs of the last terms.

\subsection{The source at the point}
Retain the horizontal neighbours in the following definitions. Write $\Delta_h=1-\mathbf T_h$ in this subsection and put
\begin{equation}\label{e:Nsum}
\begin{aligned}
b&=I y(h)_2,\qquad\beta=I y(r)_2,\qquad B=-\mathbf P(\beta)+\fC_b,\\
N^\Sigma&=F^a-F'_\Sigma(h)_2,\qquad
\Delta_2 K=G-B,\quad \Delta_2 N^\Sigma=S_h-\fC_\beta,\\
[N^\Sigma]_\Sigma&=(X+|\Lambda|a_\Lambda)Z-\mathcal B(K)_\Sigma .
\end{aligned}
\end{equation}
For $q=h,r$ set $b(q)=I y(q)_2$, so $b(h)=b$, $b(r)=\beta$. Our notation for the source is
\[
\fC_{b(q)}=\fC(Iy(q))_2,\qquad
[\fC_{b(q)}]=
\big([\partial_{\!B},\mu_{b(q)}]+\delta\mu_{I y(q)_1}\big)Z .
\]
In \eqref{e:Nsum} we used \eqref{e:Fa} and \eqref{e:raise}. Only the last line requires summation. Use $B_e=-\mathbf P_e(\beta+I y_1)+\fC_{b,e}$ with the old multipliers unchanged. Define the two new entries by
\begin{equation}\label{e:Kone}
\binom{K_1}{-y_1}=\mathbb G_0^{-1}
\binom{G_1+\mathcal J_F K-\partial_F B}0,\qquad K_e=K+K_1 .
\end{equation}
Thus $(1-\mathbf T_e)K_e=G_e-B_e$ and $A K_1+S_0^{\rm geom}y_1=0$, where $S_0^{\rm geom}$ is the sum of powers at a point. Let
\begin{align*}
H_e&=(X+|\Lambda|a_\Lambda)Z_e,\qquad
\mathcal N_e=H_e-\mathcal B_e(K_e),\\
S_e&=C_e^X(W_e)+\partial_{G_e} L_e-\mathbf P_e(\dot U_e)\\
&\qquad -C_e(W_e,K_e)+\partial_{\mathbf T_e K_e}L_e
+\partial_{W_e} B_e,\qquad
Q_e^{\rm src}=S_e-\fC_{\beta,e}.
\end{align*}
Here $\fC_{\beta,e}$ includes $\fC(Iy_1)$, where the subscript on $y_1$ denotes the point coefficient in \eqref{e:Kone}. In the next three identities sum over the cell and leave the point fixed. In the second identity the difference before summation is
\[
\mathcal B_e(B_e)+[\fC_{\beta,e}-\partial_{W_e}B_e]_e
=\delta\big([\partial_{\!B},\mu_{I y(h)_1}]+\mu_{I y(r)_1}\big) Z_e .
\]
Indeed $\partial_{\!B}^2=0$ kills the double commutator on $b$ and $\delta$ commutes with $\partial_{\!B}$. Equations \eqref{e:two-exchanges} and \eqref{e:ward-product} now give
\[
\begin{aligned}
(1-R_e)\mathcal B_e(K_e)
&=\mathcal B_e(G_e-B_e)+[C_e(W_e,K_e)-\partial_{\mathbf T_e K_e}L_e]_e,\\
\mathcal B_e(B_e)&=[-\fC_{\beta,e}+\partial_{W_e}B_e]_e,\\
(1-R_e)\mathcal N_e&=[Q_e^{\rm src}]_e .
\end{aligned}
\]
At order zero $(Q_e^{\rm src})_0=\Delta_2 N^\Sigma$ in the activity space. Hence for $X_{\rm pt}=\mathcal N_e-[N^\Sigma]_e$, which has only a point part,
\begin{equation}\label{e:Xpt}
\begin{aligned}
((1-R_e)[N^\Sigma]_e)_1&=m(\Delta_2 N^\Sigma,F)-[\mathcal J_F N^\Sigma],\\
(1-R_{\rm pt})X_{\rm pt}&=[S^{\rm pt}],\qquad
S^{\rm pt}=(Q_e^{\rm src})_1+\mathcal J_F N^\Sigma .
\end{aligned}
\end{equation}
The term $m(\Delta_2 N^\Sigma,F)$ cancels against the constant activity in the variation of $[Q_e^{\rm src}]_e$.

\subsection{Why a summed difference still contributes}
Write $V^\circ=\Phi(\partial_{\!B})$ and $A=V^\circ-W$, forgetting the summed root on $W$ only. For each $K_i$ its odd parity gives
\[
[A]=0,\qquad
\mathcal B(K_i)=m(A,K_i)-[\partial_{K_i}V^\circ].
\]
Let $D_i^\delta$ represent the horizontal difference of the two degree-one entries of \eqref{e:Fa} and \eqref{e:raise}. Enlarge the support to include both ends of each edge by \eqref{e:enlarge} and enter it with opposite signs. Thus $\sum_i D_i^\delta=0$ in activities after forgetting roots. Put
\[
\begin{aligned}
E_i&=H^\natural_i-N_i^\Sigma-D_i^\delta+\partial_{K_i}V^\circ,
& [E_i]&=m(A,K_i),\\
R'&=H^{\rm dir}-H^\natural,& [R']_\Sigma&=0,\\
J'&=\partial_F V^\circ-W_1,& [J']&=-m(A,F).
\end{aligned}
\]
The last identity follows from \eqref{e:point-ward}. In fixed fields write $H^{\rm dir}=\mathfrak x K_{\rm bg}+B_X(K_{\rm bg})$, where the reference factors and the volume derivative are included in $B_X$. The coefficient of the point letter is
\[
(X+|\Lambda|a_\Lambda)[F]
=m(H^{\rm dir},F)+[\mathfrak x F+\partial_F B_X].
\]
To locate the scalar contribution, let $I_i(a)$ collect a constant at the site $i$. In a disjoint family $i$ is either free or occupied by one label. Thus, with $e_i$ the unit on $\{i\}$ and the original supports retained,
\[
\begin{aligned}
I_i(a)&=a e_i+a\sum_{\alpha:\ i\in S_\alpha}K_\alpha,\qquad
[\partial_{F_\beta} I_i(a)]=a\id_{\{i\in S_\beta\}}[F_\beta],\\
m(I_i(a),F_\beta)&=a\id_{\{i\notin S_\beta\}}[F_\beta].
\end{aligned}
\]
Only the first derivative is estimated by $|a||S_\beta|$. Adding both rows and summing over $i$ gives $a|\Lambda|[F_\beta]$.
Apply this to $H_e$ and use the formula for $\mathcal B(K_i)$ at the perturbed background. With
\[
P_1=\mathfrak x F+\partial_F B_X+
\partial_{K_1}V^\circ+\partial_F\partial_K V^\circ ,
\]
where $\partial_F\partial_K$ keeps $K$ fixed, we get
\begin{equation}\label{e:three-real}
\begin{aligned}
X_{\rm pt}={}&[P_1]+m(E+R',F)-m(J',K)-m(A,K_1)-n(A,K,F),\\
X_{\rm pt}/Z={}&\rho_{P_1}+g_2(E+R',F)-g_2(J',K)
-g_2(A,K_1)-g_3(A,K,F).
\end{aligned}
\end{equation}
The first line is valid at zeros of the density. In the second line all products with a disconnected root have cancelled. In particular $m(R',F)$ remains. Apply \eqref{e:three-zero}--\eqref{e:three-X} with the ordered substitution
\[
(A,B,C,K,F,H,Z_0)_{\rm there}
=(-A,-J',E+R',K,F,K_1,P_1).
\]
For the second relation $-[J']-m(A,F)=0$. For the third, $[E+R']_\Sigma-m(A,K)=0$ holds after the summation, as required. In removing the letters the order of the two odd entries remains $A,K$.

For clarity the connected estimate for $g_3$ can be read directly from the inverse $R_k=(1+\mathsf A_k)^{-1}$ excluding intersections. If $a,k',f$ are the normalized insertions in their prescribed order, the two derivatives of this inverse give
\[
g_3(A,K,F)=\sum_\alpha a_\alpha
\big(R_k\mathsf A_{k'}R_k\mathsf A_f R_k+
R_k\mathsf A_f R_k\mathsf A_{k'}R_k\big)\id(S_\alpha).
\]
Both terms have a plus sign. In their series a prefix of total covering number $D$ meets a ball of radius $CQD$ about the fixed root. Summing the first root there costs at most $C(1+D)^2$ covering balls. For a remaining exponential margin $\eta$ and series ratio $\theta<1/4$ the additional factor for a moment of order $l$ is bounded by
\[
C_l Q^l\sup_{D\ge0}(1+D)^{l+2}\ee^{-\eta D}
\sum_{i,j,k\ge0}\theta^{i+j+k}\le C_{l,\eta} Q^l .
\]
The two-root terms use the same bound with two series. The single term $P_1$ requires one fixed-field derivative of $F$ and the two designated activity replacements in the last summand. In the latter each replacement meets the same divergence site. The bound for \eqref{e:last} and \eqref{e:ptbounds} applies. Thus the hypotheses of \eqref{e:triple-end} for the point block, with \eqref{e:Xpt}, give
\begin{equation}\label{e:N1}
[N_1]=X_{\rm pt},\qquad (1-\mathbf T_0)N_1=S^{\rm pt},
\qquad \|N_1\|\le p(s).
\end{equation}

One can also check the sign of the representative term directly. For any $R'$ of summed density zero, \eqref{e:e-transfer} gives
\begin{equation}\label{e:contactrep}
-(1-R_{\rm pt})m(R',F)
=-m(\Delta_2 R',F)+[\mathcal J_F R'] .
\end{equation}
Thus a replacement $[H_c]=-m(R',F)$ with $\Delta_0H_c=U_c+\mathcal J_F R'$ requires $[U_c]=-m(\Delta_2 R',F)$, and \eqref{e:single} proves sufficiency under its norm hypotheses. The corresponding replacement in \eqref{e:three-real} is $P_1-H_c$. To see why one cannot simply drop the term, take the three supports $\{1\},\{1,2\},\{2\}$. At zero activity
\[
\begin{aligned}
Z(k)&=1+k_a+k_b+k_c+k_a k_c,\qquad R'=e_a-e_b,\quad F=e_c,\\
Z'(0)R'&=1-1=0,\qquad Z''(0)[R',F]=1-0=1 .
\end{aligned}
\]

\subsection{The actual point velocity}
Separate $\dot c$ without replacing it by a relative estimate. For $v=\dot o$ write
\begin{equation}\label{e:Sstar}
\begin{aligned}
S^{\rm pt}&=-\fC(Iy_1)-\mathbf I\dot c+S_*,\\
U^v&=\mathcal U(l v),\quad
N^v=F_\Sigma(R^V v)_2-\zeta(v),\quad \beta^v=Iy(R^Vv)_2,\\
S_*^v&=-\partial_F\mathbf P(U^v)+\mathbf P([C_Y,\mu_{U^v}]1)
-\partial_F\fC_{\beta^v}+\mathcal J_F N^v .
\end{aligned}
\end{equation}
By \eqref{e:removev} and \eqref{e:rv}, $N^\Sigma-N^v$ and $\beta-\beta^v$ are $O_*(d_o)$. In the derivative of $U_e$ write $\dot V=I\dot c+\dot I c$. The remaining terms contain $U,c$ or the derivative $\dot U=U^v+U_d$ multiplied by $Y$. In every other point coefficient of the source there is at least one of $W,L,W_1,c$. Thus
\[
\|S_*-S_*^v\|\le p(s)\rho,\qquad
\|S_*\|\le p(s)(\rho+|v|)=O_*(u^2).
\]
To distinguish the two uses of the point test in \eqref{e:g-sol}, write $A_{\rm det}H=\mathscr A_s\rho_H$ for its action on an insertion $H$, with $\mathscr A_s$ acting on the ratio. Define the point velocity by
\begin{equation}\label{e:vpt}
\binom{D_*}{e_*}=\mathbb G_0^{-1}\binom{-S_*}0,\quad
v_{\rm pt}=\mathscr S^{-1}\binom{A_{\rm det}N_1-S_0^{\rm geom}\dot c}{y_1},
\quad
\binom{F(v_{\rm pt})}{c(v_{\rm pt})}=\binom{N_1+D_*}{\dot c+e_*}.
\end{equation}
The last equality follows by adding the equations of $D_*$ and $N_1$, including the second row. On the test region let
\begin{equation}\label{e:ne}
\begin{aligned}
\phi&=\rho_F,\quad k_e=[K_e]_e/Z_e,\quad f_e=(\partial_{\!B}Z_e)/Z_e,
\quad\varphi=(f_e)_1,\\
\gamma_e&=g_{2,e}(W_e,K_e),\quad b_F=g_2(N^\Sigma,F),\quad
\Gamma_1=(\gamma_e)_1-b_F,\\
n_e&=\mathcal N_e/Z_e-\gamma_e
=XZ_e/Z_e+|\Lambda|a_\Lambda-\ell_e k_e,\\
n_b&=(n_e)_0=\rho_{N^\Sigma}-\gamma_0,\qquad
(n_e)_1=\rho_{N_1}-\Gamma_1 .
\end{aligned}
\end{equation}
In particular, with $k_b=(k_e)_0$ and $k'_b=(k_e)_1$,
\begin{equation}\label{e:kpoint}
\begin{aligned}
k'_b&=\rho_{K_1}+g_2(K,F),\\
(\gamma_e)_1&=g_2(W_1,K)+g_2(W,K_1)+g_3(W,K,F),\\
\rho_{N_1}&=\dot\phi-\{\phi,k_b\}-\ell k'_b+\Gamma_1 .
\end{aligned}
\end{equation}
We need the third derivative only in the value of $\Gamma_1$. For the leading coefficient use the original supports. In the formula for $g_3$ after \eqref{e:three-real} take $A=W$ and replace the three inverses $R_k$ successively by $1$. The difference at each replacement contains $R_k-1=-R_k\mathsf A_k$. Its absolute series has an extra factor $p(s)(u+\|x\|)$ from the background, as well as $p(s)d_o$ from $W$. With $e_{ij}=\id_{\{S_i\cap S_j\ne\varnothing\}}$, the coefficient in the remaining third derivative of the logarithm is
\[
\begin{aligned}
\chi_3&=\prod_{i<j}(1-e_{ij})-\sum_{i<j}(1-e_{ij})+2\\
&=e_{12}e_{13}+e_{12}e_{23}+e_{13}e_{23}-e_{12}e_{13}e_{23}.
\end{aligned}
\]
This is $2$ when all three labels coincide. Drop the nonempty missing sets, at cost $O_*(\ee^{-c R^2}d_o)$, and apply the original support comparison \eqref{e:edgeJ}. Since the two free roots of each nonzero term are joined to the marked one by at most two edges,
\begin{equation}\label{e:third-pt}
\begin{aligned}
g_3(W,K,F)&=G_3+O_*(u^\delta d_o),\\
G_3&=\sum_{\alpha,\beta,\gamma}\chi_3\,
W_{\alpha,[0]}K_{\beta,[0]}F_{\gamma,[0]}=O_*(d_o),\\
p_0 L_{\rm fr}G_3&=p_0(1-T)G_3=0 .
\end{aligned}
\end{equation}
The order in the middle line is $W,K,F$ with their letters. These bounds hold with the fixed position moments. A weak derivative moves to the final test on the entire product. In each factor separately the frozen polynomial uses \eqref{e:shape-coord}. Thus for each labelled product, prior to summing,
\[
\sum_i P_T\partial_{Y_i}(W_{\alpha,[0]}K_{\beta,[0]}F_{\gamma,[0]})=0 .
\]
The intersection indicators are independent of the fields, so $G_3$ is invariant under the common change of tangent origin. The last line is the critical point identity used in \eqref{e:point-cov}. The two-variable terms of \eqref{e:kpoint} use one fewer edge. In particular the test of $\Gamma_1$ costs $p(s)(\rho+|v|)$.

On the fixed input the point lift in \eqref{e:g-sol} has leading term $P=I\eta$ and error $O_{1,*}(u)$, since the heat step is $1+O_{1,*}(u)$ there and $Y=O_{1,*}(u)$. Thus in the local tests $\dot\phi=\Gamma_o^{\rm rat} P+O_*(u)$ by the fixed-field change of variables. In \eqref{e:Kone} the invariant background has weight zero and $P$ has weight $r$, whereas $y_1$ requires weight $r-1$. Hence $y_1=O_*(u)$.

On frozen ratios put $\mathcal A_a q=\Gamma_o^{\rm rat} q-\{q,a\}$ and let $A$ be the exterior derivation $U\mapsto -V,\ V\mapsto -U$. The single-leg calculation \eqref{e:unitderive} at phase $1$ gives $p_0\mathcal A_k P=A\eta+O_*(u)$, where $k,k'$ denote the leading terms of $k_b,k'_b$. By $p_0 L_{\rm fr}=0$ and \eqref{e:vpt}--\eqref{e:kpoint},
\[
v_{\rm pt}=v_A+O_*(u),\qquad v_A=\mathcal I(A\eta,0).
\]
Now substitute this value back into \eqref{e:g-sol} to obtain the full leading point representative $I A\eta$. In particular one does not infer a polynomial identity from injectivity of $p_0$. Let $b_0$ be the frozen sum of $b$, and $h_\circ=j+Tk$. The variation in \eqref{e:Kone}, with $Y,V,y_1$ zero at leading order, gives
\begin{equation}\label{e:A-k}
\begin{aligned}
\mathcal A_k P&=I A\eta+L_{\rm fr} k'+O_*(u),\\
h'&=C_J(P)+Tk'+C_T(P,k)=k'+\{P,b_0\}+O_*(u),\\
\mathcal A_{h_\circ}P&=I A\eta+L_{\rm fr}h'+O_*(u).
\end{aligned}
\end{equation}
Indeed $h_\circ=k+L_{\rm fr}b_0+O_*(u)$ and $L_{\rm fr}\{P,b_0\}=-\{P,L_{\rm fr}b_0\}$. The last identity follows from the first two.

\subsection{The derivative of a measured matrix}
Write $\eps(s)$ for a bound $p(s)u^\delta$, where $\delta>0$ can decrease in a finite sequence of estimates. Write $U\doteq V$ if $U-V=E_s\dot o+b_s$ with $\|E_s\|+\|\dot E_s\|\le p(s)u^\delta$ and $|b_s|\le p(s)u^\delta\rho$ for some $\delta>0$. Write $\doteq_d$ if the latter bound holds with $d_o$ in place of $\rho$. These relations are preserved by addition and by multiplication by $O_{1,*}(1)$ matrices. We will not differentiate either relation.

Recall that $\mathscr S$ changes the compressed coordinates back to those of \eqref{e:g-sol}. Put
\[
\Lambda=L^\flat\mathscr S^{-1},\quad
\widehat q=\mathscr S DJ(\eta,0),\quad
\mathcal G_s v=\mathscr A_s g_2(W_s(v),F),\quad
G_s\eta=\cP\mathcal G_s o .
\]
Here $\mathscr A_s$ is the point test on ratios, and $W_s(v)=\operatorname{pr}_W\mathcal Y^\#_{u,x}\mathcal I_u^e v$ uses the independent input $v$ of Proposition~\ref{p:hit}. The ordered product keeps the old supports for both arguments. Its zeroth comparison is $\mathcal G_s=\mathcal G_{[0],s}+O_{1,*}(u)$ by \eqref{e:rootdiff}, \eqref{e:av2bound} and \eqref{e:edgeJ}, with $F$ as in \eqref{e:ptbounds}. Restore the first chart parameter in $\mathcal G_{[0],s}$ alone. In the component without dual legs the point lift has factor $a^r$, including on inputs with $j$ right legs, since both letters in Lemma~\ref{l:axes} use $a$. Neither the product nor the point extraction removes a dual leg. The summed input comes from the original axes, so its component without duals has one parameter, $a$ or $\tilde a$. Hence the only powers are $a^{r+1}$ and $a^r\tilde a$. A quarter turn gives $j_{\rm out}-j\equiv0,1\pmod4$, respectively. Hence $G_s^0\eta=\cP\mathcal G_{[0],s}o$ defines a matrix with $Q(G_s^0,0)=0$. At $z=1$ use $u d_o\le u^{1/8}\rho$ and \eqref{e:Ncontrol} to get
\begin{equation}\label{e:QG}
\|G_s\|\le p(s)d_o,\qquad |Q(m+(G_s,0))|\le p(s)u^{1/8}\rho.
\end{equation}

Write $K_+=d_+^*\Delta_+^\dagger$ for the point operator. With the same splitting as in Lemma~\ref{l:endpoint}, apply the first-order change of basis estimate to $\sqrt u K_{+,u}$ and use $\|K_+-K_{+,u}\|\le Cu$. This gives
\[
\|(\mathscr S^{\pm1}-1)K_+\|+\|\dot{\mathscr S}^{\pm1}K_+\|
\le p(s)\sqrt u .
\]
Here only the change of basis is differentiated. Since $H v_A=0$ and $\|q_u\|=\|(v_{\rm pt}-v_A)/u\|\le p(s)$, we have $\|D^2 H v_{\rm pt}\|\le\|D^2(uH)\|\|q_u\|\le p'(s)u^{1/8}d_o$ by \eqref{e:pointends}. Thus
\begin{equation}\label{e:dvpt}
\begin{aligned}
H v_{\rm pt}&=K_+ q_u+O_*(u^{1/8}),\\
L^\flat D v_{\rm pt}
&=M L^\flat v_{\rm pt}+L^\flat D^2 H v_{\rm pt}
=M(A\eta,0)+O_*(u^{1/8}\rho).
\end{aligned}
\end{equation}
The two measured derivatives satisfy
\begin{equation}\label{e:dmeasured}
\begin{aligned}
\Lambda\dot{\widehat q}
&=\dot M(\eta,0)+(\Lambda\dot{\mathscr S}-\dot L^\flat)DJ(\eta,0)
=\dot M(\eta,0)+O_*(u^{1/8}\rho),\\
\Lambda\frac{\dd}{\dd s}(\mathcal G_s o,0)
&=(\dot G_s\eta,0)+(\Lambda-\cP)(\mathcal G_s\dot o,0)
+(\Lambda-\cP)(\dot{\mathcal G}_s o,0)
\doteq(\dot G_s\eta,0).
\end{aligned}
\end{equation}
For the first line use \eqref{e:point-w}. The change of coordinates has derivative $O_*(u)$ on the harmonic column, $O_*(\sqrt u\,d_o)$ on $w$ and bounded by $p(s)$ on the continuous remainder. For the second line, the leading coefficient of $\mathcal G_s$ and its derivative have bounded smooth norms up to the factor $p(s)$. Thus $(\Lambda-\cP)(\mathcal G_s,0)=O_{1,*}(u^{1/8})$. No second variation of $o$ is used.

\subsection{Two terms coming from the conditional measure}
We first give the exact comparison before estimating anything. By \eqref{e:ne}, $\ell_e^2 q=\{f_e,q\}$ and $\ell_e(XZ_e/Z_e)=X f_e$. The point coefficient of $\ell_e$ is $\{\phi,\cdot\}$. Therefore
\begin{equation}\label{e:nW}
\begin{aligned}
\ell_e n_e&=X f_e-\{f_e,k_e\},\\
\ell\rho_{N_1}
&=\dot\varphi-\{\varphi,k_b\}-\{f,k'_b\}-\{\phi,n_b\}+\ell\Gamma_1 .
\end{aligned}
\end{equation}
The scalar in \eqref{e:ne} drops out. Use $\mathscr A_s\varphi=A_{\rm det}W_1+\mathcal G_s o$ before taking the derivative and then \eqref{e:vpt}. This gives
\begin{equation}\label{e:read1}
\begin{aligned}
\mathscr S Dv_{\rm pt}
&=\dot{\widehat q}+\frac{\dd}{\dd s}(\mathcal G_s o,0)+(B_x,e_*),\\
B_x&=-\dot{\mathscr A}_s\varphi+
\mathscr A_s\big(-\{\varphi,k_b\}-\{f,k'_b\}-\{\phi,n_b\}\\
&\hspace{32mm}+\ell(\Gamma_1+\rho_{D_*})-g_2(W,F(v_{\rm pt}))\big).
\end{aligned}
\end{equation}
For the derivative take a finite period first. In the local test region $Z$ has an inverse. A derivative in an ordinary variable can be moved to the fixed test or to the background. A derivative of a normalized test at any unread site integrates to zero. In particular there is no factor of the volume. The common-site estimate and the last-kernel bound give an error $p(s)\exp(-c n_\Lambda/Q)$ times the input bound on increasing the period, uniformly on compact parameter intervals. One may therefore use the integrated form of the product rule and pass to the local limit. This differentiates $A_{\rm det}W_1$ through the measured first column and never differentiates the recovery iteration for $N_1$.
Here $\dot{\mathscr A}_s$ differentiates only the test. In particular $\ell\Gamma_1$ and the final $g_2$ have different origins.

For the other row put $j_e=[G_e]_e/Z_e$ on the test region. The density identities \eqref{e:Ce} and \eqref{e:Xe} first cancel all separated products, before any division. In the next computation, through \eqref{e:Gamma}, every formula containing a conditional transfer $\mathcal T_e$ is an identity on the resulting frozen polynomials. Thus $\mathcal T_e a=Z_e^{-1}R_e(aZ_{e,{\rm f}})$ there. Ratios such as $k_e$ inside this operation use only their polynomial coefficients. The actual fine density can have zeros outside its test region. In particular the comparison estimates below apply to the connected density expressions before this rewriting. With this convention \eqref{e:g2cancel} in the point algebra, in the order of \eqref{e:two-exchanges}, gives
\begin{equation}\label{e:Se}
\begin{aligned}
[S_e]_e/Z_e={}&-\dot U_e+\{U_e,j_e+\mathcal T_e k_e\}\\
&+ C_{J,e}(f_e)-C_{T,e}(f_e,k_e)+\{f_e,b\}
+(1-\mathcal T_e)\gamma_e .
\end{aligned}
\end{equation}
More explicitly put $\widehat A=\mathbf T_e A$, suppress $e$, and distinguish the two ends by subscripts $f,c$ in the next computation. After subtraction at the density level, the two connected terms in the frozen calculation are
\[
\begin{aligned}
\rho_c C^X(W)
&=J^\circ f_f-Z_c^{-1}m_c(G,\widehat W)\\
&=J^\circ f_f+(\mathcal T f_f)j+g_{2,c}(\widehat W,G),\\
\rho_c C(W,K)
&=\mathcal T(f_f k_f+\gamma_f)-Z_c^{-1}m_c(\widehat W,\widehat K)\\
&=C_T(f_f,k_f)+\mathcal T\gamma_f-g_{2,c}(\widehat W,\widehat K).
\end{aligned}
\]
Both entries of $m_c(G,\widehat W)$ are odd. This gives the plus sign in the first covariance. The second covariance enters the source with a minus sign.
Indeed the correction terms at the coarse end combine by
\[
g_{2,e}(\mathbf T_e W_e+L_e,G_e+\mathbf T_e K_e)-g_{2,e}(W_e,B_e)
=g_{2,e}(W_e,K_e)=\gamma_e.
\]
The transported correction is $-\mathcal T_e\gamma_e$. For any summed insertion $H$ set, also on actual ratios in the test region,
\[
\Delta_F H=\rho_{\mathcal J_F H}-g_2((1-\mathbf T_2)H,F).
\]
For $T=(\mathcal T_e)_0$, differentiating a fixed input $a$ through the conditional measure and applying \eqref{e:e-transfer} gives
\begin{align*}
\mathcal T_1 a
&=T(\phi a)-\phi\,Ta-(V+\ell Y)Ta+\{Y,Ta\}\\
&=T(\phi a)-(T\phi)Ta+\{Y,Ta\},\\
\Delta_F H&=\mathcal T_1\rho_H+(T-1)g_2(H,F).
\end{align*}
The second equality uses $T\phi-\phi=V+\ell Y$. Finally
\begin{equation}\label{e:Gamma}
\begin{aligned}
[(1-\mathcal T_e)\gamma_e]_1+\Delta_F N^\Sigma
&=(1-T)(\gamma_e)_1-\mathcal T_1\gamma_0
+\mathcal T_1\rho_{N^\Sigma}+(T-1)b_F\\
&=\mathcal T_1 n_b+(1-T)\Gamma_1 .
\end{aligned}
\end{equation}
With the two ends distinguished the last line reads
\[
\begin{aligned}
\rho_c\mathcal J_F N+g_{2,c}(\mathbf T_2N,F_c)
&=\mathcal T_1\rho_f N+T g_{2,f}(N,F_f),\\
[(1-\mathcal T_e)\gamma_e]_1+\Delta_F N
&=\mathcal T_1(\rho_fN-\gamma_{0,f})+\Gamma_c(N)-T\Gamma_f(N),\\
\Gamma_a(N)&=(\gamma_{e,a})_1-g_{2,a}(N,F_a),\qquad a=f,c .
\end{aligned}
\]
This is \eqref{e:e-transfer} with $N$ fixed, followed by subtraction of the disconnected terms at the two ends. It holds for both $N^\Sigma$ and the modified representative below.
In particular the same $\Gamma_1$ occurs here and in \eqref{e:nW}. Its projections under $p_0(1-T)$ and $p_0L_{\rm fr}$ both vanish. This calculation does not drop the weight-zero part of $\gamma_0$.

\subsection{The additional multiplier}
For an independent summed input $z$ of degree two define
\begin{equation}\label{e:Sz}
\begin{aligned}
X_z&=F_\Sigma(z)_2,\quad c_z=c_\Sigma(z)_2,\quad \beta_z=I y(z)_2,\\
S_z^p&=-\partial_F\fC_{\beta_z}+\mathcal J_F X_z,\qquad
(D_z^*,e_z^*)=\mathbb G_0^{-1}(-S_z^p,0).
\end{aligned}
\end{equation}
In the source $\fC_{\beta_z}$ retain the neighbouring horizontal row. The odd parity of $\beta_z$ in \eqref{e:leftlaw} gives
\begin{align*}
\rho_{\partial_F\fC_{\beta_z}}
&=\{\phi,\beta_z\}-g_2(\fC_{\beta_z},F),\\
\rho_{S_z^p}
&=-\{\phi,\beta_z\}+\Delta_F X_z+
g_2\big((1-\mathbf T_2)X_z+\fC_{\beta_z},F\big)\\
&=-\{\phi,\beta_z\}+\Delta_F X_z-g_2(\mathbf I c_z,F).
\end{align*}
The last step uses the activity equation, since $g_2$ depends on the supports. For $N^\Sigma$ the corresponding first row of \eqref{e:Nsum} gives $S_h$ in place of $-\mathbf I c_z$. Its term $g_2(S_h,F)$ enters exactly the derivative of the ratio in \eqref{e:Se}. Hence by \eqref{e:Xpt},
\[
\rho_{S_*}=([S_e]_e/Z_e)_1+I\dot c-\{\phi,\beta\}+\Delta_F N^\Sigma .
\]
Only after this variation put
\[
\begin{aligned}
r^\flat&=B_0(q^V v+q^d),\quad z=r-r^\flat,\qquad
N^\flat=N^\Sigma-X_z,\qquad \beta^\flat=\beta-\beta_z,\\
S_*^\flat&=S_*-S_z^p,\quad
(D_*^\flat,e_*^\flat)=\mathbb G_0^{-1}(-S_*^\flat,0),\\
n^\flat&=\rho_{N^\flat}-\gamma_0,\qquad
\Gamma^\flat=(\gamma_e)_1-g_2(N^\flat,F).
\end{aligned}
\]
Subtraction gives two useful identities,
\begin{equation}\label{e:flatstar}
\begin{aligned}
\rho_{S_*^\flat}&=([S_e]_e/Z_e)_1+I\dot c
-\{\phi,\beta^\flat\}+\Delta_F N^\flat+g_2(\mathbf I c_z,F),\\
(1-\mathbf T_2)N^\flat+\fC_{\beta^\flat}&=S_h+\mathbf I c_z .
\end{aligned}
\end{equation}
Equivalently, insert $N^\flat,\beta^\flat$ directly in the preceding ratio formula for $S_z^p$. The second line contributes $g_2(S_h+\mathbf I c_z,F)$. Its $S_h$ part is already in the point coefficient of $[S_e]_e/Z_e$. Exactly one copy of $+g_2(\mathbf I c_z,F)$ remains.
We next prove that the added term is small and identify exactly which other terms may be changed simultaneously.

The difference in the paired reading of \eqref{e:read1} after the replacements is
\[
U_u z=\Lambda
\binom{\mathscr A_s\big(-\{\phi,\rho_{X_z}\}
+\ell(-g_2(X_z,F)+\rho_{D_z^*})\big)}
{e_z^*}.
\]
Here $v_{\rm pt},K_1,W_1$ are held fixed. Consider also $z\mapsto c_z$ and the fixed coefficient tests of $\ell\rho_{X_z}$ and of the ratio of $(\mathbf T_2-1)X_z-\fC_{\beta_z}$. Only the weights $1,0$ in the former and $0$ in the latter will be read. We claim that all these maps satisfy \eqref{e:test-van}. For the operator norm, use the two bounded solves in \eqref{e:Sz}, \eqref{e:ptbounds} and one common site for a bracket. Move $\ell$ onto the test and the final kernel. A variation at a fixed $z$ replaces each inverse $G^{-1}$ by $-G^{-1}\dot G G^{-1}$ and differentiates the two-point term on its original support. This costs $p(s)$, with an additional factor $(1+r_\gamma)^a$ when a coefficient at relative distance $r_\gamma$ is extracted.

For the second estimate take $i w=(x,y)$ in the algebraic harmonic subbundle. At zero frequency the sum of the horizontal and vertical differentials vanishes on $x,y$. Substitution in \eqref{e:g-sol}, with the entire neighbouring row, gives
\[
\begin{aligned}
U&=s_\nu(0)y=0,\qquad U_2=\delta y_1+s_{\nu,{\rm vert}}(0)y_2=0,\\
X_{iw,[0]}&=\mathbf I(x-\bar S_{M_0}U)_2=\mathbf I x_2,\\
c_{iw,[0]}&=((M_0-1)x-\bar N_{M_0}U)_2=0,\\
\operatorname{wt}(\rho_{X_{iw},[0]})&=2,\qquad
\operatorname{wt}(\beta_{iw,[0]})=1 .
\end{aligned}
\]
Here $s_{\nu,{\rm vert}}(0)$ is the component of $s_\nu(0)$ preserving horizontal degree. We write $\bar N_{M_0}=\sum_j\alpha_j M_0^j$ and $\bar S_{M_0}=\sum_j\alpha_j\sum_{k<j}M_0^k$ for the frozen transfer $M_0$. The identity $\bar N_{M_0}-\bar S_{M_0}(M_0-1)=1$ proves the two solution formulas. In particular the vertical term alone would give a spurious contribution from $\delta y_1$.
The coefficient tests vanish by these weights. In $U_u$ both terms preceded by $\ell$ are killed by $p_0L_{\rm fr}$. The first bracket requires weight one. In the second component use $\Delta_F X_{iw}=C_T(P,\rho_{X_{iw}})+(T-1)g_2(X_{iw},F)$ at leading order, since $Y$ has zero leading term. The $T-1$ part vanishes and the remaining bracket and covariance require weight zero. Thus both components vanish. The leading calculation is an identity for all the parameters. Differentiating the substituted equations and using the same one-displacement bounds costs $p(s)u\|w\|_{C^l}$, or $p(s)u^{1/8}\|w\|_{C^l}$ if the continuous comparison of $L^\flat$ is used. In the $c_z$ component \eqref{e:edgeJ} contributes only its small second summand. This proves the claim.

In detail, let $h^p$ be the trial solution from the frozen equation and let $E_p$ be its lift. In each of the two solves separate the discrepancy in \eqref{e:edgeJ} first. For the rest use, at fixed input,
\[
\begin{aligned}
R&=f-\mathbb G E_p h^p,&
\dot R&=\dot f-\dot{\mathbb G} E_p h^p-\mathbb G (E_p h^p)^{\boldsymbol{\cdot}},\\
\frac{\dd}{\dd s}(\mathbb G^{-1}R)
&=\mathbb G^{-1}(\dot R-\dot{\mathbb G}\,\mathbb G^{-1}R).
\end{aligned}
\]
The differentiated frozen equation cancels the constant terms of $\dot R$. Each remaining term contains a displacement, a background difference or the second summand of \eqref{e:edgeJ}. For a bilinear expression use $B(x,y)-B(x_0,y_0)=B(x-x_0,y)+B(x_0,y-y_0)$ after differentiating, with the derivative on one entry or on the kernel. The resulting bound before the final projection is $p(s)\omega_\gamma u\|w\|_{C^l}$, in the indicated tests. Here $l$ covers one extra derivative for the frozen output. The same proof applies to $\mathcal G_s$ on a fixed independent column in \eqref{e:QG}. This argument uses no derivative of a value remainder. Apply Lemma~\ref{l:removek} to all three tests with this common $l$, and apply the bounded test $v\mapsto g_2(\mathbf I v,F)$ to the multiplier estimate. It follows that
\begin{equation}\label{e:replace}
U_u z\doteq_d0,\qquad c_z\doteq_d0,\qquad
g_2(\mathbf I c_z,F)\doteq_d0
\end{equation}
in the indicated tests. In particular \eqref{e:Gamma} may now be used with $N^\flat,\Gamma^\flat,n^\flat$. We have kept the actual $F(v_{\rm pt})$ in \eqref{e:read1}.

\subsection{From local tests to moment estimates}
Choose $m$ to bound the degree and number of legs. Apply \eqref{e:sharedlambda} to a polynomial $H$ and to the weak remainder with the same scales at all sites. In ordinary dimension $D$ per site,
\begin{equation}\label{e:testcoef}
[Y^\alpha\vartheta]H=\mathcal B_{\alpha,\vartheta}H,\qquad
\lambda\partial_\lambda\phi_\lambda=-D\phi_\lambda-Y\cdot\nabla\phi_\lambda.
\end{equation}
The second expression has integral zero. It gives the variation of one density under a change of unit. In a translation sum fix one tested leg at the origin. Terms missing it give zero. Divide the constant term by the period area.

The choice of the orders is important. Fix the maximal number of legs, including the marked and dual ones. Work back from the two final harmonic readings through the bracket, one connected covariance and the inverse in \eqref{e:momentU}. Choose the largest of the resulting position moments $l$ and retain one more moment for the unsplit errors. The smoothing order in \eqref{e:test-van} is chosen separately. Only now fix the polynomial growth exponent $a$ and the smallest available positive power $\delta_0$.
Use the absolute coefficient norm $|\cdot|_l$ with weight $(1+r_\gamma)^l$ for relative diameter $r_\gamma$, including the point if present. Suppose a difference $U$ of value columns has $|U|_{l+1}\le p(s)d_o$ and its coefficients have
\[
U_\gamma=E_\gamma\dot o+b_\gamma,\qquad
\begin{pmatrix}\|E_\gamma\|+\|\dot E_\gamma\|\\ |b_\gamma|\end{pmatrix}
\le p(s)u^{\delta_0}(1+r_\gamma)^a\binom1{d_o}.
\]
For $\chi=1$ near zero, supported in $[0,2]$ on the half-line, split at $\chi_\gamma=\chi(u^\eta r_\gamma)$, with $\eta=\delta_0/[2(2m+a+l+1)]$. Use $E'_\gamma=\chi_\gamma E_\gamma$ and $b'_\gamma=\chi_\gamma b_\gamma+(1-\chi_\gamma)U_\gamma$. Since $\dot\chi_\gamma$ is bounded and at most $C(1+r)^{2m}$ positions have diameter at most $r$,
\begin{align*}
|E'|_l+|\dot E'|_l&\le p(s)u^{\delta_0-\eta(2m+a+l)},\\
|b'|_l&\le p(s)u^{\delta_0-\eta(2m+a+l)}d_o+C u^\eta |U|_{l+1}.
\end{align*}
Thus $U\doteq_d0$ in the required moment norm. The same argument applies with $\rho$ throughout in place of $d_o$. It never divides by the error at the point in question.

\subsection{Frozen equations with relative errors}
In the following computations write $L=L_{\rm fr}$, $f_+=(i_W o_w)_1$, $u_0=(i_Ao_p)_0$. Subscripts on summed polynomials denote central weights. For the independent column $W_s(v)$ put $f_s(v)=\rho_{W_s(v)}$. We need, in each test,
\begin{equation}\label{e:fvfree}
f_s(v)=i_Wv_w+O_{1,*}(u)|v|,\qquad
Xf\doteq_d i_W\dot o_w+\Gamma_o^{\rm rat} i_W o_w .
\end{equation}
Indeed for the frozen coefficient $a$ and the remaining multiplier $c'$ the summed equations give $c'=(M_0-1)a$ and $\bar N_{M_0}a-\bar S_{M_0}c'=v_w$ in the critical quotient, with $\bar N_{M_0}=\sum_j\alpha_j M_0^j$ and $\bar S_{M_0}=\sum_j\alpha_j\sum_{k<j}M_0^k$. Thus
\[
(\bar N_{M_0}-\bar S_{M_0}(M_0-1))a
=\sum_j\alpha_j\big(M_0^j-(M_0^j-1)\big)a=a=v_w,\quad c'=0 .
\]
On the complement use the frozen inverse. This calculation takes place after summation. Differentiating the rooted equation with $v$ fixed and substituting its frozen solution once more gives the first estimate in \eqref{e:fvfree}.
More explicitly, with $V_j=M_0^j-S_{M_0,j}(M_0-1)=1$, the part of the derivative of the last row due to the change of widths is
\[
\sum_j\dot\alpha_j V_j a=\Big(\sum_j\dot\alpha_j\Big)a=0,\qquad
\left\|\sum_j\dot\alpha_j R_j\right\|
\le \Big(\sum_j|\dot\alpha_j|\Big)\max_j\|R_j\| .
\]
The second estimate applies to one average at a time. In \eqref{e:bound-square} keep the same widths on the two sides of the comparison \eqref{e:root-approx}. For example, with $B_i=\Pi S_{M,i}\mathrm d_u J_u$ and $q_j(Y)=A_{*,j}V-(S_{M,j}-1)c$, the last term of $C_sY$ is
\[
\begin{aligned}
\sum_{i,j}\alpha_i\alpha_j B_i q_j(Y),\qquad
E B_i^p q_j^p-B_iq_j E
&=(E B_i^p-B_i E)q_j^p+B_i(E q_j^p-q_j E).
\end{aligned}
\]
Use the coefficient restoration $E$ on the relevant space at each step. Each difference on the right applied to the corresponding smooth column has the factor $u$ by \eqref{e:pol-inter} and \eqref{e:subre}. This holds for both choices at both positions. Hence a derivative of either weight preserves $O_*(u)|v|$. The radius choices obey the same rule with an extra factor $C_Lq^5$, absorbed in $O_*$. Put $\mathcal R=b_\#-E b_\#^p+(E\mathcal G_\#^p-\mathcal G_\# E)Y_\#^p$, retaining the solution of the averaged equations. At fixed $v$,
\[
\begin{aligned}
\dot Y_\#^p&=(\mathcal G_\#^p)^{-1}(\dot b_\#^p-\dot{\mathcal G}_\#^pY_\#^p),\\
(\mathcal G_\#^{-1}\mathcal R)^{\boldsymbol{\cdot}}
&=\mathcal G_\#^{-1}
\big(\dot{\mathcal R}-\dot{\mathcal G}_\#\mathcal G_\#^{-1}\mathcal R\big).
\end{aligned}
\]
The first line has coefficient $C^1$ norm $O_*(1)|v|$ by Lemma~\ref{l:polG}. The differentiated comparison in \eqref{e:root-approx} therefore gives $\|\mathcal R\|+\|\dot{\mathcal R}\|=O_*(u)|v|$. Proposition~\ref{p:hit} gives that bound for the second line as well. Only the first equality with $V_j$ above uses the horizontal quotient.
In particular $c'=0$ is an assertion in the frozen horizontal quotient only. For a moving test $\mathcal B_s$ use the exact product rule at fixed original field,
\[
\mathcal B_s Xf=\mathcal B_s f_s(\dot o)
+\Bigl[\frac{\dd}{\dd s}\{\mathcal B_s f_s(v)\}
-\dot{\mathcal B}_s f_s(v)\Bigr]_{v=o}.
\]
Inside the brackets hold $v$ fixed. On a monomial $u^bY^\alpha$ with $Y=(y-p)/u$ the derivative at fixed $y$ gives the factor $b-|\alpha|$. Here $b$ comes from differentiating $u^b$. On the frozen ratio at fixed $v$ the change of field units, including the ordinary dual factor in \eqref{e:fixed-der}, gives $\Gamma_o^{\rm rat}$, since the volume factors cancel. The first estimate of \eqref{e:fvfree} bounds the error in the brackets by $O_*(u d_o)$ in a fixed test. The first term outside the brackets supplies the coefficient of $\dot o$, with the same one-derivative bound on its error as in that estimate.

Let $n$ and $\beta^0$ denote the frozen parts of $n^\flat,\beta^\flat$. Separate each into a term linear in $v=\dot o$ and a value term, written with superscripts $v,d$. From \eqref{e:nW} at order zero and \eqref{e:Nsum},
\[
\ell n_b=X f-\{f,k_b\},\qquad
(\mathbf T_2-1)N^\Sigma-\fC_{\beta}=-S_h .
\]
On independent inputs $D_\circ B_0q^V=f_*-i\mathfrak r$ since $D_\circ f_*=0$ and $D_\circ$ commutes with its Laplacian. The two components of $i\mathfrak r$ have weights three and two. The leading summed column of $\zeta(v)$ is killed by $L$ and $T-1$. Consequently
\begin{equation}\label{e:vn}
L n^v_1=(i_W v_w)_1,\quad L n^v_0=0,\qquad
(T-1)n^v_0-L(\beta^0)^v_0=(i_Av_p)_0.
\end{equation}
The plus sign is from $(\mathbf T_2-1)X_z-\fC_{\beta_z}=\mathbf I c_z$. For the values, subtract \eqref{e:vn} after applying \eqref{e:replace} at each tested position.
To display the cancellation in \eqref{e:g2cancel}, set $f_0=i_Wo_w$, $a_0=i_Ao_p$ with all their central weights, and $\gamma=\gamma_{0,[0]}$. Before taking weight zero, the left and right value terms of the second equation at the retained order are respectively
\[
\begin{aligned}
V_{\rm left}&=(T-1)(n^d+\gamma)-L(\beta^0)^d,\\
V_{\rm right}&=\mathcal A_{h_\circ}a_0+(T-1)\gamma
+C_T(f_0,k)-C_J(f_0)-\{f_0,b_0\}.
\end{aligned}
\]
Cancel $(T-1)\gamma$ in $V_{\rm left}-V_{\rm right}$. The last three terms have odd weight since $k,j,b_0$ have weight zero. Only at weight zero do we use the last equation in \eqref{e:vn} to cancel the independent terms. In the other equation use \eqref{e:fvfree}. Thus
\begin{equation}\label{e:dn}
L n^d_1\doteq_d\mathcal A_k f_+,\quad L n^d_0\doteq_d0,\qquad
(T-1)n^d_0-L(\beta^0)^d_0\doteq_d\mathcal A_{h_\circ} u_0 .
\end{equation}
The value columns in these differences have every required fixed moment bounded by $p(s)d_o$. The estimate after \eqref{e:testcoef} therefore applies to the differences themselves.

\subsection{The two point equations}
We use the first column at $z=1$, with $P=I\eta$, $\eta\in\HH^r$ of norm one. For a fixed $l\ge1$ large enough for all the following tests, set $\tau=u^{1/(16l)}$ and $\delta=1/(32l)$. By \eqref{e:point-w} and \eqref{e:dyadicK},
\begin{equation}\label{e:xyfree}
\begin{aligned}
(x_*,y_*)&=\mathcal I M_r(\eta,0)+K_\tau(u^{-1}D^2J)(\eta,0),\\
\|(x_*,y_*)\|_{C^l}&\le p(s)\tau^{-l}\rho,\quad
\|DJ(\eta,0)-(x_*,y_*)\|_\infty
\le p(s)(u^{1/8}+\tau)\rho,\\
\widehat q&=(x_*,y_*)+O_*(u^\delta\rho),\qquad
\cP(x_*,y_*)=M_r(\eta,0).
\end{aligned}
\end{equation}
Indeed the cost of the change of coordinates on the smoothed column is at most $p(s)u^{1/8}\tau^{-l}\rho$. Thus the leading term of $V$ is $I y_*$. Here and below the smoothing is used on values only.

To find the polynomial $q$ representing $\varphi$ to this accuracy, write
\[
\varphi=\rho_{F(DJ)}+
\rho_{\operatorname{pr}_1\mathbb G_0^{-1}(E_F,0)}+g_2(W,F).
\]
The first term gives $I x_*$. In the second term form all three products in \eqref{e:point-ward} on the original supports. Each contains one factor of size $p(s)d_o$. Apply \eqref{e:edgeJ} and the fixed-point inverse before using \eqref{e:point-cov}. The resulting polynomial, including the last summand, has $|q|_j\le p(s)\rho$ for every required $j$. In a weak test of $\ell\varphi$, integrate the final derivative against the test and the last kernel of the other root. When both inputs change, use $ab-a'b'=(a-a')b+a'(b-b')$. Only one smoothed norm from \eqref{e:xyfree} is then needed in each error. Hence in these tests
\[
\varphi=q+O_*(u^\delta\rho),\qquad
\ell\varphi=Lq+O_*(u^\delta\rho),\qquad L=L_{\rm fr}.
\]
Write $q_j$ for the part of weight $r+j$, $c_0=(I y_*)_r$ and $\langle\cdot\rangle=\cP p_0$. The two rows of \eqref{e:xyfree} and the definition of $G_s$ give
\begin{equation}\label{e:qproj}
Lc_0=0,\quad
\langle c_0\rangle=K_r\eta+O_*(u^\delta\rho),\qquad
\langle q_1\rangle=(P_r+G_s)\eta+O_*(u^\delta\rho).
\end{equation}
In \eqref{e:point-ward} the leading term of $-\fC(V)$ has ratio $-LIy_*=0$. Also $Y_{[0]}=0$ and $TP=P$. Adding $(1-T)g_2(W,F)_{[0]}$ cancels the last term in \eqref{e:point-cov}. Finally $\partial_{\!B}^2Z_e=0$ implies $\ell_e f_e=0$, so $\ell\varphi=-\{\phi,f\}$. Taking weights now gives
\begin{equation}\label{e:qeq}
\begin{array}{ll}
(1-T)q_1=C_T(P,f_+),& Lq_1=-\{P,f_+\},\\
(1-T)q_0=-\{P,u_0\},& Lq_0=0
\end{array}
\qquad\bmod O_*(u^{\delta'}\rho).
\end{equation}
Here $\delta'>0$ can be smaller than $\delta$. Use \eqref{e:testcoef} with $E_\gamma=0$ and the next higher moment of the difference. This proves \eqref{e:qeq} in each required moment norm.

\subsection{Projection on the harmonic columns}
Let $(B_x^\flat,e_*^\flat)$ denote the pair in \eqref{e:read1} with $(n_b,\Gamma_1,D_*,e_*)$ replaced by $(n^\flat,\Gamma^\flat,D_*^\flat,e_*^\flat)$. In the subscript $[0]$ take the leading terms of the value and independent columns separately. We have
\begin{equation}\label{e:pair}
\Lambda(B_x,e_*)\doteq\cP(B_x^\flat,e_*^\flat)_{[0]}.
\end{equation}
The first change is \eqref{e:replace}. For the remaining comparison consider \eqref{e:Sstar}. In the independent column use $B_0q^V$ in \eqref{e:Sz}, keeping $-\zeta$ in the lift of $N^v$. The only other independent terms are the two with $U^v$. Apply the comparison on the original supports and solve for $D_*^\flat,e_*^\flat$. The coefficient and its variation have errors bounded by $\eps(s)$ since the differentiated inverse inserts just one $\dot{\mathbb G}_0$ between two inverses. The factor $Y$ in the second term with $U^v$ has the same small bound with one variation. In the value column apply \eqref{e:xyfree} to $W_1,c$ and \eqref{e:kpoint} to $k'_b$. All terms containing $K_1$ or $y_1$ already have a value factor $W,L_K,W_1$ or $c$. In the three-root products use \eqref{e:three-real} before comparing. One weak action of $\ell$ or one variation of the test costs at most $p(s)$ on the final kernel. Finally $\Lambda-\cP$ costs $p(s)u^{1/8}\tau^{-l}$ on the resulting smooth columns. This proves \eqref{e:pair}, without estimating the derivative of the whole of $S_*$.

\begin{lemma}\label{l:tworows}
For $0\le r\le n$ take the first column at $z=1$ and a unit vector $\eta\in\HH^r$. With $P=I\eta$, the polynomials of \eqref{e:vn}--\eqref{e:qeq} and the projection in \eqref{e:pair}, the measured derivatives satisfy
\begin{equation}\label{e:two-rows}
\begin{aligned}
(P_r+G_s)A\eta
&\doteq (\dot P_r+\dot G_s)\eta+
\langle\mathcal A_k q_1-\{f_+,k'\}-\{P,n_1\}\rangle,\\
K_r A\eta&\doteq \dot K_r\eta+\cP e_{*,[0]}^\flat ,
\end{aligned}
\end{equation}
\begin{equation}\label{e:scale-row}
\begin{aligned}
\cP e_{*,[0]}^\flat&\doteq
\langle\mathcal A_{h_\circ} c_0+\mathcal R\rangle,\\
\mathcal R&=\{P,(\beta^0)_0\}-C_T(P,n_0)-\{u_0,h'\}\\
&\qquad +C_T(q_0,k)-C_J(q_0)-\{q_0,b_0\}.
\end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
For the term involving $\dot{\mathscr A}_s$, hold the coefficients of $q$ fixed at the chosen parameter. Denote by $Q_s$ this same polynomial in actual units. In the frozen test of step $j$ the scale factor is one at the critical weight. Common tangent translation has generator $\sum_i\partial_{Y_i}$, which kills both $q$ and $\Gamma_o^{\rm rat} q$. Hence its heat average acts as the identity. The two step weights $\alpha_j$ sum to one. Thus,
\[
\begin{aligned}
\mathscr A^{\rm fr}_{s,j} Q_s&=p_0 q,\qquad
\sum_j\dot\alpha_j\,p_0 q=0,\\
-\cP(\dot{\mathscr A}_s\varphi)_{[0]}
&=\cP\sum_j\alpha_j\mathscr A^{\rm fr}_{s,j}\dot Q_s
=\langle\Gamma_o^{\rm rat} q_1\rangle .
\end{aligned}
\]
By $v_{\rm pt}=v_A+O_*(u)$ the last term of $B_x$ has projection $-G_s A\eta+O_*(u d_o)$. The terms preceded by $\ell$ have zero leading projection. Multiply \eqref{e:read1} by $\Lambda$ and use \eqref{e:dvpt}, \eqref{e:dmeasured} and \eqref{e:pair}. This gives both identities in \eqref{e:two-rows}.

To compute the scale row, first verify the independent column of \eqref{e:pair} directly. Put $R_0^v=B_0q^Vv$, $N^{v,\flat}=X_{R_0^v}-\zeta(v)$ and $\beta^{v,\flat}=\beta_{R_0^v}$. With $\Delta_2=1-\mathbf T_2$ we have
\[
\Delta_2\zeta(v)=\mathbf P(U^v)-\mathbf I c_*(v),\qquad
\Delta_2 X_{R_0^v}=-\fC_{\beta^{v,\flat}}-\mathbf I c_{R_0^v}.
\]
Insert both in \eqref{e:Sstar}. The term $-\rho_{\partial_F\mathbf P(U^v)}=g_2(\mathbf P(U^v),F)$ cancels the contribution of $-\mathbf P(U^v)$ from $\Delta_2 N^{v,\flat}$. This gives
\begin{equation}\label{e:two-mult}
\begin{aligned}
\rho_{S_*^{v,\flat}}
&=[C_Y,\mu_{U^v}]1-\{\phi,\beta^{v,\flat}\}
+\Delta_F N^{v,\flat}\\
&\quad+g_2\big(\mathbf I(c_*(v)-c_{R_0^v}),F\big).
\end{aligned}
\end{equation}
By $D_\circ R_0^v=f_*v-i\mathfrak r v$ the leading multiplier difference is the second top component of $i\mathfrak r v$. It has central weight two. The product with the point input has weight $r+2$, so its component of weight $r$ vanishes, also after varying at fixed $v$. The comparison error has the bound with one variation used in \eqref{e:pair}. No small norm of this multiplier is needed. For the actual source \eqref{e:flatstar} instead contains $c_z$ with $z=r-r^\flat$ in the notation of that equation. Here we use \eqref{e:replace}. These are two calculations of the same reading.

Apply $p_0$ to the first row of $\mathbb G_0(D_*^\flat,e_*^\flat)=(-S_*^\flat,0)$ at leading order. Since $p_0(1-T)=0$ and $p_0 I=1$,
\[
\cP e_{*,[0]}^\flat\doteq
-\langle\rho_{S_*^\flat,[0]}\rangle .
\]
We evaluate the source before negating it. In \eqref{e:flatstar} and \eqref{e:Se} first combine the two derivatives,
\[
(-\dot U_e)_1+I\dot c
=-\dot I c+[C_{\dot Y},\mu_U]1+[C_Y,\mu_{\dot U}]1 .
\]
The second term and the value part of the third are $O_*(u d_o)$. In the third, $U^v$ has coefficient $O_{1,*}(u)$ because it is multiplied by $Y$. The first gives $-\Gamma_o^{\rm rat} c_0$ in the required weight. The bracket with $j_e+\mathcal T_e k_e$ contributes $\{c_0,h_\circ\}+\{u_0,h'\}$ by \eqref{e:A-k}. The term $\{f_e,b\}$ gives $\{q_0,b_0\}$.

For the transfer of the measure, \eqref{e:Gamma} and \eqref{e:replace} give
\begin{align*}
\left\langle\left([(1-\mathcal T_e)\gamma_e]_1+
\Delta_F N^\flat\right)_{[0]}\right\rangle
&\doteq \left\langle C_T(P,n_0)+(1-T)\Gamma^\flat_{[0]}\right\rangle
=\langle C_T(P,n_0)\rangle .
\end{align*}
Here the parts with $Y$ and $g_2(\mathbf I c_z,F)$ are negligible in the sense of $\doteq$. The remaining multiplier gives $-\{P,(\beta^0)_0\}$. Finally, in $C_{J,e}(f_e)-C_{T,e}(f_e,k_e)$ the coefficient taken from $f_e$ gives $C_J(q_0)-C_T(q_0,k)$. Every other term contains the summed $i_W o_w$ of odd central weight and the point input of weight $r$, hence has weight different from $r$. Apply this argument to the covariances with their separated parts already subtracted. In particular
\[
C_J(v)=J^\circ v-(-1)^{|v|}(Tv)j,\qquad
C_J(q_0)=J^\circ q_0+(Tq_0)j .
\]
The last sign uses the point letter in the parity of $q_0$. Taking the negative of the projected source gives \eqref{e:scale-row}.
\end{proof}

\section{Propagation and detection}\label{s:propagation}
Removing the complementary coefficients in Lemma~\ref{l:tworows} gives a differential equation for the corrected point matrix, \eqref{e:prop}. The commutator in this equation controls only part of the error. To detect the two endomorphism components, we pair the negative volume form with the positive one and then with a derivative of the positive one. The first pairing gives \eqref{e:r0}. It is needed to bound the second pairing on the image of the differential in \eqref{e:boundC}. The two output rows then give \eqref{e:ends}.

\subsection{An identity on the complementary space}
We now eliminate the noncritical coefficients from \eqref{e:two-rows} and \eqref{e:scale-row}. We do this on the errors of the equations. Set $D_0=1-T$, let $\Pi=I p_0$ at a point and $\Pi=i p_2$ for a sum, and put
\[
U_0=D_0^{-1}(1-\Pi),\qquad D_0U_0=U_0D_0=1-\Pi,\quad
U_0L=LU_0,\quad U_0\Pi=\Pi U_0=0 .
\]
Here $p_2$ takes the critical sum modulo total differences. The inverse has the following interpretation on the moment spaces. On each lower weight $a<2$ of the sum use $(1-b_*^{2-a})^{-1}$, with $b_*$ the block factor. On the decaying weights use $\sum_{m\ge0} T^m$. For each required $j$ the free estimate at $B=b_*^m$ gives
\begin{equation}\label{e:momentU}
|T^m(1-\Pi_{\le}) v|_j
\le C(1+m)^c b_*^{-m/2}|v|_{j'},\qquad
|U_0v|_j\le C_j |v|_{j''}.
\end{equation}
Here $\Pi_{\le}$ includes the lower weights. In the estimate of the diameter use the distance of each output position from the input position divided by $B$, whose row moments are bounded. This charges the input diameter divided by $B$ and the row moments. Common translation removes the constant covariance in the Wick change. At a point the root is included in the diameter. In the bracket one common site fixes the sum. In $C_T(v,k)$ or $C_J(v)$ the disconnected terms cancel, leaving either a kernel meeting $v$ or a conditional contraction across the two supports. Summing the relative displacement with the corresponding absolute row moment bounds these operations by a fixed higher moment as well.

Suppose that $\alpha L=0,\ \beta L=\alpha D_0+r_2$ for two linear functionals. For $E=D_0 x+L y$,
\begin{equation}\label{e:albe}
\begin{aligned}
\beta U_0 E&=\beta(1-\Pi)x+\alpha(1-\Pi)y+r_2 U_0 y,\\
\beta x+\alpha y&=\beta\Pi x+\alpha\Pi y+\beta U_0 E-r_2 U_0 y .
\end{aligned}
\end{equation}
The identity itself only uses the second relation. If $r_2=0$ and $L\kappa+\kappa L=\Pi$ in both degrees with $D_0\kappa=\kappa D_0=0$, then
\begin{equation}\label{e:albe2}
\beta x+\alpha y=(\beta U_0+\alpha\kappa)E+\beta\kappa Lx,
\end{equation}
since $\beta L\kappa=0=\alpha L\kappa$ and $\kappa Ly=\kappa E$. When $x=0$ the homotopy is needed only on $y$.

\subsection{The sum}
Fix the linear primitives in the free critical sum
\begin{equation}\label{e:ab-prim}
\begin{gathered}
La=f_+,\qquad Lb=-u_0,\qquad Ta=a,\quad Tb=b,\\
\mathfrak B\eta=\langle\{P,a\}\rangle,\qquad
\mathfrak D\eta=\langle\{P,b\}\rangle .
\end{gathered}
\end{equation}
The degrees before adding the horizontal degree are $0,-1$ and the central weights are $1,0$ for $a,b$, respectively. Choose them on the finite free table and apply the invariant lift. The preimages have three and two legs before Wick ordering. Indeed the closed classes $f_+,u_0$ have complete horizontal descents, and their weights $1,0$ differ from their total degrees $3,2$. The free contraction preserves the number of legs.

We also need the contraction on the top horizontal component alone. Keep the four phases and the original reflection until taking the final value. The three pairs (degree, central weight) in question are
\[
(0,1),\qquad(0,0),\qquad(-1,0).
\]
For a closed top component $\xi_2$ solve $L\xi_2=-d_{\rm h}\xi_1$. The coefficients of $L\xi_1$ have positive degree $g+2$, where $g$ is the degree of $\xi_2$. The possible horizontal classes, constants and $\dd_{\rm h}X$, are absent at this degree and weight. The next constant obstruction also vanishes. In the quotient without free legs, the ordinary antisymmetric area term at $g=0$ has trivial rotation character and is removed by the original reflection. At $g=-1$ the charge forces an odd leg if there is no multivector. Thus the class lifts to a closed total element. Its central weight would have to equal $g+2$ in cohomology, which excludes all three pairs. The finite contraction gives $\kappa=i k_{\rm alg}p_2$ with $L\kappa+\kappa L=\Pi$ on these blocks. Retain degree $-2$ for the last preimage.

The BV rule for $LP=0$, $TP=P$ gives
\begin{equation}\label{e:cTL}
\begin{aligned}
L\{P,v\}&=-\{P,Lv\},\\
C_T(P,Lv)&=LC_T(P,v)+D_0\{P,v\}+\{P,(T-1)v\}.
\end{aligned}
\end{equation}
Consequently $\alpha v=\langle\{P,v\}\rangle$ and $\beta v=-\langle C_T(P,v)\rangle$ satisfy $\alpha L=0$, $\beta L=\alpha D_0$. Set
\[
z=n_1-\dot a-\mathcal A_k a,\qquad
x=n_0,\qquad y=(\beta^0)_0-\dot b-\mathcal A_{h_\circ} b .
\]
Use $Lk=Lh_\circ=l_0+O_*(u)$, where $l_0$ is the unit variation of the free density, and $h_\circ=k+L b_0+O_*(u)$. Commuting $L$ past $\mathcal A_c$ costs a bracket with $Lc-l_0$, here on $a,b$ of size $O_*(d_o)$. By \eqref{e:vn} and \eqref{e:dn},
\[
\begin{aligned}
Lz&\doteq_d\dot f_++\mathcal A_k f_+-\dot f_+-\mathcal A_k f_+=0,\qquad Lx\doteq_d0,\\
D_0x+Ly&\doteq_d-\dot u_0-\mathcal A_{h_\circ}u_0+
\dot u_0+\mathcal A_{h_\circ}u_0=0 .
\end{aligned}
\]
Use \eqref{e:albe2} first on $(0,z)$ and then on $(x,y)$. This gives
\begin{equation}\label{e:summedz}
\langle\{P,z\}\rangle\doteq_d0,\qquad
\langle\{P,y\}-C_T(P,x)\rangle\doteq_d0 .
\end{equation}
The split after \eqref{e:testcoef} can break invariance under common translation of the tangent variables. Apply \eqref{e:albe2} to the whole equation difference first. For a fixed harmonic input and one real coordinate of the harmonic output, its right side is a fixed linear functional $\Phi$ of $(E,Lx)$ on the invariant subspace of the position moment space. It is bounded in the ambient moment norm by \eqref{e:momentU} and the bracket and covariance estimates. All its maps use the free table. By Hahn--Banach, fix one norm-preserving extension $\bar\Phi$ to the full coefficient space. For $U=(E,Lx)$ and the cutoff of \eqref{e:testcoef},
\[
\Phi U=(\bar\Phi E')\dot o+\bar\Phi b',\qquad
(\bar\Phi E')^{\boldsymbol{\cdot}}=\bar\Phi\dot E'.
\]
On each compact parameter interval $E'$ uses only finitely many positions. The two bounds there give $\doteq_d$ on each of the finitely many coordinates. We need no homotopy identity on the extended space.

\subsection{The point}
Put $\ell_c=p_0\mathcal A_c$ for $c=k,h_\circ$, and
\[
j_* v=p_0\big(C_T(v,k)-C_J(v)-\{v,b_0\}\big).
\]
We claim $\ell_c L=O_*(u)$ and $j_*L=\ell_{h_\circ}D_0+O_*(u)$ in fixed moment norms. The first follows from $p_0L=0$ and the preceding commutator. To obtain the second, apply \eqref{e:dilfree} to $vZ_{\rm f}$ for an even $v$. Write $\Gamma_o^{\rm rat}$ for the induced action on ratios and $l_0=Z_0^{-1}\Gamma_o Z_0$ for the density term. By \eqref{e:unitarea} this choice changes $Lk-l_0$ by at most $O_*(u)$. Now $J^\circ 1=j$ and $l_{0,{\rm c}}=Lj+T l_{0,{\rm f}}$. Suppressing the period subscripts gives
\[
\begin{aligned}
[\Gamma_o^{\rm rat},T]v
&=L J^\circ v+J^\circ L v+T(vl_0)-(Tv)l_0\\
&=L C_J(v)+C_J(Lv)+\{Tv,j\}+C_T(v,l_0),\\
LC_T(v,k)
&=C_T(Lv,k)+C_T(v,Lk)+T\{v,k\}-\{Tv,Tk\}.
\end{aligned}
\]
In the second line the sign of $(TLv)j$ is opposite to that of $L((Tv)j)$ at that term. Subtract the covariance with $l_0$ and use $p_0\{Lv,b_0\}=p_0\{v,Lb_0\}$. With error bounded by $p(s)u |v|_j$ for a fixed $j$,
\[
\begin{aligned}
j_*Lv
&=p_0\big(T\mathcal A_kv-\mathcal A_{h_\circ}Tv-\{v,Lb_0\}\big)\\
&=p_0\mathcal A_{h_\circ}(1-T)v=\ell_{h_\circ}D_0v .
\end{aligned}
\]
For clarity the two uses of \eqref{e:albe} are displayed together.
\[
\begin{array}{ccccc}
x&y&\beta&\alpha&E\\ \hline
q_1-\{P,a\}&-C_T(P,a)&\ell_k&0&D_0 q_1-C_T(P,f_+)\\
q_0&\{P,b\}&j_*&\ell_{h_\circ}&D_0 q_0+\{P,u_0\}
\end{array}
\]
The last column follows from \eqref{e:cTL} and \eqref{e:ab-prim}. By \eqref{e:qeq} its norm is $O_*(u^{\delta'}\rho)$, and $r_2 U_0 y=O_*(u d_o)$ in both rows. Also $p_0 q_0=0$ because the point coefficient in degree $r+1$ has weight $r+1$. On invariant lifts $\ell_c I=A+O_*(u)$ by the same one-leg computation as in \eqref{e:A-k}. Since $A$ commutes with $\cP$, \eqref{e:qproj} gives, for some $\delta>0$,
\begin{equation}\label{e:pointreads}
\begin{aligned}
\cP\ell_k(q_1-\{P,a\})&=A(P_r+G_s-\mathfrak B)\eta+O_*(u^\delta\rho),\\
\cP j_* q_0&=-\cP\ell_{h_\circ}\{P,b\}+A\mathfrak D\eta+O_*(u^\delta\rho),\\
\cP\ell_{h_\circ}c_0&=A K_r\eta+O_*(u^\delta\rho).
\end{aligned}
\end{equation}

\subsection{Combining the two rows}
The input $\eta$ is fixed, and $\dot a,\dot b$ in this subsection are the fixed linear primitives applied to $\dot o$. Since $k',h'$ are odd, the identities $p_0 L\{k',a\}=p_0 L\{h',b\}=0$ give
\[
\langle\{Lk',a\}\rangle=\langle\{f_+,k'\}\rangle,\qquad
\langle\{Lh',b\}\rangle=-\langle\{u_0,h'\}\rangle .
\]
Apply \eqref{e:summedz} and the derivation rule for $\mathcal A_c$ on brackets, then \eqref{e:A-k}. For the first row
\begin{align*}
&\langle\mathcal A_k\{P,a\}-\{f_+,k'\}-\{P,n_1\}\rangle\\
&\qquad\doteq\langle\{\mathcal A_k P,a\}-\{f_+,k'\}-\{P,\dot a\}\rangle
\doteq(\mathfrak B A-\dot{\mathfrak B})\eta .
\end{align*}
For the scale row \eqref{e:pointreads} gives
\begin{align*}
\langle\mathcal R\rangle
&\doteq\langle\{P,\dot b+\mathcal A_{h_\circ} b\}-\{u_0,h'\}\rangle
+\cP j_* q_0\\
&\doteq (\dot{\mathfrak D}+A\mathfrak D)\eta
-\langle\{\mathcal A_{h_\circ}P,b\}+\{u_0,h'\}\rangle\\
&\doteq(\dot{\mathfrak D}+A\mathfrak D-\mathfrak D A)\eta .
\end{align*}
Substitute in \eqref{e:two-rows} and \eqref{e:scale-row}. Write $\cS H=H A_{\rm in}-A_{\rm out}H$, and return to $a$ of \eqref{e:aeq} from now on. We have proved
\begin{equation}\label{e:prop}
\begin{aligned}
J_{\rm pr}&=(-\mathfrak B,\mathfrak D),\qquad
\widetilde m=m+(G_s,0)+J_{\rm pr},\\
\dot{\widetilde m}&=\cS\widetilde m+C_s\dot o+g_s,\\
\|C_s\|+\|\dot C_s\|&\le\eps(s),\qquad |g_s|\le\eps(s)\rho .
\end{aligned}
\end{equation}
Here is the sign of each contribution to $C_s$. For this calculation alone retain $a,b$ of \eqref{e:ab-prim}. Write
\[
\begin{aligned}
C_{\rm g}v&=(\Lambda-\cP)(\mathcal G_s v,0),\qquad R_{\rm pt}=\Lambda(B_x,e_*),\\
R^1_{\rm lead}&=-G_s A\eta+
\langle\mathcal A_k q_1-\{f_+,k'\}-\{P,n_1\}\rangle,\\
R^2_{\rm lead}&=\langle\mathcal A_{h_\circ}c_0+\mathcal R\rangle .
\end{aligned}
\]
Use the decompositions in \eqref{e:pair}--\eqref{e:scale-row} and \eqref{e:summedz} to define three coefficients at fixed inputs,
\[
\begin{aligned}
R_{\rm pt}-R_{\rm lead}&=C_{\rm pt}\dot o+b_{\rm pt},\\
\langle\{P,z\}\rangle&=C_1\dot o+b_1,\\
\langle\{P,y\}-C_T(P,x)\rangle&=C_0\dot o+b_0^{\rm err}.
\end{aligned}
\]
In \eqref{e:read1} the terms from \eqref{e:dmeasured} and $R_{\rm pt}-R_{\rm lead}$ enter on the right with a plus sign. The first summed error enters $R_{\rm lead}$ with a minus sign, the second with a plus sign. Solving for the derivative yields the two-row matrix
\begin{equation}\label{e:propcoeff}
C_s(\eta)=-C_{\rm g}-C_{\rm pt}+\binom{C_1}{-C_0}.
\end{equation}
We retain both components of $C_{\rm g}$ and the full primitives in \eqref{e:prop}. No step recovers a coefficient by division by the actual velocity.
To see the regularity of $C_s$, trace the coefficient of an independent $v'$ backwards. Its sources are $\mathcal V,\mathcal W^\sharp$ in \eqref{e:two-leads}, the test variation corrections $(\Lambda-\cP)(\mathcal G_s,0)$ in \eqref{e:dmeasured}, and the four terms in $S_*^v$ of \eqref{e:Sstar} with $v=v'$. The first pair gives $G^V,U^V,R^V$ in \eqref{e:Gv}--\eqref{e:rv}. This also supplies the independent column of $N^\flat,\beta^\flat$. In these sources the background is evaluated at $(s,\mu(s))$. No source contains $X_s x,\dot\alpha,K_1$ or $v_{\rm pt}$. Those terms occurred in the value estimates. After \eqref{e:replace} the tests in the coefficient of $v'$ retain $F,Y$ from the fixed harmonic column and the maps of \eqref{e:psi}. The same statement holds for the leading maps used in \eqref{e:vn}. Thus along the curve their derivative is $\partial_s+\partial_\mu[J_x\dot\alpha]$ on a fixed input. In particular it never acts on $\dot\alpha$. The fixed maps $U_0,\kappa$ in \eqref{e:albe2} preserve the resulting bounds.
The matrices in $C_s$ are the coefficients in $\doteq$. They are locally absolutely continuous, by the fixed-input variation estimates and the smooth position cutoff following \eqref{e:testcoef}. The derivative $\dot G_s$ is part of the left side of \eqref{e:prop}.

\subsection{Tests with the two volume forms}
We work on one nonflat irreducible component of dimension $n\ge2$. A quotient by a finite group is taken only after these tests. Write $V=\Omega(v)$, $\bar V=\bar\Omega(\bar v)$, with $v,\bar v$ the positive and negative right fermions. In this subsection $h$ denotes the external weight of a point, $c$ its charge and $\omega$ its spin. The six labels are
\begin{equation}\label{e:six}
\begin{array}{c|rrrrrr}
&-n&+n&(-n)_L&+0&\mathcal J&\mathcal T\\ \hline
h&n/2&n/2&n/2+1&0&1&n/2+1\\
c&-n&n&-n&0&0&n\\
\omega-h&0&0&-2&0&0&0
\end{array}
\end{equation}
The two intermediate labels from $+n$ to $\mathcal T$ have $h,\omega$ increased by $1/2$ and $c$ changed by $\pm1$. We retain both rows. The old differential is the left positive one. At $+n,+0$ use the centre of the chart with the full indicated character.

\step{Uniformity in the labels}
In the following count take $G=G_0,\ A=A_0^{\rm ord}$ from \eqref{e:orders} and write $q_0=q_\varnothing$ in \eqref{e:masks}.
For the vertex mask $q_0$ and the masks $q_0/b_L(X_\mu)^{J_*}$, $b_L(X)=L^{-1}\sum_{j=0}^{L-1}X^j$, there is at least one uniform residue factor in each direction. Thus
\[
\sum_i q(i-Lj)=1,\qquad\sum_j L^h q(i-Lj)=L^{h-2}.
\]
Only the first sum is used when the output root is fixed. For $l$ dual legs, relative degree $g$, net degree $g+l$ and at most two translation letters, the available Taylor order is bounded by
\[
h-d_*\le h+(g+2)/2-l\le A-l .
\]
The following check also applies to products before the support projections. Exclude the auxiliary letters from the net count. If $j_i$ is the exponent supplied by root $i$ and $m$ that of the remaining factors, then
\[
\begin{aligned}
j_1,j_2\ge-G,\quad m\ge0,\qquad
j_1+j_2+m&\le G+A\\
&\Longrightarrow\quad
\max(j_1,j_2)\le 2G+A,\qquad m\le 3G+A .
\end{aligned}
\]
Here the first upper bound is \eqref{e:jetbudget} at the final reading. A third insertion in \eqref{e:farsource} comes from the ordinary Ward variation, of nonnegative parameter degree. Neither the field divergence nor contraction removes a parameter. In the transfer, lift and test all extra reference powers are nonnegative. Thus the inverse in \eqref{e:g-sol} respects the filtration too. In fact the two approximate inverses use only sums and products of these maps and degree-preserving factors, and the norm limit of their Neumann correction preserves every closed filtration subspace. Consequently we can stop at $2G+A$ on one root and use the prescribed $q_{\rm bg}$ on the background, even after the two-degree loss in Lemma~\ref{l:completion}.
In the central estimate at $B=L^j$ take for each coefficient of order $b$ the least $k\ge0$ with $b+k>h-d_*$. Then $B^{h-d_*-b-k}\le B^{-1/2}$ and $\lfloor b\rfloor+k\le A+1$ whenever a Taylor coefficient is kept. The auxiliary weight $n/2+1-J_*$ has no retained coefficients. In the noncentral estimate the factor $L^h$ has already entered $L^{h-d_*}$. Thus the contraction and the two-sided inverse in \eqref{e:g-sol} apply with the low multiplier $L^{h-v}\mathsf H^M_{s_0}$ in weight $v$. This uses the full power $B^{h-v}$ before multiplication by the next step.

Multiply the fine transfer of just the selected point by $\vartheta=1+\lambda$, $\lambda^2=0$. Denote extraction of the coefficient of $\lambda$ by $\natural$. The test and its sum of powers remain fixed. If $\Delta$ has only the upper left entry $\mathbf T_h$, then
\[
\mathbb G_h(\vartheta)^{-1}
=\mathbb G_h^{-1}+\lambda\mathbb G_h^{-1}\Delta\mathbb G_h^{-1}.
\]
Apply the density recovery first at order zero. At order one the added source is the transfer of the recovered column of order zero. In \eqref{e:point-ward} both terms containing the transferred point receive $\vartheta$, so each coefficient of $E_F$ still has one residual factor. In original coordinates put $\widehat D=D+(\mathscr A g_2(W,F),0)$, then change both bases. The proof of Lemma~\ref{l:actual-square} yields
\begin{equation}\label{e:vol-bounds}
\begin{aligned}
\|D\|+\|D^\natural\|&\le p(s),\\
\|D^2\|+\|(D^2)^\natural\|+\|\widehat D-D\|
+\|(\widehat D-D)^\natural\|&\le p(s)d_o .
\end{aligned}
\end{equation}

\step{Critical degrees}
For $m$ left lowest legs the remaining right charge $q$ and right weight $H$ satisfy
\[
\begin{gathered}
q=g+c-m,\quad 2H=g+2h-m,\quad 2H\ge |q|,\\
0\le m\le g+h+c/2,\qquad m\equiv g+h-\omega\pmod4 .
\end{gathered}
\]
In particular, at $+n$ the row is the part of $E^{n+g}$ at $z=0$ with
\[
m=g+4l,\quad q=2H=n-4l,\qquad 0\le g+4l\le n,\quad 0\le n-4l\le n .
\]
Indeed equality $2H=q$ forces every right leg to be an undifferentiated positive fermion. The second row uses $g-1$. The differential at the centre adds a left leg, preserving $m-g\bmod 4$. The same argument at $+0$ uses $E^g$, with $m\equiv g\bmod4$. Thus the restrictions use all the allowed summands, including repetitions of a character at different exterior degrees.
For $-n$ at $g=0,1,2$ only $m=g$ is possible, with the right part $\bar V$. At $(-n)_L$ and $g=-1,0,1$, the conditions $m\equiv g+2$ and $m\le g+1$ are incompatible. At $+0,\mathcal J$ there is no degree $-1$ class. At $\mathcal J$ and $g=0,1,2$ one has $m=g$, $q=0,H=1$, with coefficient bundles $T,\bar T,E=\End T$ represented by $P_R x,P_R\bar x,v\bar v$. Here $T=T^{*1,0}M$. We display endomorphism coefficients by their matrices on $T^{1,0}M$.
Thus, in a unitary frame, the array $Z^a{}_b$ multiplying $v^b\bar v^{\bar a}$
represents the dual map $Z^{\mathsf T}$ on $T=T^{*1,0}M$.
We use this parallel complex-linear identification also for $H$ and $H_i$. The induced connections have zero mean curvature. The Bochner identity at degree zero reduces to $\|\nabla a\|^2=0$ on harmonic sections. There are no parallel one-forms, and parallel endomorphisms are scalars by irreducibility. Thus the relevant harmonic spaces in the two-row complex are
\begin{equation}\label{e:volhar}
\HH_{-n}^1=(0,\C\bar V),\qquad \HH_{\mathcal J}^0=(\C\,1_E,0).
\end{equation}

The multiplier on a single step gives \eqref{e:dnu} with $\nu=v-h$, with error $O_*(u^{4/5})$. Indeed $(M_0-1)S_M=\bar M_0-1$ eliminates the upper right entry. For $\nu<0$ on a resonance sphere, elimination of the algebraic pairs leaves exterior multiplication by the left component of the nonzero real frequency. Contraction by its dual divided by its squared norm is a homotopy. It decreases $g,m$ by one, preserving the character. At $\nu=0$ use the algebraic complement and the first differential $\partial\oplus(-\partial)$ on the stated bundles. The low Schur complement is the corresponding $\partial$-Laplacian. Thus \eqref{e:continuous-lower} and \eqref{e:strong-lower} apply to $-n,+n,(-n)_L,+0,\mathcal J$. We use no count of a small spectral subspace for $\mathcal T$.

In particular, if $D\mathcal I=u f_1+u^2 f_2+O_*(u^3)$ with $\pi_{\rm a} f_1=0$, write $A_\circ,\Lie^{(1)}$ for the first two coefficients of $\Lie=DB+BD$, $\pi_{\rm a}$ for the algebraic projection and $q=A_\circ^{-1}f_1$ on the complement. Using $H\Lie=B$,
\begin{align*}
HD\mathcal I
&=u B q+u^2H(f_2-\Lie^{(1)}q)+O_*(u^2)\\
&=u\big(B_0 q+iK\pi_{\rm a}(f_2-\Lie^{(1)}q)\big)+O_*(u^2).
\end{align*}
The coefficient of $u$ satisfies \eqref{e:control}.
Indeed, in the formula for $D_2$ in Section~17 the
background correction acts by multiplication on the
fixed columns. By \eqref{e:commonb} and the product
rule, $g=\pi_{\rm a}(f_2-\Lie^{(1)}q)$ has the
bounds of \eqref{e:control}. They persist under
$K=d_+^*\Delta_+^\dagger$. For order zero sum the
$O(N^{-1})$ dyadic bounds preceding \eqref{e:dyadicK}.
For $j\ge1$ the fixed elliptic Schauder estimate gives
\[
 \|Kg\|_{C^j}\le C_j\|g\|_{C^{j-1,1/2}}
 \le C'_j\|g\|_{C^j}.
\]
The remaining fixed smooth factors preserve these
bounds. Hence $J=\mathcal I+O_*(u)$ with a controlled first coefficient, and $M=\cP DJ=O_*(u^2)$ since $\cP D_\circ=0$ and $\pi_{\rm a}f_1=0$. For $o=+0,\mathcal J$ the degree $-1$ block of $\Lie$ is invertible with inverse $O_*(1)$ by the absence of a zero-frequency class. Thus
\begin{equation}\label{e:emptyH}
H_{o,0}=\Lie_{o,-1}^{-1} B=O_*(1),\qquad
L^\flat_{o,1} D_{o,0}=M_{o,0}L^\flat_{o,0}+O_{\rm op,*}(d_o)
\end{equation}
by $B^2=0$ and \eqref{e:curved}. We also have bounded inverses in degrees zero and one of $(-n)_L$.

\subsection{A common calculation of two squares}
For a smooth critical column $(X,0)$ take the original coordinates, and let $F,c,F_1,E_F$ be as in \eqref{e:point-ward}, with $F_1=W_1$. Write $q=\rho_F$, $\gamma=g_2(W,F)$, $D^{[0]}=D$, $D^{[1]}=\widehat D$. In the second solve subtract $(F_1,0)$. This gives
\begin{equation}\label{e:viota}
\begin{aligned}
(U_\iota,e_\iota)&=(\mathbb G')^{-1}(-E_F,\iota\mathscr A\gamma),\\
F(D^{[\iota]}(X,0))&=F_1+U_\iota,\qquad
\Delta_\iota=\rho_{U_\iota}-\gamma,\\
\mathscr A\Delta_\iota&=S_M e_\iota-(1-\iota)\mathscr A\gamma,\\
((D^{[\iota]})^2(X,0))_x&=\mathscr A\big(\{f,q\}+\ell\Delta_\iota
-(1-\iota)g_2(W,F_1+U_\iota)\big).
\end{aligned}
\end{equation}
The last row follows from $\rho_{F_1}=\ell q-\gamma$ and $\ell^2q=\{f,q\}$. In the first row $\fC(Ic)$ cancels. Write $P=IX$ and $p_*$ for critical extraction before algebraic projection. By $TP=P$ and the calculation of \eqref{e:point-cov} with $Y=0$,
\[
(1-T)\Delta_{\iota,[0]}+I e_{\iota,[0]}
=\{u_{\rm f},P\}-C_T(P,f_0),\qquad
u_{\rm f}=i_A o_p,\quad f_0=i_W o_w .
\]
Here both sums are on the specified axis. The comparison has error $O_*(u d_o)$ by the original-support estimates of \eqref{e:point-cov}, retaining all components of the free differential $\sigma$. In particular $LP=0$ is not required. Since $p_*L=\sigma p_*$ and $S_M$ at zero frequency on the critical block equals $S_*=\sum_l\alpha_l l$, we obtain
\begin{equation}\label{e:veX}
\begin{aligned}
e_X&=p_*(\{u_{\rm f},P\}-C_T(P,f_0)),\\
p_*\widehat D^2(X,0)
&=\big(p_*\{f_0,P\}+S_*\sigma e_X,\ e_X\big)+O_*(u d_o).
\end{aligned}
\end{equation}

Put $Z_-=(\bar V,0)$, $Z_+=(V,0)$, $z_\pm=J_\pm^0 Z_\pm$ with the harmonic input identified with its lift. At the negative volume use $\iota=0$. Here $LP=0$, hence $F_1+U_0=O_*(u)$. The leading term $B_-o$ of $D_-^2 z_-$ has zero algebraic projection. Indeed, in the first row the differential gives a boundary, and a bracket has at most $n+1$ legs where $n+2$ are required. The scale bracket has at most $n$. A covariance with $n+1$ legs requires exactly one line between the roots. Sum the masks at the integrated end first. For a differentiated fluctuation $\xi$ there, with remaining means $M_1,M_2$, integration by parts on the period gives
\[
\int(\partial^\alpha\xi)M_1 M_2
=(-1)^{|\alpha|}\sum_{\beta\le\alpha}\binom\alpha\beta
\int\xi(\partial^\beta M_1)(\partial^{\alpha-\beta}M_2).
\]
The point end is an undifferentiated fermion. The remaining weight is at least $n/2+2-1/2-1/2=n/2+1$, above the critical weight. Put $q=A_\circ^{-1}B_-o$ on the algebraic complement. The first coefficient uses fixed smooth columns, frozen moments and their bounded shape inverses, so $\|q\|_{C^1}=O_*(d_o)$. One substitution gives $\Lie_- q=B_-o+O_*(u d_o)$. By $H_-\Lie_-=B$, \eqref{e:continuous-lower} and \eqref{e:vol-bounds},
\begin{equation}\label{e:zr}
\begin{aligned}
D_-^2z_-&=B_-o+O_*(u d_o),\quad
H_-D_-^2 z_-=Bq+O_*(u^{-1}u d_o)=O_*(d_o),\\
D_-z_-&=J_-^1(0,r_0\bar V)+O_*(d_o),\qquad
|r_0|\le p(s)u^2,\qquad \|D_+z_+\|\le p(s)\rho .
\end{aligned}
\end{equation}
The second line uses \eqref{e:curved}, \eqref{e:volhar} and \eqref{e:point-w} at the centre of the positive chart. The scalar $r_0$ still needs a relative estimate.

\subsection{Moving a marked point}
Take an odd Laurent polynomial $p$ under inversion with $p(\ee^z)=z+O(z^{J_*})$. It exists by taking the Taylor polynomial of $\log X$ at $1$ and antisymmetrizing in $X,X^{-1}$. With $\tau_\mu$ denoting translation of a mark by one site, put
\[
\begin{aligned}
D_\mu&=p(\tau_\mu),\qquad \Delta_\mu=\tau_\mu-1,\qquad
d_\bullet=\sum_\mu a_\mu D_\mu,\qquad
(a_1,a_2)=(1,\mp\ii),\\
r_\mu&=q_0/b_L(X_\mu)^{J_*},\qquad
h_\mu=q_0\,\frac{L p(X_\mu)-p(X_\mu^L)}{(X_\mu^L-1)^{J_*}} .
\end{aligned}
\]
Use the minus sign for the left shift. Divisibility at $1$ follows from the Taylor condition, and at the other $L$th roots of unity from the factors of $q_0$. Denote the density transfers for the two masks $r_\mu,h_\mu$ by $T_\mu,H_\mu$ with weights $h+1-J_*,h$. The same letters in bold denote the activity maps. Direct substitution gives
\[
T_{h+1}D_\mu-D_\mu T_h=\Delta_\mu^{J_*} H_\mu,\qquad
T_{h+1}\Delta_\mu^{J_*}=\Delta_\mu^{J_*}T_\mu .
\]
For $h=n/2$ and $\vartheta$ as above, set
\begin{equation}\label{e:aux-shift}
\begin{aligned}
K_\mu(U)&=(1-\vartheta\mathbf T_\mu)^{-1}\vartheta\mathbf H_\mu U,\qquad
U^\#=d_\bullet U+\sum_\mu a_\mu\Delta_\mu^{J_*}K_\mu(U),\\
(1-\vartheta T_{h+1})[U^\#]
&=d_\bullet(1-\vartheta T_h)[U]
+\sum_\mu a_\mu\Delta_\mu^{J_*}
[(1-\vartheta\mathbf T_\mu)K_\mu(U)-\vartheta\mathbf H_\mu U]\\
&=d_\bullet(1-\vartheta T_h)[U].
\end{aligned}
\end{equation}
Only $\mathbf T_\mu$ is iterated. Its low part is empty. Write $J_\mu,J_{H_\mu}$ for the commutator sources with the two masks. Applying $\mathcal B$ and subtracting the equation on $F_1$ yields
\[
(1-\vartheta T_\mu)
(\mathcal B K_\mu(F)-[K_\mu(F_1)])
=\vartheta[J_\mu(K_\mu(F))+J_{H_\mu}(F)].
\]
Both terms have the same sign. Each contains $W$ or an activity derivative of $L_K$. The initial two-root part still has the zero summed root of the density recovery. Applying that recovery with empty low part gives
\[
\mathcal B K_\mu(F)-[K_\mu(F_1)]=[O_*(d_o\|z\|)],\qquad
\mathcal B(F^\#)=[F_1^\#]+[O_*(d_o\|z\|)] .
\]

To move both rows, for $z=(x,y)$ in original coordinates take the following two sources without a factor of $\vartheta$,
\[
(Y,v)=\mathbb G_{h+1}(\vartheta)^{-1}(-d_\bullet\mathbf I y,0),
\qquad (Y',v')=\mathbb G_{h+1}(\vartheta)^{-1}(-d_\bullet\mathbf I c,0).
\]
Let $\mathfrak b Y$ represent $\mathcal B(Y)$ with the test $\ell\rho_Y-g_2(W,Y)$. The multiplication commutator and density recovery give its source
\[
(1-\vartheta\mathbf T_{h+1})\mathfrak bY
=-d_\bullet\fC(Iy)-\fC(Iv)+O_*(d_o\|z\|).
\]
Define $Gz=(A_{\rm det}(F^\#-\mathfrak b Y),-v)$. The difference between the activity equation of $F^\#$ and the one with source $-d_\bullet(\mathbf I c+\fC(Iy))$ has zero density by \eqref{e:aux-shift}. Solve on this kernel of the density map and subtract the solution, obtaining $F^\#_0$ with the same test. Thus
\begin{equation}\label{e:shift-both}
\begin{aligned}
R&=F^\#_0-\mathfrak bY-Y',\\
(1-\vartheta\mathbf T_{h+1})R&=\fC(Iv)+\mathbf I v'+O_*(d_o\|z\|),\\
A_{\rm det}R+S_M v'&=(Gz)_x .
\end{aligned}
\end{equation}
In the last line we used $A_{\rm det}Y'=S_M v'$. Hence $F(Gz)=R+O_*(d_o\|z\|)$ and $c(Gz)=-v'+O_*(d_o\|z\|)$. In a second application of $\mathcal B$ the change $F^\#-F^\#_0$ contributes only an ordered contact with $W$. For $\mathfrak bY$ the remaining ratio is
\[
\{f,\rho_Y\}-\ell g_2(W,Y)-g_2(W,\mathfrak bY).
\]
Each term has tested size $O_*(d_o\|z\|)$. Since $F(Dz)-F_1=O_*(d_o\|z\|)$, this proves, including the coefficient of $\lambda$,
\begin{equation}\label{e:shift-int}
D_{\rm out}G-GD=O_{\rm op,*}(d_o),\qquad
\widehat D_{\rm out}G-G\widehat D=O_{\rm op,*}(d_o).
\end{equation}

For the left shift at $-n$ write $D_L$ for the output differential. In degrees zero and one put $E_j=(D_L B+BD_L)_j$ and
\[
h_0=B E_0^{-1},\quad h_1=E_0^{-1}B=B E_1^{-1},\quad
h_2=E_1^{-1}B,\qquad X_j=h_j G .
\]
The identity $[D_L B,E_j]=-B D_L^2 B$ gives in either degree
\begin{align*}
D_L B E_j^{-1}+E_j^{-1} B D_L
&=1+E_j^{-1}B D_L^2 B E_j^{-1}=1+O_{\rm op,*}(d_o),\\
D_L X_j+X_{j+1}D_--G
&=E_j^{-1}B D_L^2 B E_j^{-1}G-h_{j+1}(D_L G-G D_-)\\
&=O_{\rm op,*}(d_o).
\end{align*}
Here $BE_1=E_0 B$ follows from $B^2=0$. The second identity uses \eqref{e:shift-int} after left multiplication by $-h_{j+1}$. No inverse in degree two occurs. The extra root used below is $H(z)=F(X_0 z)+Y(z)$ with multiplier $y(X_0 z)$, and $H(z')=F(X_1 z')+Y(z')$ on an independent primed input. Upon setting $z'=D_-z$ the scale components of the last identity give
\[
\begin{aligned}
c(X_0z)+v(z)+y(X_1z')&=O_*(d_o\|z\|),\\
c(X_1z')+v(z')&=-y(X_2D_-^2z)+O_*(d_o\|z\|)=O_*(d_o\|z\|).
\end{aligned}
\]

\subsection{Two pairings on the annulus}
We construct two marked roots for each of the following two rows, denoted by I and III. The last columns are the total weight and the order of the moment in the annulus.
\begin{equation}\label{e:I-II-III}
\begin{array}{c|ccc|cc}
&1&2&o&h_1+h_2&l\\ \hline
{\rm I}  &-n&+n&+0&n&n-1\\
{\rm III}&-n&\mathcal T&\mathcal J&n+1&n-1 .
\end{array}
\end{equation}

\step{The two independent columns}
For a root of parity $r$ take two right letters $e,e'$ of parities $r,r+1$, with all products at the same root zero. Put $\delta e=0,\ \delta e'=(-1)^r e$. The inputs of the two roots are $(z,z')$ and $(b,b')$, initially independent. Thus in the original coordinates, for $a=z,b$,
\[
\begin{aligned}
F_i&=F(a)e+F(a')e',& \delta F_i&=-F(a')e,\\
y_i&=y(a)e+y(a')e',& \delta y_i&=y(a')e,\\
c_i&=(c(a)-y(a'))e+c(a')e'.
\end{aligned}
\]
Use \eqref{e:aux-shift} also on the first root, with auxiliary rows $K_\mu$ and the extra row $H(z),H(z')$ just constructed. Write $D_{\rm m}(F,K)=d_L F+\sum_\mu a_\mu\Delta_\mu^{J_*}K_\mu$. In $\partial_{\!B}+\delta$ add the odd arrow from these rows to the extra row, given on a homogeneous entry $u$ by $-(-1)^{|u|}(D_{\rm m}u)\epsilon$, where $\epsilon$ is the right odd letter of the extra row. Denote the result by $\mathfrak D$. This arrow moves only the mark of the first root, squares to zero and anticommutes with the two other differentials by its parity sign. In a product, moving $\epsilon$ past the second root cancels the sign of its degree, so the arrow acts only on the first factor. Hence $\mathfrak D^2=0$. The extra row uses the two $y(X_j\,\cdot\,)$'s and the two $c$-coefficients at the end of the preceding subsection. Indeed its $y$-row has reversed parity and the added arrow on $Iy$ supplies $d_L Iy$.

In what follows $[E]$ has its original meaning, and $\mathcal E$ in a density identity denotes a single activity of norm at most $p(s)d_o$, for unit inputs after substitution of the two primed columns. Put
\begin{equation}\label{e:externT}
\begin{aligned}
K^\circ&=K+F_1+F_2+H_{12},\qquad Z^\circ=\cZ_*(K^\circ),\\
C&=[\mathfrak D,\mu_{I(y_1+y_2)}],\qquad
\cR^\circ=\ee^{-\mu_{I(c_1+c_2)}}\ee^{-C}\cR,\\
Z^\circ_{12}&=[H_{12}]+m(F_1,F_2).
\end{aligned}
\end{equation}
Each root coming from the fine input uses its own mask, including the triangular auxiliary entry of \eqref{e:aux-shift}. Only the chosen fine root has the extra factor $\vartheta$. The exponentials terminate at degree two. A derivative in $C^2$ hitting the other multiplier belongs to their common component. The prescribed one-root outputs are precisely the coefficients of order one, by \eqref{e:g-sol} and the equations for $K_\mu,H$. The two-root terms in separate components therefore give exactly $m(F_1,F_2)$ on the coarse lattice by \eqref{e:two-T}. Grouping both letters together gives the equation
\[
H_{12}=\mathbf T_{12}H_{12}+S_{12},\qquad
Z^\circ=\cR^\circ Z^\circ .
\]
As usual the right sides take the fine input from the family. The first equality, imposed on activities, implies the second. For $S_{12}$ use the same grouping with $H_{12}=0$.

In the two-root estimates of this section $A_*$
denotes a separation constant independent of the
large-field threshold in Lemma~\ref{l:boundary}.
It can be chosen after $L,n$ have been fixed.
On $|i-j|\ge A_*Q$ include $i,j$ in the connected cover for the norm of a common component. Take the supremum over the ordered pair. The fine distance is at least $L|i-j|-C_L$. Thus every input pair is still in the exterior with room for the finite differences. Let $a'>a$ be two available exponents. By \eqref{e:tree-output}, for the diagonal $T_d$ preserving net degree, mask row and power of $\lambda$,
\begin{equation}\label{e:farT}
\begin{aligned}
\|T_d\|_{a\to a'}&\le C_{L,n},&
\|T_d\|_{a\to a}
&\le C_{L,n}\ee^{-(a'-a)(A_*-C_L/Q)/3}<1/4 .
\end{aligned}
\end{equation}
For the first estimate split $T_d=T_{\rm iso}+E$ as in the proof of \eqref{e:other-inv}. In $T_{\rm iso}$ take only the marked input with no omissions, no new sources and no other labels. The ordinary conditional integral has mass one and the odd contraction costs at most the input weight. The two masks have bounded total variations. A fixed output ball reads at most $C L^2$ input balls. Thus \eqref{e:shortcover} and \eqref{e:tree-output} give
\[
\begin{aligned}
\|T_{\rm iso}\|_{a\to a'}&\le
C_{L,n}\sup_{m\ge1}\exp\big(Ca'-(a-Ca'/L)m\big)\le C'_{L,n},\\
\|E\|_{a\to a'}&\le p(s)(u+\ee^{-cR^2}) .
\end{aligned}
\]
Here $m$ is the input cover number, $Ca'/L<a$ by \eqref{e:weights-act}. A new source alone strictly increases the degree. Every remaining diagonal term has a background factor, a geometric error or an omission. In the second estimate of \eqref{e:farT} each new cover ball advances the connecting path by at most $2Q+1$. Choose $A_*$ large after $L,n$, also excluding intersection of the two leading short supports enlarged by one step. The remaining transfers are strictly triangular, with norm at most $p(s)$. They and the source require at most two specified points, two multiplier commutators and one further variation. Each additional intersection costs at most $C Q^k(1+N_Q)^k$, absorbed by the spare exponent as in \eqref{e:subtract}. Thus if there are $m_*$ triangular levels,
\begin{equation}\label{e:farseries}
\|\mathbf T_{12}^j\|
\le \sum_{k=0}^{\min(j,m_*-1)}
\binom jk 4^{k-j}p(s)^k,\qquad
H_{12}=\sum_{j\ge0}\mathbf T_{12}^j S_{12}.
\end{equation}
This gives the bound $p(s)$ on all independent unit columns. A coefficient with letters $i,j\in\{0,1\}$ uses only input letters $i'\ge i,j'\ge j$, since $\delta$ can only remove a prime. Local convergence on a fixed annulus follows first at fixed $j$ by period comparison and then by the summable majorant in \eqref{e:farseries}.

\step{The actual differential of the two-root density}
Now substitute $z'=D_- z,\ b'=D_2 b$ in the appropriate coordinates. Write $\Phi(P)=\cZ_*'(K^\circ)P$ in this step. We prove the recovery identity using the one-step subtractions \eqref{e:extract}. Thus we need no inverse of $\Phi$. The one-root identities are
\begin{equation}\label{e:twoalone}
\|c_i\|\le p(s)d_o,\qquad
(\mathfrak D Z^\circ)_i=[A_i]+m(W,F_i),\qquad
\|A_i\|\le p(s)d_o .
\end{equation}
Indeed $y(Da)=c(a)$, $c(Da)=O_*(d_o)$, and $F(Da)$ differs from the representative of $\mathcal B F(a)$ by $O_*(d_o)$ by \eqref{e:raise} and the following subtraction. On the primed coefficient apply the same identity to $Da$ and use \eqref{e:vol-bounds}. On the auxiliary rows use \eqref{e:aux-shift}. On the extra row the difference of densities is
\[
\begin{aligned}
\mathcal B H(z)+[H(z')]-[F^\#]
&=[F(D_L X_0 z+X_1 z')+\mathfrak bY+Y'-F^\#]+[\mathcal E]\\
&=[F(Gz)+\mathfrak bY+Y'-F^\#]+[\mathcal E]=[\mathcal E]
\end{aligned}
\]
by \eqref{e:shift-both} and $[F_0^\#]=[F^\#]$. In degree one the additional term $X_2 D_-^2z$ has size $O_*(d_o)$. This proves \eqref{e:twoalone} with the original $F_i$ in the two variations.

Collect an additional left variation in \eqref{e:externT}, recording in $T^\circ P$ just the component it meets. With $P=(P_0,P_1,P_2,P_{12})$ one has
\begin{equation}\label{e:farsource}
\begin{aligned}
\Phi(T^\circ P)&=\cR^\circ\Phi(P),\\
\Phi(P)_{12}
&=[P_{12}]+m(P_1,F_2)+m(P_2,F_1)+m(P_0,H_{12})+n(P_0,F_1,F_2),\\
\Phi(S^\circ)&=[\mathfrak D,\cR^\circ]Z^\circ,\qquad
S^\circ_0=L_K,\qquad \|S^\circ\|\le p(s)d_o .
\end{aligned}
\end{equation}
The five terms are the partitions according to the set of letters met by the marked component, with two partitions of the remaining pair if neither is met. This also gives the diagonal $\mathbf T_i,\mathbf T_{12}$ on the respective positive orders of $T^\circ$. To obtain the source, first commute the operators on densities. The part $[\mathfrak D,C]$ vanishes by $\mathfrak D^2=0$, and the masks commute with the motion of the first mark by \eqref{e:aux-shift}. Hence each term has a $c_i$ or the commutator $Q_U$ of \eqref{e:ward-act}. In the latter case include $N$ with its whole multiplication identity at $K^\circ$. Its mixed term is $\partial_{H_{12}}N+\partial_{F_1}\partial_{F_2}N$, with the multiplier fixed. Its total density is still zero, by \eqref{e:mult-law}. The intersecting supports have the bounds used in \eqref{e:farT}. These observations prove the source bound.

Solve $P=T^\circ P+S^\circ$ successively. Take $P_0=W$. If $B_i$ collects the terms independent of $P_i$ in its row, put
\[
J_i=B_i-(1-\mathbf T_i)A_i,\qquad
P_i=A_i+\sum_{k\ge0}\mathbf T_i^k J_i .
\]
By \eqref{e:twoalone} and \eqref{e:farsource}, $[J_i]=0$. Indeed both readings of the first variation have the same $m(W,F_i)$. On this kernel use \eqref{e:point-block} on each diagonal, then finite triangular substitution. Thus $[P_i]=[A_i]$, $\|P_i\|\le p(s)d_o$. Solve the mixed row by \eqref{e:farseries}. This gives $\|P_{12}\|\le p(s)d_o$.

To see that this solution represents the actual differential, put $\mathscr D=\mathfrak D Z^\circ-\Phi(P)$. Then
\[
\mathscr D_0=\mathscr D_1=\mathscr D_2=0,\qquad
\mathscr D=\cR^\circ\mathscr D,\qquad
\mathscr D_{12}=\cR_{12}\mathscr D_{12}.
\]
Here $\cR_{12}$ has no source. Differentiate the last kernel of $\cR^\circ Z^\circ$ at its output, grouping both legs of a divergence at their common site. The external operations only move the corresponding marks. The same partition as in \eqref{e:farsource} gives $\mathfrak D Z^\circ=\Phi(V)$, with $\|V\|\le p(s)$, by the last-kernel estimate of \eqref{e:last}. The coefficient of the extra row is used outside a fixed additional buffer, sufficient for its finite shift. Such pairs are mapped strictly into this region by the fine masks.

Apply \eqref{e:three-zero}--\eqref{e:subtract} with
\[
(A,B,C,Z_0)=(V-P)_{0,1,2,12},\qquad
(F,K,H)=(F_1,F_2,H_{12}) .
\]
In this application both $F,K$ are marked. The three zero identities are precisely the vanishing lower coefficients of $\mathscr D$. Carry the second mark along with $K$ in each partition. Its mask is independent of the first one, so separation still factors. Products of the two marked norms are used for separate components. Only their common component has both marks in its connected cover. In particular the cost of the multiplier $P^H$ uses that cover, and $P^F_K$ requires an actual intersection. No connecting cost is assigned to a separated pair. This gives exactly the same $w_j$ estimates following \eqref{e:subtract}, including $\sum_j w_j<\infty$.

In place of \eqref{e:direct-recovery} we can now use \eqref{e:farseries} directly. Indeed the homogeneous equation at each step gives
\begin{equation}\label{e:twohom}
\begin{aligned}
\mathscr D_{12}&=[b_j]+\mathscr W_j,\quad b_0=Z_0,\quad
b_{j+1}=\mathbf T_{12} b_j+L_j,\qquad \|L_j\|\le p(s)w_j,\\
\sum_{j\ge0}\|b_j\|
&\le \sum_{j\ge0}\|\mathbf T_{12}^j\|
\left(\|b_0\|+p(s)\sum_{k\ge0}w_k\right)<\infty .
\end{aligned}
\end{equation}
At a fixed period each of the four variations in $\mathscr W_j$ tends to zero on tests, since its norm there is bounded by a period-dependent constant times $w_j$. Consequently $\mathscr D_{12}=0$. This proves \eqref{e:farsource}'s five-term formula with $\mathfrak D Z^\circ$ on the left, including the term $n(W,F_1,F_2)$. The argument treats the two coefficients of $\vartheta$ together, since off-diagonal passage to the linear coefficient can occur only once.

\step{The annular source}
On a shell $A_*Q+C_L\le|i-j|\le C_*Q$, with $C_*$ fixed, let $F\star E$ take ordered disjoint labels with their union as support, anchored at the second point. The union costs at most $C(C_*)$ additional cover balls. Avoidance of the union is equivalent to simultaneous avoidance of the two labels, so
\[
[F\star E]=m(F,E),\qquad m(W,F\star E)=n(W,F,E).
\]
Any necessary enlargement includes the derivative in \eqref{e:enlarge}. Set
\[
(A,(B_\mu)_\mu,H_2)=H_{12}+F_1\star F_2,\qquad
\mathcal B_\delta X=(\partial_{\!B}+\delta)[X]-m(W,X).
\]
Here the three entries are the ordinary, auxiliary and extra rows of the first root. Write $\mathbf A=(A,(B_\mu)_\mu)$. Subtracting the two terms involving $W$ in \eqref{e:farsource} gives
\begin{equation}\label{e:shelld}
\mathcal B_\delta\mathbf A=[\mathcal E],\qquad
\mathcal B_\delta H_2=[D_{\rm m}\mathbf A]+[\mathcal E] .
\end{equation}
Indeed the remaining terms have representatives $P_{12},P_1\star F_2,P_2\star F_1$ in the prescribed order. The latter two still contain a small factor by \eqref{e:twoalone} and its correction.

For a total odd multiplier $f$, write $P(f)$ for its collection, and set $\mathscr M(f,E)=P(f)\star E+\partial_E P(f)$ for a total even marked activity. Taking the designated variations of $[P(f)]=f Z$ in the order of \eqref{e:mult-law} gives
\[
\begin{aligned}
[\mathscr M(f,E)]&=f[E],\\
m(W,\mathscr M(f,E))+[\partial_W\mathscr M(f,E)]&=-f m(W,E),\\
[\partial_{\!B}+\delta,\mu_f][E]
&=\mathcal B_\delta\mathscr M(f,E)
-[\partial_W\mathscr M(f,E)]+f\mathcal B_\delta E.
\end{aligned}
\]
In the last two identities $E,f$ are held fixed in the variation by $W$. For the ordinary and auxiliary rows let $E_{v,i}$ be the one-root output of $\ee^{-v C}\cR Z^\circ$. Each such row is affine in $v$, and
\[
\begin{aligned}
E_{0,i}&=\mathbf T_i F_i,& E_{1,i}&=F_i+P(Ic_i),\\
\mathcal B_\delta E_{0,i}&=[\mathcal E],&
\mathcal B_\delta E_{1,i}&=[\mathcal E].
\end{aligned}
\]
The first bound follows by \eqref{e:first-E} and \eqref{e:twoalone}, the second by the multiplier identity and the bound on $c_i$. Hence they hold throughout the interval. Write $\mathcal T_2$ for the unsourced joint density transfer on these rows. Integrate $-C\ee^{-v C}\cR Z^\circ$ from zero to one. The preceding commutator identity and $c_i=O_*(d_o)$ upon restoring the outer multiplication in \eqref{e:externT} give
\begin{equation}\label{e:shellone}
\begin{aligned}
\boldsymbol Y&=-\tfrac12\sum_{i\ne j}\mathscr M(Iy_i,E_{0,j}+E_{1,j}),\\
(1-\mathcal T_2)[\mathbf A]&=\mathcal B_\delta\boldsymbol Y+[\mathcal E] .
\end{aligned}
\end{equation}
The average treats the two orders of $C_1 C_2$ separately. The activities in the first line are defined before substituting the primed inputs.

Take $D_0=A_0 Q$ so large that $D_0/L$ exceeds $A_*Q$ by all the fixed displacement buffers. With $\xi(x)=x_1-\ii x_2$ and $\chi=1$ for $|x|\le D_0$, zero for $|x|\ge2D_0$, put $f_\zeta=\chi\exp(\zeta\xi)$ modulo $\zeta^{n+1}$. For the ordinary and auxiliary mixed terms $A_{ij},B_{\mu,ij}$ form
\[
B(\zeta)_j=\sum_i\left((d_L^t f_\zeta)(i-j)A_{ij}
+\sum_\mu a_\mu((\Delta_\mu^{J_*})^t f_\zeta)(i-j) B_{\mu,ij}\right).
\]
Here $t$ denotes transpose. In the inner region the first difference acts by $-P_L$, which kills $\xi^j$, and the higher differences vanish. Write $P_\zeta$ for weighting by $f_\zeta(i-j)$ and summing the first mark. Thus $B(\zeta)=P_\zeta D_{\rm m}\mathbf A$ uses only points on the shell. Put $h=h_1+h_2,\ w=\zeta/L$ and
\[
q_w(y)=q_0(y)\ee^{w\xi(y)}\sum_x q_0(x)\ee^{-w\xi(x)},\qquad
\mathcal V=P_\zeta R_2-R_1P_w.
\]
Here $R_2$ is the unsourced joint transfer in the extra row, $R_1$ the one-root transfer at weight $h-1$ with mask $q_w$. Both include $\vartheta$. The masks give $D_{\rm m}\mathcal T_2=R_2D_{\rm m}$. For fine marks $a,b$ the coefficients in $\mathcal V$ cancel for small $|a-b|$. In fact, where both cutoffs equal one,
\[
\begin{aligned}
L^{h+1}\sum_i f_\zeta(i-j)q_0(a-Li)q_0(b-Lj)
&=L^{h-1}\ee^{w\xi(a-b)} q_w(b-Lj).
\end{aligned}
\]
Use $L(i-j)=a-b+b-Lj-(a-Li)$. The moments of $q_0$ through order $n$ on each residue class modulo $L$ are $L^{-2}$ times their total, by its zeros at the nontrivial pairs of $L$th roots of unity. At large distance both cutoffs vanish. Form the signed coefficient difference before applying it to any activity. Its support lies between $A_*Q+C_L$ and $2L D_0+C_L$. Write $V$ for this action on activities. By \eqref{e:first-E} the difference $\mathcal B_\delta(V H_2)-\mathcal V\mathcal B_\delta H_2$ is $[\mathcal E]$. The $O(Q^2)$ positions and the fixed powers of the distance cost only $p(s)$. Equations \eqref{e:shelld} and \eqref{e:shellone} give
\begin{equation}\label{e:shelltwo}
\begin{aligned}
[B(\zeta)]-R_1[B(w)]
&=P_\zeta D_{\rm m}(1-\mathcal T_2)[\mathbf A]
+\mathcal V D_{\rm m}[\mathbf A]\\
&=\mathcal B_\delta Y(\zeta)+[\mathcal E],\\
Y(\zeta)&=P_\zeta D_{\rm m}\boldsymbol Y+V H_2,\qquad
\mathcal B_\delta B(\zeta)=[\mathcal E].
\end{aligned}
\end{equation}
The finite polynomial $\Phi$ compensates the change of anchor. For $q_w(X)=\sum_y q_w(y)X^y$ it solves
\[
\Phi(\zeta,X^L)q_w(X)-q_0(X)\Phi(w,X)
=\sum_\mu(X_\mu^L-1)^{J_*}K_\mu(\zeta,X).
\]
Take $\Phi(0,X)=1$. Work modulo $(X_1^L-1)^{J_*},(X_2^L-1)^{J_*}$, or equivalently take Taylor jets through order $J_*-1$ in each variable at each pair of $L$th roots of unity. The equivalence follows by applying the Chinese remainder theorem first to one variable and then to the other. At a nontrivial pair, the factor with nontrivial root in $q_0$ vanishes to order at least $m-1$. The substitution in $q_w$ differentiates this factor at most $n$ times, and $m-1-n\ge J_*$.
At $X=1$ one can give the jet explicitly. Put
$t=\log X$ componentwise, $e=(1,-\ii)$ and
$W=W_\varnothing$ from \eqref{e:horizW}.
By \eqref{e:horizref}, $q_0(\ee^t)=W(Lt)/W(t)$.
Prescribe the jet at the identity by
\[
 \Phi(\zeta,\ee^t)=
 \frac{W(t)}{W(t+\zeta e)W(-\zeta e)}.
\]
All denominators are formal units. Indeed
$q_w(\ee^t)=q_0(\ee^{t+w e})q_0(\ee^{-w e})$
and $Lw=\zeta$, so the two products on the left agree
as formal series. Reduce modulo $\zeta^{n+1}$ and
$t_\mu^{J_*}$ for each $\mu$. At each other root
pair prescribe $\Phi=1$ as a jet, since both mask
factors already vanish there to the required order
in a nontrivial coordinate. Interpolate coefficientwise
by the Chinese remainder theorem, taking the constant
coefficient in $\zeta$ identically one. Extract the coefficients after applying the entire polynomial, so that
\[
 B_0=l!\,[\zeta^l]\big(\Phi(\zeta,\tau)B(\zeta)\big),\qquad
 Y_l=l!\,[\zeta^l]\big(\Phi(\zeta,\tau)Y(\zeta)\big).
\]
The factor $w^l/\zeta^l=L^{-l}$ leaves the output weight $a=h-1-l$. Write $T,\mathbf T$ for the density and activity transfers at this weight, including $\vartheta$. Thus
\[
(1-T)[B_0]=\mathcal B_\delta Y_l+
\sum_\mu\Delta_\mu^{J_*}[Z_\mu]+[\mathcal E],
\qquad\mathcal B_\delta Z_\mu=[\mathcal E] .
\]
Here $Z_\mu$ collects the same coefficient of the fine input with the Laurent mask $K_\mu(\zeta,X)$ of the polynomial identity. Its differential estimate follows from the last part of \eqref{e:shelltwo} and \eqref{e:first-E}. Let $U_\mu$ be the auxiliary activity transfer at weight $a-J_*$ with mask $r_\mu$, and $U_\mu'$ its counterpart after applying the differential. Set
\[
X_\mu=\sum_{j\ge0}U_\mu^j Z_\mu,\qquad
B^*=B_0-\sum_\mu\Delta_\mu^{J_*}X_\mu .
\]
Omit $\mu$. Both transfers have empty low table. By \eqref{e:point-block} and finite triangular substitution their powers have summable norms bounded in sum by $p(s)$. Write $\mathcal B_\delta Z_\mu=[e]$ and let $E(H)$ denote the commutator representative from \eqref{e:first-E} for $U$. Then
\[
\begin{aligned}
\mathcal B_\delta X_\mu
&=\left[\sum_{j\ge0}(U')^j e+
\sum_{i,j\ge0}(U')^i E(U^j Z_\mu)\right]=[\mathcal E],\\
\mathcal B_\delta B^*&=[\mathcal E],\qquad
(1-T)[B^*]=\mathcal B_\delta Y_l+[\mathcal E].
\end{aligned}
\]
The first identity holds on finite sums with $j<N$ and $i+j<N-1$. Then pass to the limit on tests. The last uses $T\Delta_\mu^{J_*}=\Delta_\mu^{J_*}\mathcal U_\mu$ for the corresponding density transfer $\mathcal U_\mu$.

\step{The two rows at the output}
In the original coordinates define
\begin{equation}\label{e:bstar}
\begin{aligned}
(Y,v)&=\mathbb G_o^{-1}(Y_l,0),\qquad y^*=-v,\\
x^*&=A_{\rm det} B^*-\mathscr A\big((\ell+\delta)\rho_Y-g_2(W,Y)\big)
-S_M\delta y^* ,
\end{aligned}
\end{equation}
where $\delta$ acts on the external letters. Denote the coefficients after changing the two bases by $C_{ij}$. With $s_2$ the parity of the second letter before interchange use
\[
\begin{aligned}
C^{00}(z,b)&=C_{00}(z,D_-z,b,D_2 b),\\
C^{10}(v,b)&=(-1)^{s_2}C_{10}(0,v,b,D_2 b),\\
C^{01}(z,w)&=C_{01}(z,D_-z,0,w).
\end{aligned}
\]
These maps and both coefficients in $\vartheta$ have norm $O_*(1)$ by the preceding estimates. The ordinary derivatives in $\mathscr A$ can be taken on its test by \eqref{e:weakshort}. We claim, with the selected input transfer and the output transfer varied as above, that
\begin{equation}\label{e:bilin}
\begin{aligned}
\mathcal E_\vartheta(z,b)&=D_o C^{00}(z,b)-
C^{10}(D_- z,b)-C^{01}(z,D_2 b),\\
\|\mathcal E_1\|+\|\mathcal E^\natural\|&\le p(s)d_o .
\end{aligned}
\end{equation}
To prove it, make the substitution of both primed columns again. From $(1-\mathbf T)Y=Y_l-\mathbf I v$, the multiplier formula in \eqref{e:ward-product} and \eqref{e:first-E} give
\[
(1-T)\mathcal B_\delta Y
=[(1-\mathbf T)B^*-\fC(Iv)-\mathbf I\delta v+\mathcal E] .
\]
Apply \eqref{e:single} to this specified source. Indeed the last-kernel representation of $\mathcal B_\delta(\mathbf T Y)$ has just the two-root remainder $m(V_0-W,\mathbf T Y)$, with $[V_0-W]=0$. Here $V_0$ represents the output divergence on the unmarked step. The other two terms $\mathcal B_\delta(Y_l-\mathbf I v)$ already have single representatives by the equations above. For the coefficient of $\lambda$ add to the source the transfer of the recovered constant coefficient. Thus we obtain $H$ with $[H]=\mathcal B_\delta Y$ and $ (1-\mathbf T)H$ equal to the activity inside the last brackets. Put $F_*=B^*-H$. Then
\[
\begin{aligned}
(1-\mathbf T)F_*+\mathbf I\delta y^*
&=-\fC(Iy^*)+\mathcal E,\qquad A_{\rm det} F_*-S_M\delta y^*=x^*,\\
\|F(x^*,y^*)-F_*\|+\|c(x^*,y^*)-\delta y^*\|&\le p(s)d_o
\end{aligned}
\]
by \eqref{e:cell-inv}. Put $\mathcal L=\ell+\delta$, $\gamma_X=g_2(W,X)$. In the test region
\[
\begin{aligned}
\rho_{F_*}&=\rho_{B^*}-\mathcal L\rho_Y+\gamma_Y,\\
\mathcal L\rho_{F_*}
&=\rho_{\mathcal E}+\gamma_{B^*}
-\{f,\rho_Y\}+\mathcal L\gamma_Y,
\qquad f=\rho_W .
\end{aligned}
\]
Use $\mathcal L^2=\{f,\cdot\}$ as in Lemma~\ref{l:actual-square}. The connected terms have tested size $O_*(d_o)$ by \eqref{e:weakshort}. For the bracket use $[Y]=T[Y]+[Y_l]-(Iv)Z$. The first term and $V H_2$ in $Y_l$ have a final kernel. The terms from $\boldsymbol Y$ in \eqref{e:shellone} are multipliers times the endpoint densities, each given by the final kernel with at most one commutator. Thus the derivatives at the common site use \eqref{e:last}, with two spare derivatives, and the bracket has the same bound. We conclude by \eqref{e:actual-square} that the two rows of the output differential are
\[
D_o(x^*,y^*)=(-\delta x^*,\delta y^*)+O_*(d_o)
\]
in original coordinates, since $A_{\rm det} F=x^*+S_M c$ and $\delta^2=0$. For parities $r,s_2$ the $10,01$ terms of $-\delta x^*$ have signs $ -(-1)^{r+s_2+1+r}=(-1)^{s_2}$ and $-(-1)^{r+s_2+1+r+s_2}=1$, respectively. The opposite row sign in $+\delta y^*$ cancels its change of parity. Only a primed input can give a primed letter. Taking the $00$ coefficient and changing bases proves \eqref{e:bilin} in the ring $\lambda^2=0$.

\subsection{The coefficient of the annulus}
Let $L^\flat_{o,j}$ be the left compression in relative degree $j$ of $o=+0,\mathcal J$. We first show, for every point activity $H$,
\begin{equation}\label{e:ann-weak}
\big|L^\flat_{o,j}\mathscr S^{-1}(\mathscr A\ell\rho_H,0)\big|
\le p(s)u^{1/8}\|H\|.
\end{equation}
The activity is held fixed as the test base point $p$ varies. It can depend on the original configuration and on $u$. In \eqref{e:bstar} the inverse acts once on the entire column $Y_l$. Thus $Y$ is an activity of this kind, and $Iv$ evaluates the same section on the fields. No inverse is taken with $p$ as an additional argument.

Keep the short part $H_{\rm sh}$ without omissions. On the common test region write $S=\log Z$ and let $S_*,\ell_*$ denote the reference quantities. We have
\[
\ell\rho_H-\ell_*H_{\rm sh}
=\ell_*(\rho_H-H_{\rm sh})+\{S-S_*,\rho_H\}.
\]
An omission, a long cover or the first additional background label in the difference costs $p(s)u$. The bracket marks a site of the specified group. Transfer each ordinary derivative to the Gaussian test using \eqref{e:gaussshift} and use the cover moment for the marked site. By \eqref{e:weakshort} the tested error is $O_*(u)\|H\|$. At each of the two step sizes $B$ the remaining critical term is
\[
\left.\mathfrak s(\partial_v)p_* A_{B,p}^0 H_{\rm sh}(v)\right|_{v=0}.
\]
The common tangent offset $v$ is set to zero after all derivatives. The term $\mathfrak s(0)$ is killed by $\pi_{\rm a}$. Moving the test base point to $\exp_p(uv)$ and polarizing the covariant derivatives gives, for $|\alpha|\ge1$,
\[
\partial_v^\alpha A_{B,p}^0 H_{\rm sh}(0)
=u^{|\alpha|}\nabla_{(\alpha)}(A_B H_{\rm sh})(p)+O_*(u)\|H\| .
\]
Let $m=|\alpha|$ and $F_B=A_B H_{\rm sh}$. Absorb the symmetrized coefficient $C_m$ of the differential into the dual test. On the compact target,
\[
\begin{aligned}
|\ip{C_m^*\psi}{u^m\nabla^{(m)}F_B}|
&=u\,|\ip{\nabla^*(C_m^*\psi)}
{u^{m-1}\nabla^{m-1}F_B}|\\
&\le p(s)u\|\psi\|_{C^1}\|H\|.
\end{aligned}
\]
Only one derivative has been transferred to $\psi$. The other scaled derivatives are bounded by the differentiated test estimate. For the inverse change of coordinates use
\[
\big|\ip{\psi}{(Q_u(a)-a(\cdot,0))w}_{L^2}\big|
\le p(s)u\|\psi\|_{C^1}\|w\|_\infty .
\]
This follows by reversing the kernel, parallel transporting $\psi$ and integrating its first difference against the absolute first moment. At critical weight the change of coordinates is the identity at zero frequency. Now \eqref{e:continuous-lower} gives \eqref{e:ann-weak}.

Let $\mathscr R$ be the first coordinate after left compression. For the two entries below use \eqref{e:bstar} in the following order. Normalize the required smooth norms of the inputs to one.
\begin{itemize}
\item
In $C^{00}$ both free columns are closed. Hence $D_-Z_-$ and $D_2 b$ are $O_*(u)$ by \eqref{e:tay3}. Removing both primed inputs costs $O_*(u)$. Only $e_1 e_2$ remains and its external differential is zero.
\item
In $C^{01}$ remove only $D_-Z_-$. The second input $w$ occupies its primed slot. The differential can send $e_1 e'_2$ to $e_1 e_2$. To reach $e_1 e'_2$ it would need $e'_1 e'_2$, already removed. This uses no smallness of $D_2 w$.
\end{itemize}
In both entries the tested $g_2(W,Y)$ is $O_*(d_o)\|Y\|$. Apply \eqref{e:ann-weak} to $Y$. The second coordinate does not reach the first row of $\cP_{o,j}$. In $B^*-B_0$ translate the entire root, retaining the common tangent offset. In the finite jet $\Delta_\mu^{J_*}$ becomes $(\ee^{\mathcal D_\mu}-1)^{J_*}$, whose lowest order $J_*=4n+21$ exceeds $A_0^{\rm ord}=3n+19$. Only the window and protection tails remain, of size $O_*(u)\|X_\mu\|$. This does not remove the relative differences inside $B_0$. Thus only for the indicated entries,
\[
\mathscr R C^{ij}=\cP_{o,j,x} A_{\rm det} B_0+
O_*(u^{1/8}+d_o),\qquad ij=00,01 .
\]
The error multiplies the fixed smooth norms of the inputs. In $B_0$ the ordinary and auxiliary root equations admit their frozen solutions up to $O_*(u)$ in the tests. For the latter, the position measure is
\[
\nu_\mu=\sum_{b\ge0}L^{(1-J_*)b}
\mathcal R_{r_\mu}^b\mathcal R_{h_\mu}\varphi,\qquad
\|\nu_\mu\|_{\rm TV}\le\frac{\|h_\mu\|_1}{1-L^{1-J_*}} ,
\]
Here $\varphi$ is the vertex spline and $\mathcal R_q$ refines a position by the mask $q$ and division by $L$. The supports stay bounded since the successive radii satisfy $r'\le r/L+C_L$. In the negative volume lift the $n$ legs give $L^{-n/2}$. Hence the ordinary frozen transfer has factor $L^{n/2}L^{-n/2}=1$ and the auxiliary transfer has factor $L^{1-J_*}$. Subtracting the series with the first term removed gives
\[
(1-L^{1-J_*}\mathcal R_{r_\mu})\nu_\mu
=\mathcal R_{h_\mu}\varphi .
\]
This is the frozen equation of \eqref{e:aux-shift} at $\vartheta=1$. Truncate the interpolation rows of these particular lifts at $C_1Q$, before integration against the position measures. By their bounded total variations the tails cost $p(s)\ee^{-cQ}$. The reading window for a general bounded input in \eqref{e:ann-weak} can still have radius $O(Q^2)$.

We give the error estimate on this same annulus. On substituting a short lift, separate the discrepancy $J_e$ between protections on the same support from the ordinary source error. The latter costs $p(s)(u+\ee^{-cQ})$ by the one-displacement estimate of Lemma~\ref{l:ctaylor}. In \eqref{e:edgeJ} use input size $O_*(1)$, writing $\mathbb G$ for the ordinary augmented matrix or its version with empty low table. Then
\[
\begin{aligned}
[J_e]&=m(J_e,F)=0,\\
\left\|\mathbb G^{-1}\binom{J_e}0-\binom{J_e}0\right\|
&\le \|\mathbb G^{-1}\|(\|\mathbf T J_e\|+|AJ_e|)
\le p(s)(u+\ee^{-cR^2}).
\end{aligned}
\]
Retain the subtracted column up to the first transfer or the original ordered test. The auxiliary input from the ordinary row already contains a transfer. The two short supports, including their one-step buffers, cannot meet for $|i-j|\ge A_*Q$. A common component therefore requires at least one background difference, a tail or one of the preceding source errors. In the connected norm of \eqref{e:farT} mark the first such factor in the tree estimate \eqref{e:tree-output}. For the ordinary and auxiliary rows entering this reading, \eqref{e:farseries} gives
\[
\begin{aligned}
\|S_{12}\|&\le p(s)(u+\ee^{-cQ}+\ee^{-cR^2}),\\
\|H_{12}\|&\le \|S_{12}\|\sum_{k=0}^{m_*-1}p(s)^k
\sum_{j\ge k}\binom jk 4^{k-j}
=\|S_{12}\|\sum_{k=0}^{m_*-1}p(s)^k(4/3)^{k+1}
=O_*(u).
\end{aligned}
\]
The extra row cannot feed back into these rows. In the separated term retain the entire Wick product, including all lines between the roots. The sum over the annulus costs $O(Q^2)$ positions times a fixed power of $Q$. This proves
\[
\mathscr R C^{ij}
=\cP_{o,j,x} A_{\rm fr} B_{0,\rm fr}+O_*(u^{1/8}) .
\]

Put $M=L\mathcal R_{q_0}$, $D=D_\mu$ and $\Delta=\Delta_\mu^{J_*}$ in this calculation. The mask identities preceding \eqref{e:aux-shift} and $\mathcal R_{q_0}\varphi=\varphi$ give
\[
(M-1)D\varphi=\Delta\mathcal R_{h_\mu}\varphi,\qquad
M\Delta=L^{1-J_*}\Delta\mathcal R_{r_\mu}.
\]
Summing $\sum_{b<m}M^b(M-1)D\varphi=(M^m-1)D\varphi$ gives
\[
\begin{aligned}
D_\mu\varphi+\Delta_\mu^{J_*}
\sum_{b=0}^{m-1}L^{(1-J_*)b}\mathcal R_{r_\mu}^b\mathcal R_{h_\mu}\varphi
&=(L\mathcal R_{q_0})^m D_\mu\varphi,\\
D_\mu\varphi+\Delta_\mu^{J_*}\nu_\mu&=-\partial_\mu\varphi .
\end{aligned}
\]
Indeed, if $p(X)=\sum_c p_c X^c$, the right side of the first line acts on $g$ by integrating $L^m\sum_c p_c g(x+c e_\mu/L^m)$ against $\varphi$. This tends to the integral of $\partial_\mu g$. Consequently the ordinary and auxiliary parts together give $-P_L H_j$ for $H_j(x)=\sum_r \chi(r)\xi(r)^j\varphi(x-r)$, $P_L=\partial_1-\ii\partial_2$.

The radii of the annuli grow as powers of $\log(1/u)$. We need an exponentially small error there. The same estimate will be used for scalar lines.

\begin{lemma}\label{l:longlines}
For $e=0,\frac12$ use the value rows $J_x,\bar J_y$ of \eqref{e:int} with the second row acting on the right. Write
\[
\begin{aligned}
\mathscr K_e(x,y)&=J_xG^{(e)}\bar J_y,&
G^{(0)}&=G^0,& G^{(1/2)}&=G_{1/2},\\
S_0(z)&=h_c(z),&
S_{1/2}(z)&=S_{\rm f}(z)=\frac{\gamma\cdot z}{2\pi|z|^2}.
\end{aligned}
\]
For $D=\partial_x^\alpha\partial_y^\beta$ through the orders of the jets in \eqref{e:int}, uniformly for $|x-y|\ge1$,
\begin{equation}\label{e:fermilong}
D\mathscr K_e(x,y)=D S_e(x-y)+O(\ee^{-c'|x-y|}).
\end{equation}
\end{lemma}
\begin{proof}
We rescale before differentiating. For a lattice difference $d$, \eqref{e:logG} and the unfolding of \eqref{e:sym} give
\[
G^{(e)}(d)=\kappa_e\id\,\id_{\{d=0\}}
+\int(\vartheta*\widetilde\vartheta)(z)S_e(d-z)\,\dd^2z .
\]
Indeed $-\gamma\cdot\partial h_c=S_{\rm f}$ and $W^2 C_{1/2}$ is integrable. Both rows have mass $\id$, since at zero momentum only the principal alias remains, with value $\id$. Put $R=|x-y|$, $F_e=\mathscr K_e-S_e(x-y)$. For $R$ large and $|a-x|+|b-y|\le R/2$, the convolution at $a-b$ differs from $S_e(x-y)$ by at most
\[
C(1+|a-x|+|b-y|)\sup_{|z|\ge R/3}|\nabla S_e(z)|
\le C'(1+|a-x|+|b-y|)R^{-1-2e}.
\]
The spline has bounded support. On the complement the convolution grows at most as $C(1+\log(2+|a-b|))$ by local integrability. Thus exponential decay of the two rows gives
\[
|F_e(x,y)|\le C R^{-1-2e}+C\ee^{-c' R}\qquad(R\ge1),
\]
including the contact term, for which $a=b$. For $E_e(x,y)=J_x\Gamma_L\bar J_y$, equations \eqref{e:freeblock}, \eqref{e:logscale} and Lemma~\ref{l:reproduce} give
\[
\begin{aligned}
\mathscr K_e(Lx,Ly)
&=L^{-2e}\mathscr K_e(x,y)-\id_{\{e=0\}}\sigma_L+E_e(Lx,Ly),\\
S_e(L(x-y))&=L^{-2e}S_e(x-y)-\id_{\{e=0\}}\sigma_L,\\
F_e(x,y)&=L^{2em}F_e(L^m x,L^m y)
-\sum_{j=1}^m L^{2ej}E_e(L^j x,L^j y).
\end{aligned}
\]
The first term on the last line is $O(L^{-m}R^{-1-2e})$. Each derivative of $E_e$ in the stated range is bounded by $C_D\ee^{-c_L R}$ by summing the three exponentially decreasing kernels. With $p=2e+|\alpha|+|\beta|$, the limiting series and its derivatives converge locally uniformly off the diagonal. Hence for $R\ge1$,
\[
|D F_e(x,y)|\le C_D\sum_{j\ge1}L^{pj}\ee^{-c_L L^j R}
\le C_D\ee^{-c_L L R/2}\sum_{j\ge1}L^{pj}\ee^{-c_L L^j/2}.
\qedhere
\]
\end{proof}

Thus the relevant entry is $c_\psi/\xi(x-y)$, or $2c_\psi/\xi(x-y)^2$ with $P_R$ at the second end, up to an error bounded on the annulus by $C\ee^{-c'D_0}$. The exponential estimate matters because a fixed inverse power of $Q$ need not be $O_*(u^\delta)$.

Near the second point $t'$ the spline moments give a monic polynomial $H_j$ in $\xi$ of degree $j$. Indeed all moments of $\varphi(x-r)$ about $x$ through degree $j$ are independent of $x$ by the zeros of the alias modes. Write $H_j(x)=h_j(\xi(x))$ there. On the inner circle $x=t'+r(\cos\theta,\sin\theta)$ the normal of the punctured region gives $n_1-\ii n_2=-\ee^{-\ii\theta}$. Since $P_L=2\partial_{\bar\xi}$, Stokes' formula gives, for $0\le j\le l$,
\begin{equation}\label{e:annres}
\begin{aligned}
-\int_{\R^2}\frac{P_L H_j(x)}{\xi(x-t')^{l+1}}\,\dd^2 x
&=\int_0^{2\pi}h_j\big(\xi(t')+r\ee^{-\ii\theta}\big)
r^{-l}\ee^{\ii l\theta}\,\dd\theta\\
&=2\pi[w^l]h_j(\xi(t')+w)=2\pi\id_{j=l}.
\end{aligned}
\end{equation}
This kills all lower moments of the change of anchor. In I, contract $n$ pairs. For III put
\[
W_H=\sum_{i,j}H^i{}_j(P_R v^j)\partial_{v^i}V,\qquad
H_\bullet=\sum_i U^i H_i,\qquad T_EH=(\tr H)1_E-H .
\]
In III leave $\bar v^a,v^b$ at the two ends, and also $U^i$ when it is present. The latter has no contraction with $\bar V$. The differentiated leg must contract, since an unpaired derivative raises the weight past the retained term. There remain $n-2$ ordinary contractions. Write $\epsilon$ for the alternating tensor of the unitary frame. Up to the common sign and scalar factors, we compute the unnormalized
alternating-tensor sum below. For $V=v^1\cdots v^n$ and the corresponding
$\bar V$, the Wick coefficient uses this sum divided by $(n-2)!$, since
a simultaneous reordering of the remaining pairs describes the same matching.
We include this normalization in $c_T,c'_T$.
\[
\begin{aligned}
\sum_{i,j,K}H^i{}_j\epsilon_{i b K}\epsilon_{j a K}
&=(n-2)!\sum_{i,j}H^i{}_j
(\delta_{ij}\delta_{ba}-\delta_{ia}\delta_{bj})\\
&=(n-2)!\big((\tr H)\delta_{ab}-H^a{}_b\big).
\end{aligned}
\]
In our convention, $v^b\bar v^{\bar a}$ has coefficient $Z^a{}_b$. Thus the negative leg gives the upper index. The multi-index $K$ runs through all orderings. Each line has the sign of its permutation from the odd pairing, which is also the sign in the alternating tensor on that end. Thus the orders of the ordinary contractions add with a common sign. At $n=2$ the empty $K$ gives the same formula. Writing $P_E^j$ for $\partial_E$-harmonic projection and suppressing $O_*(u^\delta)$ times the smooth norms, we have
\begin{equation}\label{e:pair4}
\begin{aligned}
\mathscr R C_{\rm I}^{00}(Z_-,Z_+)&=c_{\rm vac},\\
\mathscr R C_{\rm III}^{00}(Z_-,(W_H,0))&=c_T P_E^0 T_E H,\\
\mathscr R C_{\rm III}^{01}\big(Z_-,(\textstyle\sum_i U^i W_{H_i},0)\big)
&=c'_T P_E^1 T_E H_\bullet .
\end{aligned}
\end{equation}
Each constant is nonzero by \eqref{e:annres}, the indicated alternating contractions and $c_\psi\ne0$. This includes $n=2$.

\subsection{The relative bound for the negative volume}
We claim that for the two outputs $o=+0,\mathcal J$ and continuous inputs,
\begin{equation}\label{e:volswap}
L^\flat_{o,1}D_{o,0}^\natural
=\mathcal N_0\cP_{o,0}+O_{\rm op,*}(u^{1/8}),\qquad
\mathcal N_0(x,y)=(0,x).
\end{equation}
In original coordinates take the two solutions $(F,c)$ and $(F^\natural,c^\natural)$ of the constant and first-order equations for a unit input $(x',y)$. Write $A=A_{\rm det}$ and $M_0$ for the one-step heat operator with its weight. As in \eqref{e:Fcell} take $v=x'-S_M\mathfrak s_u y_l$, so that $\|v\|\le p(s)u^{-1/5}$. Then
\[
\begin{aligned}
F&=\mathbf I v+O_*(u^{4/5}),\qquad
\mathbf T F=\mathbf I M_0 v+O_*(u^{4/5}),\\
\mathbb G\binom{\mathbf I S_M M_0 v}{\bar M_0 M_0 v}
&=\binom{\mathbf I[(1-M_0)S_M+\bar M_0] M_0 v}
{(\bar M_0 S_M-S_M\bar M_0) M_0 v}
+O_*(u\|v\|)\\
&=\binom{\mathbf T F}0+O_*(u^{4/5}).
\end{aligned}
\]
By inversion, $F^\natural=\mathbf I S_M M_0 v+O_*(u^{4/5})$. Apply \eqref{e:cell-inv} only to these lifts and use the true inverse bound separately,
\[
\begin{aligned}
A\mathbf T U&=M_0 A U+O_*(u^{4/5}),\quad U=F,F^\natural,\qquad
A\mathbf I h=\bar M_0 h+O_*(u)\|h\|,\\
\|F^\natural\|+\|c^\natural\|&\le\|\mathbb G^{-1}\|\|\mathbf T\|\|F\|
\le p(s)\|(x',y)\|\quad\text{by }\eqref{e:last}.
\end{aligned}
\]
At critical weight $\cP M_0^j=\cP+O_*(u)$ for $j=O(\log R)$ by moving each step to the smooth test. Before replacing $\cP$ by $L^\flat$, the integration by parts in the proof of \eqref{e:ann-weak} gives $\cP A\fC(Iy)=O_*(u)$. Thus, for $U=F,F^\natural$,
\[
\begin{aligned}
\cP A(1-\mathbf T)U&=\cP(1-M_0)AU+O_*(u^{4/5})=O_*(u^{4/5}),\\
\cP c&=-\cP A\big((1-\mathbf T)F+\fC(Iy)\big)+O_*(u)=O_*(u^{4/5}),\\
\cP c^\natural&=\cP A\big(\mathbf T F-(1-\mathbf T)F^\natural\big)+O_*(u)\\
&=\cP(x'+S_M c)+O_*(u^{4/5})=\cP x'+O_*(u^{4/5}).
\end{aligned}
\]
The first coordinate of the differentiated arrow has $\mathscr A\ell\rho_{F^\natural}$ and a contact of size $O_*(d_o)$. Now \eqref{e:ann-weak}, the reversed kernel bound and \eqref{e:continuous-lower} prove \eqref{e:volswap}. On a smooth free closed critical input $Z=(X,0)$ there is also a norm estimate,
\[
(F^\natural,c^\natural)=(\mathbf I S_M M_0X,\bar M_0 M_0 X)+O_*(u),
\qquad D^\natural Z=\mathcal N_0 Z+O_*(u).
\]
Substitute the displayed pair in the two equations. The constant terms cancel by $\bar M_0=1+(M_0-1)S_M$ and $\mathfrak s(0)X=0$.

In I vary the first root. In III vary the second. For closed columns $Z_1,Z_2$ as above, the three terms from derivatives of the bilinear maps in \eqref{e:bilin} are bounded after compression by $p(s)(u^2+d_o+u)$ by \eqref{e:emptyH} and $D_i Z_i=O_*(u)$. Thus, for some $\delta>0$,
\begin{equation}\label{e:bothswap}
\begin{aligned}
L^\flat_{+0,1} C_{\rm I}^{10}(\mathcal N_0 Z_-,Z_+)
&=\mathcal N_0\cP_{+0,0} C_{\rm I}^{00}(Z_-,Z_+)+O_*(u^\delta),\\
L^\flat_{\mathcal J,1} C_{\rm III}^{01}(Z_-,\mathcal N_0 Z_2)
&=\mathcal N_0\cP_{\mathcal J,0} C_{\rm III}^{00}(Z_-,Z_2)+O_*(u^\delta).
\end{aligned}
\end{equation}
Use \eqref{e:zr} and the first line before multiplying the unit estimate by $r_0$. At the same time use \eqref{e:bilin} at $\vartheta=1$ and $\|M_{+0,0}\|\le N$ to get
\begin{align*}
L^\flat_{+0,1} C_{\rm I}^{10}(D_-z_-,z_+)
&=(0,c_{\rm vac}r_0)+O_*(u^\delta|r_0|+d_o)\\
&=M_{+0,0}L^\flat_{+0,0} C_{\rm I}^{00}(z_-,z_+)
-L^\flat_{+0,1} C_{\rm I}^{01}(z_-,D_+z_+)+O_*(d_o)
=O_*(\rho).
\end{align*}
Choose $u$ small enough that the coefficient of $|r_0|$ in the error is below $|c_{\rm vac}|/2$. We obtain
\begin{equation}\label{e:r0}
|r_0|+\|D_-z_-\|\le p(s)\rho .
\end{equation}
To control the output $\mathcal J$, use the right geometric shift of the positive volume. Set
\[
v_*=Gz_+,\qquad b_{\rm id}=C_{\rm III}^{00}(z_-,v_*).
\]
By \eqref{e:shift-int} and \eqref{e:zr},
\[
\begin{aligned}
D_{\mathcal T}v_*&=G D_+z_++O_*(d_o)=O_*(\rho),\\
v_*&=(P_R V,0)+O_*(u),\qquad
P_R V=\sum_j(P_Rv^j)\partial_{v^j}V=W_{1_E}.
\end{aligned}
\]
For the second line, first take $Z_+$ in the original coordinates. Its lower input is zero, so that $Y=0$ in \eqref{e:shift-both}. The higher differences kill its retained Taylor polynomial. The ordinary difference acts by $P_R$ since $p(\ee^D)=D+O(D^{J_*})$. The error in the smooth test and the replacement of $Z_+$ by $z_+$ both cost $O_*(u)$. In the last equality the signs from moving a differentiated odd leg to the front and taking the left derivative cancel.

By \eqref{e:r0}, \eqref{e:bilin} and \eqref{e:pair4},
\[
D_{\mathcal J} b_{\rm id}=O_*(\rho),\qquad
L^\flat_{\mathcal J,0} b_{\rm id}
=\big(c_T(n-1)1_E,0\big)+O_*(u^\delta).
\]
By \eqref{e:volhar} this spans the output of $L^\flat_{\mathcal J,0}$. Write it as a scalar in the indicated frame and abbreviate $L_j=L^\flat_{\mathcal J,j}$. For a continuous input $w$ let
\[
a(w)=L_0 w/L_0 b_{\rm id},\qquad w^\circ=w-a(w)b_{\rm id}.
\]
Then $L_0w^\circ=0$. Since $\|H_{\mathcal J,0}\|\le p(s)$ by \eqref{e:emptyH}, \eqref{e:curved} gives
\[
L_1 D_{\mathcal J}w
=a(w)L_1 D_{\mathcal J} b_{\rm id}
+L_1 D_{\mathcal J}^2 H_{\mathcal J,0} w^\circ
=O_*(\rho\|w\|).
\]
Define $\mathscr C w=L^\flat_{\mathcal J,1} C_{\rm III}^{01}(z_-,w)$. One last application of \eqref{e:bilin}, to $z_-$ and arbitrary $w$ in degree zero of $\mathcal T$, gives
\begin{equation}\label{e:boundC}
\|\mathscr C\|\le p(s),\qquad
\|\mathscr C D_{\mathcal T}\|\le p(s)\rho .
\end{equation}

\subsection{Separate tests of the two rows}
Write $\mathscr C_x,\mathscr C_y$ for the projections of $\mathscr C$ onto $\HH_\partial^1(E)$ and $\ker\nabla|_E$, respectively. For smooth critical algebraic representatives in the indicated degrees of $\mathcal T$, we have, to within $O_*(u^\delta)$ times the smooth norms,
\begin{equation}\label{e:separateC}
\begin{aligned}
\mathscr C_x(0,X_0)&=0,\qquad
\mathscr C_y(0,W_H)=c_TP_E^0 T_E H,\\
\mathscr C_x(\textstyle\sum_i U^i W_{H_i},0)&=c'_T P_E^1T_E H_\bullet .
\end{aligned}
\end{equation}
The first two equalities follow by taking $Z_2=(X_0,0)$ in \eqref{e:bothswap} and using \eqref{e:pair4}. The last one is the last line of \eqref{e:pair4}. In all three $Z_-$ can be replaced by $z_-$ at cost $O_*(u)$.

Only the direction from the lower input to the upper output is small here. We keep the reverse map as a bounded term.

\subsection{The two orders of the right charges}
Use subscripts $0,1$ for $+n,\mathcal T$, and $G$ for the right shift. Let $q_+,q_-$ denote the free right charges. On each of the four edges obtained by adding a single right parameter put
\[
\mathbb D_\pm=
\begin{pmatrix}\widehat D_{\rm in}&0\\
\widehat Q_\pm&\widehat D_{\rm out}\end{pmatrix},\qquad
\widehat E_\pm=\widehat D_{\rm out}\widehat Q_\pm+
\widehat Q_\pm\widehat D_{\rm in}.
\]
The first parameter becomes an external label on the next edge. The bounds for each $\widehat E_\pm$ follow by taking the lower left block of the square in \eqref{e:vol-bounds}. Define
\begin{equation}\label{e:etaG}
\begin{aligned}
\mathcal X&=\widehat Q_+\widehat Q_-+\widehat Q_-\widehat Q_+,\qquad
\widehat E_G=\widehat D_1 G-G\widehat D_0,\\
b&=(\mathcal X-G)z_+,\qquad Y=\widehat D_1 b .
\end{aligned}
\end{equation}
For $V$ each free right leg obeys $q_+v=0$, $q_-v=P_Rx$ modulo the auxiliary term killed by $q_+$, and $q_+P_Rx=P_Rv$. Terms on different legs cancel in opposite orders. The leading shift is $P_R V$. Thus $\|b\|=O_*(u)$ by the smooth estimate and $z_+-Z_+=O_*(u)$. On multiplying out in the indicated order we get
\begin{equation}\label{e:sixY}
Y=(\mathcal X-G)\widehat D_0z_+-\widehat E_G z_+
+\sum_{\sigma=\pm}\big(\widehat E_\sigma\widehat Q_{-\sigma}
-\widehat Q_\sigma\widehat E_{-\sigma}\big)z_+ .
\end{equation}

We need an improved estimate for the second term. Work first in original coordinates at $Z_+$. Here $Y(z)$ of \eqref{e:shift-both} and its multiplier vanish. In that equation $Y'$ uses the scale coordinate $c$, which is unchanged in $\widehat D_0$. Hence $[F(GZ_+)]=[F^\#-Y']$, $c(GZ_+)=-v'$ and $(\widehat E_G Z_+)_y=0$ exactly. By \eqref{e:viota},
\begin{align*}
(\widehat E_G Z_+)_x
&=\mathscr A_{h+1}\left(-d_R\Delta_1+
\sum_\mu a_\mu\Delta_\mu^{J_*}R_\mu-g_2(W,Y')\right),\\
R_\mu&=\ell\rho_{K_\mu(F)}-\rho_{K_\mu(F(\widehat D_0 Z_+))}.
\end{align*}
In $R_\mu$ add and subtract $\rho_{K_\mu(F_1)}$. The terms are the small difference following \eqref{e:aux-shift}, the original contact and $-\rho_{K_\mu(U_1)}$. All have a factor $d_o$. The $J_*$th difference annihilates the retained polynomial, so only $O_*(u d_o)$ remains. Also $Y'=O_*(u)$. Estimate the main difference at the positive origin $+n$. In the degrees of its first two differentials, let $\ell'$ count the multivector legs and put $q=g+n+\ell'$ for relative degree $g$. Write $\nu=v-h=v-n/2$ at $+n$. No translation letter occurs here.
In \eqref{e:jetbudget} each multivector leg has weight at least $3/2$ and
absolute charge at most one, since the auxiliary field is not observed.
The remaining charge costs at least $\tfrac12\max(0,|q|-\ell')$ in weight. Hence
\[
0\ge\nu\ge \tfrac32\ell'-\tfrac12(g+\ell')-\tfrac n2+\tfrac12\max(0,|q|-\ell')
\ge\ell'+\tfrac12(|q|-q)\ge0 .
\]
Thus $\ell'=0$, $q\ge0$ and the whole low table is critical. This argument is confined to the origin. On the intermediate edges we use \eqref{e:veX}. The scale coordinate $e_{0,[0]}$ is $O_*(u d_o)$ by \eqref{e:strongsquare}. The critical value of $e_{\iota,[0]}$ is independent of $\iota$ by \eqref{e:viota} and the equation following it. It follows that
\begin{align*}
\mathscr A_{\rm fr}\Delta_{1,[0]}&=S_*e_{1,[0]}=O_*(u d_o),\\
\mathscr A_{h+1} d_R\Delta_1
&=P_R^{\rm jet}\mathscr A_{\rm fr}\Delta_{1,[0]}+O_*(u d_o)
=O_*(u d_o),\qquad \widehat E_G z_+=O_*(u d_o).
\end{align*}
The jet operator differentiates only the worldsheet variables. The identity uses the translation before setting the common tangent offset to zero, $p(\ee^D)-D=O(D^{J_*})$ and $(h+1)-(v+1)=h-v$. The last estimate uses \eqref{e:shift-int} on the difference of the positive columns.

For the first term of \eqref{e:sixY} use \eqref{e:point-w} with the ordered contact at the centre of the chart. This gives
\[
\widehat D_0z_+=w_0+O_*(u^{1/8}\rho),\qquad
\|w_0\|_{C^{0,1/2}}\le p(s)\rho .
\]
The leading table has only positive lowest legs. On its two rows $\widehat Q_\sigma$ has principal action $\mathfrak q_\sigma=\operatorname{diag}(q_\sigma,-q_\sigma)$. The first component of $G$ on a first input is $P_R$. On a scale input, applying $p_*(1-T)=0$ to the equation of $Y(z)$ gives $-v=P_Ry$ to leading order, and the first component from $\mathfrak bY$ is an algebraic boundary. The two right charges anticommute to $P_R$ on the right legs and to $P_R$ modulo an Euler boundary on the left legs. Thus the leading algebraic projection of $\mathcal X-G$ is zero on both rows. Put $\lambda=u^{1/(16l)}$ as in \eqref{e:xyfree}. Smooth once in the bundle of lowest legs, using parallel transport. With $w_\lambda=S_\lambda w_0$ we obtain
\begin{equation}\label{e:holdshift}
\begin{aligned}
\|w_0-w_\lambda\|_\infty+\lambda^{l+1/2}\|w_\lambda\|_{C^l}
&\le p(s)\lambda^{1/2}\rho,\\
\|i\pi_{\rm a}p_* (\mathcal X-G)\widehat D_0z_+\|
&\le p(s)\big(u^{1/8}+u^{1/8}\lambda^{-l}+\lambda^{1/2}\big)\rho\\
&\le p(s)u^{1/(32l)}\rho .
\end{aligned}
\end{equation}

\subsection{Removing the complementary frequencies}
Set $D=D_{\mathcal T}$ and $\mathsf P=i\pi_{\rm a}p_*$. Bound the sum in \eqref{e:sixY} before taking projections. By \eqref{e:zr}, \eqref{e:shift-int} and \eqref{e:vol-bounds} we have $\|Y\|\le p(s)\rho$. On the other hand \eqref{e:boundC} on $b$ and $\rho=O_*(u^2)$ give
\begin{equation}\label{e:sumdy}
\begin{aligned}
|\mathscr C Y|&\le p(s)(\rho+d_o)\|b\|\le p(s)u\rho,\\
\|DY\|&=\|\widehat D_1^2 b+(D-\widehat D_1)Y\|
\le p(s)(u d_o+d_o\rho)\le p(s)u d_o .
\end{aligned}
\end{equation}
Let $\chi_\tau(k)=\chi(k/\tau)$ be a smooth cutoff supported in $|k|\le2\tau$ and equal to one for $|k|\le\tau$. Write $C_\tau=Q_u(\chi_\tau)$ and here take $\tau=u^{1/4}$. On the negative weights use the exact contraction of \eqref{e:dnu}. At weight zero use
\[
b_{0,\tau}=(1-\chi_\tau)
\begin{pmatrix}0&\lambda_0^{-1}\\0&0\end{pmatrix}
+\chi_\tau h_\circ,\qquad
d_0(0)h_\circ+h_\circ d_0(0)=1-i\pi_{\rm a}.
\]
The symbol anticommutator is $1-\chi_\tau\mathsf P$ up to the term
$\chi_\tau\{d_0(k)-d_0(0),h_\circ\}_+$, of rescaled norm $O_*(\tau)$. With the fixed cutoff $\chi$ above, split
\[
\begin{aligned}
 (1-\chi_\tau)\lambda_0^{-1}
 &=(\chi-\chi_\tau)\lambda_0^{-1}\\
 &\quad -1+\chi+(1-\chi)(\lambda_0^{-1}+1).
\end{aligned}
\]
Extend the cut-off quotients by zero near the origin. By
\eqref{e:dnu}, for $k\ne0$,
\[
 \lambda_0^{-1}+1
 =-\frac{\exp(-s_0|k|^2/2)}{1-\exp(-s_0|k|^2/2)} .
\]
Thus the second line is a constant plus a fixed Schwartz
symbol. The constant multiplies the parallel identification
from the second row to the first, so it composes exactly
in \eqref{e:quant}. The fixed remainder costs $O_*(u)$
in composition by \eqref{e:comp}.

In the first term only annuli $|k|\asymp q=2^j\tau$,
$j\ge0$, $q\lesssim1$, are needed. The quadratic zero gives
$O_*(q^{-2})$ for the rescaled seminorms. In either order
\eqref{e:twokernel} with widths $u,u/q$ costs at most
$p(s)u q^{-3}$ per annulus. The term $\chi_\tau h_\circ$
costs $O_*(u/\tau)$ in composition. Thus the operator norm
costs $O_*(\tau^{-2})$ and the total composition error is
bounded by
\[
 p(s)u\big(1+\tau^{-1}+\sum_{j\ge0}(2^j\tau)^{-3}\big)
 \le C p(s)u\tau^{-3}.
\]
For the comparison with the actual symbol use the weaker
exponent $3/4$. For the quantized lowering $H_\tau$ we obtain
\[
\begin{aligned}
\|H_\tau\|&\le p(s)\tau^{-2},\\
\|1-C_\tau\mathsf P-DH_\tau-H_\tau D\|
&\le p(s)(\tau+u^{3/4}\tau^{-2}+u\tau^{-3})\le p(s)u^{1/4}.
\end{aligned}
\]
Apply this estimate to $Y$ and then apply $\mathscr C$. By \eqref{e:sumdy},
\begin{equation}\label{e:sumproj}
|\mathscr C C_\tau\mathsf P Y|
\le p(s)(u\rho+u^{-1/2}\rho^2+u^{1/2}d_o+u^{1/4}\rho)
\le p(s)u^{1/4}\rho .
\end{equation}
For the outer charge the same product calculation, without the inverse factor, applied on the edge gives
\[
\|C_\tau p_*\widehat Q_\sigma w-
\mathfrak q_\sigma C_\tau p_*w\|
\le p(s)(u^{3/4}+u/\tau+\tau)\|w\|.
\]
The last $\tau$ bounds the variation of the symbol on the support of $\chi_\tau$. Keep $\mathfrak q_\sigma$ on the input side of $\pi_{\rm a}$. Denote by $\mathcal R_\sigma(X)$ the coefficient of the right parameter in the main term of \eqref{e:veX}, with the full edge differential in place of $\sigma$ there. Put
\[
\mathsf Y=\sum_{\sigma=\pm}
\big(\mathcal R_\sigma(q_{-\sigma}V)
-\mathfrak q_\sigma\mathcal R_{-\sigma}(V)\big).
\]
In the positive terms in \eqref{e:sixY} use $\widehat Q_{-\sigma}z_+=(q_{-\sigma}V,0)+O_*(u)$ and then \eqref{e:veX}. In the negative terms use $w=\widehat E_{-\sigma}(V,0)$ of norm $O_*(d_o)$ in the outer charge estimate. Only after these replacements remove $C_\tau$ from the smooth $\mathsf Y$, at cost $O_*((u/\tau)d_o)$. The first two terms were bounded in \eqref{e:holdshift} and just before it. Thus
\begin{equation}\label{e:foursquare}
\|C_\tau\mathsf P Y-i\pi_{\rm a}\mathsf Y\|
+|\mathscr C i\pi_{\rm a}\mathsf Y|\le\eps(s)\rho .
\end{equation}

\subsection{The endomorphism components}
The bound \eqref{e:foursquare} holds for the sum on the actual curve. With all tests, kernels and projections fixed, write $\mathscr T_s o=\mathscr C i\pi_{\rm a}\mathsf Y(o)$. The leading expression in \eqref{e:veX} is linear in the two free summed classes. Thus
\[
\|\mathscr T_s\|\le p(s),\qquad |\mathscr T_s o(s)|\le\eps(s)\rho .
\]
In the real finite-dimensional decomposition write
\[
\begin{aligned}
o&=b+\iota_0 e_0+\iota_1 e_1,\qquad
e_0\in\ker\nabla|_E,\quad e_1\in\HH_\partial^1(E),\\
|b|&\le C B_o,\qquad B_o=|\mathfrak r o|+|\kappa|+|\tau|.
\end{aligned}
\]
Here $\iota_0,\iota_1$ include the conjugate components, and $b$ consists of the pure and mixed form classes. Linearity gives $|\mathscr T_s(o-b)|\le p(s)B_o+\eps(s)\rho$ on that curve. We compute the two columns of the fixed linear map. For $g=1,0$ in the first and second rows at $\mathcal T$, the charge and character conditions are
\[
m=g+4j,\qquad q=n-4j,\qquad H=1+q/2,\qquad j\ge0,\quad q\ge-1 .
\]
The right weight exceeds the positive minimum by one. The possibilities are
$(P_Rv)v^{q-1}$, $(P_Rx)v^q$, $(P_R\bar x)v^q$ and $\bar v v^{q+1}$, omitting inadmissible exterior powers. In the first row there are at most $n+1$ legs. An ordinary derivative or a negative leg would need at least $m+q+1=n+2$. Thus the first row has weight $n+1$ under the central circle. By \eqref{e:separateC} the second row contributes only a small error in the first reading. Within a row $j>0$ leaves extra left legs which cannot pair with $\bar V$. For $j=0$ an ordinary derivative cannot pair with $\bar V$. If it remains on the external leg of the second row, its coefficient is in $T$ or $\bar T$, whose degree-zero harmonic spaces vanish by \eqref{e:volhar}. Also $v^{n+1}=0$. The surviving types are
\[
\sum_i U^iW_{H_i}\qquad\text{and}\qquad W_{H_0}.
\]

Consider the term $S_*\sigma e_X$ in \eqref{e:veX}. Its one-parameter coefficient is $S_*(s_L e_\pm+q_\pm e^{(0)})$. The first summand is a left boundary, including after applying the other charge. For the second, the bracket with $u_{\rm f}$ has at most $n$ legs. The covariance with $f_0$ could retain $n+1$ legs only with one line between the roots. Move derivatives on the summed field to its other factors, leaving the point end unchanged. For $X=V,q_-V$ the point end has weight at most one, including its derivative, and the summed field has base weight at most $1/2$. A dual displacement has no random part. Thus
\[
v_{\rm out}\ge v_X+2-\tfrac12-1=v_X+\tfrac12 .
\]
This exceeds the critical weight. We need the second row only on $\iota_0 e_0$, where $f_0=0$. Each remaining bracket has a single Hamiltonian pairing of total weight two. The constant diagonal interpolation rows reproduce that pairing. Any derivative on the summed leg acts by transpose. Thus these particular coefficients can be evaluated in the free differential.

\step{The scale coordinate}
In the free table only, restore the right translation letter $\gamma$ with $d_C\gamma=-\alpha\beta$. Write
\[
S=d_C+s_L+\alpha q_++\beta q_-+\gamma P_R+\alpha\beta h+\cdots .
\]
Choose closed lifts agreeing in the original axis quotient by lifting the primitive of any change of representative and subtracting its full differential. For the even summed density $u_{\rm f}$, the Hamiltonian derivation $A$ is odd. Take the mixed coefficient of $SA+AS=0$, writing subscripts $0,+,-,\gamma,+-$ for the coefficients of $1,\alpha,\beta,\gamma,\alpha\beta$. This gives
\[
[q_+,A_-]_++[q_-,A_+]_+
=A_\gamma-[s_L,A_{+-}]_+-[h,A_0]_+ .
\]
In this entry no new left parameter occurs. On $V$ the second term is a boundary and $hV=A_0 V=0$ in the selected class. Indeed $h$ acts on the opposite auxiliary pair, and the parameter-free density has no dual leg. The minus sign on the second row of $\mathfrak q_\sigma$ cancels the minus sign in $\mathsf Y$. Thus the required coefficient is
\[
\pi_{\rm a}(A_+q_-+A_-q_++q_+A_-+q_-A_+)V=\pi_{\rm a}A_\gamma V .
\]

\step{The one-form coordinate}
For the odd density $f_0$ the Hamiltonian derivation $B$ is even. The corresponding coefficient of $[S,B]=0$ is
\[
[B_+,q_-]+[B_-,q_+]=[s_L,B_{+-}]+[h,B_0]-B_\gamma .
\]
The first term gives a boundary on $V$. Since $hV=0$ and $B_0V$ has at most $n+1$ legs in the degree requiring $n+2$, the second term has zero projection. A change by a boundary changes the translation coefficient by a left commutator and $[P_R,J_0]=0$, since the evolutionary derivation $J_0$ has no explicit worldsheet coordinate.

\step{Evaluation of the two translation coefficients}
The boundary argument just given also applies to $A_\gamma$, with the graded commutator. We may therefore compute both coefficients on the representatives of Proposition~\ref{p:origin}. Work modulo the free equations, set $c'=\gamma+\xi_R$, $D_R=d_C+\alpha q_++\beta q_-+c'P_R$, and write $f=v^j\bar v^{\bar l}$. The right mixed pair has the representative
\[
\begin{aligned}
&\xi_R\big(\alpha q_+ f+c'q_-q_+ f\big),\\
D_R(\alpha q_+f)&=\alpha\beta q_-q_+f+\alpha c' P_Rq_+f
=-D_R(c'q_-q_+f).
\end{aligned}
\]
Here $q_+^2=q_-^2=0$, $q_+q_-q_+=P_Rq_+$, and $d_Cc'=-\alpha\beta$. In the quotient $c'=0,\ \alpha\beta=0$ this is $\xi_R\alpha q_+f$. At $\alpha=\beta=0$, its coefficient of $\xi_R\gamma$ is
\[
q_-q_+ f=-q_-(v^j P_R\bar x^{\bar l})
=-(P_Rx^j)P_R\bar x^{\bar l}+v^jP_R\bar v^{\bar l}.
\]
To compute this coefficient off the equations, restrict to the positive left axis with $\alpha=\beta=0$, retaining $\gamma$. The differential becomes
\[
D'=s_L+\xi_LP_L+(\gamma+\xi_R)P_R .
\]
Indeed the auxiliary covariance pairs $F$ with $\bar F$, so no $a^2$ correction occurs in \eqref{e:off}. In particular $s_Lv=s_L\bar v=0$. Projection onto the free equations still has acyclic kernel. To see this, filter by the number of letters $a,\gamma,\xi_L,\xi_R$ and at the lowest order use the equation-pair contraction
at the opening of Section~\ref{s:eqpairs}. The homotopy and the differential preserve the subalgebra omitting the right fermions and their duals. Hence two closed lifts of the same restricted class differ by a boundary, and a representative in this subalgebra admits a lift in it. This applies to the scalar product $-(P_Rx^j)P_R\bar x^{\bar l}$, since $P_R U=0$ and $P_LP_R x=P_LP_R\bar x=0$ modulo the equations. For a single right form leg the two possible lifts modulo the equations are $\alpha v+c'P_Rx$ and $\beta\bar v+c'P_R\bar x$. On restriction both have only scalar derivatives. Thus neither the mixed forms nor a left endomorphism times a right leg needs the dual $\eta_-$ pairing with $V$.
For the term containing the right fermions put
\[
\begin{aligned}
s_L\eta_+^j&=P_Lv^j,\qquad s_L\eta_-^{\bar l}=P_L\bar v^{\bar l},
&w&=v^jP_R\bar v^{\bar l},\\
J&=\eta_+^jP_R\bar v^{\bar l}-v^jP_R\eta_-^{\bar l},
&s_LJ&=(P_Lv^j)P_R\bar v^{\bar l}+v^jP_RP_L\bar v^{\bar l}=P_Lw .
\end{aligned}
\]
\[
D'\big(\xi_R\gamma(w+\xi_L J)\big)
=\xi_R\gamma\xi_L(P_L w-s_L J)=0 .
\]
Only the second term of $J$ pairs with $V$. Transposition in the sum gives $+(P_Rv^j)\eta_-^{\bar l}$. With $\widehat H_0$ the right mixed coefficient, the kinetic pairing therefore gives $\pi_{\rm a}A_\gamma V=c_0 W_{\widehat H_0}$, $c_0\ne0$. Use the normalization $H_0=c_0\widehat H_0/2$, so that varying both right charges by a common factor $1+t h_i$ on an eigendirection varies the translation by
\[
\left.\frac{\dd}{\dd t}\right|_{0}(1+t h_i)^2 P_Rv^i=2h_i P_Rv^i,
\qquad \pi_{\rm a}A_\gamma V=2W_{H_0}.
\]
For the one-form multiply the representative by $U^i+\xi_L P_L x^i$, with $U^i=a u^i$, and contract against $H_{i,j\bar l}$. Write $(H_i)^k{}_j=g^{k\bar l}H_{i,j\bar l}$. The left descent is now
\[
s_L\big((P_Lx^i)w-U^iJ\big)
=(P_L U^i)w+U^i P_Lw=P_L(U^iw).
\]
In the term with $\eta_-$ transpose $P_R$ in the sum. Since $P_R U^i$ is an Euler boundary, $-P_R(U^i v^j)$ leaves $-U^i P_Rv^j$. The nondegenerate kinetic pairing therefore gives
\[
\pi_{\rm a} B_\gamma V=c\sum_i U^i W_{H_i},\qquad c\ne0 .
\]
All these transpositions take place at the frozen target point. In particular no worldsheet derivative falls on the coefficients of the one-form. For $\iota_0 e_0$ the bracket uses a two-leg term and leaves at most $n$ legs. Every first-row algebraic class has $m+|q|\ge n+1$, so this coordinate has zero first row before the two-root test. For $\iota_1 e_1$ keep its entire lower reading $B_{01}(s)e_1$. By \eqref{e:separateC}, up to errors at most $\eps(s)|e_j|$ on the respective inputs,
\begin{equation}\label{e:endobound}
\begin{aligned}
\mathscr T_s\iota_0 e_0&=\binom{0}{2c_T P_E^0 T_E H_0},\\
\mathscr T_s\iota_1 e_1&=\binom{-c c'_T P_E^1 T_E H_\bullet}{B_{01}(s)e_1},
\qquad \|B_{01}(s)\|\le p(s).
\end{aligned}
\end{equation}
On the scalar and trace-free summands $T_E$ has eigenvalues $n-1,-1$. Since the splitting is orthogonal and parallel, $T_E$ commutes with $\partial_E,\partial_E^*$, hence with $P_E^j$. In particular
\[
\begin{aligned}
T_E^{-1}Z&=\frac{\tr Z}{n-1}1_E-Z,\qquad
\|T_E^{-1}\|_{\mathrm{op}}=1,\\
T_E^{-1}P_E^1\Big(\sum_i U^i T_E H_i\Big)&=P_E^1H_\bullet .
\end{aligned}
\]
By \eqref{e:Ecomplex} and the metric identification of the endomorphism summand, $H_0,P_E^1H_\bullet$ are $e_0,e_1$ up to fixed invertible parallel normalizations. Here $P_E^1$ acts on the entire one-form. Applying the inverses to $\mathscr T_s(o-b)$ in order from the upper row down, with $|e_j|\le C d_o$, gives
\begin{equation}\label{e:ends}
\begin{aligned}
|e_1|&\le p(s) B_o+\eps(s)\rho,\\
|e_0|&\le p(s)(B_o+|e_1|)+\eps(s)\rho
\le p'(s) B_o+\eps'(s)\rho .
\end{aligned}
\end{equation}
Primes in the last line denote enlarged bounds.

\section{Vanishing of the finite-dimensional error}\label{s:van}
Write $u=\ee^s$, $s<0$, and $R=\exp\sqrt{-s}$. On this half-line we write $p(s)$ for a bound of the form $CR^k$ and $\eps(s)$ for one of the form $C\ee^{\delta s}R^k$ with $\delta>0$. The constants may change at each occurrence. Every fixed power of $p$ times $\eps$ still tends to zero at the left end.

\subsection{The two projections}
The entries with $k=-1$ recover the two mixed forms. For $k>0$ we separate the modes by their growth rates. Two thresholds allow us to use the same finite samples on both sides of the separation, without having to determine the reflection sign on the low representations.

Let $M$ be a nonflat irreducible factor of complex dimension $n$. Put $T=T^{*1,0}M$ and choose a parallel holomorphic volume form $\Omega$ of norm one. The letters $U$ and $V$ distinguish the two copies of $T$. Write all $U$'s before all $V$'s. The parallel isometry
\[
\Lambda^p T\otimes\Lambda^j T\longrightarrow\Lambda^{p,n-j},
\qquad \alpha\otimes\beta\longmapsto
\alpha\wedge\iota_{\beta^\sharp}\bar\Omega
\]
identifies the kernel of the $\partial$-Laplacian on the left, acting on the first factor with the induced connection on the second, with the harmonic forms on the right. Set
\[
\HH^r=\bigoplus_{p+j=r}\HH_{p,j},\qquad
\HH_{p,j}\simeq H^{p,n-j}(M),\qquad
\mathscr M=\bigoplus_{\substack{0\le r\le n\\ c=0,1}}
\Hom(\HH^r,\HH^{r+c}).
\]
On the exterior algebra put $E=\sum V^a\partial_{U^a}$, $F=\sum U^a\partial_{V^a}$. Under the isometry, $F$ on each bidegree is exterior multiplication by the Kähler form times a constant of modulus one. Indeed, removing $V^{a_l}$ and moving $U^{a_l}$ to its place gives sign $(-1)^{p+l-1}$, whereas moving the corresponding conjugate covector gives $(-1)^{p+j-l}$. The quotient is independent of $l$. The Kähler identities therefore restrict $F$ and $E=F^*$ to the harmonic spaces. On $\mathscr M$ define
\begin{equation}\label{e:SL}
\begin{aligned}
\mathsf E X&=E_{r+c}X-XE_r,&\mathsf F X&=F_{r+c}X-XF_r,\\
\mathsf Y&=[\mathsf E,\mathsf F],&
\cS&=\mathsf E+\mathsf F=\cS^* .
\end{aligned}
\end{equation}
Here and below the matrix norm comes from the Hilbert--Schmidt inner product. On a matrix entry let $k=j_{\rm out}-j_{\rm in}$. Then $\mathsf Y$ acts by $2k-c$, and $\mathsf E,\mathsf F$ change $k$ by $1,-1$. In particular
\[
[\mathsf Y,\mathsf E]=2\mathsf E,\qquad
[\mathsf Y,\mathsf F]=-2\mathsf F,\qquad
\mathsf E^*=\mathsf F.
\]
Let $Q$ be the orthogonal projection retaining the entries
\begin{equation}\label{e:forbidden}
k\not\equiv 0\pmod4\quad(c=0),\qquad
k\not\equiv 0,1\pmod4\quad(c=1).
\end{equation}
On the block of degree shift $c$ define, for $b=1,3$,
\begin{equation}\label{e:obs}
Q_b=Q\,\id_{\{k\ge c+(b+1)/2\}} .
\end{equation}
\begin{lemma}\label{l:observ}
\[
\ker Q_b\cap\ker(\cS-\lambda)=0\qquad(\lambda>b,\ b=1,3).
\]
\end{lemma}
\begin{proof}
In a nonzero block of an eigenvector $X$ put $p=\max\{k:X_k\ne0\}$. Since $\mathsf F$ lowers $k$, $Y=\ee^{-\mathsf F}X$ has the same top component. The two commutators in \eqref{e:SL} give
\[
\ee^{-\mathsf F}\cS\ee^{\mathsf F}
=\cS+[\cS,\mathsf F]+\tfrac12[[\cS,\mathsf F],\mathsf F]
=\cS+\mathsf Y-\mathsf F=\mathsf E+\mathsf Y .
\]
At $q=\min\{k:Y_k\ne0\}$ this gives $\lambda Y_q=(2q-c)Y_q$. Thus
\[
b<\lambda=2q-c\le 2p-c
\quad\Longrightarrow\quad p\ge c+(b+1)/2
\quad(c=0,1,\ b=1,3).
\]
Suppose $Q_b X=0$. By \eqref{e:forbidden}, either $p\equiv0\pmod4$ or $c=1,\ p\equiv1\pmod4$. The first case gives $p\ge4$ and $X_{p-1}=0$, contradicting $\mathsf E X_{p-1}=\lambda X_p$. In the second, $p\ge5$ and $X_{p-2}=0$. Hence
\[
\lambda^2 X_p=\lambda\mathsf E X_{p-1}
=\mathsf E\mathsf F X_p=(2p-1)X_p ,
\qquad \mathsf E X_p=0 .
\]
This excludes $p=5,\ b=3$. Otherwise $p-3\ge 1+(b+1)/2$ and $p-3\equiv2\pmod4$. Thus $X_{p-3}=0$, whence
\[
\begin{aligned}
\mathsf F X_{p-1}&=\lambda X_{p-2}-\mathsf E X_{p-3}=0,\\
0=\|\mathsf F X_{p-1}\|^2
&=\lambda^2\|X_p\|^2+(2p-3)\|X_{p-1}\|^2>0 ,
\end{aligned}
\]
by $[\mathsf E,\mathsf F]=\mathsf Y$. This contradiction holds on the whole eigenspace.
\end{proof}

\subsection{Recovery of the mixed components}
The following two entries are taken before applying $Q_b$. We record the normalization to specify the role of the complete multiplicity spaces. For $j=1,2$ put $\sigma_1=\kappa\in H^{1,1}(M)$, $\sigma_2=\tau\in H^{2,1}(M)$ and
\[
R_1 X=\pi_{n,0} X_{n,0}|_{\HH_{n-1,1}},\qquad
R_2 X=\pi_{n,0} X_{n-1,1}|_{\HH_{n-2,1}} .
\]
In $X_{r,c}$ the second index is the degree shift. In $\pi_{n,0}$ the subscripts count $U,V$. For $Y\in\HH_{n-j,1}$ write $\widehat Y\in H^{n-j,n-1}(M)$ for its image. Let
\[
T_{\sigma_j}Y=\sum_{\substack{|I|=j\\ k,l}}
(\sigma_j)_{I\bar l}\,g^{k\bar l} U^I\partial_{V^k}Y ,
\qquad
[a\Omega]_\Omega=a .
\]
Here $I$ is strictly increasing and the derivative is a left derivative. In a unitary coframe with $\Omega=U^1\cdots U^n$ each monomial $Y=U^J V^k$ satisfies
\[
\begin{aligned}
T_{\sigma_j}Y&=(-1)^{n-j}\sum_I
(\sigma_j)_{I\bar k} U^I U^J,\\
\sigma_j\wedge\widehat Y
&=(-1)^{n-j}\sum_{I,l}(\sigma_j)_{I\bar l}
U^I U^J\wedge \bar U^l\wedge\iota_{\bar e_k}\bar\Omega
= (T_{\sigma_j} Y)\wedge\bar\Omega .
\end{aligned}
\]
Consequently
\begin{equation}\label{e:hodgeentry}
[\pi_{n,0}T_{\sigma_j}Y]_\Omega
=\frac{\int_M\sigma_j\wedge\widehat Y}
{\int_M\Omega\wedge\bar\Omega}.
\end{equation}
Only the final projection is harmonic. For a basis $(\sigma_{j,l})_l$ orthonormal with respect to Riemannian volume use $\widehat Y_{j,l}=*\overline{\sigma_{j,l}}$ with the complex-linear extension of the real Hodge star. If $R_j X=b_j\pi_{n,0}T_{\sigma_j}+E_j$, $b_j\ne0$, then
\[
\begin{aligned}
\sigma_j
&=\frac{\int_M\Omega\wedge\bar\Omega}{b_j}
\sum_l[(R_j X-E_j)Y_{j,l}]_\Omega\,\sigma_{j,l},\\
|\sigma_j|&\le C_j\bigl(|X|+\norm{E_j}\bigr).
\end{aligned}
\]
The tests here are made on the factor, with trivial target transport, before projecting states onto deck invariants. Equivariance of the background gives covariance of the reading on arbitrary inputs. In particular, if $g^*\Omega=\chi(g)\Omega$, then $g^*(\Omega\wedge\bar\Omega)=|\chi(g)|^2\Omega\wedge\bar\Omega=\Omega\wedge\bar\Omega$. No averaging of the individual volume forms is used.
The empty sum is zero. This also covers $H^{2,1}(M)=0$. The calculation applies to nonparallel harmonic representatives.

\subsection{The entries of the two corrections}
\begin{lemma}\label{l:twomixed}
For the primitives of \eqref{e:ab-prim}, chosen equivariantly in the four phases,
\begin{equation}\label{e:primage}
\begin{gathered}
Q_3 J_{\rm pr}=0,\qquad |J_{\rm pr}|\le p(s)d_o,\\
R_j J_{\rm pr}=b_j\pi_{n,0}T_{\sigma_j}+O_*(u d_o),\qquad
j=1,2,\quad b_1 b_2\ne0 .
\end{gathered}
\end{equation}
\end{lemma}
\begin{proof}
Average the choices of primitive over the four phases. A boundary $Lv$ changes the reading by $p_0\{P,Lv\}=-p_0 L\{P,v\}=0$ in the indicated column. At the top degree the bracket has $r+c+2$ legs before pairing and $r+c$ after it. Evaluation at zero momentum retains each unpaired old leg and kills any derivative on it. The remaining operation is the derivation extension
\[
\Hom(\mathcal V,\Lambda^{c+1}\mathcal V)
\longrightarrow\Hom(\Lambda^r\mathcal V,\Lambda^{r+c}\mathcal V),
\qquad\mathcal V=T\oplus T .
\]
At most one $V$ is removed and at most $c+1$ are added. Harmonic projection preserves $j$. Hence $-1\le k\le c+1$, so $Q_3J_{\rm pr}=0$. The size bound follows from \eqref{e:momentU} and the fixed linear choice in \eqref{e:ab-prim}.

For the second assertion temporarily keep $a,\alpha$ independent. Denote $u_L=u', u_R=v'$ and use $\xi_L,\xi_R$ for the horizontal letters. On restoring the shifted translation variables to the horizontal letters, a mixed term in the quotient by the free field equations has the representative
\[
(\sigma_j)_{I\bar l}\mathcal U^I\xi_R P_R\bar x^{\bar l},
\qquad \mathcal U^i=a u'{}^i+\xi_L P_L x^i .
\]
Here $P_L,P_R$ are the two translations. Indeed the two positive and negative single legs before restriction are $a u'+c'_L P_Lx$ and $\beta\bar v'+c'_R P_R\bar x$. Set $\beta=0$, $c'_L=\xi_L$, $c'_R=\xi_R$. The endomorphism term for $f=H_{i\bar j}v'{}^i\bar v'{}^{\bar j}$ is polynomially exact. With the right generators $\widetilde A,\widetilde B$ its restriction is
\[
\xi_R(\alpha\widetilde A f+\xi_R\widetilde B\widetilde A f)
=\xi_R\alpha\widetilde A f=s_{\rm tot}(-\xi_R f).
\]
Multiplication by a closed left leg gives the analogous identity in degree three. For the mixed term $s_{\rm tot}\bar v'=\alpha P_R\bar x+\xi_RP_R\bar v'$ and $s_{\rm tot}\mathcal U=0$ in the quotient. Use the primitive
\[
-\alpha^{-1}\xi_R(\sigma_j)_{I\bar l}
\mathcal U^I\bar v'{}^{\bar l}.
\]
To return to the full complex use the contraction for the Euler pairs. Its homotopy fixes the parameters and each subsequent step increases the parameter or horizontal degree, both bounded in the finite table. Thus no lower power of $\alpha$ appears. At power $-1$ set $\alpha=0$ in the differential acting on the residue. With $\eta^{\bar l}=c_{\rm kin}g^{k\bar l}\eta_{v'{}^k}$, $c_{\rm kin}\ne0$, the kinetic pairing gives
\[
s_L\eta^{\bar l}=P_L\bar v'{}^{\bar l},\quad
s_L P_Lx=a P_L u',\qquad s_L u'=s_L\bar v'=0 .
\]
Write $w_t=a u'{}^{i_t}$ and $\psi=w_1\cdots w_j\bar v'{}^{\bar l}$. A lift of the residue with its tensor coefficient suppressed is
\[
\begin{aligned}
&-\xi_R\psi+\xi_L\xi_R J(\psi),\\
J(\psi)&=\sum_{t=1}^j(-1)^{t-1}
w_1\cdots w_{t-1}P_L x^{i_t}w_{t+1}\cdots w_j\bar v'{}^{\bar l}
+(-1)^j w_1\cdots w_j\eta^{\bar l}.
\end{aligned}
\]
In fact $s_L J(\psi)=P_L\psi$ by the graded product rule, which cancels the horizontal derivative of the first term. In the quotient the dual leg disappears and the first $j$ terms in $J$ give the expansion of $\mathcal U^I$. Any discrepancy between lifts of this residue is a boundary by the Euler contraction. Removing it at power $-1$ can add only regular terms at the other powers.

The matrix element takes one $V$ to no $V$. The right power $h$ satisfies
\[
h\equiv-1\pmod4,\qquad h\ge-1,\quad j-1-h\ge-1,\qquad
j\in\{1,2\}\ \Longrightarrow\ h=-1 .
\]
This excludes both the reflected pole and all polynomial changes of representatives. The only possible pairing is between $\eta^{\bar l}$ and $V^k$. The sum fixes the paired momentum to zero. The two interpolation rows have constant multiplier one and the kinetic pairing gives $c_{\rm kin}g^{k\bar l}$. With the ordering sign and the signs of \eqref{e:prop} this gives $b_j\ne0$ in \eqref{e:primage}. More precisely, in \eqref{e:prop} the $R_1$ reading uses
$\mathfrak D$ and the $R_2$ reading uses $-\mathfrak B$.
In \eqref{e:ab-prim} one has respectively $L b=-u_0$ and $L a=f_+$,
where $u_0=(i_A o_p)_0$ and $f_+=(i_W o_w)_1$ are already the
frozen sums.
For the comparison in value on the original supports, use
\eqref{e:root-approx} and the ensuing recovery of $U$ at $v'=o$
for the first, and the first estimate of \eqref{e:fvfree} at $v=o$
for the second. The fixed linear choices on the finite table
preserve the error $O_*(u d_o)$.
\end{proof}

\subsection{A test on one half-line}
We now isolate the implications of the analytic estimates. The spaces and the matrices $\mathbb B$, $\mathfrak r$ below are fixed. The two residual coordinates are denoted by $o=(o_p,o_w)$, and $m$ is the first column of the two-row compression at the common parameter $z=1$. Write $d_o=|o|$, $N$ for the supremum of the norm of the full compression on the two parameter discs, and $\rho=N+d_o$. Thus $|m|\le C N$. The symbol $J_{\rm pr}$ denotes the correction obtained from the two primitives, and $G$ the ordered second derivative in the first row.

\begin{proposition}\label{p:half}
Suppose the following estimates hold along a single half-line $-\infty<s\le s_*$, with locally absolutely continuous $a,o,\widetilde m,C_s$. Derivatives are required almost everywhere.
\begin{align}
d_o&\le p(s)\ee^{4s},&
N&\le p(s)\ee^{2s},&
N&\le C_0|m|+p(s)d_o,\label{e:h0}\\
|a-\mathfrak r o|+|\dot a+\mathbb B a|&\le\eps(s)d_o,&
\max\Re\Spec(-\mathbb B)&\le1 .\notag
\end{align}
\begin{equation}\label{e:h1}
\begin{aligned}
\widetilde m&=m+(G,0)+J_{\rm pr},&
Q_3 J_{\rm pr}&=0,\\
|G|+|J_{\rm pr}|&\le p(s)d_o,&
|Q(m+(G,0))|&\le\eps(s)\rho,\\
\dot{\widetilde m}&=\cS\widetilde m+C_s\dot o+g_s,&
\norm{C_s}+\norm{\dot C_s}&\le\eps(s),\qquad |g_s|\le\eps(s)\rho .
\end{aligned}
\end{equation}
Assume also, with $b_1 b_2\ne0$ fixed, that
\begin{equation}\label{e:h2}
\begin{aligned}
\|R_j J_{\rm pr}-b_j\pi_{n,0}T_{\sigma_j}\|&\le\eps(s)\rho,\quad j=1,2,\\
|e_0|+|e_1|&\le p(s)(|\mathfrak r o|+|\kappa|+|\tau|)+\eps(s)\rho,\\
d_o&\le C_0(|\mathfrak r o|+|\kappa|+|\tau|+|e_0|+|e_1|).
\end{aligned}
\end{equation}
Then $d_o=N=0$ on $(-\infty,s_\dagger]$ for some $s_\dagger\le s_*$.
\end{proposition}
\begin{proof}
Put $Z=\widetilde m-C_s o$. By the product rule,
\begin{equation}\label{e:no-speed}
\dot Z-\cS Z=g_s+(\cS C_s-\dot C_s)o,\qquad
|\dot Z-\cS Z|+|Q_3 Z|\le\eps(s)\rho .
\end{equation}
Here $Q_3J_{\rm pr}=0$ and $Q_3 Q=Q_3$. For $Q_1$, and separately for the entries with $k=-1$, we have
\[
\begin{aligned}
|Q_1 Z|&\le p(s)d_o+\eps(s)\rho,\\
R_j Z-R_j J_{\rm pr}
&= R_j Q(m+(G,0))-R_j C_s o .
\end{aligned}
\]
By \eqref{e:hodgeentry} and \eqref{e:h2}, with $W=|a|+|Z|$,
\[
\begin{aligned}
|\kappa|+|\tau|&\le C_1 |Z|+\eps(s)\rho,\\
d_o&\le p(s) W+\eps(s)\rho,\\
\rho&\le C_0 |Z|+p(s)d_o
\le (C_0+p(s)^2)W+p(s)\eps(s)\rho .
\end{aligned}
\]
Choose $s_*$ smaller so that $p(s)\eps(s)<1/2$. Absorb this term first and substitute back into the middle inequality. It follows that
\begin{equation}\label{e:relative}
\begin{gathered}
d_o\le\rho,\quad \rho\le p(s)W,\quad W\le p(s)\ee^{2s},\\
|\dot a+\mathbb B a|+|\dot Z-\cS Z|+|Q_3 Z|
\le\eps(s) W.
\end{gathered}
\end{equation}
We have used no comparison of $|\dot o|$ with $|o|$.

Set $Y=(a,Z)$, $D_0=(-\mathbb B)\oplus\cS$ and $E=\dot Y-D_0Y$. Use $W=\|Y\|$. For $b=1,3$ put
\[
\alpha_b=b+\tfrac12,\qquad
M_b(s)=\sup_{v\le s}\ee^{-\alpha_b v}W(v),\qquad
\delta(s)=\sup_{v\le s}\eps(v).
\]
Enlarge $\eps$ to cover both of the bounds
\[
\|E(v)\|\le\eps(v)W(v),\qquad
\|Q_b Z(v)\|\le\eps(v)W(v)+\id_{\{b=1\}}p(v)d_o(v).
\]
We have $\delta(s)\to0$ as $s\to-\infty$. Whenever $M_b(s)<\infty$ we claim
\begin{equation}\label{e:sample}
M_b(s)\le C\delta(s)M_b(s)+
C\id_{\{b=1\}}\sup_{v\le s}\ee^{-\alpha_b v}p(v)d_o(v).
\end{equation}

Let $P_-$ retain all of $a$ and the eigenspaces of $\cS$ with eigenvalue $\le b$. By \eqref{e:h0} and the Jordan form,
\[
\|\ee^{tD_0}P_-\|\le C\ee^{(b+1/4)t}\qquad(t\ge0).
\]
For $v\le s$, variation of constants from $v-T$ to $v$ and passage to $T=\infty$ give
\[
\ee^{-\alpha_b v}\|P_-Y(v)\|
\le C\lim_{T\to\infty}\left(\ee^{-T/4}+\delta(s)\int_0^T\ee^{-t/4}\dd t\right)M_b(s)
=4C\delta(s)M_b(s).
\]

For the remaining components let \(\lambda_1,\ldots,\lambda_d\) be the distinct eigenvalues of \(\cS\) and \(Z_i\) the corresponding components. For \(0\le j<d\) use the same formula backwards over the fixed time \(j\). Writing \(E_Z\) for the second component of \(E\), we obtain
\[
\begin{aligned}
\sum_{i=1}^d(\ee^{-\lambda_i})^j Q_b Z_i(v)
&=Q_b Z(v-j)+\int_0^j Q_b\ee^{(t-j)\cS}E_Z(v-t)\,\dd t,\\
\ee^{-\alpha_b v}\left\|\int_0^j Q_b\ee^{(t-j)\cS}E_Z(v-t)\,\dd t\right\|
&\le C_d\delta(s)M_b(s).
\end{aligned}
\]
The Vandermonde determinant $\prod_{i<k}(\ee^{-\lambda_k}-\ee^{-\lambda_i})$ is nonzero. The matrix therefore has a fixed inverse. For $\lambda_i>b$, Lemma~\ref{l:observ} and compactness of the unit sphere in that eigenspace give $\|Z_i\|\le C_i\|Q_b Z_i\|$. Hence
\[
\ee^{-\alpha_b v}\|(1-P_-)Y(v)\|
\le C\left(\delta(s)M_b(s)+\max_{0\le j<d}\ee^{-\alpha_b(v-j)}
\|Q_b Z(v-j)\|\right).
\]
If there is no such eigenvalue the left side is zero. Taking the supremum in both bounds proves \eqref{e:sample}.

Choose $s_\dagger$ with $C\delta(s_\dagger)<1/2$ for both values of $b$. First $M_1(s)<\infty$ by \eqref{e:relative}. Since $p(v)d_o(v)\le C\ee^{7v/2}$ by \eqref{e:h0}, for $s\le s_\dagger$ we have
\[
M_1(s)\le C'\sup_{v\le s}\ee^{(7/2-3/2)v}=C'\ee^{2s},
\qquad W(s)\le\ee^{3s/2}M_1(s)\le C'\ee^{7s/2}.
\]
Thus $M_3(s_\dagger)<\infty$. Now \eqref{e:sample} gives $M_3(s_\dagger)\le M_3(s_\dagger)/2$. Hence $W=0$ on this half-line, and \eqref{e:relative} gives $d_o=N=0$ there.
\end{proof}

The bound proportional to $W$ in \eqref{e:relative} is essential. For example $a(s)=\ee^{4s}$, $\mathbb B=0$, $Z=0$ satisfy the same initial decay and an absolute bound $|\dot a|\le4\ee^{4s}$, while $a$ never vanishes.

\begin{lemma}\label{l:commonchoice}
One choice of the block, the weights, the windows and the degrees works in \eqref{e:Breal}, Proposition~\ref{p:actual-comp} and the tests for \eqref{e:h0}--\eqref{e:h2}. This choice is uniform for $\|\mu\|\le 2R^K$, for any one fixed $K$, after decreasing the upper bound on $u$.
\end{lemma}
\begin{proof}
Use \eqref{e:orders} and the spline order specified there. The same choices will be used on the two sheets of Section~\ref{s:tips}. Fix the hole radius $h_0>10m$ now. For \eqref{e:lists} take the smaller lower bound and the larger finite range for the plane and the single cone. The proof of Lemma~\ref{l:conesquares} uses only the free operators. The two bounds for the gradients needed in \eqref{e:commT} and \eqref{e:oneD} are, by \eqref{e:tipshell},
\[
\sup_j\sum_{b(i)=j}a_i^2\le C,\qquad
\sup_i a_i^2\le C/L.
\]
The first keeps the interface constants bounded independently of $L$. The second replaces $C_*/L^2$ by $C_*/L$ per omitted fine site as in \eqref{e:tipforce}. In the estimates below take common bounds in coarse units for these two geometries. Fix $0<\lambda<1,\ 4/3<p<2$, and then $\epsilon$ in \eqref{e:penalty}, leaving $q_i\ge c_g s_i^2$. Use the decay exponent of Lemma~\ref{l:commutator} in Lemma~\ref{l:boundary}. Choose the two precision losses $\sigma,\theta$, then $M_*,\eta$ as in \eqref{e:DS}. The requirements on $A_*,\delta$, in this order, can be met since
\[
\lim_{A_*\to\infty} A_*^{p-2}=0,\qquad
\lim_{\delta\downarrow0} A_*^2\delta^{3p-4}(1+|\log\delta|)^4=0 .
\]
In particular $b_*,\rho>0$ can now be fixed. Take $0<9a_0<a_1$ and $0<2b'_0<b'_1<\min(b_*\rho,c_g)/4$, leaving room for the finitely many intermediate weights. All remaining restrictions on the odd integer $L$ can be met together. In \eqref{e:weights-act}, \eqref{e:payD} and \eqref{e:other-inv} use
\[
\frac{(a_1+4)C}{a_0 L}+\frac{2C_*}{b'_0L}
+L^{p-2}+C'L^{-1/4}+C'L^{A_0^{\rm ord}+2}\ee^{-c'L}\longrightarrow0 .
\]
The $A_*$ used above to choose $\delta$ is the
large-field threshold. With $L$ and the required
orders fixed, take the separate distance threshold
in \eqref{e:farT} large enough for all those orders,
before fixing the larger shell buffers.
After fixing $L$, take the odd norm weight $w$ large enough for \eqref{e:odd-total} and $w^2\ge C_0$ in \eqref{e:tipminor}. The latter bound uses only the free operator on the reflected pair, with $P^2\eta_u=o(1)$. Choose the constants of \eqref{e:fixedscales} next, with the constant of $Q$ last. One may use $P_{\min}=\lceil Qq^4\rceil$, $J_{\rm win}\asymp Q^2$ and $P_0=\lceil 2P_{\min}+12J_{\rm win}\rceil$. For every fixed $k,\epsilon'>0$,
\[
Q^k=o(R^2),\quad R^ku^{\epsilon'}=o(1),\quad
R^k\exp(-c_Lq^3+Cq^2)+R^k\exp(-cP_{\min}/Q)=o(u^k).
\]
There is no factor $R^{kj}$ for $j$ as in \eqref{e:powav}. In \eqref{e:outside-in}, only $d+1$ steps can cost a power of $R$, and
\[
C_L^{j+1}(1+j)^{d+1}(1+C_L R^k)^{d+1}
\le C'_L R^{\beta_*\log_L C_L+(k+1)(d+1)}\quad(C_L\ge1).
\]
Proposition~\ref{p:augment} handles insertions of $T_e-T_c$ by the additional small factor $u$. Equations \eqref{e:actualroot2} and \eqref{e:actualroot} give $\|y\|_{(u)}=O_*(u^2)$, so $\|x_3+\xi_u(y)\|=O_*(u)$. Take $\alpha=1/2$ in Theorem~\ref{t:compat} and Proposition~\ref{p:local-solve}. The latter solves in the ball of radius $u^{1/4}$, on which $C R^k(u^{1/4}+u^{1/2})<u^{1/8}$ for small $u$. Thus one may use $1/8$ in Proposition~\ref{p:sums}. The estimates are uniform under the switches by \eqref{e:finiteG} and \eqref{e:powav}. In choosing $K$ for \eqref{e:curve}, the bound at $\mu=0$ is obtained first and is independent of $K$.
\end{proof}

\begin{corollary}\label{c:local}
Fix a nonflat representative $M$ and its finite stabilizer as in Section~\ref{s:result}. There exist $s_\dagger<0$ and a single invariant curve
\[
s\longmapsto\big(\mu(s),x(s)\big)
=\big(J_x\alpha(s),\,x_3+\xi_u(y(s,\mu(s)))\big),\qquad u=\ee^s,
\]
for which Proposition~\ref{p:actual-comp} holds and the estimates of Proposition~\ref{p:half} hold in the stated norms. In particular,
\begin{equation}\label{e:loczero}
s\le s_\dagger\quad\Longrightarrow\quad
o(s)=0,\qquad \mathcal F_{\ee^s}(x(s))=0,\qquad
M_r(z)=0\quad(0\le r\le n,\ |z|\le2)
\end{equation}
in both point charts. The representatives of \eqref{e:rootward} vanish, and every pair of successive arrows in \eqref{e:actual-square} has $D=\bar D$, $D^2=0$.
\end{corollary}
\begin{proof}
Apply Lemma~\ref{l:commonchoice}. Proposition~\ref{p:match} and \eqref{e:actualroot}--\eqref{e:actualroot2} give $x$ on the entire parameter ball. In particular the estimates \eqref{e:Breal}, \eqref{e:rootward} and \eqref{e:actual-square} hold before any choice of $\alpha$. Denote the second rooted representative by $N_{\rm rt}$ to distinguish it from the supremum $N$ of the compressed matrices. We have
\begin{equation}\label{e:jointdefect}
\begin{aligned}
\|x\|&\le p(s)u,\\
\|W\|+\|N_{\rm rt}\|+
\|D-\bar D\|+\|D^2\|+\|\bar D^2\|&\le p(s)d_o .
\end{aligned}
\end{equation}
Proposition~\ref{p:actual-comp} applies to this background, with the term $HD^2H$ in \eqref{e:curved}. Now use the solution of \eqref{e:curve}. Its speed satisfies $|\dot\mu|\le p(s)$. With $X=\partial_s+\partial_\mu[\dot\mu]$, \eqref{e:obscost} gives
\[
|\dot o|\le|\partial_s o|+
u^2\|u^{-2}\partial_\mu o\|\,|\dot\mu|
\le p(s)(u^4+u^5).
\]
Thus \eqref{e:EX} and \eqref{e:readfull} give
\[
|o|+|\dot o|=O_*(u^4),\qquad
\|X(\mathcal I_u o)\|
\le \|(X\mathcal I_u)o\|+\|\mathcal I_u\dot o\|
\le p(s)(|o|+|\dot o|).
\]
For \eqref{e:h0} use \eqref{e:aeq}, \eqref{e:Jpoint} and \eqref{e:Ncontrol}. In \eqref{e:aeq} the term $uU^V\dot o$ has already been included in the derivative of $uU^V o$. In the point equation \eqref{e:prop} the entire coefficient $C_s$
of $\dot o$ is retained. We use its separate bound
$\|C_s\|+\|\dot C_s\|\le\eps(s)$ there also at $\rho=0$,
without dividing by $\rho$. More explicitly, using \eqref{e:N1}, \eqref{e:QG}, \eqref{e:prop} and \eqref{e:primage}, we obtain
\[
\begin{aligned}
\|Q(m+(G_s,0))\|&\le p(s)u^{1/8}\rho,\\
\|\dot{\widetilde m}-\cS\widetilde m-C_s\dot o\|
+(\|C_s\|+\|\dot C_s\|)\rho&\le\eps(s)\rho,\\
\|R_jJ_{\rm pr}-b_j\pi_{n,0}T_{\sigma_j}\|
&\le p(s)u d_o\le p(s)u\rho .
\end{aligned}
\]
These give \eqref{e:h1} and the first line of \eqref{e:h2}, also at a zero of $o$. Equation \eqref{e:ends} supplies the second line.
To verify injectivity on the real residual space, take $\mathfrak r o=0$. In the restriction description following \eqref{e:descent3} this kills the $F_+$ entries, hence also the $F_-$ entries by reality. The pure types of the third restriction are then zero. The remaining form entries are harmonic and lie in
\[
I^2\cap\ker\Delta_d=H^{1,1}(M),\qquad
I^3\cap\ker\Delta_d=H^{2,1}(M)\oplus H^{1,2}(M).
\]
These vanish if $\kappa=\tau=0$, by reality again. The remaining summands of \eqref{e:classes} are the parallel part of $E_{\rm mix}$ and the two conjugate parts of the harmonic one-forms in \eqref{e:Ecomplex}. They vanish for $e_0=e_1=0$. Thus the map
\[
o\longmapsto(\mathfrak r o,\kappa,\tau,e_0,e_1)
\]
is injective between fixed finite-dimensional spaces. Its norm has a positive lower bound on the unit sphere, proving the last line of \eqref{e:h2}. Proposition~\ref{p:half} gives $N=d_o=0$, and \eqref{e:sizeexact} of Proposition~\ref{p:recover} gives $\mathcal F_u(x)=0$. Substitution into \eqref{e:jointdefect} proves the last assertion.
\end{proof}

\section{One normalization for all closed lattices}\label{s:flat}
For the integrated observables we return to the Lebesgue convention $Z_\Lambda^{\rm L},c_{u,\Lambda}$ in \eqref{e:velscalar}. Fix a compact simply connected, nonflat, Ricci-flat Kähler factor $M$ of complex dimension $n\ge2$, irreducible under restricted holonomy, and a finite group $\Gamma$ of holomorphic isometries. A parallel volume form used to compute on the cover can transform by a character. In the normalization of circumference one, fix
\begin{equation}\label{e:physicalscales}
\begin{aligned}
\ell&=2\pi,\quad B_{\rm ph}=\ell(n+1),\quad H_{\rm ph}=B_{\rm ph}+\pi+1,
\quad A_{\rm dur}=200(H_{\rm ph}+10),\\
P_{\min}&=\lceil q^{25}\rceil,\qquad
P=\operatorname{odd}(q^{28}),\qquad q=1+\log(1/u).
\end{aligned}
\end{equation}
Here $\operatorname{odd}$ denotes the nearest positive odd integer with a tie rounded up. In the lattice estimates $P$ will now be a width. We write the variable bounds $CR^j$ explicitly or use $O_*$. Fix the physical energy window first. Take the orders in \eqref{e:orders} and a sufficiently large even spline order. Choose the finite list of support margins, then the odd block ratio $L$, then the common odd-field weight. The lower bounds for this weight come from the internal contractions. Its increase scales both ends of an external linear leg by the same factor. Finally decrease $u$. In particular
\[
\frac{P_{\min}}{Q q^2}\asymp_L q^{17},\qquad
\frac{P_{\min}}{J_{\rm win}}\asymp_L q^{13},\qquad
\frac P{P_{\min}}\sim q^3 .
\]
The choice of period threshold does not change the common solution on the retained periods. Indeed the restriction solves the same recursion, and the difference at depth $m$ is bounded by $C_u^{m+1}\exp(-c L^m n_\Lambda/Q)\to0$ by the proof of \eqref{e:period-solution}. No derivative of the integer $P$ enters the local argument.

\subsection{The two identities at positive parameter}
Write ${\rm ph}$ for restriction to the physical density, without external parameters or dual legs. Let $\Lambda$ be a lattice quotient of shortest period $n_\Lambda\ge P_{\min}$. Assign commuting elements of $\Gamma$ and spin signs to its generators. For the data of Corollary~\ref{c:local}, we have
\begin{equation}\label{e:physicalroot}
\begin{aligned}
R_h^{\rm ph} Z^{\rm ph}_{L\Lambda}&=c_\Lambda Z^{\rm ph}_\Lambda
&&\text{for every spin choice},\\
\pi_{\le1}R_h Z_{L\Lambda}&=c_\Lambda\pi_{\le1} Z_\Lambda,\qquad
\pi_0 D Z_\Lambda=0
&&\text{for periodic spin on both cycles}.
\end{aligned}
\end{equation}
The second line is taken through the retained parameter orders. In fact \eqref{e:Fdef}, \eqref{e:Jb} and \eqref{e:loczero} give $\bar b=w_\infty^b=0$. By \eqref{e:red}, $U_{{\rm red},\Lambda}=0$ pointwise since the two integrated divergences agree by equivariance on the lift. Both transfer identities now follow from \eqref{e:period-exact}. For the last identity use the representatives of \eqref{e:rootward},
\[
\|\mathbf W\|_{\mathbb V}\le CR^j d_o=0,\qquad
\pi_0 D Z_\Lambda=\sum_i[W_i]_\Lambda=0 .
\]
This holds for each included torus since the zero space in \eqref{e:kernel} is the intersection over all these periods.

\subsection{The area term}
We show that $c_\Lambda=c_{u,\Lambda}$ of \eqref{e:blockscalar} is positive, including for twists. With the orientations of \eqref{e:truncnoise}, both $\det_{\R} A_u$ and $\det N_{\rm f}$ are positive. The bounds for the symmetric noise matrices pass to the twisted subspaces by Fourier decomposition with characters of the two commuting transports. For the constant odd traces put $\gamma_*=\ii\gamma_1\gamma_2$. Since $\gamma_*$ is a Hermitian involution anticommuting with the $\gamma_\mu$, \eqref{e:sym} gives
\[
\gamma_*G_{1/2}(p)\gamma_*=G_{1/2}(p)^*,\qquad
\gamma_*K_{1/2}(p)\gamma_*=K_{1/2}(p)^* .
\]
The symmetric truncations, frozen projections and scalar noise matrices preserve this relation. In particular for the odd matrix $T$ of \eqref{e:lng-log},
\[
\overline{\tr(T^m)_{xx}}
=\tr\big(\gamma_*(T^m)_{xx}\gamma_*\big)
=\tr(T^m)_{xx}.
\]
The constant exponential of the retained traces is real positive. All field-dependent Berezinians are still part of the activities. The remaining factors of $c_\Lambda$ in \eqref{e:blockscalar} are ordinary volumes, positive normalizations and positive changes of units.

For either positive noise matrix $D$ choose $b_0$ larger than its uniform upper bound. With $D\ge c_0\,1$ the expansion
\[
\log D=(\log b_0)1-\sum_{k=1}^\infty\frac{(1-D/b_0)^k}{k},
\qquad \|1-D/b_0\|\le 1-c_0/b_0<1
\]
converges in norm. A diagonal entry agrees with its lifted entry for $k<c n_\Lambda/Q$, since the range of a step is at most $C Q$. The remaining trace per site differs by at most $C\sum_{k\ge c n_\Lambda/Q}(1-c_0/b_0)^k$. The frozen short traces have range $C Q$ for the whole path. Using a cell of one block when necessary, we obtain a common real constant $f_u$, independent of spin and holonomies, with
\begin{equation}\label{e:areaconst}
\delta_\Lambda=\log c_\Lambda-(L^2-1)|\Lambda|f_u,\quad
|f_u|\le Cq^m,\quad
|\delta_\Lambda|\le C q^m|\Lambda|\ee^{-c n_\Lambda/Q}.
\end{equation}
The polynomial bound uses $|\log u|<q$ and $\log M_u<q^2$. The same proof, keeping all windings in space, bounds the discrepancy from the infinite time trace per site by $Cq^m\exp(-c T/Q)$ on a period generated by $(N,0),(k,T)$.

Define
\begin{equation}\label{e:xi}
\xi_\Lambda=\exp\left(-|\Lambda| f_u+
\sum_{j=0}^{\infty}\delta_{L^j\Lambda}\right).
\end{equation}
The absolute sum is bounded by $Cq^m|\Lambda|\sum_{j\ge0}L^{2j}\exp(-cL^j n_\Lambda/Q)$. Shifting its index gives
\[
\log\frac{\xi_{L\Lambda}c_\Lambda}{\xi_\Lambda}
=-(L^2-1)|\Lambda| f_u+\log c_\Lambda-\delta_\Lambda=0 .
\]

\subsection{Physical insertions}
Fix the background in \eqref{e:physicalroot}. Adjoin independent letters $\theta_i$ with $\theta_i^2=0$, commuting in the graded sense. Choose the parity of each letter to make its tagged insertion even. Let $\mathcal B(0)=0$ encode the prescribed insertions on the fine lattice. Move letters to the right in the given order to read a coefficient. Set
\begin{equation}\label{e:physicalmark}
\begin{aligned}
\mathcal T_\Lambda\mathcal B&=\Psi_\Lambda(K_{L\Lambda}+\mathcal B)
-\Psi_\Lambda(K_{L\Lambda}),\\
\mathscr I_\Lambda(\mathcal A)&=\xi_\Lambda
\int\mathcal Z_\Lambda^{\rm ph}(K_\Lambda+\mathcal A).
\end{aligned}
\end{equation}
On every prescribed word $I$,
\begin{equation}\label{e:markstep}
[\theta_I]\mathscr I_{L\Lambda}(\mathcal B)
=[\theta_I]\mathscr I_\Lambda(\mathcal T_\Lambda\mathcal B).
\end{equation}
Indeed the noise integrates to one, the physical change of variables preserves the integral and $\mathcal C_{H_+}$ raises parameter order. The physical multiplier in \eqref{e:red} is zero. Apply \eqref{e:blockscalar} before taking the coefficient, and use $\xi_{L\Lambda}c_\Lambda=\xi_\Lambda$. For a nonempty $I$, writing $\mathcal B_J=[\theta_J]\mathcal B$, the exact coefficient is
\[
[\theta_I]\mathcal T_\Lambda\mathcal B
=\sum_{\mathfrak p\ {\rm partition\ of}\ I}\!\!
\epsilon(\mathfrak p)D^{|\mathfrak p|}\Psi_\Lambda(K_{L\Lambda})
[\mathcal B_J:J\in\mathfrak p].
\]
The sign orders the letters, with the blocks ordered by their least indices. The factorial of the derivative order cancels the number of orders of these even tagged blocks. At two labels the terms are $D\Psi\,\mathcal B_{12}$ and the signed $D^2\Psi[\mathcal B_1,\mathcal B_2]$. The latter retains the intersections of enlarged supports. Extracting the coefficient of the coarse integral adds the product at two distinct outputs. These formulas iterate through every finite number of steps, even for a vanishing empty integral.

Here the length of a word is unrestricted at the fixed $u$. To see this, vary only the activity, leaving all kernels and changes of variables fixed. For $r$ labels give the letter algebra the norm
\[
\left|\sum_{I\subset\{1,\ldots,r\}} a_I\theta_I\right|_{\rm abs}
=\sum_I|a_I|,\qquad |ab|_{\rm abs}
\le\sum_{I\cap J=\varnothing}|a_I||b_J|\le|a|_{\rm abs}|b|_{\rm abs}.
\]
The estimate \eqref{e:tree-output} with no input derivatives applies in this algebra. Indeed the letters are never integrated, their signs have modulus one, and the only new sum at a label is already in its norm. For the fixed $u$, leave a radius $\epsilon_u>0$ below the smallness threshold of \eqref{e:nonlin}. Insert $\sum_{i=1}^r(\epsilon_u/r)B_i\theta_i$ with $\|B_i\|_{\rm in}\le1$. The entire additional input has norm at most $\epsilon_u$. Reading the coefficient of all the letters gives
\[
\|D_K^r\Psi_\Lambda[B_1,\ldots,B_r]\|_{\rm out}
\le C_u(r/\epsilon_u)^r,\qquad r\ge1 .
\]
Uniform absolute convergence on the smaller ball justifies coefficient extraction. In a sum over positions one can first distinguish one of these input labels and then sum the other labels from the balls meeting its component. The same argument preserves any unused cover margin. Only the bound on a word depends on $r$. We have not taken additional derivatives in the fields or raised the parameter orders of \eqref{e:orders}.

\subsection{Ordered coefficients with specified parents}\label{s:ordcoeff}
We need a version of \eqref{e:markstep} which fixes the representative of each single insertion. Keep the unmarked background and the scalar $c_\Lambda$ fixed. A marked label may carry a path of designated positions. For a singleton at $Lj+d$ with prescribed parent $j$, use $j$ in the support choice following \eqref{e:oneforce}. Only the two radius weights $p_r$ remain. The mask weight of this digit is already on the path. Distinguish paths reaching the same child until this digit has been summed. For a previously joined label use its first recorded anchor as the root for the ordinary rule. Each choice depends only on that label.

In this prescription $|d|\le C_L$. Allow the indicated reflection of a path as well. Each family of choices has total weight one. Test the original exclusions and then join the enlarged supports, keeping both tests in \eqref{e:oneforce}. Disjoint output supports require compatible fine choices since each enlargement contains the old projection. Thus every term of the initial density occurs with its original weight. Let $\Phi$ be the nonempty part of the resulting transfer. Equation \eqref{e:markstep} holds with $\Phi$ in place of $\mathcal T_\Lambda$. This statement is about the entire integral with all its responses. An equality of two one-letter integrals alone would give no such substitution inside a product.

For $p_i=|\theta_i|$, set $p_J=\sum_{i\in J}p_i\bmod2$. In an ordered product of tagged blocks $B_J\theta_J$, the coefficient with the letters on the right in increasing order has sign
\begin{equation}\label{e:ordsgn}
(-1)^{\displaystyle \sum_{J<J'}p_Jp_{J'}
+\sum_{J<J'}\sum_{\substack{i\in J,\ l\in J'\\ i>l}}p_i p_l},
\qquad
\mathfrak c_I=(-1)^{\sum_{i,l\in I,\ i<l}p_i p_l}[\theta_I].
\end{equation}
Here $J<J'$ refers to the order in the product. The first sum moves a letter past the later physical factors. The second sorts the exterior letters. The signs compose since parity adds under union of disjoint sets and the sorting permutations compose. At the final integral $\mathfrak c_I$ restores the physical order of the singleton inputs. We use this convention for physical readings throughout.

For an ordered finite set $I$, let $\mathcal X_J$ be the space of a single activity with label set $J$, including all remaining position records. We use the sum norm on the records and over the supports at fixed anchors. With blocks in order of least index set
\[
\mathcal P_I=\bigoplus_{\pi\in{\rm Part}(I)}^{\ell^1}
\widehat{\bigotimes}_{J\in\pi}^{\,{\rm proj}}\mathcal X_J,\qquad
U(B)_\pi=\bigotimes_{J\in\pi} B_J .
\]
The tensor norm is the infimum of sums of products of norms over representations by elementary tensors. These entries are candidates. Two conflicting inputs are tested in the first kernel consuming both, or in the terminal integral. Deleting their tensor before these tests would in general change the product of two candidate outputs.

Write $K_{J;\eta}$ for the kernel consuming exactly the blocks of $\eta\in{\rm Part}(J)$ in a single output, including \eqref{e:ordsgn} and all internal signs. The coefficient formula following \eqref{e:markstep} gives
\begin{equation}\label{e:ordtrans}
\begin{aligned}
\Phi(B)_J &=\sum_{\eta\in{\rm Part}(J)} K_{J;\eta}
\big((B_D)_{D\in\eta}\big),\\
U(\Phi(B))&=\mathcal A U(B),\qquad
(\mathcal A U)_\rho=\sum_{\pi\preceq\rho}
\left(\bigotimes_{J\in\rho}K_{J;\pi|J}\right){\rm ord}_{\pi,\rho}U_\pi .
\end{aligned}
\end{equation}
In fact, expansion of the product over $\rho$ selects one refinement $\pi$ of $\rho$ at a time. The map ${\rm ord}_{\pi,\rho}$ only regroups ordinary tensor coordinates. It adds no sign. By fixing the first label in each output in the rooted estimate above, and using \eqref{e:shortcover} for the output norm, we get
\[
\|K_{J;\eta}\|\le C_{u,|I|},\qquad
\|\mathcal A\|\le\max_\pi\sum_{\rho\succeq\pi}
\prod_{J\in\rho}\|K_{J;\pi|J}\|\le K_{u,|I|}.
\]
For the bound on $\mathcal A$ apply the product estimate on elementary tensors and take the infimum. The same calculation applies at each of the admissible fixed exponents. Setting the letters outside a subset to zero commutes with the transfer. Hence the candidate assigned to each block is the same one obtained from that subword alone.

\section{Reflection at a cut}\label{s:seam}
We use three lines, through a row, halfway between rows, and along a diagonal. The same parameter must serve all lengths. We first work on the infinite lattice. Write $\sigma_u$ for a bound of the form $Cu^\alpha R^k$, with $\alpha>0$ and $k$ fixed, allowed to change between estimates. Then
\begin{equation}\label{e:seambulk}
\|K_\infty\|+\sup_\Lambda\|K_\Lambda\|
+\|h\|_{C^1_u}+|b_{\rm sc}|\le\sigma_u .
\end{equation}
Here the supremum includes cylinders. This is the strong support estimate in the solution of the complementary equations and \eqref{e:period-solution}, with the physical coefficients of Corollary~\ref{c:local}. The coefficient $b_{\rm sc}$ in \eqref{e:red} still occurs in the expansion. Its projection vanishes. We use the larger of two adjacent support radii for the line, leaving the weights of the two bulk choices unchanged.

\subsection{Counting positions on the line}
Set
\[
(\tau,\nu,\beta)\in
\{(e_1,e_2,0),(e_1,e_2,e_2/2),(e_1+e_2,e_2-e_1,0)\},
\qquad r_i=i\tau+\beta .
\]
On $x_2-x_1=d$ use the local origin $(0,d)$. In diagonal coordinates $a=(x_1+x_2)/2,\ b=(x_2-x_1)/2$, the integers $2a,2b$ have equal parity. For $B=L^m$, let $q_B$ be the law of the sum of $p\ge2$ independent uniforms on the integers from $-(B-1)/2$ to $(B-1)/2$. Give input $i$ the possible output indices $k$ with weights
\[
h_{ki}=L q_L(i-Lk),\qquad \sum_kh_{ki}=1,\quad
\sum_i h_{ki}=L,\quad (h^m)_{ki}=B q_B(i-Bk).
\]
One summand is uniform modulo $L$. The last equality follows by expanding each of the $p$ integers in balanced base $L$. Let $U_0$ be a sum of $p$ independent uniforms on $[-1/2,1/2]$, independent of $K_B\sim q_B$. Use the same physical mirror line on the two grids. A coarse site $j$ is at $Bj$ in common fine coordinates. Take the fine local origin at $(B-1)\beta$, so that the mirror through $\beta$ in each local system passes through $B\beta$ in common coordinates. The displacement between the local origins of columns $i,k$ is therefore $(i-Bk)\tau+(B-1)\beta$. Put
\begin{equation}\label{e:linelaw}
\begin{gathered}
Y=\beta+\tau U_0,\quad X_B=\tau K_B+(B-1)\beta,\quad
(X_B+Y)/B\ \overset{\rm law}=Y,\\
W_\beta(D)=\mathbb E\ee^{Y\cdot D},\qquad
\mathbb E\ee^{X_B\cdot D} W_\beta(D)=W_\beta(BD).
\end{gathered}
\end{equation}
The first identity partitions the unit interval into $B$ consecutive intervals. The shift is integral since $B$ is odd. For $F$ twice continuously differentiable on a neighborhood of the positions, Taylor's formula gives
\begin{equation}\label{e:lineposition}
\begin{aligned}
\mathbb EF(Y)
&=\mathbb EF(X_B/B)+B^{-1}\beta\cdot\mathbb E\partial F(X_B/B)
+O(B^{-2}\|F\|_{C^2})\\
&=\mathbb EF(X_B/B)+B^{-1}\beta\cdot\mathbb E\partial F(Y)
+O(B^{-2}\|F\|_{C^2}).
\end{aligned}
\end{equation}
The second remainder follows from $\|\partial F((X_B+Y)/B)-\partial F(X_B/B)\|\le B^{-1}|Y|\|F\|_{C^2}$. All physical interpolation rows continue to use their two-dimensional masks.

An input $\zeta$ has actual support $S_\zeta$, omissions $J_\zeta$ and index $i_\zeta$. Write $\widehat S_\zeta=S_\zeta\cup\{r_{i_\zeta}\}$. For a half step use its two neighboring sites in the connected cover. In both reflected coordinate systems take the maximum of
\begin{equation}\label{e:linenorm}
\begin{aligned}
w_\zeta&=\ee^{aN_Q(\widehat S_\zeta)+b_{\rm m}R^2|J_\zeta|}
\|U_\zeta\|_{\rm odd},\\
\|U\|_{\cY}&=\max\left\{\sup_i\sum_{i_\zeta=i}w_\zeta,\
\sup_y\sum_{\dist(y,S_\zeta)\le Q}w_\zeta\right\}.
\end{aligned}
\end{equation}
The weighted odd norm includes the ordinary supremum. Only the actual supports determine incompatibility. If $\diam\widehat S_\zeta\le LQ/4$, use $C_k=\{|x-r_k|_\infty\le Q\}$ as output support. The required radius is at most $Q/4+O_p(1)+Q/4<Q$. Otherwise enlarge $S_\zeta$ by the bulk rule and carry $k$ separately. Merge on the enlarged supports, testing the original incompatibilities within each component. Divide a component containing $h'\ge1$ line inputs equally among their $h'$ output indices, leaving the function and support fixed. Components with no line inputs give the original bulk. The identities $\sum_k h_{ki}=1,\ \sum_{\ell=1}^{h'}1/h'=1$ give the exact pushforward, with the same scalar $c_\Lambda$. Denote the resulting line map by $\cD_\ell$.

\subsection{A single adjustment for all lengths}
For the unmarked cut work in the closed complex subspace
$\cY_0\subset\cY$ of translation-covariant even physical
line activities of total vector charge zero in each label
$\zeta$, with the norm of \eqref{e:linenorm}. This includes
all support, omission and index data of the label. Charges
at different sites of one monomial may cancel. Taken
coefficientwise, the projection
\[
 (\Pi_{\rm neu}U)_\zeta
 =\int_0^{2\pi}U_\zeta(\ee^{\ii\phi}\Psi,
                  \ee^{-\ii\phi}\bar\Psi)\,
                  \frac{\dd\phi}{2\pi}
\]
deletes the charged monomials label by label, with ordinary
arguments unchanged. It is contractive by \eqref{e:acts}
and \eqref{e:linenorm} in both frames. Translation
covariance is closed as well.

Use the invariant physical background of \eqref{e:seambulk}.
Equivariance and uniqueness in
Propositions~\ref{p:local-solve} and~\ref{p:period-family}
for the data of Corollary~\ref{c:local} give neutral bulk
representatives. Conditional means respect charge and
odd contractions pair opposite charges. Protections,
omissions and support assignments commute with constant
phase, and $h_{k+a,i+La}=h_{ki}$ gives covariance along
the line. Thus $\cD_\ell$ preserves $\cY_0$ where defined,
as does its derivative there on neutral variations.
Reflection and the target action preserve this subspace.
External insertions retain their prescribed charges. The central block has a distinguished label $S=C_i,\ J=\varnothing$, and all remaining labels form its complement. With the norm \eqref{e:linenorm} put
\begin{equation}\label{e:lineT}
\begin{aligned}
\cD_\ell(U)&=TU+\mathcal N(U),&
T&=\begin{pmatrix}\Lie_c+P_1&B_1\\ C_1&D_1\end{pmatrix},\\
\Lie_c f&=\chi_{C_0} L\,\mathbb E_{X_L}
\mathbb E_{\rm cond} f\big|_{X_L+C_0},&
T&=D\cD_\ell(0).
\end{aligned}
\end{equation}
The expectation includes the ordered odd substitution. The common final protection $\chi_{C_0}$ acts once. For $\|U\|,\|V\|\le cR^{-k'}$,
\begin{equation}\label{e:lineN}
\begin{gathered}
\|P_1\|+\|C_1\|\le\sigma_u,\quad
\|D_1\|<1/2,\quad \|B_1\|\le CR^k,\\
\|\mathcal N(U)-\mathcal N(V)\|
\le CR^k(\|U\|+\|V\|)\|U-V\|.
\end{gathered}
\end{equation}
Indeed, contract the covering path to $r_i$ as well. In the notation $S'$ for an enlarged set this gives
\[
N_Q(S'\cup\{r_k\})\le C(1+N_Q(\widehat S)/L).
\]
In \eqref{e:tree-output} the sum for a prescribed root index costs at most $C_L\|U\|$, by $\sum_i h_{ki}=L$. A prescribed coarse ball costs $C_L(\sigma_u+\|U\|)$, by the second sum of \eqref{e:linenorm} and $\sum_kh_{ki}=1$. Only this last estimate enters the sums over children. Two line inputs pay for the quadratic estimate by absolute convergence. Every extra bulk activity costs $\sigma_u$.
In particular let $A_l=\ee^{V_l(J_{\rm div}b_{\rm sc})}-1$. Register the witnesses for both radii in its support $S_l$. If $D$ is the total set of omitted sites, \eqref{e:Vl} gives the pointwise identity
\[
A_l\prod_{i\notin D}G_i=\id_{\{S_l\cap D\ne\varnothing\}}\,A_l\prod_{i\notin D}G_i .
\]
An activity omitting a site of $S_l$ meets $S_l$. Thus the component containing $A_l$ has at least one omission. Taking a single factor $\ee^{-cR^2}$ for this component in \eqref{e:tree-output}, even when several cells share the site, bounds the sum with a line input by $CR^k\ee^{-cR^2}\|U\|$. For one ordinary input to stay in the complement requires
\[
\diam\widehat S>LQ/4\ \Longrightarrow\
N_Q(\widehat S)\ge cL\ \Longrightarrow\
\|D_1\|\le C_a L^2\ee^{-c'aL}+\sigma_u<1/2 .
\]
For the last inequality one uses the ordinary probability and the odd norm bound one on a single input, then chooses $L$ before decreasing $u$.

Let $E_0\oplus E_1$ be the even neutral physical coefficients through weight one. They comprise the constant-variable coefficients, their two first world-sheet directions and the neutral odd bilinears. Write $\mathcal X=C(M;E_0\oplus E_1)$. Set
\begin{equation}\label{e:lineM}
M_\ell|_{E_w}=L^{1-w}\exp(-s_0u^2\nabla_w^*\nabla_w/2),
\qquad s_0=(2\pi)^{-1}\log L,\quad R^{32}\le B=L^m<LR^{32}.
\end{equation}
Construct $I,A$ by \eqref{e:freeAI}, \eqref{e:realI} with position law $Y$ and $W_\beta^{-1}=1-\beta\cdot D$. In $A$ retain the weights $B^{1-w}$ and read at $X=0$ after differentiation. To construct two actual multipliers choose $r=Q/4+O(1)$ with $c_\pm=\beta\pm r\nu$ lattice sites. At each $c_\pm$ truncate to a square of radius $\lfloor Q/32\rfloor$ with its own protection and average at $c_\pm+\tau U_0$.
For this smaller square use an interior row cutoff,
for example at distance $Q/128$ from the interpolation
point, restoring the scalar row sum as in the construction
of \eqref{e:common}. Since $U_0$ is bounded independently
of $Q$, this leaves a buffer of order $Q$.
The row tails, also after the fixed differentiations,
are $O_*(\ee^{-cQ})$. The scalar deficit is restored
before using the coordinates $(y-p)/u$. As in the
proof of \eqref{e:lifterr}, the comparison in the
lift has the same exponential accuracy. Use the
smoothed kernels of Lemma~\ref{l:landing} for the
value variable, so no derivative of $v$ is required. Call these lifts $\mathcal B_\pm$. Each half carries $\exp(\mathcal B_\pm v/2)$. After pairing, the isolated linear term without omissions has representative
\[
B_+v=\tfrac12\chi_{C_0}
(\widetilde{\mathcal B}_+v+\widetilde{\mathcal B}_-v).
\]
The tilde removes the temporary protection from the formula for the lift. This is an equality of representatives in the full product. In fact, for $C_\pm'$ the two small squares and $g=\prod_{i\in C_0}g_i^0$,
\[
g\ne0\ \Longrightarrow\ \max_{i\in C_0}s_i\le2R
\ \Longrightarrow\ \chi_{C_0}=\chi_{C_+'}=\chi_{C_-'}=1,
\qquad g\,\mathcal B_\pm=g\,\chi_{C_0}\widetilde{\mathcal B}_\pm.
\]
Each multiplier reads only its own small square. After pairing the halves, register the full $C_0$ for both multipliers before grouping intersections. A disjoint factor then cannot omit a site of $C_0$. An omission meeting $C_0$ belongs to the same component and is treated separately in \eqref{e:truehole}. On weights zero and one
\[
\tfrac12\sum_{\pm} W_\beta(D)^{-1}
\ee^{\pm r\nu\cdot D}W_\beta(D)
=\tfrac12\sum_{\pm}(1\pm r\nu\cdot D)=1 .
\]
In particular the normal derivative is included. Write $\cY_{0,c}$ for the central summand of $\cY_0$.
The splitting commutes with $\Pi_{\rm neu}$. Since
the lifts, Wick contractions and extraction respect
charge, we use
\[
 \Lie_c:\cY_{0,c}\to\cY_{0,c},\qquad
 I,B_+:\mathcal X\to\cY_{0,c},\qquad
 A:\cY_{0,c}\to\mathcal X .
\]
Here $\mathcal X$ is the neutral coefficient space above.
On these spaces we claim
\begin{equation}\label{e:lineIA}
\begin{aligned}
\|\Lie_c^m-IA\|&\le R^{-8},\\
\|\Lie_c I-I M_\ell\|+\|A\Lie_c-M_\ell A\|
+\|AI-M_\ell^m\|+\|A(B_+-I)\|&\le\sigma_u .
\end{aligned}
\end{equation}

To check the precision, apply the positionwise estimates in the proof of \eqref{e:short}. The error of the long average in the first line is bounded by
\[
C Q^k(1+R)^6 B^{-1/2}+\sigma_u\le R^{-8}.
\]
Here \eqref{e:outside-in} is used positionwise:
$X_B/B$ is bounded and $m\le 1+\beta_*\log_L R$.
There are no dual or parameter legs, so $h=1$,
$d_*=0$ and the Taylor order in \eqref{e:long-taylor}
is two. Even neutral terms through weight one consist
of the scalar coefficient, the two first directions
and the neutral tangent bilinears. A normal odd leg
alone already has weight $3/2$. Thus the remainder
after the external factor is at most of order
$B(B^{-1/2})^3=B^{-1/2}$ times the moment bounds.
Use the proof of \eqref{e:long-taylor} before taking
its common exponent. The three derivatives of the
marginal cost at most $C Q^k(1+R)^3$. The exact-row
comparison needs at most one further ordinary factor.
The norm conversion costs only powers of $Q$.
For the scalar column use \eqref{e:lineposition}
with the correction $-B^{-1}\beta\cdot D$, leaving
$O(B^{-2})$ before multiplication by $B$. On weight
one a first-order bound suffices. Equations
\eqref{e:beforeW}--\eqref{e:inverse-center} then
give the stated bound since
$Q^k(1+R)^6 B^{-1/2}=O(Q^k R^{-10})=o(R^{-8})$.

For the second line use \eqref{e:threefree} with
\eqref{e:linelaw} and the buffered comparisons in
\eqref{e:short-three}. The only first-order terms
introduced by the displacements in $B_+$ are
$\pm r\nu\cdot D$, which cancel in the half-sum. In each comparison the additional errors are bounded by
\[
CR^k\big(u+\ee^{-cQ}+\ee^{-cR^2/(1+\log B)}+mBu^2\big)\le\sigma_u .
\]
For the last term let $H=\nabla^*\nabla/2$ for a metric connection, $h=\dim_\R M,\ r=\dist(x,y)$. Use parallel transport $\Pi(x,y)$ to $x$ and a smooth cutoff $\chi$ inside the injectivity radius, equal to one near zero. With respect to volume set
\[
g_s=(2\pi s)^{-h/2}\ee^{-r^2/(2s)},\quad P_s=\chi(r)g_s\Pi(x,y),\qquad
A=1+\sum_{j=1}^3\sup_{\supp\chi}\|\nabla_x^j\Pi\|.
\]
Both radial derivatives of $\Pi$ through order two vanish. Taking the trace at $x=y$ gives $H_x\Pi(y,y)=0$, hence $\|H_x\Pi(x,y)\|\le CAr$. For the volume density $j_y$ in exponential coordinates at $y$, on the region where $\chi=1$ we have
\[
\begin{aligned}
\partial_r\log j_y&=-\tfrac r3\operatorname{Ric}_y(\partial_r,\partial_r)+O(r^2)=O(r^2),\\
(\partial_s+H_x)P_s&=g_s\big(\tfrac r{2s}(\partial_r\log j_y)\Pi+H_x\Pi\big).
\end{aligned}
\]
The mixed term vanishes since $\nabla_{\partial_r}\Pi=0$. Derivatives of $\chi$ cost $CA\ee^{-c/s}$. Integrate in either variable and use Schur's bound. For the $L^2$ and continuous norms, respectively, contractivity follows from nonnegativity and the maximum principle for the squared length. Since $P_s\to1$ strongly in each space,
\begin{equation}\label{e:jointkernel}
\begin{aligned}
\|(\partial_s+H)P_s\|&\le CA(s^{3/2}/s+\sqrt{s}+\ee^{-c/s})\le C'A\sqrt{s},\\
\|P_t-\ee^{-tH}\|&\le\int_0^t\|\ee^{-(t-s)H}(\partial_s+H)P_s\|\,\dd s
\le C'' A t^{3/2}.
\end{aligned}
\end{equation}
Here we first integrate from $s=\delta>0$ and take $\delta\downarrow0$ on vectors. On $E_w$ take $t=s_0u^2$ and $A=O(1)$. Changing to exponential coordinates at $x$ costs $O(t)$ by $j_x(y)=1+O(r^2)$. Telescoping $m$ factors of norm at most $L$ costs at most $C m B u^2$. No derivative of a section occurs.

\begin{lemma}\label{l:lineinverse}
For some $0<\theta^2<d_0<\theta<1$ there is a linear
solution operator $\mathcal L_\Gamma$, real under
reflection and $\Gamma$-equivariant, taking data
$b,f_j\in\cY_0$ with finite right-hand norm to
$v\in\mathcal X$ and $x_j\in\cY_0$ satisfying
\begin{equation}\label{e:linearline}
\begin{aligned}
x_0&=b+B_+v,\qquad x_{j+1}=Tx_j+f_j,\\
\|v\|_\infty+\sup_j\theta^{-j}\|x_j\|_{\cY}
&\le CR^k(\|b\|_{\cY}+\sup_jd_0^{-j}\|f_j\|_{\cY}).
\end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
We reduce to Lemma~\ref{l:seamdatum} in Appendix~\ref{s:heatcontrol}. Choose $1/2<\rho<\theta^2<d_0<\delta<\theta<1$ with $\rho^{-m}R^{-8}=o(1)$. Denote by $\|\cdot\|_{[r]}$ the supremum on $|z|\ge r$, including infinity. For
\[
\begin{gathered}
F=b+\sum_{j\ge0} f_jz^{-j-1}=(F_c,F_n),\quad
R_D=(z-D_1)^{-1},\\
T_z=\Lie_c+P_1+B_1R_DC_1,\quad F_z=F_c+B_1R_D F_n.
\end{gathered}
\]
The equation $(z-T)X=F+B_+v$ becomes
\[
X_n=R_D(F_n+C_1X_c),\qquad (z-T_z)X_c=F_z+B_+v .
\]
Here $\|R_D\|_{[\rho]}\le(\rho-1/2)^{-1}$. In the single-square norm $\|\Lie_c^i\|\le L^i$. Conversion at the two ends costs $O((1+Q)^2)$. Thus $\sup_{i\le m}\|T_z^i-\Lie_c^i\|_{[\rho]}\le\sigma_u$ by expansion in $T_z-\Lie_c$. With $H=M_\ell$ and $S_z(D)=\sum_{j<m}z^{m-1-j}D^j$, multiply
\[
\mathsf G=\begin{pmatrix}z-T_z&I\\ A&-S_z(H)\end{pmatrix},
\quad \mathsf J=z^{-m}
\begin{pmatrix}S_z(T_z)&I\\ A&H-z\end{pmatrix}.
\]
In either order the diagonal errors are $z^{-m}(IA-T_z^m)$, $z^{-m}K$ with $K=AI-H^m$. The off-diagonal errors telescope in $J_z=T_zI-IH,\ AT_z-HA$, hence are bounded by $\sigma_u$. By \eqref{e:lineIA} both products tend uniformly to the identity. Write
\[
\mathsf G^{-1}=\begin{pmatrix}E&E_+\\ E_-&E_0\end{pmatrix},
\qquad \|\mathsf G^{-1}\|_{[\rho]}\le 2\|\mathsf J\|_{[\rho]}\le CR^k .
\]
Taking the lower row in $\mathsf J=(\mathsf J\mathsf G)\mathsf G^{-1}$ avoids the term $IA-T_z^m$. More precisely,
\[
\begin{aligned}
E_- -z^{-m}A&=-z^{-m}\big((HA-AT_z)E+K E_-\big),\\
C(z)&=E_-(B_+-I),\\
\|C\|_{[\rho]}&\le \rho^{-m}\big(\|A(B_+-I)\|+
CR^k(\|HA-AT_z\|_{[\rho]}+\|K\|)\big)\le\sigma_u .
\end{aligned}
\]
Here $\rho^{-m}\le CR^k$ and we used only the second line of \eqref{e:lineIA} for the errors. Multiplying $\mathsf G\binom I{H-z}=\binom{-J_z}{z^m+K}$ by $\mathsf G^{-1}$ gives
\[
\begin{aligned}
z^m E_+&= I+EJ_z-E_+K,\qquad z^m E_0=H-z+D(z),\\
D(z)&=E_-J_z-E_0K,\qquad
\|D\|_{[\rho]}\le CR^k(\|J_z\|_{[\rho]}+\|K\|)\le\sigma_u .
\end{aligned}
\]
Thus $\|C\|_{[\rho]}+\|D\|_{[\rho]}\le u^{\alpha'}$ for some $\alpha'>0$. These functions are holomorphic in the exterior, continuous on the circle. With $g=E_-F_z$, Lemma~\ref{l:seamdatum} on the bundle in \eqref{e:lineM} gives a linear choice
\begin{equation}\label{e:heatline}
\begin{aligned}
(z-H-D(z))w&=(1+C(z))v+g,\qquad w(\infty)=0,\\
\|v\|_\infty+\|w\|_{[\theta]}
&\le C_*\|g\|_{[\delta]}
\le CR^k(\|b\|+\sup_j d_0^{-j}\|f_j\|).
\end{aligned}
\end{equation}
This step allows spectrum arbitrarily close to the circles. Direct multiplication now gives
\[
\mathsf G^{-1}\binom{F_z+B_+v}{z^m w-S_z(H)v}
=\binom{E[F_z+(B_+-I)v]+(I+EJ_z-E_+K)w}
{g+(1+C)v+(H-z+D)w}
=\binom{X_c}0 .
\]
Restore $X_n$. The resulting $X$ is bounded on $|z|\ge\theta$ and the equation implies $X(\infty)=0$. Reading $X=\sum_{j\ge0}x_jz^{-j-1}$ gives \eqref{e:linearline} by Cauchy's estimate. Reflection interchanges the two lifts and preserves the true centers. With its antilinear action denoted by $\Theta$, average the solution operator $\mathcal L$ to obtain
\[
\mathcal L_\Gamma=\frac1{2|\Gamma|}\sum_{\gamma\in\Gamma}
\gamma^{-1}(\mathcal L+\Theta\mathcal L\Theta)\gamma .
\qedhere
\]
\end{proof}

\subsection{Removing and filling a strip}\label{s:fill}
We specify the initial value to which Lemma~\ref{l:lineinverse} applies. Use $b,f$ for the indices $0,1/2$ of \eqref{e:sym}. Let $I$ be a reflection symmetric strip of fixed width, with exterior $E$. Choose the width so that every exterior sampling spline lies strictly on its own side. In diagonal coordinates the normal support radius of a product of two splines of order $m_0$ is at most $m_0/\sqrt2$. Write
\begin{equation}\label{e:schur-strip}
D^I_j=(K_j)_{EE}-(K_j)_{EI}(K_j)_{II}^{-1}(K_j)_{IE},\quad
H_j^a=-(K_j)_{II}^{-1}(K_j)_{IE},\quad j=b,f .
\end{equation}
For rows set $H_j^{\prime a}=-(K_j)_{EI}(K_j)_{II}^{-1}$. These definitions apply also to separated strips with actual transports. Indeed $\Re K_j\ge c\nabla^*\nabla$ by \eqref{e:kin} and the simple Dirac zero at zero. Extend by zero off the strips and telescope along transverse paths of bounded length, transporting each value by the lifted edge. Cauchy--Schwarz and bounded overlap give
\[
\|v\|^2\le C\sum_{e}\|\nabla_e v\|^2
\le C'\Re\ip{v}{(K_j)_{II}v}.
\]
Conjugation by $\ee^{s\dist(\cdot,x)}$ changes the operator by at most $C|s|$ in norm for small $s$, by exponential summability. Hence the inverse has exponential row and column bounds. The same gap holds with $K_{b,m}=U^*U,\ K_{f,m}=K_{{\rm f},m}$ of the actual density. Below $m=m_{\rm cut}$.

On the infinite single strip truncate the three shifts at distance $m$. Adjust the ordinary row sum to one by splitting its deficit among the nearest exterior sites. Its full sum is one since $K_b$ kills constants. Transport these short shifts along the indicated lifts and denote them by superscript $c$. If $p_*$ bounds from below both the shortest period and the separation of strips, for $p_*\ge C Q$ and some $\nu_0>0$,
\begin{equation}\label{e:stripshift}
|H^a-H^c|_{\nu_0}+|H^{\prime a}-H^{\prime c}|_{\nu_0}
\le C(\ee^{-cm}+\ee^{-cp_*}).
\end{equation}
To see this identify a window of radius $c_0p_*$ with the single strip by $J$. For the two restrictions $A,B$, use
\[
A^{-1}J-JB^{-1}=A^{-1}(JB-AJ)B^{-1}.
\]
Inside half the window, the coefficient differences require a winding or a visit to another strip. Terms reaching the boundary cost an exponential in $p_*$ from the inverse kernels. Reducing the exponent once and adding the truncation tail proves \eqref{e:stripshift}.

\step{The exterior factors}
Keep the subfamily $K^{\rm s}$ of bulk activities supported on a single side and at distance $>4Q$ from the strip, including all registered paths in the test. In \eqref{e:density} first restore every $q_i$, then subtract the omitted ones in each family. Write $y=z,\ n=n(y),\ Y=y-n,\ \Xi=P\Psi,\ \bar\Xi=\bar\Psi P$. With $K_m=K_{b,m}$ and $E_m=D_m+K_m-\kappa_b^{-1}\id$, \eqref{e:UV} gives
\begin{equation}\label{e:mix-strip}
\begin{aligned}
|E_m|_{\nu_0}&\le C\ee^{-cm},\\
\ip{y}{K_m y}+\ip n{D_m n}
&=\ip Y{K_mY}+2\ip Y{K_m n}+\kappa_b^{-1}\|n\|^2+\ip n{E_m n}.
\end{aligned}
\end{equation}
For a real even kernel $k$ of sum zero on the lift, with edge transport $T_{x,a}$ and $\delta_a v(x)=v_x-T_{x,a}v_{[x+a]}$, one has
\[
\ip v{K w}=-\tfrac12\sum_{x,a}k(a)\,\delta_av(x)\cdot\delta_aw(x).
\]
Expand the product. The two diagonal sums vanish and the mixed sums agree by reversing the edge. Use $[K]_{\rm s}$ for all the terms of this formula on same-side exterior edges, including their diagonals. For other kernels keep the corresponding ordered entries. The exterior ordinary quadratic form in units of $2u^2$ and the odd action are
\begin{equation}\label{e:outerstrip}
\begin{aligned}
&\ip{Y_E}{D_b^IY_E}+\ip Y{[K_m-K_b]_{\rm s}Y}
+2\ip Y{[K_m]_{\rm s} n}
+\kappa_b^{-1}\|n_E\|^2+\ip n{[E_m]_{\rm s}n},\\
&\bar\Xi_E D_f^I\Xi_E+\bar\Xi[K_{f,m}-K_f]_{\rm s}\Xi
+\kappa_f^{-1}\bar\Psi_E(1-P_E^2)\Psi_E .
\end{aligned}
\end{equation}
To specify the remaining terms, let $J\subset E$ be the omitted sites of a disjoint family from $K^{\rm s}$. The ordinary action in \eqref{e:density} before changing the cut is
\[
\begin{aligned}
\tfrac\lambda2\|UZ\|^2+\sum_i h_i+\sum_{i\notin J}q_i
&=\tfrac12\|UZ\|^2+\tfrac1{2u^2}\|V n\|^2
+u^{-2}\sum_i\mathcal V(y_i)-\sum_{i\in J}q_i .
\end{aligned}
\]
Replace the first two terms on the right by the ordinary form in \eqref{e:outerstrip} divided by $2u^2$. Keep $u^{-2}\sum_{i\in E}\mathcal V(y_i)-\sum_{i\in J}q_i$. Every row in the last sum lies on one side since $d(J,I)>4Q$ and the row range is less than $Q$. In particular no $h_i$ at the two nearest rows joins them across the strip.
Within distance $Q$ of $I$ replace $g_i^0$ by a smooth cutoff $g_i^{\rm s}$ in $u s_i^{\rm s}$, using only the deviations on that side. Set it equal to one below $\epsilon_s=q^{-P_s}$ and zero above $2\epsilon_s$. Remove $g_i^0$ on $I$. Pair the opposite nearest rows in the same frame by
\begin{equation}\label{e:nearstrip}
\beta_s(Y_-,Y_+)=\int\varphi(a-Y_-/\epsilon_s)\varphi(a-Y_+/\epsilon_s)\,\dd a,
\quad 0\le1-\beta_s\le C\epsilon_s^{-2}|Y_--Y_+|^2 ,
\end{equation}
where $0\le\varphi\in C_c^\infty$ is radial and $\|\varphi\|_2=1$. The estimate is half the squared translation difference. Include the two multipliers defined before \eqref{e:lineIA}.

\step{An integral equal to one}
At the nearest exterior row transport the tangent projections back to the strip. Average ties. Denote the resulting self-adjoint contractions by $P^b,P^f$. With $b_*>0$ a sufficiently large constant set
\begin{equation}\label{e:Astrip}
\begin{aligned}
A_j&=P^j(K_{j,m})_{II}P^j+\kappa_j^{-1}(1-(P^j)^2),
&Z_j&=1-A_j/b_*,\\
L_b&=\sqrt{b_*}\sum_{l=0}^{j_0}\binom{1/2}{l}(-Z_b)^l,
&j_0&=\lceil q^{5/2}\rceil .
\end{aligned}
\end{equation}
The gap just proved implies
\[
\Re\ip{v}{A_jv}\ge c\|P^jv\|^2+\kappa_j^{-1}(\|v\|^2-\|P^jv\|^2)
\ge c'\|v\|^2,\quad
\|Z_j\|^2\le 1-2c'/b_*+C^2/b_*^2\le\lambda_*^2<1 .
\]
Thus $L_b>0,\ \|L_b^2-A_b\|\le C\ee^{-c j_0}$, and $L_b^{\pm1}$ have exponential row and column bounds. The chirality matrix $\gamma_*=\ii\gamma_1\gamma_2$ conjugates $A_f$ to $A_f^*$ by the even cutoff of the full kernel. Hence $\det A_f>0$, by conjugate pairing and the positive real part. Put
\[
\begin{gathered}
\mu=H_b^cY_E,\quad \eta=L_b(y_I-\mu)/u,\qquad
\xi=\Psi_I-H_f^c\Xi_E,\quad
\bar\xi=\bar\Psi_I-\bar\Xi_E H_f^{\prime c},\\
\widehat R=Q^4R,\qquad z_\chi=\mathbb E_{\mathcal N(0,\id)}
\chi_0(\eta_i/\widehat R),\quad d_I=d_{\rm a}|I|.
\end{gathered}
\]
In the Lebesgue convention of \eqref{e:density} take
\begin{equation}\label{e:WI}
W_I=\frac{\det L_b}{(2\pi u^2)^{d_I/2}z_\chi^{|I|}\det A_f}
\ee^{-\|\eta\|^2/2-\bar\xi A_f\xi}
\prod_{i\in I}\chi_0(\eta_i/\widehat R).
\end{equation}
On the support of the exterior cutoffs $\|\mu\|_\infty\le C$, so $\|y_I\|_\infty\le C+Cu\widehat R<M_u$ on the support of \eqref{e:WI}. The ordinary change of variables and odd translations give
\[
\int_I W_I
=\frac{\det L_b}{(2\pi u^2)^{d_I/2}z_\chi^{|I|}\det A_f}
\frac{u^{d_I}(2\pi)^{d_I/2}z_\chi^{|I|}}{\det L_b}
\det A_f=1 .
\]
For each strip $C$ use a comparison strip with the same rows and spin sign, trivial target transport and a fixed tangent projection. Denote its matrices by the index $0,C$ and put
\begin{equation}\label{e:cstrip}
c_C=(2\pi u^2)^{d_{I_C}/2} z_\chi^{|I_C|}
\frac{\det A_{f,0,C}}{\det L_{b,0,C}}>0,\qquad c_I=\prod_Cc_C .
\end{equation}
Changing the fixed projection conjugates the comparison matrices. The angle and target transport on actual edges remain in \eqref{e:schur-strip}, \eqref{e:Astrip} and \eqref{e:WI}. The scalar left in $c_IW_I$ has logarithm
\begin{equation}\label{e:logstrip}
\Tr(\log L_b-\log L_{b,0})-\Tr(\log A_f-\log A_{f,0}).
\end{equation}
In particular, the factors $(2\pi u^2)^{\pm d_I/2}$ cancel. Here we use the measure in \eqref{e:density}.

\subsection{Comparison in the line norm}
Write $D_+(v)$ for the line activities obtained from the paired exterior factors with $c_IW_I$ on a single strip. On an infinite strip this notation denotes local coefficients. We verify
\begin{equation}\label{e:bstrip}
\|D_+(0)\|+\|DD_+(0)-B_+\|\le\sigma_u,\qquad
\sup_{\|v\|\le cR^{-k_1}}\|D^2D_+(v)\|\le CR^{k_2}.
\end{equation}
We give the details in order to identify the size of a true omission. If $m$ sites attain the maximum, assign each weight $1/m$. Reflection permutes this set and hence preserves the allocation.

Where all new cutoffs are nonzero, the nearest opposite values of $Y$ differ by $O(\epsilon_s)$. On each side a path of length $C(1+d)$ connects two sites at distance $d$ in the local window. A crossing uses one opposite pair. Therefore
\[
|Y_i-Y_j|\le C\epsilon_s(1+d(i,j)),\qquad
|\mu_i-Y_k|\le C\epsilon_s\sum_j |(H_b^c)_{ij}|(1+d(i,j))\le C'\epsilon_s
\]
for $k$ nearest to the strip site $i$. All comparisons use the same local frame. Together with $\|y_I-\mu\|_\infty\le Cu\widehat R$ this gives $us_i\le C_1\epsilon_s$ within distance $Q/3$ of the strip. Here $Q\epsilon_s=o(1)$. Each short difference in the action can be set to zero outside this condition on its own window. A configuration changed by that replacement already has zero weight in the unexpanded product.

Put $d=Y_I-H_b^aY_E,\ [K]_{\rm r}=K-[K]_{\rm s}$. Completing the square gives
\[
\ip{Y_E}{D_b^IY_E}+\ip d{(K_b)_{II}d}=\ip Y{K_b Y}.
\]
Consequently the ordinary difference between \eqref{e:outerstrip} with the filling and \eqref{e:mix-strip}, multiplied by $2u^2$ in the action, is
\begin{equation}\label{e:diffstrip}
\begin{aligned}
&\ip{y_I-\mu}{L_b^2(y_I-\mu)}
-\ip d{(K_b)_{II}d}-\kappa_b^{-1}\|n_I\|^2\\
&\qquad-\ip Y{[K_m-K_b]_{\rm r}Y}
-2\ip Y{[K_m]_{\rm r}n}-\ip n{[E_m]_{\rm r}n}.
\end{aligned}
\end{equation}
The interior penalty vanishes in the tube. To compute the short part replace $H_b^a,K_b,L_b^2$ in the first line by $H_b^c,K_m,A_b$. In a common tube at $p$, let $\Pi$ be the real tangent projection, $z_i'=y_i-p$, $s_*=\max_W s_i$ in a window containing all paths and readings. Then
\[
\begin{aligned}
|z_i'|&\le C Qus_*,&
Y_i&=p+\Pi z_i'+O(Q^2u^2s_*^2),\\
n_i&=(1-\Pi)z_i'+O(Q^2u^2s_*^2),&
Y_I-H_b^cY_E&=\Pi(z_I'-H_b^cz_E')+O(Q^2u^2s_*^2).
\end{aligned}
\]
Write $v=\Pi(z_I'-H_b^cz_E'),\ w=(1-\Pi)z_I'$. At the constant projection $A_{b,p}v=(K_m)_{II}v,\ A_{b,p}w=\kappa_b^{-1}w$, so on each row
\[
(v_i+w_i)\cdot(A_{b,p}(v+w))_i
-v_i\cdot((K_m)_{II}v)_i-\kappa_b^{-1}|w_i|^2=0.
\]
The second line's mixed term is a sum of $(\delta_a Y)\cdot(\delta_a n)$. Its quadratic coefficient vanishes by $\Pi(1-\Pi)=0$. The variation of $A_b$ contributes one more power of $Qus_*$. Thus the short ordinary remainder divided by $2u^2$ is at most $CQ^k u s_*^3$.

For the odd rows set $d_f=\Xi_I-H_f^a\Xi_E,\ \bar d_f=\bar\Xi_I-\bar\Xi_E H_f^{\prime a}$. The corresponding difference is
\[
\bar\xi A_f\xi-\bar d_f(K_f)_{II}d_f
-\kappa_f^{-1}\bar\Psi_I(1-P_I^2)\Psi_I
-\bar\Xi[K_{f,m}-K_f]_{\rm r}\Xi .
\]
In the short terms the constant projection applied to $\xi$ is the shifted tangent column, and its complement is $(1-P_p)\Psi_I$. The same holds for rows. Thus the constant term cancels, and the remaining norm is at most $CQ^k u s_*$.

For \eqref{e:logstrip} expand the two logarithms in $Z_j$. For $\lambda_*<\lambda'<1$ the coefficients are bounded by $C(\lambda')^{-l}$, since the partial sums for the square root converge uniformly on $|z|\le\lambda'$ to a nonvanishing function. For $l\le j_0$, the window of radius $C(1+j_0)m=o(Q)$ has trivial local holonomy. The diagonal trace at constant projection is the comparison trace. Extend both sets of projections identically outside the window. Telescoping the powers gives
\[
\left|\tr\big((Z_j^l-Z_{j,0}^l)_{ii}\big)\right|
\le C\sum_{a=0}^{l-1}\lambda_*^a\|Z_j-Z_{j,0}\|\lambda_*^{l-1-a}
\le C l\lambda_*^{l-1}Q^k u s_* .
\]
This estimate precedes summation over $l$. For the tail, for any fixed support exponent $a'>0$,
\[
\sum_{l>j_0}C(1+Q+lm)^2\ee^{Ca'(1+lm/Q)}
(\lambda_*/\lambda')^l\le C'\ee^{-c j_0},
\qquad m/Q=o(1).
\]
The other tails in \eqref{e:diffstrip} and its odd counterpart follow from \eqref{e:stripshift}, \eqref{e:UV}, \eqref{e:Astrip}. Their ordinary domain costs at most $\exp(Cq^2)$. Keep half a distance exponent for the support path and the path to the strip. Since $q^2=o(j_0)$, all these tails on a single strip, expanded as $\ee^{U_\gamma^{\rm tail}}-1$, cost $O(u^A)$ in both sums of \eqref{e:linenorm} for every fixed $A$.

For each short exponent $U_\gamma$ and each cutoff $h_\gamma$ choose a window of comparison sites among the changed positions. Include all its readings in the registered support. Assign each item in equal shares $a_{\gamma i}$ to the sites where $s_i$ is largest on this window. Put
\[
U_i=\sum_\gamma a_{\gamma i} U_\gamma,\qquad
H_i=\prod_{\gamma:\,a_{\gamma i}>0}h_\gamma^{a_{\gamma i}},\qquad
\prod_i H_i\ee^{U_i}=\prod_\gamma h_\gamma\prod_\gamma\ee^{U_\gamma}.
\]
The exponents are even. Use the entire set of possible readings, independently of the maximizer. At most $C Q^{k'}$ terms meet a site. When $s_i\le R$, the one-sided cutoffs and the filling cutoffs assigned to $i$ are one, since $\|\eta\|_{\infty,W}\le CQR<\widehat R/2$ at the tested sites. By \eqref{e:nearstrip} and $0\le1-h^a\le1-h$ for $0<a\le1$,
\[
\|H_i\ee^{U_i}-1\|_{\rm odd}
\le C Q^{k+k'}\big((uR/\epsilon_s)^2+u(R+R^3)\big)\le\sigma_u .
\]
For $s_i>R$ a nonzero assigned exponent requires $us_i\le C_1\epsilon_s$. Fix $c_q>0$ with $q_i\ge c_qs_i^2$ as in \eqref{e:penalty}. For $P_s>6(k+k')+2$,
\[
\|U_i\|_{\rm odd}\le C Q^{k+k'}u(s_i+s_i^3)
\le C' Q^{k+k'}\epsilon_s s_i^2\le q_i/2 .
\]
Use $0<b_{\rm m}<c_q/4$. The exact split is
\begin{equation}\label{e:truehole}
\begin{aligned}
A_i'&=\id_{\{s_i\le R\}}(H_i\ee^{U_i}-1),&
D_i'&=\id_{\{s_i>R\}}\ee^{-q_i}(H_i\ee^{U_i}-g_i^0),\\
\ee^{-q_i}H_i\ee^{U_i}&=G_i+G_iA_i'+D_i',&
\ee^{b_{\rm m}R^2}\|D_i'\|&\le 2\ee^{-c_q R^2/4}.
\end{aligned}
\end{equation}
Only $D_i'$ creates an omission. The equality holds at a zero of $g_i^0$ as well. Every changed site is outside the omissions of $K^{\rm s}$.

Merge the terms of \eqref{e:truehole}, the tails, $\exp(\mathcal B_{k,\pm}v/2)-1$ and $K^{\rm s}$ on their registered supports. Each of the two exponentials minus one is chosen at most once. They may both occur in the same component. Within a component keep the exclusions of $K^{\rm s}$ and the choice of at most one of $A_i',D_i'$ at each site. For an isolated old term write $K^{\rm s}=K+(K^{\rm s}-K)$. To assign an index to a removed term, take a touching site in the $4Q$-strip or a crossing of a shortest connected cover from one side to the other. In either case the new cover costs at most $N_Q(S)+C$. For $N_Q(S)=n$, a fixed index requires at most $C(1+n)^2$ test balls to find an actual site. The available difference of exponents pays for their sum.

These rules reproduce the full product. Intersecting labels that conflict are tested in the same component. An omission-free component uses only the final protection, since no disjoint neighbor can omit a zero factor on its support. Components with omissions retain all local cutoffs. The two sums in \eqref{e:linenorm} for the new basic labels are bounded by $CR^k(u^\alpha+\|v\|)$. For a support margin $\Delta>0$ decrease the complex radius to $cR^{-k_1}$ so the sum at a ball, including the retained activities, is below $\Delta/8$ with this margin. Unordered subtrees at a parent of cover $n$ cost at most $\exp(n\Delta/2)$ by the recursion proving \eqref{e:tree-output}. This proves absolute convergence and the second derivative bound of \eqref{e:bstrip} by Cauchy's formula on half the ball. A single differentiated multiplier at zero gives $B_+$. Every other nonzero first variation has an additional small label. This proves the first estimate as well.

\begin{proposition}\label{p:line}
For each of the three types there is a $\Gamma$-invariant, reflection-real choice, independent of the number of steps, with
\begin{equation}\label{e:linetrajectory}
x_0=D_+(v_0),\quad x_{j+1}=\cD_\ell(x_j),\quad
\|v_0\|_\infty+\sup_{j\ge0}\theta^{-j}\|x_j\|_{\cY}\le\sigma_u .
\end{equation}
\end{proposition}
\begin{proof}
For $v\in\mathcal X$ in the ball of \eqref{e:bstrip},
$D_+(v)$ belongs to $\cY_0$. Indeed the two lifts have
neutral coefficients, the shifts in \eqref{e:WI} preserve
the charges of $\xi,\bar\xi$, and $\bar\xi A_f\xi$ is
neutral. So are the scalar factors, the cutoffs and the
terms of \eqref{e:truehole}. Merging preserves neutrality.
For a removed term above, split its weight equally among
the distinct admissible line indices, including ties.
The actual support is unchanged. Each choice satisfies
the same cover bound and the weights sum to one. These
assignments respect line translations and reflection.
Thus for neutral iterates in the ball below, the corrected
initial datum and nonlinear forcings are in the domain
of Lemma~\ref{l:lineinverse} by \eqref{e:lineN} and
$\theta^2<d_0$.
Let $K_*=\|\mathcal L_\Gamma\|,\ b=D_+(0),\ N_+(v)=D_+(v)-b-B_+v$. On the ball of radius $a=2K_*\|b\|$ in the left norm of \eqref{e:linearline}, set
\[
\Phi(v,x)=\mathcal L_\Gamma\big(b+N_+(v),(\mathcal N(x_j))_{j\ge0}\big).
\]
By \eqref{e:lineN} and \eqref{e:bstrip},
\[
\|\Phi(0)\|\le a/2,\quad
\operatorname{Lip}\Phi\le K_*\big(\sigma_u+
CR^k a(1+\sup_j(\theta^2/d_0)^j)\big)\le\tfrac12 .
\]
Iteration from zero stays in the ball and preserves both symmetries. Its limit gives \eqref{e:linetrajectory}. Take the largest of the three rates.
\end{proof}

\subsection{The three cross kernels}
Work on the spatial circle of $N$ columns with holonomy $g$ and spin sign $\sigma$. The late and early sides are denoted by $-,+$, in that order. Use the geometric reflection to identify their indices. With $\gamma=\gamma(\nu/|\nu|)$, we need
\begin{equation}\label{e:crosspos}
-(D_b^I)_{-+}\ge0,\qquad
-(D_f^I)_{-+}\gamma\ge0,\qquad
\gamma(D_f^I)_{+-}\ge0 .
\end{equation}
We keep track of two distinct signs in the odd sector. Add mass $\mu>0$ in \eqref{e:sym}, using symbols $(|k|^2+\mu^2)^{-1}$ and $(\ii\gamma\cdot k+\mu)^{-1}$. Equivalently sample the continuous cylinder kernels by the two splines and add $\kappa_j\id$. Indeed summing the translates of the sampled kernels gives the alias sum in \eqref{e:sym} by Fourier series. Periodizing along $N\tau$ restricts to the spatial character of the given twist. In each case
\[
\Re G^\mu\ge\kappa_j\id,\qquad
K^\mu=(G^\mu)^{-1},\qquad
D^\mu=K^\mu_{EE}-K^\mu_{EI}(K^\mu_{II})^{-1}K^\mu_{IE}
=(G^\mu_{EE})^{-1}.
\]
The inverse exists since $T,T^*$ are bounded below if $\Re T\ge c>0$, and $\Re K^\mu\ge\kappa_j\|G^\mu\|^{-2}$. The equality follows by solving $K^\mu(v_E,v_I)=(h_E,0)$.

In a spatial eigendirection of phase $\alpha$ put $p=(2\pi j+\alpha)/(N|\tau|)$ for $j\in\Z$, $\omega_p=(p^2+\mu^2)^{1/2}$. Let $F_p(w)$ be the spatial Fourier coefficient of the spline extension of a late vector $f$, and write $v_p=\int_0^\infty\ee^{-\omega_pw}F_p(w)\dd w$. The sampling windows are strictly separated. For the scalar kernel $G^\mu_{EE}=\left(\begin{smallmatrix}A&B\\B&A\end{smallmatrix}\right)$,
\[
\ip f{Bf}=\sum_p\frac{\|v_p\|^2}{2\omega_p}\ge0,\qquad
-(D_b^\mu)_{-+}=\tfrac12\big((A-B)^{-1}-(A+B)^{-1}\big)\ge0 .
\]
Here the kernel between the two sides is $\ee^{-\omega_p(w+w')}/(2\omega_p)$ in positive distances. We used $A+B\ge A-B\ge\kappa_b\id$.

For the Dirac kernel let $H_p=\gamma(\ii p\gamma(\tau/|\tau|)+\mu)$, $P_\pm=(1\pm H_p/\omega_p)/2$. Since $H_p^*=H_p,\ H_p^2=\omega_p^2\id$, the decaying kernel is
\[
G_p(s)=
\begin{cases}
\ee^{-\omega_p s}P_+\gamma,&s>0,\\
-\ee^{\omega_p s}P_-\gamma,&s<0.
\end{cases}
\]
The jump of $G_p\gamma$ is one. Since $G_p(s)=\gamma G_p(s)^*\gamma$ as matrices at each $s\ne0$, conjugation of $G^\mu_{f,EE}$ by $\operatorname{diag}(1,\gamma)$ gives
\[
M'=\begin{pmatrix}A&B\\-C&A^*\end{pmatrix},
\qquad \ip f{Bf}=\sum_p\|P_+v_p\|^2,\quad
\ip f{Cf}=\sum_p\|P_-\gamma v_p\|^2 .
\]
These Fourier calculations extend from compactly supported vectors by boundedness for $\mu>0$. Exchange of the two indices conjugates $M'$ to its adjoint, so
\[
(M')^{-1}=\begin{pmatrix}X&Y\\ Z&X^*\end{pmatrix},
\quad Y=Y^*,\quad Z=Z^*,\qquad J=\begin{pmatrix}0&1\\-1&0\end{pmatrix}.
\]
Consequently
\[
\begin{aligned}
\operatorname{diag}(Z,-Y)
&=\Re(J(M')^{-1})
=(M')^{-*}\Re(J^*M')(M')^{-1}\\
&=(M')^{-*}\operatorname{diag}(C,B)(M')^{-1}\ge0.
\end{aligned}
\]
Thus $Z=\gamma(D_f^\mu)_{+-}$ and $-Y=-(D_f^\mu)_{-+}\gamma$ have the desired signs.

Pass to zero mass on the precision side. With $T^\mu$ the inverse of the continuous symbol and $R^\mu$ the sum of the nonzero translates and the contact term, near zero
\[
K^\mu=T^\mu(W^2\id+R^\mu T^\mu)^{-1},\qquad
\|K_b^\mu-K_b\|\le C\mu^2,\qquad \|K_f^\mu-K_f\|\le C\mu .
\]
Indeed the bracket equals one at $(k,\mu)=(0,0)$. The translated series has bounded derivatives in $\mu^2$ or $\mu$, respectively, by the decay of $W$. Off this neighborhood use the lower bound on $\Re G^\mu$. The strip inverse is uniformly bounded by the transverse estimate after \eqref{e:schur-strip}. Taking the limit proves \eqref{e:crosspos}, including sectors with a spatial zero mode. Finally compress the three positive operators to identical sets of exterior rows.

The order matters. For $\mu>0$, split the exterior into retained rows $R'$ and all others $T'$. A second Schur complement would give
\[
(G^\mu_{R'R'})^{-1}=D^\mu_{R'R'}-
D^\mu_{R'T'}(D^\mu_{T'T'})^{-1}D^\mu_{T'R'}.
\]
We use the limit of $D^\mu_{R'R'}$ alone.

\subsection{The boundary space and the closed trace}
Keep $r_N=\lfloor\sqrt N\rfloor$ rows on each side, retaining every tangential lift. In the $Y,Y$ form take the same-side edges of $K_m$. At an end add the same-side edges of
\[
R^I=-K_{EI}K_{II}^{-1}K_{IE},\qquad
|R^I_{ij}|\le C\exp\big(-c(\dist(i,I)+\dist(j,I)+d(i,j))\big)
\]
with both sites among the retained rows. Each of the first and last factors covers the corresponding distance to $I$ and all three cover $d(i,j)$. Retain cross edges of $K+R^I$ on the same rows, allocating their diagonal terms to the respective sides. These edge rules use the vanishing row sum of the full $D_b^I$ on the lift. The odd same-side coefficients are $K_{f,m}$ with the restricted $R_f^I$ added, and the odd cross coefficients are the corresponding entries of $D_f^I$. Use the remaining terms of \eqref{e:outerstrip} unchanged. On either piece use only lifts of the infinite bulk with $C Q N_Q(S)<r_N/10$ contained in the piece and missing all the $4Q$-strips.

Let $\dagger$ conjugate coefficients, reflect positions and reverse the order, with
\[
\Psi_+^\dagger=\bar\Psi_-\gamma,\qquad
\bar\Psi_+^\dagger=\gamma\Psi_-,\qquad
z=\gamma\Xi_+,\qquad w=(\bar\Xi_+\gamma)^{\rm t}.
\]
For the adjoint of a whole piece we also need the action on the interaction. Write $\nu/|\nu|=(\cos\theta,\sin\theta)$, $\theta\in(\pi/4)\Z$, and let $O_\phi$ denote ordinary rotation of the plane. Set $\mathfrak s_\theta=\mathfrak j\,{\rm refl}\,R_{2\theta}$ as in \eqref{e:invol}, with $R_{2\theta}$ acting first. Both substitutions reflect the positions by
\[
\operatorname{diag}(-1,1) O_{-2\theta}
=O_\theta\operatorname{diag}(-1,1)O_{-\theta}
=1-2\nu\nu^{\rm t}/|\nu|^2 .
\]
With the origin on the mirror and $z_\theta=\ee^{\ii\theta}$, the matrices $\gamma=\left(\begin{smallmatrix}0&\bar z_\theta\\ z_\theta&0\end{smallmatrix}\right)$ and $\bar\Psi=(-\bar\psi_-,-\bar\psi_+)$ give
\[
\begin{array}{c|cccc}
&\psi_+&\psi_-&\bar\psi_+&\bar\psi_-\\\hline
\mathfrak s_\theta&z_\theta\bar\psi_+&\bar z_\theta\bar\psi_-&
-z_\theta\psi_+&-\bar z_\theta\psi_-\\
\dagger&-z_\theta\bar\psi_+&-\bar z_\theta\bar\psi_-&
-z_\theta\psi_+&-\bar z_\theta\psi_-
\end{array}
\]
On a physical monomial $F$ with $m$ odd letters, $n_+$ unbarred and vector charge $q=2n_+-m$, this gives
\begin{equation}\label{e:starparity}
F^\dagger=(-1)^{m(m-1)/2+n_+}\mathfrak s_\theta F
=(-1)^{(m^2+q)/2}\mathfrak s_\theta F .
\end{equation}
The sign is one on the neutral interaction. Thus its adjoint is the reflected interaction by the real equivariance in \eqref{e:invol}. The support and strip restrictions are preserved under reflection of the piece. The Schur terms have the same transformation law since adjunction commutes with taking the Schur complement and the strip is reflected together with its two exterior sides. In particular a diagonal mirror uses a permitted quarter turn.
It preserves the normalization of the odd integral since $(\bar\Psi_+\Psi_+)^\dagger=\bar\Psi_-\Psi_-$. The target matrix $P$ commutes with $\gamma$. Set $P_1=-(D_f^I)_{-+}\gamma,\ P_2=\gamma(D_f^I)_{+-}$. Then
\[
\begin{aligned}
-\bar\Xi_-(D_f^I)_{-+}\Xi_+-\bar\Xi_+(D_f^I)_{+-}\Xi_-
&=z^\dagger P_1 z+w^\dagger P_2^{\rm t}w\\
&=\sum_j\ell_j^\dagger\ell_j .
\end{aligned}
\]
Moving the late odd generator through the early one gives the sign in the second summand and accounts for the transpose. The $\ell_j$ are the entries of $P_1^{1/2}z$ and $(P_2^{\rm t})^{1/2}w$. Therefore
\[
\exp\Big(\sum_j\ell_j^\dagger\ell_j\Big)
=\prod_j(1+\ell_j^\dagger\ell_j)
=\sum_{j_1<\cdots<j_s,\ s\ge0}
(\ell_{j_1}\cdots\ell_{j_s})^\dagger
(\ell_{j_1}\cdots\ell_{j_s}).
\]
The two permutations have sign $(-1)^{s(s-1)/2}$ each. The ordinary cross factor has the expansion
\[
\exp(-u^{-2}Y_-^{\rm t}(D_b^I)_{-+}Y_+)
=\sum_{l\ge0}\frac{\ip{JY_-}{JY_+}^l}{l!},
\qquad J=u^{-1}(-(D_b^I)_{-+})^{1/2}.
\]
Take the tensor product of these symmetric and exterior powers with the translates of $\varphi$ in \eqref{e:nearstrip}. The resulting boundary vector $\mathbb B=\sum_A b_A(y)\psi_A$, expanded in ordered odd monomials, satisfies
\begin{equation}\label{e:boundary}
\mathcal C^{\rm ph}_{r_N}
=\sum_a\mathbb B_a^\dagger\mathbb B_a,\qquad
\sum_a|\overline{b_A(y_-)_a}b_B(y_+)_a|
\le\|b_A(y_-)\|\,\|b_B(y_+)\| .
\end{equation}
The left side is the complete cross factor, including the nearest rows. Use the graded closed span of the coefficients as $\mathscr E_N$. Simultaneous translation by $B$ columns on the lift, frame change by $h$ commuting with $g$, and reversal of all odd signs preserve the coefficient inner products. These operations and their inverses define unitaries by $\mathbb B(Tz)=R(T)\mathbb B(z)$. Denote them by $S_N(B),U_N(h),\Pi$, respectively. Since $S_N(B)$ acts on lifted samples by $f(s)\mapsto f(s+B|\tau|)$,
\begin{equation}\label{e:spacelap}
S_N(N)=U_N(g)\Pi^{(1-\sigma)/2}.
\end{equation}
For a piece between consecutive cuts with internal weight $W$, let $V$ count the exterior sites and half of each incident strip. Define
\begin{equation}\label{e:Xslab}
X_{ab}=\ee^{-f_uV}\prod_{\text{ends }C} c_C^{1/2}
\int\mathbb B_a^{\rm out}W(\mathbb B_b^{\rm in})^\dagger.
\end{equation}
At fixed lattice spacing the ordinary domain is bounded and the sum of odd coefficients is finite. Integrating rank-one matrices in trace norm is legitimate by $\|v w^*\|_1=\|v\|\|w\|$ and \eqref{e:boundary}. Reflection gives $X^*$. In products with later pieces to the left, each intermediate sum is exactly \eqref{e:boundary}, and $c_C^{1/2}c_C^{1/2}=c_C$. The cross exponent is used directly, so no further determinant ratio enters.

Suppose that the temporal period has displacement $B$ columns, frame $h$ and spin sign $\rho$. For a diagonal slab of time length $T$, use the same physical column
$a=(x_1+x_2)/2$ at its two exterior ends. The local index on $x_2-x_1=d$
is $i=a-d/2$. For ends at $d=0,2T$, the period $T\nu+B\tau$ shifts $i$
by $B-T$. Thus $X_{\rm loc}=S_N(T)X_{\rm phys}$ at the output and
$S_N(B-T)X_{\rm loc}=S_N(B)X_{\rm phys}$. Both halves use the same
local indices at the common cut $d=T$. The continuation at the same column acts by $U_N(h)\Pi^{(1-\rho)/2}S_N(-B)$. On the late side take its adjoint. If the initial index has parity $p$, the rest of a contributing word has parity $p$ too, so placing the initial factor on the left costs $(-1)^{p^2}$. Thus
\begin{equation}\label{e:Wslab}
W_N=U_N(h^{-1})\Pi^{(1+\rho)/2} S_N(B),\qquad
\Tr(W_N X_m\cdots X_1)=\ee^{-f_u|\Lambda|}Z^{\rm cut}_\Lambda .
\end{equation}
Here $Z^{\rm cut}$ includes precisely one $c_C$ per seam. For an odd total insertion both sides vanish. In particular the ordinary positive trace uses $\rho=-1,\ h=1,\ B=0$.

Replacing the time generator by its sum with the space generator changes $(B,h,\rho)$ to $(B+N,hg,\rho\sigma)$. The extra $U_N(g)$ in \eqref{e:spacelap} cancels $U_N(g^{-1})$, and the parity exponent changes by
\[
\frac{1+\rho\sigma}{2}+\frac{1-\sigma}{2}-\frac{1+\rho}{2}
=\frac{(1-\sigma)(1-\rho)}2\in\{0,2\}.
\]
This gives the same $W_N$, including on a diagonal cut.

\subsection{Removing the cuts in the limit}
Fix a cylinder divided into finitely many pieces of positive length, closed with the transports of \eqref{e:Wslab}. On $\Lambda_k=L^k\Lambda_0$ let $p_k=L^kp_0$ be a lower bound on the shortest period and the separations of different lifts of the seams. After a common refinement $100Q<r_k=\lfloor\sqrt{N_k}\rfloor<p_k/100$. We claim, for the empty word,
\begin{equation}\label{e:closeempty}
\Tr(W_{N_l}X_{m,l}\cdots X_{1,l})
=\mathscr I_{\Lambda_0}(0)+O_{u,\Lambda_0}(\theta^l).
\end{equation}
The error is absolute. In particular the formula is meaningful for twists with vanishing trace.

\begin{proof}
Let $\mathcal P_k x$ place each infinite line on its actual lift, retaining $C_0 QN_Q(\widehat S)<p_k$ and summing the lifted translates. In the weaker ordinary activity norm a test ball sees at most one such line, so $\|\mathcal P_kx\|_{\rm w}\le C\max_a\|x^a\|_{\cY}$, with $a$ indexing the cuts. Write $K_k=K_{\Lambda_k}$. Take $F_k(V,e)$ to be all added outputs when $V$ has the line indices and $e$ has ordinary supports only. Then
\begin{equation}\label{e:finite-errors}
\begin{aligned}
\xi_{\Lambda_l}Z_l^{\rm cut}
&=\mathscr I_{\Lambda_l}(\mathcal P_lx_0+e_l),\qquad
\|e_l\|_{\rm w}\le C_u\ee^{-cr_l/Q},\\
\mathscr I_{\Lambda_{k+1}}(V+e)
&=\mathscr I_{\Lambda_k}(F_k(V,e)),\\
\|F_k(V,e)-F_k(V,0)\|_{\rm w}
&\le M_*\|e\|_{\rm w},\\
\|F_k(\mathcal P_{k+1}x,0)-\mathcal P_k\cD_\ell x\|_{\rm w}
&\le C_u\ee^{-cp_k/Q}\max_a\|x^a\|_{\cY}.
\end{aligned}
\end{equation}
Here $M_*\ge1$ is independent of $k$ for fixed $u$. To verify the first line insert \eqref{e:WI}. First match the isolated terms against $K_l$ by \eqref{e:period-solution}. The missing edges outside $r_l$, long powers of \eqref{e:logstrip} that wind, and the difference of full and single-strip shifts are exponentially small in $r_l/Q$ by the estimates above. For every component retain the connected covering paths, paths to the counting indices, kernel edges and windows of powers. If their total length in units of $Q$ is below $c r_l/Q$, all terms, including tests for ties, agree in a single chart. For the remaining terms use
\[
\sum_{\sum n_\gamma\ge A}\prod_\gamma w_\gamma
\le\ee^{-\eta A}\sum_{\rm all}\prod_\gamma
(\ee^{\eta n_\gamma}w_\gamma).
\]
The right sum fits the support margin of the tree bound. Here $n_\gamma$ is the path and cover cost of a basic label. The second line of \eqref{e:finite-errors} is the exact regrouping of \eqref{e:markstep} in the small ball with the color sums equal to one. Splitting an output into two copies whose sum is fixed is exact at fixed support and fixed omissions since the copies exclude each other. In the third line distinguish one $e$ in the tree. Its enlarged support $\bar S$ satisfies $(a+2)N_Q(\bar S)\le C(a+2)+aN_Q(S)/2$, so the same weak norm suffices at the next step. Finally apply the path test with $c p_k/Q$ in the last line, shrinking fine paths by $L$ first. Every unmatched component contains a line input, since the entire contribution with no such input is $K_k$. Extracting this factor gives the last estimate.

Set $e_k=F_k(\mathcal P_{k+1}x_{l-k-1},e_{k+1})-\mathcal P_kx_{l-k}$, $\epsilon_k=\|e_k\|_{\rm w},\ A=M_*/\theta$. Combining \eqref{e:finite-errors} with \eqref{e:linetrajectory},
\begin{equation}\label{e:seamerror}
\begin{aligned}
\epsilon_k&\le M_*\epsilon_{k+1}
+C_u\theta^{l-k-1}\ee^{-cp_k/Q},\\
\theta^{-(l-k)}\epsilon_k
&\le C_u\left(A^{l-k}\ee^{-cr_l/Q}
+\sum_{j=0}^{l-k-1}A^j\ee^{-cL^jp_k/Q}\right)\\
&\le C_{u,\Lambda_0}\left(\ee^{-c'\sqrt{p_k}/Q}+\ee^{-cp_k/Q}\right).
\end{aligned}
\end{equation}
Indeed $r_l\ge c'\sqrt{p_k}L^{(l-k)/2}$, and for $b=\sqrt L,L$ and sufficiently large $s$,
\[
\sum_{j\ge0}A^j\ee^{-sb^j}
\le\frac{\ee^{-s}}{1-A\ee^{-s(b-1)}}\le 2\ee^{-s}.
\]
Choose $p_0$ large for the fixed shape. The last inequality keeps every input inside the ball by descending induction, beginning at $l$. Thus
\[
\xi_{\Lambda_l} Z_l^{\rm cut}
=\mathscr I_{\Lambda_0}(\mathcal P_0 x_l+e_0)
=\mathscr I_{\Lambda_0}(0)+O_{u,\Lambda_0}(\theta^l).
\]
The last functional is locally Lipschitz on the fixed finite lattice, by the finite number of disjoint support slots and bounded integration domain. By \eqref{e:areaconst} and \eqref{e:xi},
\[
\left|\log\xi_{\Lambda_l}+f_u|\Lambda_l|\right|
\le C_u|\Lambda_l|\sum_{j\ge0}L^{2j}\ee^{-cL^jp_l/Q}
\le C_{u,\Lambda_0}\ee^{-c'p_l/Q}.
\]
Using the bounded normalized integral in \eqref{e:Wslab} proves \eqref{e:closeempty}.
\end{proof}

\section{The thermal Hilbert spaces}\label{s:heat}
\subsection{A nonzero untwisted trace}
Take periods $P\tau,2P\nu$, trivial target transport, antiperiodic time and either spatial spin sign. Here $P$ is as in \eqref{e:physicalscales}. Let $V=2P^2|\tau|^2$ be the number of sites. With $z_P=\int\mathcal Z^{\rm ph}(K_\Lambda)$, let $W_b$ be the ordinary weight including all $G_i$, and $d_P$ the odd determinant with the full kernel at a constant tangent projection. Then
\begin{equation}\label{e:nonzero}
\begin{aligned}
z_P&=d_P\left(\int W_b\right)(1+O(\eta_u))
+O(\exp(-cR^2+CVq^2)),\\
\eta_u&=CV(PuR+\ee^{-cm_{\rm cut}}+\sigma_u)=o(1),\\
d_P&\ge\exp(-CV\log(2P)),\qquad
\int W_b\ge\exp(-CVq).
\end{aligned}
\end{equation}
To verify this, the allowed momenta on the original Brillouin torus satisfy $P k\cdot\tau=0$ or $\pi$ modulo $2\pi$ according to the spatial sign, and $2P k\cdot\nu=\pi$ modulo $2\pi$. In particular, for the diagonal lattice take both branches,
\[
\begin{aligned}
p_l&=(2\pi l+\alpha)/P,\quad r_a=(2\pi a+\pi)/(2P),\quad
\alpha\in\{0,\pi\},\\
k&=\tfrac12(p_l-r_a,p_l+r_a)+b(\pi,\pi),\qquad
0\le l<P,\quad 0\le a<2P,\quad b=0,1 .
\end{aligned}
\]
The two-point kernel of $k\mapsto(k\cdot\tau,k\cdot\nu)$ gives the two lifts. In either lattice $\dist(k,0)\ge c/P$, and each annulus of radius $j/P$ and thickness $1/P$ contains at most $C(j+1)$ modes by separation. The singular values of $K_f(k)$ are at least $c\min(1,\dist(k,0))$. The complementary directions have mass $\kappa_f^{-1}$. The real part is positive and the nonreal eigenvalues are paired, giving the determinant bound. Moreover
\[
V^{-1}\sum_k\|K_f(k)^{-1}\|
\le C+\frac{C}{P^2}\sum_{j\le CP}(j+1)\frac{P}{j+1}\le C'.
\]
In the polar decomposition of this covariance, split its absolute value into two square roots. Each site vector has squared norm bounded by this Fourier average times a fixed rank constant. Gram's inequality thus controls every Wick minor by a fixed factor per leg, absorbed in the chosen odd weight.

When $W_b\ne0$, paths of length $O(P)$ compare all projections to the tangent projection at a single target point with error $C P uR$. Its determinant is independent of that point. The sum per row of the odd action difference costs $C(PuR+\ee^{-cm_{\rm cut}})$. The sum per site for the activities is at most $\sigma_u$ by \eqref{e:seambulk}. Expanding at the constant projection and bounding all nonempty terms by the absolute exponential gives a relative error $\le\ee^{C\eta_u}-1=O(\eta_u)$. With any omission the activity bound gives $\ee^{-cR^2}$. The remaining ordinary exponent is nonpositive by \eqref{e:density}. The domain volume is at most $\exp(CVq^2)$, and the odd top coefficient and the sum of the remaining products cost at most $\exp(CV)$ by bounded row sums. Finally restrict every $y_i$ to a ball of radius $cu$ about one target point. There all cutoffs equal one and the action is bounded above by $CV$. This proves \eqref{e:nonzero}.

Since $V=O(q^{56})$ and $R^2/q^a\to\infty$ for every fixed $a$, the last absolute error is $o(d_P\int W_b)$. Reflection makes the integral real. Therefore both choices of axes and both untwisted spatial spin sectors satisfy
\begin{equation}\label{e:Zpositive}
0<Z_o=\xi_{\Lambda_0}z_P
=\xi_{L^j\Lambda_0} z_{L^j\Lambda_0}.
\end{equation}

\subsection{All times from positive pieces}
Let $\mathbb D=\Z[1/L]$, fix a width $x\in\mathbb D_{>0}$, transport $g$, spatial spin $\sigma$ and axes. For $y\in\mathbb D_{>0}$ and $r\in x^{-1}\mathbb D$ choose $N_j=L^jx$ columns, $L^jy$ time steps and displacement $N_jr$, for $j$ sufficiently large. Denote the limit in \eqref{e:closeempty} by $F_x(y;r,h,\rho)$, and write $F_x(y)=F_x(y;0,1,-1)$. Let $C_j(y)$ be the unsplit empty piece. Cut also at the midpoint, use the first half $B_j(y)$ and put
\[
P_j(y)=B_j(y)^*B_j(y)\ge0 .
\]
For $T=L^jy$ odd, axial reflection acts by $(i,k)\mapsto(i,T-k)$. In the diagonal case reflection in $x_2-x_1=T$ takes $i\tau$ to $i\tau+T\nu$. These are the half-row and the translated diagonal
with the local origins specified at the start of
Section~\ref{s:seam} in the discussion leading to
\eqref{e:linelaw}. The two exterior ends agree with those of $C_j(y)$.

\begin{theorem}\label{t:heat}
There exist a graded Hilbert space $\HH_{x,g,\sigma}$, a lower bounded self-adjoint $H_{\rm abs}$ with finite-dimensional upper energy windows $\id_{(-\infty,E]}(H_{\rm abs})\HH_{x,g,\sigma}$, and commuting actions of $x^{-1}\mathbb D$, parity and the centralizer $\Gamma_g$, preserving $H_{\rm abs}$, such that
\begin{equation}\label{e:therm}
\begin{aligned}
&\Tr\ee^{-sH_{\rm abs}}<\infty\quad(s>0),\qquad
S_x(1)=U(g)\Pi^{(1-\sigma)/2},\\
&F_x(y;r,h,\rho)=\Tr\!\left(
U(h^{-1})\Pi^{(1+\rho)/2}S_x(r)\ee^{-(y/x)H_{\rm abs}}\right).
\end{aligned}
\end{equation}
There are partial isometries $V_j:\HH_{x,g,\sigma}\to\mathscr E_{N_j}$, with $V_j^*V_j\uparrow\id$, such that for every $y\in\mathbb D_{>0}$
\begin{equation}\label{e:alignempty}
\|P_j(y)-V_j\ee^{-(y/x)H_{\rm abs}}V_j^*\|_1+
\|C_j(y)-V_j\ee^{-(y/x)H_{\rm abs}}V_j^*\|_2\longrightarrow0.
\end{equation}
The same $V_j$ eventually intertwines each fixed group element on its initial space.
\end{theorem}
\begin{proof}
For any two products $X_j,Y_j$ of empty pieces of the same total length $y$, allowing the middle cuts, \eqref{e:closeempty} gives
\begin{equation}\label{e:partitionHS}
\begin{aligned}
\|X_j-Y_j\|_2^2
&=\Tr(X_j^*X_j)-\Tr(X_j^*Y_j)-\Tr(Y_j^*X_j)+\Tr(Y_j^*Y_j)\\
&=(1-1-1+1)F_x(2y)+O(\theta^j)=O(\theta^j).
\end{aligned}
\end{equation}
Also $\Tr P_j(y)=F_x(y)+O(\theta^j)$. For $p=L^a>1$ put $A=P_j(y)$, $B=P_j(y/p)^p$, $M_{y,p}=\sup_{j\gg1}\Tr P_j(y/p)<\infty$. Denote decreasing eigenvalues by $\lambda_i$. Using the projection onto the first $k$ eigenvectors of $B$ in the variational formula for $A$,
\begin{equation}\label{e:heat-tail}
\begin{aligned}
\sum_{i>k}\lambda_i(A)
&\le |\Tr(A-B)|+\sqrt k\,\|A-B\|_2+\sum_{i>k}\lambda_i(B)\\
&\le C\theta^j+C\sqrt k\,\theta^{j/2}
+M_{y,p}^p\sum_{i>k}i^{-p}\\
&\le C\theta^j+C\sqrt k\,\theta^{j/2}
+M_{y,p}^p k^{1-p}/(p-1).
\end{aligned}
\end{equation}
The second line uses $i\lambda_i(P_j(y/p))\le M_{y,p}$. Taking $j\to\infty$ first proves relative compactness of the decreasing lists in $\ell^1$.

Let $R_j=P_j(x)$. For a subsequential limit $(\lambda_i)$ of its lists, put $\omega=\sum_{\lambda_i>0}\lambda_i\delta_{\lambda_i}$. Then
\[
\int t^k\,\dd\omega(t)=\sum_i\lambda_i^{k+1}
=\lim_{j\to\infty}\Tr R_j^{k+1}=F_x((k+1)x),
\qquad k\ge0 .
\]
All measures lie on a common compact interval. Polynomial approximation gives uniqueness. The multiplicity of $\lambda>0$ equals $\omega(\{\lambda\})/\lambda$, an integer because the limiting list was obtained in $\ell^1$. No mass was assigned to zero. Hence the entire sequence of lists converges.

Given $x=n_0d,\ y=nd$ with $d\in\mathbb D_{>0}$, \eqref{e:partitionHS} gives
\[
\|R_j-P_j(d)^{n_0}\|_{\rm op}
+\|P_j(y)-P_j(d)^n\|_{\rm op}\longrightarrow0 .
\]
Uniform polynomial approximation of $t^{n/n_0}$ on the common bounded positive interval shows $\|P_j(y)-R_j^{y/x}\|_{\rm op}\to0$. The min--max principle and \eqref{e:heat-tail} yield
\[
\sum_i|\lambda_i(P_j(y))-\lambda_i^{y/x}|\to0,\qquad
F_x(y)=\sum_i\lambda_i^{y/x}.
\]
For each distinct positive $\lambda$ give $\HH_\lambda$ its full multiplicity. On the Hilbert sum take $H_{\rm abs}|_{\HH_\lambda}=-(\log\lambda)\id$, on the domain $\sum_\lambda(\log\lambda)^2\|v_\lambda\|^2<\infty$. There are finitely many entries above any positive threshold. For any real $s>0$ choose $0<y/x<s$. Then $\sum_{\lambda_i\le1}\lambda_i^s\le F_x(y)$, proving the trace assertion and trace norm continuity on positive times.

For the actions, take $m_\Gamma=2\exp(\Gamma)$, twice the least common multiple of the orders of group elements. Any finite set of admissible angles generates a finite group $C$ modulo $m_\Gamma\Z$. By \eqref{e:spacelap}, $G_C=C\times\Z/2\times\Gamma_g$ acts on every sufficiently fine boundary space by a representation $\pi_j$ commuting with $R_j$. For $a\in G_C$ let
\[
\omega_j^a=\sum_{\lambda>0}\lambda
\Tr(\pi_j(a)\id_{\{\lambda\}}(R_j))\delta_\lambda,\qquad
\int t^k\,\dd\omega_j^a=\Tr(\pi_j(a)R_j^{k+1}).
\]
The total variation is dominated by $\omega_j^1$. Each moment has a limit by \eqref{e:Wslab} and \eqref{e:closeempty}. Take disjoint intervals $I_\lambda$ isolating each positive limit value, with endpoints outside the limit spectrum. Let $E_{j,\lambda}=\id_{I_\lambda}(R_j)$. For each fixed $\lambda$, the ranks stabilize at $\dim\HH_\lambda$. Test the measures against a continuous cutoff equal to $1/t$ on the interval and vanishing in neighborhoods of all other limit points. Spectral convergence excludes the transition region eventually. Polynomial approximation gives convergence of $\Tr(\pi_j(a)E_{j,\lambda})$. Each value is a sum of a fixed number of roots of unity of bounded order, hence is eventually constant. Character orthogonality determines every irreducible multiplicity.

Exhaust the angles by increasing finite groups. Conjugate each successive representation on $\HH_\lambda$ so its restriction agrees with the preceding one. Enumerate the distinct positive levels in decreasing order of $\lambda$. For each $k$ choose a threshold $j_k$ beyond which the first $k$ levels and the $k$-th finite group have stabilized. On $j_k\le j<j_{k+1}$ map these full levels unitarily to $E_{j,\lambda}\mathscr E_{N_j}$ by intertwiners and send the rest to zero. This defines $V_j$. On a fixed set of levels $R_j$ approaches the scalar on each block. On the complement use the largest remaining eigenvalue. It follows, by continuous functional calculus with $t^{y/x}$ vanishing at zero, that
\[
\|P_j(y)-V_j\ee^{-(y/x)H_{\rm abs}}V_j^*\|_{\rm op}\to0 .
\]
For compact $D,E$, approximate each by its first $k$ singular terms. The tail of $D-E$ beyond $2k$ is bounded above by the trace error of this rank-$2k$ approximation. Thus
\[
\|D-E\|_1\le 2k\|D-E\|_{\rm op}
+\sum_{i>k}(s_i(D)+s_i(E)).
\]
Apply \eqref{e:heat-tail}, then \eqref{e:partitionHS}. This proves \eqref{e:alignempty}. Multiply the trace norm limit by each fixed unitary and pass \eqref{e:Wslab} and \eqref{e:spacelap} to the limit to get \eqref{e:therm}.
\end{proof}
By \eqref{e:Zpositive} the spaces at $x=P,\ g=1$ are nonzero. At this point the angular action is defined on the indicated subgroup. Its continuity, the constant in the energy and the detection of states by local insertions will be proved separately.

\section{Scalar insertions and the target Laplacian}\label{s:scalar}
We now work at a specified site in a trivial frame. Let $\pi$ denote normalized volume on the target. We use all bounded measurable functions $\mathscr B(M)$ with the pointwise supremum norm, including functions that transform nontrivially under $\Gamma$. Throughout this section take
\[
H_0=\Delta_M/2,\qquad H=s_0H_0,\qquad
s_0=\frac{\log L}{2\pi},\qquad M(u)=\ee^{-u^2H}.
\]
Here $\Delta_M\ge0$. We will obtain a whole invariant space for the actual position transfer for every finite spectral window of $H_0$, including every multiplicity. Its comparison with the spaces of Theorem~\ref{t:heat} requires a separate argument.

\subsection{The unit at a specified point}
In \eqref{e:root-mask} use $I=\varnothing$. Each coarse site reads fine sites with probability $q_{L,\varnothing}$, centered at $(-(L-1)/2,-(L-1)/2)$. The mass per output is one and the sum over outputs for one input is $L^{-2}$. Keep the point with its support. On the physical, even, neutral scalar column let $T$ be this transfer, $J=\mathbf I_0$ the multiplication lift and $A=A_{m,0}$ the actual weight-zero reading for one integer $m$ with $L^m\asymp R^{\beta_*}$. Use the weighted norm of Proposition~\ref{p:cellG}, denoted by $\|\cdot\|_d$. Retain both central radii. Here scalar refers to the weight-zero reading. The input need not be invariant under rotations of the square, and we take no quotient by derivatives.

Restrict to the infinite lattice component after testing identities on the admissible periods. The specified point is the index at which we read
the translation family. Specifying its value at zero
determines all translates. The bounded measurable
coefficients below are functions on the target. Abbreviate $M(u)$ to $M_0$ in the next displays. Put
\begin{equation}\label{e:scalarG}
\mathcal R=T^m-JA,\qquad S=\sum_{i=0}^{m-1}M_0^i,\qquad
\mathbb G=\begin{pmatrix}1-T&J\\A&-S\end{pmatrix},\qquad
\mathbb G^{-1}\binom0\id=\binom F C .
\end{equation}
Proposition~\ref{p:cellG} gives, for this column,
\begin{equation}\label{e:scalarcoarse}
\begin{gathered}
\|\mathcal R\|_d=o(1),\qquad
\sup_{i\le m}\|T^i\|_d+\|\mathbb G^{-1}\|=O_*(1),\\
\|F-J\|_d+\|C-(M_0-1)\|=O_*(u).
\end{gathered}
\end{equation}
Indeed the two approximate inverse products hold separately for each integer at fixed $u$. For $\mathscr B(M)$ use the bounded-input assertion of Proposition~\ref{p:augment} in the same elimination. Changing the radial average to the connection heat changes the single step by $O(u^2)$ in the bounded-input norm and $S$ by $O(m^2u^2)$, by the normal-coordinate estimate following \eqref{e:lineIA}. In addition we have
\begin{equation}\label{e:scalarfine}
\|AT-M_0A\|+\|AJ-M_0^m\|+\|TJ-JM_0\|_d=O_*(u).
\end{equation}
For the central terms use \eqref{e:short} and \eqref{e:cell-inv}. For the first term on the complement, truncate at $N_Q(S_i)\le c_1Q$ for input root $i$. The cover margin in the extraction and \eqref{e:tree-output} give an $O_*(\ee^{-cQ})$ tail. Omissions give $O_*(\ee^{-cR^2})$. The remaining diameter is $\le Cc_1 Q^2$, so for small fixed $c_1$ both the original support and the coarse reading fit inside the common testing window with a buffer of width $c_L Q$.

Nonempty corrections to the density ratio, background intersections and exceptional terms cost $O_*(u)$ by the single-root estimate in \eqref{e:cell-inv} and the actual bulk bound $O_*(u)$. For the latter
use \eqref{e:actualroot2}, \eqref{e:matched} and
\eqref{e:commonb} for the background, then
\eqref{e:Fdef} and \eqref{e:local-read} for the activity,
with \eqref{e:period-solution} on periods. On the good event the protections are one. Use the ordinary marginal at the required $O(Q^4)$ sites, changing its density with the inputs fixed, and pair the odd legs in order as in \eqref{e:minor}. The two ordinary marginals have the same increment,
\[
\Gamma_L+H_L C_{L^m}H_L^\sharp-C_{L^m}
=s_0\mathbf J
=\mathbb E\,\mathbf Z\mathbf Z^{\mathsf T},
\qquad \mathbf Z_i= Z\sim N(0,s_0\,1_{T_pM}),
\]
by \eqref{e:threecov}. The last matrix repeats the same $Z$ at every site in the heat average of the reading. The remaining covariances agree up to $C Q^k(1+\log(L^m))\ee^{-c_LQ}$, by the window buffer. Translation has coefficient one on the weight-zero table. This proves \eqref{e:scalarfine}, without counting choices of positions to a power proportional to the number of legs. Telescoping now gives
\begin{equation}\label{e:scalarR}
\begin{aligned}
A\mathcal R&=\sum_{i<m}M_0^{m-i-1}(AT-M_0A)T^i+(M_0^m-AJ)A,\\
\mathcal R J&=\sum_{i<m}T^{m-i-1}(TJ-JM_0)M_0^i+J(M_0^m-AJ),\\
\|A\mathcal R\|+\|\mathcal R J\|_d&=O_*(u).
\end{aligned}
\end{equation}

To represent multiplication by one put $D=D_\varnothing(i)$ in \eqref{e:cellcentre}. For every disjoint family $\mathcal B$ all of whose members meet $D$, including the empty family, take the marked label
\[
\left(D\cup\bigcup_{\beta\in\mathcal B} S_\beta,\
\bigcup_{\beta\in\mathcal B} I_\beta,\
\prod_{\beta\in\mathcal B}K_\beta\right).
\]
Their sum $e_i$ satisfies $[e_i]=Z$, since the members meeting $D$ are uniquely determined in each family. No division by a cutoff occurs. There are at most four such members. Their rooted sums cost at most $C(1+\|K\|)^4$, with a fixed support margin absorbing the count of possible anchors on a member through the test ball. Put $\delta=(T-1)e$. In the family over all periods, \eqref{e:physicalroot} and the mass of the mask give $[T^i\delta]=0$ at each point for all $i\ge0$. At fixed $i$, take the shortest period to infinity in the protected ratio of Lemma~\ref{l:weakshort}. This gives $AT^i\delta=0$ on all of $M$. In the infinite component $T^{jm+a}\delta=T^a\mathcal R^j\delta$ for $0\le a<m$. Thus
\begin{equation}\label{e:trueunit}
\begin{aligned}
I&=e+\sum_{i\ge0}T^i\delta=\lim_{j\to\infty}T^je,\qquad TI=I,\\
\mathfrak a&=AI=Ae=1+O_N(u^N)\quad(N\ge1),\\
\mathbb G\binom I0&=\binom0{\mathfrak a},\qquad
F\mathfrak a=I,\qquad C\mathfrak a=0 .
\end{aligned}
\end{equation}
The series converges absolutely by \eqref{e:scalarcoarse}. The second line uses the exact ratio one on the protected testing region. Its complement has the tail in the proof of \eqref{e:short}. Equation \eqref{e:trueunit} concerns one insertion. We keep the original representatives in products with contact terms.

\subsection{The second-order coefficient}
\begin{lemma}\label{l:scalardiff}
Fix $0<\rho<1/2$ and a sufficiently large fixed $l$. For $1\le\lambda\le u^{-1+\rho}$ and $f$ smooth on $M$, set $|f|_{\lambda,l}=\max_{j\le l}\lambda^{-j}\|\nabla^j f\|_\infty$. Then
\begin{equation}\label{e:scalardiff}
\|C f+u^2 H f\|_\infty\le CR^k(u\lambda)^3 |f|_{\lambda,l}.
\end{equation}
\end{lemma}
\begin{proof}
\step{Removing the second-order change of background}
Let $x_{\rm lin}$ retain just the first geometric term in $x_3$ of \eqref{e:matched}. By \eqref{e:actualroot2} and \eqref{e:commonb},
\[
x_r=x_{\rm lin}+r\delta x,\quad \delta x=x-x_{\rm lin}=O_*(u^2),
\qquad 0\le r\le1 .
\]
Recompute the local background at each $x_r$, retaining the actual scalar correction. Write $\mathbb G_r$ for \eqref{e:scalarG}, $D_r=\mathbb G_r^{-1}$ and $C_r$ for its lower right block. The bounded input estimates in \eqref{e:cell-inv} and inverse perturbation give
\[
\sup_r(\|\mathbb G_r\|+\|D_r\|)\le CR^k,\qquad
\|\partial_r\mathbb G_r\|\le CR^k\|\delta x\| .
\]
On the low table use multiplication by $f$. On an activity at $i$ use multiplication by $\tfrac14\sum_{l\in D_\varnothing(i)}f(\pi_M(y_l))$, with nearest point projection $\pi_M$ in the tube and a fixed target point outside. Denote the diagonal operator by $\mathcal M_f$, and put $D_f=\|f\|_\infty+\|\nabla f\|_\infty$. We have
\begin{equation}\label{e:scalarcomm}
\|[\mathbb G_r,\mathcal M_f]\|\le CR^k u D_f,\qquad
\|[\partial_r\mathbb G_r,\mathcal M_f]\|\le CR^k u D_f\|\delta x\| .
\end{equation}
For the transfer, keep the fine argument fixed and differentiate the density. The extra factor is the average of differences over the sixteen pairs of incident sites. For one pair with fine argument $z_i$ and output projection $p$ we have
\[
|f(\pi_M(z_i))-f(p)|
\le C D_f |z_i-p|
\le C uD_f(1+|z_i-p|/u).
\]
Outside the tube the first bound uses the positive distance from $M$. Long terms, exceptional terms with a failed protection and omissions can instead use $2\|f\|_\infty$ with the exponential tails. The other terms have mean displacement $\le CR^k u$ and the extra scaled first moment is bounded by $CR^k$ by \eqref{e:marginal}. The same moment with the density derivative is bounded using \eqref{e:score}. In $J$ the projected input differs from the landing point by at most $Cu(R^k+|b|^k)$ in the good region of \eqref{e:landing}, with $b$ the integration variable. For $A$ the multiplier can be extracted at the fixed input before integration of the ratio. The constant direction has variance $O(1+m)$ in scaled coordinates. In $S$ the first distance moment of each heat is at most $Cu\sqrt i$ at step $i$, and $\partial_r S=0$. This proves \eqref{e:scalarcomm} in all entries.

Now
\[
\begin{aligned}
[D_r,\mathcal M_f]&=-D_r[\mathbb G_r,\mathcal M_f]D_r,\qquad
\partial_rD_r=-D_r(\partial_r\mathbb G_r)D_r,\\
\|[\partial_rD_r,\mathcal M_f]\|
&\le 2\|D_r\|\|\partial_r\mathbb G_r\|\|[D_r,\mathcal M_f]\|
+\|D_r\|^2\|[\partial_r\mathbb G_r,\mathcal M_f]\|\\
&\le CR^k u D_f\|\delta x\|\le CR^{k'}u^3D_f .
\end{aligned}
\]
Integrate in $r$ and apply the lower right block to one. Since $C_1=C$ and $C_1 1=C_1(1-\mathfrak a)$ by \eqref{e:trueunit}, this gives
\begin{equation}\label{e:scalarrem}
Cf=C_0 f-f C_0 1+O_*(u^3D_f).
\end{equation}
The term $C_0 1$ is retained. Only the final background has supplied the exact unit.

\step{The anchored expansion}
Assume $|f|_{\lambda,l}\le1$. At $p$ evaluate $C_0(f-f(p)1)(p)$. Use normal coordinates and radial parallel frames. For clarity denote the frozen order-zero matrix by $G^{[0]}$. Its transfer is the single-input average with probability $q_{L,\varnothing}$, its lift uses $W_\varnothing$, its reading acts on every short shape, and its lower right block is $-m$. On the common-translation invariant polynomials of bounded degree on shapes of diameter $\le DQ$ it is a square matrix. Indeed a shape has output diameter at most $(D/L+C)Q$, the anchor is retained, and linear substitution with constant covariance cannot increase the degree. Choose $D$ large enough for each of the finitely many orders.

Apply the coefficient recovery of Lemma~\ref{l:polG} to the anchored extension $E_p v$, before imposing the group. The comparison \eqref{e:pol-inter} uses the common window of \eqref{e:scalarfine} on each short shape for the second row. All first nonempty terms of the density ratio are $O_*(u)$. We obtain
\[
\|v\|_{\rm pol}\le CR^k\|E_pv\|
\le CR^{k'}\|\mathbb G_0 E_pv\|
\le CR^{k''}\big(\|G^{[0]}v\|_{\rm pol}+u\|v\|_{\rm pol}\big).
\]
Absorb the last term. Finite dimensionality gives $\|(G^{[0]})^{-1}\|_{\rm pol}\le CR^{k'''}$. This bound is uniform in the number of shapes.

In \eqref{e:recur-shape} use the anchored column and write $G^{[i]}$ for the order $i$ terms. Solve
\[
G^{[0]}V_0=\binom0f,\qquad
G^{[0]}V_1=-G^{[1]}V_0,\qquad
G^{[0]}V_2=-G^{[1]}V_1-G^{[2]}V_0 .
\]
Subtract $f(p)$ when evaluating the result at $p$. Each derivative of the input function used in an order $i$ coefficient requires a displacement factor. Thus $\|\nabla^h V_i\|_{\rm pol}\le CR^k\lambda^{i+h}$ for the required orders. Moving a base point by $uv'$ in $u^iV_i$ gives an integral remainder, after degree $2-i$, bounded by
\[
CR^k(u\lambda)^i (u\lambda)^{3-i}(1+|v'|)^{k'} .
\]
Use the fixed moments of \eqref{e:marginal} and \eqref{e:short}, and the omitted group estimate in \eqref{e:subre}. Both residual rows are $O_*((u\lambda)^3)$. Applying the actual inverse once gives this error for the solution. No derivatives of the residual are required.

\step{Absence of drift}
Let $\mathfrak n$ reverse the ordinary normal directions, the complementary odd directions and their duals. The frozen matrix and its inverse commute with $\mathfrak n$. At first geometric order the coordinate change in \eqref{e:tubular} has components $-A_n X,\ \mathrm{II}(X,X)/2$. Conjugation by $\mathfrak n$ negates its Lie action. The first projection and frame variations are off diagonal, and the linear Jacobian variation also changes sign. The intrinsic normal-coordinate input has no first geometric term. The first inverse images in the proof of Proposition~\ref{p:match} can be taken in the negative eigenspace by applying $(1-\mathfrak n)/2$. The first background coefficient then has the same parity by \eqref{e:recur-shape}.

To see each possible drift term, write $d=(G^{[0]})^{-1}$, $v=d\binom01$ and let $P$ read the scalar component. With the derivatives on the right, write
\[
G^{[1]}=L^a\nabla_a+N,\qquad
G^{[2]}=\tfrac12 L^{ab}\nabla_a\nabla_b+B^a\nabla_a+N_2 .
\]
Here $d,v,L^a,L^{ab}$ are parallel. They use only the frozen contractions and the first two moments of the tangent displacement. In a reading of weight $W_0+uW_1$ and scaled displacement $X_0+uX_1$ to first order, $N$ collects $W_1$, and $B^a$ collects $W_1X_0^a+W_0X_1^a$. The inverse of \eqref{e:tubular} has tangential component $Y^\top+uA_{Y^\perp}Y^\top+O_*(u^2)$. Thus $X_1$ also changes sign, including the projection of the noise in \eqref{e:landing}. The heat density has no linear correction. Hence
\[
\mathfrak n N\mathfrak n=-N,\qquad
\mathfrak n B^a\mathfrak n=-B^a,\qquad
\mathfrak n L^a\mathfrak n=L^a .
\]
In the recursion $V_0=v f,\ V_1=-d(L^a v\nabla_a f+Nv f)$. At $p$ subtracting $f(p)$ removes every term without a derivative. The coefficient of $\nabla_a f$ in $PV_2$ is therefore
\[
P d\big(L^a dN+N d L^a-B^a\big)v=0 .
\]
Indeed $P\mathfrak n=P,\ \mathfrak n v=v$, and each summand changes sign separately.

For the remaining affine and quadratic coefficients use the second jet of $\exp(\ii k\cdot X)$ in the tangent space. Put $M(k)=\exp(-s_0|k|^2/2)$. For the frozen lift $\mathcal J$, \eqref{e:threefree} and \eqref{e:horizref} give $T^{\rm fr}\mathcal J=\mathcal J M(k)$, $A^{\rm fr}\mathcal J=M(k)^m$ up to tails smaller than every power of $u$. Thus, through degree two,
\[
\begin{pmatrix}1-T^{\rm fr}&\mathcal J\\
A^{\rm fr}&-\sum_{a<m}M(k)^a\end{pmatrix}
\binom{\mathcal J}{M(k)-1}
=\binom{0}{M(k)^m-\sum_{a<m}M(k)^a(M(k)-1)}
=\binom01 .
\]
The lower symbol $M(k)-1=-s_0|k|^2/2+O(|k|^4)$ has no linear term. Returning to displacements $uX$ gives $-u^2s_0\Delta_M/2$. Together with \eqref{e:scalarrem} and the remainder estimate this proves \eqref{e:scalardiff}.
\end{proof}

\subsection{From one step to all powers}
Write $\pi f=\int_M f\,\dd\pi$ and set
\begin{equation}\label{e:correctlift}
V=1+(\mathfrak a-1)\pi,\qquad B=FV,\qquad
\mathfrak D=TB-BM_0=JCV-B(M_0-1).
\end{equation}
The last identity follows from the first row of \eqref{e:scalarG}. By \eqref{e:trueunit} and \eqref{e:scalarcoarse},
\[
B1=I,\qquad \mathfrak D1=0,\qquad
\|\mathfrak D\|_d+\|B-J\|_d=O_*(u).
\]
Integrating the heat derivative twice and using Lemma~\ref{l:scalardiff}, in its range of $\lambda$ we have
\[
\begin{aligned}
\|\mathfrak D f\|_d
&\le\|J\|_d\big(\|(C+u^2H)f\|+\|C(V-1)f\|
+\tfrac12u^4\|H^2f\|\big)\\
&\quad+\|J-B\|_d u^2\|H f\|
\le CR^k (u\lambda)^3 |f|_{\lambda,l}.
\end{aligned}
\]
Take $\rho=1/3,\ i_*=\lceil u^{-2/3}\rceil$. For $i\ge i_*$, $\lambda_i=\max(1,1/(u\sqrt i))\le u^{-2/3}$. The Gaussian derivative estimates at $t=i u^2\le1$ and the spectral gap on mean-zero functions for $t\ge1$ give
\[
|M_0^i(1-1\pi)f|_{\lambda_i,l}\le C_l\ee^{-ci u^2}\|f\|_\infty .
\]
For small times integrate $C_j t^{-n-j/2}\exp(-c\,\dist(p,p')^2/t)$ in $p'$. At large times keep a fixed smoothing step on the left and use the $L^2$ gap. Since $\mathfrak D1=0$ exactly,
\begin{equation}\label{e:Dsum}
\begin{aligned}
\sum_{i\ge0}\|\mathfrak D M_0^i\|_d
&\le CR^k\left(u i_*+
\sum_{i\ge i_*}(i^{-3/2}+u^3)\ee^{-ci u^2}\right)\\
&\le C'R^k(u i_*+i_*^{-1/2}+u)=O_*(u^{1/3}).
\end{aligned}
\end{equation}
Let $Z_N=\sup_{0\le j\le N}\|T^j\|_d$. For $j\le N$ use
\[
\begin{aligned}
T^jB-BM_0^j&=\sum_{i=0}^{j-1}T^{j-1-i}\mathfrak D M_0^i ,\\
T^j&=T^{j-m}BA+T^{j-m}\big((J-B)A+\mathcal R\big)\qquad(j\ge m).
\end{aligned}
\]
The short power bound, \eqref{e:Dsum} and \eqref{e:scalarcoarse} imply
\[
Z_N\le CR^k+\big(\|\mathcal R\|_d+C'R^{k'}u^{1/3}\big)Z_N,
\qquad \sup_N Z_N=O_*(1).
\]
In particular no power of $R$ multiplies $\|\mathcal R\|_d$. Take $u$ small so this norm is at most $1/2$. Let $k_*=\lceil 3\log_2(1/u)\rceil$, $j_*=k_*m$. For every $j\ge j_*$ expand from the right,
\begin{equation}\label{e:Tj}
\begin{aligned}
T^j&=\sum_{a=0}^{k_*-1}T^{j-(a+1)m} JA\mathcal R^a
+T^{j-k_*m}\mathcal R^{k_*}\\
&=T^{j-m}JA+
O_*\left(\|A\mathcal R\|\sum_{a\ge1}2^{1-a}+2^{-k_*}\right)
=BM_0^{j-m}A+O_*(u^{1/3}).
\end{aligned}
\end{equation}
In the last equality use \eqref{e:scalarR}, replace $J$ by $B$, and apply \eqref{e:Dsum}. The shift $m$ in the power remains.

In the quotient by $\C I$, the term $B1\pi A$ vanishes. For $n_u=\lceil C_0 u^{-2}\log R\rceil$ with $C_0$ large, \eqref{e:Tj} gives, for some fixed $b>0$,
\[
\|\bar T^{n_u}\|\le CR^k(\ee^{-cu^2(n_u-m)}+u^{1/3})
\le\ee^{-b u^2 n_u},\qquad
\|\bar T^j\|\le CR^{k'}\ee^{-b u^2j}.
\]
The second bound uses whole blocks and a remainder. Since $T^h-1$ annihilates $I$, for every $h\ge0$,
\[
\|T^{j+h}-T^j\|_d
\le (1+\|T^h\|_d)\|\bar T^j\|
\le C R^{k''}\ee^{-bu^2j}.
\]
Thus $T^j$ converges in norm. Its limit has range $\C I$ since $\bar T^j\to0$ and $TI=I$. Write it as $I\tau_0$. Taking $h\to\infty$ here and $j\to\infty$ in \eqref{e:Tj} gives
\begin{equation}\label{e:taufixed}
\|T^j-I\tau_0\|_d\le CR^k\ee^{-bu^2j},\qquad
\tau_0=\pi A+O_*(u^{1/3}),\qquad \tau_0(e)=\tau_0(I)=1 .
\end{equation}
Here $\|I\|_d^{-1}\le\|A\|/\|\mathfrak a\|=O_*(1)$ and $T^je\to I$.

\subsection{Entire spectral clusters}
Write $\jmath:\mathscr B(M)\to L^2(M,\pi)$ for passage to equivalence classes. For $z\notin\Spec_{L^2} H$ use the continuous representative of the resolvent. Splitting off one unit of heat time gives the explicit formula
\[
R_z f=\int_0^1\ee^{tz}\ee^{-tH}f\,\dd t
+\ee^z\ee^{-H}(H-z)^{-1}\jmath f .
\]
The integral up to $\epsilon$ has norm at most $\epsilon\ee^{|z|}$, and $\ee^{-H}:L^2\to C(M)$ is bounded. The first term is entire and the second has simple poles. By the spectral theorem $\jmath R_z=(H-z)^{-1}\jmath$. Since $\jmath$ is injective on continuous functions, pointwise we have
\[
R_{-1} f=\int_0^\infty\ee^{-t}\ee^{-tH}f\,\dd t,\qquad
R_z-R_{-1}=(1+z)R_{-1}R_z=(1+z)R_zR_{-1}.
\]

Let $W=(1-T)/u^2$. Uniformly on fixed compact subsets of the complement of $\Spec H$,
\begin{equation}\label{e:comparisonres}
(W-z)^{-1}=BR_z A+O_*(u^{1/3}).
\end{equation}
To prove this put $a=u^2$. The bounded powers in \eqref{e:Tj} imply
\[
\begin{aligned}
P_*=(W+1)^{-1}
&=a\sum_{j\ge0}(1+a)^{-j-1}T^j\\
&=B\left(a\sum_{j\ge0}(1+a)^{-j-1}\ee^{-jaH}\right)A
+O_*(u^{1/3}).
\end{aligned}
\]
In the second line the first $j_*$ terms cost $O_*(a j_*)$, and shifting the remaining powers by $m$ changes the weight by at most $ma$ in relative size using $1-(1+a)^{-m}\le ma$. For the integral comparison, replacing $(1+a)^{-j-1}$ by $\ee^{-ja}$ costs $O(a)$ after summation, since the difference is at most $Ca(1+ja)\ee^{-cja}$. The first interval costs $2a$. On the other intervals use $\|H\ee^{-tH}\|_{\infty\to\infty}\le C/t$, from the differentiated heat kernel. The sum of errors is bounded by
\[
C a+C\sum_{j\ge1} a^2\ee^{-ja}(1+(ja)^{-1})
\le C'a(1+|\log a|).
\]
Thus $P_*=BR_{-1}A+O_*(u^{1/3})$. Moreover \eqref{e:scalarfine} gives $AB=M_0^m+O_*(u)$ and
\[
\|(1-M_0^m)R_{-1}\|\le2ma,\qquad
\|(AB-1)R_z\|=O_*(u).
\]
The first estimate follows by shifting the heat integral by $ma$, and the second by the definition of $R_z$. Write $b=1+z$. On both sides multiplication gives
\[
\begin{aligned}
(1-bP_*)(1+bBR_zA)-1
&= b^2 BR_{-1}(1-AB)R_z A +O_*(u^{1/3}),\\
(1+bBR_zA)(1-bP_*)-1
&= b^2 BR_z(1-AB)R_{-1} A +O_*(u^{1/3}).
\end{aligned}
\]
Both errors tend uniformly to zero, proving invertibility and \eqref{e:comparisonres} via $(W-z)^{-1}=P_*(1-bP_*)^{-1}$.

\begin{proposition}\label{p:targetcluster}
Fix $R_0>0$ outside $\Spec H_0$, put $V_0=\id_{[0,R_0]}(H_0)L^2(M,\pi)$. For sufficiently small $u>0$ there is a $\Gamma$-equivariant injection $Y$ onto the direct sum of the corresponding Riesz spaces of $W$, and an endomorphism $D$ of $V_0$, with
\begin{equation}\label{e:YD}
\begin{aligned}
TY&=YD,\qquad Y1=I,\qquad Y=J|_{V_0}+O_*(u^{1/3}),\\
\Delta&=-\frac{\log D}{\log L},\qquad
\|2\pi\Delta-u^2H_0|_{V_0}\|\le CR^k u^{2+1/3}.
\end{aligned}
\end{equation}
\end{proposition}
\begin{proof}
Choose disjoint positively oriented contours about each $\lambda$ of $H|_{V_0}$, enclosing no other spectrum of $H$. Write $P_\lambda$ for its target projection. By \eqref{e:comparisonres},
\[
\Pi_\lambda=-\frac1{2\pi\ii}\oint(W-z)^{-1}\dd z
=BP_\lambda A+O_*(u^{1/3}),\qquad
(W-\lambda)\Pi_\lambda=O_*(u^{1/3}).
\]
For the second estimate, integrate $(z-\lambda)(W-z)^{-1}$ on the same contour. The corresponding target integral vanishes since $R_z$ has a simple pole. On $P_\lambda V_0$ put $Y=\Pi_\lambda B$. Since $P_\lambda AB=1+O_*(u)$ there, we have
\[
\begin{aligned}
Y&=BP_\lambda AB+O_*(u^{1/3})=J+O_*(u^{1/3}),\\
P_\lambda AY&=(P_\lambda AB)^2+O_*(u^{1/3})=1+O_*(u^{1/3}),\\
v=\Pi_\lambda v,\quad P_\lambda Av=0
&\ \Longrightarrow\ \|v\|\le\|\Pi_\lambda-BP_\lambda A\|\,\|v\|
\ \Longrightarrow\ v=0 .
\end{aligned}
\]
Thus $P_\lambda A$ is injective on the Riesz space and maps the range of $Y$ onto $P_\lambda V_0$. Hence $Y$ maps onto the full Riesz space, with inverse $(P_\lambda AY)^{-1}P_\lambda A$ of norm $O_*(1)$. Also $Y1=\Pi_0 I=I$. Invariance gives $TY=YD$, and the contour bound gives
\[
D=1-u^2H|_{V_0}+O_*(u^{2+1/3}),\qquad
-\frac{2\pi}{\log L}\log D
=\frac{2\pi u^2}{\log L}H|_{V_0}+O_*(u^{2+1/3}).
\]
The logarithm is its convergent series near the identity. No diagonalization or isometry of $Y$ has been used.

We verify exact equivariance. For $b\in\Gamma$ let $R_b f=f\circ b^{-1}$ and let $U_b^{\rm in}$ transport the insertion and its arguments together. In the defining integral change every ordinary variable by the ambient orthogonal action and the odd variables by the induced action. The measure, the omission rule, the counting weights and the background are invariant. The center, tangent projection, radial map in \eqref{e:landing} and transported frames are equivariant. Thus changing variables in $T,J,A$, and using $R_b\Delta_M=\Delta_M R_b$ for $S$, gives
\begin{equation}\label{e:Ycovexact}
\begin{aligned}
[T,U_b^{\rm in}]&=0,\quad
[\mathbb G,U_b^{\rm in}\oplus R_b]=0,\quad
U_b^{\rm in}F=F R_b,\quad [\Pi_\lambda,U_b^{\rm in}]=0,\\
U_b^{\rm in}Y&=YR_b,\qquad
Y(DR_b-R_bD)=TY R_b-U_b^{\rm in}TY=0 .
\end{aligned}
\end{equation}
For the third equality commute the inverse of $\mathbb G$ with the diagonal action. For the fourth commute the resolvent and integrate on the same contour. In \eqref{e:correctlift}, $V$ commutes with $R_b$ as $AI$ and $\pi$ are invariant. Injectivity gives $[D,R_b]=0$. The point used outside the tube in the commutator estimate \eqref{e:scalarcomm} does not occur in these operators.
\end{proof}

\subsection{A single functional on the plane}\label{s:plane}
We distinguish the specified-cell transfer $T$ from the derivative of the physical pushforward with no prescribed output cell. Denote the latter by $D_{\rm free}$. For an insertion use the sum norm $|\cdot|_\bullet$ obtained by summing all its labels in \eqref{e:acts}, with one counting point adjoined to the cover. Move this point to the nearest coarse point. When components merge keep the point of the first component, in the given order. The added points have no effect on exclusions.

Here are the norms used to compare a prescribed position on different periods. For a column $V=(V_i)$ with anchor $i$ let $n_{\alpha i}=N_Q(S_\alpha\cup\{i\})$ and set
\begin{equation}\label{e:anchornorm}
\|V\|_{\#,a}
=\sup_i\sum_\alpha \ee^{a n_{\alpha i}+b' R^2|I_\alpha|}
\|V_{i,\alpha}\|_w .
\end{equation}
At a single anchor this is the preceding sum norm. Use $a_0<a<a_+<a_{++}<a_1$, with room for intermediate choices, and $b'_0<b'<b'_1$ as in \eqref{e:weights-act}. Write $\#,+,++$ for these three norms in increasing order. For a translation family of registered inputs let $\|V\|_{{\rm tr},a}$ be \eqref{e:acts} with $i$ recorded as in \eqref{e:forget}. Then for fixed $\epsilon>0$
\[
\|V\|_{\#,a}\le\|V\|_{{\rm tr},a}
\le C Q^2\sup_{n\ge1}(n\ee^{-\epsilon n})\,\|V\|_{\#,a+\epsilon}.
\]
For the first inequality test at $x=i$. For the second, a specified ball meets at most $CQ^2 n$ translates of a cover of size $n$, also on a quotient. Indeed each of the $n$ covering balls contributes
at most $|B_{2Q}|$ shifts. The two extra weights in Proposition~\ref{p:cellG} change the family bounds by at most $CR^k$ in either direction.

With the output registration of \eqref{e:cellcentre} write the unscaled transfer as
\begin{equation}\label{e:anchortransfer}
\begin{aligned}
(T_q V)_j&=\sum_i q(i-Lj)[D\Psi(K_{\rm f}) V_i]_j,\\
\sum_i q(i-Lj)&=1,\qquad \sum_j q(i-Lj)=L^{-2},\\
\|T_q V\|_{++}&\le CR^k\|V\|_{\#,a_0}.
\end{aligned}
\end{equation}
The subscript on the derivative prescribes the output cell before testing intersections. Start the tree at the specified label. Its weight is summed once relative to $i$. Other labels have the background sums of \eqref{e:tree-output}. For the input of size $n$, \eqref{e:shortcover} gives
\[
(a_1+4)C(1+n/L)-a_0 n\le C'-\sigma n,\qquad
\sigma=a_0-(a_1+4)C/L>0 .
\]
This absorbs even $CQ^2 n$ possible attachments at cost $O_*(1)$. Proposition~\ref{p:sums} even allows the omission weight $b'_0$ at the input and $b'_1$ at the output, so the same $b'$ works throughout. Sum over $i$ at fixed $j$ by the first mask identity. Thus each norm separately admits iteration. A background difference costs an additional $CR^k\|\delta K\|_{a_0,b'_0}$ by the same tree with two specified inputs. In particular $Y=TYD^{-1}$ in \eqref{e:YD} gives the strong bound on $Y$ from the original scalar estimate in a single step.

On the plane and all sufficiently large periods, at each of the fixed support exponents,
\begin{equation}\label{e:freeanchor}
\|D_{\rm free}\|_{\bullet\to\bullet}
\le1+o(1)\le a_*=L^{1/4}.
\end{equation}
Indeed, in the ordinary term containing a single input, project each $Q$-ball to radius $Q/L+2$ and add the support buffer. The resulting radius is at most $Q$, also for the counting point. Here $Q$ is the larger active radius. If a central square replaces the buffered support, move one projected ball, originally covering the selected site $i$, to the output centre $j$. The movement is at most $Q/L+C$ since $i-Lj$ is in the mask. This ball contains the whole square. If it formerly covered the counting point, it still does, by $2Q/L+C<Q$. Neighbouring centres remain within $3Q/L+C<2Q$. Thus this replacement never increases the cover number. The ordinary measure is a probability. Apply \eqref{e:minor} and \eqref{e:oddhalf} before summing coefficients, and the protection costs at most one. An input with an omission does not contribute to this term. For a root of cover $n$, each remaining tree requires a further bulk label, a small correction or an omission. If $\delta_u=O_*(u^\alpha)$ bounds their sums, the sum over nonempty sets of subtrees is at most
\[
\ee^{C\delta_u n}-1\le C\delta_u n\ee^{C\delta_u n}.
\]
For bounded $n$ this tends uniformly to zero. For larger $n$ the support saving from \eqref{e:shortcover} gives a factor $\ee^{-cn}$. This proves \eqref{e:freeanchor}. A multilinear coefficient of $r$ specified inputs has norm at most $C_{u,r}$ by the tree estimate. If its component connects two counting points at coarse distance $d$, joining their covering paths gives at least $cd/Q$ balls. Spending the strong to weak difference once gives the bound $C_{u,r}\ee^{-cd/Q}$. At an original incompatibility the two supports themselves supply this connection. Over $k$ steps, a partition of $r$ labels can coarsen at most $r-1$ times. The norm of the full ordered propagation is at most $C_{u,r}a_*^{rk}$. Indeed at a first merger after $i$ independent steps the upper bound, by induction on $r$, is proportional to
\[
\sum_{i=0}^{k-1}a_*^{ri}a_*^{(r-1)(k-i-1)}
\le a_*^{r k}\sum_{j\ge1}a_*^{-j}
=\frac{a_*^{r k}}{a_*-1}.
\]
Thus $u$ need not decrease with the length of the word.

When a free insertion is read by the specified vertex transfer, register the four incident sites at its counting point by \eqref{e:enlarge}. The old support need not meet those sites. The existing cover already reaches their common vertex. There are at most four disjoint additional background factors. In the absolute sum norm the factor is at most
\[
C\sum_{j=0}^4(4C\kappa)^j/j!=O(1).
\]
In a word use the simultaneous collection following \eqref{e:forget}. Registration at a common final point is performed only after combining the word. All these equalities of integrals hold on the periods, so they pass to the plane by the positive reference period.

For an even neutral insertion let $p_j$ be its actual integral with $\xi_{\Lambda_j}$ on $\Lambda_j=L^j\Lambda_0$, and let $Z$ be the corresponding empty integral. Let $E_j$ take short lifts of infinite inputs to this lattice. Put $p_j^{\min}=L^jp_0^{\min}$ for the shortest period. Translation on lifted fields, followed by the mask average, gives $p_{j+1}=p_jT_j$ for the specified vertex transfer on the period. Work on the universal lattice with equivariant configurations $\Psi_{x+\lambda}=g_\lambda\Psi_x$ (and the analogous ordinary relation). The change of variables $\Psi_x\mapsto\Psi_{x+v}$ stays in this space because $\lambda$ commutes with lattice translations. It preserves the density and translates the entire insertion, including its internal arguments. The permutation of odd rows has even multiplicity and the two charges have reciprocal determinants. In particular translation across a cut transports all legs. The insertion itself need not be invariant under a target twist. By \eqref{e:period-solution} and the path argument for \eqref{e:finite-errors},
\[
\|T_j\|\le C_u,\qquad
\|T_jE_{j+1}-E_jT\|+\|E_je-e_j\|\le C_u\ee^{-cp_j^{\min}/Q},
\]
where $e_j$ denotes multiplication by one. For $b_j=p_jE_j,\ r_i=b_{i+1}-b_iT$, the crude bound $\|p_i\|\le C_{u,\Lambda_0} C_u^i$ suffices to give
\[
\sum_{i\ge0}\ee^{bu^2(i+1)}\|r_i\|<\infty,\qquad
b_j=b_0T^j+\sum_{i<j}r_iT^{j-i-1}.
\]
By \eqref{e:taufixed}, the last expression equals $(b_0(I)+\sum_{i\ge0}r_i(I))\tau_0+O_{u,\Lambda_0}(\ee^{-bu^2j})$. Testing on $e$ gives the coefficient $Z$ since $p_j(e_j)=Z$. Thus in operator norm on the scalar column
\begin{equation}\label{e:scalarfunctional}
\|p_j E_j-Z\tau_0\|\le C_{u,\Lambda_0}\ee^{-bu^2 j}.
\end{equation}
This uses $\tau_0(e)=1$ and the short-lift estimate, without requiring $Te=e$. For a strong input $G$ on the period, lift the short
terms at the specified point, move this point to zero
and set the discarded support coefficients to zero.
If $F$ is the resulting registered input, define
$(\mathcal L_jG)_i=\mathsf t_iF$ on the plane.
Equivalently, apply $\tau_0$ to the representative
$F$ at zero. The bound following
\eqref{e:anchornorm} applies once with the available
margin in the exponent. Translation of the entire
insertion in the period integral leaves its value
unchanged, as above. The discarded terms cost $C_{u,\Lambda_0}C_u^j\ee^{-cp_j^{\min}/Q}\|G\|_+$. We conclude that
\begin{equation}\label{e:singleplane}
|p_j(G)-Z\tau_0(\mathcal L_jG)|
\le C_{u,\Lambda_0}\ee^{-bu^2j}\|G\|_+ .
\end{equation}
No division by $Z$ enters the estimate.

At bounded separations combine an ordered word into one insertion by taking the union of its supports, with the original exclusions and all responses of a common factor as in \eqref{e:markstep}. Join the counting points to the first only for estimating the cover. For general lattice diameter $d_*$ first apply $k=\lceil\log_L(2+d_*)\rceil$ steps, assuming $k\le j$. The diameter of the remaining counting points is bounded. During these $k$ steps differences from the lifted plane propagation are bounded by
\[
C_{u,r}a_*^{rk}\sum_{i\ge j-k}\ee^{-cp_i^{\min}/Q}
\prod_b\|f_b\|_{++}.
\]
Indeed replace one step at a time. A mismatch requires a path of length $cp_i^{\min}$ at the replaced step, where one spends the exponent margin. Apply \eqref{e:singleplane} at the terminal point. The resulting plane value $p_\infty(\mathbf f)$ is independent of the number of steps used to bound the diameter. This follows first by taking the limit of the actual one-step identity on the positive reference period of \eqref{e:Zpositive}, where the scalar can be cancelled. Equation \eqref{e:singleplane} then yields on every admissible period, for short lifts $\mathbf G$,
\begin{equation}\label{e:dplane}
|p_j(\mathbf G)-Zp_\infty(\mathbf f)|
\le C_{u,r,\Lambda_0}(2+d_*)^{r/4}\ee^{-bu^2(j-k)}
\prod_b\|f_b\|_{++}.
\end{equation}

\subsection{Separated tests at different starting scales}
Fix finitely many disjoint compact boxes with positive separations inside a common lift. First enlarge the reference period by $L^m$, then refine inside the boxes by $L^j$, using the actual lattice $\Lambda_{m+j}$. Increase the common initial refinement so that all accumulated mask displacements are below one eighth of the smallest separation. For a marked coefficient of engineering weight $0\le h\le2$ use a sequence $F_i$ on the plane satisfying
\begin{equation}\label{e:rootseq}
L^h T_q F_{i+1}=F_i,\qquad
\|F_i\|_{++}\le C_uL^{i/4},\qquad T_q=\sum_v q(v)T_v .
\end{equation}
Here $T_v$ places the fine anchor at $La+v$ over the prescribed parent $a$, without a scale factor. The first identity concerns the chosen representatives. For example, \eqref{e:YD} gives $F_i=YD^{-i}v,\ h=0$ on a fixed target window, since $\|D^{-1}\|\le 1+C_{V_0}u^2<L^{1/4}$. A block $L^hT_q F=FB'$ with every eigenvalue of modulus at least one gives $F_i=F(B')^{-i}v$ even with a finite Jordan part. The mirror uses the reversed order and conjugated vectors. Insertions known only through a density identity with derivative terms will be treated separately.

For mask $q=q_{L,S}$ put $h_i=h_0L^{-i}$. With $W_S$ as in \eqref{e:horizW} set
\begin{equation}\label{e:splittest}
\begin{aligned}
(\mathscr L_h w)(i)&=L^h\sum_a q(i-La)w(a),&
\Theta(D)&=[W_S(-D)^{-1}]_{<6},\\
w_i(a)&=h_i^{2-h}(\Theta(h_i\partial)\phi)(h_i a),&
u_0&=w_0,\qquad u_i=w_i-\mathscr L_h w_{i-1}\quad(i>0).
\end{aligned}
\end{equation}
In a fixed residue class, Fourier projection modulo $L$ gives
\[
L^2\sum_{v\equiv i\bmod L}q(v)\ee^{-v\cdot D}
= W_S(-LD)/W_S(-D)+O(|D|^6).
\]
Each nonzero frequency is a zero of the geometric sum in at least one coordinate. Its order after convolution is at least six. The sign comes from $La=i-v$. Multiplying by $\Theta(LD)$ gives $\Theta(D)$ through degree five. Since $L^h h_{i-1}^{2-h}=L^2 h_i^{2-h}$ and the number of sites in the enlarged test box is $O(h_i^{-2})$, Taylor's remainder gives
\begin{equation}\label{e:splitcost}
w_j=\sum_{n=0}^j\mathscr L_h^{\,j-n}u_n,\qquad
\|u_n\|_1\le C L^{-(6-h)n}\|\phi\|_{C^6}.
\end{equation}
Only the scalar coefficients are differenced. At level $j$ every summand carries $F_j$. Before the starting level $n$ is reached in downward propagation, sum over children of each parent and use \eqref{e:rootseq}. After reaching $n$, use $D_{\rm free}$. For an independent term on level $i$ the cost is bounded by
\[
C_u\|u_n\|_1
\begin{cases}
L^{h(i-n)}L^{i/4},&i\ge n,\\
a_*^{n-i}L^{n/4},&i<n .
\end{cases}
\]
For a tuple $\mathbf n$ of starting levels denote the independent lifted input by $D_i^{\mathbf n}$. Therefore
\begin{equation}\label{e:multiweight}
\begin{aligned}
\|D_i^{\mathbf n}\|&\le C^{i+1}A_{\mathbf n},\qquad
A_{\mathbf n}=\prod_b L^{n_b/2}\|u_{b,n_b}\|_1,\\
\sum_{\max n_b>j} A_{\mathbf n}
&\le C L^{-7j/2}\prod_b\|\phi_b\|_{C^6}.
\end{aligned}
\end{equation}
The last exponent is $6-2-1/2$. A fixed spline requires just one starting level.

For each fixed starting level use \eqref{e:ordtrans}. At a prescribed step the child $La+v$ already carries $L^h q(v)$. In the assignment $\lambda_{ji,r}$ preceding
\eqref{e:forget}, add only $p_r$, since the factor
from \eqref{e:root-mask} is already included. Summing over these children gives $L^hT_qF_{i+1}$ on a singleton. At a free step use \eqref{e:shortcover}. Keep the projected counting points in the cover norm even on a free step. Join them only within each new component. Denote the resulting transfer by $\mathcal A_i$. Then $\|\mathcal A_i\|\le C$ by \eqref{e:tree-output}. For $p_i=p_0L^i$ a lower bound on the protected separations in lattice units,
\begin{equation}\label{e:firstdef}
R_i^{\mathbf n}=\mathcal A_iD_{i+1}^{\mathbf n}-D_i^{\mathbf n},
\qquad \|R_i^{\mathbf n}\|\le C^{i+1} A_{\mathbf n}\ee^{-cp_i/Q}.
\end{equation}
Indeed subtract the complete independent propagation, including all choices of child for each parent. Any disagreement in the original exclusions, a joint response or a failed periodic match requires a path of length at least $cp_i$. In all other components the choices agree before integration. Apply the covering margin to that path. For example, take $n_A=0,\ n_B=n,\ 1\le i+1\le n$. The independent factors at level $i+1$ are
\[
(\mathscr L_{h_A}^{\,i+1}u_{A,0})F_{A,i+1},\qquad
D_{\rm free}^{\,n-i-1}(u_{B,n} F_{B,n}).
\]
The next independent step applies \eqref{e:rootseq} to the first factor and $D_{\rm free}$ to the second, including at $i+1=n$. The second factor retains its projected counting point for the distance estimate.

Let $\mathcal J_0$ collect the terminal marked factors into one insertion, retaining their products, responses and original exclusions. Its norm is bounded in terms of the fixed boxes. For each choice of $m,j$ the actual terminal insertion is
\begin{equation}\label{e:terminal}
\Xi_{m,j}=\sum_{\max n_b\le j}
\left(\mathcal J_0D_0^{\mathbf n}
+\sum_{i=0}^{j-1}\mathcal J_0\mathcal A_0\cdots
\mathcal A_{i-1}R_i^{\mathbf n}\right).
\end{equation}
Substitution of \eqref{e:firstdef} telescopes to the propagated input. For fixed starting levels a further refinement adds only one difference at the last step. It costs $C^{2j+2}A_{\mathbf n}\exp(-cp_0L^j/Q)$. The terms with a new starting level are summable by \eqref{e:multiweight}, giving a strong limit $\Xi_m$. The same construction on the plane gives $\Xi_\infty$. In every summand change the period in one step at a time, including $\mathcal J_0$. If $P_m$ is the shortest period at level zero, a discrepancy in step $k$ requires a path of length $c L^k P_m$. With a single change of norm at that step the error in the $i$-th summand is bounded by
\[
C_1^{i+1}A_{\mathbf n}\min\{\ee^{-c P_m/Q},\ee^{-cp_i/Q}\}
\le C_1^{i+1}A_{\mathbf n}\ee^{-cP_m/(2Q)}\ee^{-cp_i/(2Q)} .
\]
The second bound inside the minimum uses \eqref{e:firstdef} on both sides. Summing and writing $\mathfrak p_6=\prod_b\|\phi_b\|_{C^6}$ yields
\[
\|\Xi_{m,j}-\Xi_m\|_+\le C L^{-7j/2}\mathfrak p_6,\qquad
\|\Xi_m-E_m\Xi_\infty\|_+\le C\ee^{-c'P_m/Q}\mathfrak p_6.
\]
Apply \eqref{e:singleplane} to the even neutral word. If $\mathcal Z_{m,j}(\boldsymbol\phi)$ denotes the integral with its scalar $\xi_{\Lambda_{m+j}}$, then
\begin{equation}\label{e:planeword}
\begin{aligned}
\mathcal Z_{m,j}(\boldsymbol\phi)&=p_m(\Xi_{m,j}),\qquad
\langle \mathbf F(\boldsymbol\phi)\rangle_{\rm pl}=\tau_0(\Xi_\infty),\\
\big|\mathcal Z_{m,j}(\boldsymbol\phi)-Z
\langle \mathbf F(\boldsymbol\phi)\rangle_{\rm pl}\big|
&\le C_{u,\Lambda_0}(L^{-7j/2}+\ee^{-bu^2m})\mathfrak p_6 .
\end{aligned}
\end{equation}
The statement is for the corrected tests of \eqref{e:splittest}. To recover ordinary tests apply $[\Theta^{-1}]_{<6}(h_j\partial)$ to each test function. It tends to the identity in $C^6$ on smooth functions. The remaining coefficient error has $\ell^1$ norm at most $C h_j^{6-h}\|\phi\|_{C^{12}}$, treated as a term starting at $j$. Each term containing such an error tends to zero by \eqref{e:multiweight}. For a general smooth test off the diagonals, use a finite partition into separated product boxes. In local torus coordinates write $\Phi=\sum_{\mathbf k}\widehat\Phi(\mathbf k)\bigotimes_j\chi_j\ee^{\ii k_j\cdot z_j}$, where the smooth cutoffs equal one on the respective projections of the support. For $q=6$ on corrected tests and $q=12$ on ordinary tests, integration by parts gives
\[
\sum_{\mathbf k}|\widehat\Phi(\mathbf k)|\prod_{j=1}^r(1+|k_j|)^q
\le C_{q,r}\left\|\prod_{j=1}^r (1-\partial_{z_j}^2)^{q/2+2}\Phi\right\|_1
\left(\sum_{k\in\Z^2}(1+|k|)^{-4}\right)^r .
\]
Here $\partial_{z_j}^2$ is the sum of the two real second derivatives. The estimate allows every fixed derivative of a moving center to act on the test. On a fixed torus alone \eqref{e:terminal} gives convergence, without an infinite-volume limit.

\subsection{Reflection of a marked piece}\label{s:markreflect}
Take a finite set of parallel cuts a positive distance from the boxes, in either direction. Use \eqref{e:Xslab} with the ordered insertions in their respective pieces. Truncate the initial lifts at $r_j$. Denote the resulting propagation by $\mathcal A_i^{\rm cut}$ and put $\delta_i=\mathcal A_i^{\rm cut}-\mathcal A_i$. The unmarked background has the decomposition of \eqref{e:finite-errors}. In particular the ordinary error has norm $\epsilon_i$ bounded by \eqref{e:seamerror}. We claim
\begin{equation}\label{e:markedcut}
\begin{aligned}
\|\mathcal A_i^{\rm cut}\|&\le C,\qquad
\|\delta_i\|\le C(\theta^{j-i-1}+\epsilon_{i+1}),\\
\|\delta_iD_{i+1}^{\mathbf n}\|&\le C^{i+1}A_{\mathbf n}
\big(\theta^{j-i-1}\ee^{-cp_i/Q}+\epsilon_{i+1}\big).
\end{aligned}
\end{equation}
For the first line distinguish one extra input in the tree of a marked component. Its weight comes from the ideal line or the ordinary error. Components containing none of the marks have already been included in the unmarked background. For the second line first subtract all terms with an ordinary error. Any remaining difference connects an actual marked support to a line support. Join the two counting paths of \eqref{e:linenorm} and \eqref{e:freeanchor} by the chain of actual intersections. This costs at least $cp_i$ in length, including the case of an exclusion at the first encounter.

For the uncut propagated input write $D_i^{\mathbf n}+d_i$. Equation \eqref{e:firstdef} gives $\|d_i\|\le C_1^{i+1}A_{\mathbf n}\ee^{-c'p_i/Q}$, by summing the earlier differences as in \eqref{e:seamerror}. If $h_i'$ denotes the difference of the two propagated inputs, then
\[
h_i'=\mathcal A_i^{\rm cut}h_{i+1}'
+\delta_iD_{i+1}^{\mathbf n}+\delta_i d_{i+1}.
\]
Use only the first line of \eqref{e:markedcut} for the last term. The initial truncation and the full sum cost
\begin{equation}\label{e:cutword}
\|h_0'\|\le A_{\mathbf n}\left(C_2^{j+1}\ee^{-cr_j/Q}
+\sum_{i<j} C_2^{i+1}\theta^{j-i-1}\ee^{-c'\sqrt{p_i}/Q}\right)
\le C'A_{\mathbf n}\theta^j .
\end{equation}
Indeed $p_i=p_0L^i$. The bound is summable over $\mathbf n$ by \eqref{e:multiweight}. At fixed terminal volume the unmarked error tends to zero too. Thus \eqref{e:Wslab} for each marked word converges to the uncut value with its original order, even when the temporal spin or frame gives a vanishing empty trace.

For either orientation $o$, take finitely many early half-plane words $V_b$ with insertions obeying \eqref{e:rootseq}, separated within each word. Different words may overlap. With $\Theta_o$ denoting reflected reversal and with the reference periods of \eqref{e:Zpositive},
\begin{equation}\label{e:planepos}
\sum_{a,b}\bar v_a v_b\langle\Theta_o V_a\,V_b\rangle_{\rm pl}
=\lim_{m\to\infty}Z_o^{-1}\lim_{j\to\infty}
\left\|\sum_b v_b X^o_{b,m,j}\right\|_2^2\ge0 .
\end{equation}
This follows from \eqref{e:planeword} and \eqref{e:cutword}, grouping compatible charges and parities. The two strictly positive denominators need not agree. Both directions give the same functional $\tau_0(\Xi_\infty)$ before reflection.

\subsection{One choice of basis for the insertions}\label{s:markbasis}
Fix the admissible circle, spin and frame data of Theorem~\ref{t:heat}. We require agreement for all insertions of \eqref{e:rootseq} used on these circles. The following observation permits the choice of basis to be made on a countable set. It uses only the limits of pairs on each finite block.

\begin{lemma}\label{l:blockgram}
Let $Q_l\uparrow1$ be finite-rank orthogonal projections on a Hilbert space. For each label $a$ suppose
\[
\lim_{l\to\infty}\limsup_{j\to\infty}\|(1-Q_l)x_{j,a}\|=0,\qquad
G_l(a,b)=\lim_{j\to\infty}\ip{Q_l x_{j,a}}{Q_l x_{j,b}}
\]
for every $l,a,b$. There is a countable set of labels $A_0$ such that for any unitaries $U_j$ commuting with all $Q_l$, convergence of $U_j x_{j,a}$ for $a\in A_0$ implies convergence for every $a$.
\end{lemma}
\begin{proof}
Every finite principal submatrix of $G_l$ is a limit of Gram matrices of rank at most $\rk Q_l$. All larger minors vanish. Choose a finite list $I_l$ whose Gram matrix $B_l$ is invertible of maximal size. For $g=(G_l(i,a))_{i\in I_l}$ take $c=B_l^{-1}g$. The Schur complement of $B_l$ vanishes by maximality. Thus
\begin{equation}\label{e:blockgram}
\lim_j\left\|Q_l U_j
\left(x_{j,a}-\sum_{i\in I_l}c_i x_{j,i}\right)\right\|^2
=G_l(a,a)-g^* B_l^{-1}g=0 .
\end{equation}
At rank zero use the empty sum. Take $A_0=\bigcup_l I_l$. The projections of $U_j x_{j,a}$ then converge at each $l$. The upper limit of the distance of two terms as both indices tend to infinity is at most $2\limsup_j\|(1-Q_l)x_{j,a}\|$. Let $l\to\infty$.
\end{proof}

For now all times and shifts are admissible lattice lengths. We use the same ends as in Theorem~\ref{t:heat}.

\begin{proposition}\label{p:markalign}
One may choose the $V_j$ of \eqref{e:alignempty} so that, for every such piece and every smooth test with the stated separations,
\begin{equation}\label{e:markedalign}
\begin{aligned}
\|X_j-V_j X V_j^*\|_2&\longrightarrow0,\\
X&=\ee^{-b_+ H_{\rm abs}/x}\,Y\,\ee^{-b_-H_{\rm abs}/x},\\
\Tr(X(g')^*X(f'))&=\mathcal Z(\Theta g',f').
\end{aligned}
\end{equation}
Here $Y$ is the intervening piece when one removes empty lengths $b_\pm>0$, and the last line uses ordinary time closure of the reflected pair. The limit respects the specified products, adjoints and twisted traces.
\end{proposition}
\begin{proof}
First leave positive empty lengths at both ends of $Y$ as well. The four-term square in \eqref{e:partitionHS} with tests placed in both reflected copies has the same uncut reading in all four terms by \eqref{e:cutword}. In particular $\sup_j\|Y_j\|_2<\infty$. Use \eqref{e:alignempty} at the empty ends to get
\[
\|X_j-P_j(b_+)Y_jP_j(b_-)\|_2\to0.
\]
Write $Q_{B,j}=V_j\id_{(-\infty,B]}(H_{\rm abs})V_j^*$. The spectral bound on the complementary projection, including the entire space outside $\im V_j$, gives
\begin{equation}\label{e:marktails}
\begin{aligned}
\limsup_j\|(1-Q_{B,j})P_j(b)\|_{\rm op}&\le\ee^{-bB/x},\\
\limsup_j\|X_j-Q_{B,j}X_jQ_{B,j}\|_2
&\le C_X\big(\ee^{-b_+B/x}+\ee^{-b_-B/x}\big).
\end{aligned}
\end{equation}
Thus $V_j^*X_jV_j$ is relatively compact in Hilbert--Schmidt norm and the part outside $\im V_j$ tends to zero. We next compare two simultaneous subsequential limits.

For an isolated positive heat value $\lambda$ choose a continuous function $f$ equal to one near $\lambda$ and zero near all other limiting heat values, including zero. Approximate $f(t)/t$, extended by zero, uniformly within $\epsilon$ by a polynomial $p$. For large $j$,
\begin{equation}\label{e:filter}
\|E_{j,\lambda}-R_j p(R_j)\|_1
=\|f(R_j)-R_j p(R_j)\|_1\le\epsilon\Tr R_j\le C\epsilon .
\end{equation}
Consider a word in the projections, marked pieces, group elements and their adjoints, compressed to finitely many full levels. Replacing one projection in its trace costs $O_{\rm word}(\epsilon)$ by \eqref{e:filter}, with all remaining factors bounded in operator norm. Move the group elements to the left, preserving their order, by
\[
\pi_j(a)X_j\pi_j(b)Y_j
=\pi_j(ab)(\pi_j(b)^*X_j\pi_j(b))Y_j .
\]
The conjugation moves every test and its internal legs in the same frame. If $h_a,h_b$ denote the target components of the two actions, the closing frame is $(h_a h_b)^{-1}$, even for a nonabelian centralizer. Every polynomial word is now given by \eqref{e:Wslab}, \eqref{e:cutword}. Taking limits and then $\epsilon\downarrow0$ proves that the trace is independent of the subsequence.

Apply Lemma~\ref{l:blockgram} to $x_{j,a}=V_j^* X_{j,a}V_j$ in the Hilbert space of Hilbert--Schmidt operators. For an increasing exhaustion $P_l$ by full levels put $Q_l X=P_l X P_l$. The tail bound is \eqref{e:marktails}. For $P_{j,l}=V_jP_lV_j^*$, the required inner product is eventually
\[
\ip{Q_l x_{j,a}}{Q_l x_{j,b}}
=\Tr(P_{j,l}X_{j,a}^*P_{j,l}X_{j,b}P_{j,l}).
\]
This trace has a limit by \eqref{e:filter} and the word calculation. Choose the countable family of the lemma for each circle type. Include mirrors and the requisite subdivisions of the pieces.
Include the level projections and the group actions in each finite window.
In the countable Hilbert--Schmidt family use only $P_l V_j^*\pi_j(a)V_j P_l$
for group elements, for each fixed $l,a$ and sufficiently large $j$.
These entries eventually equal $P_l\pi(a)P_l$ by Theorem~\ref{t:heat}. There are only countably many types and admissible cuts. Compare two simultaneous subsequential limits on this family.

Write the two finite-dimensional families as $M_\alpha,N_\alpha$. For every noncommutative polynomial with adjoints,
\[
\Tr p(M)^*p(M)=\Tr p(N)^*p(N).
\]
Consequently $p(M)\mapsto p(N)$ is a well-defined trace-preserving unital $*$-isomorphism. In each simple block take matrix units $e_{ab}$, with images $f_{ab}$. Choose a unitary $u_1$ between the ranges of $e_{11}$ and $f_{11}$, which have equal ranks. Then
\begin{equation}\label{e:matunit}
U_{\rm block}=\sum_i f_{i1}u_1e_{1i},\qquad
U_{\rm block}^*U_{\rm block}=\sum_i e_{ii},\quad
U_{\rm block}e_{ab}=f_{ab}U_{\rm block}.
\end{equation}
The direct sum of these maps preserves the energy levels and intertwines the same group elements, since these operators belong to the family. Take the compact product of the unitary groups on each level commuting with the group action. The closed conditions of agreement on the increasing finite windows have the finite intersection property. Thus a single element of the product identifies the two limits on every level.

For the countable family choose one limit $\mathbf X$, using the distance $\sum_{k\ge1}2^{-k}\min(1,\|X^{(k)}-Y^{(k)}\|_2)$. The compact product acts continuously by conjugation by finite-rank approximation. By relative compactness the distance of the full sequence to the orbit of $\mathbf X$ tends to zero. Choose a minimizing unitary $U_j$ for each $j$ and replace $V_j$ by $V_jU_j$. This preserves \eqref{e:alignempty}. Conjugation by $U_j$ or its inverse commutes with every $Q_l$. Thus \eqref{e:blockgram} extends convergence to every piece under consideration, with \eqref{e:marktails} controlling the part outside the initial blocks. This proves the first line of \eqref{e:markedalign}.

Apply the four-term square to any allowed subdivision. Put $P_j^0=V_j^*V_j$ and $A_j'=V_j A V_j^*$, and similarly for $B$. With the earlier piece on the right,
\[
 B_jA_j-V_jBAV_j^*=(B_j-B'_j)A_j+B'_j(A_j-A'_j)-V_jB(1-P_j^0)AV_j^*.
\]
Since $\|XY\|_1\le\|X\|_2\|Y\|_2$ and $\|V_j\|\le1$,
\[
\begin{aligned}
\|B_j A_j-V_j B A V_j^*\|_1
&\le\|B_j-B_j'\|_2\|A_j\|_2+\|B_j'\|_2\|A_j-A_j'\|_2\\
&\qquad+\|B(1-P_j^0)\|_2\|A\|_2\longrightarrow0 .
\end{aligned}
\]
The last term tends to zero by finite-rank approximation of $B$ and strong convergence $P_j^0\to1$. Reflection gives the adjoint. For self-sewing first split off a positive empty interval. This proves the remaining identities of \eqref{e:markedalign} and the twisted trace formula. A closed-word identity tested against the mirror of its own difference therefore holds on open pieces.
\end{proof}

\subsection{Transport between conjugate sectors}
Keep the circumference and spin fixed. Write $a\cdot g=aga^{-1}$ for $a,g\in\Gamma$. To use the same bases when a cut is read in two frames, first work at a finite level. There is a unitary $U_{N,g}(a):\mathscr E_{N,g}\to\mathscr E_{N,a\cdot g}$, determined coefficientwise by
\[
U_{N,g}(a)\mathbb B_g(z)=\mathbb B_{a\cdot g}(az).
\]
Here $z$ denotes the full set of boundary variables. Indeed replacing $z_\pm$ by $az_\pm$ and $g$ by $a\cdot g$ conjugates the strip matrices in \eqref{e:schur-strip}. It preserves the nearest-row factor in \eqref{e:nearstrip}, since the action on the ambient space is orthogonal. Thus \eqref{e:boundary} gives equality of all coefficient inner products. Taking closed spans and applying $a^{-1}$ gives unitarity. Substitution gives the composition law, and the change of variables on a piece carries all its insertions to their transforms.

Choose $g_0$ in each conjugacy class and $s_g\cdot g_0=g$, with $s_{g_0}=1$. Use Proposition~\ref{p:markalign} at $g_0$ with the tests pulled back from the whole class. Let $\iota_g$ identify the resulting space with its copy at $g$. Put $g'=a\cdot g$ and set
\begin{equation}\label{e:frameinter}
\begin{aligned}
d(a,g)&=s_{g'}^{-1}a s_g\in\Gamma_{g_0},&
V_{j,g}&=U_{N_j,g_0}(s_g)V_{j,g_0}\iota_g^{-1},\\
U_g(a)&=\iota_{g'}U_{g_0}(d(a,g))\iota_g^{-1},&
U_{N_j,g}(a)V_{j,g}&=V_{j,g'}U_g(a).
\end{aligned}
\end{equation}
The last equality holds for all sufficiently large $j$, by the intertwining at $g_0$ for the finite centralizer. Direct multiplication gives
\[
d(b,g')d(a,g)=s_{b\cdot g'}^{-1}ba s_g=d(ba,g),
\qquad U_{g'}(b)U_g(a)=U_g(ba).
\]
Thus products have no additional phase. Conjugating \eqref{e:alignempty} and \eqref{e:markedalign} preserves their norms. This extends both limits to these bases, including on degenerate energy levels.

\section{An open cylinder with prescribed ends}\label{s:open}
We need the same measurement in two representations. In Proposition~\ref{p:markalign} positivity gives an adjoint and a geometric time. On an open cylinder we can also see multiplication by target functions and differentiation along the target. We first give the change of integration order that relates the second description to \eqref{e:density}. In particular, the law at a cut will be specified on every ordinary configuration.

\subsection{The scalar constant mode}
Take the ordinary NS sector at width $P$ of \eqref{e:physicalscales}. Write $d=2n$ for the real dimension of $M$ in this calculation, $T=m_0P$ for the time period and $i=(l,r)$ for a site. First consider a single free real coordinate. Smooth the Gaussian field of energy $\frac12\int|\nabla X|^2$ by the two splines of \eqref{e:blocks}, sample and add independent noise of variance $\kappa_0$. Denote the sample by $Y$, the one-dimensional spline by $\chi_1$, and its transform by $w(k)=\sinc(k/2)^{m_{\rm spl}}$. Then
\begin{equation}\label{e:pzero}
\begin{aligned}
x(s)&=P^{-1}\int_0^P X(\sigma,s)\,\dd\sigma,\qquad
y_r=P^{-1}\sum_lY_{lr}=(\chi_1*x)(r)+\nu_r,\\
\mathbb E\nu_r\nu_{r'}&=\kappa_0\delta_{rr'}/P .
\end{aligned}
\end{equation}
Indeed the sum over $l$ retains only spatial frequencies $2\pi k$, $k\in\Z$, and $w(2\pi k)=\delta_{k0}$. The energy of $x$ is $P\int|x'|^2/2$. On the time line use Brownian increments of variance $|s-s'|/P$ and Lebesgue measure for the initial value. The conditional law below can also be computed with a mass $\epsilon>0$ on a finite circle and then with $\epsilon\downarrow0$.

At integer times the joint covariance of $x,y$, multiplied by $P$, has entries $a,b,g$. By folding frequencies and completing the square,
\begin{equation}\label{e:zeroV}
\begin{aligned}
(a,b,g)(p)&=(0,0,\kappa_0)+
\sum_{k\in p+2\pi\Z}\frac{(1,w(k),w(k)^2)}{k^2},\\
h&=b/g,\qquad v=a-b^2/g,\qquad
\mathbb E(x\mid Y)=h*y,\quad
\operatorname{Cov}(x\mid Y)=v/P .
\end{aligned}
\end{equation}
Here and below a multiplier in a covariance denotes the convolution matrix. Subtract the three terms with $k=p$, writing the remainders as $a_0,b_0,g_0$. Then
\[
v=a_0+\frac{g_0-2w b_0-p^2 b_0^2}{w^2+p^2g_0},\qquad
h(0)=1,\quad v(0)=\kappa_0+\tfrac1{12}.
\]
The same values follow with $k^2$ replaced by $k^2+\epsilon^2$ before taking the limit. Away from zero $b^2\le a(g-\kappa_0)$ gives $v\ge a\kappa_0/g>0$. Thus $h,v$ are even and analytic in a common strip, $c\le v\le C$ on the real line. Denote their convolution coefficients by $\widehat h_j,\widehat v_j$. At times $jP$ use
\begin{equation}\label{e:vinv}
\begin{aligned}
v_{\rm cut}&=\widehat v_0,\qquad V_{jk}=\widehat v_{P(j-k)},\\
|\widehat h_j|+|\widehat v_j|&\le C\ee^{-c|j|},\qquad
\|V-v_{\rm cut}\id\|_a+\|V^{-1}-v_{\rm cut}^{-1}\id\|_a
\le C_a\ee^{-c'P}.
\end{aligned}
\end{equation}
Use the row sum weighted by $\ee^{a|j-k|}$ and on a circle sum over all lifts with the linear transport. The second estimate follows by summing the first and inverting by a geometric series. Thus the one-cut variance uses the constant Fourier coefficient of $v$. Its value at zero frequency instead determines the variance of the constant Fourier component before subsampling.

\subsection{The two free normalizations}\label{s:free-norm}
We give the unnormalized identity, since the scalar per step will enter the comparison of the two spectra. Allow
\[
Y_{l,r+T}=U Y_{lr}+b,\qquad U\in O(d).
\]
Write $\Pi=\id_{\{1\}}(U)$, choose $(1-U)c=(1-\Pi)b$, and set $\widetilde Y_{lr}=Y_{lr}-c-r\Pi b/T$. On the lift define
\begin{equation}\label{e:affine}
\begin{aligned}
E(Y)&=-\tfrac14\sum_{i\bmod(P,T)}\sum_{h\in\Z^2}
K_0(h)|Y_{i+h}-Y_i|^2\\
&=\tfrac12\ip{\widetilde Y}{K_0^U\widetilde Y}
+\frac P{2T}|\Pi b|^2 .
\end{aligned}
\end{equation}
In the second line the superscript denotes linear periodization. The second derivatives at zero in \eqref{e:sym} give
$\sum_h h_\alpha h_\beta K_0(h)=-2\delta_{\alpha\beta}$ and $\sum_h K_0(h)=0$. The cross term vanishes by summing the periodic differences of $\Pi\widetilde Y$. These identities also give \eqref{e:affine} for the infinite list of gradient squares of \eqref{e:lists}, since each gradient multiplier $b_\mu$ has $b_\mu(0)=1$.

For $e={\rm b},{\rm f}$, respectively, consider $D_e=K_0,\det_{\C^2}K_{1/2}$ with one target component. Let $\lambda=\ee^{\ii\theta}$ be a temporal eigenphase, including the spin sign for an odd leg. At spatial frequency $p$ choose a small fixed $p_0>0$ and put
\[
d_e(p,z)=D_e(p,z)\big[2(\cosh p-\cos z)\big]^{-\id_{\{|p|<p_0\}}}.
\]
Both $D_e$ equal $p^2+z^2$ times a holomorphic unit with value one at zero, by the factorization in Lemma~\ref{l:freeblock}. For the odd determinant use $\det(\ii\gamma\cdot k)=k^2$. On the remaining real points $D_e>0$, since $\det G_{1/2}=\kappa_{1/2}^2+|b'|^2$ for $G_{1/2}=\kappa_{1/2}\id-\ii\gamma\cdot b'$. The two sine factors of $\cosh p-\cos z$ remove precisely the two nearby zeros. On each of the two ranges in $p$ compactness gives a uniform strip in $z$ and a bounded periodic logarithm of $d_e$, real on the real line. For $z_j=(2\pi j+\theta)/T$ it follows that
\begin{equation}\label{e:affD}
\begin{aligned}
\sum_{j<T}\log d_e(p,z_j)&=T\sum_{a\in\Z}
\widehat{\log d_e}(p,aT)\lambda^a
=T\widehat{\log d_e}(p,0)+O(T\ee^{-cT}),\\
\prod_{j<T}2(\cosh p-\cos z_j)
&=\ee^{T|p|}\prod_{j<T}|1-\ee^{-|p|+\ii z_j}|^2
=\ee^{T|p|}|1-\lambda\ee^{-T|p|}|^2 .
\end{aligned}
\end{equation}
In these products $0\le j<T$. Sum the means and the terms $T|p|$ for $|p|<p_0$, using one Brillouin interval and the appropriate rank. Multiply the sum by $-1/2$ for bosons and by $1$ for fermions. Call the results $m_0\log c_{{\rm b},P}$, $m_0\log c_{{\rm f},P}$, respectively. The two constants are positive and independent of $U,b,m_0$ and the temporal spin sign. To complete the residual products to the continuum frequencies use
\[
\sum_{|p|\ge p_0}\big|\log|1-\lambda\ee^{-T|p|}|\big|
\le\frac{C\ee^{-p_0T}}{1-\ee^{-2\pi T/P}}\le C'\ee^{-p_0T}.
\]
Thus the two scalar factors are $c_{e,P}^{m_0}\ee^{r_e}$ with $|r_e|\le CPT\ee^{-cT}$. We specify the residual integrals, including the treatment of a fixed direction.

\step{The ordinary integral}
Use $\big(\prod_i(2\pi)^{-d/2}\dd^dY_i\big)\ee^{-E(Y)}$. For the spatial constant mode take the transition of \eqref{e:pzero} from $x(0)$ to $Ux(0)+b$ and integrate $x(0)$ against Lebesgue measure. For each $k\ge1$ use a cosine and a sine mode orthonormal in space. For each of these real oscillators take the Ornstein--Uhlenbeck transition with frequency $\omega_k=2\pi k/P$, invariant variance $1/(2\omega_k)$, and conditional mean $\ee^{-\omega_k s}$ times the initial coordinate. Take its twisted trace against the invariant Gaussian. Smooth and sample as above. Omitting the fixed coordinates of the spatial constant mode, the mass after removal of the scalar factor is
\[
|\det{}'(1-U)|^{-1}\prod_{k\ge1}\det(1-\ee^{-T\omega_k}U)^{-2}.
\]
The prime omits the fixed directions only in the constant mode. Indeed integrate the initial constant coordinate by the change $x\mapsto(1-U)x$ on the complement. Each of the other factors is the trace on symmetric powers, with a second copy for the sine.

For one fixed real direction, with displacement $b_0$ and observed average $a$, the lattice constant coordinate contributes
\begin{equation}\label{e:fixedbridge}
\sqrt{\frac{PT}{2\pi}}\!
\left(\prod_{j=1}^{T-1}|1-\ee^{2\pi\ii j/T}|^2\right)^{-1/2}
\ee^{-P b_0^2/(2T)}\dd a
=\sqrt{\frac{P}{2\pi T}}\ee^{-P b_0^2/(2T)}\dd a .
\end{equation}
This is the mass of the bridge times its initial Lebesgue measure. The change from initial value to $a$ is a translation for fixed centered bridge and noise. The splines preserve the affine drift. After its removal the bridge covariance, with the constant direction omitted, is the inverse of $-P\partial_s^2$ for the spatial average. In the other spatial modes the covariance is the inverse of $-\partial_s^2+\omega_k^2$, obtained by periodizing $\ee^{-\omega_k|s|}/(2\omega_k)$ with the indicated transport. The temporal and spatial folds now give exactly $G_0$ of \eqref{e:sym} on the other lattice frequencies. This proves the measure identity for every nonnegative observation by Gaussian uniqueness, also with a cutoff on $a$.

\step{The odd integral}
Let $U_{\rm f}$ denote the temporal transport on the complex tangent space including its spin sign. The spatial labels are $k\in\Z+1/2$. For each label use one particle and one hole with energy $2\pi|k|/P$, with the target action on a particle and the dual action on a hole. Put the vacuum at zero energy and give it the trivial action. Write $H_{\rm f}$ for this free Hamiltonian. With supertrace in the relative grading the second line of \eqref{e:affD} gives
\begin{equation}\label{e:oddFock}
\begin{aligned}
\det K_{1/2}^{U_{\rm f}}
&=c_{{\rm f},P}^{m_0}\ee^{r_{\rm f}}
\operatorname{STr}\big(\Gamma(U_{\rm f}^{-1})\ee^{-T H_{\rm f}}\big),\\
\operatorname{STr}\big(\Gamma(U_{\rm f}^{-1})\ee^{-T H_{\rm f}}\big)
&=\prod_{\lambda\in\Spec U_{\rm f}}\prod_{k\in\Z+1/2}
|1-\lambda\ee^{-2\pi|k|T/P}|^2 .
\end{aligned}
\end{equation}
Count eigenvalues with multiplicity. We write the boundary condition on samples as $\Psi(s+T)=U_{\rm f}\Psi(s)$. The operator in the trace takes the final fibre back to the initial one. For a particle of phase $\lambda$ and its hole, with $E=2\pi|k|/P,\ q_E=\ee^{-TE}$, the two factors are
\[
(1-\lambda^{-1}q_E)(1-\lambda q_E)=|1-\lambda q_E|^2 .
\]
In particular the empty determinant alone does not fix the direction. A negative time spin sign converts the supertrace into an ordinary trace.

To include insertions, multiply the Dirac operator by $\gamma_2$ on the left. At spatial frequency $p$ the resulting operator is $\partial_s+\ii p\gamma_2\gamma_1$; the Hermitian spatial matrix has eigenvalues $\pm |p|$. In a component of energy $\epsilon'$ and boundary phase $\lambda$ the ordered covariance before convolution solves
\[
(\partial_s+\epsilon')C(s)=0\quad(0<s<T),\qquad
C(0+)-\lambda^{-1}C(T-)=1,\qquad
C(s)=\frac{\ee^{-s\epsilon'}}{1-\lambda^{-1}\ee^{-T\epsilon'}} .
\]
For an independent check use particle annihilation $a$ at $+E$ and hole creation $b^*$ at $-E$. With the normalized twisted supertrace of \eqref{e:oddFock},
\[
\langle aa^*\rangle=\frac1{1-\lambda^{-1}q_E},\qquad
\langle b^*b\rangle=\frac{-\lambda q_E}{1-\lambda q_E}
=\frac1{1-\lambda^{-1}q_E^{-1}} .
\]
Multiplication by $\ee^{-sE},\ee^{sE}$, respectively, gives the two displayed covariances. The jump is the canonical anticommutator. Cyclically moving the first factor in a trace of an even word and anticommuting it back leaves the same denominator multiplying the word. The other terms are the signed pairings with its successive partners. Induction gives Wick's formula. Right multiplication of the inverse by $\gamma_2$, convolution, sampling and addition of the independent contact contraction $\kappa_{1/2}\id$ give $G_{1/2}$. This proves \eqref{e:oddFock} with every polynomial insertion, using the same scalar as for the empty word.

Here are estimates justifying passage from finitely many modes. For a spatially convolved odd leg $F$ and heat intervals $s_i\ge0$, $\sum s_i=S\ge P$, the canonical anticommutation relations and Schatten Hölder give
\begin{equation}\label{e:segCAR}
\begin{aligned}
\|F\|&\le C\left(P^{-1}\sum_{k\in\Z+1/2}
|w(2\pi k/P)|^2\right)^{1/2}\le C_1,\\
\big\|\ee^{-s_0 H_{\rm f}}F_1\ee^{-s_1 H_{\rm f}}\cdots
F_l\ee^{-s_l H_{\rm f}}\big\|_1
&\le C_1^l\prod_{s_i>0}\|\ee^{-s_i H_{\rm f}}\|_{S/s_i}
= C_1^l\Tr\ee^{-S H_{\rm f}}\le C_0 C_1^l .
\end{aligned}
\end{equation}
For fixed $P$ the first sum has vanishing tails, and the logarithm of the ordinary trace is at most $2n\sum_{k\in\Z+1/2}\ee^{-2\pi|k|S/P}$. At any length the operator norm is bounded by $C_1^l$. The ordered time simplices have total spline mass one. For a chosen subset of contact legs use the corresponding minor of $\kappa_{1/2}\id$ in unitary frames. Its absolute value is at most $\max(1,\sqrt{\kappa_{1/2}})^l$. Summing over the at most $2^l$ choices only changes the single-leg constant. These estimates apply before tracing and include transport across the ends whenever the support includes the whole time convolution.

\subsection{Adding manifold-valued variables}
Truncate $\widehat h_r$ to $|r|<P/8$, adding the omitted sum at zero, and denote the result by $h^{[P]}$. At time $jP$ set
\[
a_j=\sum_r h^{[P]}_{jP-r}\frac1P\sum_l z_{lr},\qquad
\sigma^2=u^2v_{\rm cut}/P .
\]
Independently at each $j$, insert the following probability $\rho_j(p\mid z)\dd\vol(p)$ in \eqref{e:density}. With smooth probability $\lambda(a_j)$, supported in the projection tube and one in a smaller tube, take $q'=\pi(a_j)$, and set $p=\exp_{q'}v$ with density of $v$ proportional to
$\ee^{-|v|^2/(2\sigma^2)}\chi(|v|^2/r_0^2)$. Here $4r_0<\operatorname{inj}(M)$. With probability $1-\lambda(a_j)$ use normalized volume. The integral over $p$ is exactly one for every $z$. Thus coefficients of the original variables are unchanged. If a derivative in $z$ is taken, the derivative of the inserted probability integrates to zero.

For $uA$ small, suppose $|z_i-p_j|\le uA$ throughout the stencil. With $\Pi_j$ the real tangent projection at $p_j$, set
\[
b_j=\Pi_j(a_j-p_j)/u,\qquad
f_j=(2\pi\sigma^2)^{d/2}\rho_j(p_j\mid z).
\]
The projection derivative is $\Pi_j$; the row sums of absolute values of $h^{[P]}$ are bounded. The squared distance and the Jacobian in exponential coordinates therefore give
\begin{equation}\label{e:cutlaw}
\begin{aligned}
\log_{p_j}q'&=u b_j+O(u^2A^2),\\
\log f_j&=-P|b_j|^2/(2v_{\rm cut})+
O(Pu A^3+u^2A^2+\ee^{-cP/u^2}).
\end{aligned}
\end{equation}
Indeed $|\dd\vol(\exp_{q'}v)/\dd v-1|\le C|v|^2$ and the omitted mass is at most $C\ee^{-c/\sigma^2}$.

\step{The affine comparison at a prescribed path}
Assign each site to the nearest cut $jP$, obtaining $C_j$. There are no ties since $P$ is odd. Choose minimizing segments between the $p_j$ and transport real and unitary frames, including those in the complementary bundles, along the segments. Use the inverse on a reversed edge. One can order an unordered pair of endpoints in a finite atlas and select a minimizing initial vector successively by the least coordinate on the compact set of minimizers. The ambiguity on the cut locus has product measure zero. All assertions of equivariance for the resulting integral operators hold almost everywhere. In transported coordinates write
\begin{equation}\label{e:cuts}
\begin{aligned}
d_j&=u^{-1}\log_{p_j}p_{j+1},& x_{j+1}^*-x_j^*&=d_j,\\
Z_i&=(\xi_i,\zeta_i)=u^{-1}(z_i-p_j),& Y_i&=x_j^*+\xi_i,\qquad i\in C_j .
\end{aligned}
\end{equation}
The two components of $Z_i$ here are tangential and normal. Thus $x^*$ and $Y$ have the same affine time transport. Only differences in $x^*$ occur and its origin is arbitrary.

\begin{lemma}\label{l:cutgauss}
Let $Hy$ denote $(h*y)(jP)$, computed on the affine lift. There is a positive matrix $A$, independent of the increments for fixed linear transport, such that
\begin{equation}\label{e:Qcut}
\begin{aligned}
Q(Z,d_\bullet)
&=E(Y)+\tfrac1{2\kappa_0}\|\zeta\|^2+
\tfrac P2\|V^{-1/2}(x^*-Hy)\|^2\\
&=\tfrac12\sum_j |d_j|^2+
\tfrac12\|A^{1/2}(Z-\mu(d_\bullet))\|^2,\qquad
A^{-1}\ge\kappa_0\id .
\end{aligned}
\end{equation}
On $C_j$, $\mu$ depends only on $d_{j-1},d_j$, and $\sup_{i\in C_j}|\mu_i|\le C(|d_{j-1}|+|d_j|)$.
\end{lemma}
\begin{proof}
Insert in the ordinary identity the conditional density of the linear cuts $x(jP)$ given $Y$, using \eqref{e:zeroV}. This is valid on the affine lift by diagonalizing $U$ in the complement of the fixed directions. On the fixed directions $\sum \widehat h_r=1$, $\sum r\widehat h_r=0$ preserve the affine part, and the mass limit in \eqref{e:zeroV} gives the constant-mode covariance. Integrating first over $Y$ gives the unnormalized cut density
\[
\prod_j (2\pi)^{-d/2}\ee^{-|d_j|^2/2}
\]
times a factor independent of $d_\bullet$ for fixed $U$. This follows by multiplying the Brownian transition densities of duration $P$. The centered bridges on the successive intervals are independent. Their means before centering are linear interpolations, so applying the spline and subtracting $x_j^*$ proves the assertion on $\mu$. The independent observation noise is still present after conditioning on the cuts. The Hessian in $Z$ is independent of the increments. Hence comparing the completed square at $d_\bullet$ with that at zero gives \eqref{e:Qcut}. All linear conditional densities have continuous Gaussian versions, so the identity holds for any cut values, even when the translation part of the affine transport is varied to realize arbitrary increments.
\end{proof}

\subsection{The exact change of density}
Fix a disjoint family in \eqref{e:density}, with union $I$ of omissions. Write $Q^c=\sum Q_j^c$ for the following finite sum. In $E(Y)$ take the short gradient squares from \eqref{e:UV}. On $\zeta$ take $K_m+D_m$, $K_m=U^*U$, in place of $\kappa_0^{-1}\id$. Use $P|b_j|^2/(2v_{\rm cut})$ for the cut square. Use the same assignments to sites as in \eqref{e:penalty}. Let
\[
D_j^I=\sum_{i\in C_j}
\left\{\frac\lambda2\|U_i(z/u)\|^2+h_i+\id_{\{i\notin I\}}q_i\right\}.
\]
Use the transported frames to express the actual odd matrix $K_{\rm act}$. Denote the free tangential matrix with complementary contact precision by $K_{\rm ref}$, and its short version by $K_{\rm sh}$. Split $\bar\Psi(K_{\rm sh}-K_{\rm act})\Psi=\sum B_j$ equally between the two endpoints of each term. Define
\begin{equation}\label{e:Lcut}
\begin{aligned}
L_j^I&=\id_{\{z_{C_j}\in\Omega_u^{C_j}\}} f_j
\prod_{i\in C_j\setminus I} g_i^0
\exp(Q_j^c-D_j^I+B_j),\\
\mathcal L^I&=\left(\prod_j L_j^I\right)
\exp\left(Q-Q^c+\bar\Psi(K_{\rm ref}-K_{\rm sh})\Psi+
\tfrac12\Tr\log(V/v_{\rm cut})\right).
\end{aligned}
\end{equation}
For the product of the reference density and $\mathcal L^I$, integrate $p_j$ against volume and use the steps
\begin{equation}\label{e:brownstep}
k_u(p,q')=(2\pi u^2)^{-d/2}
\exp\big(-\dist(p,q')^2/(2u^2)\big).
\end{equation}
Use independent constant-mode bridges, the oscillator traces of Section~\ref{s:free-norm} and the contact contractions. Insert the original activities in their given order. Multiply by $\ee^{r_{\rm b}+r_{\rm f}}$ inside the path integral. With Lebesgue measure $\dd z_i$ in \eqref{e:density}, the factor outside this integral is $c(P)^{m_0}$ where
\begin{equation}\label{e:cpath}
c(P)=c_{{\rm b},P}c_{{\rm f},P}
\left[(2\pi u^2)^{d_{\rm a}/2}\kappa_0^{(d_{\rm a}-d)/2}
\kappa_{1/2}^{-2(d_{\rm a}-n)}\right]^{P^2}.
\end{equation}

To check the identity, first extract $u^{d_{\rm a}}$ per site in \eqref{e:cuts}. The transformation of each odd pair has Jacobian one. Integration of the normal Gaussian and the complementary pairs gives exactly the remaining site constants in \eqref{e:cpath} after converting the tangent Lebesgue measure to that of Section~\ref{s:free-norm}. For the conditional cut factors the ratio of prefactors is
\[
\frac{(2\pi u^2 v_{\rm cut}/P)^{-dm_0/2}}
{u^{-dm_0}(2\pi/P)^{-dm_0/2}\det(V)^{-1/2}}
=\det(V/v_{\rm cut})^{1/2}.
\]
The $u^{-d}$ per cut on the reference side converts the linear transition of Lemma~\ref{l:cutgauss} to \eqref{e:brownstep}. Add the exponents in \eqref{e:Lcut} to $-Q-\bar\Psi K_{\rm ref}\Psi$. What remains, apart from the displayed determinant, is $-\sum D_j^I-\bar\Psi K_{\rm act}\Psi$. With the indicators this proves the identity for the original density before the factor $\xi_\Lambda$. It holds coefficient by coefficient, including at the zeros of the cutoffs.

For a spatial shift by $b$ sites at time closure each spatial wave acquires an extra phase $\exp(\pm\ii p b)$ according to the lift. The phase disappears at $p=0$. It leaves both means in \eqref{e:affD} and all bounds unchanged and is included in the oscillator trace. Hence $c(P)$ is common to all closures.

\step{Short differences and the other intervals}
Put $A_0=R^{1/4}$ and define the symmetric event
\begin{equation}\label{e:event}
E_j^{\rm bad}=
\left\{\max\left(\max_{i\in C_j}|Z_i|,|d_{j-1}|,|d_j|\right)> A_0\right\}.
\end{equation}
If $C_j\cap I=\varnothing$ and no event occurs within two slices, then in the coefficient norm with fixed odd weight
\begin{equation}\label{e:Lsmall}
\|L_j^\varnothing-1\|_w\le CP^k u A_0^3 .
\end{equation}
In fact, in any one root frame the scaled chord differs from the tangent increment by $O(uA_0^2)$, and rotation to the frame changes a coordinate of size $A_0$ by $O(u A_0^2)$. Also $n(z_i)/u=\zeta_i+O(u A_0^2)$ in that frame. The quadratic differences cost $O(P^2uA_0^3)$ by the absolute row sums in \eqref{e:UV}, and the odd matrix difference costs $O(P^2uA_0)$. Here $\mathcal V=0$, $g_i^0=1$, and $h_i$ cancels in $h_i+q_i$. Apply \eqref{e:cutlaw} and $\|\exp B-1\|_w\le \exp(\|B\|_w)-1$.

Write the last exponent of \eqref{e:Lcut} as a sum of terms $u_\gamma$ supported on intervals $J_\gamma$ in step units. Include the traversed part of the path. In these terms only we may clip the input $z_i$ radially to $\Omega_u$ before computing differences, since the product of the indicators is present. For every fixed $a>0$,
\begin{equation}\label{e:Jtail}
\sup_j\sum_{\gamma:\,j\in J_\gamma}
\ee^{a|J_\gamma|}\sup_Z\|\exp u_\gamma-1\|_w
\le C_a\ee^{-c m_{\rm cut}} .
\end{equation}
For a kernel tail of lattice length $l\ge c m_{\rm cut}$, the weights from the possible starts, the field differences and the exponential in \eqref{e:Jtail} are bounded in total by
\[
CP^k(1+l)^k(1+M_u/u)^2\ee^{Ca(1+l/P)}.
\]
Multiply by $C\ee^{-cl}$ and sum, using $m_{\rm cut}\asymp q^3$ and $\log M_u=(q-1)^2$. For $h-h^{[P]}$ use its zero sum, telescope $x_i^*-x_j^*$ along the intervening increments, and use $l\ge P/8$ for the uncompensated coefficients. For $V^{-1}$ and $\Tr\log(V/v_{\rm cut})$, expand in $(V-v_{\rm cut}\id)/v_{\rm cut}$. Each nonzero lifted step of length $l$ costs $C\ee^{-cP|l|}$. The series with the interval weights converge geometrically by \eqref{e:vinv}. These estimates first give \eqref{e:Jtail} for $u_\gamma$ and then for the stated exponential. All assignments can be paired with their reversals in the exponent. Neither $r_{\rm b}$ nor $r_{\rm f}$ is included in the interval sum.

\subsection{Slices with an omitted factor or a large fluctuation}
Write $D=\{j:C_j\cap I\ne\varnothing\}$, and $U^{+k}$ for a $k$-neighborhood in step units. Let ${\bf E}_d$ be conditional expectation in the ordinary Gaussian of \eqref{e:Qcut}. For $A\subset B\subset D^c$ (equality allowed), set
\begin{equation}\label{e:AB}
\begin{aligned}
U&=A\cup D,\quad S=U^{+6},\quad E(B)=\bigcap_{j\in B}E_j^{\rm bad},\\
V_A&=\prod_{j\in S}L_j^I\prod_{i\in U^{+10}\setminus U}
(1-\id_{E_i^{\rm bad}}),\\
l_j&=1+(L_j^\varnothing-1)
\prod_{|i-j|\le2}(1-\id_{E_i^{\rm bad}}).
\end{aligned}
\end{equation}
The following finite identity imposes no restriction on a distant unselected site.
\begin{equation}\label{e:ABexp}
\prod_j L_j^I=\sum_{A\subset B\subset D^c}(-1)^{|B|-|A|}
\id_{E(B)} V_A\prod_{j\notin S}l_j .
\end{equation}
Indeed summing first in $B$ for each fixed configuration gives
$\id_{E(A)}\prod_{j\notin A\cup D}(1-\id_{E_j^{\rm bad}})$.
The surviving $A$ contains all the events outside $D$, so the last two products in \eqref{e:ABexp} restore the original factors. The $l_j$ outside $S$ can now be expanded using \eqref{e:Lsmall}.

\begin{lemma}\label{l:AB}
Fix a positive omission weight $b$. Let $J_0$ consist of the steps incident to $(B\cup D)^{+13}$. With $r=1+\ee^{-5(q-1)^2}$ and sufficiently small $u$,
\begin{equation}\label{e:badpower}
\ee^{-\|d_{J_0}\|^2/2-bR^2 |I|/2}
\left({\bf E}_d\,\id_{E(B)}\|V_A\|_w^r\right)^{1/r}
\le\ee^{-R^{1/3}(|B|+|D|)} .
\end{equation}
The estimate also holds on the line with the stationary oscillator process.
\end{lemma}
\begin{proof}
\step{A marginal bound}
The retained diagonal squares in \eqref{e:UV} and the cut average give
\begin{equation}\label{e:qc}
\begin{aligned}
\|Z_{C_j}\|^2+|d_{j-1}|^2+|d_j|^2
&\le CP^k\sum_{|i-j|\le2}Q_i^c,\\
Q&\ge(1-\epsilon_u)Q^c,\qquad
\epsilon_u\le CP^k(\ee^{-cP}+\ee^{-c m_{\rm cut}}).
\end{aligned}
\end{equation}
For the first line compare any $Y_i$ in the slice with the weighted spatial and temporal average centered at $jP$. The average minus $x_j^*$ is $b_j$. Each difference from a site in the average uses at most $CP$ edges. Cauchy--Schwarz and the bounded absolute row sum of the averaging weights give
$\max_{i\in C_j}|\xi_i|^2\le CP\sum_{|a-j|\le1}Q_a^c$.
An edge across the next boundary contains $d_j$ plus the two terminal coordinates with opposite signs. Use the same estimate in the adjacent slice. Normal variables have diagonal squares. For the second line, the cut difference is bounded by $C P^k\ee^{-cP}(\|Z\|^2+\|d_\bullet\|^2)$ by \eqref{e:vinv} and the telescoping used for \eqref{e:Jtail}. The other two differences cost $C\ee^{-c m_{\rm cut}}(\|\nabla Y\|^2+\|\zeta\|^2)$ by \eqref{e:UV} on gradients and on the normal list. Summing the first line proves the bound.

Put $B_f=B\setminus U^{+12}$, $J=U^{+9}\cup B_f$. Set all increments outside $J_0$ to zero in the linear calculation only, retaining the linear transport and recomputing the affine shift. The covariance and the mean on $J$ are unchanged by Lemma~\ref{l:cutgauss}. In \eqref{e:qc} the sums over distance two from $B_f$ are disjoint from $S$ and have bounded multiplicity. For every completion of $Z_J$, we thus have
\[
Q^c\ge H_J:=\sum_{j\in S}Q_j^c+
cP^{-k}\sum_{j\in B_f}
\big(\|Z_{C_j}\|^2+|d_{j-1}|^2+|d_j|^2\big).
\]
The exponent of the marginal Gaussian is the minimum of the centered quadratic form over completions, by completing its remaining square. Its covariance is bounded below by $\kappa_0\id$. Thus its density satisfies
\begin{equation}\label{e:margJ}
\varphi_J\le C^{P^2 |J|}
\exp\{\tfrac12\|d_{J_0}\|^2-(1-\epsilon_u)H_J\}.
\end{equation}
On the line, approximate any fixed finite $J$ by longer circles, adding zero increments outside $J_0$. The bridges are unchanged. The other covariances converge by the geometric series with ratio at most $\ee^{-2\pi}$ per step, and their contact lower bound persists. This proves the same marginal inequality.

\step{Payment for the events}
Split each $f_j$ on $S$ into its two branches. On the Gaussian branch write $F_j=\dist(p_j,\pi(a_j))^2/u^2$, and on the volume branch put $F_j=0$. The two factors are bounded by $C\ee^{-cP F_j}$. Let $W_j$ be the window within $2P$ time rows of $jP$, and set $E(W_j)=\sum_{i\in W_j}s_i^2$ with $s_i$ from \eqref{e:penalty}. We claim
\begin{equation}\label{e:cutcost}
\left(\max_{|r_i-jP|\le P}|z_i-p_j|>uA'\right)
\quad\Longrightarrow\quad
PE(W_j)+F_j\ge c(A')^2,\qquad 1\le A'\le c_0/u .
\end{equation}
Join points of the window by paths of length at most $CP$ in it. Then
$|z_i-a_j|+\dist(a_j,M)\le Cu\sqrt{PE(W_j)}$.
If $a_j$ is outside the smaller tube, this already suffices. Inside it only the Gaussian branch occurs, so one adds at most $u\sqrt{F_j}$ for the last displacement. If $|d_j|>A_0$, at a point midway between the cuts one of the two distances from $z_i$ to the endpoints exceeds $cuA_0$. This uses $|p-p'|\ge c\dist(p,p')$ on a compact embedded manifold, by the local inverse near the diagonal and compactness away from it.

Thus each $j\in A$ can use \eqref{e:cutcost} at $j$ or one of its neighbors. All these windows lie in $S$. If any $s_i>R$ in such a window, then $h_i\ge cR^2$; otherwise $h_i\ge c s_i^2$ throughout it. In either case $D_j^I$ retains the corresponding site penalties, including on omitted sites. Bounded overlap gives on $E(B)$
\[
\sum_{j\in S}(D_j^I+cP F_j)
\ge c'P^{-k}A_0^2 |A| .
\]

\step{Integration}
We can discard event indicators outside $J$ after retaining all the tests at $A$ and $B_f$ and the no-event factors on $U^{+9}\setminus U$. In $U^{+9}$ the domain indicators or the latter factors give $|Z_i|\le CM_u/u$. Also $|d_j|\le\diam(M)/u$ everywhere. The surviving positive quadratic exponent from $\|V_A\|_w^r\varphi_J$ is at most
\[
(r-1+\epsilon_u)\sum_{j\in S}Q_j^c
\le CP^k\big(\ee^{-5(q-1)^2}+\ee^{-cP}+\ee^{-c m_{\rm cut}}\big)
(1+M_u/u)^2 |U|=o(1)|U|.
\]
On $B_f$, half the negative quadratic term in \eqref{e:margJ} gives $-cP^{-k}A_0^2|B_f|$ in the exponent. Integrating the other half costs at most $(CP^k)^{C P^2|B_f|}$. On $U^{+9}$ the volume costs at most $(CM_u/u)^{C P^2|U|}$. The bounded odd row sums and the branch choices cost at most $\exp(CP^2 |U|)$, by submultiplicativity and the triangle inequality in $L^r$. Taking logarithms of the left hand side of \eqref{e:badpower} gives the upper bound
\[
\begin{aligned}
&-\tfrac{r-1}{2r}\|d_{J_0}\|^2-\tfrac b2R^2|I|
+CP^{k'}(|U|+|B_f|)-cP^{-k}R^{1/2}(|A|+|B_f|)\\
&\hspace{35mm}\le -R^{1/3}(|B|+|D|).
\end{aligned}
\]
Here $|D|\le|I|$, $|B|\le |B_f|+25|U|$, and $P^l=o(R^{1/6})$ for every fixed $l$. The empty choice gives equality in \eqref{e:badpower}.
\end{proof}

\subsection{The two end spaces and their estimates}\label{s:seg}
Normalize the ordinary oscillator coordinates to variance one. Write $\nu_p$ for their product Gaussian measure and $\mathcal F_p$ for the odd Fock space at $p\in M$. In units of $P$ rows let $P_s$ be the stationary Ornstein--Uhlenbeck semigroup, with correlations $\rho_k=\ee^{-2\pi k s}$, $k\in\N_{>0}$, and put
\begin{equation}\label{e:segstep}
\begin{aligned}
\mathscr H&=\int_M^\oplus
\big(L^2(\nu_p)\otimes\mathcal F_p\big)\dd\vol(p),
& C_s&=P_s\otimes\ee^{-sPH_{\rm f}},\\
T_0(p,q')&=k_u(p,q')\,{\sf PT}_{p\gets q'} C_1,
& \Tr C_1&\le C.
\end{aligned}
\end{equation}
Here ${\sf PT}$ transports all oscillators. On a twisted closure it includes the prescribed transport on the last edge. The bound is the product of the two convergent oscillator products. Define the two Schur bounds for a kernel $D$ by
\begin{equation}\label{e:segnorm}
\begin{aligned}
d_u^D(p,q')&=(1+\dist(p,q')/u)^2\|D(p,q')\|_{\rm op},\\
\mathfrak s_u(D)&=\max\bigg\{
\operatorname*{ess\,sup}_{p}\int d_u^D(p,q')\,\dd q',
\operatorname*{ess\,sup}_{q'}\int d_u^D(p,q')\,\dd p\bigg\}.
\end{aligned}
\end{equation}
Write $\mathfrak s$ for the one without the distance factor, with both integrals still against volume. Thus $\|D\|\le\mathfrak s(D)\le\mathfrak s_u(D)$. In normal coordinates at either endpoint, with $z=\dist(p,q')/u$, the density relative to the standard Gaussian is $1+O(u^2 z^2)$ inside a fixed injectivity radius. The tail is $O(\ee^{-c/u^2})$, even with fixed powers of $z$. Hence
\begin{equation}\label{e:T0}
\mathfrak s(T_0)\le1+C u^2,\qquad
\mathfrak s(z^2 T_0)\le C,\qquad
\|T_0\|_2+\|z^2 T_0\|_2\le C u^{-d/2}.
\end{equation}
For the last bound integrate $k_u^2(1+z^4)\Tr C_1^2$.

\step{Two end vectors}
On a path of $m$ steps fix the ordinary observations first. The ordered estimate \eqref{e:segCAR} bounds the odd operator between end fibers by the coefficient norm with a fixed single-leg weight. Take suprema only of the bounded activities and the chosen small terms in \eqref{e:Lsmall}, \eqref{e:Jtail}. What remains between the pointwise fiber norms $f,g$ of the end vectors is
\[
{\bf E}_d\big[f(X_0)\,H\,g(X_m)\big],\qquad
H=\id_{E(B)}\|V_A\|_w ,
\]
where $X$ is the stationary process for the nonconstant spatial modes. If $H=1$, Cauchy--Schwarz suffices. Otherwise reserve $h_*=\lceil10q^2\rceil$ steps on both sides of the sites read by $H$. After removing one empty step at either end there is still time $s=h_*-1$ before the first reading and after the last. For $r'=r/(r-1)$ we have
\begin{equation}\label{e:segLr}
r'\ee^{-4\pi s}\le1/8,\qquad
\|P_s f\|_{2r'}\le\|f\|_2 .
\end{equation}
Indeed $r'=1+\ee^{5(q-1)^2}$, $s\ge10q^2-1$. On cylinder functions factor $P_s=T(2\pi s)U$ into the common Mehler operator of \cite[\S2, (2.1) and (iv)]{LP} and the Gaussian transition of correlations $\ee^{-2\pi(k-1)s}$. The latter preserves Gaussian measure. Thus by Gaussian hypercontractivity and Jensen's inequality,
\[
2r'\le1+\ee^{4\pi s},\qquad
\|P_s f\|_{2r'}\le\|Uf\|_2\le\|f\|_2 .
\]
Pass by density. By reversibility and the Markov property, and then Hölder with exponents $2r',r,2r'$,
\begin{equation}\label{e:seghold}
\begin{aligned}
{\bf E}_d\big[f(X_0)H g(X_m)\big]
&={\bf E}_d\big[(P_s f)(X_s) H(P_sg)(X_{m-s})\big]\\
&\le\|f\|_2\|g\|_2({\bf E}_d H^r)^{1/r}.
\end{aligned}
\end{equation}
The bridges and noise are independent of $X$. We keep the joint law of $X_s,X_{m-s}$ in both lines.

\step{A distance moment on the same path}
For each fixed selection of factors, let $D^{(m)}$ denote its kernel after the integrations. Write $K_\alpha$ for the selected inputs including any marked inputs, and $\epsilon_\gamma$ for the bounds in \eqref{e:Lsmall} and \eqref{e:Jtail} of the selected differences. Then, when a complete empty step has been included at both ends,
\begin{equation}\label{e:fixedselection}
\begin{aligned}
\mathfrak s_u(D^{(m)})+u^d\|D^{(m)}\|_1
&\le C(1+m)^2(1+Cu^2)^m\ee^{-R^{1/3}(|B|+|D|)/2}\\
&\qquad{}\cdot\prod_\alpha\ee^{bR^2 |I_\alpha|/2}
\|K_\alpha\|_w \prod_\gamma\epsilon_\gamma .
\end{aligned}
\end{equation}
In the bound by a positive integrand use
\[
(1+\dist(p_0,p_m)/u)^2\le (1+\textstyle\sum_{j<m}|d_j|)^2
\le (m+1)(1+\textstyle\sum_{j<m}|d_j|^2).
\]
On $J_0$, \eqref{e:badpower} uses the Gaussian in $k_u$. The remaining row and column integrals are at most $Cu^{-d}$ per step, with an additional $\diam(M)^2/u^2$ if this step carries $|d_j|^2$. Since $|J_0|\le C(|B|+|D|)$ and $q=o(R^{1/3})$, these costs are absorbed by half the exponential in \eqref{e:badpower}. On the other steps use \eqref{e:T0} with the scalar bound for $k_u$. The estimates in the two directions give the asserted Schur bound. For the trace norm split off the first and last complete empty step. Use $\|T_0 D' T_0\|_1\le\|T_0\|_2^2\|D'\|$ and \eqref{e:seghold} in the middle. We never deduce a trace norm bound by comparing absolute values of two kernels.

On a closed path with every possible cut occupied we need a scalar bound only. The twisted trace of the ordinary nonzero modes has bounded mass by the oscillator product. Its normalized law is the Gaussian of Lemma~\ref{l:cutgauss} on the circle. Thus \eqref{e:badpower} applies directly with Hölder, and \eqref{e:segCAR} applies with the full length. Replace one scalar step by its supremum $\le Cu^{-d}$ after any Gaussian removal, integrating all others as above. This gives the right hand side of \eqref{e:fixedselection} times $Cu^{-d}$.

\subsection{Connected intervals}
First take the actual activity $K_P$ of the spatial cylinder, before closing time. In \eqref{e:acts} choose fixed slightly reduced weights $a,b>0$. By \eqref{e:period-solution} the activity on a closed cylinder differs from the short time lift of $K_P$ by $O_*(\ee^{-cm_0P/Q})$. We shall use this estimate at closure. The difference from an infinite plane short lift to the spatial cylinder is only $O_*(\ee^{-cP/Q})$.

Expand \eqref{e:ABexp} and \eqref{e:Jtail} and assign the following intervals, rounded out in steps. An input uses the span of all its readings enlarged by $25$ steps on either side, and by $h_*$ more if it has an omission. Each $j\in B$ uses $25+h_*$ steps on each side and records whether $j\in A$. Each selected $l_j-1$ uses six on each side. Each tail uses its traversed interval enlarged by six. A specified insertion includes its anchor and its actual offsets. These extensions include the splines, the bridges, the path transports and at least one empty step at each outer end. In particular an insertion never crosses a boundary by its time convolution.

Join two intervals when they share a step. Intersections of actual supports imply this relation. The factors on $S$, the forbidden choices of $l_j-1$ and the sign in \eqref{e:ABexp} are determined within each connected component. Indeed the $10$-neighborhoods determining a common factor have centers at distance at most $20$, and any event from an omitted slice is assigned to an input containing that omission. Disjoint components share at most an endpoint. The independent bridges, contact contractions, Markov transition and ordered odd products compose there, with the later operator on the left.

Let $E_j$ be the sum for a single nonempty component filling $[0,j]$. An unused step carries $T_0$. A single insertion $U$ at anchor zero has coefficient $\mathcal D_{pr}$ for a component filling $[-r,p]$, $p,r\ge1$. Use $\|U\|_\#$ for the sum in \eqref{e:acts} at that anchor with the anchor included in each covered set. Coefficients of the insertion are used once, with all their actual exclusions.

\begin{proposition}\label{p:interval}
For every fixed $\omega>0$, at sufficiently small $u$,
\begin{equation}\label{e:intsum}
\begin{aligned}
[E]_\omega
&:=\sum_{j\ge1}\ee^{\omega j}\big(\mathfrak s_u(E_j)+u^d\|E_j\|_1\big)
\le CR^k u,\\
[\mathcal D]_\omega
&:=\sum_{p,r\ge1}\ee^{\omega(p+r)}\mathfrak s_u(\mathcal D_{pr})
\le CR^k\|U\|_\# .
\end{aligned}
\end{equation}
With $\delta$ denoting a difference and a common indexing by supports, the bounds for two backgrounds of norm $O_*(u)$ are
\begin{equation}\label{e:intdiff}
[\delta E]_\omega\le CR^k\|\delta K_P\|_{a,b},\qquad
[\delta\mathcal D]_\omega\le CR^k\big(\|\delta U\|_\#
+\|U\|_\#\|\delta K_P\|_{a,b}\big).
\end{equation}
\end{proposition}
\begin{proof}
For an input $\alpha$ of covering number $N$, its interval satisfies
\[
|J_\alpha|\le C\big(1+QN/P+h_*\id_{\{I_\alpha\ne\varnothing\}}\big).
\]
If $J_\alpha$ contains a prescribed step, one of the sites lies among at most $CP(P+QN+Ph_*)$ choices. Take $\omega'>\omega+8$, $C\omega' Q/P<a/2$, and $C\omega'h_*<bR^2/4$. For any array $Y$ of such coefficients we get
\begin{equation}\label{e:stepinput}
\begin{aligned}
&\sup_i\sum_{\alpha:\,J_\alpha\ni i}
\ee^{\omega'|J_\alpha|+bR^2|I_\alpha|/2}\|Y_\alpha\|_w\\
&\qquad\le C_{\omega'}\sum_{N\ge1}P(P+QN+Ph_*)
\ee^{-aN/2}\|Y\|_{a,b}
\le CR^k\|Y\|_{a,b}.
\end{aligned}
\end{equation}
An omission retains the additional factor $\ee^{-bR^2/4}$. At an anchor omit the site count. Of the remaining labels, $j\in B$ has two colors and costs $\ee^{-R^{1/3}/2}$ before enlargement, by \eqref{e:fixedselection}. Thus their weighted per-step sum is at most $C(1+h_*)\exp(2\omega'(25+h_*)-R^{1/3}/2)$. For ordinary differences and the tails use \eqref{e:Lsmall} and \eqref{e:Jtail}. In total the weighted sum for unmarked labels is $\rho=O_*(u)$.

For clarity, attach a tree to a label $\alpha$ by allowing as children all labels intersecting $J_\alpha$. For their nonnegative costs $w_\beta$ in \eqref{e:fixedselection}, absorb $\ee^{(\omega+3)|J_\beta|}$ in $\widetilde w_\beta$. If $F_n(\alpha)$ bounds the sum below the root through depth $n$, take $F_0=1$. An unordered collection of distinct children has sum at most the exponential series. Consequently
\[
F_{n+1}(\alpha)\le
\exp\left(\sum_{|J_\beta\cap J_\alpha|\ge1}
\widetilde w_\beta F_n(\beta)\right)
\le\exp(\rho |J_\alpha|)\le \ee^{|J_\alpha|}.
\]
The displayed condition means an intersection of positive step length. The induction used $\omega+4<\omega'$. Every connected selection has a spanning tree, and its length is bounded by the sum of interval lengths. The spare three units absorb $C(1+m)^2(1+Cu^2)^m$, up to a constant. For an unmarked component take a root through the first step and sum its weight. For a marked one take the actual marked label as root. Its span and the assembled intervals determine both $p,r$, including their offsets. This proves \eqref{e:intsum}.

For a difference of backgrounds use the union of their label sets, inserting zero coefficients as necessary. Hold the insertion $U$ fixed and integrate along the segment of backgrounds. The event tests, exclusions and interval lengths attached to each configuration are unchanged. To sum the terms with one differentiated label use the same tree bound after adding a new color of weight $\eta\|\delta K_\alpha\|_w$, where $\eta^{-1}=C'R^k\|\delta K_P\|_{a,b}$ with $C'$ sufficiently large. By \eqref{e:stepinput} the enlarged per-step sum is still less than one. The terms linear in the new color are bounded by the positive sum divided by $\eta$. At the new background change $U$ to $U'$ by linearity. In particular the factor on the background difference in \eqref{e:intdiff} is $\|U\|_\#$. If the backgrounds coincide only the linear term is needed.
\end{proof}

In particular, for a Lipschitz multiplier $f$,
\begin{equation}\label{e:segcomm}
\begin{aligned}
[\mathcal D_{pr},f](x,y)&=(f(y)-f(x))\mathcal D_{pr}(x,y),\\
\sum_{p,r}\ee^{\omega(p+r)}
\|[\mathcal D_{pr},f]\|&\le u\,\operatorname{Lip}(f)[\mathcal D]_\omega .
\end{aligned}
\end{equation}
This also holds for differences. In moving a bundle coefficient along the path, replace the scalar difference by a sum of covariant differences along successive edges in the proof of \eqref{e:fixedselection}.

\step{Reversal}
The linear time reflection $\vartheta$ acts on the odd entries via the antilinear order reversal
\[
\Psi_i^\dagger=\bar\Psi_{\vartheta i}\gamma_2,\qquad
\bar\Psi_i^\dagger=\gamma_2\Psi_{\vartheta i}.
\]
For the nonlocal quadratic terms \eqref{e:sym} gives $\gamma_2G_{1/2}(p)^*\gamma_2=G_{1/2}(\vartheta p)$. Hence $K_{1/2}(-\vartheta x)=\gamma_2 K_{1/2}(x)^*\gamma_2$ for the convolution entries. The cutoff and the Hermitian projections preserve this identity. This explains the half assignment in \eqref{e:Lcut}. The contact contractions satisfy
\[
\left\langle(\eta_a\bar\eta_b)^\dagger\right\rangle
=\sum_{c,d}(\gamma_2)_{bc}(\gamma_2)_{da}\kappa_{1/2}\delta_{cd}
=\kappa_{1/2}\delta_{ba}.
\]
In reversing a Wick pairing, crossings of chords and the numbers of enclosed continuous legs are preserved. For the continuous legs the sorting permutation is conjugated by reversal. Their Hilbert adjoint is the stated one by the multiplication by $\gamma_2$ in Section~\ref{s:free-norm}. The real even splines, the two branches of the cut law, the symmetric events, the bridges and the stationary processes all reverse with inverse transports. The equivariant coefficients of \eqref{e:physicalroot} are paired under this operation. Thus, with later times on the left,
\begin{equation}\label{e:segstar}
T_0^*=T_0,\qquad E_j^*=E_j,\qquad
\mathcal D_{pr}(U)^*=\mathcal D_{rp}(U^\dagger).
\end{equation}
One first proves these identities on cylinder functions with finitely many odd particles and then applies \eqref{e:intsum}. In the last identity the anchor is reflected together with all its offsets.

\subsection{Cancellation before joining the ends}
We prove a second-order estimate for the full kernels, retaining the actual operators on the two lowest oscillator levels.

\begin{proposition}\label{p:intsecond}
At the physical solution, for every fixed $\omega$, one has
\begin{equation}\label{e:intsecond}
[E]_\omega\le CR^k u^2 .
\end{equation}
\end{proposition}
\begin{proof}
First compare the actual $x$ with $x_{\rm lin}$ in the proof of Lemma~\ref{l:scalardiff}. The straight line difference $O_*(u^2)$ in the input norm, the differentiated activity estimate in the proof of Proposition~\ref{p:expansion}, and \eqref{e:period-solution} give
\begin{equation}\label{e:firstneg}
\begin{aligned}
\|K_P-u\mathscr P_P\widehat K_1\|_{a,b}
&\le CR^k\big(\|x-x_{\rm lin}\|+u^2+\ee^{-cP/Q}\big)
=O_*(u^2),\\
\mathfrak n\widehat K_1^{\rm pol}&=-\widehat K_1^{\rm pol}.
\end{aligned}
\end{equation}
Here $\widehat K_1$ is the first coefficient in \eqref{e:recur-shape} with the original protection, and $\mathscr P_P$ is the short spatial lift. In the first line we used \eqref{e:subre} with $N=1,r=1$ and applied the bounded inverse to the residual of the first row, including its companion row. The second line is the normal parity calculation following \eqref{e:scalarrem}, made on its polynomial part. Apply \eqref{e:intdiff} to the first line. It suffices to bound the components of the first-order background.

By \eqref{e:fixedselection} and \eqref{e:stepinput} the sum with an omission, an event label or a kernel tail is $O(u^N)$ for every fixed $N$. For every other label multiply the cost by $u^{-1}R^{-k_0}$. By \eqref{e:Lsmall} and \eqref{e:stepinput} the tree argument is unchanged for $k_0$ sufficiently large. Returning to the original costs, the sum with at least two labels is thus bounded by $C(uR^{k_0})^2$. Among single inputs the discarded part $Q N_Q(S)>P$ costs $O_*(\ee^{-cP/Q})$ by retaining $a/4$ in \eqref{e:stepinput}. The remaining single terms have bounded span in steps.

For a single activity we must justify imposing the small-field conditions even if none was imposed at a neighboring slice. If a read increment is larger than $c_1 A_0$, use \eqref{e:brownstep} with half its exponent. Otherwise choose $c_1$ small enough that the mean of every read coordinate has size at most $A_0/2$. The conditional variance is at most $CP^k$, by the bridge formula and the smoothed oscillator sum $\sum_{l\ge1}|w(2\pi l/P)|^2/l$. Thus
\[
{\bf P}_d\left(\max_{i\ {\rm read}} |Z_i|>A_0\right)
\le CP^k\exp(-cA_0^2/P^k).
\]
This tail is smaller than every power of $u$, also after applying Cauchy--Schwarz with any fixed polynomial moment. The increments themselves have such moments by the Gaussian bound. Use \eqref{e:segLr} with $r=2$ and two steps, retaining the outer empty steps for the trace estimate. We can now expand on the good set and integrate each retained polynomial on the whole Gaussian space with the same error.

Condition on the path and all tangential observations. Reverse $\zeta,\Psi_\perp,\bar\Psi_\perp$ simultaneously. We check the sign on each linear geometric correction to $l_j-1$. In ambient coordinates with base point $p$, a local graph for $M$ is $v+\mathrm{II}(v,v)/2+O(|v|^3)$. The tangential component of its normal projection condition for $p+u(\xi+\zeta)$ reads
\[
0=\ip{u\xi-v}{a}+u\ip{\zeta}{\mathrm{II}(v,a)}+O_*(u^3)|a|
\qquad(a\in T_pM).
\]
Writing $\ip{S_\zeta v}{a}=\ip{\zeta}{\mathrm{II}(v,a)}$, solve for $v$ and use the vanishing of the second-order tangential term in geodesic coordinates to get
\begin{equation}\label{e:projsign}
\begin{aligned}
u^{-1}\log_p\pi(p+u(\xi+\zeta))
&=\xi+uS_\zeta\xi+O_*(u^2),\\
u^{-1}n(p+u(\xi+\zeta))
&=\zeta-u\big(S_\zeta\xi+\tfrac12\mathrm{II}(\xi,\xi)\big)
+O_*(u^2).
\end{aligned}
\end{equation}
For the first line at a cut, use the two components of $(a_j-p_j)/u$, taking the average before projecting. The cut square acquires $2u\ip{\xi}{S_\zeta\xi}$, with the corresponding prefactor. Its Jacobian has no first-order term. In the normal squares the scalar product pairs a leading normal vector with a correction even in the normal variables or pairs orthogonal components. Both calculations give the required odd parity whenever the pairing is nonzero.

Along each short edge the correction to the scaled chord is $u\,\mathrm{II}(d_j,d_j)/2$. The first variations of parallel tangent and normal frames exchange the two spaces, by the Gauss and Weingarten equations. Hence every surviving first variation of a gradient square changes sign. In the odd quadratic form the change of the projection is off diagonal by $P\dot P P=(1-P)\dot P(1-P)=0$, and the frame transport has the same property relative to the induced connections. There is exactly one complementary leg in each first-order term. The only remaining single input has the sign in \eqref{e:firstneg}. In these expansions a change of the center of a first-order coefficient costs one further factor $O_*(u)$ by the bounded span and the coefficient estimates in \eqref{e:subre}.

The normal white noise is symmetric. Each contraction of complementary odd variables removes two such legs. End vectors use neither kind of variable. The conditional integral of each first-order polynomial is therefore zero for every pair of end vectors. The Taylor remainders contribute $O_*(u^2)$ by the same polynomial moment estimate. This proves \eqref{e:intsecond}. Products of two first-order terms have already been included in the absolute second-order bound.
\end{proof}

\subsection{The empty step and the connection Laplacian}
Decompose $C_1$ into the finite-rank oscillator bundles $\mathcal E_\lambda$, with $C_1=\ee^{-\lambda}$ on the corresponding fiber. Write
\begin{equation}\label{e:oscK}
H_\lambda=\nabla_\lambda^*\nabla_\lambda/2,\qquad
K_{\rm osc}=\bigoplus_\lambda\ee^{-\lambda-u^2H_\lambda}.
\end{equation}

\begin{lemma}\label{l:oscheat}
$\|T_0-K_{\rm osc}\|\le C u^3$.
\end{lemma}
\begin{proof}
Apply \eqref{e:jointkernel} in $L^2$ at $t=u^2$. A nonzero oscillator costs at least $\pi$, and vacuum transport is trivial. For at most $\lambda/\pi$ tensor factors the product rule through order three gives $A\le C(1+\lambda)^3$. Restricting to symmetric or exterior powers and taking orthogonal sums preserves this bound. By \eqref{e:segstep} and \eqref{e:brownstep}, the part outside the cutoff has norm at most $C\ee^{-c/u^2}$. Hence
\[
\|T_0-K_{\rm osc}\|
\le C\ee^{-c/u^2}
+C u^3\sup_\lambda\ee^{-\lambda}(1+\lambda)^3
\le C'u^3 .\qedhere
\]
\end{proof}

\section{The physical spectrum from the open cylinder}\label{s:poles}
Use the ordinary NS circle at $x=P$. In the notation of Theorem~\ref{t:heat} put
\[
\mathcal G_P=\Gamma\times\Z/(2P),\qquad
g=(h^{-1},b),\qquad W_{\rm g}(g)=U(h^{-1})S_P(b/P).
\]
The shift by $P$ gives parity. Explicitly the sample condition on the last row is $\rho h S(-b)$, with $S(-b)$ the shift of the arguments. If $D_{\rm path}$ transports the frame along the chosen path, the condition in that frame and the action in the trace are
\[
U_{\rm f}=D_{\rm path}^{-1}\rho h S(-b),\qquad
U_{\rm f}^{-1}=\rho S(b)h^{-1}D_{\rm path}.
\]
For the ordinary trace $\rho=-1$ cancels the supertrace sign of \eqref{e:oddFock}. On $\mathscr H$ of \eqref{e:segstep} use the action $W_{\rm p}$ on base points and oscillator variables, with vacuum phase one. Every cut average is over a full row. The kernels $T_0,E_j$ commute with this group, since shifting the readings commutes with the reference integration and the assignments. The exponent $m$ below counts time steps of $P$ rows.

\subsection{Counting the cycles}
Let $Z_m(g)$ be the closed integral of the original density with this transport, divided by $c(P)^m$ of \eqref{e:cpath}, before multiplication by $\xi_\Lambda$. There is a real number $\kappa_P$, independent of $g,m$, with
\begin{equation}\label{e:kappacycle}
\begin{aligned}
A_{\rm g}&=\exp(-\kappa_P-H_{\rm abs}),&
\Tr W_{\rm g}(g) A_{\rm g}^m &=\ee^{\epsilon_m(g)}Z_m(g),\\
\log \xi_\Lambda+m\log c(P)&=m\kappa_P+\epsilon_m(g),&
|\epsilon_m(g)|&\le C_u mP^2\ee^{-cmP/Q}.
\end{aligned}
\end{equation}
Indeed, in \eqref{e:xi} at level $j$ take the discrepancy per site on the cylinder of width $L^jP$ with infinite time. Call it $a_j$. A closed path of temporal winding zero may wind in space. Its weight is included in $a_j$, independently of $g$. From \eqref{e:areaconst}, and its time estimate applied to the remaining paths,
\[
\begin{aligned}
|a_j|&\le Cq^k\ee^{-cL^jP/Q},\\
|\delta_{L^j\Lambda}-mP^2 L^{2j}a_j|
&\le Cq^k mP^2 L^{2j}\ee^{-cL^jmP/Q},\\
\kappa_P&=\log c(P)-P^2 f_u+P^2\sum_{j\ge0}L^{2j}a_j .
\end{aligned}
\]
Sum and use \eqref{e:closeempty} and \eqref{e:therm}. We took logarithms only of the positive normalization factors.

Fix $\mathfrak r>2$ and $H>2\log(2\mathfrak r)+8$ before choosing the interval weights. For all the comparisons through energy $H_{\rm ph}$ one can take, with $0<\eta<\delta/4$ as in Lemma~\ref{l:one-period},
\[
\begin{aligned}
b&=\ee^{-H_{\rm ph}-6},&\mathfrak r&=4/b,& H&=2\log(2\mathfrak r)+9,\\
A&=(H+7)/\eta,&
\omega&>A+A_{\rm dur}+4H+20,& \omega'&>\omega+8 .
\end{aligned}
\]
In particular $2/b<\mathfrak r$. For this fixed $\omega'$, $\omega' Q/P\to0$ and $\omega' h_*/R^2\to0$ by \eqref{e:physicalscales}. Thus \eqref{e:stepinput} leaves room both for the increase by $A$ below and for the weight $A_{\rm dur}$ on marked intervals. The number of letters does not enter this choice. Put
\begin{equation}\label{e:cycledef}
\begin{aligned}
T(z)&=zT_0+\sum_{l\ge1}z^lE_l,\qquad T_1=T_0+E_1,\\
C_m(g)&=\sum_{j=1}^m \frac mj
\Tr\!\left(W_{\rm p}(g)[z^m]T(z)^j\right),\qquad m\ge2 .
\end{aligned}
\end{equation}
In the term $j=1$ take the coefficient before taking the trace. We claim
\begin{equation}\label{e:shortcycle}
|Z_m(g)-C_m(g)|\le C_{u,H}\ee^{-Hm}.
\end{equation}
To see this, fix $0<\eta<\delta/4$ for the lift in Lemma~\ref{l:one-period}. Pair first the configurations with total length of the selected intervals $<\eta m$. There is an unused step. Cut there and take the temporal transport to the cut. The intervals lift uniquely relative to the cut and the two sides have identical readings. The sign of a temporal antiperiodic odd variable in crossing the cut cancels the cyclic sign, as in \eqref{e:oddFock}. Each unmarked component is even. For a cyclic decomposition with $j$ pieces, counting empty steps separately, distinguish a boundary. There are $j$ choices. An ordered list with a chosen starting row has $m$ possible starts. Dividing by $j$ gives $m/j$, also for a decomposition with a stabilizer.

The difference from the actual time period in \eqref{e:period-solution} is a label of total weight at most $C_u mP^2\ee^{-c mP/Q}$ before enlargement, by summing over possible starts. We may give it the whole circle, since $P/Q\to\infty$. Likewise $|\exp(r_{\rm b}+r_{\rm f})-1|\le C mP^2\ee^{-cmP}$. These factors and the unpaired long configurations can be bounded on each side separately. Use $A\eta>H+6$ and increase the step weights in \eqref{e:stepinput} by $A$. After this increase the per-step sum $\rho_u$ of ordinary labels still tends to zero. Ignoring exclusions in the positive majorant, the sum for the circle is bounded by
\[
C u^{-d}(1+m)^2(1+Cu^2)^m
\sum_{l\ge0}\frac{(m\rho_u)^l}{l!}
\le C_u\ee^{3m}.
\]
This uses the closed estimate after \eqref{e:fixedselection}. On the operator side use the tree bound with the increased weights even if there are many overlaps within a component. A tiling with an occupied component uses its trace norm once, the other operator norms and at most $m$ choices of a boundary. For example, the sum of ordered tilings, before the factor $m$, is bounded by $C_u 3^m$ by evaluating the scalar majorant for the list at $z=1/3$. At that point the sum of the step costs is at most
\[
\tfrac13(1+Cu^2)+O_*(u)<\tfrac12 .
\]
Here the cost of a component can include $u^d$ times its trace norm throughout, by \eqref{e:fixedselection}. For all empty steps use two Hilbert--Schmidt factors. Restoring the weights gains $\ee^{-A\eta m}$ whenever the sum of the original interval lengths reaches $\eta m$. This proves \eqref{e:shortcycle} and also $|C_m(g)|\le C_u m3^m$. It follows from \eqref{e:kappacycle} that
\begin{equation}\label{e:cycleanalytic}
D(z;g)=\sum_{m\ge2}\frac{z^m}m
\left(\Tr W_{\rm g}(g) A_{\rm g}^m-C_m(g)\right)
\quad\text{is holomorphic on}\quad |z|<2\mathfrak r .
\end{equation}
Indeed for small $u$ the exponent $cP/Q$ in \eqref{e:kappacycle} exceeds $H+\log 3+2$. Finitely many short times contribute a polynomial.

\subsection{Poles and their multiplicities}
Average \eqref{e:cycleanalytic} against $\overline{\chi(g)}$ with normalized counting measure for each irreducible character of $\mathcal G_P$. For an equivariant trace-class operator $Y=\bigoplus_\psi 1_\psi\otimes Y_\psi$, character orthogonality gives
\[
|\mathcal G_P|^{-1}\sum_g\overline{\chi(g)}\,\Tr W(g)Y
=\sum_\psi\delta_{\chi\psi}\Tr Y_\psi=\Tr Y_\chi .
\]
Work first on the corresponding multiplicity spaces and omit $\chi$ on the operators. Denote the averaged function by $D$. Define
\[
\begin{aligned}
D_{\rm p}(z)&=\det{}_2(1-T(z)),\qquad
D_{\rm g}(z)=\det{}_2(1-zA_{\rm g}),\\
M(z)&=\Tr(T(z)-zT_1),\qquad
\det{}_2(1-Y)=\det\big((1-Y)\ee^Y\big).
\end{aligned}
\]
By \eqref{e:T0} and \eqref{e:intsecond}, $T$ is Hilbert--Schmidt analytic and $T-zT_1$ is trace-class analytic on the disk. The regularized determinant is analytic there by the trace-class determinant theorem \cite{Simon}. Indeed
\[
(1-Y)\ee^Y-1=-\sum_{j\ge2}\frac{j-1}{j!}Y^j,\qquad
\|Y^j\|_1\le\|Y\|^{j-2}\|Y\|_2^2 .
\]
At small $z$ the convergent logarithmic series gives, with $C_m$ the corresponding character average,
\[
\begin{aligned}
-\log D_{\rm p}+M
&=\sum_{j\ge2}\frac1j\Tr T(z)^j+M
=\sum_{m\ge2}\frac{z^m}m C_m,\\
-\log D_{\rm g}&=\sum_{m\ge2}\frac{z^m}m\Tr A_{\rm g}^m.
\end{aligned}
\]
Exponentiating and applying the identity theorem yields
\begin{equation}\label{e:dettwo}
D_{\rm g}=D_{\rm p}\ee^{-M-D}\qquad(|z|<2\mathfrak r).
\end{equation}
In particular the only possible singularities of $(1-T(z))^{-1}$ are positive real points $x=v^{-1}$, $v\in\Spec A_{\rm g}\setminus\{0\}$, and all such points in the disk occur.

\begin{proposition}\label{p:openpole}
In the full spaces, for each such $x$ let $\iota_x$ be the inclusion of $\ker(1-T(x))$ in $\mathscr H$. Then
\begin{equation}\label{e:openpole}
\begin{aligned}
\ker(1-T(x))&\simeq\ker(A_{\rm g}-x^{-1})
&&\text{as $\mathcal G_P$-modules},\\
W_x&=x\iota_x^*T'(x)\iota_x=1+O_*(u^2),\qquad
B_x=\iota_xW_x^{-1/2},\\
(1-T(z))^{-1}&=\frac{B_x B_x^*}{1-z/x}
+\text{a holomorphic term near $x$}.
\end{aligned}
\end{equation}
For every root-free circle $|z|=r$ with $\mathfrak r<r<2\mathfrak r$ and $m\ge2$,
\begin{equation}\label{e:coeffpole}
\left\|[z^m](1-T(z))^{-1}-\sum_{x<r}x^{-m} B_x B_x^*\right\|_1
\le C_{u,r} r^{-m}.
\end{equation}
\end{proposition}
\begin{proof}
At $x$, $T(x)$ is compact self-adjoint by \eqref{e:segstar}. Its compression to the indicated kernel is one. Therefore
\[
W_x-1=\sum_{l\ge2}(l-1)x^l\iota_x^*E_l\iota_x,\qquad
\|W_x-1\|\le\sum_{l\ge2}(l-1)(2\mathfrak r)^l\|E_l\|
\le CR^k u^2<1/2 .
\]
Let $P(z)$ be the local Riesz projection of $T(z)$ around $1$. The following change of basis carries $P(x)$ to $P(z)$,
\[
\begin{aligned}
U(z)&=P(z)P(x)+(1-P(z))(1-P(x)),\quad U(x)=1,\\
U(z)^{-1}(1-T(z))U(z)&=D_x(z)\oplus D_x^\perp(z),\\
D_x'(x)&=\iota_x^*\big(-T'(x)+[1-T(x),U'(x)]\big)\iota_x=-W_x/x.
\end{aligned}
\]
Here $D_x^\perp(x)$ is invertible and $D_x(x)=0$. Hence
\[
D_x(z)=(1-z/x)(W_x+O(z-x)),\qquad
\lim_{z\to x}(1-z/x)(1-T(z))^{-1}=\iota_x W_x^{-1}\iota_x^* .
\]
This gives the simple pole in \eqref{e:openpole}. On each multiplicity space with kernel dimension $d_x$, $\det D_x(z)$ has leading term $(1-z/x)^{d_x}\det W_x$. The regularizing exponential and the complementary determinant are nonzero. By \eqref{e:dettwo}, $d_x$ equals the multiplicity of $x^{-1}$ for $A_{\rm g}$, proving the first assertion.

Finally, away from the poles,
\[
(1-T)^{-1}-1-zT_1=(T-zT_1)+T^2(1-T)^{-1}.
\]
The right hand side is trace-class meromorphic. Subtract the finitely many principal terms inside the circle and apply Cauchy's coefficient estimate in trace norm. This proves \eqref{e:coeffpole}.
\end{proof}

\subsection{A comparison uniform in the number of poles}
Choose $0<b<a<1$, with the preceding disk containing the closed disk of radius $2/b$. Let $v_i=x_i^{-1}\ge b$ be the distinct inverse roots. Use the orthogonal external sum of their kernels, and the column operator
\[
\Lambda=\bigoplus_i v_i\id,\qquad
\mathcal S=(B_{x_1},\ldots,B_{x_l}),\qquad
F(v)=v(1-T(1/v))=v-T_0-\sum_{j\ge1}v^{1-j}E_j .
\]
All estimates below apply also on any specified isotypic sum. Put $\varepsilon=\sum_{j\ge1}(1+j)^2(2/b)^{j+1}\|E_j\|=O_*(u^2)$, using \eqref{e:intsecond}.

\begin{proposition}\label{p:polecover}
\begin{equation}\label{e:polecover}
\begin{aligned}
\|\mathcal S^*\mathcal S-1\|+\|K_{\rm osc}\mathcal S-\mathcal S\Lambda\|
&\le CR^k u^2,\\
\|(1-\mathcal S\mathcal S^*)\id_{[a,1]}(K_{\rm osc})\|
&\le C_{a,b}R^k u^2 .
\end{aligned}
\end{equation}
The constants do not involve the separation between consecutive $v_i$.
\end{proposition}
\begin{proof}
Write $F[v,w]=(F(v)-F(w))/(v-w)$ off the diagonal and $F[v,v]=F'(v)$. For $v,w\ge b/2$ we have
\[
\begin{aligned}
F[v,w]&=1+\sum_{j\ge2}\sum_{k=1}^{j-1}v^{-k}w^{k-j}E_j,\\
B_{x_i}^*F[v_i,v_l]B_{x_l}&=\delta_{il}\id .
\end{aligned}
\]
For $i\ne l$ this is the difference of the two kernel equations. For $i=l$, $F'(v_i)=1-T(x_i)+x_iT'(x_i)$ and \eqref{e:openpole} gives the result. Combining the exact blocks before taking norms gives
\begin{equation}\label{e:divdiff}
\begin{aligned}
1-\mathcal S^*\mathcal S
&=\sum_{j\ge2}\sum_{k=1}^{j-1}
\Lambda^{-k}\mathcal S^*E_j\mathcal S\Lambda^{k-j},\\
\mathcal S\Lambda-T_0\mathcal S
&=\sum_{j\ge1}E_j\mathcal S\Lambda^{1-j}.
\end{aligned}
\end{equation}
In particular $\|\mathcal S\|^2\le1+\varepsilon\|\mathcal S\|^2$ and the smallest singular value is at least $(1-2\varepsilon)^{1/2}$ if the sum is nonempty. The first line of \eqref{e:polecover} follows from Lemma~\ref{l:oscheat}.

For the reverse inclusion let $\mu_j(v)$ be the lower min--max values of $F(v)$, repeated with multiplicity. Since $F(v)-v\id$ is compact and $v\ge b>0$, only finitely many can be nonpositive at $b$. For $w>v\ge b$,
\[
\begin{aligned}
F(w)-F(v)&=\int_v^w F'(t)\,\dd t\ge (1-\varepsilon)(w-v)\id,\\
(1-\varepsilon)(w-v)&\le \mu_j(w)-\mu_j(v)\le \|F(w)-F(v)\| .
\end{aligned}
\]
Each $\mu_j$ is continuous by the last bound. For large $v$ we have $F(v)>0$. Each nonpositive $\mu_j(b)$ therefore gives one zero on $[b,\infty)$, and each positive $\mu_j(b)$ gives none. At any such zero the number of vanishing values equals $\dim\ker F(v)$, since $0$ is below the essential spectrum. This includes the entire kernel at $b$. Thus
\[
\dim\im\id_{(-\infty,0]}(F(b))
=\sum_{v_i\ge b}\dim\ker F(v_i)=\dim\im\mathcal S .
\]
Put $D=\Lambda-b\ge0$, $C=(F[b,v_i]B_{x_i})_i$. The separated powers in the divided difference give
\begin{equation}\label{e:fullindex}
\|C-\mathcal S\|\le\varepsilon\|\mathcal S\|,\qquad
\|\mathcal S^*C-1\|\le4\varepsilon,\qquad F(b)\mathcal S=-CD .
\end{equation}
For any eigenpair $(\mu,x)$ of the self-adjoint matrix $-\mathcal S^*F(b)\mathcal S$,
\[
\mu\ip{x}{Dx}=\Re\ip{Dx}{\mathcal S^*CDx}
\ge(1-4\varepsilon)\|Dx\|^2 .
\]
If $Dx=0$ then $\mu=0$. Thus $\im\mathcal S$ is nonpositive for $F(b)$ and has maximal possible dimension. Its direct complement $\ker C^*$ is orthogonal to it for this form by \eqref{e:fullindex}. The form is therefore nonnegative on $\ker C^*$.

Let $P\!'$ project orthogonally onto $\im\mathcal S$, $Q'=1-P\!'$. For $y=Q'y$, $\|y\|=1$, write $y=w+\mathcal S z$, where
\[
z=(C^*\mathcal S)^{-1}(C-\mathcal S)^*y,\qquad
\|z\|\le 2\varepsilon\|\mathcal S\|,\qquad C^*w=0 .
\]
Then $\ip{y}{F(b)y}=\ip{w}{F(b)w}+\ip{\mathcal S z}{F(b)\mathcal S z}\ge -C_b\varepsilon^2$. Using $F(b)=b-T_0+O_b(\varepsilon)$, \eqref{e:divdiff} and the polar decomposition of $\mathcal S$ gives
\[
Q'T_0 Q'\le(b+C_b\varepsilon) Q',\qquad
\|Q'T_0 P\!'\|\le C_b\varepsilon,\qquad
\|P\!'-\mathcal S\mathcal S^*\|\le C_b\varepsilon .
\]
If the sum was empty, the first bound follows directly from $F(b)>0$. Set $K=K_{\rm osc}$, $W_a=\id_{[a,1]}(K)$. For $X=Q'|_{\im W_a}$ let $A=Q'KQ'|_{\im Q'}$ and $B=K|_{\im W_a}$. We have $B\ge a$, $A\le(a+b)/2$ for small $u$, and
\[
\begin{aligned}
AX-XB&=-Q'KP\!'|_{\im W_a},\\
X&=\int_0^\infty\ee^{sA}Q'KP\!'|_{\im W_a}\ee^{-sB}\,\dd s,\qquad
\|X\|\le\frac{2C_b(\varepsilon+u^3)}{a-b}.
\end{aligned}
\]
This gives \eqref{e:polecover} by adding the projection error.
\end{proof}

\subsection{The free gap after parity restriction}
Let $e$ be the unit constant section in the oscillator vacuum. Since $K_{\rm osc}e=e$, \eqref{e:polecover} gives
\[
\|\mathcal S^*e\|=1+O_*(u^2),\qquad
\|(\Lambda-1)\mathcal S^*e\|=O_*(u^2).
\]
There is an even root with $v_i=1+O_*(u^2)$. Also $v_i\le 1+O_*(u^2)$ by the first line of \eqref{e:polecover} on a unit vector of its block. All larger inverse roots are included as well. With $E_{\min}=\min\Spec H_{\rm abs}$, define
\begin{equation}\label{e:relheat}
v_*=\max\Lambda=\ee^{-\kappa_P-E_{\min}}=1+O_*(u^2),\qquad
G=H_{\rm abs}-E_{\min},\qquad G_{\rm p}=\log(v_*/\Lambda).
\end{equation}
Thus $G_{\rm p}$ and the restriction of $G$ to the corresponding window agree in energy and group multiplicities. This comparison leaves the absolute energy origin to be determined. No marked matrix has entered it.

In even parity the empty oscillator has level $0$. Each nonempty occupation contains a boson of cost at least $2\pi$ or at least two fermions of cost at least $\pi$ each. In odd parity the first level has one fermion of cost $\pi$ with either sign of half momentum. The next possibility costs at least $3\pi$. In particular for the even test window with $D=2\pi\cdot 7/8$ the complementary free heat factor is bounded by
\begin{equation}\label{e:even78}
\ee^D\|(1-\iota_0\pi_0) K_{\rm osc}|_{\rm even}\|
\le\ee^{D-2\pi}=\ee^{-\pi/4}<1 .
\end{equation}
Here $\iota_\lambda,\pi_\lambda=\iota_\lambda^*$ include and project onto one oscillator level, distinguished from $\iota_x$ for an inverse spectral value by the subscript $\lambda$. The two odd momenta are distinguished by the characters $\exp(\pm\ii\pi/P)$ on a single lattice shift. The first level at either such character carries the complexified tangent representation with its metric identification of the dual. Its induced connection is the complexified Levi-Civita connection.

Choose $b$ with $-\log b>H_{\rm ph}+5$. For $\lambda=0$ use even parity. For $\lambda=\pi$ use odd parity at a specified first momentum, or the sum of the two. In that sector let $U_\lambda$ denote the projection on $v_i\ge\ee^{-\lambda-d_0}$, $0<d_0<2\pi$, with $\ee^{-\lambda-d_0}>b$. Write
\begin{equation}\label{e:lowJ}
\begin{aligned}
J_\lambda&=\pi_\lambda\mathcal S|_{U_\lambda},&
t_\lambda&=\ee^\lambda\Lambda|_{U_\lambda},&
K_\lambda&=\ee^{-u^2H_\lambda},\\
D_\lambda&=u^{-2}(1-K_\lambda),&
R_\lambda&=u^{-2}(1-t_\lambda).
\end{aligned}
\end{equation}
We use a projection as a subscript of a restriction to denote its range. For $0<d_1<d_0$,
\begin{equation}\label{e:lowcover}
\begin{aligned}
\|(1-\iota_\lambda\pi_\lambda)\mathcal S|_{U_\lambda}\|
+\|1-J_\lambda^*J_\lambda\| &\le CR^k u^2,\\
\|D_\lambda J_\lambda-J_\lambda R_\lambda\|&\le CR^k,\\
\|(1-J_\lambda J_\lambda^*)\id_{[\ee^{-d_1},1]}(K_\lambda)\|
&\le CR^k u^2 .
\end{aligned}
\end{equation}
Indeed the equation for the complementary component of $\mathcal S|_{U_\lambda}$ has left spectrum bounded by $\ee^{-\lambda-2\pi}$ and right spectrum bounded below by $\ee^{-\lambda-d_0}$. Apply the exponential integral of Proposition~\ref{p:polecover} with this difference in place of $(a-b)/2$. Compress its first estimate to obtain the first two lines. Any column in this window at a momentum absent from the bottom level would have norm $O_*(u^2)$ and norm $1+O_*(u^2)$ simultaneously. For the last line reapply the second estimate of \eqref{e:polecover} in the given sector with $b'=\ee^{-\lambda-d_0}$, $a'=\ee^{-\lambda-d_1}$. This counts the roots afresh at $b'$, including the whole kernel at $b'$. Put $\mathcal S_\lambda=\mathcal S|_{U_\lambda}$, $F_\lambda=\id_{[\ee^{-d_1},1]}(K_\lambda)$ and $W=\id_{[a',1]}(K_{\rm osc})$ in this sector. Since $K_{\rm osc}\iota_\lambda=\ee^{-\lambda}\iota_\lambda K_\lambda$, we have
\[
\begin{aligned}
W\iota_\lambda F_\lambda&=\iota_\lambda F_\lambda,\\
(1-J_\lambda J_\lambda^*)F_\lambda
&=\pi_\lambda(1-\mathcal S_\lambda\mathcal S_\lambda^*)W\iota_\lambda F_\lambda,\\
\|(1-J_\lambda J_\lambda^*)F_\lambda\|
&\le\|(1-\mathcal S_\lambda\mathcal S_\lambda^*)W\|
\le C_{a',b'}R^k u^2 .
\end{aligned}
\]

\subsection{A prescribed insertion on the two periods}\label{s:roll}
Return to the transfer $T_q$ of \eqref{e:rootseq}. Suppose a finite column of representatives $X$ satisfies
\[
T_q X=X W,\qquad \|X\|_{++}+\|W^{-1}\|\le C R^k .
\]
This includes \eqref{e:YD}. The factor $L^h$ of \eqref{e:rootseq} is absent from $T_q$. Use a single exterior letter of matching parity when necessary. Write $P_j=L^jP$. On the cylinder let $T^s_j$ be the transfer to width $P_j$ and let $E^s_j$ retain the short spatial lift of each support with $N_Q\le\delta P_j/Q$ about its anchor. On the torus of time length $mP_j$ use $T^{st}_j$ and the lift $E^t_j$ from the cylinder, cutting only for the new period with $N_Q\le\delta mP_j/Q$. For a smaller fixed $\delta$ these lifts are unambiguous. The time shift and a target transport, if present, are carried on the lift.

Let $\mathcal L_j^s Y=(T^s_j Y)W^{-1}$. In the single insertion norm, at successively slightly weaker fixed exponents, we have
\[
\begin{aligned}
\|\mathcal L_j^s\|+\|\mathcal L_j^{st}\|&\le CR^k,\\
d_j^s=\mathcal L_j^s E^s_{j+1}X-E^s_j X,\qquad
\|d_j^s\|_+&\le CR^k\ee^{-cP_j/Q}.
\end{aligned}
\]
Here and below each individual operator bound acts at one unchanged exponent, by \eqref{e:anchortransfer}. The loss of exponent occurs only when comparing two periods. In fact the tree meeting a specified anchor has a unique lift if the total cover length times $CQ$ is less than the new period. Along each new edge, equality of readings and the exclusion tests determine the lift. Two disagreeing choices would give a path around that period. Terms outside the bound have the spare exponential in \eqref{e:acts}, and the difference of the other backgrounds is bounded by \eqref{e:period-solution}. These arguments apply to all terms of the fixed mask, including one that crosses a representative boundary by a single row.

Define
\[
X_j^s=E^s_j X+\sum_{l\ge0}
\mathcal L_j^s\cdots\mathcal L_{j+l-1}^s d_{j+l}^s .
\]
The term $l=0$ uses the empty product. Since $P/Q\asymp q^{22}$, the ratio of successive majorants is at most $CR^k\exp(-c(L-1)L^lP_j/Q)<1/2$. The sum solves $X_j^s=\mathcal L_j^s X_{j+1}^s$. We use an intermediate support exponent for the entire spatial series, reserving the last decrease for the comparison in time.
For the time lift use the exact cylinder column. With time shift $a_j$, the new displacements and the defect satisfy
\[
\begin{aligned}
|(kP_j+l a_j,lmP_j)|&\ge mP_j
&&(k,l\in\mathbb Z,\ l\ne0),\\
d_j^t&=\mathcal L_j^{st} E^t_{j+1}X^s_{j+1}-E_j^tX^s_j\\
&=(T_j^{st} E^t_{j+1}-E_j^t T_j^s)X^s_{j+1}W^{-1},\\
\|d_j^t\|_\#&\le CR^k\ee^{-cmP_j/Q}.
\end{aligned}
\]
The terms with $l=0$ have identical spatial transport on the two sides. The series with $d_j^t$ in place of $d_j^s$ therefore has the same ratio bound uniformly for $m\ge1$. It gives
\begin{equation}\label{e:anchorroll}
\begin{aligned}
X_j^{st}&=\mathcal L_j^{st} X_{j+1}^{st},\\
\|X_j^s-E^s_j X\|_+&\le CR^k\ee^{-c'P_j/Q},\\
\|X_j^{st}-E^t_jX_j^s\|_\#&\le CR^k\ee^{-c'mP_j/Q}.
\end{aligned}
\end{equation}
The errors use weaker weights, while the exact columns themselves still have the strongest bound. Indeed, by \eqref{e:anchortransfer}, for $b=s,st$,
\[
\sup_j\|X_j^b\|_{++}
\le CR^k\|W^{-1}\|\sup_j\|X_{j+1}^b\|_\#\le C'R^{k'} .
\]
This gives the same coefficient as direct transfer of a short planar lift from level $j+l$ followed by $l\to\infty$. Their initial difference is at most $CR^k\ee^{-cP_{j+l}/Q}$ and grows at most by $(CR^k)^l$. In this argument only the specified input is changed. A merger of inputs uses the full connected coefficient.

One can normalize a column before applying the estimate. More precisely, if only $\|W^{-1}\|\le CR^k$ is known, apply the construction to $X/\|X\|_{++}$ for $X\ne0$ and multiply back. The two errors in \eqref{e:anchorroll} then have the extra factor $\|X\|_{++}$. The bounds on the iterated transfers and the required minimum of $P/Q$ do not change. We use this form for a residue whose size is estimated only after the two cylinders have been identified.

\subsection{A signed first moment of an insertion}\label{s:slope}
Fix $\tau=\pm1$. In time and space coordinates $(s,x)$ measured in lattice units put
\[
q_{\rm f}=-\tau/2,\quad k=\ell q_{\rm f}/P,\quad
L_A f=A\nabla f,\quad A=\id,\ J_M .
\]
Use the odd creation basis in the level $\pi$ with spatial wave $\ee^{\ii kx}$. In each real tangent two-plane, the $(1,0)$ and $(0,1)$ components give the particle and hole vectors, respectively. We fix the phases by taking their unit creation coefficients as the component vectors. Use the following observable as the leading term of a column in Section~\ref{s:roll},
\begin{equation}\label{e:signhyp}
\begin{aligned}
T_q X_A&=L^{-3/2} X_A,\qquad
\big\|X_A-\mathcal I U_A^{\rm fr}\big\|_{++}=O_*(u^\eta),\\
U_A^{\rm fr}&=\sum_{a,b}A_{ba}
:\psi^b_\tau(\partial_s+\ii\tau\partial_x)X_{\rm b}^a: ,
\qquad \eta>0 .
\end{aligned}
\end{equation}
Here $X_{\rm b}$ is the rescaled tangent field, and $\mathcal I$ uses \eqref{e:common} with the protected vertex and its actual vertex probability $\beta$ of bounded support. The notation $\psi_\tau$ refers to the free odd combination in the chosen basis. The local construction of these two columns will be given below. We compute their position observable without assuming anything about their physical energy shift.

With the anchor written in (space, time) order, insert
at time zero the spatial combination of $X^s_{A,0}$
of \eqref{e:anchorroll},
\[
(P/\ell)^{3/2}P^{-1}
\sum_{l=0}^{P-1}\ee^{-\ii k l}X^s_{A,0}(l,0).
\]
Let $\mathcal D_{pr}$ include this factor. Use probability volume on the target by the constant unitary change of measure. Define
\begin{equation}\label{e:cP}
\begin{aligned}
c_P&=-\ell^{-3/2}\int\ee^{\pi s/P+\ii k x}\,\dd\beta(s,x),\\
C_{pr}&=c_P^{-1}\ee^{\pi p}\pi_\pi\mathcal D_{pr}\iota_0,\qquad
C=\sum_{p,r\ge1}C_{pr}.
\end{aligned}
\end{equation}
The notation $\pi_\pi$ here selects the indicated momentum and one fermion. Since the integral in $c_P$ is $1+O(1/P)$, $|c_P|^{-1}$ is bounded. We keep $c_P$ at the given width, since $P^{-1}$ decays more slowly than every positive power of $u$.

\begin{lemma}\label{l:slope}
Write $|\,\cdot\,|_j$ for the sum of sup norms of the covariant derivatives through order $j$. For smooth scalars $a,f$ and a smooth vector field $b$, with $\eta>0$ decreased if necessary,
\begin{equation}\label{e:weaksl}
\left|\ip b{u^{-1}[C,f]a-(L_A f)a}\right|
\le CR^k u^\eta |a|_2|b|_2|f|_2 .
\end{equation}
The inner product is linear in the second argument. Also $\sum_{p,r}\ee^{\omega(p+r)}\mathfrak s_u(C_{pr})\le CR^k$ for each fixed $\omega$.
\end{lemma}
\begin{proof}
The absolute estimate follows from \eqref{e:intsum} with $\omega+\pi$ and $P^{3/2}=O_*(1)$. Take the difference at the two ends first, in the same integral,
\[
\ip b{u^{-1}[C,f]a}
=\sum_{p,r}\iint \ip{b(z)}{C_{pr}(z,y)a(y)}
\frac{f(y)-f(z)}u\,\dd\pi(y)\dd\pi(z).
\]
Let $U=X^s_{A,0}$ and let $U'$ be the short lift of $\mathcal I U_A^{\rm fr}$. On the common list of labels, with zeros for absent terms, \eqref{e:anchorroll}, \eqref{e:intdiff} and \eqref{e:segcomm} give
\[
\begin{aligned}
u^{-1}\sum_{p,r}\ee^{\omega(p+r)}
\|[C_{pr}(U)-C_{pr}(U'),f]\|
&\le CR^k |f|_1\|U-U'\|_\#\\
&\le C'R^{k'}|f|_1(u^\eta+\ee^{-cP/Q}).
\end{aligned}
\]
Multiply the cost of each additional occupied label by $u^{-1}R^{-k_0}$ as in \eqref{e:intsecond}. For an omission on the observable use the spare weight in \eqref{e:stepinput}. Restoring the costs gives $O_*(u)|a|_0|b|_0|f|_1$ for these terms, including nonempty backgrounds collected with the observable. Keep the endpoints of each remaining term. Changing $p$ by one would multiply the inverse heat by $\ee^\pi$.

\step{Transport to the later end}
Move from the later end $z$ to the earlier end $y$. Let $v_i$ be the successive backward velocities divided by $u$, transported to $z$, and $D=\sum_i v_i$. Write $V=\sum_i|v_i|$. At parameter $t\in[0,1]$ on segment $i$ the transported gradient differs from $\nabla f(z)$ by at most $u|f|_2(\sum_{h<i}|v_h|+t|v_i|)$. Hence
\begin{equation}\label{e:backdiff}
\begin{aligned}
\left|\frac{f(y)-f(z)}u-\dd f_z D\right|
&\le u|f|_2\left(\sum_{h<i}|v_h||v_i|+\tfrac12\sum_i |v_i|^2\right)
=\tfrac12u|f|_2V^2,\\
\left|\frac{f(y)-f(z)}u\,a(y)-(\dd f_z D)a(z)\right|
&\le \tfrac32u |a|_1|f|_2 V^2 .
\end{aligned}
\end{equation}
For the last line use $|a(y)-a(z)|\le u|a|_1 V$. Fix only $z=z_0$ and integrate over every other cut $z_i$, including $y$. With $\mathsf P$ denoting transport along the preceding segments, this is a triangular change of variables,
\[
z_i=\exp_{z_{i-1}}(u\mathsf P_{i-1\gets0}v_i),\qquad
\prod_i k_u(z_{i-1},z_i)\,\dd\vol(z_i)
=\prod_i (1+O(u^2|v_i|^2))\,\dd\gamma(v_i)
\]
inside a fixed normal radius, with $\gamma$ standard Gaussian.
The number of steps is bounded since the interpolating rows and all the protection sets have diameter $O(Q)$. For the tails impose the good region as in Proposition~\ref{p:intsecond}. In that region the scaled chord and frame comparisons used in \eqref{e:Lsmall} and \eqref{e:projsign} give error $O_*(u)$ in replacing \eqref{e:common} by its tangent expression in the transported frame. In particular they apply to rows differentiated in $s,x$. Such rows have summable absolute first moments by
the contour shift following \eqref{e:int}. The omitted tails have all fixed moments $O(u^N)$ for every fixed $N$. Thus the leading integral uses independent standard normal velocities, the linear bridges and the free oscillators, with $a(z)\dd f_z D$ and $b(z)$ at the ends. By \eqref{e:backdiff} the preceding errors have the bound in \eqref{e:weaksl}.

\step{A common origin for the ordinary leg}
For a summand assigned to $[-rP,pP]$ let $B(t)$ be the continuous spatial constant mode in the transported frame. Its increments after velocity integration are Brownian with variance rate $1/P$. Indeed each whole forward increment is the negative of a standard backward velocity, and the centered bridges have the conditional Brownian law. For $-rP\le t\le pP$ this gives
\[
\begin{aligned}
D&=B(-rP)-B(pP),\\
\mathbb E\big[D_c(B^a(t)-B^a(0))\big]&=-\delta_{ca}\,t/P .
\end{aligned}
\]
At $t=jP$ each forward step contributes $-1$ to the scalar covariance, with reversed sign for backward steps. Interpolate linearly within each step since the centered bridge is independent of $D$.

For fixed vertex $w$ and odd reading let $h_i(w)$ be the row of $(\partial_s+\ii\tau\partial_x)\mathcal H_0^Q$. The scalar row sum was restored at each continuous $w$ in \eqref{e:common}. Thus with the original anchor $i_0=(l,0)$,
\[
\sum_i h_i(w)=0,\qquad
\sum_i h_i(w)Y_i=\sum_i h_i(w)(Y_i-Y_{i_0}).
\]
Use this subtraction on each complete row in its defining square. The square contains the anchor. The two spline samples have equal mass and equal centered first moment, even when a sample straddles two bridges. The nonconstant modes and the contact noise are independent of $D$, whence for $i=(l_i,s_i)$
\begin{equation}\label{e:backsample}
\mathbb E[D_c(Y_i^a-Y_{i_0}^a)]
=-\delta_{ca}s_i/P .
\end{equation}
In detail, a sampling window of first moment $\mu$ in slice $j$ gives, by \eqref{e:cuts} with $x_j^*=B(jP)$,
\[
\mathbb E[D\xi_i^{\,t}]=\left(j-\frac{s_i+\mu}{P}\right)\id,\qquad
\mathbb E[D(x_j^*-x_0^*)^{t}]=-j\id .
\]
Thus one may first work with $Y_i-x_0^*$ on each assigned interval. The sum is independent of $p,r,j$, and $\mu\sum_i h_i=0$ on the full row. Subtracting a separate early endpoint instead would leave $-r\id$ in each term.

\step{One odd leg}
Here is the choice of phases on each real tangent two-plane. Take $J_M e_1=e_2$, $e=(e_1-\ii e_2)/\sqrt2$, and write $\theta=\psi_\tau,\ \theta^\dagger=(\bar\Psi\gamma_2)_\tau=-\ii\tau\bar\psi_\tau$ at the reflected time. Use $(\theta+\theta^\dagger)/\sqrt2,(\theta-\theta^\dagger)/(\ii\sqrt2)$ as the two real components, at the same time in the field formula. The operator $\ii p\gamma_2\gamma_1$ has diagonal entries $p,-p$. For $\tau p<0$ the creation coefficients of the wave $\ee^{\ii p x}$ in $\theta,\theta^\dagger$ therefore come from the hole at $p$ and particle at $-p$, respectively. Identify the two unit vectors with $\bar e,e$, using the metric for the dual. Omitting the common spatial normalization,
\begin{equation}\label{e:realcreation}
\frac{\bar e+e}{\sqrt2}=e_1,\qquad
\frac{\bar e-e}{\ii\sqrt2}=e_2,\qquad
(\psi_\tau^\nu)_{\rm ann}(-p)
=\big((\psi_\tau^\nu)_{\rm cre}(p)\big)^* .
\end{equation}
The last equality is at time zero and follows by conjugating both coefficients in the real combinations. Thus the same frame gives the annihilation matrix at the opposite wave. These identifications commute with unitary frame changes.
In the continuous ordered product with vacuum at the early end, propagation from $s$ to $pP$ gives the following coefficient of a unit one-particle vector at the later end,
\begin{equation}\label{e:carphase}
P^{-1/2}\ee^{-(pP-s)\pi/P+\ii k(l+x)}
=P^{-1/2}\ee^{-\pi p}\ee^{\pi s/P+\ii k(l+x)} .
\end{equation}
The contact field has no external state and a single contact leg cannot contract. If $l+i=l'+aP$, the spin sign satisfies $(-1)^a\ee^{\ii kl'}=\ee^{\ii k(l+i)}$. This holds for both the original and the dual row. Thus, after multiplication by $\ee^{\pi p}$, each reading uses the same wave irrespective of $p,r$.

It remains to check that the convolution in the observation is undone by the interpolation in the vertex. Use $p'=(k,-\ii\pi/P)$, $C=C_{1/2}$, $K=K_{1/2}$, $W_\nu=W(p'+2\pi\nu)$, and $D_{\rm reg}=G_{1/2}-W_0^2 C$ at this momentum by analytic continuation. Let $v$ be the unit spinor of chirality $\tau$ and $\lambda=v^*\gamma_2$.
\[
\begin{aligned}
D&=\gamma_2 C^{-1}(p')=\ii k\gamma_2\gamma_1+(\pi/P)\id,\\
Dv&=(\tau k+\pi/P)v=0,\qquad
C^{-1}(p')v=\gamma_2Dv=0,\qquad
\lambda C^{-1}(-p')=-v^*D=0 .
\end{aligned}
\]
For the column the identities in \eqref{e:sym} and \eqref{e:int} extend from nonsingular momenta to
\begin{equation}\label{e:carundo}
\begin{aligned}
Kv&=(W_0^2+C^{-1}D_{\rm reg})^{-1}C^{-1}v=0,\\
CW_0 K W_0v&=(1-D_{\rm reg}K)v=v,\\
C_{1/2}(p'+2\pi\nu)W_\nu K W_0 v&=0\qquad(\nu\ne0).
\end{aligned}
\end{equation}
In the second line the product is taken before evaluation on the characteristic line. The dual row with the same wave reads the transposed convolution at $-p'$. Evaluate all symbols there, with $A'=C^{-1}$, and reverse the product order,
\[
\lambda K=\lambda A'(W_0^2+D_{\rm reg}A')^{-1}=0,\qquad
\lambda W_0KW_0 C=\lambda(1-KD_{\rm reg})=\lambda .
\]
Both inverses are regular since their denominators equal the identity at zero. The wave grows at rate only $\pi/P$ in time, so the truncation of the interpolating row gives $O(\ee^{-cQ})$ relative to the unit wave. For the ordinary row $K_0(p')=O(|p'|^2)$ near zero. At real momentum $p'$ its zero alias $C_0 W_0 K_0$ equals $(1-D_{\rm reg,b}K_0)/W_0=1+O(|p'|^2)$. The remaining aliases have a double zero, with summable derivatives. Differentiating at zero frequency shows exact reproduction of affine functions by the uncut row. After the cutoff and the row-sum correction this yields
\[
\sum_i h_i(w)s_i
=(\partial_s+\ii\tau\partial_x)s\big|_w+O(\ee^{-cQ})
=1+O(\ee^{-cQ}).
\]

Equations \eqref{e:backsample} and \eqref{e:carphase} now allow all assigned terms to be added in their original rows. The two legs have no mutual contraction. With original positions and multiplicities denoted by $\alpha$, both coefficients are independent of the assigned endpoints, so
\[
\sum_{p,r}\sum_\alpha \chi_{pr}(\alpha)B_\alpha(w)
=\sum_\alpha B_\alpha(w),\qquad \sum_{p,r}\chi_{pr}(\alpha)=1 .
\]
Here $\chi_{pr}$ records the unique interval of the term. Only now form the product of the complete rows at the same vertex $w$. The spatial average of $\ee^{-\ii kl}\ee^{\ii kl}$ is one. The coefficient before division by $c_P$ is, up to the indicated tails,
\[
\left(\frac P\ell\right)^{3/2}
\frac{-1}{P\sqrt P}
\int\ee^{\pi s/P+\ii kx}\,\dd\beta(s,x)=c_P .
\]
The remaining contraction is $(A\nabla f)a$. This proves \eqref{e:weaksl}. Its adjoint version follows from $[C^*,f]=-[C,\bar f]^*$.
\end{proof}

\subsection{Normalization at a finite refinement}\label{s:markednorm}
Write $\Lambda_\nu=L^\nu\Lambda$, where $\Lambda$ has spatial period $P$ and time length $mP$ with the transport $g$ of \eqref{e:kappacycle}. For a marked word $I$ use \emph{the full factor} $\xi_{\Lambda_\nu}$ of \eqref{e:xi} at every finite $\nu$. Define
\[
x_*=v_*^{-1},\qquad
\mathcal C_\nu=\ee^{mE_{\min}}\mathfrak c_I\mathscr I_{\Lambda_\nu}
(\mathcal B_\nu),\quad
\mathcal B_{\nu,0}=\Phi_{\Lambda}\cdots
\Phi_{\Lambda_{\nu-1}}\mathcal B_\nu .
\]
Use \eqref{e:ordsgn} and the prescribed parents of Section~\ref{s:ordcoeff}, keeping every partition of the marks. Let $\mathcal C_{\nu,0}^{\rm raw}$ be the integral with $\mathcal B_{\nu,0}$ and the same coefficient, divided by $c(P)^m$, before multiplication by $\xi_\Lambda$. From \eqref{e:markstep}, \eqref{e:kappacycle} and \eqref{e:relheat},
\begin{equation}\label{e:1190}
\begin{aligned}
\mathcal C_\nu
&=\ee^{mE_{\min}}\mathfrak c_I\mathscr I_\Lambda(\mathcal B_{\nu,0})
=\ee^{mE_{\min}}\xi_\Lambda c(P)^m\mathcal C_{\nu,0}^{\rm raw}\\
&=\ee^{\epsilon_m(g)}x_*^m\mathcal C_{\nu,0}^{\rm raw},
\qquad |\epsilon_m(g)|\le C_u mP^2\ee^{-cmP/Q}.
\end{aligned}
\end{equation}
All the scalar factors are independent of the letters. The equality also holds when the marked coefficient vanishes.

For precision let $\mathcal C_\nu^0$ denote the result of using just $\exp(-|\Lambda_\nu|f_u)$. With $a_j$ from the proof of \eqref{e:kappacycle}, write
\begin{equation}\label{e:spatialwinding}
\begin{aligned}
\mathcal C_\nu^0&=\ee^{-\Delta_\nu}\mathcal C_\nu,\qquad
\Delta_\nu=\sum_{j\ge\nu}\delta_{\Lambda_j}
=mP^2\sum_{j\ge\nu}L^{2j}a_j+\tau_\nu,\\
|\tau_\nu|&\le C_u mP^2 L^{2\nu}\ee^{-c mP L^\nu/Q},\qquad
|\Delta_\nu|\le C_u mP^2 L^{2\nu}\ee^{-c P L^\nu/Q}.
\end{aligned}
\end{equation}
Indeed the ratio of consecutive majorants is $L^2\exp(-c(L-1)L^jP/Q)$ or smaller. The term with $a_j$ includes paths winding in space but not in time. At fixed $\nu$ its coefficient of $m$ need not vanish. For $\nu_m=\lceil2\log_L(m+1)\rceil$ we have
\[
\begin{aligned}
(m+1)^2&\le L^{\nu_m}<L(m+1)^2,\\
|\ee^{-\Delta_{\nu_m}}-1|&\le|\Delta_{\nu_m}|\ee^{|\Delta_{\nu_m}|}
\le C_u (m+1)^5\ee^{-c_u(m+1)^2}.
\end{aligned}
\]
Thus even after multiplication by $K^{\nu_m+3}\exp((2+H)m)$, for any fixed $K\ge1$ and $H<\infty$, this difference of factors tends to zero. We use \eqref{e:1190} throughout so that no spatial term is charged to a temporal winding.

\subsection{The order of the limits}
\begin{corollary}\label{c:opencommon}
With the data of Corollary~\ref{c:local}, one choice of the maps in \eqref{e:alignempty} gives \eqref{e:markedalign} and the following identity. Let \(I\) be a fixed finite word satisfying \eqref{e:rootseq} with separated tests on an admissible cylinder. Denote by \(X_1,\ldots,X_k\) its successive pieces with positive empty ends, and by \(W\) its closing unitary in \eqref{e:therm}. Then
\begin{equation}\label{e:closedopen}
\lim_{\nu\to\infty}\mathfrak c_I\mathscr I_{\Lambda_\nu}(\mathcal B_\nu)
=\lim_{\nu\to\infty}\Tr(W_\nu X_{\nu,k}\cdots X_{\nu,1})
=\Tr(WX_k\cdots X_1).
\end{equation}
The upper bound on $u$ is independent of the word length. Given a finite list of target windows as in Proposition~\ref{p:targetcluster}, it can also be chosen so that their columns occur in this comparison.
\end{corollary}
\begin{proof}
Use \eqref{e:physicalroot} on the periods retained in \eqref{e:physicalscales}. At each refinement $\xi_{L\Lambda}c_\Lambda=\xi_\Lambda$ before taking the coefficient. By \eqref{e:terminal}, \eqref{e:seamerror} and \eqref{e:cutword}, for fixed boxes the difference of the first two expressions at level $\nu$ tends to zero. In fact the bound for corrected tests, up to a fixed initial refinement, is
\[
C_{u,I,\Lambda}\left(\theta^\nu+\exp(-c' L^\nu/Q)\right)
\sum_{\mathbf n}A_{\mathbf n}.
\]
The exponential bounds the change from $\xi_{\Lambda_\nu}$ to the area factor on the cut pieces, by the estimate after \eqref{e:seamerror}. The sum is finite by \eqref{e:multiweight}. The same test correction as after \eqref{e:planeword} gives ordinary smooth tests.

Split off an empty interval if necessary, so that $k\ge2$. This does not change the first limit. Set $P_\nu=V_\nu^*V_\nu$, $X'_{\nu,i}=V_\nu X_iV_\nu^*$, and bound the Hilbert--Schmidt norms of all the factors other than $W_\nu$ by $C$. By telescoping with two Hilbert--Schmidt factors and the remaining factors in operator norm,
\[
\begin{aligned}
\big|\Tr W_\nu(X_{\nu,k}\cdots X_{\nu,1}-X'_{\nu,k}\cdots X'_{\nu,1})\big|
&\le C^{k-1}\sum_i\|X_{\nu,i}-X'_{\nu,i}\|_2\to0,\\
\Tr(W_\nu X'_{\nu,k}\cdots X'_{\nu,1})
&=\Tr(WP_\nu X_kP_\nu\cdots X_1P_\nu).
\end{aligned}
\]
In the second line we used eventual intertwining for this fixed closure. Since $P_\nu\to1$ strongly, $\|P_\nu X_iP_\nu-X_i\|_2\to0$ by finite-rank approximation. The same product estimate gives the last limit.

For $k_0$ insertions the radius used after \eqref{e:markstep} charges $(k_0/\epsilon_u)^{k_0}$ to the coefficient. Thus the constants may grow with $k_0$ while the smallness condition on the background is fixed. For a finite list $\mathscr W$ of windows take $u$ below the finitely many thresholds in \eqref{e:YD}. With $C=\max_{V\in\mathscr W}C_V$ large enough and $u$ sufficiently small, $\|\Delta\|\le Cu^2<1/4$ on every window. Thus
\[
\|YD^{-i}\|_{++}\le\|Y\|_{++}\exp(i\log L\,\|\Delta\|)
\le C_{u,\mathscr W} L^{i/4}\qquad(i\in\Z_{\ge0}).
\]
\end{proof}

\section{The conserved vector current}\label{s:edge}
We return to the actual finite lattice. No choice of a supercharge in a nonperiodic spin structure is needed to construct the vector current. We use local changes of the odd variables. Their derivatives will also specify which contact terms occur when several insertions have a common origin.

\subsection{An edge variation of one output kernel}
Suppress the external parameters in \eqref{e:physicalroot}. Write $Z_{\rm c}=\mathcal P Z_{\rm f}$, with the inverse scalar $c_\Lambda^{-1}$ included in $\mathcal P$ once. Denote the charge-$\sigma$ variables at $i$ by $\psi^\sigma_{i\alpha}$, $\sigma=\pm1$. Set
\[
r_i=\sum_{\sigma,\alpha}\sigma\psi^\sigma_{i\alpha}
\partial_{\psi^\sigma_{i\alpha}},\quad
g_\chi=\exp\Big(\sum_i\chi_i r_i\Big),\qquad
r_i^{\rm t}=-r_i,\quad g_\chi^{\rm t}=g_{-\chi}.
\]
The transpose uses the Berezin top coefficient. Each top monomial has equal numbers of the two charges at every site. Ordinary variables and protections are neutral. The data, the retained projections and the local equations respect constant phase. Hence the representatives can be taken neutral at each support and omission label. Equivalently this follows by restricting the fixed point construction in \eqref{e:period-solution} to these coefficients.

Write the flux of a lattice one-form $J$ as $U=(J_2,-J_1)$. With $e=(s,\mu)$ the edge from $s-e_\mu$ to $s$, set
\begin{equation}\label{e:edge0}
\begin{aligned}
(d_{\rm e}\chi)_{s,\mu}&=\chi_{s-e_\mu}-\chi_s,&
\delta J(s)&=\sum_\mu(U^\mu_{s+e_\mu}-U^\mu_s),\\
p_{ji}&=L^2 q_{L,\{1,2\}}(i-Lj),&
\bar\chi_i&=\sum_j p_{ji}\chi_j,\\
(Ha)_{i,\mu}&=L\sum_j q_{L,\{1,2\}\setminus\{\mu\}}(i-Lj)a_{j,\mu},
& H d_{\rm e}\chi&=d_{\rm e}\bar\chi .
\end{aligned}
\end{equation}
The last relation is the transpose of \eqref{e:root-mask}, and $\sum_jp_{ji}=1$ for fixed $i$. Write $\mathsf P(k,l)$ for an oriented path from $k$ to $l$, averaged over the two coordinate orders and ties of minimal displacements, with prescribed lifts when present. Reverse paths get the opposite sign. Thus
\[
\mathsf P(k,l)\cdot d_{\rm e}\chi=\chi_k-\chi_l,\qquad
\sum_s\chi_s\delta J(s)=\sum_{s,\mu}(d_{\rm e}\chi)_{s,\mu} U^\mu_s .
\]
Let $a_e$ be commuting parameters. For a neutral monomial in an activity, with local charges $q_i$ of sum zero, choose $o$ in the support and insert the factor
\[
\exp\Big(\sum_i q_i\mathsf P(i,o)\cdot a\Big).
\]
Average in $o$ within that activity, with equal weights. In $-\bar\Psi_k K_{kl}\Psi_l$ with positive charge on $\Psi_l$ insert $\exp(\mathsf P(l,k)\cdot a)$, retaining the minus sign. These paths mark a flux edge and leave the original exclusion rule unchanged. Register the two ends of that edge by \eqref{e:enlarge}. They lie on a path of length at most $CQ N_Q(S)$ for an activity with support $S$. Add a chain of balls at intervals $Q$ on the path from $S$ to that edge. The total cover has size at most $C_1 N_Q(S)$. Use the old exponent $a$ on the input and any $a'<a/(2C_1)$ on this reading. The spare factor $\ee^{-aN_Q(S)/2}$ absorbs the count of possible paths for a given edge. Only the endpoints are added to the support. Denote the resulting density by $Z[a]$, and write brackets for a density represented by activity insertions. We identify the edge derivative with the indicated flux component. Then
\begin{equation}\label{e:bare}
Z[d_{\rm e}\chi]=g_\chi Z,\qquad
[J^0]_e=\partial_{a_e} Z[a]\big|_0,\qquad
\delta[J^0]_j=r_j Z .
\end{equation}

On tests $\mathcal P^*=c_\Lambda^{-1}\mathcal B\mathcal W\mathcal A^*$. Here $\mathcal B$ includes ordinary averaging and the substitution $B^\sigma_{ki}$ on odd variables, $\mathcal W=\exp(\sum C_{bd}\partial^-_d\partial^+_b)$ is the odd noise average, and $\mathcal A^*$ uses $\varphi_V^{-1}$ from \eqref{e:chainR}. Let $N^\sigma$ denote the corresponding block of $(1+V_{\rm f})^{-1}$ at the required ordinary coordinate. A composite index $k$ in a path means its position. Modify just three coefficients, using the same $a$ on the coarse lattice,
\begin{equation}\label{e:gauge3}
\begin{aligned}
B^\sigma_{ki}(a)&=B^\sigma_{ki}
\exp\Big(\sigma\sum_l p_{li}\mathsf P(l,k)\cdot a\Big),\\
C_{bd}(a)&=C_{bd}\exp\big(\mathsf P(d,b)\cdot a\big),\\
N^\sigma_{ks}(a)&=N^\sigma_{ks}\exp\big(\sigma\mathsf P(s,k)\cdot a\big).
\end{aligned}
\end{equation}
Keep the ordinary transformations fixed. The three exponents evaluated on $d_{\rm e}\chi$ are respectively $\sigma(\bar\chi_i-\chi_k)$, $\chi_d-\chi_b$, and $\sigma(\chi_s-\chi_k)$. Since the derivative of a variable has the opposite charge,
\[
\begin{aligned}
\mathcal P_{d_{\rm e}\chi}^*
&=c_\Lambda^{-1}
(g_{\bar\chi}\mathcal B g_{-\chi})
(g_\chi\mathcal W g_{-\chi})(g_\chi\mathcal A^*g_{-\chi})
=g_{\bar\chi}\mathcal P^*g_{-\chi},\\
\mathcal P_{d_{\rm e}\chi} Z_{\rm f}[Hd_{\rm e}\chi]
&=g_\chi\mathcal P g_{-\bar\chi} g_{\bar\chi} Z_{\rm f}
=g_\chi Z_{\rm c}.
\end{aligned}
\]
Let $S$ denote the one-form transfer with factor $L$ of \eqref{e:root-mask}, and $C$ the edge response of the full transformation. Differentiating at zero gives
\begin{equation}\label{e:edgeclosed}
\begin{aligned}
[C]_e&=(\partial_{a_e}\mathcal P_a)|_0 Z_{\rm f},\\
\delta[C]_j&=r_j Z_{\rm c}-\sum_i p_{ji}\mathcal P(r_i Z_{\rm f}),\\
Y&=(1-S)J^0-C,\qquad \delta[Y]_j=0 .
\end{aligned}
\end{equation}
The last equation holds in the density representation on every compatible period. In particular no global odd symmetry was used here.

\subsection{The contact terms}\label{s:vectorcontacts}
For a finite set $I$ write $a=\sum_{\nu\in I}t_\nu a^\nu$ with commuting $t_\nu^2=0$. Let $G(z)$ be the ordered fine density with further prescribed inputs labeled by $z_\alpha$, independent of the $t_\nu$. All exclusions refer to the original supports. Since substitution preserves constants and the noise derivatives kill constants,
\begin{equation}\label{e:jointzero}
\mathcal P_a^*1=\mathcal P_0^*1,\qquad
[t_I z_J]\ip{\mathcal P_a G(z)}1=0
\quad(I\ne\varnothing).
\end{equation}
We spell out how this identity is used. Put $M=1+V_{\rm f}$ for the odd forward matrix, $\Delta N=N(a)-N$, $\Delta B=B(a)-B$ and $\Delta W_0$ for the difference of the noise exponents. At the corresponding ordinary arguments,
\begin{equation}\label{e:jointterms}
\begin{aligned}
\mathcal A^*(a) O
&=\mathcal A^*\big(O((1+\Delta N\,M)\psi)\big),\\
\mathcal W(a)&=\mathcal W\exp(\Delta W_0),\\
\mathcal B(a)F
&=\sum_{h\ge0}\frac1{h!}\left.\partial_v^h
F(B\Psi+v\Delta B\Psi)\right|_{v=0}
\qquad\text{in the odd variables}.
\end{aligned}
\end{equation}
Indeed $(1+\Delta N\,M)N=N(a)$, and the noise exponents commute. Every new factor has positive degree in the $t$'s. There are at most $2|I|$ new odd derivatives. Keep the intermediate position in $\Delta N\,M$. A derivative hitting another prescribed coefficient connects their labels. Move the remaining derivatives to the outside on the same test and only then take the transpose in reverse order. In particular the two derivatives from $\Delta W_0$ stay together. A factor $U\exp(\ell(a))$ contributes $U\ell(a^1)\ell(a^2)$ at two labels. This term uses one copy of $U$.

For instance, for a homogeneous density $F$, the left derivative convention gives
\[
\begin{aligned}
\int F\partial^-_h\partial^+_k O
&=-\int(\partial^+_k\partial^-_h F)O
=\int(\partial^-_h\partial^+_k F)O,\\
(\psi^\sigma_l\partial^\sigma_k)^{\rm t}F
&=\partial^\sigma_k(\psi^\sigma_l F)
=\delta_{kl}F-\psi^\sigma_l\partial^\sigma_k F .
\end{aligned}
\]
In particular the diagonal term in the last line is retained on each path.

Split the joint output according to the partition $\Pi$ induced on $I\sqcup J$ by connected components of actual readings, paths and exclusions, using \eqref{e:markstep}. A counting edge alone creates no new exclusion. Denote the corresponding unnormalized integral by $E_\Pi$, with $\Pi_0$ the partition into singletons. If $a^\nu$ selects one edge $e_\nu$, then
\begin{equation}\label{e:jointC}
p_{\rm c}\big((C_{e_\nu})_{\nu\in I},(S_\alpha G_\alpha)_{\alpha\in J}\big)
=E_{\Pi_0}=-\sum_{\Pi\ne\Pi_0}E_\Pi\qquad (I\ne\varnothing).
\end{equation}
Here $S_\alpha$ includes the specified cell mask when one is used, and the identity holds after summing the corresponding choices in all terms. A singleton $t_\nu$ in the common output is precisely the variation of $\mathcal P$ acting on the undisturbed background. A singleton $z_\alpha$ gives its full pushforward. To reverse the collection, split these singleton components. Any conflict below the output would already have joined two labels. The multinomial factors for the remaining unmarked terms cancel as in \eqref{e:markstep}. This proves the first equality. The second follows from \eqref{e:jointzero}.

Let $r=|I|+|J|$. If the total cover and path cost in units of $Q$ is $N_*$, the extra cost for the $r$ fixed labels is at most
\[
C_r(1+Q+QN_*)^{b_r}.
\]
In fact the measure $p_{\cdot i}$ has mass one and bounded range about $i/L$. A prescribed edge on a path of length $b$ restricts its first endpoint to at most $C(1+b)^2$ choices. Its multiplicity is at most $1+b$. Use the original row and column sums on $B,C_{bd}$, and the paths of the Neumann series on $N$. The choices of marked factors and of at most $2r$ legs cost a fixed polynomial in the tree size and the number of legs, absorbed by the tree and exterior weights. This gives the displayed estimate, retaining the short lifts. Reserving part of the exponential for long paths and for the short projection difference in \eqref{e:family} gives, in the weighted family norm of Proposition~\ref{p:cellG}, $\|J^0\|_{\rm cl}+\|C\|_{\rm cl}=O_*(1)$.

For positions in a common lift of diameter $D$ and minimum separation $d$, each nonsingleton component uses length at least $cd-O(1)$. Use \eqref{e:firstdef} at that step and \eqref{e:freeanchor} for at most $k=\lceil\log_L(2+D)\rceil$ further steps until the remaining diameter is bounded. Thus, on the periods of \eqref{e:dplane} with $k\le j$,
\begin{equation}\label{e:jointest}
\sum_{\Pi\ne\Pi_0}|E_\Pi|
\le C_{u,r,\Lambda_0} a_*^{rk}\ee^{-cd/Q}\prod_\alpha\|G_\alpha\|_{++}
\le C'_{u,r,\Lambda_0}(2+D)^{r/4}\ee^{-cd/Q}
\prod_\alpha\|G_\alpha\|_{++}.
\end{equation}
The terminal estimate is \eqref{e:singleplane}. With two labels the connected part is already a single insertion. In the plane one can then use $\tau_0$ immediately, with cost $O_*(1)$, after charging the connecting length. This conclusion uses the normalized pushforward throughout.

For a lattice reflection $R_0$, transport paths as oriented edges. Averaging the coordinate orders and the endpoint ties gives $R_{0*}\mathsf P(k,l)=\mathsf P(R_0 k,R_0 l)$. The true edge centers in \eqref{e:root-mask} give $R_{0*}H=HR_{0*}$. Thus the linear reflection which preserves the two charges acts on $U$ by $R_0$. The order-reversing adjoint in \eqref{e:segstar} interchanges the charges. It sends $a$ to $-R_{0*}\bar a$ in \eqref{e:gauge3}, since it reverses the noise path and changes the sign of $\sigma$ on both substitution paths. In tangential and normal components,
\begin{equation}\label{e:fluxstar}
(U^\parallel,U^\perp)\longmapsto
(-\overline{U^\parallel},\overline{U^\perp})\circ R_0^{-1}.
\end{equation}
The bar includes reversal. The even path factors introduce no further odd sign.

\subsection{Contraction on closed currents}
Keep one of the integers $m$ of Proposition~\ref{p:cellG}, $L^m\asymp R^{\beta_*}$, and put $a=A_{m,1}$, $I=\mathbf I_1$. Use the weighted family norm of that proposition, written here as $\|\cdot\|_{\rm cl}$. Take even, neutral vector insertions, with the linear reflection of Section~\ref{s:vectorcontacts} on their flux. Impose square symmetry on the plane component and transport the other components with their periods.

\begin{lemma}\label{l:closedflux}
On the subspace $\mathcal Z$ defined by $\delta[V]=0$ at each position on every compatible period,
\begin{equation}\label{e:closedest}
\|aV\|\le CR^k u^\alpha\|V\|_{\rm cl},\qquad
S\mathcal Z\subset\mathcal Z,\qquad
\|S^m|_{\mathcal Z}\|\le\tfrac12 .
\end{equation}
\end{lemma}
\begin{proof}
Translate the counting point in the difference without changing exclusions. In the large trivial periods the reading of $\delta[V]/Z$ vanishes in the protected chart. We claim that its limit, through weight two, differs from $\sum_\mu\mathcal D_\mu(aV)^\mu$ by $O_*(u^\alpha)\|V\|_{\rm cl}$, where $\mathcal D$ is the total derivative of Proposition~\ref{p:dsymbol}. To see this restrict the cover to $N_Q\le c_1Q$ as in \eqref{e:scalarfine}. The discarded part for both anchors costs $O_*(\ee^{-cQ})\|V\|_{\rm cl}$. The common testing square now contains both supports. Use the same translated covariance, jets and ordinary shift in \eqref{e:jets}. The difference of translated jets acts by $\ee^{\mathcal D_\mu}-1$ in a fixed frame. For $I_\mu=\{1,2\}\setminus\{\mu\}$ the factor at the outer end is therefore
\[
W_{\{1,2\}}(\mathcal D)^{-1}
(\ee^{\mathcal D_\mu}-1)W_{I_\mu}(\mathcal D)=\mathcal D_\mu
\]
by \eqref{e:horizd}. Terms above weight one in the input have disappeared. Restoring the center gives $u\nabla$ on coefficient fields. The changes of chart and the nonempty terms of the local ratio have the same estimates as in \eqref{e:cell-inv}, since a unit shift costs at most a fixed power of the cover and all derivatives used have order at most the retained order. This proves the claim.

A quarter turn excludes a constant vector. A matrix commuting with both the quarter turn and a reflection is scalar. Hence, in flux components,
\[
\begin{aligned}
(aV)^\mu&=l_iX_\mu^i+\tfrac12 f^\mu_{ab}\psi_a\psi_b,\quad
f^\mu_{ab}=-f^\mu_{ba},\\
\sum_\mu\mathcal D_\mu(aV)^\mu
&=\sum_\mu(l_iX_{\mu\mu}^i+
f^\mu_{ab}(\partial_\mu\psi_a)\psi_b)
+\sum_\mu\big((u\nabla_k l_i)X_\mu^k X_\mu^i
+\tfrac12(u\nabla_k f^\mu_{ab})X_\mu^k\psi_a\psi_b\big).
\end{aligned}
\]
Read the coefficients of $X_{11}^i$ and $(\partial_\mu\psi_a)\psi_b$ in the unintegrated table at the center of a normal frame. They give the first bound in \eqref{e:closedest}. Reflection is essential here, since $\varepsilon_{\mu\nu}X_\nu^i$ would give zero second derivative. Invariance follows from \eqref{e:root-mask}. Finally \eqref{e:cell-inv} gives
\[
\|S^m|_{\mathcal Z}\|\le\|S^m-Ia\|+
\|I\|\|a|_{\mathcal Z}\|
\le\theta_u+O_*(u^\alpha)\le\tfrac12 .\qedhere
\]
\end{proof}

Apply the lemma to $Y$ of \eqref{e:edgeclosed}. Since $\sum_i\|S^i Y\|_{\rm cl}\le 2m\max_{i<m}\|S^i\|\|Y\|_{\rm cl}=O_*(1)$,
\begin{equation}\label{e:Jreal}
J=J^0-\sum_{i\ge0}S^iY,\qquad J=SJ+C,\qquad
\delta[J]_j=r_j Z .
\end{equation}
The middle identity holds for the actual representatives, the last one for densities. The reflection law \eqref{e:fluxstar} holds term by term.

\subsection{Separated conservation}
The inhomogeneous term in \eqref{e:Jreal} requires a change in \eqref{e:firstdef}. In the independent output $D_i^{\mathbf n}$, substitute $SJ+C$ at all current positions that still have a parent step. For each nonempty set $I$ of choices of $C$, take the joint output of \eqref{e:jointterms}, including the other prescribed insertions on the fine side. Denote its components by $D_{i,I,\Pi}$, with all mask factors included. At a position whose mask is exhausted use the single actual pushforward $D_{\rm free}$ in this comparison. Write $D_{i,\varnothing,\Pi_0}$ for the independent term using $SJ$ everywhere still required. Set
\begin{equation}\label{e:modR}
\widetilde R_i^{\mathbf n}
=\mathcal A_iD_{i+1}^{\mathbf n}-D_{i,\varnothing,\Pi_0}
+\sum_{I\ne\varnothing}\sum_{\Pi\ne\Pi_0} D_{i,I,\Pi}.
\end{equation}
After integration the difference $\widetilde R_i^{\mathbf n}-R_i^{\mathbf n}$ is zero by \eqref{e:jointzero}, since it is the sum of the full joint outputs for $I\ne\varnothing$. In \eqref{e:modR} the first difference has a connection by \eqref{e:markstep}. Each term of the sum has one by definition. Hence
\[
\|\widetilde R_i^{\mathbf n}\|
\le C^{i+1} A_{\mathbf n}\ee^{-cp_i/Q}.
\]
This proves \eqref{e:planeword} with \eqref{e:modR} in the integrated telescoping sum. To compare both sides of a cut, set $\Delta_i=\widetilde R_i^{\mathbf n}-R_i^{\mathbf n}$ and form $\Delta_i^{\rm cut}$ by applying the same joint response to the background of the cut expansion. Its integral again vanishes by \eqref{e:jointzero}. Use the two corrected remainders, initialized at the finest level by zero and by the truncation error, respectively. Suppressing $\mathbf n$, the uncut one $d_i$ and their difference $h'_i$ satisfy
\[
\begin{aligned}
d_i&=\mathcal A_i d_{i+1}+\widetilde R_i,\\
h'_i&=\mathcal A_i^{\rm cut}h'_{i+1}+\delta_i d_{i+1}
+\delta_i D_{i+1}+\Delta_i^{\rm cut}-\Delta_i .
\end{aligned}
\]
After removing ordinary errors, a difference in the last two joint outputs needs a line in a component with a mark. A line outside all such components belongs to the unmarked background on each side. The length estimate for that component, with the extra polynomial preceding \eqref{e:jointest}, gives
\[
\|\Delta_i^{\rm cut}-\Delta_i\|
\le C^{i+1} A_{\mathbf n}
\big(\theta^{j-i-1}\ee^{-cp_i/Q}+\epsilon_{i+1}\big).
\]
Consequently \eqref{e:markedcut} gives \eqref{e:cutword} also for these corrected remainders. Both copies of a reflected square are included before the correction. Proposition~\ref{p:markalign} now applies with \eqref{e:fluxstar}. Only a complete joint output against the constant test has been cancelled.

For the divergence at the first of $r$ currents take
\[
J^{[b]}=J^0-\sum_{i<b}S^iY,\qquad
J^{[b]}=S J^{[b-1]}+C\quad (b\ge1),\qquad
\sup_b\|J^{[b]}\|_{\rm cl}=O_*(1).
\]
Let $B_j(b)$ denote the numerical forward divergence of this word, with $J^{[b]}$ first and $J$ elsewhere, at lattice diameter $D$ and minimum distance $d$ large compared to the mask radius. At $b=0$ apply $r_i$ to the full product before taking the top coefficient. Its integral is zero. On the background alone it gives the difference in \eqref{e:bare}. The other terms meet a prescribed input at $i$, or a conflict connecting it to $i$. At $b\ge1$ expand all the currents once before differencing. By \eqref{e:root-mask} the first mask becomes the top mask. Thus \eqref{e:jointest} gives
\[
\begin{aligned}
B_j(b)&=L^{r+1}\mathbb E_q B_{j+1}(b-1)+E_j(b)\qquad(b\ge1),\\
|B_j(0)|+|E_j(b)|&\le C_{u,r,\Lambda_0}(2+D)^{r/4}\ee^{-cd/Q}.
\end{aligned}
\]
At step $h$ cumulative offsets are bounded by $C L^h$. Iteration and the norm convergence $J^{[b]}\to J$ give
\begin{equation}\label{e:divlim}
|B_j(\infty)|\le C(2+D)^{r/4}\sum_{h\ge0}
L^{h(r+1+r/4)}\ee^{-c L^h d/(2Q)}
\le C'(2+D)^{r/4}\ee^{-c'd/Q}.
\end{equation}
For separated compact supports this beats every power of the mesh $h$. Write $\Theta_{\rm top}$ and $\Theta_\mu$ for the two test corrections of \eqref{e:splittest} at the top cell and flux component $\mu$, respectively. Let $S$ be the face missing $\mu$, and $P=S\cup\{\mu\}$. By \eqref{e:horizd}, $(1-\ee^{-D_\mu})W_S(-D)=D_\mu W_P(-D)$. Cancel $D_\mu$ in the power series ring. Since $W_S$ and $W_P$ have constant term one, inversion and truncation to degrees below six in \eqref{e:splittest} give
\[
\begin{aligned}
\Theta_\mu(D)&=\left[\frac{1-\ee^{-D_\mu}}{D_\mu}
\Theta_{\rm top}(D)\right]_{<6},\\
(\ee^{-h\partial_\mu}-1)\Theta_{\rm top}(h\partial)f
&=-h\Theta_\mu(h\partial)\partial_\mu f+O_f(h^7).
\end{aligned}
\]
Sum by parts against the top test. The error on the $O(h^{-2})$ sites is $O_f(h^5)$ in $\ell^1$. Assign this term starting level $j$ at $h=h_0L^{-j}$. Its cost in \eqref{e:multiweight} is $O_f(L^{j/2}h^5)=o(1)$, and the other starting levels have a summable bound. Thus each flux has zero distributional divergence away from the other positions.

\subsection{Normalization at the two ends}
In a parallel tangent frame set
\[
v^\mu=\sum_{\alpha=1}^{n}\bar\Psi_\alpha\gamma_\mu\Psi_\alpha,\qquad
K_1=\mathsf H^M_{s_0}\big|_{\mathcal E_1}.
\]
We use a probability average only in the present comparison. With the cutoff of \eqref{e:realheat} put
\[
\begin{aligned}
z_u&=\int_{T_pM}\chi_*(u|X|)\,g_{s_0}(X)\,\dd X,
&0\le1-z_u&\le C\ee^{-c/u^2},\\
M_1&=z_u^{-1}K_1,&
\|M_1\|&\le1,\qquad K_1v=z_u v,\qquad M_1v=v .
\end{aligned}
\]
Here $z_u$ is independent of $p$ and $v$ is parallel. For $1\le j\le m$,
\[
\|M_1^j-K_1^j\|=(1-z_u^j)\|M_1^j\|\le j(1-z_u)\le Cm\ee^{-c/u^2}.
\]
We need all three comparisons below, including the last one on the lifted section.
\begin{equation}\label{e:vcurrent}
\begin{aligned}
\|aJ-v\|&=O_*(u^\alpha),\\
\|aS-M_1a\|+\|SI-IM_1\|&=O_*(u^\alpha),\\
\|aI v-v\|&=O_*(u^\alpha).
\end{aligned}
\end{equation}
For the first estimate let $P^\mu_s(k,l)$ count signed steps on the edge ending at $s$ of $\mathsf P(k,l)$. The two minus signs in the derivative of the reference term of \eqref{e:bare} give the positive coefficient of $P^\mu_s(k,l)\bar\Psi_kK_{kl}\Psi_l$. For constant exterior legs, translation and \eqref{e:sym} give
\[
\sum_{k,z}P^\mu_s(k,k+z)K_{1/2}(0,z)
=\sum_z z_\mu K_{1/2}(0,z)
=\left.\frac1{\ii}\partial_{p_\mu}K_{1/2}(p)\right|_{p=0}
=\gamma_\mu .
\]
Indeed $K_{1/2}(p)=\ii\gamma\cdot p+O(|p|^2)$. The complementary block is on site. At $u=0$ the odd quadratic term and its Wick pairing are independent of the ordinary field. There is no ordinary linear coefficient, and a constant is excluded by rotation. Changes of frame, extra activities and the path tails cost $O_*(u^\alpha)$ by \eqref{e:cell-inv} and the first path moment. This proves the estimate for $J^0$. Use $J-J^0\in\mathcal Z$ and \eqref{e:closedest}.

For the second line of \eqref{e:vcurrent} use the common short-support marginal of \eqref{e:scalarfine}. There is one ordinary derivative or a pair of odd legs. Their weight $L^{-1}$ cancels the engineering factor. The shift on passing to the edge mask cancels because
\[
W_{I_\mu}(L D)^{-1}\sum_z q_{L,I_\mu}(z)
\ee^{z\cdot D}W_{I_\mu}(D)=1.
\]
The corresponding first moments are bounded by \eqref{e:int}. The target variance increases by $s_0u^2$ as in \eqref{e:threecov}. The normalization changes the bound by at most $O_*(\ee^{-c/u^2})$.

For the third line use the selected integer $m$ before averaging.
In the notation of \eqref{e:powav}, the geometric sum here is
$S_{K_1,m}$ and $1+S_{K_1,m}(K_1-1)=K_1^m$.
The sum $S_1$ in \eqref{e:cellG} instead averages over the two step
counts. For $a=A_{m,1}$ and $I=\mathbf I_1$, write
\[
 (aI-K_1^m)v
 =a(I-\iota_c I_c)v+(a\iota_c-A_{m,c})I_c v
   +(A_{m,c}I_c-K_1^m)v .
\]
The first two terms are $O_*(u)\|v\|$ by the central comparisons
in the proof of Proposition~\ref{p:cellG}. For the last use
\eqref{e:short} with cell degree and engineering weight both one,
so the model operator is $K_1$. The square-group average preserves
the estimate. Hence
\[
\|aIv-v\|\le \|(aI-K_1^m)v\|+\|(K_1^m-M_1^m)v\|
\le CR^k u\|v\|+Cm\ee^{-c/u^2}\|v\|.
\]
Put $r_0=\lceil2\log_2(1/u)\rceil$, $s_*=mr_0$, and $B_*=\max_{i\le s_*}\|S^iJ\|_{\rm cl}$. For $i\le s_*$, telescoping the first transfer error gives
\[
\|aS^iJ-v\|\le\|aJ-v\|+\sum_{h<i}
\|M_1^{i-1-h}(aS-M_1a)S^hJ\|
\le CR^k u^\alpha(1+s_*B_*).
\]
For $i\ge m$ use $S^m=Ia+R_{m,1}$ on $S^{i-m}J$. Hence $B_*\le CR^k+(\theta_u+C'R^{k'}u^\alpha s_*)B_*$, so $B_*=O_*(1)$. Since $s_*=O(q^{3/2})$, $\|S^mIv-Iv\|\le\sum_{h<m}\|S^h\|\|(SI-IM_1)v\|=O_*(u^\alpha)$. For $b_j=\|S^{jm}J-Iv\|_{\rm cl}$ this gives
\[
\begin{aligned}
b_{j+1}
&\le\theta_u b_j+\|I\|\|a(S^{jm}J-Iv)\|+\|S^mIv-Iv\|\\
&\le\tfrac12 b_j+O_*(u^\alpha)
\qquad (0\le j<r_0).
\end{aligned}
\]
The last inequality uses both estimates for $aJ-v$ and $aIv-v$ in \eqref{e:vcurrent}. Since $C=J-SJ$, we obtain, for some $\beta>0$,
\begin{equation}\label{e:vstep}
\|S^{s_*}J-Iv\|_{\rm cl}\le 2^{-r_0}b_0+O_*(u^\alpha)
=O_*(u^\beta),\qquad
\max_{i<s_*}\|S^iC\|_{\rm cl}\le2B_* .
\end{equation}

Write $p=p_\infty$ for the plane integral in \eqref{e:dplane}. Take $a_\rho=(\rho,0)$, $\rho/Q$ sufficiently large, and let subscripts give positions. From \eqref{e:jointC} and the single-connection estimate after \eqref{e:jointest},
\begin{equation}\label{e:tworule}
\begin{aligned}
|p(F_{a_\rho},G_0)|&\le CR^k(2+\rho)^{1/2}\|F\|_{\rm cl}\|G\|_{\rm cl},\\
|p(C_{a_\rho},C_0)|+|p(C_{a_\rho},(SG)_0)|
&\le CR^k\ee^{-c\rho/Q}(1+\|G\|_{\rm cl}).
\end{aligned}
\end{equation}
In the first line use \eqref{e:freeanchor} to bounded diameter, then \eqref{e:taufixed}. Only one merger is possible. In the second we require the other end to be $C$ or an actual output at the same step. To use this rule, write
\[
p(J,J)-p(S^{s_*}J,S^{s_*}J)
=\sum_{i<s_*}\big(p(S^i C,J)+p(S^{s_*}J,S^i C)\big).
\]
In the first term expand the second entry as $SJ+C$. The explicit $C$ is covered by \eqref{e:tworule}, even at $i=0$. For $i>0$, undo both transfers in the remaining term. The independent reading gives the finer pair integrated against the two masks with factor $L^2$. Its error has a connection by \eqref{e:markstep}. Repeat until $i=0$, where \eqref{e:tworule} applies to $C,SJ$. In the second term undo both transfers $i$ times, leaving $S^{s_*-i}J,C$ with $s_*-i\ge1$. All intervening norms are controlled by \eqref{e:vstep}. The total error is bounded by
\[
CR^k s_*\sum_{h\ge0} L^{2h}\ee^{-c L^h\rho/(2Q)}
\le C'R^{k'}\ee^{-c'\rho/Q}.
\]
Thus the $U^1,U^1$ component satisfies
\begin{equation}\label{e:JtoIv}
p(U^1_{a_\rho},U^1_0)
=p((Iv)^1_{a_\rho},(Iv)^1_0)
+O_*\big(\ee^{-c'\rho/Q}+(2+\rho)^{1/2}u^\beta\big).
\end{equation}

For the original pair $J,J$, expanding both by \eqref{e:Jreal} at each step allows arbitrarily many steps with the same geometric sum. The resulting tests are the original edge splines $f_a(x)=\vartheta_{\{2\}}(x-a)$. To justify this last assertion, put $B=L^h$, $W=W_{\{2\}}$. Fourier inversion gives
\[
B^2 q_{B,\{2\}}(a)=\int_{[-\pi B,\pi B]^2}
\ee^{\ii k\cdot a/B}\frac{W(-\ii k)}{W(-\ii k/B)}
\frac{\dd^2 k}{(2\pi)^2}.
\]
The denominator is bounded below in modulus by $(2/\pi)^{2m_{\rm spl}}$. Replacing its reciprocal by $\Theta(\ii k/B)$ as in \eqref{e:splittest} and extending the integral costs at most $C B^{-6}\int |k|^6|W(-\ii k)|\dd^2 k$. There are $O(B^2)$ support sites. Thus for a weight-one input the $\ell^1$ error is $O(B^{-5})$, and the other test has mass $B$. Even with $B^{1/4}$ per input the error tends to zero. The separated continuum pair $\mathcal C$ therefore satisfies
\begin{equation}\label{e:edgeobs}
\mathcal C_{11}(f_{a_\rho},f_0)
=p(U^1_{a_\rho},U^1_0)+O_*(\ee^{-c'\rho/Q}).
\end{equation}

\subsection{The two ordered lines}
Now apply \eqref{e:fermilong} to both orientations of $K(z,w)=J_zG_{1/2}\bar J_w$.
Choose $\rho=\lfloor\epsilon Q\log(1/u)\rfloor$. For the two copies of $Iv$ in \eqref{e:JtoIv}, remove additional background intersections by \eqref{e:tworule} and the rooted estimate. Their remaining squares fit inside a common testing window, since $\rho<Q^2/8$ for small $u$. Combining them into one insertion costs at most $O_*(\ee^{c_{\rm join}\rho/Q})$, by joining their counting points. Indeed at most $2+\rho/Q$ additional balls of radius $Q$ suffice, so $c_{\rm join}$ is independent of $u,\rho$. By \eqref{e:taufixed} the cost of replacing the functional by $\pi A$ is $O_*(u^{1/3}\ee^{c_{\rm join}\rho/Q})$. The same cover factor multiplies the error of the short-support comparison in \eqref{e:cell-inv}. Since $v$ is parallel we may freeze both at a single target point with total error $O_*(u^\gamma\ee^{c_{\rm join}\rho/Q})$ for some $\gamma>0$. Use \eqref{e:freeAI} to remove the internal contractions. At distinct vertices $z,w$, with $X=z-w$, the only cross contraction is
\[
\begin{aligned}
-n\Tr\big(\gamma_\mu K(z,w)\gamma_\nu K(w,z)\big)
&=\frac{n\Tr(\gamma_\mu(\gamma\cdot X)\gamma_\nu
(\gamma\cdot X))}{4\pi^2|X|^4}
+O(\ee^{-c\rho})\\
&=\frac{n(2X_\mu X_\nu-\delta_{\mu\nu}|X|^2)}
{2\pi^2|X|^4}+O(\ee^{-c\rho}).
\end{aligned}
\]
The first minus sign is the ordered odd pairing $\langle\bar\Psi_a\Psi_b\rangle=-K_{ba}$. There is one target trace. Reversing $X$ in the return line supplies the second minus sign. The last equality uses $\Tr\id=2$ and $(\gamma\cdot X)\gamma_\nu=2X_\nu-\gamma_\nu(\gamma\cdot X)$. With $c_{\rm join}\epsilon<\gamma/2$, equations \eqref{e:JtoIv} and \eqref{e:edgeobs} give, for some $\zeta>0$,
\begin{equation}\label{e:nonzeroedge}
\begin{aligned}
\mathcal C_{11}(f_{a_\rho},f_0)&=n M_\rho+O(u^\zeta),\\
M_\rho&=\int f_{a_\rho}(z)f_0(w)
\frac{2X_1^2-|X|^2}{2\pi^2|X|^4}\,\dd^2z\,\dd^2w
=\frac1{2\pi^2\rho^2}+O(\rho^{-4}).
\end{aligned}
\end{equation}
Indeed $\int f_{a_\rho}(z)f_0(w)(X-a_\rho)\,\dd^2z\,\dd^2w=0$ and the integrand kernel has second derivatives $O(\rho^{-4})$ there. This proves nonvanishing. We keep the full integral $M_\rho$ for normalization.

\subsection{The two reflection axes}\label{s:twomirrors}
Use $z=x+\ii y$ in an oriented orthonormal frame. For the moment define the two linear combinations only on separated tests,
\begin{equation}\label{e:chiralcomb}
j=-\pi(U^1-\ii U^2),\qquad
\bar j=-\pi(U^1+\ii U^2).
\end{equation}

For the second reflection rotate the diagonal of Section~\ref{s:seam} by $O(x,y)=(y,-x)$. Its tangent and positive normal are now $(1,-1)/\sqrt2$ and $(1,1)/\sqrt2$. Indeed the change of variables by $O$ in \eqref{e:planepos} gives the same inequality with $O\Theta O^{-1}$ and the rotated test supports. Either lift of $O$ gives the same action on these even insertions.
The flux and the neutral vertex currents use the same two reflections. We compare the angular measures by convexity.

\begin{lemma}\label{l:twoangles}
Let $C_0=C$ be a scalar distribution on $\R^2\setminus\{0\}$. For $L>1,\ 0<\alpha\le2$ assume
\begin{equation}\label{e:diagphase}
\begin{aligned}
C(LX)&=L^{-\alpha}C(X),\qquad C(y,-x)=-C(x,y),\\
C_{\rm d}(x',y')&=-\ii C\left(\frac{x'+y'}{\sqrt2},
\frac{y'-x'}{\sqrt2}\right),\qquad
y-\ii x=\ee^{-\ii\pi/4}(y'-\ii x').
\end{aligned}
\end{equation}
In both frames $i=0,{\rm d}$ assume that
\begin{equation}\label{e:fluxpos}
0\le\int\overline{f(X_1)}\,C_i(x_2-x_1,y_1+y_2)
f(X_2)\,\dd^2X_1\dd^2X_2,
\quad f\in C^\infty_c(\R\times(0,\infty)).
\end{equation}
Then either $C=0$, or $\alpha=2$ and $C(x,y)=k/(y-\ii x)^2$ for some $k>0$. If the phase in the second line is $+\ii$, the denominator becomes $(y+\ii x)^2$.
\end{lemma}
\begin{proof}
Complex conjugation exchanges the two cases. Average in each frame,
\[
\widetilde C_i(X)=\frac1{\log L}\int_1^L t^\alpha C_i(tX)\frac{\dd t}t,
\qquad \widetilde C_i(bX)=b^{-\alpha}\widetilde C_i(X)\quad(b>0).
\]
The second identity follows from periodicity in $\log t$. Each averaged kernel has the positivity of \eqref{e:fluxpos}. Work in one frame with this kernel.

Complete the quotient by the null space and write $v_f$ for a class. Spatial translation gives a strongly continuous unitary group. Positive time translation $T_s$ is symmetric on these tests and
\[
\|T_s v_f\|^2\le\|v_f\|\|T_{2s}v_f\|,\qquad
\|T_s v_f\|\le\|v_f\|^{1-2^{-h}}\|T_{2^hs}v_f\|^{2^{-h}}.
\]
The first bound preserves null classes. For $L^j\le s<L^{j+1}$ rescale the separated pair by $L^{-j}$. Its differences lie in a fixed compact annulus for all large $s$. The finite-order distribution bound there and the chain rule give $\|T_s v_f\|\le C_f(1+s)^{b_f}$. Sending $h\to\infty$ gives contraction. Strong continuity follows on tests and then on the completion. By $T_s=T_{s/2}^2$ and the spectral theorem the two translations have the form $\exp(-sH),\exp(\ii xP)$, where $H\ge0$ and the spectral projections commute.

Put $\widehat f(E,p)=\int f(x,y)\ee^{-Ey+\ii px}\,\dd x\dd y$ and let $\mu_f$ be the joint spectral measure of $(H,P)$ at $v_f$. Convolution within the positive half-plane gives
\[
v_{f*g}=\widehat f(H,P)v_g=\widehat g(H,P)v_f,\qquad
|\widehat f|^2\dd\mu_g=|\widehat g|^2\dd\mu_f.
\]
On each compact spectral set choose $g$ of mass one supported close enough to the origin that $|\widehat g|\ge1/2$. Then $\dd\mu_i=\dd\mu_g/|\widehat g|^2$ agrees on overlaps. For $b>0$ put $f_b(X)=b^{-2}f(X/b)$. By homogeneity $v_f\mapsto b^{\alpha/2}v_{f_b}$ is unitary and intertwines translations with their $b$-fold dilates. Therefore
\[
\begin{aligned}
\ip{v_f}{v_g}&=\int\overline{\widehat f}\widehat g\,\dd\mu_i,\qquad
\mu_f(bA)=b^\alpha\mu_{f_b}(A),\\
\mu_i(bA)&=b^\alpha\mu_i(A),\qquad
\mu_i(\{0\})=0,\qquad \mu_i(\{E^2+p^2\le r^2\})\le C r^\alpha .
\end{aligned}
\]
The first equality uses polarization. The second line follows by $\widehat f_b(E,p)=\widehat f(bE,bp)$. In $(E,p)=r(\cos\theta,\sin\theta)$, the mass in each angular sector up to radius $r$ is $r^\alpha$ times the mass up to radius one. Thus $\dd\mu_i=r^{\alpha-1}\dd r\,\dd\sigma_i(\theta)$ for a finite positive measure on $[-\pi/2,\pi/2]$.

Letting one test approach the origin gives the first equality below in distributions for $y>0$. Spatial integration by parts and positive time separation justify this limit by the growth bound on $\mu_i$. For $x\ne0,\ y>0$ insert $\ee^{-\epsilon r}$ and integrate in $r$, obtaining
\begin{equation}\label{e:vpolar}
\begin{aligned}
\widetilde C_i(x,y)&=\int\ee^{-Ey+\ii px}\dd\mu_i(E,p)\\
&=\Gamma(\alpha)\lim_{\epsilon\downarrow0}\int
(\epsilon+y\cos\theta-\ii x\sin\theta)^{-\alpha}\dd\sigma_i(\theta)\\
&=\Gamma(\alpha)\int
(y\cos\theta-\ii x\sin\theta)^{-\alpha}\dd\sigma_i(\theta).
\end{aligned}
\end{equation}
The denominator before taking the power has modulus at least $\min(y,|x|)$, so convergence holds with all derivatives on compact subsets. The branch is reached from positive real arguments. The other frame gives smoothness also on the normal axis. A half turn covers the remaining points off the origin. Put
\[
m_i=\int\dd\sigma_i,\qquad N_i=\widetilde C_i(0,1)/\Gamma(\alpha).
\]
For real $\psi\in C^\infty_c(\R)$ of mass one put $\Phi=\psi*\psi(-\,\cdot)$. Pair at $y=1$ with $\epsilon^{-1}\Phi(x/\epsilon)$. This is legitimate because the Fourier transform of $\Phi$ decays rapidly in $p$ and $\ee^{-Ey}$ decays uniformly in $E$ near $y=1$. By smoothness and Fatou's lemma,
\[
N_i=\lim_{\epsilon\downarrow0}\frac1{\Gamma(\alpha)}
\int\!\!\int_0^\infty r^{\alpha-1}\ee^{-r\cos\theta}
|\widehat\psi(\epsilon r\sin\theta)|^2\,\dd r\,\dd\sigma_i
\ \ge\int(\cos\theta)^{-\alpha}\dd\sigma_i .
\]
This excludes mass at $\cos\theta=0$. At the diagonals of the other frame, \eqref{e:diagphase} gives

\[
N_{\rm d}=-\ii\,2^{\alpha/2}\int\ee^{\ii\alpha\theta}\dd\sigma_0,
\qquad
N_0=\ii\,2^{\alpha/2}\int\ee^{-\ii\alpha\theta}\dd\sigma_{\rm d}.
\]
Both values are real. Hence $\int\cos(\alpha\theta)\dd\sigma_i=0$. As $0<\alpha\le2$ and $|\theta|\le\pi/2$, convexity of $t^{-\alpha/2}$ at $t=1$ gives
\[
(2\cos^2\theta)^{-\alpha/2}
\ge 1-\tfrac\alpha2\cos(2\theta)
\ge 1-\tfrac\alpha2\cos(\alpha\theta).
\]
Integrate, and bound $\sin(\alpha\theta)$ above by one in the diagonal formulas. Then
\begin{equation}\label{e:angular}
2^{\alpha/2}m_0\le N_0\le 2^{\alpha/2}m_{\rm d}
\le N_{\rm d}\le 2^{\alpha/2}m_0 .
\end{equation}
If $m_0=0$, both averages vanish. Otherwise equality forces $2\cos^2\theta=1$ by strict convexity and $\sin(\alpha\theta)=1$ almost everywhere for both measures. Thus $\theta=\pi/4,\ \alpha=2$. In this case $\widetilde C_i(x,y)=2m_i/(y-\ii x)^2$ in its own frame.

We return to the unaveraged kernels. In the zero case all squares in \eqref{e:fluxpos} vanish, since their averages integrate continuous nonnegative functions. Polarization gives $C_i=0$ on the positive half-planes and the quarter turn gives $C=0$ everywhere off the origin. Otherwise take $f=\partial_{\bar z}g$ in the averaged square. It vanishes by integration by parts in the second variable. Hence the original square vanishes too. Pairing $f$ with any first test by Cauchy--Schwarz and letting that test approach the origin gives $\partial_{\bar z}C=0$ for $y>0$. Quarter turns extend the equation to $\C^\times$. The distributional Cauchy--Riemann theorem and discrete scaling now imply
\[
C=\sum_{l\in\Z}c_l z^l,\quad
(L^l-L^{-2})c_l=0
\quad\Longrightarrow\quad C=\widetilde C_0=\frac{2m_0}{(y-\ii x)^2}.
\qedhere
\]
\end{proof}

\begin{proposition}[The flux two-point function]\label{p:twoaxes}
The actual two-point distribution away from coincidence has the following form, with the same coefficient in both chiralities,
\begin{equation}\label{e:twoaxes}
\mathcal C_{\alpha\beta}(X)
=\frac{k_{\rm e}}{2\pi^2}
\frac{2X_\alpha X_\beta-\delta_{\alpha\beta}|X|^2}{|X|^4},
\qquad k_{\rm e}>0,\qquad |k_{\rm e}-n|\le C u^{\zeta/2}.
\end{equation}
For either normal direction, the spectral measure of the flux is carried by $E=|p|>0$.
\end{proposition}
\begin{proof}
Simultaneous translations by $L^{-h}\Z^2$ are symmetries on all finer meshes. Continuity in the tests gives all translations, so the two-point distribution is a distribution in the difference $X$. Shifting the mesh index, applying the square group to the linear fluxes and using \eqref{e:divlim} yield
\begin{equation}\label{e:sqflux}
\mathcal C(LX)=L^{-2}\mathcal C(X),\qquad
\mathcal C(gX)=g\mathcal C(X)g^{\rm t}\ (g\in D_4),\qquad
\sum_\alpha\partial_\alpha\mathcal C_{\alpha\beta}=0 .
\end{equation}
The reflected labels of \eqref{e:chiralcomb}, with the reflected position understood, are
\[
\begin{array}{c|cc|cc}
& U^1&U^2&j&\bar j\\\hline
\Theta_0&-U^1& U^2 &-j&-\bar j\\
\Theta_{\rm d}&U^2&U^1&\ii j&-\ii\bar j
\end{array}
\]
Indeed \eqref{e:fluxstar} is minus the spatial reflection matrix on the two components, with conjugation of coefficients. The diagonal reflection sends $(x,y)$ to $(-y,-x)$. Thus $C(X)=-\langle j(0)j(X)\rangle_{\rm pl}$ satisfies \eqref{e:diagphase} with $\alpha=2$ by \eqref{e:sqflux}, and \eqref{e:fluxpos} by \eqref{e:planepos}. The other current uses the conjugate phase. Linear reflection interchanges them up to sign. Lemma~\ref{l:twoangles} gives
\[
z^2\langle j(0)j(z)\rangle_{\rm pl}
=\bar z^2\langle\bar j(0)\bar j(z)\rangle_{\rm pl}
=k_{\rm e}\ge0 .
\]
For the mixed correlation the same null squares, paired in \eqref{e:planepos} against the opposite current, give $\partial_{\bar z}$ at $j$ and $\partial_z$ at $\bar j$ equal to zero. Reflection and conjugation together preserve each complex derivative up to phase. A quarter turn again covers every nonzero difference. The mixed term is therefore constant by translation invariance and zero by scaling. In either frame the two diagonal positive kernels have the representations
\[
\frac{k_{\rm e}}{(y\mp\ii x)^2}
= k_{\rm e}\int_0^\infty E\ee^{-Ey\pm\ii Ex}\,\dd E .
\]
This gives the spectral assertion since \eqref{e:chiralcomb} is invertible. Its inverse also gives \eqref{e:twoaxes} by taking sums and differences of $z^{-2},\bar z^{-2}$. Now \eqref{e:nonzeroedge} and $n>0$ give strict positivity and

\[
|k_{\rm e}-n|\le C u^\zeta/|M_\rho|
\le C'\rho^2u^\zeta\le C''u^{\zeta/2}.\qedhere
\]
\end{proof}

\section{The vertex transfer and the current eigenspaces}\label{s:vertext}
\subsection{The lowest possible weight}
We use the vertex mask $q_{L,\varnothing}$ at every weight in this section. Denote its unscaled transfer by $T$, and put $S=L^hT$. We move the insertion clockwise by $\mathcal R:z\mapsto-\ii z$. The transported label acquires the factor $\ee^{-\ii\pi s/2}$, read on the double cover for odd fields. The columns needed below are
\begin{equation}\label{e:vlist}
\begin{array}{c|c|c|l}
h & s\bmod 4 & \text{charge}& \text{input}\\ \hline
0&0&0&\text{scalar}\\
1/2&\pm1/2&\pm1&\text{one odd leg}\\
1&\pm1&0&\text{current or simple pole}\\
3/2&\pm3/2&\pm1&\text{supercurrent}\\
2&2&0&\text{stress tensor}
\end{array}
\end{equation}
Each ordinary derivative contributes weight one and spin of magnitude one. Each tangent odd leg contributes weight $1/2$ and spin of magnitude $1/2$. The normal and contact variables have no lower retained tangent component. Thus every monomial of weight $v$ has $|s|\le v$ before passing to the character. There is no table below $h$. Let $E$ be the bundle of all coefficients of weight $h$ with this character, charge and parity, including total derivatives. The two signs of spin two contribute to the same $E$.

At $h=1/2$ we also use the whole physical odd space before projecting the spin. Take both chiralities of the odd letter and of its physical dual. At zero parameter degree every surviving odd monomial must use at least one such leg. No ordinary derivative or second pair can occur at this weight. In a monomial of odd degree $d$ the one-leg extraction is
\[
\sum_{i=1}^d(-1)^{i-1}b_i\,\operatorname{Wick}
(\psi_1\cdots\widehat\psi_i\cdots\psi_d),
\]
where $b_i$ is the exterior mean moved to the left. The Gram estimate of \eqref{e:extractnorm} applies to the other legs. Thus the following estimates hold for this full odd space by keeping all the one-leg terms in the subtraction.

Let $A,I$ be the reading and the lift with outer $W_\varnothing^{-1},\vartheta_\varnothing$, respectively, using $m$ as in \eqref{e:scalarG}. Set
\begin{equation}\label{e:vG}
\begin{gathered}
H_E=\frac{\log L}{4\pi}\nabla^*\nabla,\qquad K=\ee^{-u^2H_E},
\qquad \Sigma=\sum_{i<m}K^i,\\
\mathbb G=\begin{pmatrix}1-S&I\\ A&-\Sigma\end{pmatrix},\qquad
\mathbb G^{-1}=\begin{pmatrix}D_*&F_*\\ B&C\end{pmatrix}.
\end{gathered}
\end{equation}
In the weighted norms of Proposition~\ref{p:cellG}, we have
\begin{equation}\label{e:vGbounds}
\begin{aligned}
\|S^m-IA\|&=o(1),\qquad\max_{i\le m}\|S^i\|+\|\mathbb G^{-1}\|=O_*(1),\\
\|AS-KA\|+\|SI-IK\|+\|AI-K^m\|&=O_*(u),\\
\|F_*-I\|+\|B-A\|+\|C-K+1\|&=O_*(u).
\end{aligned}
\end{equation}
For the long iterate use the expansion leading to \eqref{e:long} through
weight $h$, with $L^m\asymp R^{\beta_*}$ as fixed before \eqref{e:scalarG}.
The remainder in \eqref{e:large-read} is then $O(Q^a R^{-2A_0^{\rm ord}-22})$.
For the power bounds use the block estimates in the proof of \eqref{e:cell-inv}.
For the short compositions use \eqref{e:short}. The first omitted weight is at least $h+1/2$, so its extra factor $L^{-m/2}$ absorbs the fixed powers of $Q$. On the other blocks the mask has mass one and $L^h\le L^2$, as in \eqref{e:cell-inv}. For the second line keep the fixed legs when taking the marginal in \eqref{e:scalarfine}. Each retained monomial contributes $L^{-h}$, and \eqref{e:horizref} cancels its vertex shift. Changing the radial average to $K$ costs $O(u^2)$ in one step. All support, omission and density errors there are $O_*(u)$.

For the inverse put $P=\left(\begin{smallmatrix}\sum_{i<m}S^i&I\\ A&K-1\end{smallmatrix}\right)$. By \eqref{e:two-products}, the upper left errors of $\mathbb G P,P\mathbb G$ are $IA-S^m$, and the other entries differ from the identity by $O_*(u)$. Both products are invertible. By their second column and second row, respectively,
\[
\begin{aligned}
\binom{F_*-I}{C-K+1}&=\mathbb G^{-1}\binom{SI-IK}{K^m-AI},\\
(B-A,\ C-K+1)&=(AS-KA,\ K^m-AI)\mathbb G^{-1}.
\end{aligned}
\]
This proves the last line of \eqref{e:vGbounds} independently of the rate in the first line.

At fixed $u$, $A$ is compact into the continuous sections by \eqref{e:extractnorm} and the common chart estimates. The image of $S^m$ in the quotient by compact operators has norm $<1$. Thus outside a disk of radius $<1$ the spectrum consists of finitely many isolated eigenvalues of finite algebraic multiplicity. Whenever $SX=XD_X$ for a finite column $X$, putting $a=AX$ gives
\begin{equation}\label{e:vcolumn}
\mathbb G\binom X0=\binom{X(1-D_X)}a,\qquad
X=F_*a+D_*X(1-D_X),\qquad Ca=BX(D_X-1).
\end{equation}
We use $\|X\|\le CR^k\|a\|$ by absorption only when $\|D_X-1\|=O_*(u^\alpha)$ for some fixed $\alpha>0$.

\subsection{Testing the critical coefficients on fixed sections}
We give a single estimate for the neutral current, the stress tensor and the odd columns used below. Use \eqref{e:cellG} with vertex mask and the indicated external weight. Write $S$ for the scaled transfer, $\Sigma$ for the sum of powers, $M_*=\id+\Sigma(M-1)$, and $C$ for the lower right block of the inverse. All weights and equation terms are included when taking the inverse. Restrict its input and output afterwards to a parallel subbundle $E_{\rm t}$ of tangent terms of critical weight. Thus
\[
\mathbb G=\begin{pmatrix}1-S&I\\ A&-\Sigma\end{pmatrix},\qquad
C_{\rm tt}=\pi_{\rm t}C\iota_{\rm t},\qquad
\mathcal E=C_{\rm tt}-K+1,\qquad K=\ee^{-u^2H_{E_{\rm t}}}.
\]
Here $I$ denotes the collected lift. At minimal weight we may use \eqref{e:vG} directly, with $M=K$. In either case $\|\mathcal E\|\le CR^k u$ by \eqref{e:cell-inv} or \eqref{e:vGbounds}. In the former case $\|M|_{E_{\rm t}}-K\|\le CR^k u^2$ by \eqref{e:almostheat} and \eqref{e:jointkernel}, including the $O(\dist^2)$ change of density.

\begin{lemma}\label{l:fixedcrit}
Assume that the chosen critical monomials are even under the normal sign $\mathfrak n$ of Lemma~\ref{l:scalardiff}. For $g\in C^2(E_{\rm t})$, set $|g|_j=\sum_{r=0}^j\|\nabla^r g\|_\infty$. Then
\begin{equation}\label{e:critbound}
\|\mathcal E g\|_\infty
\le CR^k\big(u^2 |g|_1+u^{7/3}|g|_2\big).
\end{equation}
For the full neutral weight-one column there is a common measurable endomorphism $V_u$, independent of the input and of the eigenvalue, such that
\begin{equation}\label{e:commonV}
\|V_u\|_\infty\le CR^k,\qquad
\|(\mathcal E-u^2 V_u)g\|_\infty\le CR^k u^{7/3}|g|_2 .
\end{equation}
\end{lemma}
\begin{proof}
\step{Third moments}
Work before imposing the finite group. Take a smooth embedding $F=(f_i)$ of $M$ into a Euclidean space. Put $\delta_i B=B\mathcal M_{f_i}-\mathcal M_{f_i} B$ with the two multiplications of \eqref{e:scalarcomm}. Let $\widetilde f_i$ extend $f_i\circ\pi_M$ smoothly and boundedly outside the smaller tube. At a cell indexed by $j$ multiply the activity by $|D_I(j)|^{-1}\sum_{l\in D_I(j)}\widetilde f_i(y_l)$. The incident sites in \eqref{e:cellcentre} are already registered. Indeed $D_{OI}(j')=O D_I(j)$. At a vertex this is the average of the four rotated corner readings, so it preserves each character. The table multiplier is $f_i$ at one target point. For each $r=1,2,3$ we have
\begin{equation}\label{e:triplecomm}
\|\delta_i^r\mathbb G\|+\|\delta_i^r\mathbb G^{-1}\|
+\|\delta_i^r\mathcal E\|\le CR^k u^r .
\end{equation}
For differences of averages use
\[
\left|\frac1{ab}\sum_{1\le k\le a,\,1\le l\le b}(z_k-w_l)\right|^r
\le\frac1{ab}\sum_{1\le k\le a,\,1\le l\le b}|z_k-w_l|^r,\qquad 1\le a,b\le4 .
\]
Thus it suffices to estimate each choice of incident sites. On each single kernel the binomial sum of its $r+1$ terms inserts $(f_i({\rm in})-f_i({\rm out}))^r$. In $S,I,A$ use the single-coordinate displacement bounds of \eqref{e:scalarcomm} to power $r$, at the fine coordinate, the landing point and the test anchor, respectively. Only a fixed $r$-th moment at that coordinate is
needed. Use \eqref{e:marginal} for the Gaussian
moments and the contour shift after \eqref{e:int}
for spatial row moments. For the landing and extraction
use \eqref{e:landing} and \eqref{e:linear-row} with
the displacement and variance bounds in the proof of
\eqref{e:scalarcomm}. If the term is omitted or long, use the bounded multiplier and the tail estimate. For one unscaled step $P=\mathsf H_{s_0}^M$ or $P=K$, the absolute moments give $\|\delta_i^t P\|\le C_t u^t$ for $1\le t\le r$, and $\|P\|\le1$.
\[
\begin{aligned}
\|\delta_i^r(P^j)\|
&\le \sum_{t_1+\cdots+t_j=r}
\frac{r!}{t_1!\cdots t_j!}\prod_{\ell=1}^j\|\delta_i^{t_\ell}P\|
\le C_r j^r u^r,\\
\|\delta_i^r\Sigma|_\nu\|
&\le C_r u^r\sum_{j=1}^{m_{\max}} j^r L^{-j\nu}
\le C R^k u^r .
\end{aligned}
\]
Here $\nu$ is the relative weight and $L^{m_{\max}}\le C R^{\beta_*}$ for the largest step count used. These estimates also hold at $x_{\rm lin}$. With $D=\mathbb G^{-1}$, the product rule gives
\[
\delta_i^r D
=-D\sum_{a=1}^r \binom ra
(\delta_i^a\mathbb G)\delta_i^{r-a}D .
\]
Induction proves the inverse estimate. Both fiber maps commute with the scalar, and $K$ satisfies the same moment bounds. This proves \eqref{e:triplecomm}.

\step{A fixed set of columns}
Choose smooth sections $e_b$ with $\sum_b e_be_b^*=1_{E_{\rm t}}$ using cutoffs whose squares sum to one. For each $g=e_b,f_i e_b$, extend by zero to the full table. At $x_{\rm lin}$ write
\begin{equation}\label{e:bothdef}
D(g)=\mathbb G\binom{Ig}{(M-1)g}-\binom0g
=\binom{(IM-SI)g}{(AI-M_*)g}.
\end{equation}
Consider first the case with additional rows in \eqref{e:cellG}. In the anchored expansion of Lemma~\ref{l:scalardiff} the constant term and the part linear in $\nabla g$ vanish in both rows. Indeed the two frozen identities on $\exp(\ii k\cdot X)$ and their first derivatives at $k=0$ apply with the same outer mask on both sides. For the part with no derivative of $g$, every first geometric change has negative normal sign. By \eqref{e:recur-shape} on the full table we get
\[
\begin{aligned}
D(g)&=u d_g+O_*(u^2),\qquad \mathfrak n d_g=-d_g,\\
h_g&=(G^{[0]})^{-1}d_g,\qquad
\mathfrak n h_g=-h_g,\qquad \pi_{\rm t}(h_g)_2=0,\\
\mathbb G(u h_g)&=u d_g+O_*(u^2),\qquad
\pi_{\rm t}[\mathbb G^{-1}D(g)]_2=O_*(u^2).
\end{aligned}
\]
The inverse in the second line uses the coefficient recovery of Lemma~\ref{l:polG} in the full marked space. The first comparison on this fixed polynomial costs $O_*(u)$, multiplied by $u$ in the third line. Hence $\mathcal E_{\rm lin}g=O_*(u^2)$ by \eqref{e:bothdef}. At the actual background the change $\mathcal D=\mathcal E-\mathcal E_{\rm lin}$ has norm $O_*(u^2)$ since
\[
\mathbb G_x^{-1}-\mathbb G_{\rm lin}^{-1}
=-\mathbb G_x^{-1}(\mathbb G_x-\mathbb G_{\rm lin})\mathbb G_{\rm lin}^{-1},
\qquad \|\mathbb G_x-\mathbb G_{\rm lin}\|\le CR^k\|x-x_{\rm lin}\|
=O_*(u^2).
\]
In particular $\|\mathcal E e_b\|+\|(\delta_i\mathcal E)e_b\|=O_*(u^2)$.

For the minimal rows we can work with two short readings. We need the second coefficient only at weight one. At weight $1/2$ the cancellation of the linear term suffices. We use the normal reflection for the geometric variation and the frozen heat operators for the variation of the test section. Suppose first we are in \eqref{e:vG} with only tangent entries. Set
\[
E_R=SI-IK,\qquad E_0=AI-K^m,\qquad Z=(AS-KA)I .
\]
Apply the bottom row $(B,C)$ of $\mathbb G^{-1}$ to the column $(E_R,-E_0)^{\rm t}$ as in the proof of \eqref{e:vGbounds}. Since $1+\Sigma(K-1)=K^m$, this gives
\begin{equation}\label{e:critshort}
\begin{aligned}
\mathcal E&=B E_R-C E_0
=Z+E_0(1-K)+\mathcal R,\\
\mathcal R&=(B-A)E_R-(C-K+1)E_0,\qquad
\|\mathcal R\|=O_*(u^2).
\end{aligned}
\end{equation}
\[
\begin{aligned}
A E_R-(K-1)E_0&=ASI-AIK-(K-1)(AI-K^m)\\
&=ASI-KAI+(AI-K^m)(1-K)=Z+E_0(1-K).
\end{aligned}
\]
For $g=e_b,f_i e_b$, the term $E_0(1-K)g$ is $O_*(u^3)$ by the heat equation. Write $Z_{\rm lin}$ for $Z$ at $x_{\rm lin}$. By \eqref{e:vGbounds}, the bounded variation estimates of \eqref{e:scalarcomm} and the product rule in \eqref{e:triplecomm},
\[
\mathcal D'=\mathcal R+Z-Z_{\rm lin},\qquad
\|\mathcal D'\|=O_*(u^2),\qquad
\|\delta_i^3\mathcal D'\|=O_*(u^3) .
\]
For $Z_{\rm lin}$ we need only $AI$ and $ASI$ on fixed smooth sections. We detail the first geometric order, including the background in the reading. In \eqref{e:avoid-linear} let $v_\beta^{[j]},k_\alpha^{[j]}$ be the order $j$ coefficients of the marked numerator and the even activities. Because $k^{[0]}=0$, the first coefficient of the ratio is
\[
\sum_\beta v_\beta^{[1]}
-\sum_{\beta,\alpha\,:\,S_\beta\cap S_\alpha\ne\varnothing}
v_\beta^{[0]} k_\alpha^{[1]} .
\]
Each intersection occurs once. For $I$ the second sum cancels the collection in the numerator. For $SI$ retain both sums. Restrict first to the common window of \eqref{e:scalarfine}, paying $O_*(\ee^{-cQ})$ for long groups. Expand the ratio on $\mathcal O$ before extending the resulting polynomials to the full Gaussian test. The complement of its protection on the retained sites costs $O_*(\ee^{-cR^2/(1+m)})$. Thus the measure chosen outside the window need not have the normal symmetry.

At each support the frozen marked term preserves normal sign. With one geometric change it reverses sign. Indeed the variation of the displacement is that in Lemma~\ref{l:scalardiff}, and the derivative of a projection is off diagonal. In \eqref{e:density-interp} the variation of the mean changes sign relative to its output, that of the covariance relative to its two indices, including the trace term. The same rule holds for a distinguished internal odd pair and for either mean. The first background coefficient reverses sign by \eqref{e:firstneg}. Thus all first geometric terms vanish between the two positive subspaces, even when the output and input have different spins.

For the current, compute $(\delta_i Z_{\rm lin})e_b$ at $p$ by inserting $g=(f_i-f_i(p))e_b$. Each term has at least one displacement factor. The two frozen symbols of $ASI$ and $KAI$ on the critical table through degree two are identical,
\[
(A^{[0]}I^{[0]})(k)\,\ee^{-s_0|k|^2/2}
=\ee^{-(m+1)s_0|k|^2/2}
=\ee^{-s_0|k|^2/2}(A^{[0]}I^{[0]})(k)
\]
by \eqref{e:threefree} and \eqref{e:horizref}. Consequently both the linear and quadratic displacement terms cancel. Covariant derivative commutators multiply $g(p)=0$. A single derivative times one geometric change vanishes by the sign rule, including the first correction of the displacement. Only second-order remainders of the kernels times a displacement and third-order remainders of the fixed section remain. They are $O_*(u^3)$ by the anchored estimate of Lemma~\ref{l:scalardiff} with $\lambda=1$. In detail, two small labels cost $O_*(u^2)$ in the absolute series of \eqref{e:avoid-linear} and \eqref{e:tree-output}, by multiplying each by $(CR^k u)^{-1}$ within the convergence bound. In the remaining terms two derivatives of a matrix power cost $C_*(1+j)^2\theta^{j-2}$ for $0<\theta<1$ by \eqref{e:powerbound}. For the ordinary density extend \eqref{e:TV-dens} to $i=2$ on the linear
interpolation of \eqref{e:density-interp}. With $B=B_\theta$,
$s_\theta=\partial_\theta\log p_\theta$ and $q_\theta=\Delta m+\Delta C Bx$,
differentiation gives
\[
\partial_\theta^2 p_\theta
=p_\theta\big(s_\theta^2+\tfrac12\tr(B\Delta C B\Delta C)-q_\theta^{\rm t}Bq_\theta\big).
\]
There are two data differences in every term. The retained derivatives
$\partial^\alpha$ preserve these two factors, possibly differentiated,
by \eqref{e:TV-data}. The Jacobian $J_s$ is independent of $\theta$.
By \eqref{e:score} and the fixed Gaussian moments following \eqref{e:normal-integral},
\[
\int (1+\norm{v})^l |\partial^\alpha\partial_\theta^2(p_\theta J_s)|\,\dd z^0
\le C R^k u^2 .
\]
For the quadratic remainder of the data themselves use the first differential
of the density. With one displacement the error is $O_*(u^3)$.
Use \eqref{e:minor} with at most two pairs removed for the odd part. This proves
\[
\|Z_{\rm lin}e_b\|_\infty=O_*(u^2),\qquad
\|(\delta_i Z_{\rm lin})e_b\|_\infty=O_*(u^3).
\]
For the first bound the same cancellation through first order applies to $e_b$ and $f_i e_b$ in every minimal row under consideration. Hence \eqref{e:critshort} gives $\|\mathcal E e_b\|+\|(\delta_i\mathcal E)e_b\|=O_*(u^2)$ there as well. The second bound is needed only for the current, whose two types are one tangent derivative and two same-spin odd letters.

\step{The absolute second moment}
At $x\in M$ apply the Riesz representation theorem on $C(M)$ to
$h\mapsto e_a(x)^*(B(e_b h))(x)$, where $B=\mathcal E$ or $\mathcal D'$. All values may be read pointwise. Call its measure $\mu_x$, suppressing $a,b,B$. By \eqref{e:triplecomm} the third difference has measure $(f_i(y)-f_i(x))^3\mu_x$. Since $F$ is a smooth embedding of a compact manifold, $\dist(x,y)\le C|F(y)-F(x)|$, by the local inverse estimate near the diagonal and compactness away from it. Taking total variations before integrating gives
\[
\begin{aligned}
\int\dist(x,y)^3\dd|\mu_x|(y)&\le C\sum_i\|\delta_i^3 B\|
\le CR^k u^3,\\
\int\dist(x,y)^j\dd|\mu_x|(y)&\le
C\|B\|^{1-j/3}(CR^k u^3)^{j/3},\qquad j=1,2 .
\end{aligned}
\]
For $B=\mathcal D',j=1$ and $B=\mathcal E,j=2$, the power of $u$ is $7/3$ in both cases. Consequently $(\delta_i\mathcal E)e_b=O_*(u^{7/3})$ for the current.

Put $g_b=e_b^*g$ and $\ell_b=\dd g_b(\dd F^*\dd F)^{-1}\dd F^*$. Taylor's formula gives
\[
|g_b(y)-g_b(x)-\ell_b(x)(F(y)-F(x))|
\le C|g|_2\dist(x,y)^2 .
\]
Integrate each row and restore the frame. With $V_u=u^{-2}\sum_b(\mathcal E e_b)e_b^*$ we obtain
\begin{equation}\label{e:Wcomm}
(\mathcal E-u^2 V_u)g=
\sum_{b,i}(\ell_b)_i(\delta_i\mathcal E)e_b+O_*(u^{7/3})|g|_2.
\end{equation}
The fixed column estimates give \eqref{e:critbound} and \eqref{e:commonV}. Only continuous inputs were tested by the measures.
\end{proof}

\subsection{Localization and smoothing of a finite column}
\begin{lemma}\label{l:loc}
In the neutral weight-one column, $SF=wF,\ F\ne0,\ |w|\ge1$ imply $|w-1|=O_*(u^2)$. For $h=1/2,1,2$ in \eqref{e:vlist} suppose the whole critical table is tangent and has positive normal sign. For any finite column $SX=XD_X\ne0$ with $\|D_X-1\|=O_*(u^2)$, normalize by $\|a\|_\infty=\|AX\|_\infty=1$. There exists a smooth column $\phi$ with
\begin{equation}\label{e:vsmooth}
\begin{gathered}
\|(1-K)a\|_\infty=O_*(u^2),\quad
\|\phi-a\|_\infty=O_*(u^2),\quad
\|\phi\|_{C^2}=O_*(1),\\
\|X-I\phi\|=O_*(u),\qquad
\sup_{\|v\|=1}\|\phi v\|_{L^2(M)}\ge cR^{-k}.
\end{gathered}
\end{equation}
\end{lemma}
\begin{proof}
The estimate we need holds even when $a$ is only bounded. Put
\[
N=\lfloor u^{-2}R^{-A_*}\rfloor,\qquad
d=(1-K)a,\qquad a=K^Na+\sum_{j=0}^{N-1}K^j d .
\]
For $1\le j\le N$, the $l$-th spatial derivative of the heat kernel has absolute row integral at most $C_l(u^2j)^{-l/2}$. By \eqref{e:critbound} we have
\[
\|\mathcal E K^j\|\le CR^k\big(u^2+u/\sqrt j+u^{1/3}/j\big).
\]
For $j=0$ use $\|\mathcal E\|\le CR^k u$. Choose $A_*>2k+4$ after fixing this $k$. Then
\begin{equation}\label{e:Erough}
\begin{aligned}
\sum_{0\le j<N}\|\mathcal E K^j\|
&\le CR^k\big(u+u^2N+2u\sqrt N+u^{1/3}(1+\log N)\big)=o(1),\\
\|\mathcal E K^N\|&\le CR^k u^2(1+2R^{A_*/2}+2u^{1/3}R^{A_*})=O_*(u^2),\\
\|\mathcal E a\|_\infty&\le CR^{k'}u^2\|a\|_\infty+o(1)\|d\|_\infty .
\end{aligned}
\end{equation}
In particular, even with lower and equation terms in the inverse, a critical column with $\|a\|_\infty=1$ satisfies
\begin{equation}\label{e:critheat}
\begin{aligned}
\|C_{\rm tt}a\|_\infty=O_*(u^2)
&\ \Longrightarrow\
\|d\|_\infty\le\|\mathcal E a\|_\infty+\|C_{\rm tt}a\|_\infty=O_*(u^2),\\
\|Ka\|_{C^2}
&\le C(u^2N)^{-1}
+C\|d\|_\infty\sum_{j=1}^{N-1}(u^2j)^{-1}=O_*(1).
\end{aligned}
\end{equation}
The second line uses $Ka=K^Na+\sum_{1\le j<N}K^j d$. No bound on derivatives of $a$ is assumed.

For $|w|\ge1$ and $\|b\|_\infty=1$ define $d_w=\|(w-K)b\|_\infty$. We claim that
\begin{equation}\label{e:wphase}
|w-1|+\|(1-K)b\|_\infty\le C d_w.
\end{equation}
For $w\ne1$ let $P_N=N^{-1}\sum_{j=N}^{2N-1}w^{-j}K^j$, with a new $N$. By the heat derivative estimate $\|K^{j+1}-K^j\|\le C/j$, also at large times by the spectral gap off the parallel kernel. Summing by parts gives
\[
\|P_N\|\le\frac{2|w|}{N|1-w|}
\left(\|K^{2N-1}\|+\sum_{j=N}^{2N-2}C/j\right)
\le\frac{C_0|w|}{N|1-w|}.
\]
Choosing $N=\lceil2C_0|w|/|1-w|\rceil$ and telescoping yields
\[
\tfrac12\le\|b-P_N b\|_\infty
\le\frac1N\sum_{j=N}^{2N-1}\sum_{i<j}|w|^{-1-i}
\|K^i\|d_w
\le C N d_w/|w|.
\]
This proves \eqref{e:wphase} by $|w-1|\le2|w|$ and the triangle inequality. It also holds at $w=1$.

Now let $b=AF$. By $|w|^m\|F\|\le\|Ib\|+o(1)\|F\|$ we can normalize $\|b\|_\infty=1$, and $\|F\|=O_*(1)$. By \eqref{e:vGbounds} and \eqref{e:vcolumn},
\[
\|BF-b\|_\infty\le\|B-A\|\|F\|=O_*(u),\qquad
(w-K)b=\mathcal E b+(w-1)(b-BF).
\]
Combine \eqref{e:Erough} and \eqref{e:wphase} to get
\[
d_w\le CR^k u^2+o(1)\|(1-K)b\|_\infty+CR^k u|w-1|
\le CR^k u^2+o(1)d_w .
\]
Absorb the last term and apply \eqref{e:wphase} again.

For a finite column in the second assertion we have $C=C_{\rm tt}$, and \eqref{e:vcolumn} gives $\|X\|=O_*(1)$ and $\|Ca\|_\infty=O_*(u^2)$. Put $\phi=Ka$. Equation \eqref{e:critheat} gives the first three bounds of \eqref{e:vsmooth}, then \eqref{e:vcolumn} gives $X-I\phi=O_*(u)$. For some unit vector $v$ and point $p$ we have $|\phi(p)v|\ge1/2$. The first derivative estimate gives $|\phi v|\ge1/4$ on a ball of radius $cR^{-k}$. The volume is at least $c'R^{-2nk}$, which proves the last assertion after increasing $k$.
\end{proof}

\subsection{A comparison with the center still varying}\label{s:moving}
The next estimate lets us use the location of a second insertion as a variable in a contour integral. For a collection of $2\le r\le4$ positions take finite columns as in \eqref{e:vlist} with
\begin{equation}\label{e:detectinput}
\begin{gathered}
L^{h_i}T X_i=X_iD_i,\qquad
\|X_i-I\phi_i\|+\|D_i-1\|=O_*(u^\gamma),\qquad
\|\phi_i\|_{C^2}=O_*(1),\\
\gamma>0,\qquad a=\sum_i h_i .
\end{gathered}
\end{equation}
Use the full ordered word, assumed even and neutral, with the inverse matrices $D_i^{-j}$ at refinement $j$. The coefficients $\phi_i$ have exact weight $h_i$ and only tangent fields. Undifferentiated ordinary fields occur only through these coefficients. Let $\mathcal W_p(\phi_i;z_i)$ be the free cross contractions of the normal-ordered expressions in the tangent space at $p$, with the ordering of the word. We use $h_c$ of \eqref{e:logG} for the ordinary lines and $S_{\rm f}$ of \eqref{e:fermilong} for the odd lines. For $\psi$ smooth, supported on a fixed compact set of distinct points, put $\rho=\lfloor\delta Q\log(1/u)\rfloor$. For sufficiently small fixed $\delta>0$ there exists $\eta>0$ such that
\begin{equation}\label{e:detect}
\rho^a\int\psi(\mathbf z)
\langle\prod_i X_i(\rho z_i)\rangle_{\rm pl}\,\dd\mathbf z
=\int\psi(\mathbf z)\,\pi[\mathcal W_p(\phi_i;z_i)]\,\dd\mathbf z
+O_*(u^\eta).
\end{equation}
The error is controlled by finitely many fixed test seminorms. Here $\pi$ integrates the common point $p$.

\begin{proof}
\step{A fixed residue}
Write $I_\nu$ for the lift at the interpolation position $\nu$, before the integral against $\beta=\vartheta_\varnothing$. Put $\mathcal P_d$ for one transfer without the outer mask or scale, from $Lj+d$ to $j$, $|d_\mu|\le(L-1)/2$. In the frozen comparison \eqref{e:threecov} holds before the sum over $d$. The conditional pairing cancels the old Wick covariance, leaving the new negative covariance and the common scalar heat step. Therefore
\[
L^h\mathcal P_d^0 I^0_\nu\phi
= I^0_{(\nu+d)/L}\mathsf H_{s_0}\phi .
\]
Every leg at a vertex has the same position. For $\nu$ in a fixed box containing all the positions obtained in this way, the actual estimates are
\begin{equation}\label{e:oneoffset}
\|\mathcal P_d\|\le C_L,\qquad
\|L^h\mathcal P_d I_\nu\phi-I_{(\nu+d)/L}\phi\|=O_*(u^{\gamma_0})
\qquad (\gamma_0>0).
\end{equation}
Here $\mathcal P_d=T_d$ in \eqref{e:rootseq}, with the prescribed parent chosen before intersections are tested. In particular
\[
\frac{Lj+d+o}{L}-(j+o)=\frac{d-(L-1)o}{L},\qquad
\frac{Lj+d+\nu}{L}=j+\frac{d+\nu}{L},\qquad o=o_\varnothing .
\]
The first displacement is uniformly bounded. The second equality uses $\nu$ relative to the integer index, so the center shift occurs just once. The balanced digits used here all have positive mass by \eqref{e:horizW}--\eqref{e:horizref}.
For the first bound use \eqref{e:freeanchor} in the original sum norm. The added counting point costs a bounded cover number. Equivalently, in the absolute single-step bound keep only $d$ and divide by $q_{L,\varnothing}(d)>0$. For the second, the rows in \eqref{e:int}, the moments in \eqref{e:lifterr} and the density estimates of \eqref{e:short} hold at fixed $\nu$. Their short-support errors and the nonempty background intersections cost $O_*(u^{\gamma_0})$. The displacement in the common heat average is $O(u)$ in first absolute moment, so replacing the coefficient by its initial value costs $O_*(u)$.

We record where the margin in the support norm enters. Suppress $i$ and set $S=L^hT$. For the strong exponents in \eqref{e:rootseq}, the one-step estimate \eqref{e:nonlin} with one specified input and \eqref{e:shortcover} give $\|S\|_{\mathrm{weak}\to ++}=O_*(1)$. In the stronger norm \eqref{e:vGbounds} applies to $I$ by the same estimate on the fixed lift. Hence
\[
\begin{aligned}
(X-I\phi)D&=S(X-I\phi)+(SI-IK)\phi+I(K\phi-\phi D),\\
\|X-I\phi\|_{++}
&\le CR^k\big(\|X-I\phi\|+u|\phi|_0+
u^2|\phi|_2+\|D-1\||\phi|_0\big)
=O_*(u^{\min(1,\gamma)}).
\end{aligned}
\]
Here $\|D^{-1}\|\le2$ and $K\phi-\phi=-\int_0^{u^2}\ee^{-sH_E}H_E\phi\,\dd s$. We can decrease $\gamma$ to $\min(1,\gamma)$. We pass to the sum norm once, before iterating the fixed-residue operators.

Let $l=\lfloor\epsilon\log_L(1/u)\rfloor,\ b=L^{-l}$. For one fine anchor $x=j_0$, choose $j_{k-1}=Lj_k+d_k$. Then
\[
\begin{aligned}
\nu_k&=L^{-k}(x+\nu)-j_k,\\
\left\|L^{kh}\mathcal P_{d_k}\cdots\mathcal P_{d_1} XD^{-l}
-\int\beta(\nu) I_{\nu_k}\phi\,\dd^2\nu\right\|
&\le CR^j\big(u^{\gamma_0}+(l+1)u^\gamma\big)
\sum_{i=0}^{k}(C_L L^2)^i .
\end{aligned}
\]
Here $\|D^{-l}-1\|\le l\|D-1\|(1-\|D-1\|)^{-l}$. Choose $\epsilon>0$ so small that a positive power of $u$ remains for all $k\le l$.

\step{The first joint component}
Assume $c_0\rho\le b|x_i-x_j|\le C_0\rho$. When $j$ steps remain, all distances are at least $c_0\rho L^j-O(1)$. Until a first connection, apply \eqref{e:oneoffset} independently. At the first joint term or failed exclusion, keep one cover margin for the connecting path. Use the full plane functional \eqref{e:dplane} at the resulting positions. The total contribution, including the scale factors for the remaining steps, is bounded by
\[
CR^k(2+\rho)^k\sum_{j=1}^{l} C_1^j L^{j(a+r/4)}
\exp(-c c_0\rho L^{j-1}/Q)=O_*(u^{\eta_1})\qquad(\eta_1>0).
\]
Indeed at most $r-1$ mergers occur. They cost $O_*(1)$ at fixed $r$ by the marked tree estimate. Between mergers \eqref{e:freeanchor} has constant $L^{1/4}$ per input.
For clarity, for these fixed $r\le4$ count the
specified inputs separately in the tree bound
\eqref{e:tree-output}. Their weights cost at most
a fixed power of $CR^k$ after extracting their norms.
All further branches have the small background sums
as in the proof of \eqref{e:freeanchor}. For starting
diameter $d$, iterate for $\lceil\log_L(2+d)\rceil$
steps. Summing the merger times by the geometric
estimate following \eqref{e:freeanchor} costs at most
$C R^{k'}(2+d)^{r/4}$ for unit inputs. At bounded
diameter combine the word and apply \eqref{e:taufixed}.
This is a plane bound. It uses no uniform bound in
$u$ on the periodic error constant in \eqref{e:dplane}. For the independent term replace the surviving columns by their lifts
using the plane estimate $CR^{k'}(2+d)^{r/4}$ just proved.
The interpolation positions are $b(x_i+\nu_i)$.
Connect the counting points only now, at cost $\exp(C_2\rho/Q)$.
In the common protected window, put $p'=\exp_p(uX)$.
For each of the at most four coefficients,
\[
\|\Pi_{p'\to p}\phi_i(p')-\phi_i(p)\|\le u|X|\,\|\nabla\phi_i\|_\infty .
\]
Transfer mean derivatives to the density before estimating this difference.
The density estimates in \eqref{e:extractnorm}, the fixed moments used for
\eqref{e:lifterr} and the tails in the proof of \eqref{e:short} bound
the additional cost by $O_*(u)\exp(C_2\rho/Q)$.
Together with the other errors in the proof of \eqref{e:nonzeroedge}
this gives $O_*(u^{\gamma_1}\exp(C_2\rho/Q))$ for some $\gamma_1>0$.
Choose $C_2\delta<\gamma_1/2$.

At each vertex the internal pairing cancels. For the cross contractions apply Lemma~\ref{l:longlines} with $e=0,\frac12$. The derivatives on the two ends of each scalar line remove the constant in $h_c$. Since the boxes are separated, the errors in \eqref{e:fermilong} are exponentially small in the separation in lattice units. Thus for some $\eta_2>0$,
\begin{equation}\label{e:detectfinite}
\begin{aligned}
&b^{-a}p_\infty\big((X_iD_i^{-l})(x_i):1\le i\le r\big)\\
&\qquad=\int\pi\big[\mathcal W_p(\phi_i;b(x_i+\nu_i))\big]
\prod_i\beta_i(\nu_i)\dd^2\nu_i+O_*(u^{\eta_2}).
\end{aligned}
\end{equation}

\step{Removing the intermediate mesh}
For a product test use \eqref{e:splitcost} on each entry. Its level $n$ increment, including propagation after the mask stops, costs
\[
C_\psi R^k(1+\rho)^k L^{-(6-h_i)n}L^{n/4}\|D_i^{-n}\|
\le C_\psi R^k(1+\rho)^k L^{-7n/2}.
\]
At a level $j\ge n$ the unused steps give $X_iD_i^{-j}$ exactly. Thus the total first-connection cost relative to these increments is bounded by
\[
CR^k(1+\rho)^k\sum_{j\ge1} C_1^j L^{j(a+r/2)}
\ee^{-c\rho L^{j-1}/Q}.
\]
The terms with some $n>l$ cost $O_*(L^{-7l/2})$. For the others only the tail $j>l$ of the last sum is needed. Hence we can use \eqref{e:detectfinite} at the intermediate mesh. The physical test is $\rho^{a-2r}\psi(\mathbf x/\rho)$. The nonconstant terms of the corrected test \eqref{e:splittest} contain a factor $b$. On the enlarged separated boxes the first derivatives of the free kernels are $O_*(1)$. Removing the shifts $b\nu_i$ and passing from mesh cells of area $b^2$ to the integral thus costs $O_*(b)$. Homogeneity of the cross contractions cancels $\rho^a$. On general supports use finite separated product boxes, a smooth partition and a Fourier expansion inside slightly larger boxes. The coefficients decay faster than the fixed polynomial costs of the test seminorms. This proves \eqref{e:detect}.
\end{proof}

\subsection{The unit circle of the weight-one transfer}
We use the chirality convention in \eqref{e:chiralcomb}. In this subsection it is convenient to put $\xi=y-\ii x=-\ii z$, and to write $F^\sharp$ for the reflected adjoint label in the original time direction. Let $SF=wF,\ \|AF\|_\infty=1,\ |w-1|=O_*(u^2)$. Consider two small reflected boxes centered at unit normal separation in the variables of \eqref{e:detect}. Take a fixed nonnegative smooth test $\chi$ of mass one on the positive box, and its mirror on the other. Write the resulting pairing as $\langle F^\sharp F\rangle_{\rho,\chi}$. Then
\begin{equation}\label{e:vpositive}
\rho^2\langle F^\sharp F\rangle_{\rho,\chi}
=\pi[G_\chi(\phi,\phi)]+O_*(u^\eta)\ge c R^{-k}>0 .
\end{equation}
Indeed, at the centers the one-derivative and the two-odd-leg normal-ordered terms are orthogonal. With orthonormal one-particle frames their forms are positive multiples of
\[
\left(\int_0^\infty p\,\ee^{-p}\dd p\right)|l|^2,\qquad
\left(\int_0^\infty\ee^{-p}\dd p\right)^2
\sum_{a<b}|f_{ab}|^2 .
\]
The first follows by two derivatives of $-g_0\log|z|$, the second by the ordered determinant of two copies of the positive spinor line in \eqref{e:fermilong} with the adjoint of \eqref{e:segstar}. Restriction to the neutral subspace preserves the lower bound. By continuity on this finite table, averaging on sufficiently small fixed boxes leaves at least half the least eigenvalue. Now apply \eqref{e:vsmooth} and \eqref{e:detect}. The error is smaller than any fixed inverse power of $R$.

\begin{proposition}[The neutral unit eigenspace]\label{p:unitvertex}
In the two neutral rows of weight one, $S$ has no spectrum outside the closed unit disk. Its eigenvalues of modulus one are semisimple. In the positive spin row each corresponding eigenvector $F\ne0$ has
\begin{equation}\label{e:vFF}
C_{FF}(x,y)=\langle F^\sharp(0)F(x,y)\rangle_{\rm pl}
=k_F/\xi^2,\qquad k_F>0
\quad(\xi\ne0).
\end{equation}
The negative row uses $\bar\xi$.
\end{proposition}
\begin{proof}
It suffices to consider $SF=wF$ with $|w|\ge1$, by \eqref{e:vGbounds} and the compactness of the reading. Lemma~\ref{l:loc} and \eqref{e:vpositive} apply. Put $C=C_{FF}$, $\alpha=2-2\log_L|w|$. For sufficiently small $u$, $0<\alpha\le2$. The shift in the mesh index acting on the factors $L/w,L/\bar w$ and a quarter turn give
\[
C(LX)=L^{-\alpha}C(X),\qquad C(y,-x)=-C(x,y).
\]
For $x'=(x-y)/\sqrt2,\ y'=(x+y)/\sqrt2$, the diagonal reflection acts by $z\mapsto-\ii\bar z$, so $\Theta_{\rm d}=\mathcal R\Theta_0$. Since $\Theta_0$ is antilinear, $\mathcal R\Theta_0 F=\Theta_0\mathcal R^{-1}F=-\ii\Theta_0 F$ on the labels of the positive spin row. Its positive kernel is
\[
C_{\rm d}(x',y')=-\ii C\left(\frac{x'+y'}{\sqrt2},
\frac{y'-x'}{\sqrt2}\right).
\]
By \eqref{e:planepos} the two kernels satisfy \eqref{e:fluxpos}. The strict lower bound in \eqref{e:vpositive} excludes the zero case of Lemma~\ref{l:twoangles}. Thus $\alpha=2,\ |w|=1$, and \eqref{e:vFF} holds.

For any positive-side test the square of $\partial_{\bar z}F$ vanishes by \eqref{e:vFF}. The reflected derivative is a constant phase times the same complex derivative of $F^\sharp$, since complex conjugation and time reversal each exchange the two complex derivatives. The Cauchy--Schwarz inequality in \eqref{e:planepos}, first in one frame and then the other, gives $\partial_{\bar z} C_{FG}=\partial_{\bar z} C_{GF}=0$ on the punctured plane for any same-character $G$ with these mixed tests. By the distributional Cauchy--Riemann equation both functions are holomorphic there. Comparing Laurent coefficients with the discrete scaling, only degree $-2$ remains for $G=F$. For a different unit phase $w_G$ the factor is $L^{-2}\bar w w_G$, so $C_{FG}=0$.

If $SG=wG+F$, the inverse powers of this two-dimensional block grow at most linearly and are admissible in \eqref{e:rootseq}. The mixed tests above therefore give
\[
C_{FG}(L\xi)=L^{-2}
(C_{FG}(\xi)+\bar w C_{FF}(\xi))
\quad\Longrightarrow\quad 0=\bar w k_F
\]
by comparison at degree $-2$. This contradicts \eqref{e:vpositive}, completing the proof.
\end{proof}

\subsection{Moving a zero through a configuration of four points}
\begin{lemma}[Holomorphic dependence in the exterior word]\label{l:external}
Let $F$ be as in \eqref{e:vFF}. Take $1\le m\le3$ other neutral even columns with $L^{h_i}T X_i=X_iD_i$, $h_i=0,1$, $\|D_i^{\pm1}\|\le L^\epsilon,\ \epsilon<1/8$, or their mirrors. On the configuration space of distinct points,
\begin{equation}\label{e:fourzero}
D=\partial_{\bar z_0}
\langle F(z_0)X_1(z_1)\cdots X_m(z_m)\rangle_{\rm pl}=0 .
\end{equation}
\end{lemma}
\begin{proof}
The simultaneous positive forms exist by \eqref{e:rootseq}--\eqref{e:planepos}. Indeed the inverse powers at an intermediate level $l$ with starting level $n$ cost $L^{\epsilon\max(l,n)}\le L^{\epsilon l}L^{\epsilon n}$, covered by \eqref{e:firstdef} and \eqref{e:multiweight}. If $z_0$ is strictly above all the other points, put a mirror between the two groups. The reflected square of $\partial_{\bar z_0}F$ vanishes by Proposition~\ref{p:unitvertex}. Cauchy--Schwarz against the reflected outer word gives $D=0$ there.

Let $d$ be any of $e_x,e_y,(e_x+e_y)/\sqrt2,(e_x-e_y)/\sqrt2$. Two groups of tests strictly separated in the $d$-projection can be moved relative to one another along $d$ with real analytic dependence, as long as the gap stays positive. Indeed reflect the lower group to get two positive-side words $U_i$, $i=1,2$, and translate by $sd$ with $T_s$. Locally,
\[
\langle\Theta_d(T_sU_i)\,T_t U_j\rangle_{\rm pl}=K_{ij}(s+t).
\]
Translations of smooth tests give smoothness. For $g=b^*Kb$, the matrices $(g(s_i+s_j))$ are positive. Take a congruence by the finite difference matrix at $s_i=r/2+i\delta$ and let $\delta\to0$. This gives
\[
(g^{(i+j)}(r))_{0\le i,j\le k}\succeq0,\qquad
|g^{(2j+1)}|^2\le g^{(2j)}g^{(2j+2)} .
\]
On a compact subinterval choose a common margin $b_0>0$ and let $M$ bound $g$ on the enlargement. Since all even derivatives are nonnegative, the Taylor remainders after order $2j+1$ at $r\pm b_0$ are nonnegative. Thus
\[
\frac{b_0^{2j}g^{(2j)}(r)}{(2j)!}
\le \frac{g(r+b_0)+g(r-b_0)}{2}\le M,\qquad
|g^{(k)}(r)|\le \sqrt2\,M k! b_0^{-k}.
\]
Polarization proves the assertion also after moving derivatives to the tests. It follows that membership in $\supp D$ is unchanged along such a motion. Indeed a product neighbourhood of vanishing can be chosen small enough to preserve strict separations on the entire compact path. Each translated test pairing then vanishes identically by real analyticity. Inverse translation exhausts the tests in the final boxes.

Fix \(z_1,\ldots,z_m\). If \(g_d=\min_i|d\cdot(z_0-z_i)|>0\), let \(I\) index the external points strictly above \(z_0\) in this projection. For \(|t|<g_d/3\) move \(I\cup\{0\}\) by \(td\), then \(I\) by \(-td\). Both gaps stay positive, with an empty group omitted. The only net change is \(z_0\mapsto z_0+td\). Away from the finitely many intersections of the lines \(d\cdot(z-z_i)=0\) in different directions, two independent motions are available. The support indicator is therefore locally constant on the plane minus finitely many points, hence zero there by connectedness and the initial vanishing. At any remaining intersection distinct from the \(z_i\), each external point excludes at most one direction. Since \(m\le3\), one motion remains and leads out of that finite set. This proves \eqref{e:fourzero} without restricting the distribution to a slice.
\end{proof}

\subsection{A coefficient at a common center}\label{s:commonpole}
We give one construction for the constant coefficient used below and the poles used later. We fix the source of each insertion and test the actual difference of their positions. This choice avoids a derivative of the simple pole in the constant coefficient.

Let $X_1,X_2$ be two ordered vertex inputs of engineering weights $d_1,d_2\in\{0,\tfrac12,1,\tfrac32,2\}$ with
\[
L^{d_1}T X_1=w X_1,\qquad L^{d_2}T X_2=X_2D_2,\qquad
|w|=1,\quad D'=wD_2,\quad \|D'-1\|=O_*(u^2).
\]
Assume that the first position is holomorphic away from the other positions, for the specified class of exterior words $\mathcal E$. All inputs here use \eqref{e:rootseq}, and we use a fixed spin frame in the plane of the two positions. For $p\in\Z_{\ge0}$ define
\begin{equation}\label{e:laurentinput}
\begin{aligned}
H(v,y)&=\langle X_1(y+v)X_2(y)\mathcal E\rangle,&
B_p(y)&=[v^{-p}]H(v,y),\\
h&=d_1+d_2-p,&
\mathcal S_h X&=L^h T X(D')^{-1}.
\end{aligned}
\end{equation}
Here $y$ is a complex center and is kept as a distribution variable. With the opposite chirality use $\bar v$. The full word is even and neutral. The two entries being combined need not be. Let $\chi$ be a smooth radial probability density on a compact annulus of positive inner radius. Write $\beta=\vartheta_\varnothing$, $\delta=L^{-m}$, and let $a$ have law $q_{L^m,\varnothing}$. When the parent spline has positive distance from the exterior positions, for all large $m$ we have
\begin{equation}\label{e:exactann}
\begin{aligned}
\Xi_m&=\delta^p\,\mathbb E_a\int
\beta(r)\chi(v)v^p H(\delta v,\delta(a+r))\,\dd^2v\,\dd^2r\\
&=\mathbb E_a\int\beta(r) B_p(\delta(a+r))\,\dd^2r
=\int\beta(y)B_p(y)\,\dd^2y .
\end{aligned}
\end{equation}
Here is the distributional justification. On a fixed compact subannulus and a compact center box, the separated bound and the product expansion in the next proof imply
\[
|\langle H,B(v)g(y)\rangle|\le C\|B\|_{C^{20}}\|g\|_{C^6}.
\]
For smooth $g$, the distributional Cauchy--Riemann equation gives a holomorphic function $f_g$ of the punctured variable. A small radial probability $\omega$ gives $f_g(z)=\langle H,\omega(v-z)g(y)\rangle$, hence $\sup|f_g|\le C'\|g\|_{C^6}$ on smaller subannuli. Approximation now allows the $C^6$ spline tests $\delta^{-2}\beta(y/\delta-a)$, and the Cauchy bounds hold in the dual norm.

After smearing the other positions the Laurent expansion converges on every smaller closed annulus. The angular integral of $v^{p+q}$ vanishes for every $q\ne-p$. For the last equality \eqref{e:horizref} gives exactly the law $\beta$ for $\delta(a+r)$. These operations are valid on test functions in the center. In particular at $p=0$ the $(\delta v)^{-1}$ term integrates to zero before the common position is moved.

\begin{lemma}\label{l:parent}
Take the exterior splines with supports at positive distance from one another and from the parent spline. For the plane and for the compatible periods on which the stated hypotheses hold, there is one plane input $K_p$, independent of the exterior tests and of the parent scale. If $\mathcal L_m(X)$ inserts the single input $L^{hm}X(D')^{-m}$ with the parent mask and the prescribed exterior splines at level $m$, then
\begin{equation}\label{e:readsource}
\begin{aligned}
\Xi_m&=\mathcal L_m(K_p)+e_m,\qquad
\mathcal L_{m+1}=\mathcal L_m\mathcal S_h+E_{m+1},\\
\|e_m\|+\|E_{m+1}\|&\le C^{m+1}\ee^{-cL^m}.
\end{aligned}
\end{equation}
The character statements and the rotation projection below apply
componentwise to inputs of definite spins $s_1,s_2$. For sums of components,
project the two inputs separately (the vertex transfer commutes with
the lifted rotation) and add the resulting sources by bilinearity.
Holomorphy is only needed for the original full word in \eqref{e:exactann}.
For $v^p$ the character has spin $s_1+s_2-p\bmod4$. For $\bar v^p$ it has spin $s_1+s_2+p\bmod4$.
\end{lemma}
\begin{proof}
In relative mesh units use the test
\[
\Phi(x,y)=\beta(y)\chi(x-y)(x-y)^p
=\sum_\nu c_\nu f_\nu(x)g_\nu(y),\qquad
\sum_\nu |c_\nu|\|f_\nu\|_{C^6}\|g_\nu\|_{C^6}<\infty .
\]
For the expansion use a finite cover by product boxes with disjoint projections in each pair. Expand only the smooth cutoffs times $\chi(x-y)(x-y)^p$ in each larger box and then multiply by $\beta(y)$. Ten derivatives in each variable give summable bounds since $\sum_{k\in\Z^2}(1+|k|)^{-4}<\infty$.

For each product refine on the plane by $l$ levels inside the relative coordinates. Use $X_1w^{-l},X_2D_2^{-l}$ with their engineering weights. Propagate the ordered pair to the parent, keeping every joint component and combining the remaining separate components there, with their original exclusions. Call the result $K_p^{[l]}$, with counting point at the parent. By \eqref{e:firstdef}--\eqref{e:terminal} on the relative plane,
\[
\|K_p^{[l+1]}-K_p^{[l]}\|
\le C_{p,u}\big(L^{-7l/2}+C_1^{l+1}\ee^{-cL^l}\big),\qquad
\|K_p^{[l]}-K_p\|\le C'_{p,u}L^{-7l/2}.
\]
In fact a new starting level has the first cost. Otherwise subtract both complete independent steps on the new layer. The difference connects the two boxes there, giving the second cost. The finitely many initial steps needed to separate the enlarged boxes have bounded norm. The displayed product sum controls the Fourier terms. Rotate about $o=o_\varnothing$. At mesh $b=L^{-l}$ this sends $b(i+o)$ to $b(i'+o)$ with $i'=\mathcal R i+(b^{-1}-1)(1-\mathcal R)o\in\Z^2$. In \eqref{e:splittest} one may use the centered multiplier $[(\ee^{o\cdot D} W_\varnothing(-D))^{-1}]_{<6}$ at $b(i+o)$. Its product with the Taylor translation $\ee^{o\cdot D}$ equals $\Theta$ through degree five, so \eqref{e:multiweight} bounds the change by $O_u(L^{-7l/2})$. This multiplier is rotation invariant. Writing $v'=-\ii v$ gives $v^p=\ii^p(v')^p$ in the rotated test. Thus $\lambda=\ee^{-\ii\pi(s_1+s_2-p)/2}$ is its character including both legs. If choices were made in a decomposition, use $\frac14\sum_{a=0}^3\lambda^{-a}\mathcal R^a K_p$. The fourth powers of $\lambda$ and of the spin lift agree. This projection preserves the comparison below, since the rotated decompositions give the same test after their phases have been removed.

Now place the relative calculation at level $m$ of the full word. With the same parent shift $a$ on both positions the external scale factor is
\[
\delta^p L^{(d_1+d_2)m}w^{-m}D_2^{-m}
= L^{hm}(D')^{-m}.
\]
To compare with the exterior word, retain the entire internal word at each step. Write $D_i$ for the separately propagated two positions on relative mesh $L^{-i}$, $A_i$ for one full ordered plane step down to this mesh. At fixed starting levels $n_1,n_2$ the bound in \eqref{e:firstdef} reads, with $a_{\bf n}=\prod_{b=1,2} L^{n_b/2}\|u_{b,n_b}\|_1$,
\[
\|D_i\|+\ee^{c L^i}\|A_iD_{i+1}-D_i\|\le C^{i+1}a_{\bf n}.
\]
The exponential in this inequality only concerns a connection between the two inner boxes. For $l\ge\max(n_1,n_2)$ use $\|A_i\|\le C$ and
\[
Y_i^{[l]}=A_i\cdots A_{l-1}D_l
=D_i+\sum_{j=i}^{l-1}A_i\cdots A_{j-1}(A_jD_{j+1}-D_j).
\]
After both starting-level sums and the Fourier sum, $\|Y_i^{[l]}\|\le C_1^{i+1}$ in the stronger norm by \eqref{e:multiweight}. Carry all the mask labels through these sums. Write $J$ for the final merger, $\mathcal P_{m,i}$ for insertion of the whole inner word alongside the exterior entries at level $m+i$. Then $K_p^{[l]}=JY_0^{[l]}$ and
\begin{equation}\label{e:inout}
\begin{aligned}
\mathcal P_{m,l}Y_l^{[l]}-\mathcal L_m K_p^{[l]}
&= (\mathcal P_{m,0}-\mathcal L_m J)Y_0^{[l]}\\
&\quad+\sum_{i=0}^{l-1}
(\mathcal P_{m,i+1}-\mathcal P_{m,i}A_i)Y_{i+1}^{[l]} .
\end{aligned}
\end{equation}
Each difference at $i$, including the first one at $i=0$, requires a connection or exclusion involving an exterior box, or a failed periodic comparison. Even a connection of two exterior boxes costs a path of length at least $c L^{m+i}$ by the support separation. Apply the periodic comparison after \eqref{e:terminal} once at this difference. The powers of the exterior columns run only to this step. Thus the norm of \eqref{e:inout} is bounded by
\[
C_2^{m+1}\sum_{i\ge0} C_3^{i+1}\ee^{-c L^{m+i}}
\le C_2^{m+1}\ee^{-c L^m/2}\sum_{i\ge0} C_3^{i+1}\ee^{-c L^i/2}.
\]
Let $l\to\infty$ for fixed $m$ to obtain the first equality of \eqref{e:readsource}. For $\mathcal L_{m+1}$ only one step is needed. Compose the masks by \eqref{e:horizref} while keeping the original exclusions. The internal step gives $\mathcal S_h$, and the preceding bound at $i=0$ gives the estimate for $E_{m+1}$.
\end{proof}

\begin{lemma}\label{l:onepole}
Assume that the essential spectral radius of $\mathcal S_h$ is less than one and that the readings $\lim_m\mathcal L_m(X)$, as the exterior tests and starting splines vary, separate $\ker(1-\mathcal S_h)$. Then
\begin{equation}\label{e:onepole}
Z_p=\lim_{z\to1}(1-z)(1-z\mathcal S_h)^{-1}K_p,\qquad
\mathcal S_h Z_p=Z_p,\qquad
B_p(y)=\langle Z_p(y)\mathcal E\rangle .
\end{equation}
The last equality is distributional, and $Z_p$ is unique in the fixed space.
\end{lemma}
\begin{proof}
Let $\Gamma(z)=\mathcal L_0+\sum_{m>0}z^m E_m$ and $e(z)=\sum_{m\ge0}z^m e_m$, modifying finitely many initial error terms if needed. Both series are entire by \eqref{e:readsource}. Near zero,
\begin{equation}\label{e:abelrow}
\sum_{m\ge0} z^m\Xi_m
=\Gamma(z)(1-z\mathcal S_h)^{-1}K_p+e(z).
\end{equation}
The left side is a polynomial plus $z^{m_0}(1-z)^{-1}\int\beta B_p$ by \eqref{e:exactann}. The right side continues meromorphically through the closed unit disk by the finite-dimensional spectral decomposition outside the essential disk. Suppose the vector $(1-z\mathcal S_h)^{-1}K_p$ has a pole of order $r\ge2$ at $z=1$, with leading coefficient $X\ne0$. Multiplication by $1-z\mathcal S_h$ and comparison in \eqref{e:abelrow} yield
\[
\mathcal S_h X=X,\qquad
0=\Gamma(1)X=\mathcal L_0(X)+\sum_{m>0}E_m X
=\lim_m\mathcal L_m(X).
\]
The same $K_p$ is used for all these tests. A change of parent by $l$ levels introduces $L^{hl}(D')^{-l}$ on the input, which commutes with the right action of $(D')^{-1}$. Separation thus gives $X=0$, a contradiction. Taking the coefficient of $(1-z)^{-1}$ now gives \eqref{e:onepole} on all splines. Here $h=d_1+d_2-p\le4$ may lie outside $[0,2]$.
By \eqref{e:anchortransfer} and the fixed equation, $F_i=Z_p(D')^{-i}$
satisfies \eqref{e:rootseq}, since $\|(D')^{-1}\|\le L^{1/4}$ for small $u$.
The scalar identity preceding \eqref{e:splitcost} holds for all $h$.
For $i\ge n$ bound $L^{h(i-n)}$ by $L^{\max(h,0)i}$, keeping the free
estimate for $i<n$. In \eqref{e:multiweight} the new factor is bounded by
$CL^{-(6-h-1/2)n}\|\phi\|_{C^6}$ with $6-h-1/2\ge3/2$.
With this leg present use $L^{-3j/2}$ for the tail in \eqref{e:multiweight}
and the resulting convergence estimates. For a fixed spline, Fourier
inversion as before \eqref{e:edgeobs} gives an $\ell^1$ difference
$O(B^{h-6})$ between $B^h q_{B,\varnothing}$ and the corrected samples
at relative refinement $B=L^j$. Count it as a term starting at $j$.
Its cost in \eqref{e:multiweight} is $O(B^{h+1/2-6})$.
Thus the single-level readings agree with a continuous functional on
corrected tests. Only now send the initial mesh $b$ to zero. The spline sums
\[
\sum_a\beta(y/b-a)(\Theta(b\partial)\phi)(ba)
\]
converge to $\phi$ in $C^6$. Indeed, for $|\alpha|\le6$, periodizing the
shifted spline gives
\[
\sum_a(\partial^\alpha\beta)(x-a)\ee^{(a-x)\cdot D}
=D^\alpha W_\varnothing(-D)+O(|D|^{|\alpha|+6})
\]
by the zeros of order at least $m_{\rm spl}-1>12$ at the nonzero reciprocal
lattice points. After multiplication by $\Theta(D)$, Taylor expansion
through degree $|\alpha|+5$ gives an $O(b^6)$ error in that derivative.
This proves the identity on all separated smooth tests. Uniqueness follows from the same separation. This calculation controls only the principal part applied to $K_p$.
\end{proof}

Apply the two lemmas with $p=0,\ X_1=F$ of \eqref{e:vFF}, $X_2=Y$ of \eqref{e:YD} and up to two exterior positions as in Lemma~\ref{l:external}. The first variable is holomorphic by \eqref{e:fourzero}. By \eqref{e:vGbounds}, for $m$ as in \eqref{e:vG} the essential norm of $\mathcal S_1^m$ is at most $o(1)\|(wD)^{-m}\|=o(1)$, where $D$ acts on a fixed finite spectral window $V_0$. For a nonzero fixed column $X$ choose a Jordan chain of $wD$ on which it is nonzero. Let $v$ be the first vector on this chain with $Xv\ne0$. Then
\[
S Xv=\lambda Xv,\qquad X(wD)^{-j}v=\lambda^{-j} Xv,\qquad
|\lambda-1|=O_*(u^2).
\]
Use the actual mirror of $Xv$ as one exterior input. Equation \eqref{e:vpositive} detects this eigenvector even for $|\lambda|<1$. Consequently there is a unique column $Z$ satisfying
\begin{equation}\label{e:Zconstant}
SZ=ZwD,\qquad
\langle Z_f(y)\mathcal E\rangle_{\rm pl}
=[v^0]\langle F(y+v)Y_f(y)\mathcal E\rangle_{\rm pl}.
\end{equation}

\subsection{Recovering multiplication by a target function}
Write $b=AF,\ b_Z=AZ,\ \|b\|_\infty=1$, and
\[
M_*=\max(1,\|b_Z\|_{2\to\infty}),\qquad
\phi=Kb,\qquad \Phi=K b_Z .
\]
Use \eqref{e:vsmooth} on $F,Z/M_*$, by homogeneity also for a column of norm less than one. We show
\begin{equation}\label{e:bf}
M_*=O_*(1),\qquad
\|b_Z f-f b\|_2\le CR^k u^\eta\|f\|_2
\quad(f\in V_0,\ \eta>0).
\end{equation}
Choose small disks centered at $(0,\pm1/2)$ and a smooth radial probability density $\omega$ about the positive center. Use a second radial probability density $\chi$ on an annulus sufficiently small that both positions stay in the positive disk. With $\rho$ as in \eqref{e:detect} set
\[
\begin{aligned}
A_f&=\rho\int\omega(y) Z_f(\rho y)\,\dd^2y,\\
P_f&=\rho\int\omega(y)\chi(v) F(\rho(y+v))Y_f(\rho y)
\,\dd^2y\dd^2v .
\end{aligned}
\]
For $\mathcal B(U,V)=\langle\Theta U\,V\rangle_{\rm pl}$, the two substitutions in \eqref{e:Zconstant} use at most two exterior positions each. Hence
\begin{equation}\label{e:threeB}
\mathcal B(A_g,A_f)=\mathcal B(A_g,P_f)=\mathcal B(P_g,P_f).
\end{equation}
Denote by $(\,\cdot\,,\,\cdot\,)_1$ the free mirror inner product at unit separation integrated over $M$. Its norm is equivalent to $L^2$ by the two types in \eqref{e:vpositive}. For $\|f\|_2,\|g\|_2\le1$, equation \eqref{e:detect} gives
\[
\begin{aligned}
\mathcal B(A_g,A_f)&=(\Phi g,\Phi f)_1+O_*(u^{\eta_0})M_*^2,\\
\mathcal B(A_g,P_f)&=(\Phi g,f\phi)_1+O_*(u^{\eta_0})M_*,\\
\mathcal B(P_g,P_f)&=(g\phi,f\phi)_1+O_*(u^{\eta_0}).
\end{aligned}
\]
Indeed the frozen scalar has no free legs. The cross kernel is holomorphic in the position on one disk and antiholomorphic in the reflected coordinate on the other, with no singularity between the disks. Each relative radial average, followed by each center average, gives precisely the value at the centers.

Take $g=f$ and the real part of the first line minus twice the second plus the third. By \eqref{e:threeB},
\[
\begin{aligned}
\|\Phi f-f\phi\|_1^2
&= \Re\big(\mathcal B(A_f,A_f)-2\mathcal B(A_f,P_f)
+\mathcal B(P_f,P_f)\big)+O_*(u^{\eta_0})M_*^2\\
&= O_*(u^{\eta_0})M_*^2 .
\end{aligned}
\]
For $M_*>1$, take the supremum and use \eqref{e:vsmooth} on $Z/M_*$. Since $\|\phi\|_\infty\le2$,
\[
cR^{-k}M_*\le\sup_{\|f\|_2=1}\|\Phi f\|_1
\le C+ C'R^{k'}u^{\eta_0/2}M_* .
\]
Absorb the last term and return to $b_Z,b$ by \eqref{e:vsmooth}. This proves \eqref{e:bf}.

\subsection{Passage to the weak derivative}
Use $X=F,Z$, $a=AX$ and their corresponding $D_X$. By \eqref{e:vGbounds}, \eqref{e:vcolumn}, \eqref{e:vsmooth} and \eqref{e:bf},
\[
\begin{aligned}
BX-a&=(B-A)X=O_*(u),\\
Ca&=a(D_X-1)+O_*(u^3).
\end{aligned}
\]
By \eqref{e:critheat} and \eqref{e:commonV}, with $R_0'=\mathcal E-u^2V_u$,
\[
\|R_0'a\|_\infty\le CR^k\big(u\|a-Ka\|_\infty+
u^{7/3}|Ka|_2\big)=O_*(u^{7/3}).
\]
Use the two bounds
\[
0\le\lambda-u^{-2}(1-\ee^{-u^2\lambda})
\le \min\{\lambda,u^2\lambda^2/2\}\qquad(\lambda\ge0).
\]
Apply the first to $a-Ka$ and the second to $Ka$. The spectral theorem gives
\[
\big\|\big(H_E-u^{-2}(1-K)\big)a\big\|_{H^{-2}}
\le \|a-Ka\|_2+\tfrac12 u^2\|Ka\|_{H^2}=O_*(u^2),
\]
where the Sobolev scale is defined by $1+H_E$. Put $\kappa=(\log L)/(4\pi)$, $H_M=\kappa\Delta_M$ and $a_u=(w-1)/u^2$. Since $D-1=-u^2 H_M|_{V_0}+O_*(u^{2+1/3})$ by \eqref{e:YD}, in $H^{-2}$ we have
\begin{equation}\label{e:weakV}
\begin{aligned}
-H_E b+V_u b&=a_u b+O_*(u^{1/3}),\\
-H_E b_Z f+V_u b_Z f
&=a_u b_Z f-w b_Z H_M f+O_*(u^{1/3})\|f\|_2.
\end{aligned}
\end{equation}
Now replace $b_Z f,b_Z H_M f$ by $fb,(H_M f)b$ using \eqref{e:bf}. This costs $O_*(u^\eta)\|f\|_2$ in a possibly smaller exponent, since $H_M V_0\subset V_0$, $H_E:L^2\to H^{-2}$ is bounded and $V_u$ multiplies the $L^2$ error. Replace $w$ by one in the last product. Subtract $f$ times the first equation. Both $V_u$ and $a_u$ cancel, giving
\begin{equation}\label{e:gradB}
-2\kappa\nabla_{\operatorname{grad} f} b
=H_E(fb)-f H_E b-(H_M f)b
=O_*(u^\eta)\|f\|_2\quad\text{in } H^{-2}.
\end{equation}
The first equality is the product rule for the nonnegative connection Laplacian, extended by smooth approximation. The projected connection on the tangent bundle is the Levi--Civita connection of the given isometric embedding. The complex projections are parallel because $\nabla J_M=0$. Thus the connection in this equation is the one induced by the target metric.

Choose finitely many cutoff coordinate functions whose gradients span on a smaller cover. By smooth spectral approximation on the compact target we can choose a single fixed $V_0$ and $f_i\in V_0$ retaining this property. Set $X_i=\operatorname{grad}f_i$, $P=\sum_i X_i\otimes X_i^\flat$. Then $P^{-1}$ is smooth and
\[
\nabla_Y\phi=\sum_i\ip{X_i}{P^{-1}Y}\nabla_{X_i}\phi,\qquad
\|\nabla\phi\|_{H^{-2}}\le CR^k u^\eta .
\]
Here we used $\|\phi-b\|_2=O_*(u^2)$ from \eqref{e:vsmooth}. Write $G=(\nabla^*\nabla)^\dagger$ for the inverse off the parallel sections and $\pi_{\rm par}$ for their projection. Elliptic regularity gives
\[
\begin{aligned}
\|\phi-\pi_{\rm par}\phi\|_2^2
&=\ip{\nabla\phi}{\nabla G\phi}
\le \|\nabla\phi\|_{H^{-2}}\|\nabla G\phi\|_{H^2}\\
&\le C\|\nabla\phi\|_{H^{-2}}\|\phi\|_{H^1}=O_*(u^\eta).
\end{aligned}
\]
If $s=\|\phi-\pi_{\rm par}\phi\|_\infty$, the left side is at least $c s^2\min(1,s/(1+\|\nabla\phi\|_\infty))^{2n}$. Returning to $b$ proves
\begin{equation}\label{e:parallelb}
\|b-\pi_{\rm par} b\|_\infty=O_*(u^{\eta'})
\qquad(\eta'>0).
\end{equation}

\subsection{The two actual vertex currents}
On a nonflat irreducible factor the restricted holonomy is $\mathrm{SU}(n)$ or $\mathrm{Sp}(n/2)$. The tangent representation has no fixed covector and is irreducible over $\C$. In the neutral odd bilinears the invariant endomorphisms are precisely the scalars by Schur's lemma. The symplectic pairing of two like charges is outside this column. Thus \eqref{e:parallelb} makes $F\mapsto\pi_{\rm par}AF$ injective on each unit eigenspace, whose dimension is at most one.

If there were two phases, first choose the phases of the two normalized parallel projections to agree. By \eqref{e:detect} and \eqref{e:parallelb} the mixed mirror pairing on the small disks of \eqref{e:vpositive} would have modulus bounded below by a positive constant after multiplication by $\rho^2$. The Laurent comparison in Proposition~\ref{p:unitvertex} makes it zero. Thus there is at most one phase. For the pairing of the same eigenvector without reflection the two free odd contractions of the identity endomorphism have coefficient proportional to $\Tr(1_E^{\rm tan})=n$, where $1_E^{\rm tan}$ denotes the identity of $T^{1,0}M$. More explicitly the contraction of $\sum_i:\bar\psi_i\psi_i:$ with itself, with the free lines normalized to $1/z$, gives $\sum_{i,j}\delta_{ij}\delta_{ji}/z^2=n/z^2$. The actual pairing is therefore nonzero by \eqref{e:detect}. It is holomorphic by Lemma~\ref{l:external}, and its scaling factor is $L^{-2}w^2$. Laurent comparison forces $w^2=1$, so $w=1$ by Lemma~\ref{l:loc}. The argument in the other row uses the conjugate coordinate.

The two spectral projections, possibly zero at this point, satisfy for fixed $u$
\begin{equation}\label{e:vertexp}
S_\pm^i=\Pi_\pm+O_u(\theta^i),\qquad
S_\pm\Pi_\pm=\Pi_\pm,\quad
\operatorname{rank}\Pi_\pm\le1,\quad \theta<1 .
\end{equation}
Indeed the spectral radius off the semisimple unit space is strictly less than one. The following argument determines both ranks and the physical normalization.

\step{Removing a decaying input}
Use the stronger norm reserved for the first connection. For a root $Y$ with its own mask and engineering factor write $b_i=\|S^iY\|$, $\sup_i b_i<\infty$. Place $Y$ at the finest level $j$ in a separated word. For fixed starting levels $n_a$ of \eqref{e:splitcost}, if the first connection, contact or period difference occurs at level $l$ on the way down, then the contribution is bounded by
\begin{equation}\label{e:decaying}
C^{l+1}L^{l(\sum h_a+r/4)}
\ee^{-c d_0 L^{l-1}/Q}\, b_{j-\max(l,n_1)} A_{\mathbf n},
\end{equation}
where $d_0>0$ is the initial separation and the other entries are bounded powers or satisfy \eqref{e:rootseq}. Indeed, before taking norms sum the independent child positions. This gives $S^{j-l}Y$ at $l\ge n_1$, and $S^{j-n_1}Y$ followed by free propagation for $l<n_1$. At that first connection use \eqref{e:firstdef}, or \eqref{e:modR} in an integrated word with $J$, including all simultaneous outputs. The remaining levels cost at most $C^{l+1}$. At the terminal term use $Cb_{j-n_1}A_{\mathbf n}$. A mismatch already present in the initial lift need not have a factor $b_i$. It contributes $C^{j+1}L^{j\sum h_a}\ee^{-cP_j/Q}\prod_a\|u_{a,n_a}\|_1$.

The bound is summable in $l,\mathbf n$. Thus $b_i\to0$ forces the word to tend to zero.
For raw point sampling take $h=L^{-j}$ and first change the test in \eqref{e:splittest} to $f_h=[W_S(-h\partial)]_{<6}f$. The constant term of $W_S$ is one. On a fixed test box,
\begin{equation}\label{e:rawvertex}
\begin{aligned}
\|f_h-f\|_{C^6}&\le Ch\|f\|_{C^{11}},\\
h^{2-h_a}\sum_b\big|(\Theta(h\partial)f_h-f)(hb)\big|
&\le C h^{-h_a}\sum_{r=6}^{10}h^r\|f\|_{C^r}
\le C' h^{6-h_a}\|f\|_{C^{10}}.
\end{aligned}
\end{equation}
Indeed the product of the two degree-five polynomials equals one through degree five. The first error tends to zero by the uniform $C^6$ bound. We charge the second as an increment starting at $j$, with cost $O(h^{6-h_a-1/2})$ by \eqref{e:multiweight}. The argument also applies to translated test boxes.

\step{Changing the sampling point}
Put $R_\nu=J^0_\nu$ and $R_\nu^{\rm v}(i)=(R_\nu(i)+R_\nu(i-e_\nu))/2$. By \eqref{e:Jreal}, $R-J\in\mathcal Z$ has decaying powers in the edge mask. Expand $R=J+(R-J)$ before applying \eqref{e:decaying}. Thus $R$ and $J$ have identical separated limits. In each actual word, before the first transfer and with $o=(-1/2,-1/2)$, changing the summation index gives
\[
\begin{aligned}
h\sum_i f(h(i+o))R_\nu^{\rm v}(i)
&=h\sum_i f_{h,\nu}(hi)R_\nu(i),\\
f_{h,\nu}(x)&=\tfrac12\big(f(x+ho)+f(x+h(o+e_\nu))\big),\\
\|f_{h,\nu}-f(\cdot+h o_{\{\nu\}})\|_{C^{12}}
&\le \tfrac18 h^2\|f\|_{C^{14}} .
\end{aligned}
\]
In the change of index keep the original physical supports and omissions. Then register $D_\varnothing(i)$ by the simultaneous collection following \eqref{e:forget}. The component with one letter gives the specified vertex input. A joint component at this first collection connects two boxes. Its cost is at most $C^{j+1}L^{j\sum h_a}\exp(-c d_0 L^j/Q)$ by \eqref{e:firstdef}, hence tends to zero. This also applies to the change of index at several positions at once. The last bound follows by expanding at $x+h(o+e_\nu/2)$. The uniform test bound from \eqref{e:decaying} allows the change in the limit. Now use \eqref{e:vertexp} and \eqref{e:decaying} with the vertex mask on the two spin combinations. We obtain the representatives
\begin{equation}\label{e:jvertices}
\begin{aligned}
j&=-\pi\ii\,\Pi_+(R_1^{\rm v}-\ii R_2^{\rm v}),&
\bar j&=\pi\ii\,\Pi_-(R_1^{\rm v}+\ii R_2^{\rm v}),\\
\langle j(z)j(0)\rangle_{\rm pl}&=k_{\rm e}/z^2,&
\langle\bar j(z)\bar j(0)\rangle_{\rm pl}&=k_{\rm e}/\bar z^2,\qquad
\langle j(z)\bar j(0)\rangle_{\rm pl}=0 .
\end{aligned}
\end{equation}
Under a clockwise quarter turn, averaging the two edges about the vertex cancels the index shift from reversing one edge. Thus $R_1^{\rm v}\mapsto-R_2^{\rm v}$ and $R_2^{\rm v}\mapsto R_1^{\rm v}$, with the vertices transported. The signs use $U^1=J_2,\ U^2=-J_1$ in \eqref{e:chiralcomb}. The second line follows from \eqref{e:twoaxes} and forces $\operatorname{rank}\Pi_\pm=1$. In particular $L T j=j,\ LT\bar j=\bar j$. For the parallel normalization choose $j_*,\bar j_*$ on these lines by fixing their nonzero parallel projections. Write
\begin{equation}\label{e:jstar}
j=-\pi\ii d_L j_*,\qquad \bar j=\pi\ii d_R\bar j_*,
\qquad d_Ld_R\ne0 .
\end{equation}
The coefficients here still have to be identified. The two sampling changes hold also in the unnormalized twisted words, using \eqref{e:decaying} with the indicated short lifts and then Section~\ref{s:roll} at fixed $u$. For this last application a fixed bound $C_u$ suffices in the iteration at large levels, by the exponential period error. Holomorphicity in such words will be established separately.

\section{Local supercharge contours}\label{s:oddcontour}
\subsection{The output on a single axis}
Start on a lattice periodic in both spin directions. Use the ordered coordinates of \eqref{e:ordered}, and write $\mathfrak d=\sum_j\mathfrak d_j$ for the field part of the differential in these coordinates. Take one of $\alpha=a,b,\tilde a,\tilde b$ and set all the other parameters equal to zero, retaining terms through $\alpha^2$. This substitution commutes with the differential since both $ab$ and $\tilde a\tilde b$ vanish. Put $P_\alpha=c_\Lambda^{-1}R_h|_\alpha$ using the actual $h$ in \eqref{e:physicalroot}. By \eqref{e:chain} and \eqref{e:physicalroot},
\begin{equation}\label{e:axisphys}
P_\alpha Z_{{\rm f},\alpha}=Z_{{\rm c},\alpha},\qquad
\mathfrak d Z_{{\rm c},\alpha}=0,\qquad
[\mathfrak d,P_\alpha]=0\pmod{\alpha^3}.
\end{equation}
For a mixed coefficient such as $ab$, the term $d_C c$ must be taken before discarding translation parameters. We will return to it. Write
\[
Z_{s,\alpha}=X_s+\alpha\sigma_s+\alpha^2\zeta_s\quad(s={\rm f},{\rm c}),
\qquad H_+|_\alpha=\alpha k+\alpha^2 k'.
\]
On either lattice let $Z^0(K)$ denote the density at zero parameters as a function of the activity, with the same scalar normalization as $Z_{s,\alpha}$. Expand the activity and the explicit reference exponent of \eqref{e:curvedV} separately,
\[
K(\alpha)=K_0+\alpha K_1+\alpha^2K_2,\qquad
V_*(\alpha)=\alpha V_1+\alpha^2 V_2\pmod{\alpha^3}.
\]
With primes denoting variations at $K_0$, multiplication in the ordered coordinates gives
\begin{equation}\label{e:axisreference}
\begin{aligned}
X&=Z^0(K_0),&
\sigma&=(Z^0)'K_1+V_1 X,\\
\zeta&=(Z^0)'K_2+\tfrac12 (Z^0)''(K_1,K_1)
+V_1 (Z^0)'K_1
+(V_2+\tfrac12 V_1^2)X .
\end{aligned}
\end{equation}
Here $\sigma$ has one multivector leg, $k$ two. The coefficient $k$ is taken after all substitutions at the coarse end. Write $P_0=c_\Lambda^{-1}\varphi_V^*\mathcal R_{\rm aff}$ for the physical map on the multivector densities without parameter rescaling. Put $C_l=[\mathfrak d,\mu_l]_{\rm gr}$.
\[
Z_{{\rm c},\alpha}
=\big(1-\alpha C_k+\alpha^2(C_k^2/2-C_{k'})\big)
P_0\big(X_{\rm f}+\sqrt L\alpha\sigma_{\rm f}+L\alpha^2\zeta_{\rm f}\big).
\]
Only the fine input contributes the rescaling. Since $\mathfrak d P_0=P_0\mathfrak d$ and every coefficient is closed, we obtain
\begin{equation}\label{e:axissigma}
\begin{aligned}
X_{\rm c}&=P_0X_{\rm f},\qquad
\sigma_{\rm c}=\sqrt L P_0\sigma_{\rm f}-\mathfrak d(kX_{\rm c}),\\
\zeta_{\rm c}&=L P_0\zeta_{\rm f}
-\mathfrak d\big(\sqrt L kP_0\sigma_{\rm f}
+k'X_{\rm c}-k\mathfrak d(kX_{\rm c})/2\big).
\end{aligned}
\end{equation}

Let $\Pi_i^s$ select a leg at $i$ on lattice $s$, and put $V_i^s=\mathfrak d_i\sigma_s$. Define
\begin{equation}\label{e:axismatrix}
\begin{aligned}
T_{ji}&=\sqrt L\,\mathfrak d(\Pi_j^{\rm c} P_0\Pi_i^{\rm f}\sigma_{\rm f}),
& A_{jr}&=-\mathfrak d_j\mathfrak d_r(kX_{\rm c}),\\
\sum_j T_{ji}&=\sqrt L P_0 V_i^{\rm f},&
V_j^{\rm c}&=\sum_i T_{ji}+\sum_r A_{jr}.
\end{aligned}
\end{equation}
The column sum follows by moving the differential through the affine pullback of a test form and the change of variables. This is a weak identity in the fine variables. The row sum follows from \eqref{e:axissigma}. Since $\mathfrak d_j\mathfrak d_r=-\mathfrak d_r\mathfrak d_j$, we have $A_{jr}=-A_{rj}$ and $A_{jj}=0$, including when several field types are present at the same site.

Let $\gamma(j,a)$ be the path of \eqref{e:edge0} in one-form coordinates, so $\delta\gamma(j,a)=\id_j-\id_a$. Write $\mathscr E=L^{5/2}T_{\rm top}$, $\mathscr P=L^{3/2}T_{\rm edge}$ with unscaled top and edge transfers. Set
\begin{equation}\label{e:Cnatural}
[C^\natural]=\sum_{j,i,a}p_{ai}\gamma(j,a)T_{ji}
+\tfrac12\sum_{j,r}\gamma(j,r)A_{jr}.
\end{equation}
The two endpoints of the last term together contribute $\tfrac12\sum_r(A_{jr}-A_{rj})=\sum_r A_{jr}$. By \eqref{e:axismatrix} and \eqref{e:root-mask},
\begin{equation}\label{e:Vnatural}
\begin{aligned}
\delta[C^\natural]_j
&= V_j^{\rm c}-\sqrt L\sum_i p_{ji}P_0 V_i^{\rm f}
=((1-\mathscr E)V)_j,\\
\sum_j V_j&=0,\qquad \delta\mathscr P=\mathscr E\delta
\quad\text{on densities}.
\end{aligned}
\end{equation}
The second line uses the first-order coefficient of \eqref{e:axisphys}. The factor $L^2$ is already in $p_{ji}$.

For later simultaneous insertions fix representatives now. With $\xi=(Y,\psi)$ at the output, set
\[
\begin{gathered}
P=1+\partial_Y V_b,\quad N=1+V_{\rm f},\quad
W\dot Y=(\partial_{\dot Y}V_{\rm f})\psi,\qquad
M=\dd\varphi_V=\begin{pmatrix}P&0\\W&N\end{pmatrix},\\
M^{-1}=\begin{pmatrix}
P^{-1}&0\\-N^{-1}WP^{-1}&N^{-1}
\end{pmatrix},\qquad
\mathcal K(\xi,z)=c_\Lambda^{-1}\operatorname{Ber}M(\xi)\,
K_{\rm aff}(\varphi_V(\xi),z).
\end{gathered}
\]
In the first term of \eqref{e:Cnatural} insert the coefficient $\sqrt L(M^{-1}B_{\rm aff})_{ji}\sigma_{{\rm f},i}$ in this kernel, with $B_{\rm aff}$ the derivative of the affine substitution. In the second term insert $X_{\rm f}$ in the same kernel and multiply by $k(\xi)$ on the left. Contract the specified legs before taking the full output derivatives. Moving the second contraction past the first derivative with its graded sign gives the form
\begin{equation}\label{e:outerC}
[C^\natural_e]=\sum_b\partial_{\xi_b}K^1_{e,b}
+\sum_{b,d}\partial_{\xi_b}\partial_{\xi_d}K^2_{e,b,d}.
\end{equation}
Here $K^1,K^2$ include the fine integration and the signed path factors of \eqref{e:Cnatural}. In particular the derivatives act on $M^{-1}$, the Berezinian and all cutoffs. A cutoff hit twice contributes its second derivative. The ordinary kernel vanishes in an open strip at the ball boundary, so no boundary distribution occurs.

Only after differentiating collect the actual activities. For $T_{ji}$ the affine step has bounded range and each Neumann path connects its endpoint to $j$. The choice of $a$ has mass one. For $A_{jr}$ both positions lie in one summand of $k$. A fixed edge on the selected path therefore costs the polynomial preceding \eqref{e:jointest}. The ordinary differentiated factors are bounded by the moments of \eqref{e:score} and the terminal derivatives in Proposition~\ref{p:sums}, the odd ones by the ordered exterior bound. Use the full differentiated factor at a witness and retain the other undifferentiated exclusions. The tree bound with these finitely many prescribed factors gives a representative $F$ of $V$ from the row of \eqref{e:axismatrix}, and
\[
\|F\|_{++}+\|C^\natural\|_{++}\le C_u,\qquad
\|\text{periodic value minus short lift}\|_+
\le C_u\ee^{-c_u d/Q}
\]
at distance $d$ from a lift boundary. The second estimate uses the length margin once on the unmatched path. At this point the divergence equations concern only densities.

\subsection{An edge representative at every step}
We solve for a primitive on the same family of periods. The distinction between equality of densities and equality of representatives will matter in products. Write $P=\mathscr P^m,\ E=\mathscr E^m$ for one step count $m$ of Proposition~\ref{p:cellG}. At fixed $u$ the following maps are bounded in one common weighted norm. For $\varepsilon_u=o(1)$ they satisfy
\begin{equation}\label{e:oddpair}
\begin{aligned}
\sum_i[G]_i=0\ &\Longrightarrow\
[N G]=\delta[A G],\quad
\|E G-N G\|\le\varepsilon_u\|G\|,\\
\delta[B]=[H]\ &\Longrightarrow\
[M B]=\delta[D'B],\quad
\|P B-M B\|\le\varepsilon_u\|B\|+C_u\|H\|.
\end{aligned}
\end{equation}
In the first row $G$ is a top insertion. In the second $B$ is an edge insertion. We explain how to obtain the two bounds together.

Regard the physical odd rows as the coefficients of one supercharge parameter, with no dual leg. The factor $\sqrt L$ is thus already counted in the grading of \eqref{e:cell-inv}. Their effective field weights are $5/2,3/2$ in form degrees two and one. All monomials have an unrestricted odd leg. In addition to \eqref{e:horiz}, the proof of Lemma~\ref{l:horiz} gives
\[
1=\mathrm d_u J_u+\Pi_{1,u}\quad\text{on top forms},
\qquad 1=\mathrm d_u j_u+J_u\mathrm d_u
\quad\text{on one-forms}.
\]
Indeed $j_u$ sums the primitives removed in increasing order of leg number. The remainder belongs to $H_1$, on which $J_u\mathrm d_u=1$. Both operations preserve the field weight minus the form degree when the degree shift in the input and output is included. Thus the dilation $\mathsf D_{L^m}$ in \eqref{e:true-read} gives the same factor on adjacent entries.

For top forms multiply $G$ by $\alpha$, sum over the original anchors and take the coefficient of $\alpha$ in the variation on large trivial periods. Since the input has no constant term, only the physical background survives. Thus $\sum_i[G]_i=0$ gives $[\alpha]\Omega_m(\alpha G)=0$ in \eqref{e:true-read}. Consequently the part $\Pi_{1,u}$ of the rescaled central reading is $O_*(u)\|G_c\|+O_*(1)\|G_n\|$, with subscripts for central and remaining inputs. On central edge inputs take the anchored difference as in Lemma~\ref{l:closedflux}, now retaining the full odd table. The part $J_u\mathrm d_u$ of the rescaled reading has norm at most
\[
O_*(u^\alpha)\|B_c\|+O_*(1)\|B_n\|+C_u\|H\|.
\]
Indeed the true reading of the difference is the reading of $H$, and \eqref{e:horizd} identifies its leading jet with $\mathrm d_u$ applied to the edge table. The finite scaled derivatives in $J_u$ are bounded by \eqref{e:extractnorm} and \eqref{e:true-read}.

Lift $J_u$ of the rescaled top reading and $j_u$ of the rescaled edge reading by the respective multipliers. This defines $A,D'$. To define $N,M$, first lift their horizontal derivatives. By \eqref{e:divW} the difference from the adjacent multiplier difference is supported where a protection fails. Collect it with the witness as in \eqref{e:cellvert}, at cost $O_*(\ee^{-cR^2})$, with its original signs. This gives the density equalities in \eqref{e:oddpair}. In the order central, noncentral, the bounds of \eqref{e:cell-inv} now read
\[
\binom{\|Y_c\|}{\|Y_n\|}
\le
\begin{pmatrix}
\gamma_u & CR^p\\
CR^p u^\alpha & \gamma_u
\end{pmatrix}
\binom{\|X_c\|}{\|X_n\|}+\binom{C_u h}{0},\qquad
\gamma_u=o(1).
\]
Here $(X,Y,h)=(G,EG-NG,0)$ or $(B,PB-MB,\|H\|)$. The primitive is determined by $X_c$ alone, so $h$ occurs only in estimating the remaining central table. For fixed $p'>p+2$ the norm $\|X_c\|+R^{p'}\|X_n\|$ gives the homogeneous bound
\[
\gamma_u+C(R^{p-p'}+R^{p+p'}u^\alpha)=o(1).
\]
The period difference block in \eqref{e:cell-inv} absorbs the same fixed power of $R$. This proves \eqref{e:oddpair}.

Starting from \eqref{e:Vnatural} put
\begin{equation}\label{e:oddrec}
\begin{aligned}
F_0&=F,& B_0&=\sum_{i<m}\mathscr P^i C^\natural,\\
F_{j+1}&=EF_j-NF_j,&
B_{j+1}&=PB_j-MB_j-(1-P)AF_j .
\end{aligned}
\end{equation}
The sum of the densities of $F_j$ remains zero, since $E$ preserves that condition and $NF_j$ is a difference. The base identity $\delta[B_0]=(1-E)[F_0]$ telescopes. Inductively
\[
\begin{aligned}
\delta[B_{j+1}]&=E(1-E)[F_j]-(1-E)[NF_j]
=(1-E)[F_{j+1}],\\
\|F_{j+1}\|&\le\tfrac12\|F_j\|,\qquad
\|B_{j+1}\|\le\tfrac12\|B_j\|+C_u\|F_j\|.
\end{aligned}
\]
For the last bound use $H=(1-E)F_j$ in \eqref{e:oddpair}. Thus $\|F_j\|+\|B_j\|\le C_u(1+j)2^{-j}$. Set $J'=\sum_{j\ge0}(B_j+AF_j)$, $K'=\sum_{j\ge0}D'B_j$. By \eqref{e:oddrec},
\[
\begin{aligned}
\delta[J']&=\sum_j\big([F_j]-[F_{j+1}]\big)=V,\\
(1-P)[J']&=\sum_j\big([B_j]-[B_{j+1}]-[MB_j]\big)
=[B_0]-\delta[K'] .
\end{aligned}
\]
Use the original shifted anchors to form $\delta K'$ on representatives. Then $B'=B_0-\delta K'-(1-P)J'$ represents zero at each position. On this invariant subspace $\|P\|\le\theta_u<1$ by \eqref{e:cell-inv}. Define
\[
J_0=J'+\sum_{i\ge0}P^iB',\qquad
J_{i+1}=\mathscr P J_i+C^\natural,\qquad
U_\alpha=\frac1m\sum_{i<m}J_i,\qquad K_\alpha=K'/m .
\]
Now $[J_0]=[J']$ and $(1-P)J_0=B_0-\delta K'$ on representatives. In particular $J_m=J_0+\delta K'$. Equation \eqref{e:Vnatural} gives $\delta[J_{i+1}]=\mathscr E V+(1-\mathscr E)V=V$. Summing the recursion gives
\begin{equation}\label{e:Uactual}
\delta[U_\alpha]=V,\qquad
(1-\mathscr P)U_\alpha=C^\natural-\delta K_\alpha .
\end{equation}
The second equality holds on representatives. We keep these choices in all further products. For any scalar test $f$,
\[
\sum_e(\delta^{\rm t} f)_e(\delta K_\alpha)_e
=\sum_i f_i(\delta^2K_\alpha)_i=0
\]
even with further specified inputs, by the original exclusion rule at each shifted anchor.

\subsection{Several contours in one integral}
Choose a disk function $f$ equal to one near its center box and zero outside a larger box, in one lift. At $B=L^m$ put
\begin{equation}\label{e:Qcircle}
f^{[m]}(i)=B^2\sum_a q_{B,\{1,2\}}(i-Ba)f(a),\qquad
\mathcal Q_{\alpha,m}(f)
=-B^{1/2}\sum_e(\delta^{\rm t} f^{[m]})_e (U_\alpha)_e .
\end{equation}
Use up to four such ordered insertions, with the varying regions separated from one another and from all marked boxes, allowing nested interiors. Include the cumulative mask offsets in the separation. By \eqref{e:root-mask} a lifted edge weight is obtained at the next level by the edge probability and a factor $L$. Thus
\[
B^{1/2}\|\delta^{\rm t}f^{[m]}\|_1
\le B^{3/2}\|\delta^{\rm t}f\|_1 .
\]
Denote the integral with these contours and other central inputs $H$ at level $m$ by $D_m(H)$, and the independent transfer of the other inputs by $\mathcal S H$. We show
\begin{equation}\label{e:fourcircles}
|D_{m+1}(H)-D_m(\mathcal S H)|
\le C^{m+1}\ee^{-cL^m}\prod_i\|H_i\| .
\end{equation}
The periods carry their scalars $\xi_\Lambda$. Their empty integrals need not be nonzero.

\begin{proof}
In the coarse integral replace every $U_\alpha$ by $\mathscr P U_\alpha+C^\natural-\delta K_\alpha$ at the same time. The last term per contour vanishes by the calculation after \eqref{e:Uactual}. Besides the term with all entries pushed forward there are at most $2^4-1=15$ choices, indexed by a nonempty set of responses $C^\natural$. In each response fix one of the two summands in \eqref{e:outerC}, its path and its positions. All remaining entries are pushforwards at this same step.

For the real output variables we use finite differences inside the field ball. Select the single-leg sources on the fine side with their original exclusions. On the coarse side keep the inverse differentials of the single legs and the two-leg coefficients with their paths and factor $1/2$. Multiply by the entire transition kernel once, and write $\mathcal B$ for the resulting ordered integrand. By the support bound after \eqref{e:truncnoise} and the boundary condition of \eqref{e:chainR}, it vanishes if any real output vector has length greater than $M_u-\sigma$ for some $\sigma>0$. Use this fact before expanding a cutoff.

For a real derivative at a site with vector $y$ put
\[
S_{a,t}y=(1-h)y+h r t e_a,\qquad
D_{a,h}F=\frac{F(S_{a,1}y)-F(S_{a,-1}y)}{2rh},\qquad
0<r<M_u,\quad |t|\le1 .
\]
The ball and the maps $S_{a,t}$ use $y$, and $D_{a,h}$ approximates $\partial_{y_a}$.
In \eqref{e:8zero} and in the comparison with \eqref{e:outerC} use
\[
\mathcal D_{a,h}=uD_{a,h}\quad\text{for }\partial_{Y_a},\qquad Y=y/u.
\]
Use one such factor $u$ for each real derivative and leave left odd derivatives unchanged.
In the identities for the unscaled $D_{a,h}$ below, $\partial_a$ means $\partial_{y_a}$.
Take $0<h<\min(1/4,\sigma/(16(M_u+r)))$. Both images of the ball contain its concentric ball of radius $M_u-h(M_u+r)$. Their Jacobians coincide. Even after seven further samples the support of the remaining integrand fits in both images since each displacement is at most $h(M_u+r)$. Thus the two changes of variables in the integral give the same value. An odd derivative omits its top variable. For any ordered selection of real differences or left odd derivatives this proves
\begin{equation}\label{e:8zero}
\int \mathcal D_{1,h}\cdots\mathcal D_{s,h}
\mathcal B(\xi,z_{\rm f})\,\dd\xi\,\dd z_{\rm f}
=0,\qquad 1\le s\le8 .
\end{equation}
For shifts of parity $p_i$ by square-zero letters $\theta_i$, extracting all letters on the left in the product of $1+\theta_i\partial_i$ costs the sign $(-1)^{\sum_{i<j}p_i p_j}$. Apply this within each block and retain the original order of source and shift letters between blocks. In particular two odd hits on the same variable have cancelling cross terms.

Fix the signs of the samples. Keep the entire original set of labels $\mathcal I$ of the selected responses. For each factor $F$ write $F[B]$ for its value after the samples of $B\subset\mathcal I$, taken in order. Subset inversion gives, with unchanged factor order,
\begin{equation}\label{e:sampleblock}
F_A=\sum_{B\subset A}(-1)^{|A|-|B|}F[B],\qquad
\sum_{\cup A_i=A}\prod_i(F_i)_{A_i}=\left(\prod_i F_i\right)_A .
\end{equation}
Indeed summing over unions contained in $B$ gives $\prod_i F_i[B]$. For this fixed-sign inversion a real sample reads the entire real
vector at its site. An odd sample reads its specified odd variable.
If a factor is independent of all these arguments of some block in $A$,
then $F_A=0$. Adjoin the read blocks to its original support. A sample hitting a different leg path joins the two blocks. Do this before extracting the unsampled coarse reference.

We detail the bound at fixed signs. At most eight sites change. In the real noise with precision $N_b$ the increment $v$ of $\nu$ gives the factor
\[
1+\big(\exp(-\ip{v}{N_b\nu}-\ip{v}{N_bv}/2)-1\big).
\]
Keep each changed cutoff as its difference from the original one, with the full row of its argument. All altered finite range rows are bounded by $C_u$ on the actual balls, with three output derivatives. In a full Gaussian integral the linear exponent is absorbed by $A|x|\le\delta |x|^2+A^2/(4\delta)$ within the reserved gap for the fixed number of rows. For a path of an inverse, or a closed path in the logarithm of a Berezinian, apply \eqref{e:sampleblock} once to the entire path. There are at most $2^{|\mathcal I|}$ values per coefficient. Anchor a visit at a read position. With the path ratio $a_u<1$ of the inverse expansion, three derivatives and the choice of visit cost at most
\[
C_u\sum_{l\ge1}(1+l)^b a_u^l<\infty .
\]
Attach the unchanged trees by Proposition~\ref{p:sums} before summing over these paths. The cost of repeats from the exponential is bounded by the exponential of this sum. The odd part uses a fixed number of hits and the original minor bound. Consequently these costs occur only at selected positions.

On a component with only one block take the signed difference first. For independent uniform $s,t$ in $[-1,1]$,
\[
\begin{aligned}
D_{a,h}F&={\bf E}_t\,(\partial_aF)(S_{a,t}y),\\
D_{a,h}D_{b,h}F
&=(1-h)^{\id_{\{j_a=j_b\}}}
{\bf E}_{s,t}\,(\partial_a\partial_bF)(S_{b,s}S_{a,t}y) .
\end{aligned}
\]
Here $j_a,j_b$ are the sites. Differentiating the inner affine map gives the factor $1-h$ even for distinct directions at the same site. In each isolated component the error relative to \eqref{e:outerC} is thus at most $C_u h$ by the third derivative bound, including both cross terms of the product rule. Reverse the collection by \eqref{e:jointC}. A remaining term has a connection between two separated blocks, an exclusion failure or a long lift. Its cover costs $\ee^{-a L^m}$ for some $a>0$ by \eqref{e:markstep}. Here pay all real denominators, at most $C_u h^{-8}$. On another spin period use its own full kernel and the short common lift after \eqref{e:outerC}. Including the coefficient sums and the diameter bound of \eqref{e:dplane}, each nonempty choice has absolute integral at most
\[
C^{m+1}\big(h+h^{-8}\ee^{-aL^m}\big)
\le (C')^{m+1}\ee^{-a L^m/9},\qquad
h=h_*\ee^{-aL^m/9}
\]
with fixed admissible $h_*>0$. The all-pushed term differs from the fine integral by at most $C^{m+1}\ee^{-cL^m}$ by \eqref{e:markstep}. This proves \eqref{e:fourcircles}.
\end{proof}

When the centers are $j,\bar j$ or their parallel normalizations, the independent step preserves them. For fixed starting splines the tail in \eqref{e:fourcircles} is then at most $C'\ee^{-c'L^m}$, uniformly under enlargement of the reference period as in \eqref{e:dplane}. For a smooth center test the new starting layers are summed by \eqref{e:multiweight}.

For a reflected word with at most two contours on either side, fix the enlarged period. Let $B_i^{(m)}$ be the unmarked background propagated down from the cut at level $m$. By \eqref{e:finite-errors} and \eqref{e:seamerror}, at mesh level $i$ it is the sum of the uncut background, line terms of size $C\theta^{m-i}$ and an ordinary error of size $C\theta^{m-i}\ee^{-c\sqrt{p_i}/Q}$, with $p_i=p_0 L^i$. Insert the full prescriptions of level $i$ into this background and call the result $F_i^{(m)}$. Use \eqref{e:8zero} on the full output from $B_{i+1}^{(m)}$. The unmarked terms give $B_i^{(m)}$. A first meeting with a line gives length $cp_i$, whereas a marked ordinary error gives only the preceding square-root estimate. Thus \eqref{e:8zero} gives, with $x_i=\sqrt{p_i}/Q$, a bound
\[
C^{i+1}\big(h+h^{-8}(\ee^{-c p_i/Q}+\ee^{-c x_i})\big)
\le (C')^{i+1}\ee^{-c'x_i},\qquad h=h_*\ee^{-c x_i/9}.
\]
Apply the joint propagation bound to the first error. This yields
\[
\begin{aligned}
|F_{i+1}^{(m)}-F_i^{(m)}|&\le C^{i+1}\ee^{-c\sqrt{p_i}/Q},\\
\limsup_{m\to\infty}|F_m^{(m)}-D_m|
&\le \sum_{i\ge j}C^{i+1}\ee^{-c\sqrt{p_i}/Q}
+C'\ee^{-c'L^j}\ \xrightarrow[j\to\infty]{}0 .
\end{aligned}
\]
For the second line hold $j$ fixed first. Then $F_j^{(m)}\to D_j$ by continuity of the finite integral. The initial truncation error tends to zero by the first term of \eqref{e:cutword}. Thus \eqref{e:Wslab} gives, for every such finite linear combination $V$,
\begin{equation}\label{e:Qsquare}
\langle\Theta_o V\,V\rangle_{\rm pl}
=\lim_{k\to\infty}Z_o^{-1}
\lim_{m\to\infty}\|X^o_{V,k,m}\|_2^2\ge0 .
\end{equation}
The reflection reverses the order of the odd entries and transports the axes and the edge offsets. The form includes the mixed pairing of a center bearing two nested contours with a bare center.

\subsection{Moving one odd contour}
Let $F=V^{\rm act}$ be the representative obtained by the field divergence in \eqref{e:axismatrix}. We integrate the contours in order. At each step we restore the other contours at the new scale. This allows us to use the original weight $5/2$ for the top insertion.

Put $N=F-\delta U_\alpha,\ N_l=\mathscr E^l N$. In a shift in $\delta$ retain the whole original term. By \eqref{e:cellcentre}, $D_I(i)$ and $D_I(i+e_\mu)$ both contain $D_{I\cup\{\mu\}}(i)$ for $\mu\notin I$, so the new registration requires no further change of support. On doubly periodic lattices $[N_i]=0$ at each position by \eqref{e:Uactual}. The same holds after any fixed number of transfers with the top mask. Taking the trivial testing periods to infinity at this fixed number gives $A_{j,5/2}N_l=0$ on the plane. Here $A_{j,w}$ denotes the point reading for the physical column through field weight $w$, with the mask specified in each case. For $j=\lfloor\beta_*\log_L R\rfloor$, \eqref{e:cell-inv} on the top row used in \eqref{e:oddpair} gives
\begin{equation}\label{e:nullhigh}
\begin{aligned}
\|N_{l+j}\|_\diamond
&=\|(\mathscr E^j-\mathbf I_{5/2}A_{j,5/2})N_l\|_\diamond
\le\tfrac12\|N_l\|_\diamond,\\
&\hspace{-1em}\|N_l\|\le C_u 2^{-\lfloor l/j\rfloor}.
\end{aligned}
\end{equation}
The diamond denotes the weighted norm in that estimate. At fixed $u$ the finitely many intermediate powers and the norm equivalences cost $C_u$. The same proof applies at the stronger support exponents. Elsewhere use short lifts of these plane inputs. A failed lift is charged at the step at which it occurs.

\step{One comparison of integrals}
Write $h$ for the remaining level, $l$ for the steps already taken. Let $G_{h,l}$ be the integral of a sum $Z_{h,l}$ of prescribed inputs in one region with the exterior word at its original level $h$. Use the following conditions.
\begin{enumerate}[label=\textup{(\alph*)}]
\item
The sum norm of the internal inputs, including weights, is at most $C_u^{h+1}r_l$. Their full one-step output with every internal merger retained equals $Z_{h-1,l+1}$ up to a sum of norm at most $C_u^{h+1}\exp(-c_u L^{h-1})r_l$.
\item
The exterior varying regions and boxes are separated from each other and from the internal region at distances at least $c L^{h-1}$ on the coarse side. Use homogeneous or moving centers of \eqref{e:rootseq} and at most two original contours. More generally each exterior entry on the coarse side may be its prescribed pushforward plus a sum of blocks of one or two output derivatives of the same kernel, with at most eight derivatives in all, as in \eqref{e:outerC}. Use the bounds of \eqref{e:fourcircles} on these blocks.
\end{enumerate}
Then, with fixed starting splines, for suitable constants
\begin{equation}\label{e:closedstep}
\begin{aligned}
|G_{h,l}-G_{h-1,l+1}|&\le c_h r_l,\qquad |G_{0,l}|\le c_0r_l,\\
c_h&=C_u^{h+1}\ee^{-c'_u L^{h-1}}\quad(h\ge1),\qquad c_0=C_u .
\end{aligned}
\end{equation}
Indeed, restore the complete internal output in the coarse integral by (a). The remaining $h-1$ steps on the error cost at most $C_u^{h+1}$ by \eqref{e:freeanchor}, after increasing the constant. In each exterior contour insert \eqref{e:Uactual}. The $\delta K_\alpha$ sum vanishes at its own anchors. When all exterior entries are pushforwards, subtract the fine integral by \eqref{e:markstep}. Every unaccounted term joins two separated regions. When one or more derivative blocks occur, use \eqref{e:8zero} on the joint kernel, putting the original fine internal inputs into it. Keep all internal contacts when extracting the separate exterior blocks. Thus only connections across a separation, mismatched exclusions across it and failed lifts require the estimate with the real denominators in \eqref{e:fourcircles}. Choosing the displacement there gives the first inequality. No single merged term needs a preimage. The second bound is the bounded-diameter estimate of \eqref{e:dplane} or the terminal finite integral.

For external positions with independent starting levels $\mathbf b$, multiply the right sides of \eqref{e:closedstep} by $A_{\mathbf b}$ of \eqref{e:multiweight}. At level $h\ge b_i$ the $i$-th factor is the prescribed masked one. At $h<b_i$ its preimage is the preceding free input, with one further application of $D_{\rm free}$ giving the level $h-1$ input. The bound preceding \eqref{e:multiweight} covers the transition at $h=b_i$ as well. Thus the exterior factors are charged from the current level, irrespective of $l$. In particular if $r_l\to0$, then
\begin{equation}\label{e:stepconv}
|G_{m,0}|\le A_{\mathbf b}\sum_{h=0}^m c_h r_{m-h}
\longrightarrow0 .
\end{equation}
Here $A_{\mathbf b}=1$ when there are no starting sums. For fixed $H$ the part with $h\le H$ tends to zero. The rest divided by $A_{\mathbf b}$ is bounded by $\sup_l r_l\sum_{h>H}c_h$, which tends to zero as $H\to\infty$. The starting sums converge absolutely.

\step{A contour enclosing no insertion}
Let $v$ vanish near all center boxes and the varying regions of the other $s\le2$ contours. Leave positive margins after the mask displacements. With $B=L^m$, summation by parts with the original edge supports gives
\begin{equation}\label{e:movetop}
\mathcal Q_{\alpha,m}(v)
=-B^{1/2} F(v^{[m]})+ B^{1/2}N(v^{[m]}).
\end{equation}
For the first term use the row of \eqref{e:axismatrix} in the level $m$ integral. Expand each other contour at this very step using \eqref{e:Uactual}, and take the prescribed one-step preimages of the centers. There is always at least one block of output derivatives, from $F$. Thus \eqref{e:8zero} and the estimate of \eqref{e:fourcircles} bound the integral by $C_u^{m+1}\exp(-c_u L^m)$, including $B^{1/2}\sum_i|v^{[m]}(i)|\le B^{5/2}\|v\|_1$. First use fixed starting levels so that $m$ is larger than all of them.

For the second term take $Z_{h,l}=L^{h/2}N_l(v^{[h]})$. Mask composition gives the multiplier $L^{1/2}L^2=L^{5/2}$, so condition (a) holds with $r_l=\|N_l\|$ and only lift errors. Equations \eqref{e:nullhigh} and \eqref{e:stepconv} now give
\begin{equation}\label{e:moveone}
\lim_{m\to\infty}\langle\mathcal Q_{\alpha,m}(v)\cdots\rangle=0 .
\end{equation}
Pass to smooth tests by the summable tails for the original words in \eqref{e:fourcircles}. Thus a contour may be moved if its disk function is unchanged near the other prescribed regions.

\subsection{An outer contour and the opposite current}

\begin{proposition}\label{p:opposite}
For a left axis $\alpha$, the plane reflection square of a single $\bar j_*$ surrounded by $\mathcal Q_\alpha$ is zero. The same assertion holds with the two chiralities exchanged.
\end{proposition}
\begin{proof}
First prescribe splines in two small separated boxes $Z,W$. Use $\bar j_*$ at $Z$, its mirror and a small mirror contour at $W$. Write $H_m$ for the three entries including their weights. Fix $f$ with its varying region in a fixed annulus about the origin. For large $k$ the disk dilated by $L^k$ includes both boxes with their prescribed neighborhoods. Use the first position for the outer contour. Define
\[
A_{m,k}=L^{-k/2}p_\infty(\mathcal Q_{\alpha,m+k}(f),H_m),
\qquad A_k=\lim_m A_{m,k}.
\]
Indeed $\mathcal Q_{\alpha,m}(f^{[k]})=L^{-k/2}\mathcal Q_{\alpha,m+k}(f)$ by mask composition. The four sums of absolute weights are bounded by constants times $L^m,L^m,L^{3m/2},L^{3m/2+k}$. Their minimum separation is at least $cL^m$ and the diameter at most $CL^{m+k}$. In \eqref{e:fourcircles} only the last weight and the diameter power from \eqref{e:dplane} increase with $k$. Consequently, for $b$ independent of $k,m$,
\begin{equation}\label{e:outersep}
|A_{m+1,k}-A_{m,k}|\le L^{bk} C^{m+1}\ee^{-cL^m}.
\end{equation}

We first follow a single root. Let $\mathscr B$ be one unscaled joint pushforward retaining all partitions. For $H_{m,r}=\mathscr B^rH_m$, denote the largest distance of a counting point from zero by $d_r$. With at most three entries, \eqref{e:markstep} gives
\[
\|H_{m,r}\|_\bullet\le C_u^{r+1}L^{7m/2},\qquad
d_{r+1}\le d_r/L+C,\quad d_r\le C'(1+L^{m-r}).
\]
Write $P_j(H)=p_\infty(\mathcal Q_{\alpha,j}(f),H)$, $j=m+k-r$. For $k,j$ large enough the outer varying region is at distance at least $cL^j$ from the inner counting points. Apply \eqref{e:8zero} to the outer block alone with the whole fine input $H$ present. The separated outer component leaves all inner partitions, including every inner contact. Every remaining term has a long path. With the step $h$ chosen as in \eqref{e:fourcircles}, this gives
\[
|P_j(H)-P_{j-1}(\mathscr B H)|\le b_j\|H\|_\bullet,\qquad
b_j=C_u^{j+1}\ee^{-cL^{j-1}} .
\]
After $m$ steps the counting points are in a fixed ball. Combine the inner entries into one root at this stage. For each admissible product take the union of its physical supports and omissions, keeping the order. Connect the counting points by bounded counting paths only. This changes neither the exclusion with an outer input nor the value of an integral. The norm increases by a constant independent of $m,k$, since the old norm already pays for extensions of the physical supports. For this single entry $F$, \eqref{e:freeanchor} now gives
\[
|P_k(F)|\le
\left(C_u a_*^{k-j_0}+\sum_{j=j_0+1}^k b_j a_*^{k-j}\right)
\|F\|_\bullet\le C'_u L^{k/4}\|F\|_\bullet ,
\]
where $j_0$ is fixed and the bounded diameter estimate applies to $P_{j_0}$. Summing the first $m$ differences costs at most $C_u^{m+1}\sum_{j\ge k}b_j$ after increasing $C_u$ to include $L^{7/2}$. Hence \eqref{e:outersep} implies
\begin{equation}\label{e:outerzero}
|A_k|\le L^{bk}\sum_{h\ge m}C^{h+1}\ee^{-cL^h}
+(C'_u)^{m+1}L^{-k/4}
\ \xrightarrow[k\to\infty]{}\ 0,\qquad m=\lfloor\sqrt k\rfloor .
\end{equation}
Indeed $L^{\lfloor\sqrt k\rfloor}/k\to\infty$ and $m/k\to0$.

Take $f_Z,f_W$ in the two open half-planes, with $f_W=1$ also on a neighborhood of the small mirror contour. For fixed $k$ apply \eqref{e:moveone} to $f^{[k]}-f_Z-f_W$. In the order with the moving contour first, the two terms have the same sign,
\begin{equation}\label{e:twonested}
D(f_Z)+D(f_W)=A_k=0 .
\end{equation}
The last equality holds since the left hand side is independent of $k$ for large $k$ and \eqref{e:outerzero} applies. In $D(f_W)$ both contours lie at $W$. By \eqref{e:splitcost}, a center of scale $n$ contributes at most $C L^{-5n}$ before the extra $L^{n/4}$ for free propagation. Thus \eqref{e:twonested} holds for smooth tests. Translation by an $L$-adic vector follows by translating on a common refinement and moving back each contour separately by \eqref{e:moveone}. Continuity in the translated tests gives all translations.

Let $C(z-w)$ be the two-point distribution with one contour at each end, in the mirror order for one fixed axis. It agrees with $D(f_Z)$ up to a fixed sign. Differentiate the center at $Z$ only, keeping the disks fixed. In the open half-plane selected by this mirror, write $V_0$ for the bare $\partial_z\bar j_*$ test and $V_2$ for the reflected preimage of the nested input at $W$. By \eqref{e:jvertices} and \eqref{e:Qsquare},
\[
|\langle\Theta_o V_2\,V_0\rangle_{\rm pl}|^2
\le\langle\Theta_o V_2\,V_2\rangle_{\rm pl}
\langle\Theta_o V_0\,V_0\rangle_{\rm pl}=0 .
\]
Thus $\partial_z C=0$ there. Retain this same mirror label. Under the quarter-turn $\mathcal R$ with coordinate action $\zeta\mapsto-\ii\zeta$, the left axis and opposite center give the factors $\ee^{-\ii\pi/4}$ and $\ee^{\ii\pi/2}$. Project the primitive in \eqref{e:Uactual} along with its paths and offsets to the prescribed character. Contraction with the transpose difference removes the edge direction. With $\mathcal Y$ denoting the ordered test, the resulting character $\lambda=\ee^{\ii\pi/4}$ satisfies
\[
\mathcal R\mathcal Y=\lambda\mathcal Y,\qquad
\mathcal R\Theta_o\mathcal Y=\Theta_o\mathcal R^{-1}\mathcal Y
=\overline{\lambda^{-1}}\Theta_o\mathcal Y=\lambda\Theta_o\mathcal Y .
\]
The disks and boxes rotate in these identities. Hence $C(-\ii\zeta)=\lambda^{-2}C(\zeta)$. The open half-plane and its three rotated images cover the punctured plane, including every nonzero point of the original equal-time line. The distributional derivative transforms by a nonzero constant. Dilation contributes a factor $L^{-1-1/2}$ from each center with its contour. Consequently
\begin{equation}\label{e:opposite}
\partial_\zeta C=0,\qquad C(L\zeta)=L^{-3}C(\zeta),\qquad
C(-\ii\zeta)=-\ii C(\zeta)\quad(\zeta\ne0).
\end{equation}
By the first identity $C$ is antiholomorphic. In $C(\zeta)=\sum_{n\in\Z}c_n\bar\zeta^n$ the second gives $(L^n-L^{-3})c_n=0$. The third gives $(\ii^{-3}+\ii)c_{-3}=2\ii c_{-3}=0$. Conjugating the characters proves the other case. This argument is confined to separated tests. Indeed $\partial_{\bar\zeta}\delta_0$ has both transformation laws.
\end{proof}

\subsection{The local equation on the opposite current}\label{s:oppcurrent}
Proposition~\ref{p:opposite} concerns a plane pairing. We now construct a representative which can be tested on every admissible period. Throughout this argument the background equations are exact. We retain the one-leg terms in the first two orders of a \emph{single} axis.

Start with $J=\bar j_*$ and take the positive left axis $\alpha$. If $l$ counts its powers and $r$ the multivector legs, the grading is
\[
g=l-r,\quad h_l=1+l/2,\quad \nu=w-h_l\le0,\quad
s=-1+l/2\bmod4,\qquad Q=l .
\]
Here $w$ is the weight before subtracting the parameter contribution. The positive odd letters on the left and right are $\psi,v$, and a bar reverses charge. Put $\widetilde P=\partial_1+\ii\partial_2$. The physical table for $(g,l)=(1,1)$ is the direct sum
\begin{equation}\label{e:oppblocks}
\begin{aligned}
V_{\rm l}&=\{v\},\qquad \nu=-1,\\
V_{\rm t}&=\{\psi\,\widetilde P X,\ \psi v\bar v,\ \bar\psi vv\},\qquad \nu=0,\\
V_{\rm E}&=\{\widetilde P\psi,\
\text{complementary odd letters of this type}\},
\qquad \nu=0 .
\end{aligned}
\end{equation}
Indeed the spin of a single letter must be $-1/2$. With a derivative it must instead start at $1/2$, and the derivative has spin $-1$. With three letters exactly one must be left and two right. Imposing the charge gives the two indicated monomials, with alternating indices on $vv$. The symbol $X$ includes both target types. There is no independent auxiliary field. No total derivative is removed.

At $(g,l)=(0,1)$ the table $E$ consists of one odd dual leg. At $(0,2)$ the required two legs would cost at least $3>h_2$. At $(1,2)$ the table $E_2$ consists of one odd dual leg and one undifferentiated tangent odd letter. An ordinary dual leg exhausts weight two and cannot carry charge two. The free field equation gives parallel maps
\[
U:E\xrightarrow{\ \sim\ }V_{\rm E},\qquad
U_2:E_2\hookrightarrow V_{g=2,l=2,w=2},\qquad
V_2^\flat U_2=1 .
\]
The equation replaces the dual leg by a differentiated odd generator or by the invertible pairing on a complementary direction. Either is distinguished from the undifferentiated tangent generator, even for equal target indices. Restoring the original order with its sign and inverting the pairing defines $V_2^\flat$.

\step{The exact two rows}
Use \eqref{e:g-sol} in the original coordinates without $\mathscr S$, with vertex mask, external weight one, and
$M|_\nu=L^{-\nu}\mathsf H^M_{s_0}$, $\Sigma=\sum_j\alpha_j\sum_{i<j}M^i$, $M_*=\sum_j\alpha_j M^j$. Use $\mathbf I$ for the collected multiplier. Let $\mathbf T$ include the factors $L^{h_l}$. On the axes of \eqref{e:axisphys} write
\begin{equation}\label{e:oneaxD}
\begin{aligned}
\mathbb G_g\binom Fc
&=\begin{pmatrix}1-\mathbf T&\mathbf I\\ A&-\Sigma\end{pmatrix}
\binom Fc=\binom{-\fC(Iy)}x,\\
[F^{\rm d}]&=\mathfrak d[F],\qquad
(1-\mathbf T)F^{\rm d}=-\fC(Ic),\qquad
d_{\rm tr}(x,y)=(AF^{\rm d},c).
\end{aligned}
\end{equation}
For the inverse in the first line, repeat \eqref{e:cell-inv} with external weight one and the vertex mask. The retained weights are at most two. The upper estimate of the root mask and the first omitted half degree are unchanged. The second line follows from \eqref{e:raise} at zero error. In detail $\mathfrak d$ commutes with the density transfer, $\mathfrak d Z=0$, and
$\mathfrak d[\fC(Iy)]=\mathfrak d^2((Iy) Z)=0$.
The derivative at the last kernel has a local term and a separated ordered pair with first entry of zero total density. Hence \eqref{e:single} gives precisely the representative in \eqref{e:oneaxD}. It follows that
\begin{equation}\label{e:onesquare}
\mathbb G_{g+1}^{-1}\binom{-\fC(Ic)}{AF^{\rm d}}
=\binom{F^{\rm d}}0,\qquad
d_{\rm tr}^2(x,y)=(A(\mathfrak d^2[F]),0)=0 ,
\end{equation}
where in the last expression $A$ reads the density. In particular the second input to the next application must be $c$.

For $y=0$ we use the following sharper first column estimate than the joint bound of \eqref{e:dactual},
\begin{equation}\label{e:oneprec}
d_{\rm tr}(x,0)
=\binom{Q_u(m_\nu s_\nu)x}{(M-1)x}+O_*(u)\|x\|_\infty ,
\qquad \|d_{\rm tr}\|=O_*(1).
\end{equation}
Indeed \eqref{e:cell-inv} gives $F=\mathbf I x+O_*(u)\|x\|$ and the second component. Apply the weak derivative estimate of Lemma~\ref{l:weakshort} to the difference. For the leading component use the displayed calculation after \eqref{e:Fcell} with $a=x$ and no horizontal term. All derivatives of $x$ are transferred to the test kernel. The smoothing of the second input in \eqref{e:cellmoll} is absent, so there is no factor $u^{-1/5}$. The general norm bound follows from \eqref{e:last} and \eqref{e:raise}.

\step{Fixing the equation terms}
Use $g=0$, $y=0$, $x=(AJ,\xi,0)$ in order of increasing $l$, where $\xi\in E$ denotes a bounded section. Triangularity in $l$ and $LTJ=J$ give $F_0=J,\ c_0=0$. Write
\[
c=\alpha e,\quad AF^{\rm d}=\alpha(b+d)+\alpha^2 r,\quad
b=b_{\rm l}+b_{\rm t},\qquad d\in V_{\rm E},\quad r\in E_2 .
\]
Under a change $\xi\mapsto\xi+h$, the part preserving $l$ in \eqref{e:oneprec} gives
\[
\begin{aligned}
\Delta d&=U M_* h+O_*(u)\|h\|,\qquad
\Delta e=(M-1)h+O_*(u)\|h\|,\\
\Delta(d-\Sigma Ue)
&=U(M_*-\Sigma(M-1))h+O_*(u)\|h\|=Uh+O_*(u)\|h\|.
\end{aligned}
\]
The equation symbol is parallel. Its radial Gaussian powers agree with the quantized powers up to $O_*(u)$ by \eqref{e:comp}. Since $U^{-1}$ is bounded we can uniquely impose $d=\Sigma Ue$. Let $Y$ be the coefficient of $\alpha$ in $F^{\rm d}$. On the physical part of the first-order row set $S=L^{3/2}T$, $C=(\mathbb G_{\rm ph}^{-1})_{22}$. The resulting identities are
\begin{equation}\label{e:Yopp}
\begin{aligned}
(1-\mathbf T)F&=-\mathbf I(\alpha e),\quad
[Y]=(\mathfrak d[F])_\alpha,\quad (1-S)Y=-\fC(Ie),\\
\mathbb G_{\rm ph}\binom Y{Ue}
&=\binom{\mathbf I Ue-\fC(Ie)}{b},\qquad
\|\mathbf I Ue-\fC(Ie)\|\le CR^k u\|e\|_\infty .
\end{aligned}
\end{equation}
In the norm bound take the part of \eqref{e:cellvert} preserving $l$. Its only dual leg is odd. At the last kernel the divergence is an odd derivative. The target coefficient has no odd argument, so the proof of \eqref{e:cellvert} uses just $\|e\|_\infty$.

Write $B=\|b_{\rm l}\|_\infty+\|b_{\rm t}\|_\infty$. Applying the inverse to the second line gives
\[
\begin{aligned}
\|Y-\mathbf I b\|&\le CR^k u(B+\|e\|),\\
\|Ue-Cb\|&\le CR^k u\|e\|,\qquad
\|C-(M-1)\|\le CR^k u .
\end{aligned}
\]
As $M-1$ preserves the three blocks, $\pi_{\rm E}(M-1)b=0$. Projection first on $V_{\rm E}$ gives $\|e\|\le CR^k u(\|e\|+B)$. Absorb the first term and project back to obtain
\begin{equation}\label{e:Yrelative}
\begin{aligned}
\|e\|+\|d\|+\|Y-\mathbf I b\|+\|(M-1)b\|&\le CR^k u B,\\
\|(\pi_{\rm l}+\pi_{\rm t})Cb\|
&\le C R^k u\|e\|\le C'R^{k'} u^2 B .
\end{aligned}
\end{equation}

\subsection{The second-order row on one annulus}
We use only one row of the square in \eqref{e:onesquare}. Denote by $\mathcal B=(\mathcal B_1,\mathcal B_2)^{\rm t}$ the coefficient of $\alpha^2$ in $d_{\rm tr}(\alpha^2 r,0)$ as an operator on $r$. Write $\pi$ for projection on the physical weight-one term $\psi v$. By \eqref{e:oneprec},
\[
\mathcal B_1=U_2 M_*+O_*(u),\quad
\mathcal B_2=M-1+O_*(u),\quad
\pi U_2=0 .
\]
Set $L_2(P,Q)=V_2^\flat P-\Sigma Q$ and $Z=(d_{\rm tr}(\alpha(b+d),\alpha e))_{\alpha^2}$. Then $Z+\mathcal B r=0$ by \eqref{e:onesquare}. Since $\|Z\|\le CR^k B$ by \eqref{e:Yrelative},
\begin{equation}\label{e:killr}
\begin{aligned}
L_2\mathcal B&=M_*-\Sigma(M-1)+O_*(u)=1+O_*(u),\\
r&=-(L_2\mathcal B)^{-1}L_2 Z,\qquad \|r\|\le C' R^{k'}B,\\
\|\pi Z_1\|&=\|\pi(\mathcal B_1-U_2 M_*)r\|\le C'' R^{k''} uB .
\end{aligned}
\end{equation}
In the first column of \eqref{e:oneprec} the symbol on $b_{\rm t},d$ has relative weight zero. The projected row has weight $-1$. The second input costs $O_*(u)B$ by \eqref{e:Yrelative}. The only remaining symbol, on $b_{\rm l}$, differentiates the coefficient of $v$. In the order with the left leg first it is
\[
\sigma(k)b=\ii k^{1,0}\otimes b,\qquad
b_j v^j\longmapsto \ii k_i^{1,0}b_j\psi^i v^j,
\qquad \sigma(k)^*\sigma(k)=|k|^2\id/2 .
\]
Indeed the action on the right letter has no physical auxiliary component. The two odd variables have opposite chiralities, so the product identifies the tensor product without alternating the indices $i,j$. The last identity uses $k$ real. With $\kappa=\log L/(4\pi)$ put
\[
m(k)=L\ee^{-\kappa |k|^2},\qquad
p(k)=\sum_j\alpha_j m(k)^j=1+s(k)(m(k)-1),\qquad
s(k)=\sum_j\alpha_j\sum_{i=0}^{j-1}m(k)^i .
\]
Reading the lower row in \eqref{e:Yrelative} and the projection just computed gives
\begin{equation}\label{e:oppmeasure}
\|Q_u(m-1)b_{\rm l}\|+\|Q_u(p\sigma)b_{\rm l}\|\le CR^k uB .
\end{equation}

Since $m(k)=1$ precisely on $|k|^2=4\pi$, choose $\chi=1$ on $3\pi\le|k|^2\le5\pi$, supported in $2\pi<|k|^2<6\pi$, smooth and real. Define
\begin{equation}\label{e:annleft}
\begin{aligned}
U_0(k)&=\frac{1-\chi}{m-1}-\chi s,\qquad
V_0(k)=\chi\,\frac{2\sigma^*}{|k|^2},\\
U_0(m-1)+V_0p\sigma
&=(1-\chi)-\chi s(m-1)+\chi(1+s(m-1))=1 .
\end{aligned}
\end{equation}
Extend each fraction by zero near the zero set of its denominator. Then $U_0+1$ is rapidly decreasing, $V_0$ has compact support, and all the required seminorms are $O_*(1)$ since $L^j(1+j)^a\le CR^k$ at the test lengths. Equation \eqref{e:comp} gives
\[
\begin{aligned}
&\|Q_u(U_0)Q_u(m-1)+Q_u(V_0)Q_u(p\sigma)-1\|\le CR^k u,\\
&\|b_{\rm l}\|\le C'R^{k'}u B+CR^k u\|b_{\rm l}\|
\quad\Longrightarrow\quad \|b_{\rm l}\|\le C''R^{k'}u B .
\end{aligned}
\]
Thus $\mu=\|b_{\rm t}\|_\infty$ satisfies $B\le2\mu$. If $\mu=0$, \eqref{e:Yrelative} gives $Y=e=0$. Otherwise put $h=b_{\rm t}/\mu$. Since $\|C_{\rm tl}\|=O_*(u)$, we have
\[
\|C_{\rm tt}h\|\le\mu^{-1}
\big(\|\pi_{\rm t}Cb\|+\|C_{\rm tl}\|\|b_{\rm l}\|\big)
\le CR^k u^2 .
\]
All three types in $V_{\rm t}$ have positive normal sign. Apply \eqref{e:critheat} with $\phi=Kh$ and use $\|\phi-h\|_\infty=O_*(u^2)$. By \eqref{e:Yrelative} and the ball estimate at the end of Lemma~\ref{l:loc},
\begin{equation}\label{e:relphi}
\|Y/\mu-\mathbf I\phi\|+\|e/\mu\|\le CR^k u,\qquad
\|\phi\|_{C^2}\le CR^k,\qquad
\|\phi\|_2^2\ge cR^{-k'} .
\end{equation}
All constants are independent of $\mu$. For the other axis use $k^{0,1}$ and opposite charges in \eqref{e:oppblocks}. The calculation of $\sigma^*\sigma$ and hence the entire left inverse remain valid.

\subsection{Removing a contour before normalizing}
Write $\mathbf T_{d,\alpha}$ for the transfer with external weight $d$, including the factor $L^{d+l/2}$ in row $l$, and $m(A,B)$ for the ordered mixed coefficient in \eqref{e:two-T}. The subscript $m$ counts refinements. Use $V^{\rm act},N$ from \eqref{e:movetop}.

\begin{lemma}\label{l:removeQ}
Let $J$ be an even vertex of weight $d=1$ with a lift $F$ as in \eqref{e:Yopp}, allowing $e=0$. Also allow an odd vertex of weight $d=3/2$ with a lift satisfying, modulo $\alpha^2$,
\[
F_0=J,\qquad \mathbf T_{d,\alpha}F=F,\qquad
\mathfrak d[F]=0,\qquad e=Y=0 .
\]
In a separated integral a contour enclosing only $J$ may be replaced, together with $J$, by $Y$ in the limit. Here and below, a contour enclosing only the indicated vertex has $f=1$
on a neighborhood of its box. Its full support has positive distance from
every other marked box and every other contour's varying band, with room
for the cumulative mask offsets as in condition (b) before \eqref{e:closedstep}.
A larger enclosing contour is allowed when its varying band lies outside this support. This holds with up to two further separated contours and homogeneous spectators. It also holds with one spectator $Y^\sharp$ on the mirror side.
\end{lemma}
\begin{proof}
For odd $J$ put a constant odd letter on the right of its lift and extract that coefficient at the end. The separated term in the divergence then has the order $-m(J_y,V_i^{\rm act})=m(V_i^{\rm act},J_y)$.
For either parity, if \(F_y=J_y+\alpha F_{1,y}+\cdots\), the first coefficient of the marked density is
\[
([F_y])_\alpha=(Z^0)' F_{1,y}+(Z^0)''(K_1,J_y)+V_1(Z^0)'J_y .
\]
Indeed differentiate $\ee^{V_*(\alpha)} Z^0(K(\alpha)+F_y\theta)$ in the right letter $\theta$ and use \eqref{e:axisreference}. A term of $V_1$ differentiated in the dual variable at $i$ reads its original finite stencil about $i$. If it reaches the marked component we include it in that component. Otherwise its contribution to the separate divergence is precisely the reference part of $\mathfrak d_i\sigma$. This includes the ordinary or odd derivative on the other factors of the density.
Use $\mathbf T F-\mathbf I(\alpha e)$ at the last kernel and specify the divergence position $i$. Write $y$ for the vertex position. In the coefficient of $\alpha$, collect the component of $i$. The part meeting the vertex has representative $M_{iy}$. It includes the negative divergence of the source. In the remaining part the divergence belongs to a separate component and the physical output of the vertex is exactly $J$. Hence
\begin{equation}\label{e:insideM}
\begin{aligned}
(\mathfrak d_i[F_y])_\alpha
&=[M_{iy}]+m(V_i^{\rm act},J_y),\\
\sum_i\ee^{c_u\dist(i,y)}\|M_{iy}\|&\le C_u,\qquad
[\fC(Ie)]=\sum_\gamma\partial_{\psi_\gamma}(h_\gamma Z).
\end{aligned}
\end{equation}
The last formula uses the single odd dual leg of $Ie$. Its projection, sign and protection are included in $h_\gamma$. The sum of these coefficients in the marked norm with the required fixed derivatives costs $O_*(1)\|e\|$, by the estimate for the last kernel in \eqref{e:last}. The bound on $M_{iy}$ follows by keeping a length margin on the joint component in \eqref{e:markstep}. For the source the leg in the lift supplies the path from $y$ to $i$.

Set $B_y=\sum_i M_{iy}$, $S_{0,y}=B_y-Y_y$. On a double periodic lattice sum \eqref{e:insideM} over $i$. Since $\sum_i(\delta U_\alpha)_i=0$ with the original recorded labels, we obtain
\begin{equation}\label{e:pairnull}
[S_{0,y}]+m(N_\Sigma,J_y)=0,\qquad N_\Sigma=\sum_i N_i .
\end{equation}
Instead weight \eqref{e:insideM} by the disk test $f^{[m]}$ equal to one near $y$. Omit the common scaling factors for a moment and write $f_m=f^{[m]}$. Integration by parts on the joint kernel gives
\[
0\simeq [B_y]+m\big(U_\alpha(\delta^{\rm t}f_m),J_y\big)
+m\big(N(f_m),J_y\big).
\]
Here $\simeq$ allows an error $C_u^{m+1}\exp(-c_u L^m)$ after integration. To see this take the coefficient of $\alpha$ in the full kernel with its vertex preimage and subtract the indicated coarse multiplier. Use the one-step preimages of the other centers, and expand the other contours by \eqref{e:Uactual}. The localized divergence hits the complete output at $i$, with any other derivative blocks kept in their original order. Its integral vanishes by \eqref{e:8zero}. Hits on the vertex and all background contacts give exactly the two terms of \eqref{e:insideM}. A missing term must reach an exterior prescription, encounter a failed lift or use $M_{iy}$ where $f_m\ne1$. Each such term has a long connection. With the minus sign in \eqref{e:Qcircle}, the error in replacing the contour and its center by $Y$ is therefore represented by
\[
[S_{0,y}]+m(N(f_m),J_y).
\]
In particular $[N_i]=0$ alone does not remove the second term.

Propagate the entire zero combination in \eqref{e:pairnull}. In both cases put $w=d+1/2,\ S=L^wT$, with the vertex mask. Use $L^dTJ=J$. In the separated pair the sum over the top cell has multiplier $L^2$, and $L^{w+2-d}=L^{5/2}$. Thus by \eqref{e:two-T},
\begin{equation}\label{e:pairedmove}
\begin{aligned}
S_{l+1}&=S S_l+H_l(N_l,J),&
[S_{l,y}]+m(N_{l,\Sigma},J_y)&=0,\\
\|H_l(N_l,J)\|+\|A_{j,w}S_l\|&\le C_u\|N_l\| .
\end{aligned}
\end{equation}
Here $H_l$ collects all mergers, with the summed bound in \eqref{e:two-T}. The second equality holds on doubly periodic lattices. For fixed $l$, divide it by $Z$ on the testing region. Since $[N_{l,\Sigma}]=0$, we have $m(N_{l,\Sigma},J_y)/Z=g_2(N_{l,\Sigma},J_y)$. Apply the connected sum in \eqref{e:av2} at the specified vertex and then take the testing periods large. This gives the bound for the reading through $w$. All these estimates apply in the common norm of \eqref{e:cell-inv}. For the vertex and $w=3/2,2$ the retained table includes every term through that weight. By the same estimate as \eqref{e:nullhigh},
\begin{align*}
S_{l+j}&=(S^j-\mathbf I_w A_{j,w})S_l+\mathbf I_w A_{j,w} S_l
+\sum_{a=0}^{j-1}S^{j-1-a}H_{l+a}(N_{l+a},J),\\
\|S_{l+j}\|_\diamond
&\le\tfrac12\|S_l\|_\diamond+C_u 2^{-\lfloor l/j\rfloor},\\
\|S_{qj+a}\|_\diamond
&\le 2^{-q}\|S_a\|_\diamond+
C_u\sum_{i=0}^{q-1}2^{-(q-1-i)}2^{-i}
\le C'_u(1+q)2^{-q}\qquad (0\le a<j).
\end{align*}
In particular $r_l=\|S_l\|+\|N_l\|\|J\|\to0$. Here $j$ is fixed for each $u$. No decay rate uniform in $u$ is needed.

With $g$ the vertex test use $g_h(i)=\sum_b q_{L^h,\varnothing}(i-L^h b)g(b)$ and $f^{[h]}$ of \eqref{e:Qcircle}. In \eqref{e:closedstep} take
\[
Z_{h,l}=L^{wh}\left([S_l(g_h)]+m(N_l(f^{[h]}),J(g_h))\right).
\]
Inside this expression the brackets specify which ordered inputs to use with the exterior letters. At a merger with $J$ complete $f^{[h]}$ to one. A change then connects the center to the complement of its constant neighborhood. At all other positions retain the full mask. The resulting internal output is $Z_{h-1,l+1}$ by \eqref{e:pairedmove}, with precisely the error in condition (a). For the exterior contours use \eqref{e:Uactual}. For a sourced exterior side use $Y=SY-\fC(Ie)$, at weight $3/2$, or its mirror. This gives condition (b) by the last identity of \eqref{e:insideM}, including in the integration by parts leading to $S_{0,y}$. Indeed the source is one odd derivative of the same last kernel. Retain the full internal output while doing this. Thus \eqref{e:stepconv} gives
\begin{equation}\label{e:sourcepair}
|G_{m,0}|\le A_{\mathbf b}\sum_{h=0}^m c_h r_{m-h}\longrightarrow0 .
\end{equation}
\end{proof}

Reflect the pair of contours of Proposition~\ref{p:opposite} in the order of \eqref{e:Qsquare}. Apply Lemma~\ref{l:removeQ} first to one end, then to the other. At fixed $u$ and for any fixed pair of separated mirror splines this gives
\begin{equation}\label{e:limY}
\begin{aligned}
D(Y_m^\sharp,Y_m)&=D(\mathcal O_m^\sharp,\mathcal O_m)
-D(\mathcal O_m^\sharp,\mathcal O_m-Y_m)
-D(\mathcal O_m^\sharp-Y_m^\sharp,Y_m)\\
&=D_m(Y^\sharp,Y)\longrightarrow0 .
\end{aligned}
\end{equation}
The two independent vertex masks and their factors $L^{3m/2}$ are included. This limit was taken without dividing the error of the preceding lemma by $\mu^2$.

\subsection{Two bounds for the same difference}
\begin{proposition}\label{p:oppreal}
On both periodic spin axes there are lifts with
\begin{equation}\label{e:oppreal}
\mathbf T_\alpha F^\alpha=F^\alpha,\quad
\mathfrak d[F^\alpha]=0\pmod{\alpha^3},\qquad
F_0^a=F_0^b=\bar j,\qquad F_0^{\tilde a}=F_0^{\tilde b}=j .
\end{equation}
The last identities concern the chosen activities. On other spin periods the contour of a left axis at $\bar j$, or a right axis at $j$, vanishes in the local sense of Lemma~\ref{l:removeQ}.
\end{proposition}
\begin{proof}
Assume $\mu>0$ in \eqref{e:relphi}. Only now divide \eqref{e:limY} by $\mu^2$. Take time separation $\rho=\lfloor\delta Q\log(1/u)\rfloor+O(1)$, adjusted to an allowed mirror position. Define
\[
Y^\circ=Y/\mu,\quad P=SY^\circ,\quad C^\circ=\fC(Ie/\mu),\quad
B_m=D_m((Y^\circ)^\sharp,Y^\circ).
\]
Then $Y^\circ=P-C^\circ$, $\|P\|=O_*(1)$, $\|C^\circ\|=O_*(u)$, and $B_m\to0$. These bounds are also valid at the stronger exponents. Indeed \eqref{e:Yopp} on the fixed lift gives $\|C^\circ\|_{++}\le CR^k\|e/\mu\|$. As after \eqref{e:oneoffset}, apply the one-step bound to
\[
Y^\circ-\mathbf I\phi
=S(Y^\circ-\mathbf I\phi)+(S\mathbf I-\mathbf I M)\phi
+\mathbf I(M-1)\phi-C^\circ .
\]
On the critical column use the single radial average
in \eqref{e:realheat}. Expand the transported section
to first order with remainder bounded by
$C u^2|X|^2\|\phi\|_{C^2}$. The linear term is odd,
and the cutoff loss on the constant term is exponentially
small. Thus $\|(M-1)\phi\|_\infty=O_*(u^2)$. Thus $\|Y^\circ-\mathbf I\phi\|_{++}=O_*(u)$. Expand $B_m=D_m(P^\sharp-(C^\circ)^\sharp,P-C^\circ)$ without interchanging the arguments. Then
\begin{equation}\label{e:BCP}
\begin{aligned}
J_m&=B_{m+1}-D_m(P^\sharp,P),\\
B_{m+1}-B_m
&=J_m+D_m((C^\circ)^\sharp,P)+D_m(P^\sharp,C^\circ)
-D_m((C^\circ)^\sharp,C^\circ).
\end{aligned}
\end{equation}
Write $N=\lceil\log_L(2+d)\rceil$. After $N$ full steps two counting points initially at distance $d$ have bounded separation. By \eqref{e:freeanchor} each single transfer costs at most $a_*=L^{1/4}$. A merger costs $CR^k$ by \eqref{e:tree-output}. After it there is only one input. Thus the unscaled plane reading, divided by the input norms, costs at most
\[
CR^k\left(a_*^{2N}+\sum_{j=0}^{N-1}a_*^{2j}a_*^{N-j-1}\right)
\le C'R^k L^{N/2}\le C''R^k(2+d)^{1/2}.
\]
Here the first term allows no merger before the final reading \eqref{e:taufixed}. Including both vertex factors, the three source terms in \eqref{e:BCP} cost at most $CR^k L^{A(m+1)}(2+\rho)^A u$. The merger in $J_m$ requires a long connection, giving the same bound with $u$ replaced by $E_m=\exp(-c L^m\rho/Q)$.

For a second bound on the three source terms of \eqref{e:BCP}, put the coefficients $h_\gamma/\mu$ from \eqref{e:insideM} in the same physical kernel as the other fine input. Write $\mathcal K(H)$ for this kernel with the indicated fine prescription, and omit the normalizing factors in the next display. For a single source or a reflected pair,
\[
\int\partial_{\psi_\gamma}\!\left(h_\gamma\mathcal K(H)\right)=0,
\qquad
\int\partial_{\psi_\gamma}\partial_{\psi_\lambda}
\left(h_\gamma^\sharp h_\lambda\mathcal K\right)=0 .
\]
Here the input $H$ is the original $Y^\circ$ or its mirror. Before the change of fine odd variables the only dependence of the last kernel on the output odd fields $\psi$ is through the noise. Indeed the ordinary map and the two diagonal blocks of the Berezinian depend only on ordinary fields. For the even quadratic exponent $W$, fine variables $\Psi$, and left derivatives put
\begin{equation}\label{e:oddcontact}
\begin{aligned}
\nu&=(1+V_{\rm f})\psi-B_{\rm f}\Psi,\qquad
\mathcal N=\text{const.}\,\ee^{W(\nu)},\quad W_\gamma=\partial_\gamma W(\nu),\\
\partial_\gamma\partial_\lambda\mathcal N
&=\partial_\gamma(W_\lambda\mathcal N)
=(\partial_\gamma W_\lambda-W_\lambda W_\gamma)\mathcal N .
\end{aligned}
\end{equation}
The first term contracts the two actual columns of $1+V_{\rm f}$ with the odd precision. Its support joins the two specified rows. The second equals $W_\gamma W_\lambda\mathcal N$ in the prescribed order. The two terms vanish for repeated equal derivatives. A derivative hitting an external coefficient uses its own support in the same collection.
Apply the collection of \eqref{e:8zero} with these derivatives. In different components the source is $C^\circ$ and the other output is $P$ or the opposite source. Every other term has a path crossing the separation, from the component itself, an incompatibility or an output derivative. The location, odd-polynomial and cutoff sums use only two marked positions and two derivatives in this step. The estimates of \eqref{e:tree-output} and \eqref{e:last} cost at most one fixed $u^{-A}$ here, allowing all fixed powers of $R,Q$ in it. In particular we have taken no derivative of an independent coarse representative $Y^\circ$. Combining with the first bound gives,
\begin{equation}\label{e:B2b}
|B_{m+1}-B_m|\le C L^{A(m+1)}(2+\rho)^A
\min\{R^A(u+E_m),u^{-A}E_m\}.
\end{equation}
First choose $\delta>0$ small enough for the comparison below. Next take a fixed $h$ with $c\delta L^h/2>2A+4$. Since $\rho/Q\ge(\delta/2)\log(1/u)$, the ratio of successive terms of the second majorant for $m\ge h$ is at most $L^A u^{c\delta(L-1)L^h/2}<1/2$. Thus
\[
\begin{aligned}
|B_0|&\le\sum_{m<h}|B_{m+1}-B_m|+\sum_{m\ge h}|B_{m+1}-B_m|\\
&\le C_h(2+\rho)^A
\big(R^A(u+u^{c\delta/2})+2u^{-A+c\delta L^h/2}\big)
\le C'_h u^\eta,\qquad \eta>0 .
\end{aligned}
\]

At level zero replace $Y^\circ$ and its mirror by $\mathbf I\phi$ and its mirror. By \eqref{e:relphi} the error is $O_*(u)(2+\rho)^{1/2}$. Connect their counting points to form one input at cost at most $CR^k\exp(A_0\rho/Q)$. Both lie inside the same testing square since $\rho<Q^2/8$. Use \eqref{e:taufixed} and the fixed-position comparison in the proof of \eqref{e:detectfinite}, here with no preliminary steps. The center error costs $O_*(u^{\gamma})\exp(A_0\rho/Q)$ for some $\gamma>0$, using the first derivative bound on $\phi$. Choose $A_0\delta<\gamma/2$. For the free mirror form with the actual splines this yields
\[
B_0=\pi[B_{{\rm f},\rho}(\phi,\phi)]+O_*(u^{\eta'}),
\qquad\eta'>0.
\]

For the relative estimate, take $r=y-y'$ and $C=h_c$ in Lemma~\ref{l:longlines}. In the conventions of that lemma,
\[
\begin{aligned}
\partial_{y_i}\partial_{y'_j}\mathscr K_0(y,y')
&=-\partial_{ij} C(r)+O(\ee^{-c'|r|}),\\
\mathscr K_{1/2}(y,y')&=S_{\rm f}(r)+O(\ee^{-c'|r|}).
\end{aligned}
\]
For $z=s-\ii x$, $D_R=\partial_s-\ii\partial_x=2\partial_{\bar z}$, reflection takes $D_R$ to $-D_R$. Consequently
\[
-D_{R,1}D_{R,2}C(z_1-z_2)=D_R^2 C(z_1-z_2)
=\frac{2g_0}{(\bar z_1-\bar z_2)^2}.
\]
The three monomial types in $V_{\rm t}$ of \eqref{e:oppblocks} have orthogonal images in
\[
E^L_+\otimes B^R,\qquad
E^L_+\otimes E^R_+\otimes E^R_-,\qquad
E^L_-\otimes\bigwedge^2 E^R_+ .
\]
Here $E^{L,R}_\pm$ are odd one-particle spaces of the indicated charges and $B^R$ is the ordinary right derivative space. The first row contains one ordinary particle. The last two have different left charges. Under \eqref{e:segstar} the odd word is reversed before contraction, so pairing its first particle with the $j$-th gives sign $(-1)^{j-1}$. This is determinant expansion, with the standard positive exterior norm for the independent indices $i<j$. The one-particle normalizations reduce to
\[
\int_0^\infty\ee^{-\rho p}\dd p=\rho^{-1},\qquad
\int_0^\infty p\ee^{-\rho p}\dd p=\rho^{-2}.
\]
Thus at point separation the matrix is $\rho^{-3}G$ with $G\ge c_0\id$. For a bounded displacement $\zeta$ the ratio of the continuum factors is
\[
\frac{\rho^3}{(\rho+\zeta)(\rho+\bar\zeta)^2}
=1+O(\rho^{-1}).
\]
Use one continuous position per vertex for all its legs, then integrate against the two unit-mass splines of bounded total variation. An error in a line costs $O(\rho^{-2}\rho^{-2}+\rho^{-1}\rho^{-3})$ in the first row and $O(\rho^{-2}\rho^{-1}\rho^{-1})$ in the other two. This also bounds the off-diagonal errors. Consequently
\begin{align*}
|\rho^3 B_{{\rm f},\rho}(h,h)-G(h,h)|
&\le C\rho^{-1}|h|^2 ,\\
\rho^3\Re B_0
&\ge \tfrac12 c_0\|\phi\|_2^2-CR^k\rho^3u^{\eta'}
\ge c_1R^{-k'} .
\end{align*}
It matters that $\rho^{-1}$ multiplies the squared norm. Since $\rho^3R^{k'}u^\eta\to0$, the upper bound on $|B_0|$ is impossible. Hence $\mu=0$. By \eqref{e:Yrelative}, $b=d=e=Y=0$. Since $B=0$, \eqref{e:killr} gives $r=0$. The inverse in \eqref{e:onesquare} gives $F^{\rm d}=0$ through order two. Thus \eqref{e:oneaxD} gives the two equations. Both lifts start at the same $J$ by triangularity and the uniqueness in \eqref{e:single}. Multiply both by $\pi\ii d_R$ as in \eqref{e:jstar}. The right axes give the other two lifts with the corresponding common multiplier. Lemma~\ref{l:removeQ} proves the local assertion.
\end{proof}

\subsection{Two nonzero roots in the creation basis}
Choose the common normalization of the left current in \eqref{e:jstar} by
\[
\pi_{\rm par}A_1j_*=j^{\rm f}=\sum_i:\chi^i\bar\chi^i:,\qquad
\langle\chi^i(z)\bar\chi^j(w)\rangle_{\rm f}=\delta^{ij}/(z-w) .
\]
Here $A_1$ is the reading at weight one. For $x=A_1j_*$, \eqref{e:parallelb} gives $\|x\|\le\|j^{\rm f}\|+O_*(u^\eta)\|x\|$. Absorption yields $\|x-j^{\rm f}\|_\infty=O_*(u^\eta)$. Take $q=+1,-1$ for $\alpha=a,b$, respectively, in \eqref{e:oneaxD}. For a one-leg term at order $\alpha$ the required spin is now $3/2\bmod4$. An ordinary dual leg costs two. An odd dual leg of weight $3/2$ has spin $\pm1/2$. At order $\alpha^2$ two dual legs cost at least $3>1+2/2$. Thus both low tables are empty. In \eqref{e:oneaxD} prescribe $y=0$ and only the zeroth reading $x$. By $LTj_*=j_*$ we have $c_0=0$, and the other rows have no slots for $c$. The inverse and \eqref{e:cell-inv} give one unique lift over $\C[\alpha]/(\alpha^3)$,
\begin{equation}\label{e:samelift}
\begin{aligned}
\widehat J_q&=j_*+\alpha K_q+\alpha^2 K'_q,\qquad
\mathbf T_{1,\alpha}\widehat J_q=\widehat J_q,\\
(1-T_{22})K'_q&=T_{20}j_*+T_{21}K_q,\qquad
\|\widehat J_q-\mathbf I x\|=O_*(u).
\end{aligned}
\end{equation}
Here $T_{ij}$ are the triangular blocks. In $T_{20}$ we include the second kernel coefficient and the ordered products of two first coefficients of different factors. By \eqref{e:oneaxD} the density derivative has a single representative $\mathscr B_q$. Since $\mathfrak d[j_*]=0$, uniqueness in \eqref{e:single} gives $B_{q,0}=0$. Put $F_q=B_{q,1}$. Then
\begin{equation}\label{e:sameroot}
\begin{aligned}
[\mathscr B_q]&=\mathfrak d[\widehat J_q],&
\mathbf T_{1,\alpha}\mathscr B_q&=\mathscr B_q,& \mathfrak d[\mathscr B_q]&=0,\\
\mathscr B_q&=\alpha F_q+\alpha^2 B_{q,2},&
[F_q]&=(\mathfrak d[\widehat J_q])_\alpha,&
L^{3/2}T F_q&=F_q .
\end{aligned}
\end{equation}
In \eqref{e:oneprec} replace $x$ by $j^{\rm f}$, paying $O_*(u^\eta)$ in the test. At zero target momentum $m_0(0)=1$. Lemma~\ref{l:heatcomm} transfers the free derivative through normal ordering. By \eqref{e:off}, writing $P=2\partial_z$,
\[
A(\psi_+\bar\psi_+)=-\psi_+P\bar X,\qquad
B(\psi_+\bar\psi_+)=(P X)\bar\psi_+.
\]
The first minus sign comes from passing the first odd leg. Let $a_\pm\ne0$ be the factors changing the original generators to the normalized legs, including the sign of the divergence. Then, in the chosen order,
\begin{equation}\label{e:samefree}
\begin{aligned}
F_+^{\rm f}&=-a_+\sum_i:\chi^iP\bar X^i:,\qquad
F_-^{\rm f}=a_-\sum_i:P X^i\bar\chi^i:,\\
\|A_{3/2}F_q-F_q^{\rm f}\|_\infty
+\|F_q-\mathbf I F_q^{\rm f}\|_{++}&=O_*(u^\eta).
\end{aligned}
\end{equation}
For the second norm use \eqref{e:vcolumn} at $D_X=1$. We may take the stronger support exponent in both solves by the margin in \eqref{e:shortcover}, and use uniqueness at the original exponent. The free mirror form of either monomial is the product of the one-odd-leg and one-derivative forms used in \eqref{e:vpositive}. It is strictly positive at unit separation. Use \eqref{e:detect} on the two reflected boxes and then \eqref{e:planeword} to get a nonzero reading on a sufficiently large ordinary NS period. Thus both roots are detected before any use of translation generators.

For a disk containing just the indicated center, Lemma~\ref{l:removeQ}, \eqref{e:oppreal} and \eqref{e:jstar} give in separated words
\begin{equation}\label{e:Qj}
\mathcal Q_q(f)j=\lambda_* F_q,\qquad
\mathcal Q_q(f)\bar j=0,\qquad
\lambda_*=-\pi\ii d_L\ne0 .
\end{equation}
The right version uses $\widetilde\lambda_*=\pi\ii d_R$ and interchanges $j,\bar j$. The original vector flux fixes the normalization of both identities.

To apply Lemma~\ref{l:slope}, let $z=x+\ii s$. In chirality $\tau=\pm1$,
\[
P_\tau=\partial_x-\ii\tau\partial_s
=-\ii\tau(\partial_s+\ii\tau\partial_x).
\]
Pass to the unit creation basis of \eqref{e:signhyp} by dividing out the fixed factors in \eqref{e:samefree}, the factor $-\ii\tau$ and the one-particle phases. Label the resulting roots $Z_1,Z_2$ by their complex types. On a real plane with $J_M e_1=e_2$ the odd output indexes rows and the ordinary input indexes columns. Thus
\[
M_1=\frac12\binom{1}{\ii}(1,-\ii)=\frac{\id+\ii J_M}{2},
\qquad M_2=\overline{M_1}=\frac{\id-\ii J_M}{2}.
\]
These are parallel, so the formulas agree on frame overlaps. As $M_1+M_2=\id$ and $-\ii(M_1-M_2)=J_M$, the actual pair
\begin{equation}\label{e:IJactual}
X_{\id}=Z_1+Z_2,\qquad X_{J_M}=-\ii(Z_1-Z_2)
\end{equation}
satisfy \eqref{e:signhyp} and hence \eqref{e:weaksl}, in the \emph{same} odd momentum $q_{\rm f}=-\tau/2$, with the same $c_P$ of \eqref{e:cP}. We still have to identify the physical energy change of these two measurements.

\subsection{A contour on the same axis}
\begin{lemma}\label{l:axis2}
Let the contour of charge $q$ surround just $F_q$ in a separated word. Its limiting insertion is zero.
\end{lemma}
\begin{proof}
In \eqref{e:sameroot}, multiplication by the even parameter $\alpha$ identifies $\C[\alpha]/(\alpha^2)$ with the ideal $(\alpha)$ modulo $\alpha^3$ as modules. Since
\[
\mathbf T_{1,\alpha}(\alpha G)
=\alpha\mathbf T_{3/2,\alpha}G,\qquad
\mathfrak d(\alpha[G])=\alpha\mathfrak d[G],
\]
where the factor $\sqrt L$ comes once from rescaling the fine input, we obtain a lift with zero density derivative,
\begin{equation}\label{e:axislift2}
\mathscr B_q=\alpha G_q,\qquad G_q=F_q+\alpha B_{q,2},\qquad
(1-\mathbf T_{3/2,\alpha})G_q=0,\qquad
\mathfrak d[G_q]=0\bmod\alpha^2 .
\end{equation}

For clarity, expand the density of this insertion using \eqref{e:axisreference}. Keep the letter on the right for the odd direction $F_q$. Since $\alpha$ is even,
\begin{equation}\label{e:axiscontact}
\begin{aligned}
[G_q]&=\ee^{V_*(\alpha)}(Z^0)'_{K(\alpha)}(F_q+\alpha B_{q,2}),\\
0&=\mathfrak d\big([\alpha]\,[G_q]\big)\\
&=\mathfrak d\big((Z^0)' B_{q,2}
+(Z^0)''(K_1,F_q)+V_1 (Z^0)' F_q\big).
\end{aligned}
\end{equation}
The last term differentiates the reference exponential. Only the middle term uses two activity directions with their original exclusions. Apply Lemma~\ref{l:removeQ} with $J=F_q,\ F=G_q,\ d=3/2,\ e=Y=0$. In \eqref{e:pairedmove} the weight is $w=2$ and $L^{w+2-d}=L^{5/2}$. Thus the identity on doubly periodic lattices gives the required test at every fixed level, and \eqref{e:sourcepair} gives zero in the limit.
\end{proof}

\subsection{A phase between two contours}
We now take limits in words containing the original contours, the vertices \eqref{e:jvertices}, \eqref{e:sameroot}, moving columns \eqref{e:rootseq} and their reflections. Assume that the varying regions and all boxes are pairwise separated. First use fixed starting splines. To pass to smooth tests at the center, apply \eqref{e:fourcircles} separately to the integrals on the two sides of a replacement. Specifically, for a test starting at $b$ and a first discrepancy at remaining level $l$, an independent homogeneous vertex of weight $h\le2$ costs at most
\[
\|u_b\|_1
\begin{cases}
L^{h(l-b)},& l\ge b,\\
C_u L^{(b-l)/4},&l<b
\end{cases}
\le C_u L^{2l} L^{b/2}\|u_b\|_1 .
\]
The first factor uses the full mask, the second \eqref{e:freeanchor}. A change of weight from $h$ to $h+1/2$ when removing a contour multiplies the coefficient at starting level $b$ by $L^{b/2}$. This follows by grouping the finest multiplier $L^{m/2}$ as $L^{(m-b)/2}L^{b/2}$. Both tails are still summable by \eqref{e:splitcost}. For a moving spectator use \eqref{e:multiweight}. This proves continuity of the replacements for smooth tests without estimating a fused vertex at a free anchor in a growing number of steps.

Here is the dependence on the number of spectators in Lemma~\ref{l:removeQ}. For $r$ physical vertex entries of either parity, first use the coefficient of the $r$ distinct letters in \eqref{e:ordtrans} on the fine side. A letter records an activity variation, so this operation introduces no output derivative. With $a$ original contours, each summand of \eqref{e:outerC} uses at most two output derivatives per contour. Thus the count in \eqref{e:8zero} is at most $2a\le8$, independently of $r$. Removing one contour uses at most two further original contours in that lemma. A moving spectator with starting level $b$ at remaining height $l$ costs
\[
C_u\|u_b\|_1
\begin{cases}
L^{h(l-b)+l/4},&l\ge b,\\
L^{(b-l)/4+b/4},&l<b
\end{cases}
\ \le\ C_u L^{(h+1/4)l} L^{b/2}\|u_b\|_1 .
\]
At fixed $r$ the product changes only the constant to the power $l+1$ in \eqref{e:closedstep} and contributes $A_{\mathbf b}$ from \eqref{e:multiweight}. Thus \eqref{e:stepconv} holds for these exterior columns as well. After a contour is represented by a vertex, that vertex counts among the $r$ entries. Later integrations of Laurent coefficients are on separated annuli of the limiting distributions.

Take $v$ smooth, one inside and zero outside, locally constant in a neighborhood of every prescribed box and contour variation. Put $h=L^{-m}$, $v_i^0=v(h(i+o))$, $o=(-1/2,-1/2)$, $\tau_\nu f(i)=f(i+e_\nu)$ and
\[
A_\nu=\tfrac12(1+\tau_\nu^{-1}),\qquad
A_\nu(\tau_\nu-1)=\nabla_\nu^c=\tfrac12(\tau_\nu-\tau_\nu^{-1}),
\qquad \chi=(A_1 A_2)^{\rm t}v^0 .
\]
Use \eqref{e:bare} with this phase. On each prescribed support first project the complete activity to its charge. Let $Q_{\rm in}$ be the sum of the inside charges, including a contour with its entire charge when its varying band is inside. With $\mathcal B_m$ the other prescriptions, we get
\begin{equation}\label{e:realphase}
\begin{aligned}
\cV_m&=-\sum_i\chi_i(\delta J^0)_i\\
&=\sum_i\big((\nabla_1^c v^0)_i R_2^{\rm v}(i)
-(\nabla_2^c v^0)_i R_1^{\rm v}(i)\big),\\
\left|\langle(\cV_m-Q_{\rm in})\mathcal B_m\rangle\right|
&\le C^{m+1}\ee^{-cL^m}.
\end{aligned}
\end{equation}
The first equality on the second line uses $(\nabla_\nu^c)^{\rm t}=-\nabla_\nu^c$. For the last line the integral of $\sum_i\chi_i r_i$ applied to the complete product vanishes. On its prescribed entries the derivative agrees with the charge up to terms whose supports leave a constant region. Restoring each such support costs the long path bound in \eqref{e:movetop}. This reasoning permits an arbitrary constant on each of the prescribed neighborhoods, with the corresponding weighted charge sum.

In the two spin combinations of $R^{\rm v}$ subtract $\Pi_\pm$ of \eqref{e:vertexp}. A remainder starting at $b$ now costs, after factoring out the summable test coefficient,
\[
C_u\sum_{l=0}^m c_l \theta^{m-\max(l,b)},\qquad
c_0=1,\qquad c_l=C_u^{l+1}\ee^{-c_u L^{l-1}}\quad(l>0).
\]
Indeed \eqref{e:fourcircles} at the first discrepancy has all the independent vertices already summed to that level. Up to that step the subtracted vertex carries its full mask or has reached $b$, exactly as in \eqref{e:decaying}. The bound tends to zero by dominated convergence, first for fixed $b$, then in the sum over the starting levels. No condition on $\theta L^{1/4}$ is used. Finally $h^{-1}\nabla_\nu^c v^0$ converges as a sampled test to $\partial_\nu v$ with $C^{12}$ error $O_v(h^2)$. In the limit \eqref{e:jvertices} gives
\begin{equation}\label{e:phase}
\begin{aligned}
\cV(v)&=-\frac1{2\pi\ii}\int dv\wedge(j\,dz-\bar j\,d\bar z),\\
\langle\cV(v)\mathcal B\rangle&=Q_{\rm in}\langle\mathcal B\rangle .
\end{aligned}
\end{equation}
Indeed the projected one-form is $-2\pi\ii(R_1^{\rm v}\,dx+R_2^{\rm v}\,dy)$ in these integrals. All identities below hold inside unnormalized words, and ordering refers to the original ordered product.
In the contour identities below, $f$ and $v$ are disk functions on the
common lift, one inside and zero outside. They enclose the same prescribed
entries as the contour, with their varying bands separated from the
insertions. We use the same convention on the right.

\begin{proposition}\label{p:supercircle}
For a left axis of charge $q$ define $H_q=-q\lambda_*F_q$. On a disk in a common lift,
\begin{equation}\label{e:Hactual}
\begin{aligned}
\bar\partial H_q&=0,\qquad
\mathcal Q_q(f)=-\frac1{2\pi\ii}\int dv\wedge H_q\,dz
=\frac1{2\pi\ii}\oint H_q\,dz,\\
(H_q)_{(0)}j&=-q H_q,\qquad
(H_q)_{(0)}\bar j=0,\qquad (H_q)_{(0)}H_q=0 .
\end{aligned}
\end{equation}
Here $X_{(0)}Y$ denotes the coefficient of the simple pole about the second insertion. On the right take $\widetilde H_q=-q\widetilde\lambda_* \widetilde F_q$, reversing the contour orientation in the original plane.
\end{proposition}
\begin{proof}
Place the varying band of $v$ strictly between those of an inner test $f$ and an outer test $g$. They enclose the same prescribed entries. For another contour keep its varying region outside this intervening annulus. By \eqref{e:moveone}, $\mathcal Q_q(g)=\mathcal Q_q(f)$ when the phase insertion is absent. By \eqref{e:phase}, with $Q$ the enclosed charge before inserting either contour,
\[
\begin{aligned}
\mathcal Q_q(g)\cV(v)-\cV(v)\mathcal Q_q(f)
&=Q\mathcal Q_q(g)-(Q+q)\mathcal Q_q(f)=-q\mathcal Q_q(f)\\
&=-\frac{\lambda_*}{2\pi\ii}\int dv\wedge F_q\,dz .
\end{aligned}
\]
For the last equality, $\cV$ is even. The test $g-f$ about any small box supporting $dv$ is one. Subtract a local contour around this box and use \eqref{e:moveone}. Then \eqref{e:Qj} gives the displayed integral by a finite partition. Vary $v$ by a compactly supported test in such a box. The left side after the charge computation is unchanged. Thus for every test $\phi$ there,
\[
0=\int d\phi\wedge H_q\,dz
=2\ii\int \bar\partial\phi\,H_q\,dx\,dy .
\]
Every separated box can be used in this way. The distributional Cauchy--Riemann equation gives a holomorphic representative in that variable. Stokes' formula on the annulus gives the contour in \eqref{e:Hactual}. The first two residues follow from \eqref{e:Qj}. For the third, $F_q$ is already an actual homogeneous input of charge $q$ in \eqref{e:realphase}. First support the center test in a box where $f=1$, and take a disjoint surrounding annulus. Lemma~\ref{l:axis2} gives
\begin{equation}\label{e:actualsame}
[(z-y)^{-1}]\langle H_q(z)H_q(y)\mathcal O\rangle
=-q\lambda_*\langle\mathcal Q_q(f)F_q(y)\mathcal O\rangle=0 .
\end{equation}
This uses only the Laurent coefficient on the annulus. For the right axis the minus sign of $\bar j\,d\bar z$ in \eqref{e:phase} cancels the reversal of orientation. For the pair $a,b$ the term $d_C c=-ab$ survives in the mixed coefficient, so the calculation of Lemma~\ref{l:axis2} applies only to the same-axis residue.
\end{proof}

\section{The stress tensor and its action on scalars}\label{s:stress}
\subsection{Detection in the weight-two space}
In Section~\ref{s:commonpole} take $w=1$ and $D_2=1$ or the $D$ of \eqref{e:YD}. Assume only holomorphicity at the first position in separated products. We use the notation
\[
(X_1{}_{(p-1)}X_2)(y)=[v^{-p}]X_1(y+v)X_2(y),\qquad
h=d_1+d_2-p,\qquad p\ge1 .
\]
\begin{proposition}\label{p:realpoles}
If $p>d_1+d_2$, the coefficient vanishes. For an even neutral pair with spin $s_1+s_2-p=\pm h\bmod4$, the following representatives exist in all separated integrals, provided holomorphicity at the first position holds also with the separating tests used below.
\begin{equation}\label{e:realpoles}
\begin{array}{cc|l}
h&D_2&X_1{}_{(p-1)}X_2\\ \hline
0&1&\tau_0(K_p)\,\id\\
1&1&\Pi_\pm K_p\\
2&1&Z_p,\quad L^2T Z_p=Z_p\\
0,1&D&Z_p,\quad L^hT Z_p=Z_pD
\end{array}
\end{equation}
All fixed columns in the last two lines are uniquely determined by their separated readings.
\end{proposition}

\begin{proof}
The two recursions of \eqref{e:readsource} give
\[
\Xi_m=\mathcal L_0\mathcal S_h^m K_p+
\sum_{l=1}^m E_l \mathcal S_h^{m-l} K_p+e_m .
\]
For a prescribed parent and its mask, the free-anchor argument of \eqref{e:freeanchor} applies before averaging the child positions. The prescribed and the nearest parent differ by a bounded mask displacement, absorbed in $Q/L+O(1)<Q$. Since the mask is a probability and $\|D_2^{-1}\|\le 1+Cu^2$, for half-integral weights we have
\[
h<0\quad\Longrightarrow\quad
\|\mathcal S_h^j\|\le C_u L^{(h+1/4+1/8)j}
\le C_u L^{-j/8}.
\]
The recursion gives $\Xi_m\to0$. By \eqref{e:exactann} this proves the first assertion for arbitrary starting splines and then, by \eqref{e:splitcost}, for smooth tests. No charge restriction was used. When $h=0,\ D_2=1$, use \eqref{e:taufixed}. The unit $I$ deletes the center because $T^m e\to I$, and the actual $e$ multiplies the uncollected density by one. A discrepancy with the other prescribed boxes at the insertion level has cost at most $C^{m+1}\ee^{-cL^m}$. For $h=1,\ D_2=1$ apply \eqref{e:vertexp} in the same recursion.

For the remaining cases $\|\mathcal S_h^m\|_{\rm ess}\le o(1)\|D_2^{-m}\|=o(1)$ by \eqref{e:vGbounds} at $m=O(\log R)$. In a fixed column with $h=0$, $TX=XD$ implies
\[
(z-T)^{-1}X=X(z-D)^{-1},\qquad
\Pi_{\rm win} X=X,\qquad X=Y B_0 .
\]
For the middle equality integrate around the corresponding clusters of Proposition~\ref{p:targetcluster}, transforming the spectral parameter as in that proposition. The $\pi$-orthonormal basis of the fixed target window has finite size. In this basis \eqref{e:YD} and \eqref{e:detect} at a pair of mirror boxes give the Gram matrix $1+O_*(u^\eta)$ for some $\eta>0$. Thus $B_0$ is detected. At $h=1$ use the first nonzero image on a Jordan chain and \eqref{e:vpositive}, as for \eqref{e:Zconstant}.

It remains to detect $S X=X$, $S=L^2T$. In this case, with $a=AX$, \eqref{e:vcolumn} gives $X=F_*a,\ Ca=0$. The critical monomials are, in each chirality,
\[
\partial P,\qquad PP,\qquad(\partial\psi)\psi,\qquad
P\psi\psi,\qquad\psi\psi\psi\psi .
\]
Here $P$ is a differentiated ordinary letter, and $\partial$ has the corresponding chirality. Indeed equality of the absolute spin and the weight requires every letter to be tangent and all signs equal. The weight partitions of two by positive integers and half-integers now give the list. Include both signs since their characters agree. The normal sign is even. Normalize $\|a\|_\infty=1$ and apply \eqref{e:vsmooth} to this single column. With $\phi=Ka$,
\[
\|\phi-a\|_\infty=O_*(u^2),\quad
\|\phi\|_{C^2}=O_*(1),\quad
\|X-I\phi\|=O_*(u),\quad
\|\phi\|_2^2\ge cR^{-k}.
\]

At mirror separation one, different occupation numbers of the two chiralities, ordinary and odd, are orthogonal. In the five spaces the creation amplitudes, up to nonsingular constant factors, are
\[
p^{3/2}a_i,\quad (p_1p_2)^{1/2}b_{ij},\quad
p_1d_{ij}-p_2d_{ji},\quad
p_1^{1/2}e_{ijk},\quad f_{ijkl},
\]
with independent symmetric and exterior coordinates where appropriate. Each further derivative multiplies the one-particle amplitude in \eqref{e:vpositive} by a momentum. Integrate the squares on the positive orthant with density $\exp(-\sum p_i)$. For the differentiated odd pair the derivative distinguishes the two legs. With unit one-particle normalizations, $\int_0^\infty p^j\ee^{-p}\dd p=j!$ gives
\[
\begin{aligned}
\tfrac12\sum_{ij}\int_0^\infty\!\!\int_0^\infty
|p d_{ij}-q d_{ji}|^2\ee^{-p-q}\dd p\,\dd q
&=2\|d\|^2-\Re\langle d,d^{\rm t}\rangle\\
&=\|d_{\rm sym}\|^2+3\|d_{\rm alt}\|^2 .
\end{aligned}
\]
Thus both parts, including every diagonal coefficient, are detected. Each other block gives a positive multiple of its coefficient norm squared. Small fixed mirror boxes preserve a positive least eigenvalue as in \eqref{e:vpositive}. Consequently
\begin{equation}\label{e:stresspositive}
\rho^4\langle X^\sharp X\rangle_{\rho,\chi}
\ge c_1\|\phi\|_2^2-C R^{k_1}u^\eta>0
\end{equation}
by \eqref{e:detect}. Every mirror used above is allowed in Proposition~\ref{p:supercircle}, since \eqref{e:rootseq} holds for the fixed column with its own inverse powers. On sufficiently large ordinary NS periods the plane detection persists by \eqref{e:planeword}. Lemma~\ref{l:onepole} now proves the last two lines of \eqref{e:realpoles}.
\end{proof}

\subsection{Identifying the second pole}
Write $k=k_{\rm e}$ and $j=\lambda_* j_*$. We use the unrescaled $F_q$. Propositions~\ref{p:supercircle} and \ref{p:realpoles} give the principal part, in every allowed exterior word,
\begin{equation}\label{e:Fopp}
F_+(w+v)F_-(w)\ \sim\
\frac{A_F\id}{v^3}+\frac{b_*j_*(w)}{v^2}
+\frac{C^{+-}(w)}v .
\end{equation}
The double pole has spin one. At this point $j_*$ is known to be holomorphic only in a restricted set of readings. We determine $b_*$ before using holomorphicity in any larger set.

Use the $\rho$ of \eqref{e:detect}. Average $x,w$ independently over disks of radii $<1/16$ about $1,0$, respectively, using smooth radial probabilities. Denote this average by $\mathbb E$. Two applications of the mean value formula give $\mathbb E(x-w)^{-2}=1$. Let $\chi_0$ be another smooth radial probability, supported on $1/5<|v|<1/4$. Put $p^i=P X^i$ and $\bar p^i=P\bar X^i$, with $P=2\partial_z$
on both fields as in \eqref{e:samefree}. The bar conjugates the target
coordinate only. By \eqref{e:logG}, for $z\ne w$,
\[
\langle\bar p^i(z)p^j(w)\rangle_{\rm f}
=4\delta^{ij}\partial_z\partial_w h_c(z-w)
=-\frac{2g_0\delta^{ij}}{(z-w)^2}.
\]
The contact variance $\kappa_0$ does not enter this coefficient.
Set $A_{\rm f}=2n g_0 a_+a_-\ne0$. First integrate in the relative angle, then use \eqref{e:detect} at two positions. This gives
\begin{equation}\label{e:I3}
\begin{aligned}
I_u&=\rho^4\mathbb E\int v^2\chi_0(v)
\langle j_*(\rho x)F_+(\rho(w+v))F_-(\rho w)\rangle_{\rm pl}\,\dd^2v\\
&=b_*\rho^2\mathbb E\langle j_*(\rho x)j_*(\rho w)\rangle_{\rm pl}
=b_*\big(n+O_*(u^\eta)\big).
\end{aligned}
\end{equation}
Instead apply \eqref{e:detect} directly at the three positions. By \eqref{e:samefree} the odd pairs in order of occurrence are $(1,4),(2,3)$, of positive sign. The ordinary pair contributes $-2g_0/v^2$. One trace remains. Consequently
\[
\begin{aligned}
I_u&=\mathbb E\int v^2\chi_0(v)
\frac{A_{\rm f}}{v^2(x-w-v)(x-w)}\,\dd^2v+O_*(u^\eta)\\
&= A_{\rm f}\mathbb E(x-w)^{-2}+O_*(u^\eta)
= A_{\rm f}+O_*(u^\eta).
\end{aligned}
\]
Apply the same test with $v^3\chi_0(v)$ to the pair $F_+,F_-$, omitting the first position and using $\rho^3$. Since deletion has plane value one and $|n+O_*(u^\eta)|\ge n/2$ in \eqref{e:I3}, we obtain
\begin{equation}\label{e:bnonzero}
A_F=A_{\rm f}+O_*(u^\eta),\qquad
b_*=\frac{A_{\rm f}}n+O_*(u^\eta)\ne0 .
\end{equation}
For any separated word, compute its double-pole coefficient by a fixed relative circle. A common $\bar\partial_w$ differentiates both $F$'s with $v$ fixed and gives zero. By \eqref{e:bnonzero} this proves $\bar\partial j=0$ in that word. It gives $\partial\bar j=0$ on exchanging chiralities.

For a holomorphic and an antiholomorphic field in this list put $C(v,w)=\langle X(w+v)\widetilde X(w)\mathcal E\rangle$. Then
\[
(\partial_w-\partial_v)C=0,\qquad
[v^{-p-1}](\partial_w-\partial_v)C=p[v^{-p}]C
\]
if $p$ is the largest pole order. Finiteness was proved in Proposition~\ref{p:realpoles}. Thus all these mixed principal parts vanish. With the second field holomorphic, only the $j$ integral of \eqref{e:phase} contributes to its charge.

\subsection{The charge brackets}
For two left fields use
\[
[X_\lambda Y](w)
=\frac{1}{2\pi\ii}\oint_{|v|=r}\ee^{\lambda v}X(w+v)Y(w)\,\dd v
=\sum_{j\ge0}\frac{\lambda^j}{j!}X_{(j)}Y(w).
\]
We recall the contour identities, including their signs. Integration by parts in $v$ gives the first. The second follows by differentiating the center with the first position displaced by a fixed $v$. Interchanging the fields and moving the center back by Taylor expansion gives the third.
\begin{equation}\label{e:sesqui}
\begin{aligned}
[(\partial X)_\lambda Y]&=-\lambda[X_\lambda Y],\\
[X_\lambda\partial Y]&=(\partial+\lambda)[X_\lambda Y],\\
[X_\lambda Y]&=-(-1)^{|X||Y|}[Y_{-\lambda-\partial}X].
\end{aligned}
\end{equation}
In the last expression the derivative acts on the coefficient to its right. Take three separated circles, integrating the position $x$ of $X$ outside $y$ of $Y$, with $Z$ at $w$. Move the $x$-circle past $y$. In the new inner circle the order changes once. Around $y$ the weight is
\[
\ee^{\lambda(x-w)+\mu(y-w)}
=\ee^{\lambda(x-y)+(\lambda+\mu)(y-w)} .
\]
Thus on each coefficient we have
\begin{equation}\label{e:circleJ}
[X_\lambda[Y_\mu Z]]-(-1)^{|X||Y|}[Y_\mu[X_\lambda Z]]
=[[X_\lambda Y]_{\lambda+\mu}Z].
\end{equation}
These operations use fixed annuli and take place inside separated readings. They apply also if $Z$ is a nonchiral insertion, since only the first two positions are integrated. No field corresponding to an arbitrary state has yet been used.

Proposition~\ref{p:realpoles}, the plane normalization in \eqref{e:jvertices} and \eqref{e:phase} give
\[
[j_\lambda j]=k\lambda\id,\qquad
[j_\lambda F_q]=q F_q+\lambda B_q,\qquad
[F_q{}_0 j]=-q F_q .
\]
The last equality uses \eqref{e:Hactual}. By \eqref{e:circleJ} the zero mode $F_q{}_{(0)}$ is a derivation. Apply it to the first bracket and use \eqref{e:sesqui}.
\[
\begin{aligned}
0=[F_q{}_0[j_\lambda j]]
&=-q\big([F_q{}_\lambda j]+[j_\lambda F_q]\big)\\
&=-q\big(-qF_q+(\lambda+\partial)B_q+qF_q+\lambda B_q\big)
=-q(2\lambda+\partial)B_q .
\end{aligned}
\]
The coefficient of $\lambda$ gives $B_q=0$. Apply the same derivation to the second bracket. By Lemma~\ref{l:axis2}, $[F_q{}_0 F_q]=0$, so
\begin{equation}\label{e:samebracket}
0=q[F_q{}_0 F_q]=[F_q{}_0[j_\lambda F_q]]
=-q[F_q{}_\lambda F_q]
\quad\Longrightarrow\quad [F_q{}_\lambda F_q]=0 .
\end{equation}

Put $b_F=b_*/\lambda_*$. In \eqref{e:circleJ} use $j,F_+,F_-$, and write $P(\mu)=C^{+-}+b_F\mu j+A_F\mu^2\id/2$. We obtain
\[
\begin{aligned}
[j_\lambda C^{+-}]+b_F k\lambda\mu\id
&=[j_\lambda P(\mu)]=P(\lambda+\mu)-P(\mu)\\
&=b_F\lambda j+A_F(\lambda^2/2+\lambda\mu)\id .
\end{aligned}
\]
The plane unit is nonzero. Comparison of the $\lambda\mu$ terms, \eqref{e:bnonzero} and \eqref{e:twoaxes} yield
\begin{equation}\label{e:kbf}
k b_F=A_F,\qquad
\lambda_*=\frac{k b_*}{A_F}=1+O_*(u^\eta),\qquad
b_F=\frac{A_{\rm f}}{n}+O_*(u^\eta)
\end{equation}
after possibly decreasing $\eta>0$. These equalities fix the relative normalizations without dividing by any twisted partition function.

\subsection{An actual stress vertex}
Apply Proposition~\ref{p:realpoles} to both orders of the two odd fields. Write $C^{q,-q}=F_q{}_{(0)}F_{-q}$ for the resulting weight-two inputs. We denote the stress tensor by $\mathsf T$, keeping $T$ for unscaled transfer. Define
\begin{equation}\label{e:realstress}
\mathsf T=\frac{C^{+-}+C^{-+}}{2 b_F},\qquad
L^2T\mathsf T=\mathsf T .
\end{equation}
Common translation of the two arguments in a relative annulus shows that $\bar\partial\mathsf T=0$. Uniqueness in \eqref{e:realpoles} makes $\mathsf T$ independent of the choice of annulus. A change by a target isometry in $\Gamma$ preserves the physical current and the axis and therefore preserves the unique lift in \eqref{e:samelift}. The two residues, and hence $\mathsf T$, are invariant. The third identity in \eqref{e:sesqui} applied to the polynomial $P(\lambda)$ gives
\begin{equation}\label{e:FT}
\begin{aligned}
C^{+-}-C^{-+}&=b_F\partial j,\\
[F_q{}_\lambda F_{-q}]
&= b_F\big(\mathsf T+q(\partial/2+\lambda)j
+k\lambda^2\id/2\big).
\end{aligned}
\end{equation}
The first equality holds in separated readings. The constant term in $\mu$ in the calculation of \eqref{e:kbf} gives
\[
[j_\lambda\mathsf T]=\lambda j,\qquad
[\mathsf T_\lambda j]=(\partial+\lambda)j.
\]
Next use \eqref{e:circleJ} with $F_q,F_q,F_{-q}$ and $\mu=\lambda$. The right side vanishes by \eqref{e:samebracket}. Since $[F_q{}_\lambda j]=-qF_q$,
\begin{equation}\label{e:TF}
\begin{aligned}
0&=2[F_q{}_\lambda[F_q{}_\lambda F_{-q}]]
=2b_F\big([F_q{}_\lambda\mathsf T]-(\partial/2+3\lambda/2)F_q\big),\\
[\mathsf T_\lambda F_q]&=(\partial+3\lambda/2)F_q .
\end{aligned}
\end{equation}
Finally apply $\mathsf T_\lambda$ to $P(\mu)$. The two terms of \eqref{e:circleJ} give
\[
[\mathsf T_\lambda P(\mu)]
=(\lambda/2-\mu)P(\lambda+\mu)
+(\partial+\mu+3\lambda/2)P(\mu).
\]
It suffices to take $\mu=0$. Divide by $b_F$. The current terms on the right are
\[
\tfrac{\lambda}{2}\big(\tfrac12\partial+\lambda\big)j+
\big(\partial+\tfrac32\lambda\big)\tfrac12\partial j
=\tfrac12(\partial+\lambda)^2j
=\tfrac12[\mathsf T_\lambda\partial j] .
\]
The scalar term is $(\lambda/2)k\lambda^2/2$, and the two stress terms add to $(\partial+2\lambda)\mathsf T$. We have proved
\begin{equation}\label{e:vir}
[\mathsf T_\lambda\mathsf T]
=(\partial+2\lambda)\mathsf T+\tfrac k4\lambda^3\id,\qquad
c_L=c_R=3k .
\end{equation}
Here the right-hand calculation uses $\bar z,\bar j,\widetilde F_q,\overline{\mathsf T}$ and the same $k$ of \eqref{e:twoaxes}. The largest-pole argument after \eqref{e:bnonzero} applies to these weight-two fields as well. The fourth-order coefficient $3k/2>0$ detects $\mathsf T$ in the plane. It remains to identify its action on the geometric probes and to prove $k=n$.

\subsection{Testing the stress tensor with two other entries}
For $X_i$ take the moving scalar columns $Y$ of \eqref{e:YD}, or neutral weight-one columns $S X_i=X_i D_i$ of the indicated chirality with $\|D_i-1\|=O_*(u^2),\ \|A X_i\|_\infty\le1$, or their mirrors. Use a fixed target window. Denote $a=h_1+h_2$ and use the scale $\rho$ of \eqref{e:detect}. If $X_i\ne0$, Lemma~\ref{l:loc} after normalization, or \eqref{e:YD}, gives \eqref{e:detectinput}. These bounds are uniform on the unit ball in the finite label space.

For smooth tests of the three scaled positions with separated supports, choose a radial probability $\chi_1$ on a relative annulus around $x$, small enough to miss the other two positions. Write $X_i$ for $X_i(\rho z_i)$ within the following formula. By \eqref{e:realstress},
\begin{equation}\label{e:T4}
\begin{aligned}
&\rho^{2+a}\langle \mathsf T(\rho x)X_1X_2\rangle_{\rm pl}\\
&\quad=\frac{\rho^{3+a}}{2 b_F}\sum_{q=\pm1}\int \chi_1(v)v\,
\langle F_q(\rho(x+v))F_{-q}(\rho x)X_1 X_2\rangle_{\rm pl}\,\dd^2v .
\end{aligned}
\end{equation}
The factor $\rho$ is the actual displacement multiplier of the simple pole. Apply \eqref{e:detect} on the right, to four separated inputs. In the free contraction for $q=1$, contracting the ordinary pair leaves
\[
\frac{A_{\rm f}}{n v^2}:\chi^i(x+v)\bar\chi^i(x):
\quad\Longrightarrow\quad
\frac{A_{\rm f}}n:\partial\chi^i\bar\chi^i:
\]
in the simple pole. Reversing the order gives $-(A_{\rm f}/n):\chi^i\partial\bar\chi^i:$. Contraction of the odd pair in either order gives $-a_+a_-:\bar p^i p^i:$. Double contraction has no simple pole. Thus, by \eqref{e:kbf}, the result of \eqref{e:T4} is the free test at $x,z_1,z_2$ with common target point integrated against $\pi$, $\mathsf T$ replaced by
\begin{equation}\label{e:omegaL}
\omega_L=\sum_{i=1}^n\left(
-\frac{:\bar p^i p^i:}{2g_0}
+\frac{:\partial\chi^i\bar\chi^i:-:\chi^i\partial\bar\chi^i:}{2}
\right),
\end{equation}
and error $O_*(u^{\eta'})$ for some $\eta'>0$. This estimate makes no assumption on the size of the representative $\mathsf T$ as $u\downarrow0$.

\subsection{The simple pole is the coordinate derivative}
Use $x_+=z,\ x_-=\bar z$ and the corresponding notation $\partial_\sigma,j_\sigma,\mathsf T_\sigma$ for $\sigma=\pm$. Let $Y_f$ be a scalar from \eqref{e:YD}. By Proposition~\ref{p:realpoles} there are endomorphisms $Q_\sigma,B_\sigma$ of $V_0$ and weight-one columns $\mathcal P_\sigma$ with
\begin{equation}\label{e:scalarbr}
\begin{aligned}
[j_\sigma{}_\lambda Y_f]&=Y_{Q_\sigma f},&
[\mathsf T_\sigma{}_\lambda Y_f]&=\mathcal P_\sigma f+\lambda Y_{B_\sigma f},\\
[D,Q_\sigma]&=[D,B_\sigma]=0,&
L T\mathcal P_\sigma&=\mathcal P_\sigma D .
\end{aligned}
\end{equation}
Indeed at weight zero the entire image of each intertwiner lies in $Y V_0$, and $TY=YD$ gives the commutators by injectivity.

Average $y,z_0$ over fixed mirror boxes in scaled coordinates. Take boxes of radii $<1/16$ at unit separation. Use radial probabilities $\chi_2$ on $1/5<|v|<1/4$ for the double pole and $\chi_1$ on $1/40<|t|<1/32$ for \eqref{e:T4}. The four positions $y+v+t,y+v,y,z_0$ stay separated and their joint change of variables has absolute Jacobian one. With $v_\sigma=v,\bar v$, respectively, we obtain
\[
\begin{aligned}
M(g,f)&=\mathbb E\langle Y_g^\sharp(\rho z_0)Y_f(\rho y)\rangle_{\rm pl}
=(g,f)_{L^2(\pi)}+O_*(u^\eta)\|g\|\|f\|,\\
M(g,B_\sigma f)
&=\rho^2\mathbb E\int v_\sigma^2\chi_2(v)
\langle Y_g^\sharp(\rho z_0)\mathsf T_\sigma(\rho(y+v))
Y_f(\rho y)\rangle_{\rm pl}\,\dd^2v\\
&=O_*(u^{\eta'})\|g\|\|f\| .
\end{aligned}
\]
In the last line use \eqref{e:T4} with an inner relative annulus of smaller radius than the inner radius of $\chi_2$. The free scalar has no legs with which $\omega_L$ or its right version could contract. Since $M$ has inverse norm at most two,
\begin{equation}\label{e:smallB}
\|B_\sigma\|\le C R^k u^{\eta'} .
\end{equation}

\begin{theorem}\label{t:translation}
On the whole of this column and in every separated word one has
\begin{equation}\label{e:scalartranslation}
\mathcal P_\sigma f=\partial_\sigma Y_f .
\end{equation}
\end{theorem}
\begin{proof}
First realize the distributional derivative as a vertex. Use the same parent displacement as in \eqref{e:exactann}. Integration by parts gives
\[
\begin{aligned}
-\delta^{-1}\mathbb E_a\int (\partial_\sigma\beta)(r)
\langle Y_f(\delta(a+r))\mathcal E\rangle\,\dd^2 r
&=\mathbb E_a\int \beta(r)
\langle\partial_\sigma Y_f(\delta(a+r))\mathcal E\rangle\,\dd^2 r\\
&=\int\beta(y)\langle\partial_\sigma Y_f(y)\mathcal E\rangle\,\dd^2y .
\end{aligned}
\]
The derivative of the spline still has six continuous derivatives. Apply the proof of Lemma~\ref{l:parent} with the single test $-\partial_\sigma\beta$ and $h=1$. Here there is no internal collision. The extra inverse length is exactly the factor $L^m$ in the exterior functional. The argument of Lemma~\ref{l:onepole} with the last line of \eqref{e:realpoles} gives a column $\mathcal D_\sigma$ representing this derivative and satisfying $LT\mathcal D_\sigma=\mathcal D_\sigma D$. In particular both terms in
\[
C_\sigma=\mathcal D_\sigma-\mathcal P_\sigma,\qquad
LT C_\sigma=C_\sigma D
\]
have the same vertex space, character and matrix $D$.

In this proof it suffices to keep the same chirality. Suppress $\sigma$. The two differentiated residues satisfy
\[
\begin{aligned}
\mathsf T_{(1)}\partial Y_f
&=[\lambda](\partial+\lambda)(\mathcal P f+\lambda Y_{Bf})
=\partial Y_{Bf}+\mathcal P f,\\
[\mathsf T_\lambda\mathcal P f]
&=[\mathsf T_0[\mathsf T_\lambda Y_f]]
+[[\mathsf T_\lambda\mathsf T]_\lambda Y_f]\\
&=[\mathsf T_0[\mathsf T_\lambda Y_f]]
+\lambda[\mathsf T_\lambda Y_f],\\
\mathsf T_{(1)}\mathcal P f&=\mathcal P B f+\mathcal P f .
\end{aligned}
\]
For the second line deform the outer contour using \eqref{e:circleJ}. The central part of \eqref{e:vir} has zero bracket, and $\partial+2\lambda$ acting on the first entry gives $-\lambda+2\lambda=\lambda$. Subtraction gives, on every exterior test,
\begin{equation}\label{e:diffcolumn}
\mathsf T_{(1)} C f=C B f .
\end{equation}

We use this identity on the full finite column, so that no quotient by a kernel of readings is needed. Suppose $C\ne0$. By \eqref{e:vcolumn}, $A C\ne0$. Normalize the entire column by $X=C/\|A C\|_\infty$. Lemma~\ref{l:loc} gives the column $\phi$ in \eqref{e:vsmooth}. Choose a unit vector $f$ with $\|\phi f\|_2^2\ge cR^{-k}$. On the mirror boxes of \eqref{e:vpositive} write
\[
M_X(g,f)=\rho^2\mathbb E
\langle (Xg)^\sharp(\rho z_0) (X f)(\rho y)\rangle_{\rm pl}.
\]
The proof of \eqref{e:vpositive} used only \eqref{e:detectinput} for the two entries once $\phi$ had been found. Thus
\[
M_X(f,f)\ge c_1 R^{-k_1},\qquad
\|M_X\|\le C_1 R^{k_2} .
\]
Use \eqref{e:T4} in the double-pole integral with these same entries. In \eqref{e:omegaL}, contraction with $p^i$ gives the double pole $p^i$, and with each odd letter it gives half that letter. For a product of two odd letters, the two single contractions add, and a double contraction, if present, has order three. Coefficients at the common target point are frozen. Thus the free double pole is the identity on the whole weight-one table of this chirality. By \eqref{e:diffcolumn} and \eqref{e:smallB},
\[
\begin{aligned}
c_1 R^{-k_1}
&\le M_X(f,f)
\le |M_X(f,Bf)|+C R^{k_3}u^{\eta''}\\
&\le C_1 R^{k_2}\|B\|+C R^{k_3}u^{\eta''}
=o(R^{-k_1}).
\end{aligned}
\]
This is impossible for small $u$. Therefore $C=0$. We have used no estimate on a preimage in the label space or on the conditioning of an eigenbasis of $D$.
\end{proof}

In particular the sum of the two possible orders of the zero-mode contours of $F_+,F_-$ on $Y_f$ is $b_F\partial Y_f$, by \eqref{e:circleJ}, \eqref{e:FT} and $(\partial j)_{(0)}=0$. This identifies the infinitesimal translation on the actual scalar column.

\subsection{Which moments vanish at infinity}
Fix a product $\mathcal Y$ of three scalar insertions on separated compact boxes in the plane. For $X=j,\mathsf T$ put $a=1,2$, respectively. The two-point reading of $X$ with its actual mirror label $X^\sharp$, with the reflection already made on the second position, satisfies
\[
|\langle X(z)X^\sharp(w)\rangle_{\rm pl}|
\le C_u |z-w|^{-2a}.
\]
Indeed the first position is holomorphic and common translation leaves the reading unchanged. The factor $L^{-2a}$ under dilation therefore leaves only exponent $-2a$ in its Laurent series. This uses the engineering weight of the mirror input, before identifying any adjoint on the circle.

Take $R_m=R_0L^m$ and on a fixed annulus $1<|v|<2$ choose a smooth radial probability density $\chi$. Partition it as $\sum_\nu\chi_\nu$, with $\nu$ running over the four signed coordinate directions and $v\cdot\nu\ge c>0$ on the corresponding supports. For a nonnegative integer $q$ write
\[
\begin{aligned}
V_{\nu,m}&=\int\chi_\nu(v)v^{q+1} R_m^a X(R_m v)\,\dd^2v,\\
M_q&=\frac1{2\pi\ii}\oint z^q\langle X(z)\mathcal Y\rangle_{\rm pl}\,dz
=R_m^{q+1-a}\sum_\nu\langle V_{\nu,m}\mathcal Y\rangle_{\rm pl}.
\end{aligned}
\]
Use a fixed reflection line normal to $\nu$ beyond the inner boxes. For $R_0$ large, the two supports in the reflected pairing have distance at least $c'(R_l+R_m)$. Consequently
\[
\begin{aligned}
|\langle \Theta_\nu V_{\nu,l} V_{\nu,m}\rangle_{\rm pl}|
&\le C_u\frac{(R_lR_m)^a}{(R_l+R_m)^{2a}}
\le C_u L^{-a|l-m|},\\
\Big\|\sum_{m=0}^{N-1}R_m^{q+1-a}V_{\nu,m}\Big\|_\nu^2
&\le C_u\sum_{l,m<N}L^{-a|l-m|}
\le C_u N\frac{1+L^{-a}}{1-L^{-a}}
\qquad(q+1\le a).
\end{aligned}
\]
Here $R_0\ge1$. The squared norm of the inner word involves six separated insertions and is finite by \eqref{e:planeword}. Since $M_q$ is independent of $m$, summing the contour formula and applying \eqref{e:planepos} gives
\[
|M_q|\le \frac1N\sum_\nu\|\mathcal Y\|_\nu
\Big\|\sum_{m=0}^{N-1} R_m^{q+1-a}V_{\nu,m}\Big\|_\nu
\le C_{u,\mathcal Y} N^{-1/2}.
\]
Letting $N\to\infty$ yields
\begin{equation}\label{e:outmom}
M_q=0\quad (0\le q\le a-1).
\end{equation}
We use this result through degree one only. The reflected argument works on the other side.

\subsection{A finite scalar window with no infinitesimal symmetries}
We use $H_0=\Delta_M/2$. For a trilinear form $m$, denote by $\mathfrak d_Z m$ the sum of its three evaluations after applying $Z$ to one argument. We recall the triple product criterion \cite[Theorem 1 and its proof]{Schaefer}. We give the short argument for the specified operator $U$ with the two volumes normalized.

\begin{lemma}\label{l:isometry}
Suppose $U$ is a real unitary identification of the scalar $L^2$ spaces of two closed Riemannian manifolds with probability volume. Assume $U1=1$, $U H_0=H'_0 U$, and for finite eigenfunction sums,
\[
\pi'((Uf)(Ug)(Uh))=\pi(fgh).
\]
Then $U$ is pullback by a unique isometry.
\end{lemma}
\begin{proof}
The graph norm identities for $(1+H_0)^j$ give a continuous isomorphism on $C^\infty$ by elliptic regularity in both directions. Approximate smooth functions by their spectral partial sums in a Sobolev norm of order greater than half the dimension of either manifold. Using $\bar h$ as the third argument, we obtain
\[
\langle Uh,(Uf)(Ug)\rangle=\langle h,fg\rangle
=\langle Uh,U(fg)\rangle,\qquad (Uf)(Ug)=U(fg).
\]
For each target point $x'$, $f\mapsto(Uf)(x')$ is a unital character. If its kernel had no common zero, some finite sum of squares of real functions in the kernel would be strictly positive by compactness. Its smooth inverse would put one in the kernel. Thus there is a common zero $F(x')$. Apply this to $f-(Uf)(x')1$ to get $Uf=f\circ F$. Smooth functions separate points. Applying $U$ and $U^{-1}$ to smooth embedding coordinates shows that $F$ is a diffeomorphism. Finally
\begin{equation}\label{e:restoremetric}
g^{-1}(df,dh)=fH_0 h+hH_0 f-H_0(fh)
\end{equation}
is preserved by $U$. The differentials span each cotangent space.
\end{proof}

Choose finitely many real spectral polynomials $a_i$ with $\sum_i\dd a_i\otimes\dd a_i\ge c g$, by $C^1$ approximation of smooth embedding coordinates. We shall use the following estimate twice.
\begin{lemma}[Transfer to a lower spectral band]\label{l:down}
For a fixed finite family of connection Laplacians $H'=\nabla^*\nabla/2$ there exist $0<\epsilon<d<C_0$, $h^\dagger,c_1>0$ such that, for $h\ge h^\dagger$,
\begin{equation}\label{e:down}
\begin{aligned}
Z_h&=\id_{|H'-h|\le\epsilon\sqrt h},\qquad
D_h^-=\id_{[h-C_0\sqrt h,h-d\sqrt h]}(H'),\\
&\sum_i\|D_h^- a_i Z_h v\|_2^2\ge c_1\|Z_h v\|_2^2 .
\end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
Let $v=Z_hv,\ \|v\|_2=1$, $R'=H'-h$. Write $m_j$ for the moments of the sum $\nu$ of the spectral measures of $R'/\sqrt h$ on $a_iv$. We have $m_0\le C$, $\|R'v\|\le\epsilon\sqrt h$, and
\[
[H',a_i]=-\nabla_{\nabla a_i}+H_0a_i,\qquad
[a_i,[H',a_i]]=|\dd a_i|^2,\qquad
\|\nabla v\|_2^2\ge 2(h-\epsilon\sqrt h).
\]
Using the second identity in the first moment and the first in the second gives
\begin{equation}\label{e:geomom}
\begin{aligned}
|m_1|&=\frac1{\sqrt h}\left|\sum_i\left(
\Re\ip{a_i^2v}{R'v}+\tfrac12\|\dd a_i\,v\|^2\right)\right|
\le C(\epsilon+h^{-1/2}),\\
\sqrt{hm_2}&=\Big(\sum_i\|a_iR'v+[H',a_i]v\|^2\Big)^{1/2}
\ge \sqrt c\|\nabla v\|_2-C(1+\epsilon\sqrt h).
\end{aligned}
\end{equation}
Since the principal symbol of $H'$ is scalar, the double commutator with $H'$ has order at most two. Elliptic regularity and the spectral interval imply
\[
\begin{aligned}
(R')^2 a_i v&=a_i(R')^2v+2[H',a_i]R'v+[H',[H',a_i]]v,\\
h\sqrt{m_4}&\le C\big(\epsilon^2 h+\|R'v\|_{H^1}+\|v\|_{H^2}\big)
\le C'(1+h).
\end{aligned}
\]
First take $\epsilon$ small and $h$ large to obtain $m_2\ge c_2>0$ and $m_4\le C_4$ uniformly. Decrease $\epsilon$ further and increase $h^\dagger$ to get
\[
\begin{aligned}
\int_{s<0}|s|\,\dd\nu
&=\tfrac12\bigg(\int|s|\,\dd\nu-m_1\bigg)
\ge\tfrac12\big(m_2^{3/2}m_4^{-1/2}-|m_1|\big)\ge c_3>0,\\
C_0\,\nu([-C_0,-d])&\ge c_3-dm_0-C_0^{-3}m_4\ge c_3/2 .
\end{aligned}
\]
For the last line take $d$ small, $C_0$ large, then $\epsilon<d$. This proves \eqref{e:down}.
\end{proof}

\begin{lemma}[Rigidity on a finite spectral window]\label{l:rigid}
On the nonflat simply connected factor one may enlarge any given finite spectral window to a complete window $V$ so that, for $m(f,g,h)=\pi(fgh)$ and all $Z\in\operatorname{End}_\C(V)$,
\begin{equation}\label{e:rigid}
\kappa\|Z\|\le \|[Z,H_0|_V]\|+\|\mathfrak d_Zm\|,
\qquad \kappa>0 .
\end{equation}
The conclusion holds on every larger complete finite window, with a possibly different constant.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{l:down} to the trivial line bundle, taking $h=\lambda$, $H_0v=\lambda v$, $\lambda_0=h^\dagger$. Then
\begin{equation}\label{e:geodesc}
\sum_i\|\id_{H_0<\lambda}a_i v\|_2^2\ge c_1\|v\|_2^2
\qquad(\lambda>\lambda_0).
\end{equation}

Let $V_*$ contain the required initial window, all $a_i$, and all levels up to $\lambda_0$. For each larger complete window let $\mathscr K$ be the kernel of the right side of \eqref{e:rigid}. Its elements preserve each level, so restriction to a smaller complete window preserves both equations. This restriction is injective down to $V_*$. Indeed, if $Z$ vanishes there but is nonzero, take the first level $\lambda$ with $Zv\ne0$. For $H_0w=\lambda' w,\ \lambda'<\lambda$,
\[
0=(\mathfrak d_Zm)(a_i,v,\bar w)=\langle w,a_i Zv\rangle .
\]
This contradicts \eqref{e:geodesc} applied to $Zv$.

In a real eigenbasis the equations have real coefficients. If all the kernels were nonzero, their real images in $\operatorname{End}_{\R}(V_*^{\R})$ would stabilize to a nonzero subspace by finite dimension. Pick $Z_*\ne0$ there. Its unique extensions in the kernels agree on overlaps. On finite sums write their union as $Z$. Testing $\mathfrak d_Zm=0$ on $1,1,1$ and $1,f,h$ gives
\[
Z1=0,\qquad Z^{\rm t}=-Z .
\]
Exponentiate separately on each eigenspace, forming $U_s=\bigoplus_\lambda \exp(s Z_\lambda)$ for $s\in\R$. These operators are real unitaries. On any three finite sums,
\[
\frac{d}{ds}m(U_sf,U_sg,U_sh)
=(\mathfrak d_Zm)(U_sf,U_sg,U_sh)=0 .
\]
By Lemma~\ref{l:isometry}, $U_s$ is induced by an isometry. It is a smooth family, as can be seen on a finite spectral embedding. Such an embedding exists by the $C^1$ stability of embeddings of compact manifolds. Its infinitesimal generator is a Killing field and vanishes by \eqref{e:nokill}, contrary to $Z_*\ne0$. Thus the kernel vanishes on some finite window and, by restriction, on every larger one. Minimize on the unit sphere after complexification to obtain \eqref{e:rigid}.
\end{proof}

\subsection{Both weights in the original scalar coordinates}
Choose $V$ as in Lemma~\ref{l:rigid} before choosing the upper bound on $u$. Take three smooth tests of mass one on separated boxes at the scale of \eqref{e:detect}. On them let $C_u$ be the plane trilinear form on \emph{three original} entries $Y_f,Y_g,Y_h$. By \eqref{e:YD} and \eqref{e:detect},
\[
H_u=\frac{1-D}{u^2}=\frac{\log L}{2\pi}H_0|_V+O_*(u^{1/3}),\qquad
\|C_u-m\|=O_*(u^\eta).
\]
The errors in the commutator and the action on the trilinear form are bounded by $2\|H_u-(\log L)H_0/(2\pi)\|\,\|Z\|$ and $3\|C_u-m\|\,\|Z\|$. Absorption in \eqref{e:rigid} therefore yields
\begin{equation}\label{e:rigidu}
\kappa'\|Z\|\le\|[Z,H_u]\|+\|\mathfrak d_Z C_u\| .
\end{equation}

Before taking the fixed tests let $C(\mathbf z;\mathbf f)$ be the three-point distribution. With $z_{i,+}=z_i,\ z_{i,-}=\bar z_i$, shrink the contours of \eqref{e:outmom} to the three boxes. By \eqref{e:scalarbr} and \eqref{e:scalartranslation},
\[
\mathfrak d_{Q_\sigma} C=0,\qquad
\sum_{i=1}^3 z_{i,\sigma}\partial_{i,\sigma}C
=-\mathfrak d_{B_\sigma}C .
\]
The first equation with \eqref{e:rigidu} gives $Q_\sigma=0$. Integrate the sum and $\ii$ times the difference of the two second equations along dilations and rotations. In the pullback of a distribution, for dilation $z\mapsto\ee^s z$ the test is $\ee^{-6s}\phi(\ee^{-s}\mathbf z)$, and for rotation it is $\phi(\ee^{-\ii\theta}\mathbf z)$. Consequently
\[
\begin{aligned}
C(\ee^s\mathbf z;\mathbf f)
&= C(\mathbf z;\ee^{-s(B_++B_-)}\mathbf f),\\
C(\ee^{\ii\theta}\mathbf z;\mathbf f)
&= C(\mathbf z;\ee^{-\ii\theta(B_+-B_-)}\mathbf f).
\end{aligned}
\]
Each matrix acts on all three inputs. Compare the meshes $h=L^{-j}$ and $h/L$ simultaneously at the three positions. For the normalized spline $\beta_{h,l}(z)=h^{-2}\beta(z/h-l)$,
\[
\begin{aligned}
L^2\beta_{h,l}(Lz)&=\beta_{h/L,l}(z),\qquad YD^{-j}=YD^{-j-1}D,\\
C(L\mathbf z;\mathbf f)&=C(\mathbf z;D\mathbf f).
\end{aligned}
\]
For rotations take a full turn. The pullback of the distribution of the three ordered even scalars is then the identity, with no change of order or of the spin frame on a scalar. Compare the two identities before smearing. Since $[B_\sigma,D]=0$, for
\[
Z_1=(\log L)(B_++B_-)+\log D,\qquad
Z_2=-2\pi\ii(B_+-B_-)
\]
we have $[Z_i,H_u]=0$ and $C_u(\ee^{Z_i}\mathbf f)=C_u(\mathbf f)$. By \eqref{e:smallB}, $Z_i\to0$ and $\|\mathfrak d_{Z_i}\|\le3\|Z_i\|$. The three actions on the argument slots commute. Hence, using the convergent logarithm near the identity,
\[
\ee^{\mathfrak d_{Z_i}} C_u=C_u
\quad\Longrightarrow\quad
\mathfrak d_{Z_i} C_u
=\log\big(\ee^{\mathfrak d_{Z_i}}\big)C_u=0 .
\]
Equation \eqref{e:rigidu} gives $Z_1=Z_2=0$. Thus
\begin{equation}\label{e:scalarweight}
Q_+=Q_-=0,\qquad B_+=B_-=\Delta/2,\qquad
\Delta=-\log D/\log L .
\end{equation}
This is exact at each sufficiently small positive $u$. We still view $\Delta$ as a matrix, without a choice of a positive form making it self-adjoint.

\section{Modes on the positive circle}\label{s:modes}
\subsection{Testing a residue against its own mirror}
Use a spatial circle of circumference one, writing $s,x$ for Euclidean time and position, and
\[
\ell=2\pi,\qquad w_\tau=\ell(s-\ii\tau x),\quad \tau=\pm1,\qquad
H=H_{\rm abs}/\ell .
\]
For the left frame $w_+=-\ii\ell z$ multiply a field of weight $h$ by $(\ii/\ell)^h$, with a fixed lift, and use the conjugate change on the right. Then, for example, $(\ii/\ell)^3(z_1-z_2)^{-3}=(w_1-w_2)^{-3}$ and $\partial_{w_+}=(\ii/\ell)\partial_z$. This linear change produces no constant term in the stress.

Let $I=(-a,b)$ have positive end lengths. Write $K_I(\Phi)$ for the Hilbert--Schmidt operator in \eqref{e:markedalign} on a separated word with supports in the interior. Allow a fixed spatial twist. Different words may overlap each other. If $D_0=\sum_i a_iK_I(\Phi_i)$, ordinary time closure gives
\begin{equation}\label{e:mirrormode}
\|D_0\|_2^2=\sum_{i,j}\bar a_i a_j\,
\mathcal Z(\Theta\Phi_i,\Phi_j).
\end{equation}
Every vertex above, including the stress tensor of \eqref{e:realstress}, satisfies \eqref{e:rootseq}; so does its reflected label, with all offsets reflected. To check holomorphicity or a residue, fix a summand on the mirror side and apply the separated identity to the original side. If desired replace $j,\mathsf T$ on the exterior by the thick annuli of \eqref{e:Fopp}, \eqref{e:realstress}, reversing both entries and conjugating their coefficients on reflection. Thus the proof uses only the allowed words, with no simultaneous doubling of the number of original odd contours.

In particular a derivative test against $\partial_{\bar w_\tau}$ in that variable gives $D_0=0$. By \eqref{e:multiweight} and \eqref{e:mirrormode} we have a Hilbert--Schmidt valued distribution. On a smaller disk convolution with a smooth radial probability gives a strongly smooth function. Every continuous linear functional takes the same value on this convolution and the original distribution by the scalar mean value property. Thus the kernel is holomorphic in Hilbert--Schmidt norm, with other distribution variables still tested. For a radial probability $\chi$ on a compact annulus of positive inner radius we similarly obtain
\begin{equation}\label{e:HSresidue}
\begin{aligned}
\int\chi(z)z^p K_I(X(v+z),Y(v))\,\dd^2z
&=\frac1{2\pi\ii}\oint z^{p-1}K_I(X(v+z),Y(v))\,dz\\
&=K_I((X_{(p-1)}Y)(v)).
\end{aligned}
\end{equation}
For the last equality use \eqref{e:mirrormode} on the difference. A unit coefficient deletes the insertion and integrates its test. Distributions supported on the diagonal vanish on this annulus. In a contour deformation the boundary of the deleted disk contributes exactly the displayed residue. The variable of a scalar may be left smeared throughout. Overlap of time projections causes no problem when the two-dimensional supports are separated.

\subsection{Time differences and the mode number}
For the spectral projections $P_e,P_f$ of $H$ define
\[
K_{ef}(s,x)=\ee^{\ell(be+af)} P_e K_I(X(w_\tau))P_f .
\]
Peeling the two empty ends in \eqref{e:markedalign} shows that this is independent of their lengths. Moving the insertion later by $d$ decreases the left propagation by $d$ and increases the right propagation by $d$. Hence, first for the admissible dense set of displacements, then by continuity,
\[
K_{ef}(s+d,x)=\ee^{\ell(e-f)d}K_{ef}(s,x),\qquad
(\partial_s-\ii\tau\partial_x)K_{ef}=0.
\]
These equations give, with $S(v)$ the actual spatial action on the normalized circle,
\begin{equation}\label{e:moder}
\begin{aligned}
r&=f-e,\qquad
K_{ef}(s,x)=\ee^{-r w_\tau} P_e X_r P_f,\qquad
[H,X_r]=-rX_r,\\
S(-v)X_r S(v)&=\ee^{\ii\ell\tau rv}X_r .
\end{aligned}
\end{equation}
The last line is at admissible angles only. Space translation moves the sample $x$ to $x+v$ with the convention of \eqref{e:spacelap}. By \eqref{e:therm} and invariance of the fields under the target group, $r$ is integral except for an odd NS current, for which $r\in\Z+1/2$. Put the mode equal to zero on each input for which the output energy is absent. Thus $X_r$ preserves the algebraic direct sum $\mathscr C$ of the finite-dimensional energy spaces of $H$.

Orient the spatial line so that the imaginary part of $w_\tau$ increases. As $\dd w_\tau=-\ii\ell\tau\dd x$, the increment of $x$ is $-\tau$ in one circuit. The monodromies cancel. Thus on every energy block and hence by strong integration,
\begin{equation}\label{e:modetrace}
\begin{aligned}
\ee^{-\ell bH}X_r\ee^{-\ell aH}
&=\frac1{2\pi\ii}\int_{\rm up}
\ee^{rw_\tau}K_I(X(w_\tau))\,\dd w_\tau,\\
\|\ee^{-\ell bH}X_r\ee^{-\ell aH}\|_1
&\le C_{a,b,d_-,d_+}\ee^{-\ell\min(d_-,d_+)|r|},
\quad 0<d_-<a,\quad 0<d_+<b.
\end{aligned}
\end{equation}
For the estimate put $s=-d_-$ for $r>0$, $s=d_+$ for $r<0$. Split off a further empty positive interval near $b$, and use $\|UV\|_1\le\|U\|_2\|V\|_2$ with \eqref{e:therm}. The zero mode is covered by increasing the constant. For arbitrary real positive end lengths one can use slightly shorter admissible lengths, retaining the two strict margins.

\step{Moving a mode past a smeared field}
We give the deformation with smooth tests. This will allow us to take the second insertion to be a sampled scalar. Write $W=U+\ii V=w_\tau$, with the positive measure $\dd U\,\dd V$, and write $W'$ for the second position. Let $g$ be a $C^6$ test there. On separated compact boxes, \eqref{e:multiweight} and \eqref{e:mirrormode} give
\[
\|K_I(X,Y;Hg)\|_2\le C\|H\|_{C^{20}}\|g\|_{C^6}.
\]
Indeed after localization expand $H$ alone in a Fourier series. Applying $(1-\Delta)^5$ in each variable costs twenty derivatives. Pairing each mode with $g$ and the fixed cutoffs leaves the convergent sum $C(\sum_{j\in\Z^2}(1+|j|)^{-4})^2$. Thus \eqref{e:HSresidue} extends to these tests. In particular the Taylor series of $\ee^{rv}$ for $v=W-W'$ can be integrated term by term on any fixed annulus.

Take smooth probability densities $\rho_-,\rho_+$ in two time bands strictly before and after $\supp g$. Let $h$ be a smooth nonincreasing cutoff equal to one near zero and supported for $0\le t<r_0^2$ on the positive axis. Choose $0<r_0<\pi$ so small that every relative disk lies between the two bands. In its unique local lift put
\[
\begin{aligned}
A(U)&=\int_{-\infty}^U(\rho_--\rho_+)(t)\,\dd t,\qquad
\chi(v)=-h'(|v|^2)/\pi,\qquad \int\chi\,\dd^2v=1,\\
H&=\ee^{rW}(A(U)-h(|v|^2)),\\
\partial_{\bar W}H&=\tfrac12\ee^{rW}(\rho_--\rho_+)(U)
+\pi\ee^{rW'}\chi(v)v\ee^{rv}.
\end{aligned}
\]
Extend the disk cutoff by zero. The test $Hg$ vanishes near coincidence. Its first-variable monodromy cancels that of $X$. Holomorphicity tested against it gives $K_I(X,Y;(\partial_{\bar W}H)g)=0$. In the first term the angular integral uses $\dd V/(2\pi)$ times $2\pi$. By \eqref{e:moder} only the mode $r$ survives, independently of $U$. The later band has a minus sign, and early insertion reverses the order of $X,Y$. In the second term use \eqref{e:HSresidue}. Divide by $\pi$ and undo the end propagation on the two specified energy blocks. We obtain, in the second variable,
\begin{equation}\label{e:smearmode}
[X_r,Y(g)]_{\rm gr}=\sum_{p\ge1}
\frac{r^{p-1}}{(p-1)!}(X_{(p-1)}Y)(\ee^{rW'}g).
\end{equation}
The strict gaps justify cutting at each band by \eqref{e:markedalign} before taking the mode. In each order at most one intermediate energy remains after angular integration. Thus this is a block identity even if $Y(g)$ has no unsmeared operator bound. For a second chiral mode we get
\begin{equation}\label{e:modecomm}
[X_r,Y_s]_{\rm gr}
=\sum_{p\ge1}\frac{r^{p-1}}{(p-1)!}
(X_{(p-1)}Y)_{r+s}
\qquad\text{on }\mathscr C .
\end{equation}
Indeed the weights are the Taylor coefficients of $\exp(r(w-v))$. For opposite chiralities the right side vanishes. The two strict time orders use actual products in \eqref{e:markedalign}. Both are evaluated with positive propagation before any projection is removed.

\subsection{Adjoints and the central shift}
Write $J_m,U_r^q,B_m$ for the affine-frame modes of $j,F_q,\mathsf T$, suppressing chirality. Since $(\partial j)_{r+s}=-(r+s)J_{r+s}$, \eqref{e:FT} and \eqref{e:modecomm} give
\begin{equation}\label{e:abmode}
\begin{aligned}
\{U^+_r,U^-_s\}
&=b_F\big(B_{r+s}-(r+s)J_{r+s}/2
+r J_{r+s}+(k/2)r^2\delta_{r+s,0}\big)\\
&=b_F\big(B_{r+s}+(r-s)J_{r+s}/2+(k/2)r^2\delta_{r+s,0}\big).
\end{aligned}
\end{equation}

For the normal $e_2$ in \eqref{e:mirrormode}, use $\mathfrak s=\mathfrak s_{\pi/2}$ of \eqref{e:starparity}. Its factor there is constant at fixed parity and charge. The opposite normal contributes the parity sign. Thus the mirror preserves the neutral current line of that chirality. On the two axes \eqref{e:invol} exchanges $a,b$ up to nonzero scalars under $\mathfrak s$, and similarly on the other side. The masks and ordered density differential transform with the fields, including their contragredient dual legs. Uniqueness in \eqref{e:samelift} and \eqref{e:sameroot}, followed by \eqref{e:starparity} on the physical output, therefore exchanges the two $F_q$ lines. This calculation is local. Hence the constants are common to the allowed twists.

Reflection sends $w_\tau$ to $-\bar w_\tau$. Removing empty propagation on fixed blocks in the adjoint relation of \eqref{e:markedalign}, and absorbing the fixed frame phases, gives
\begin{equation}\label{e:modeadj}
J_m^*=\sigma_0 J_{-m},\qquad
(U_r^+)^*=\rho_* U_{-r}^-,\qquad
(U_r^-)^*=\bar\rho_*^{-1} U_{-r}^+,
\qquad |\sigma_0|=1,\quad \rho_*\ne0 .
\end{equation}
All unbounded adjoint identities here are pairings on $\mathscr C$. To fix the signs take any unit vector $v$ at the lowest energy of a nonzero ordinary NS circle, which exists by \eqref{e:Zpositive} and Theorem~\ref{t:heat}. Every strictly positive mode kills $v$ by \eqref{e:moder}. By \eqref{e:modecomm} and \eqref{e:abmode},
\[
\begin{aligned}
0\le\|J_{-1}v\|^2&=\sigma_0\langle v,[J_1,J_{-1}]v\rangle
=\sigma_0 k,\qquad \sigma_0=1,\\
0\le\|U^-_{-r}v\|^2&=\frac{b_F}{\bar\rho_*}
\left(\langle v,B_0v\rangle+r\langle v,J_0v\rangle
+\frac{k}{2}r^2\right),
\qquad r\in\tfrac12+\Z_{\ge0}.
\end{aligned}
\]
Divide the last line by $r^2$. Since $k>0$ and $b_F\ne0$, this gives
\[
\rho_* b_F=\frac{2|\rho_*|^2}{k}
\lim_{r\to\infty} r^{-2}\|U^-_{-r}v\|^2>0 .
\]
To impose $(G_r^+)^*=G_{-r}^-$ in \eqref{e:modeadj} and normalize the stress term, choose $d_*>0$ with $\rho_* b_F d_*^2=2$. Thus
\begin{equation}\label{e:Gnormalize}
d_*=\sqrt{\frac2{\rho_* b_F}},\qquad
G_r^+=d_*U_r^+,\quad G_r^-=\rho_*d_* U_r^-,\qquad
L_m=B_m+\frac k8\delta_{m,0}\id .
\end{equation}
In particular $2B_0=2L_0-k/4$. In $[B_m,B_{-m}]$ the term $2m B_0$ is $2m L_0-km/4$. Substituting in \eqref{e:modecomm} yields
\begin{equation}\label{e:fullN}
\begin{aligned}
[L_m,L_l]&=(m-l)L_{m+l}+\tfrac k4(m^3-m)\delta_{m+l,0}\id,\\
[J_m,J_l]&=k m\delta_{m+l,0}\id,& [L_m,J_l]&=-lJ_{m+l},\\
[L_m,G_r^q]&=(m/2-r)G_{m+r}^q,& [J_m,G_r^q]&=qG_{m+r}^q,\\
\{G_r^+,G_s^-\}&=2L_{r+s}+(r-s)J_{r+s}
+k(r^2-1/4)\delta_{r+s,0}\id,\\
\{G_r^q,G_s^q\}&=0,\qquad (G_r^q)^*=G_{-r}^{-q},&
J_m^*&=J_{-m},\qquad L_m^*=L_{-m}.
\end{aligned}
\end{equation}
The last adjoint follows by taking adjoints of the mixed anticommutator for one pair with $r+s=m$. The two chiral families supercommute. At fixed energy the zero modes $L_0,J_0$ are commuting Hermitian matrices. Adding the squares in each mixed anticommutator with $s=-r$, at $r=\pm1/2$ or $0$, proves
\begin{equation}\label{e:boundsN}
L_0\ge |J_0|/2\quad (\mathrm{NS}),\qquad
L_0\ge k/8\quad(\mathrm R).
\end{equation}

\subsection{The two measurements in the same window}
Set $A_\tau=L_0^\tau,\ A=A_++A_-,\ J_{\rm geo}=A_--A_+$. Let $Y_f$ also denote the scalar on a positive circle, tested before removing the end propagators on its finite blocks. The line deformation of \eqref{e:modecomm}, now with \eqref{e:scalartranslation} and \eqref{e:scalarweight}, gives
\begin{equation}\label{e:scalarmode}
[L_m^\tau,Y_f]=\ee^{m w_\tau}
\big(\partial_{w_\tau}Y_f+\tfrac m2 Y_{\Delta f}\big),
\qquad [J_m^\tau,Y_f]=0 .
\end{equation}
Resolve $A_\tau$ on each geometric energy block. Let $\delta a_\tau$ be the output minus the input eigenvalue. For $m=0$, multiplication of the block by $\exp(-\delta a_+ w_+-\delta a_- w_-)$ gives a distribution with both first derivatives zero. It is constant in the lift. Thus on any nonzero block the absolute energy difference is $\ell(\delta a_++\delta a_-)$, and the spatial multiplier for a displacement $v$ is $\exp(\ii\ell v(\delta a_--\delta a_+))$. Together with \eqref{e:moder} and \eqref{e:fullN} this proves that the scalars, their adjoints and both sets of current modes intertwine
\begin{equation}\label{e:threecentral}
H-A,\qquad S(v)\ee^{\ii\ell v J_{\rm geo}},\qquad
\ee^{2\pi\ii J_0^\tau} .
\end{equation}
Here $v$ is admissible. In the ordinary NS sector we may replace $H$ by $G/\ell$ from \eqref{e:relheat}. The values of these intertwiners still have to be found.

Use the original width $P$. Let $\widehat P_a$ be a spectral projection of $G$, and $X_{\mathcal A}$ either of \eqref{e:IJactual}, for $\mathcal A=\id,J_M$. Denote by $\widehat M_{\mathcal A}^l$ the insertion at lattice anchor $(0,l)$ in the
(time, space) order $(s,x)$ used here, including the complete vertex probability $\beta(s,x)$ of \eqref{e:cP} and with end propagation removed on fixed blocks. In $X_{\mathcal A,r}$ absorb the fixed rotation phase of the affine chart. Reverting to lattice units gives $w_\tau=\ell(s-\ii\tau(l+x))/P$. Therefore by \eqref{e:moder}, for $r=(c-a)/\ell$,
\begin{equation}\label{e:betamode}
\begin{aligned}
\widehat P_a\widehat M_{\mathcal A}^l\widehat P_c
&= (\ell/P)^{3/2}\ee^{\ii\ell\tau r l/P}d(r)
\widehat P_a X_{\mathcal A,r}\widehat P_c,\\
d(r)&=\int \exp\big((-\ell r s+\ii\ell\tau r x)/P\big)
\,\dd\beta(s,x).
\end{aligned}
\end{equation}
The block is zero if the mode is absent. For $l+x=x'+jP$ the sign is already included, since $\exp(\ii\ell\tau rj)=(-1)^j$ on NS odd modes. Now form
\[
\widehat N_{\mathcal A}=
(P/\ell)^{3/2}\frac1P\sum_{l=0}^{P-1}
\ee^{-\ii\ell q_{\rm f}l/P}\widehat M_{\mathcal A}^l,
\qquad q_{\rm f}=-\tau/2 .
\]
For $r\in\Z+1/2$, $0\le a,c\le H_{\rm ph}$ and sufficiently large $P$,
\[
\begin{gathered}
t_r=\tau r-q_{\rm f}\in\Z,\qquad
|t_r|\le H_{\rm ph}/\ell+1/2<P,\\
\frac1P\sum_{l=0}^{P-1}\ee^{\ii\ell t_rl/P}
=\id_{\{t_r\in P\Z\}}=\id_{\{r=-1/2\}}.
\end{gathered}
\]
We conclude for both letters,
\begin{equation}\label{e:physicalhalf}
\begin{aligned}
\widehat P_a\widehat N_{\mathcal A}\widehat P_c
&=\id_{\{a=c+\pi\}}\,d_{\tau,P}\,
\widehat P_a X_{\mathcal A,-1/2}\widehat P_c,\\
d_{\tau,P}&=d(-1/2)
=\int\ee^{(\pi s+\ii\ell q_{\rm f}x)/P}\,\dd\beta(s,x)
=-\ell^{3/2}c_P .
\end{aligned}
\end{equation}
Indeed if $b_\beta=\sup_{\supp\beta}|\pi s+\ii\ell q_{\rm f}x|$, then $|d_{\tau,P}-1|\le (b_\beta/P)\ee^{b_\beta/P}\le1/2$ for large $P$. The minus sign is the early-minus-late sign in \eqref{e:backdiff}. Outside the fixed window the finite sum imposes only a congruence. It remains to recover \eqref{e:physicalhalf} for the open pieces with their pole inner products.

\subsection{A marked interval with two specified ends}\label{s:twoends}
We return to the ordinary NS space and the $\mathcal G_P$-actions of Section~\ref{s:poles}. Fix $H_*=H_{\rm ph}$. At fixed $u$ choose $H'\in(H_*,H_*+1)$ with $(H_*,H']\cap\Spec G=\varnothing$. This is possible by \eqref{e:therm}. Write $B_e$ for the column $B_x$ in \eqref{e:openpole} at $x=x_*\ee^e$, with $x_*=v_*^{-1}$. Thus $B_e$ is a column between end spaces, distinct from the stress mode. Subtract the poles inside $|z|=x_*\ee^{H'}$ and apply Cauchy's estimate to the remainder there. In operator norm this gives
\begin{equation}\label{e:openR}
\begin{aligned}
\mathcal R_j&=x_*^j[z^j](1-T(z))^{-1}
=\sum_{e<H'}\ee^{-ej} B_eB_e^*+D_j,\qquad j\ge0,\\
\|D_j\|&\le C_{u,H'}\ee^{-H'j},\qquad
\mathcal R_0=1,\quad \mathcal R_j=0\quad(j<0).
\end{aligned}
\end{equation}
Thus $\sup_{j\in\Z}\|\mathcal R_j\|<\infty$. At $j=0,1$ only the operator norm is used. In particular the identity is never traced by itself.

Take a word $I$ of $k_0$ entries, later times first. Separate the time anchors by at least five steps of $P$ rows. Write $D_I$ for their span in steps. Use the actual inputs of \eqref{e:YD} and \eqref{e:IJactual}, their translates, group images and reflected labels, including the offsets in the splines. More generally allow any fixed finite list of the columns in Section~\ref{s:roll}. Put $P_j=L^jP$. We give a bound before the final integration, on the infinite time cylinder and on a circle with the same minimum gap.

Each label keeps the positions of all its ancestors. In fact, if $y_{i,j+1}=Ly_{i,j}+d_{i,j}$ belongs to the input support $S$, then $y_{i,j}$ lies in its enlarged output support. For the small case, with selected center $z$,
\[
|y_{i,j}-z|_\infty\le C_L+\diam(S)/L
\le C_L+r/4<r .
\]
For the large case $d(y_{i,j},b(S))\le C_L<r/4$. These bounds hold for either radius, in the respective case. Components take unions of supports. Starting from the anchored leaves, this proves the inclusion at every level, including in the norm limit since a forbidden coordinate remains zero. Retain these indices even for constant coefficients. For a block $B$ at level $j$, a chain of balls joining its farthest anchors now gives
\[
\max_{i,l\in B}d(y_{i,j},y_{l,j})\le (2Q+1)N_Q(S_B).
\]
Here $d$ is the quotient distance on the relevant period. The time displacement from $L^j y_{i,0}$ is at most $C_L\sum_{a<j}L^a$. Hence distinct time anchors remain separated by at least $4P_j$ for $P$ large.

Let $D_j^\circ$ be supported on the singleton partition in \eqref{e:ordtrans}. Its factors are the exact columns $X_j^i W_i^{-j}$ of \eqref{e:anchorroll} with the original paths and mask probabilities. Write $A_j$ for the transfer there from level $j+1$ to $j$ without the factors $W_i^{-1}$, already included at the fine end. In each singleton factor summing the last digit gives
\[
(T_j^i X_{j+1}^i) W_i^{-(j+1)}=X_j^i W_i^{-j}.
\]
Thus $r_j=A_j D_{j+1}^\circ-D_j^\circ$ vanishes on the singleton partition. In any other partition spend one extra cover exponent on one nonsingleton block. This is available by \eqref{e:anchortransfer} and \eqref{e:tree-output} on the original leaves. With $K=K_{u,k_0}\ge2$ enlarged to absorb the chosen input bounds, we get
\[
\|D_j^\circ\|_+\le K^{j+1},\qquad
\|A_j\|_{+\to+}+\|A_j\|_{-\to-}\le K,\qquad
\|r_j\|_+\le K^{j+3}\ee^{-cP_j/Q}.
\]
Here \(+,-\) are two fixed norms with a spare cover margin between them. Put \(P_{j,a}=A_j\cdots A_{a-1}\), \(P_{j,j}=1\). Since \(\sum_a K^{2a+3}\ee^{-cP_a/(2Q)}<\infty\), telescoping gives
\begin{equation}\label{e:Jorder}
\begin{aligned}
U_{j;\nu}=P_{j,\nu} D_\nu^\circ
&=D_j^\circ+\sum_{a=j}^{\nu-1}P_{j,a}r_a,\qquad
U_j=\lim_{\nu\to\infty}U_{j;\nu}=A_j U_{j+1},\\
\|U_{j;\nu}\|_++\|U_j\|_+&\le C_{u,k_0}K^{j+1},\qquad
\|U_{j;\nu}-U_j\|_+\le C_{u,k_0}\ee^{-cP_\nu/(2Q)} .
\end{aligned}
\end{equation}
The constants are independent of all gaps. The exponent $c$ is independent of $k_0$ since only two anchors were used. On each partition $U_j$ remains a tensor product of the coefficients of its subwords by continuity in the projective norm. Physical exclusions still apply at the terminal integral.

\step{The cost of the occupied intervals}
Set $A_0=200(H_*+10)$, $b_1=H_*+2$. Use the intervals $J_\gamma$ in Proposition~\ref{p:interval}, keeping the ancestors in a block of marked entries. Put $S=\sum_\gamma |J_\gamma|$, counting no unused steps. On a segment of $M$ steps, for prescribed marked inputs $U_i$, we have
\begin{equation}\label{e:occupied}
\sum_{S\ge s_0} x_*^M\|\text{term}\|_{\rm end}
\le C_{u,k_0}\ee^{2M-A_0s_0}\prod_i\|U_i\|_\# .
\end{equation}
Use the trace norm with two buffered ends and the absolute value for a closed integral. To prove this, attach $\ee^{A_0|J_\gamma|}$ to each selection. In \eqref{e:stepinput} choose the available exponent greater than $A_0+8$ before decreasing $u$. The costs independent of the number of entries satisfy
\[
C(A_0+8)Q/P<a_{\rm cov}/2,\qquad
C(A_0+8)h_*< b_{\rm om}R^2/4 ,
\]
where $a_{\rm cov},b_{\rm om}$ are the available cover and omission weights. The unmarked sum at a step is $<1/8$. Normalize the marked colors and take radii $\epsilon_u/(k_0+1)$ so that their total increment is $<1/8$ as well. First apply \eqref{e:fixedselection} once on the entire segment with all constraints, or its closed version. Then drop constraints in the positive majorant. Since $|\log x_*|<1/4$, the remaining cost is at most
\[
C_{u,k_0}(1+M)^2(1+Cu^2)^M \ee^{M/4+M/4}
\le C'_{u,k_0}\ee^{2M}.
\]
Restoring each prescribed color once changes only the constant. Remove the exponential on $S\ge s_0$ to obtain \eqref{e:occupied}.

Extend $I$ by $l,r\ge1$ steps towards late and early time. Require the outer boundaries of the components containing the first and last marks to be the designated ends. They can be the same component. Include every unmarked tiling between components. Multiply the resulting sum by $x_*^{D_I+l+r}$ and denote it by $W_I^\nu(l,r)$. Define
\[
\|W\|_{b_1}=\sum_{l,r\ge1}
\ee^{b_1(l+r)}\|W(l,r)\|_1 .
\]
Each such term has $S\ge l+r$. After weighting, the factor in \eqref{e:occupied} is at most $\ee^{2D_I-(A_0-2-b_1)(l+r)}$, summable over both ends. Use \eqref{e:Jorder} on the differences with the same final labels. This gives
\begin{equation}\label{e:wordends}
\begin{aligned}
\|W_I^{\nu+1}-W_I^\nu\|_{b_1}
&\le C_{u,k_0}\ee^{2D_I-cP_\nu/(2Q)},&
\|W_I\|_{b_1}&\le C_{u,k_0}\ee^{2D_I},\\
W_I&=\lim_{\nu\to\infty}W_I^\nu,&
W_{\{i\}}^\nu(l,r)&=x_*^{l+r}\mathcal D_{i;lr}.
\end{aligned}
\end{equation}
The last identity is exact for the single letter by \eqref{e:anchorroll}. It fixes the origin for both end lengths.

\step{Separating at a specified internal gap}
Write $I=I_1I_2$ with a gap $n$ and $D_I=D_1+n+D_2$. Two intervals belong to one component only via a chain of shared steps. If the neighboring marks are in different components with inward extensions $p,q$, the intermediate steps carry exactly the unmarked sum $\mathcal R_{n-p-q}$, including the case of zero steps. In fact
\[
(D_1+l+p)+(n-p-q)+(D_2+q+r)=D_I+l+r .
\]
Any output carrying entries of both subwords lies in a component covering the gap. For this second class $S\ge l+r+n$. Use \eqref{e:occupied} first on the initial approximation, then on each successive difference at fixed final assignment. The cost in \eqref{e:Jorder} is summable. Passing to the limit at fixed $n$ yields
\begin{equation}\label{e:wordgap}
\begin{aligned}
W_I(l,r)&=\sum_{p,q\ge1}W_{I_1}(l,p)\mathcal R_{n-p-q}
W_{I_2}(q,r)+E_n(l,r),\\
\|E_n\|_{b_1}&\le C_{u,k_0}\ee^{2(D_1+D_2)-(A_0-2)n}.
\end{aligned}
\end{equation}
For consecutive subwords, the ratio between the physical sign in \eqref{e:ordsgn} for the full word and the product of the two separate signs is $(-1)^{p_{I_1}p_{I_2}}$. Moving the letters of $I_1$ to the right past the physical coefficient of $I_2$ contributes the same sign. Their product is one, so \eqref{e:wordgap} is ordinary operator composition. Reflection of a single insertion interchanges $l,r$ and takes the adjoint by \eqref{e:segstar}.

\subsection{Closing the outside gap}
Keep the internal spacings fixed, with total $D_I$. Let $n$ be the outside gap, $m=n+D_I$. Put the time seam with $g\in\mathcal G_P$ halfway along this gap. Use the completely normalized $\mathcal C_\nu$ of \eqref{e:1190}, and write $W^{\rm cut}_{\rm p}(g)$ for the action on the cut space and $W_{\rm p}(g)$ for the induced action on the external direct sum in \eqref{e:polecover}. We claim
\begin{equation}\label{e:outsidegap}
\begin{aligned}
\mathcal C_\infty(n)&=\lim_{\nu\to\infty}\mathcal C_\nu(n)\\
&=\sum_{l,r\ge1}\Tr\big(W_{\rm p}^{\rm cut}(g)W_I(l,r)
\mathcal R_{n-l-r}\big)+O_{u,k_0,D_I}(\ee^{-(H_*+1)n}) .
\end{aligned}
\end{equation}
\begin{proof}
Take $D_I<m/40$. We use the two limits in \eqref{e:Jorder} directly. Put tildes on the time-circle data and $n_j=mP_j$. All prescribed anchors at level $j$ lie in a common segment of length $n_j/16$, by the bound on the digits. Restrict to labels retaining these paths. Let $E_j$ be the time projection of Section~\ref{s:roll}, on each block about its designated anchor. Keeping the old spatial period on both sides, we have
\begin{equation}\label{e:stepwind}
\|E_j\|\le1,\qquad
B_j^\circ=\widetilde A_j E_{j+1}-E_j A_j,\qquad
\|B_j^\circ\|_{+\to-}\le C_{u,k_0}\ee^{-c n_j/Q}.
\end{equation}
Indeed projection of a retained cover does not increase its cost. Temporarily use the short projection of the cylinder background. For one kernel of \eqref{e:ordtrans} let $N,M$ be the sums of the enlarged and original fine cover numbers, respectively. Include all paths for the kernel and its tests. If $QN<\epsilon n_j,\ QM<\epsilon L n_j$, lift the intersecting supports along a spanning tree from the designated anchor. For $\epsilon$ sufficiently small, this gives a common lift for all prescribed positions. A discrepancy on a loop would require a displacement of at least $n_j$. A discrepancy at another anchor would require
\[
15n_j/16\le C Q(N+M/L)<2 C\epsilon n_j<15 n_j/16 .
\]
This argument includes a horizontal displacement at the new seam. All spatial windings have identical transport. Choose $\epsilon$ small relative to the short projection cutoff, pairing any term short on either side first. A remaining term costs $\ee^{-c n_j/Q}$ from the expanded cover or $\ee^{-c L n_j/Q}$ from the fine inputs. Restoring the actual background costs one marked difference of \eqref{e:period-solution} at level $j+1$. Apply the product difference formula, changing one kernel at a time, to obtain \eqref{e:stepwind}.

Put $\Delta_j=\widetilde U_j-E_jU_j$. By \eqref{e:Jorder},
\[
\Delta_j=\widetilde A_j\Delta_{j+1}+B_j^\circ U_{j+1},\qquad
\Delta_0=\widetilde P_{0,N}\Delta_N+
\sum_{j<N}\widetilde P_{0,j}B_j^\circ U_{j+1}.
\]
Each propagated difference stays in the weaker norm. To take $N\to\infty$ at fixed $m$, subtract the respective $D_N^\circ$ on the two sides. Comparing the singleton tensors by \eqref{e:anchorroll} and using \eqref{e:Jorder} with $j=\nu=N$ gives
\[
\|\widetilde P_{0,N}\Delta_N\|_-
\le C K^N\left(K^{N+1}\ee^{-cmP_N/Q}
+\ee^{-c'P_N/Q}\right)\longrightarrow0 .
\]
We can now bound the sum uniformly in $m$,
\begin{equation}\label{e:sumwind}
\|\Delta_0\|_-\le C\sum_{j\ge0}K^{2j+2}\ee^{-c mP_j/Q}
\le C_{u,k_0}\ee^{-c mP/(2Q)} .
\end{equation}
For the last bound reserve half the exponent and sum the other half at $m=1$. The bound $O(K^{N+1})$ for the two inputs alone would not have excluded a homogeneous solution.

Let $L_{m,g}$ be the terminal closed reading including $x_*^m$, with the actual unmarked background. Equations \eqref{e:1190} and \eqref{e:occupied} with $s_0=0$ give
\[
\mathcal C_\infty=\ee^{\epsilon_m(g)}L_{m,g}(\widetilde U_0),\qquad
\|L_{m,g}\|_{-\to\C}\le C_{u,k_0}\ee^{2m}.
\]
Consequently replacing $\mathcal C_\infty$ by $L_{m,g}(E_0 U_0)$ costs at most $C_{u,k_0}(1+m)\exp(2m-c_1mP/Q)$. This includes $\epsilon_m(g)$ with the full finite normalization $\xi_{\Lambda_\nu}$. For the unmarked background make one replacement using \eqref{e:period-solution} and \eqref{e:stepinput}, summing the step of that difference over $m$ choices. The same bound applies after decreasing $c_1$.
In the closed integral we also replace $\ee^{r_{\rm b}+r_{\rm f}}$ by one.
As in the proof of \eqref{e:shortcycle}, this factor is inside the path
integral and is absent from the interval sum \eqref{e:Jtail}.
With $T=mP$, the bound following \eqref{e:affD} gives
\[
\sup_{\rm path}|\ee^{r_{\rm b}+r_{\rm f}}-1|\le CmP^2\ee^{-cmP}.
\]
After the odd contractions, multiply the positive majorant for the closed
integral following \eqref{e:fixedselection} by this supremum, before integrating the paths.
This majorant works also when a cut is free, since \eqref{e:segCAR} uses the
full heat length and the ordinary estimate uses the Gaussian law on the circle.
Use \eqref{e:Jorder} at $j=0$ for the marked norms. The proof of \eqref{e:occupied}
at $s_0=0$ then bounds the error by $C_{u,k_0}mP^2\exp(2m-cmP)$.
This is covered by the same bound after decreasing $c_1$ if necessary.

On the open side the omitted long supports, marked or unmarked, satisfy $N_Q\ge c\delta mP/Q$. The reserved strong to weak margin in \eqref{e:Jorder} and \eqref{e:acts} pays for them with a factor $\ee^{-c_2\delta mP/Q}$. Independently restrict the occupied length to $S<m/10$ on both sides. This length alone would not control $N_Q$.

For a selection with $S<m/10$ there is an unused step in the outside gap. The components at the first and last anchors determine $l,r$ uniquely. The remaining $n-l-r$ steps carry the unmarked sum. Conversely the two specified pieces with the same restriction on $S$ close to the given terms. The first anchor already fixes the origin. Hence there is no multiplicity from choosing a starting step. Their normalizations multiply as
\[
x_*^{D_I+l+r}\,x_*^{n-l-r}=x_*^m .
\]
If the seam crosses an unmarked component, change variables on that side of the seam to move the transport to the end. The empty coefficients commute with the transport. A word of odd total parity has zero integral and trace. For an even word, moving a segment of parity $p$ across the closure contributes $(-1)^{p(0-p)}$ from the cyclic order and $(-1)^p$ from antiperiodicity, with product one. Any further grading insertion stays in $W^{\rm cut}_{\rm p}(g)$.

We can now restore the discarded terms. On the open side expand $\mathcal R$ before applying \eqref{e:occupied} once on the entire segment. At $n=l+r$ the marked factor is trace class and $\mathcal R_0=1$. At $n<l+r$ the term vanishes. There are at most $m^2$ remaining pairs $l,r$. The total error is bounded by
\[
C_{u,k_0}(1+m)^3\ee^{2m}\left(
\ee^{-c_1mP/Q}+\ee^{-c_2\delta mP/Q}+\ee^{-A_0 m/10}\right).
\]
Take $u$ small so $\min(c_1,c_2\delta)P/Q>H_*+6$. This proves \eqref{e:outsidegap} since $D_I$ is fixed and $A_0/10>H_*+6$.
\end{proof}

\subsection{One gap at a time}
In each time gap we compare finite exponential sums. Formula \eqref{e:openR} gives, for all integers $n,d\ge0$,
\begin{equation}\label{e:delay}
\left\|\mathcal R_{n-d}-\sum_{e\le H_*}\ee^{-en+ed}B_e B_e^*\right\|
\le C_{u,H'}\ee^{-H'n+H'd}.
\end{equation}
For $n<d$ the first term is zero and $\ee^{e(d-n)}\le\ee^{H'(d-n)}$. Write $\mathcal L_e X$ for the coefficient at $e$. It is unique by induction on the distinct energies,
\[
X_n=\sum_{e\le H_*}\ee^{-en}X_e'+O(\ee^{-H'n})
\quad\Longrightarrow\quad
\mathcal L_e X=X_e'
=\lim_{n\to\infty}\ee^{en}
\Big(X_n-\sum_{f<e}\ee^{-fn}X_f'\Big).
\]

In the external direct sum define
\[
M_I(a,c)=\sum_{l,r\ge1}\ee^{al+cr}B_a^*W_I(l,r)B_c ,
\qquad a,c\le H_* .
\]
Write $\mathcal L_e^{(i)}$ for the operation in the gap after the $i$-th entry, $i=k_0$ denoting the outside gap. In \eqref{e:outsidegap} the exponent error in \eqref{e:delay} costs $\exp((H_*+1)(l+r))$, paid by \eqref{e:wordends}. The resulting remainder is $O(\ee^{-H'n})$ since $H'<H_*+1$. Since $W^{\rm cut}_{\rm p}(g)B_e=B_eW_{\rm p}^{(e)}(g)$, cyclicity of the ordinary trace gives
\[
\mathcal L_e^{(k_0)}\mathcal C_\infty
=\Tr_e\big(W_{\rm p}^{(e)}(g) M_I(e,e)\big).
\]
For the gap between $I_1,I_2$ in \eqref{e:wordgap}, use
\[
al+H'(p+q)+cr
\le(H_*+1)(l+p+q+r)<b_1(l+p+q+r).
\]
The two weighted sums can be multiplied. The term involving $E_n$ is $O(\ee^{-H'n})$ since $A_0-2>H'$. We get in operator norm
\begin{equation}\label{e:sequential}
\begin{aligned}
\mathcal L_e^{(i)}M_I(a,c)&=M_{I_1}(a,e)M_{I_2}(e,c),\\
P_a M_iP_c:=M_{\{i\}}(a,c)
&=\sum_{l,r\ge1}\Lambda_a^{-l}\Lambda_c^{-r}
B_a^*\mathcal D_{i;lr}B_c,
\qquad \Lambda_e=v_*\ee^{-e}.
\end{aligned}
\end{equation}
Here $P_e$ now denotes the spectral projection of $G_{\rm p}$ on the external direct sum. In the last line we used $x_*\ee^e=\Lambda_e^{-1}$. We can apply the first line successively from the left with the other gaps fixed. This order only requires bounds at fixed remaining span.

Compute the same closed word on the positive circle. At fixed spacings $n_i\ge5$, use \eqref{e:markedalign}. For the prescribed splines all starting indices in \eqref{e:multiweight} are zero. The bound $\prod_i\|X^i W_i^{-j}\|_{++}\le K^{j+1}$ suffices in \eqref{e:firstdef} and \eqref{e:cutword}, since only the constants raised to $j+1$ change. At the finest layer the replacement of short lifts by the exact inputs of \eqref{e:anchorroll} costs $K^{\nu+2}\exp(-cL^\nu P/Q)$ on the fixed shape. This tends to zero. With two steps of empty propagation $e^{-G}$ on each side of each letter, its operator $\widetilde M_i$ is bounded and
\[
\mathcal C_\infty=\Tr\!\left(W_{\rm g}(g)\prod_{i=1}^{k_0}
\widetilde M_i\ee^{-(n_i-4)G}\right).
\]
Reserve one heat step. In trace norm, for $n\ge5$,
\[
\begin{aligned}
\left\|\ee^{-(n-4)G}-\sum_{e\le H_*}\ee^{-en+4e}\widehat P_e\right\|_1
&=\sum_{f>H_*}\ee^{-(n-5)f}\ee^{-f}\Tr\widehat P_f\\
&\le \ee^{-H'(n-5)}\Tr\ee^{-G}.
\end{aligned}
\]
Return two steps to each neighbor of the gap, so that
\[
\widehat P_a\widehat M_i\widehat P_c
=\ee^{2a+2c}\widehat P_a\widetilde M_i\widehat P_c .
\]
This is a finite block identity. For a reflected offset use the reflected anchor. If the origin is reset later by $d$, the block acquires $\ee^{-(a-c)d}$ and the adjacent heat factors supply its inverse. Apply the limits in exactly the order used on the open side. For $e_0=e_{k_0}$ and $0\le e_i\le H_*$ we have proved
\begin{equation}\label{e:mixedtrace}
\Tr\!\left(W_{\rm p}(g)\prod_i P_{e_{i-1}}M_iP_{e_i}\right)
=\Tr\!\left(W_{\rm g}(g)\prod_i
\widehat P_{e_{i-1}}\widehat M_i\widehat P_{e_i}\right).
\end{equation}
Every number of marks used here is finite. Its value affects the constants and the number of limits. The bounds $A_0,\ c_1P/Q$ and the permitted interval of $u$ were chosen independently of it.

We record the adjoints in \eqref{e:mixedtrace}. Time reflection $\Theta$ reverses the full marked path. In \eqref{e:anchorroll} short spatial projection commutes with this reversal if the anchor, the offset and the mask are all reflected. The spatial NS sign is real. The reflected normalization uses $\bar W$ on the conjugate input. Finite transfer and then its absolutely convergent limit give $X_j^{s,\theta}=\Theta X_j^s$ in this convention. By \eqref{e:segstar} and \eqref{e:sequential},
\begin{equation}\label{e:ordstar}
\begin{aligned}
P_c M_{i^\theta}P_a
&=\sum_{r,l\ge1}\ee^{cr+al}x_*^{r+l}
B_c^*\mathcal D_{i;lr}^*B_a=(P_a M_iP_c)^*,\\
\widehat P_c\widehat M_{i^\theta}\widehat P_a
&=\ee^{2c+2a}\widehat P_c\widetilde M_i^*\widehat P_a
=(\widehat P_a\widehat M_i\widehat P_c)^* .
\end{aligned}
\end{equation}
The second line uses \eqref{e:markedalign}. No projection property of $B_eB_e^*$ is used. A complex angular multiplier is conjugated and the time offset reversed. The relation is on the cylinder, so reflection imposes no condition $g=g^{-1}$ on the closing transport.

\subsection{A common unitary on the measured energy window}
\begin{proposition}\label{p:unitalign}
Between the two spectral subspaces for $[0,H_*]$ there is a unitary $V_H$ from the pole space to the positive circle such that, simultaneously,
\begin{equation}\label{e:unitalign}
\begin{aligned}
V_H G_{\rm p}&=G V_H,\qquad V_H W_{\rm p}(g)=W_{\rm g}(g)V_H,\\
V_H P_a M_iP_c&=\widehat P_a\widehat M_i\widehat P_c V_H .
\end{aligned}
\end{equation}
\end{proposition}
\begin{proof}
Include the group orbits and the actual reflected labels. In a trace move each even group action to the left by $M W(g)=W(g)(W(g)^* M W(g))$. Insert the resolution of the identity by the energy projections in every gap. The empty word is covered by \eqref{e:openpole}. Thus \eqref{e:mixedtrace} gives the ordinary trace of every word in the generators and their adjoints, including words mixing the two measurements.

It suffices to test words of bounded length. Index the nonempty joint energy and group types by $\alpha=(e,\rho)$, let $s$ be their number and $d$ the sum of the multiplicities. On either side the known matrices
\[
E_{ij}^\alpha=P_e\frac{\dim\rho}{|\mathcal G_P|}
\sum_g\overline{\rho(g)_{ij}}\,W(g)
\]
are matrix units on the representation factor by Schur orthogonality. On $Q=\sum_\alpha E_{11}^\alpha$ take the generators $E_{11}^\alpha$ of cost zero and $E_{1i}^\alpha M E_{j1}^\beta$ of cost one. Extend by zero outside this corner. The original matrix is recovered by multiplying by $E_{i1}^\alpha,E_{1j}^\beta$ and summing. Simultaneous evaluation of words of cost $\le l$ spans a subspace of $M_d\oplus M_d$, starting with dimension $s$. Equality at two consecutive stages implies stability under multiplication by every generator. Hence the span stabilizes by $l=2d^2-s$. Equality of the two traces up to this length therefore gives equality at every length.

For every noncommutative $*$-polynomial in the full family we thus have $\Tr p^*p=\Tr\widehat p^*\widehat p$. By \eqref{e:matunit} in Proposition~\ref{p:markalign} the correspondence is implemented by a unitary $V_H$. The family contains the energy projections, group elements and both sets of measured blocks. This gives \eqref{e:unitalign}.
\end{proof}

Apply to $M_i$ the spatial Fourier sum of \eqref{e:physicalhalf} to obtain $M_{\mathcal A}$. Since all spatial anchors occur in \eqref{e:unitalign}, for both $\mathcal A=\id,J_M$ we have
\[
P_a M_{\mathcal A} P_c=0
\qquad (a\ne c+\pi,\quad 0\le a,c\le H_*).
\]
By \eqref{e:moder} the shift of the insertion and the shift on the sample arguments have opposite signs. Transferring \eqref{e:physicalhalf} by \eqref{e:unitalign} gives on this window
\[
W_{\rm p}(1,-1)M_{\mathcal A}W_{\rm p}(1,1)
=\ee^{\ii\ell q_{\rm f}/P}M_{\mathcal A}.
\]
Thus $q_{\rm f}$ labels the wave at the insertion. The input $U_0$ of \eqref{e:lowJ} has only zero momentum by \eqref{e:lowcover}. Thus both outputs use the same $U_\pi$. Temporarily choose $0<d_0<1/4$ in \eqref{e:lowJ}. Both windows lie below $H_*$ since the relative energy on $U_\lambda$ is at most $\lambda+d_0+\log v_*$. Retain the original, unshifted heat values. Then
\begin{equation}\label{e:Ntrue}
\begin{aligned}
N_{\mathcal A}&=c_P^{-1}U_\pi M_{\mathcal A}U_0,&
\ee^\pi\Lambda_{c+\pi}&=\Lambda_c,\\
t_\pi N_{\mathcal A}&=N_{\mathcal A}t_0,&
R_\pi N_{\mathcal A}&=N_{\mathcal A}R_0 .
\end{aligned}
\end{equation}
Both cutoffs include the endpoint. With the same Fourier sum in $\mathcal D_{\mathcal A;pr}$, \eqref{e:sequential} gives
\begin{equation}\label{e:Nseries}
\begin{aligned}
N_{\mathcal A}&=c_P^{-1}\sum_{p,r\ge1}\ee^{\pi p}t_\pi^{-p}
U_\pi\mathcal S^*\mathcal D_{\mathcal A;pr}\mathcal S U_0 t_0^{-r},\\
\|N_{\mathcal A}\|
&\le |c_P|^{-1}\|\mathcal S\|^2
\sum_{p,r\ge1}\ee^{(\pi+d_0)p+d_0r}\|\mathcal D_{\mathcal A;pr}\|
\le CR^k .
\end{aligned}
\end{equation}
The inverse heat costs are $e^{d_0}$ per step, with a further $e^\pi$ per late step. Use \eqref{e:intsum}, \eqref{e:polecover} and the lower bound in \eqref{e:physicalhalf}. The entire column $\mathcal S U_\lambda$ occurs here, whereas \eqref{e:cP} uses the free fibers. The energy shift in \eqref{e:Ntrue} is an identity for the complete signed sum. A term with fixed $p,r$ need not satisfy it.

\section{Two half modes and the scalar spectrum}\label{s:two}
\subsection{The same heat window at both insertions}
Work on the connected factor with no parallel vector fields. Give it probability volume $\dd\mu$ and write $d_{\R}=\dim_{\R}M$. Use the same odd momentum throughout the argument for one chirality. In \eqref{e:lowJ} take $0<d_1<d_0<1/4$, $\chi\in C^\infty_c((\ee^{-d_1},\ee^{d_1}),\R)$, equal to one near one. We write $C_*$ for a bound $CR^k$, and $\eps_u$ for $C_*u^\eta$, where the constants may change and $\eta$ always stays strictly positive. Set
\begin{equation}\label{e:rough}
\begin{aligned}
P_\lambda&=\chi(t_\lambda)J_\lambda^*,&
B_{\lambda j}&=-u^{-2}\ee^{\lambda j}\pi_\lambda E_j\iota_\lambda,
& B_\lambda&=\sum_{j\ge1}B_{\lambda j},\\
Y_A&=u^{-1}P_\pi^* N_A P_0,&
L_A&=A\nabla,\qquad &A&=\id,J_M .
\end{aligned}
\end{equation}
We compare $Y_A$ with $L_A$ for $A=\id$ and $A=J_M$. The operators $B_{\lambda j}$ here contain the entire unmarked intervals.

\begin{lemma}\label{l:rough}
For each fixed $a>0$ we have
\begin{equation}\label{e:unfrozen}
\begin{aligned}
\sum_{j\ge1}\ee^{aj}\mathfrak s_u(B_{\lambda j})&\le C_*,
& B_{\lambda j}^*&=B_{\lambda j},\\
R_\lambda P_\lambda
&=P_\lambda D_\lambda+\sum_{j\ge1}t_\lambda^{1-j}P_\lambda B_{\lambda j}
+ e_\lambda, & \|e_\lambda\|&\le C_*u .
\end{aligned}
\end{equation}
For smooth $a_0,f,g$ of the appropriate types,
\begin{equation}\label{e:Ycomm}
\begin{aligned}
\|[Y_A,f]\|&\le C_*|f|_1,\\
\left|\ip{g}{[Y_A,f]a_0-(L_Af)a_0}\right|
&\le\eps_u|g|_2|f|_2|a_0|_2 .
\end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
Apply \eqref{e:intsecond} with weight $a+\lambda$ and use \eqref{e:segstar}. In the second line of \eqref{e:divdiff} restrict to $U_\lambda$, multiply by $\ee^\lambda$, and project by $\pi_\lambda$. The two replacements are
\[
\begin{aligned}
\ee^\lambda\pi_\lambda T_0\mathcal S|_{U_\lambda}
&=K_\lambda J_\lambda+O_*(u^3),\\
\sum_j\ee^{\lambda j}\pi_\lambda E_j\mathcal S|_{U_\lambda}t_\lambda^{1-j}
&=-u^2\sum_j B_{\lambda j} J_\lambda t_\lambda^{1-j}+O_*(u^4).
\end{aligned}
\]
The first uses Lemma~\ref{l:oscheat}. For the second use \eqref{e:lowcover} and sum $\ee^{(\lambda+d_0)j}\|E_j\|$. Subtract from $J_\lambda$, divide by $u^2$, take the adjoint and multiply on the left by $\chi(t_\lambda)$.

For the second assertion put $F_b(x)=\chi(x)x^{-b}$, extended by zero. For any $c>d_1$ and $b\ge0$,
\[
\int_{\R}(1+|\tau|)|\widehat F_b(\tau)|\,\dd\tau
\le C\sum_{j=0}^3\|F_b^{(j)}\|_1\le C_c\ee^{cb}.
\]
Integrate the derivative of $\ee^{\ii(\tau-v)K}J\ee^{\ii v t}$ and use $\|KJ-Jt\|\le C_*u^2$. Thus, dropping $\lambda$,
\begin{equation}\label{e:Fcompress}
\begin{aligned}
\|JF_b(t)J^*-F_b(K)\|
&\le \|JF_b(t)-F_b(K)J\|\,\|J\|+\|F_b(K)(JJ^*-1)\|\\
&\le C_*\ee^{cb}u^2.
\end{aligned}
\end{equation}
For the last term take the adjoint and apply \eqref{e:lowcover} on the support of $F_b(K)$. Replace $\mathcal S|_{U_\lambda}$ by $\iota_\lambda J_\lambda$ on both sides of \eqref{e:Nseries}, then use \eqref{e:Fcompress}. With $C_{pr}$ of \eqref{e:cP},
\begin{equation}\label{e:Yboth}
\left\|Y_A-u^{-1}\sum_{p,r} F_p(K_\pi) C_{pr} F_r(K_0)\right\|
\le C_*u\sum_{p,r}\ee^{(\pi+c+d_0)(p+r)}\|\mathcal D_{A;pr}\|\le C_*u .
\end{equation}
For $K=\ee^{-u^2 H}$, the first distance moment of the heat kernel is at most $Cu$ by the Gaussian estimate. Hence $\|[K,f]\|\le Cu|f|_1$. Fourier integration as above and the spectral theorem give
\[
\|[F_b(K),f]\|\le C_c\ee^{cb}u|f|_1,\qquad
\|(F_b(K)-1)h\|_2\le C_c\ee^{cb}u^2\|Hh\|_2 .
\]
Apply the first estimate and \eqref{e:segcomm} to the three factors of \eqref{e:Yboth}. In each pairing of the commutator apply the second estimate to the two exterior tests. The error after division by $u$ is at most $C_*u|g|_2|f|_2|a_0|_2$. Now use Lemma~\ref{l:slope}.
\end{proof}

\subsection{A high frequency estimate with an unknown norm}
Choose finitely many smooth sections $b_i$ of the complexified tangent bundle with $\sum_i b_i b_i^*=\id$, using local orthonormal frames and a partition by squares. Write
\begin{equation}\label{e:Mrough}
v_A=Y_A1,\qquad w_{Ai}=Y_A^*b_i,\qquad
M_*=1+\sum_A\bigg(\|v_A\|_2+\sum_i\|w_{Ai}\|_2\bigg).
\end{equation}
No uniform bound on $M_*$ is assumed. Move $f$ past $Y_A$ and $b_i^*g$ past $Y_A^*$ in $g=\sum b_i(b_i^*g)$. By \eqref{e:Ycomm},
\begin{equation}\label{e:relY}
\|Y_A f\|_2+\|Y_A^*g\|_2\le C_* M_*(|f|_1+|g|_1).
\end{equation}

\begin{lemma}\label{l:Ytail}
Let $Y$ be either $Y_A$ or $Y_A^*$. For $u^2\le s\le1$ with $sC_*$ sufficiently small there is a linear approximation $y_s(h)$ such that
\begin{equation}\label{e:Ytail}
\|Yh-y_s(h)\|_2\le C_* M_*(\sqrt s+u^2/s)|h|_2,\qquad
\|y_s(h)\|_{H^2}\le C_*M_*s^{-1}|h|_2 .
\end{equation}
\end{lemma}
\begin{proof}
Write $+$ for the output and omit the input label. Take $N=N_A$ or $N_A^*$, respectively. With $U=u^{-1}\chi(t_+)NP$ we have $Y=J_+U$. Equations \eqref{e:Ntrue}, \eqref{e:unfrozen}, \eqref{e:lowcover} and \eqref{e:relY} give
\begin{equation}\label{e:Urough}
\begin{aligned}
R_+ U &= UD+\sum_j t_+^{1-j}U B_j+E,&
\|E\|&=\|u^{-1}\chi(t_+)Ne\|\le C_*,\\
\|U\|&\le C_*/u,&
\|Uh\|&\le 2\|Yh\|_2\le C_* M_*|h|_1 .
\end{aligned}
\end{equation}
The lower bound $R_\lambda\ge-C_*$ follows by applying \eqref{e:lowcover} to a lowest eigenvector and using $D_\lambda\ge0$. Put $L_s=(1+sR_+)^{-1}$, $A_s=(1+sD)^{-1}$, so $\|L_s\|\le2$. For the resolvent estimate we use the absolute row bound in \eqref{e:unfrozen}. Indeed, for $p=u^2/(s+u^2)$,
\[
\begin{aligned}
A_s&=p\id+A_s',\qquad
A_s'=\sum_{m\ge1}p(1-p)^m\ee^{-m u^2H},\\
\|A_s\|_{\infty\to\infty}&\le1,\qquad
\|A_s'\|_{\infty\to C^1}
\le C\left(1+\frac p u\int_0^\infty x^{-1/2}\ee^{-px}\,\dd x\right)
\le C'/\sqrt s.
\end{aligned}
\]
Here $\|\ee^{-tH}\|_{\infty\to\infty}\le1$ by the maximum principle for the squared norm. Applying the interior parabolic derivative estimate on balls of radius $\min(\sqrt t,1)/4$ gives the gradient bound $C(1+t^{-1/2})$. In $UA_s$ the term $pU$ has cost $C_*p/u\le C_*/\sqrt s$ from $L^\infty$ to the root space. Use the second bound in \eqref{e:Urough} on $A_s'$.

Multiply \eqref{e:Urough} by $sL_s$ and $A_s$. With $q_s=\|L_sU\|_{\infty\to U_+}$, where the target is the output root space, this gives
\[
\begin{aligned}
L_s U&=U A_s-sL_s E A_s
-s\sum_j t_+^{1-j} L_s U B_j A_s,\\
q_s&\le C_*M_*s^{-1/2}+2C_*s+
s q_s\sum_j\ee^{d_0(j-1)}\mathfrak s_u(B_j)
\le C_*M_*s^{-1/2}+ C_*s q_s .
\end{aligned}
\]
Absorb the last term. Since $Dh=\int_0^1\ee^{-v u^2 H}Hh\,\dd v$, apply $sL_s$ to \eqref{e:Urough} once more to get
\[
\|(1-L_s)Uh\|\le C_*s(q_s+1)|h|_2\le C_*M_*\sqrt{s}|h|_2 .
\]
For $z=J_+L_s Uh$, use $\|R_+L_s\|\le3/s$ and \eqref{e:lowcover} to obtain $\|z\|_2+\|D_+z\|_2\le C_* M_*s^{-1}|h|_2$. The spectral inequality $D_+\ge(1-\ee^{-1})\min(H_+,u^{-2})$ gives \eqref{e:Ytail} with $y_s(h)=\id_{H_+\le u^{-2}}z$.
\end{proof}

\subsection{Eliminating the common coefficient}
\begin{proposition}\label{p:commonshift}
For both chiralities there is one real number $c_u$, $|c_u|\le C_*$, such that, for a fixed integer $q>d_{\R}/2+5$,
\begin{equation}\label{e:formshift}
\begin{aligned}
\|Y_A f-L_A f\|_2+\|Y_A^*g-L_A^*g\|_2
&\le\eps_u(|f|_3+|g|_3),\\
|\ip{k}{(B_\lambda-c_u)h}|
&\le\eps_u\|k\|_{H^q}\|h\|_{H^q}.
\end{aligned}
\end{equation}
\end{proposition}
\begin{proof}
\step{Strong commutators}
Suppose a column $z$ satisfies $\|z\|_{H^{-q}}\le C_*u^\eta M_*a$ and the estimates of \eqref{e:Ytail} with $a$ in place of $|h|_2$. Apply $\id_{H\le T}$ to $z$ and the complementary projection to $z-z_s$ and $z_s$. Thus
\begin{equation}\label{e:twonorm}
\|z\|_2\le C_* M_*a\left((1+T)^{q/2}u^\eta+\sqrt{s}+u^2/s+
\frac{1}{s(1+T)}\right)
\le \eps_u M_*a ,
\end{equation}
where $s=u^\alpha,\ T=s^{-2},\ 0<\alpha<\min(1,\eta/(2q))$. We use \eqref{e:Ycomm} in the negative norm. For the approximants take $y_s(fh)-f y_s(h)$ and subtract the smooth leading term. By the product rule the cost is bounded by $C|f|_3|h|_2$. Using $[Y_A^*,f]=-[Y_A,\bar f]^*$ as well, we get
\begin{equation}\label{e:Ystrong}
\begin{aligned}
\|[Y_A,f]a_0-(L_A f)a_0\|_2
&\le \eps_u M_*|f|_3|a_0|_2,\\
\|[Y_A^*,f]g+(L_A\bar f)^*g\|_2
&\le \eps_u M_*|f|_3|g|_2 .
\end{aligned}
\end{equation}
\step{Removing the end powers in a pairing}
Suppress $A$. From the adjoint of \eqref{e:lowcover} and $\|Dh\|\le\|Hh\|$,
\[
\begin{aligned}
\|(1-t)P h\|&\le C_* u^2 |h|_2,\\
\|(1-\chi(t_\pi))N P_0 f\|
&\le C\|N(1-t_0)P_0 f\|\le C_*u^2|f|_2,\\
\|NP_0 f\|+\|N^* P_\pi g\|&\le C_*uM_*(|f|_2+|g|_2).
\end{aligned}
\]
In the last line use \eqref{e:Urough} for the part containing $\chi$. Set $Y^{[j]}=u^{-1}P_\pi^*N t_0^{1-j}P_0$. By \eqref{e:Ntrue} the same power can be put on the other side. The divided difference of $x^{1-j}$ on $x\ge\ee^{-d_0}$ has modulus at most $j\ee^{d_0j}$. Hence
\[
\|(Y^{[j]}-Y)f\|_2+\|(Y^{[j]}-Y)^*g\|_2
\le C_*u j\ee^{d_0j}(|f|_2+|g|_2).
\]
Expand $u^{-1}(\ip{R_\pi P_\pi g}{N P_0 f}-\ip{N^*P_\pi g}{R_0P_0 f})=0$ by \eqref{e:unfrozen}. The two interval terms are
\[
\sum_j\left(\ip{B_{\pi j}g}{Y^{[j]} f}-
\ip{(Y^{[j]})^*g}{B_{0j}f}\right).
\]
Replace $Y^{[j]}$ by $Y$ on the smooth side. The error from $e_\lambda$ is at most
\[
u^{-1}\big(\|e_\pi g\|\|NP_0 f\|+\|e_0 f\|\|N^*P_\pi g\|\big)
\le C_*uM_*|f|_2|g|_2 .
\]
By $\|(D-H)h\|_2\le u^2\|H^2 h\|_2/2$ and \eqref{e:relY}, this proves
\begin{equation}\label{e:Ypair}
\left|\ip{(H_\pi+B_\pi)g}{Y f}-\ip{Y^*g}{(H_0+B_0)f}\right|
\le C_* u M_* |f|_4 |g|_4 .
\end{equation}

\step{Two measurements of the same coefficient}
Take the coefficients
\[
p=B_0 1,\qquad b=\sum_i(B_\pi b_i)b_i^*,\qquad T=b^*-p\,\id .
\]
By the row and distance bounds in \eqref{e:unfrozen},
\[
\begin{aligned}
\|p\|_\infty+\|b\|_\infty&\le C_*,\\
\|B_0 f-p f\|_2+\|B_\pi g-bg\|_2
&\le\|[B_0,f]1\|_2+\sum_i\|[B_\pi,b_i^*g]b_i\|_2
\le C_*u(|f|_1+|g|_1).
\end{aligned}
\]
In \eqref{e:Ypair} use these replacements and subtract the pairing for $(\bar f g,1)$ from that for $(g,f)$. The coefficient terms give, by \eqref{e:Ystrong},
\[
\begin{aligned}
\ip{bg}{[Y,f]1}+\ip{[Y^*,\bar f]g}{p}
&=\ip{bg}{L_Af}-\ip{(L_A f)^*g}{p}+\mathrm{err}\\
&=\ip{g}{T L_A f}+\mathrm{err},\qquad
|\mathrm{err}|\le\eps_u M_*|f|_3|g|_2 .
\end{aligned}
\]
In particular only $b$ is adjointed. For the differential terms use $Y f=fv_A+L_A f+z_f$, with $\|z_f\|_2\le\eps_u M_*|f|_3$. Since $A$ is parallel and the Ricci tensor vanishes, the Weitzenböck formula gives $H_\pi L_A=L_A H_0$. The remaining main terms are
\[
\begin{aligned}
&\ip{H_\pi g}{fv_A}-\ip{H_\pi(\bar f g)}{v_A}-\ip{g}{(H_0 f)v_A}\\
&\qquad=\ip{g}{H_\pi(fv_A)-fH_\pi v_A-(H_0 f)v_A}
=-\ip{g}{\nabla_{\nabla f}v_A}.
\end{aligned}
\]
The second line is a distributional identity. Thus
\[
|\ip{g}{(\nabla v_A-TA)\nabla f}|
\le\eps_u M_*|f|_5 |g|_4 .
\]
Choose finitely many cutoff coordinates $f$ whose gradients span the tangent spaces. Use a smooth right inverse of the resulting surjection and $H^q\hookrightarrow C^4$ on $g$. Put $J=J_M$ in this paragraph. Then
\begin{equation}\label{e:Tv}
\nabla v_{\id}=T+E_{\id},\quad
\nabla v_J=TJ+E_J,\qquad
\|E_{\id}\|_{H^{-q}}+\|E_J\|_{H^{-q}}\le\eps_u M_* .
\end{equation}
Here the same $T$ occurs twice by \eqref{e:Ntrue} and \eqref{e:rough}. In a normal orthonormal frame, $J^*=-J$, $\nabla J=0$ imply
\[
\nabla^*((\nabla v)J)=-\tfrac12\sum_a R^M(e_a,J e_a)v=0.
\]
Indeed the pairing of the curvature sum with $X,Y$ is $\sum_a R^M(X,Y,e_a,J e_a)$. Bianchi rewrites this as
\[
-\sum_a\{R^M(Y,e_a,X,J e_a)+R^M(e_a,X,Y,J e_a)\}=0,
\]
since moving $J$ to the third slot with a minus sign gives two Ricci contractions. This operator identity extends to distributions. Put $E'=E_J-E_{\id}J$. Eliminate $T$ from \eqref{e:Tv} and use $J^2=-1$. This gives
\[
\begin{aligned}
\nabla v_J-(\nabla v_{\id})J&=E',&
\nabla v_{\id}+(\nabla v_J)J&=E'J,\\
\nabla^*\nabla v_J&=\nabla^*E',&
\nabla^*\nabla v_{\id}&=\nabla^*(E'J).
\end{aligned}
\]
There are no parallel vector fields. Apply the elliptic inverse to both equations, then use $T=\nabla v_{\id}-E_{\id}$. It follows that
\begin{equation}\label{e:negTv}
\sum_A\|v_A\|_{H^{1-q}}+\|T\|_{H^{-q}}\le \eps_u M_* .
\end{equation}

\step{Absorption and the scalar constant}
We have
\[
\ip{w_{Ai}-L_A^*b_i}{f}=\ip{b_i}{f v_A}+\ip{b_i}{z_f}
\]
and hence $\|w_{Ai}-L_A^*b_i\|_{H^{-q}}\le\eps_u M_*$. Apply \eqref{e:twonorm} to these differences and $v_A$, using \eqref{e:Ytail} on the same finite list. Then
\[
\begin{aligned}
\sum_A\left(\|v_A\|_2+\sum_i\|w_{Ai}-L_A^*b_i\|_2\right)&\le\eps_u M_*,\\
M_*&\le 1+\sum_{A,i}\|L_A^* b_i\|_2+\eps_u M_* \le C+\tfrac12 M_* .
\end{aligned}
\]
Thus $M_*\le 2C$. Equation \eqref{e:Ystrong} applied to $1$ and to the expansion of $g$ in the $b_i$ proves the first estimate in \eqref{e:formshift}.

Use $A=\id,\ f=1$ in \eqref{e:Ypair}. As $H_0 1=0$, we obtain
\[
|\ip{\nabla^*g}{p}|
\le (\|H_\pi g\|_2+\|B_\pi g\|_2)\|v_{\id}\|_2
+\|(Y_{\id}^*-\nabla^*)g\|_2\|p\|_2+C_*u|g|_4
\le\eps_u |g|_4 .
\]
The constant $c_u=\int p\,\dd\mu=\ip{1}{B_0 1}$ is real by \eqref{e:unfrozen}. It is independent of the odd momentum. Since $\|\nabla p\|_{H^{-q}}\le\eps_u$, inversion on the mean zero subspace gives
\[
\|p-c_u\|_{H^{1-q}}\le C\|\Delta_M p\|_{H^{-q-1}}\le\eps_u,\qquad
\|b-c_u\id\|_{H^{-q}}\le \|T\|_{H^{-q}}+C\|p-c_u\|_{H^{-q}}\le\eps_u .
\]
Use the two estimates for $B_0 f-p f$ and $B_\pi g-bg$ above and the algebra inequality in $H^q$ to conclude. This proves the form estimate for the full intervals.
\end{proof}

\subsection{Comparison in two graph norms}
The weak bound in \eqref{e:formshift} suffices for the projection estimate and for both bounds on the descending band. Suppress $\lambda$. Write
\[
r=R_\lambda-c_u,\qquad W=(1+H)^{-1},\qquad
W_u=(1+D)^{-1},\qquad L=(1+|r|)^{-1}.
\]
\begin{lemma}\label{l:dualgraph}
On the whole root window of \eqref{e:lowJ},
\begin{equation}\label{e:dualgraph}
\|\mathcal E\|\le\eps_u,\qquad
\mathcal E=(1-W)JL-WJrL .
\end{equation}
Thus $\mathcal E$ represents $W(HJ-Jr)L$, defined even if $J$ does not map into the domain of $H$.
\end{lemma}
\begin{proof}
With $B'=B_\lambda-c_u$, \eqref{e:formshift} gives $\|W^{q/2} B' W^{q/2}\|\le\eps_u$ by elliptic norm equivalence, whereas $\|B'\|\le C_*$. Apply the three-lines theorem to matrix elements of $W^{zq/2}B'W^{zq/2}$ on $0\le\Re z\le1$, first on finite spectral sums. Since imaginary powers are unitary,
\[
\|W B'W\|\le C_*^{1-2/q}\eps_u^{\,2/q}.
\]
For $x\ge0$ let $d_u(x)=u^{-2}(1-\ee^{-u^2 x})$. The inequality $1+y\le\ee^y$ gives
\begin{equation}\label{e:heatres}
\begin{aligned}
0&\le x-d_u(x)\le u^2 x d_u(x),\\
0&\le (1+d_u(x))^{-1}-(1+x)^{-1}
=\frac{x-d_u(x)}{(1+x)(1+d_u(x))}\le u^2 .
\end{aligned}
\end{equation}
It follows that $\|W B'W_u\|\le\eps_u$. By \eqref{e:lowcover},
\[
\|(1+D)JL\|
\le\|J\|\,\|(1+r)L\|+\|DJ-Jr\|\le C_*.
\]
Use the equation before taking the adjoint and cutting off in Lemma~\ref{l:rough}. As $\|(1-t)L\|\le u^2(1+|c_u|)$,
\[
\begin{aligned}
(DJ-Jr)L
&=-B'JL-\sum_{j\ge1} B_{\lambda j}J(t^{1-j}-1)L+O_*(u)\\
&=-B'JL+O_*(u).
\end{aligned}
\]
Indeed the sum costs at most $C_*u^2\sum_j j\ee^{d_0 j}\|B_{\lambda j}\|$. By \eqref{e:heatres} we obtain
\[
\begin{aligned}
\mathcal E
&=(W_u-W)(1+D)JL+W(DJ-Jr)L\\
&=(W_u-W-W B'W_u)(1+D)JL+O_*(u),\\
\|\mathcal E\|&\le (u^2+\|W B'W_u\|) C_*+C_*u\le\eps_u .
\end{aligned}
\]
In the first line $W_u(1+D)=1$. The only potential estimate used on the full space has a resolvent on each side.
\end{proof}

\begin{corollary}\label{c:dualgraph}
Let $A_-$ be a restriction to a spectral subspace of either $r$ or $H$, with $\|A_-\|\le M$. Let $A_+$ be a nonnegative spectral restriction of the other operator, with $\inf\Spec A_+-\sup\Spec A_-\ge g>0$. Let $Z$ be the corresponding block of $J$ or $J^*$ from the lower subspace to the upper one. Then
\begin{equation}\label{e:dualblock}
\|Z\|\le\eps_u(1+M)\left(1+\frac{1+M}{g}\right).
\end{equation}
\end{corollary}
\begin{proof}
Use $\mathcal E$ or $-\mathcal E^*$ in \eqref{e:dualgraph} and remove the low weight. On the upper subspace $1+|A_+|=1+A_+$. Thus
\[
\begin{aligned}
Y&= Z-(1+A_+)^{-1}Z(1+A_-),& \|Y\|&\le\eps_u(1+M),\\
X&= Z-Y,& A_+X-XA_-&=Y(1+A_-).
\end{aligned}
\]
Here $X$ takes values in the domain of $A_+$. Integrating the derivative of $\ee^{-s A_+}X\ee^{sA_-}$ gives
\[
\|X\|\le \int_0^\infty \ee^{-sg}\,\dd s\,\|Y\|(1+M).
\]
Add $\|Y\|$.
\end{proof}

\subsection{Multiplicity, the bottom state and the odd gap}
For fixed $B>0$ outside $\Spec H$ let $E_B=\id_{r\le B}$, $F_B=\id_{H\le B}$ and put $C_B=F_BJE_B$. The bound $r\ge-C_*$ and Corollary~\ref{c:dualgraph} with $g=\dist(B,\Spec H)$ give
\begin{equation}\label{e:blockboth}
\|(1-F_B)JE_B\|+\|(1-E_B)J^*F_B\|\le\eps_u .
\end{equation}
In the first term use $H|_{1-F_B}\ge B+g$, in the second $H|_{F_B}\le B-g$. From \eqref{e:lowcover},
\[
\begin{aligned}
\|C_B^*C_B-E_B\|&\le C_*u^2+\|(1-F_B)JE_B\|^2,\\
\|C_B C_B^*-F_B\|&\le C_*u^2+\|(1-E_B)J^*F_B\|^2 .
\end{aligned}
\]
Both bounds are less than one. The first excludes extra states, the second excludes missing states. On nonzero spaces put $W_B=C_B^*(C_B C_B^*)^{-1/2}$, a unitary from $F_B$ onto $E_B$. On the zero spaces use the unique map. Since
\[
\begin{aligned}
\|H C_B-C_B r\|
&\le (1+B)(1+\|r E_B\|)\|\mathcal E\|,\\
\|W_B-C_B^*\|&\le C\|C_B C_B^*-F_B\|,
\end{aligned}
\]
we obtain, with $F_B$ also denoting inclusion of its range,
\begin{equation}\label{e:rankW}
\rk E_B=\rk F_B,\qquad
\|W_B^* r W_B-H|_{F_B}\|+
\|\mathcal S W_B-\iota_\lambda F_B\|\le\eps_u .
\end{equation}
Indeed $J W_B-F_B=(1-F_B)J W_B+(C_BW_B-F_B)$, so \eqref{e:blockboth} and \eqref{e:lowcover} control the second norm. For finitely many such cuts take differences of consecutive projections on both sides. For each difference the high leakage is bounded by \eqref{e:blockboth} at the upper cut and the low leakage by its adjoint at the lower cut. Apply the same polar construction to each difference and take their direct sum. These maps respect all the finite group actions.

Choose the scalar cut strictly below the first positive scalar eigenvalue. Connectedness gives one state with $r=O(\eps_u)$. On the first odd levels $R_\pi\ge-C_*$, so their unshifted heat values are at most $\ee^{-\pi}(1+C_*u^2)$. All other states of the respective parities outside these windows have smaller heat values than their window thresholds, by the coverage and momentum exclusion in \eqref{e:lowcover}. The scalar state therefore realizes $v_*$, and
\begin{equation}\label{e:heatr}
\begin{aligned}
v_*&=1-u^2c_u+O(u^2\eps_u),\\
(G_{\rm p}-\lambda)/u^2
&=u^{-2}\left(\log v_*-\log(1-u^2(r+c_u))\right)
=r+O(\eps_u)\qquad (r\le B).
\end{aligned}
\end{equation}
Apply \eqref{e:rankW} at a slightly larger nonspectral endpoint. It excludes a fixed interval about $B$ on that subspace. Outside it monotonicity of $-\log t$ suffices. Thus $E_B$ is exactly the relative energy projection through $\lambda+u^2B$ in its sector. The first vector eigenvalue $m_1=\min\Spec H_\pi$ is positive by the absence of parallel fields. Using $B=m_1/2$ at each odd momentum and transferring by \eqref{e:unitalign}, we conclude
\begin{equation}\label{e:oddgap}
\ker G=\C\Omega,\qquad \Pi\Omega=\Omega,\qquad
G|_{\rm odd}\ge\pi+\tfrac12u^2m_1,\qquad
\rk\id_{G\le u^2B}=\rk\id_{H_0\le B}
\end{equation}
where the last assertion holds for each fixed positive scalar nonspectral endpoint. The state $\Omega$ has zero lattice momentum and transforms trivially under the target group, by \eqref{e:rankW}. For either chirality $G_{1/2}^\pm\Omega=0$ by the lower bound on $G$, and $G_{-1/2}^\pm\Omega=0$ by the strict odd gap. Thus \eqref{e:fullN} gives
\begin{equation}\label{e:NSground}
(2L_0\pm J_0)\Omega=0,\qquad
2L_{-1}\Omega=\{G_{-1/2}^+,G_{-1/2}^-\}\Omega=0 .
\end{equation}

\subsection{The even cut up to scaling dimension 7/8}
We record the uniform version of the cut measurement. Use relative energies, let $D_*=7\pi/4$, and choose $D_*<d_0'<2\pi$ in the even sector of \eqref{e:lowJ}. This provides the larger column $J'=\pi_0\mathcal S|_{U'_0}$. For small $u$, $P_y=\id_{\mathrm{even}}\id_{G_{\rm p}\le y}\le U'_0$ for $0\le y\le D_*$. Let $F_M=\id_{H_0\le M}$.
\begin{corollary}\label{c:even}
For $M=4(1+y/u^2)$, uniformly in $y\in[0,D_*]$,
\begin{equation}\label{e:324}
\|(1-F_M)J'P_y\|\le\eps_u,\qquad
\|F_M J'v\|_2\ge\tfrac12\|v\|\quad(v\in P_y).
\end{equation}
The adjoint of this restricted observation has a right inverse of norm at most two.
\end{corollary}
\begin{proof}
Write $\eps_u=C_*u^\eta$ in \eqref{e:dualblock} and fix $0<\beta<\min(1,\eta/2)$. For $0\le y\le u^{2-\beta}$ every column lies in the original small window. For relative energy
$\eps$ in the scalar sector, \eqref{e:relheat} and \eqref{e:lowJ} give the exact
identity $r(\eps)-r_{\min}=v_*u^{-2}(1-\ee^{-\eps})$. Hence
\[
\|rP_y\|\le |r_{\min}|+v_*u^{-2}(1-\ee^{-y})
\le 1+2y/u^2\le M/2 .
\]
Apply \eqref{e:dualblock} with low norm at most $M/2$ and gap $M/2$. The bound is $C_*u^{\eta-\beta}$. If $u^{2-\beta}\le y\le D_*$, the heat gap satisfies
\[
v_*\ee^{-y}-\ee^{-u^2M}
\ge\ee^{-D_*}(1-\ee^{-3y})-C_*u^2
\ge c_{D_*}y.
\]
Apply the separated spectrum integral to $(1-F_M)(K_0J'-J'\Lambda)P_y$ in \eqref{e:lowcover}. This gives $C_*u^2/y\le C_*u^\beta$ for the omitted norm. Finally
\[
\|F_M J'v\|_2^2=\|J'v\|_2^2-\|(1-F_M)J'v\|_2^2
\ge (1-C_*u^2-\eps_u^2)\|v\|^2 .
\]
For $T=F_MJ'|_{P_y}$, use $T(T^*T)^{-1}$ on the nonzero space. The same result holds on the positive circle via $V_H$.
\end{proof}
The enlarged range uses the oscillator bound \eqref{e:even78}. Identifying a scalar insertion requires its own matrix elements. We do that next on fixed scalar spectral spaces.

\section{Measured scalar columns and their first descendants}\label{s:measured}
\subsection{Multiplication between the two end intervals}
Put $B=B_{\rm ph}$, $H_*=H_{\rm ph}$, $P_*=\id_{G_{\rm p}\le H_*}$. Choose $D_2>H_*+4\pi+4$. Denote the oscillator projection through level $D_2$ by $\Pi_2$, keeping \emph{all} horizontal frequencies on each of its bundles. Write
\[
J=\Pi_2\mathcal S|_{P_*},\qquad K=K_{\rm osc}|_{\Pi_2},\qquad
U=\ee^{-G_{\rm p}}|_{P_*},\qquad W=\id_{K\ge\exp(-B-1/2)} .
\]
Here and below we extend projections on $\Pi_2$ by zero. From \eqref{e:polecover} and \eqref{e:relheat},
\begin{equation}\label{e:wideJ}
\|1-J^*J\|+\|KJ-JU\|+\|(1-JJ^*)W\|\le C_*u^2 .
\end{equation}
Indeed, applying the separated spectral bound to $(1-\Pi_2)\mathcal S P_*$ and to $W\mathcal S(1-P_*)$, the denominators are bounded below by
\[
v_*\ee^{-H_*}-\ee^{-D_2}>c,\qquad
\ee^{-B-1/2}-v_*\ee^{-H_*}>c.
\]
Both numerators are bounded by $\|K_{\rm osc}\mathcal S-\mathcal S\Lambda\|$. In the middle term of \eqref{e:wideJ} changing $\Lambda|_{P_*}$ to $U$ costs at most $\|J\|\,|1-v_*|$. We keep $\Lambda$ in the inverse powers at an insertion.

We give the consequence of \eqref{e:wideJ} needed for all single oscillator levels below. For $0\le\lambda\le B$, $\psi\in L^2(\mathcal E_\lambda)$, put $k=\ee^{-\lambda}$ and $\delta_\psi=\|(K-k)\psi\|$. Then
\begin{equation}\label{e:leveldist}
\begin{aligned}
\|(1-JJ^*)\psi\|&\le C_*u^2\|\psi\|
+(1+\|J\|^2)\frac{\delta_\psi}{k-\ee^{-B-1/2}},\\
\|(U-k)J^*\psi\|&\le \|J\|\delta_\psi+C_*u^2\|\psi\|,\\
(k-\ee^{-b})\|\id_{G_{\rm p}\ge b}J^*\psi\|
&\le\|(U-k)J^*\psi\|\qquad (b>\lambda).
\end{aligned}
\end{equation}
Split at $W$ for the first line. In the second write $(U-k)J^*=J^*(K-k)-(KJ-JU)^*$. The two spectral denominators follow from the spectral theorem, which also gives, on the indicated domains,
\[
1-\ee^{-s}\le\min(s,\sqrt{s})\quad (s\ge0)
\quad\Longrightarrow\quad
\delta_\psi\le k u^{2a}\|H_\lambda^a\psi\|,
\qquad a=\tfrac12,1 .
\]

Fix a full scalar window $V$ as in Lemma~\ref{l:rigid}. We shall make the finite choice of its lower size below, before fixing $u$. Let $M_{f,0}$ be the average of the $P$ spatial translates of the pole insertion $Y_f$, with both ends in $P_*$. Denote the corresponding measurement on the positive circle by $\widehat M_{f,0}$. Let $m_f$ be multiplication by $f$ in the base variable.
\begin{lemma}\label{l:wideM}
\begin{equation}\label{e:wideM}
\|M_{f,0}-J^*m_f J\|\le\eps_u\|f\|_2,\qquad f\in V .
\end{equation}
\end{lemma}
\begin{proof}
Normalize $\|f\|_2=1$, so that $\|f\|_{C^2}\le C_V$. By \eqref{e:sequential}, with both ends restricted,
\[
M_{f,0}=\sum_{p,r\ge1}\Lambda^{-p}
P_*\mathcal S^*\mathcal D_{f,0;pr}\mathcal S P_*\Lambda^{-r}.
\]
Replacing $\mathcal S P_*$ by $J$ at either end costs at most
\[
C\|(1-\Pi_2)\mathcal S P_*\|
\sum_{p,r}\ee^{(H_*+1)(p+r)}\|\mathcal D_{f,0;pr}\|\le C_*u^2 .
\]
We now estimate the term of order zero in the required norm. In \eqref{e:intdiff} remove the difference of the marked vertex from the multiplication lift, then all unmarked background labels. By \eqref{e:YD}, \eqref{e:anchorroll} and \eqref{e:stepinput} the cost in any fixed exponential span norm is at most
\[
C_*\big(u^{1/3}+\ee^{-cP/Q}+\rho\big)\le\eps_u ,
\]
where $\rho$ is the sum of nonroot costs in Proposition~\ref{p:interval}. A term involving an omission or a tail retains its cost there. In the remaining fixed templates move only the value of $f$ to the marked cut. The affine row has mass one up to its discarded tail. For a displacement $d$ of base points, $|f(q)-f(q')|\le C_V d$ and $d\le u(1+d/u)^2$. The same estimate for the displacement inside a step follows by retaining its first absolute moment in the bridge integral. Thus \eqref{e:segnorm} and the moment estimates of the step give cost $C_*u$. No derivative of a boundary input occurs.

Condition on the cut path. The insertion now acts as $m_f$ times the fiber identity. The independent steps on its two sides integrate to $T_0^p m_f T_0^r$, with the coefficients of the original template. By Lemma~\ref{l:oscheat}, replacing these two propagators by powers of $K_{\rm osc}$ costs at most $C_V(p+r)u^3$ on each fixed template. Consequently, grouping equal end lengths, for $\omega>2H_*+4$,
\[
\begin{aligned}
\sum_{p,r}\ee^{\omega(p+r)}
\|\Pi_2\mathcal D_{f,0;pr}\Pi_2-K^p m_{\phi_{pr}}K^r\|
&\le\eps_u,\\
\sum_{p,r}\ee^{\omega(p+r)}\|\phi_{pr}\|_\infty&\le C_*,
&\left\|\sum_{p,r}\phi_{pr}-f\right\|_\infty&\le\eps_u .
\end{aligned}
\]
The last relation uses mass one of both the spatial average and the sampling measure. Finally,
\[
\begin{aligned}
K^pJ\Lambda^{-p}-J
&=\sum_{j=0}^{p-1} K^j(KJ-J\Lambda)\Lambda^{-1-j},\\
\|K^pJ\Lambda^{-p}-J\|&\le C_*u^2p\,\ee^{(H_*+1)p}.
\end{aligned}
\]
Use this and its adjoint before summing in $p,r$. The error is bounded by $\eps_u+C_*u^2$. This proves \eqref{e:wideM} without approximating a heat operator by the identity in operator norm.
\end{proof}

\subsection{The vacuum column before removing the sampling}
Write $F=\id_{H_0\le R_0'}$, $V=\im F$, $E=\id_{G\le u^2 R_0'}$ with $R_0'\notin\Spec H_0$. Define
\begin{equation}\label{e:Scol}
B_v=E\widehat M_{v,0}E,\qquad
Sf=B_f\Omega,\qquad K_S=S^*S,\qquad N_S=u^{-2}S^*GS .
\end{equation}
\begin{proposition}\label{p:Scol}
For sufficiently small $u>0$, $S:V\to\im E$ is invertible and $S1=\Omega$. We have
\begin{equation}\label{e:Sgeom}
\begin{aligned}
\|K_S-1\|+\|N_S-H_0|_V\|&\le\eps_u,\\
\left|\ip{Sf}{B_v Sg}-\int_M\bar f v g\,\dd\mu\right|
&\le\eps_u\|f\|_2\|v\|_2\|g\|_2 .
\end{aligned}
\end{equation}
Moreover $GS=\ell S\Delta$, and $Y_f\Omega$ has zero component at each energy $u^2 R_0'<e<\ell$, in the sense of individual matrix elements.
\end{proposition}
\begin{proof}
Take the unitary $W_0$ of \eqref{e:rankW} for the scalar window, separating the constant line. Set $U_0'=V_H W_0$, $\Omega=U_0'1$, using \eqref{e:unitalign}. We use the constant normalization of the base $L^2$ measure on both sides of $J$. Then
\[
\|J W_0-\iota_0 F\|+\|u^{-2}(U_0')^* G U_0'-H_0|_V\|\le\eps_u .
\]
The second term uses \eqref{e:heatr}. Hence by \eqref{e:wideM},
\begin{equation}\label{e:temporal}
\begin{aligned}
\|(U_0')^*B_v U_0'-F m_v F\|&\le\eps_u\|v\|_2,\\
\|(U_0')^*S-1\|&\le\eps_u,\qquad
\|S^{-1}\|\le (1-\eps_u)^{-1}.
\end{aligned}
\end{equation}
For the second line apply the first to $1$ and use $Fv=v$ and equal dimensions. Since $Y1=I$, \eqref{e:trueunit} and deletion on separated tests after \eqref{e:HSresidue}
(as used in the derivation of \eqref{e:modecomm}) give $B_1=E$ exactly. To see both estimates in \eqref{e:Sgeom}, put $D_S=S-U_0'$. For any compression $A$ on $\im E$,
\[
\begin{aligned}
\|S^*AS-(U_0')^*AU_0'\|
&\le\big(2\|D_S\|+\|D_S\|^2\big)\|A\|,\\
\|u^{-2}GE\|&\le R_0',\qquad
\|B_v\|\le(C_V+\eps_u)\|v\|_2 .
\end{aligned}
\]
Apply the inequality to $E,u^{-2}GE,B_v$ in turn.

For $e<\ell$ write $F_e f=\widehat P_eY_f\Omega$ as a distribution. By the energy shift, $\widehat P_eL_{-1}^\tau=0$, and \eqref{e:NSground} gives $L_{-1}^\tau\Omega=A_\tau\Omega=0$. Apply \eqref{e:scalarmode} for $m=-1,0$, then use actual time translation in lattice units to obtain
\[
\partial_{w_\tau}F_e=\tfrac12 F_e\Delta=A_\tau F_e,\qquad
\partial_xF_e=0,\qquad
\partial_sF_e=(\ell/P) F_e\Delta=(e/P)F_e .
\]
Thus both derivatives of $\ee^{-es/P}F_e$ vanish. For some constant linear map $Y_e$ we obtain
\[
\widehat P_eY_f(g)\Omega=Y_e f\int\ee^{es/P}g(s,x)\,\dd s\,\dd x,
\]
\begin{equation}\label{e:Ye}
A_\tau Y_e=\tfrac12Y_e\Delta,\qquad
eY_e=\ell(A_++A_-)Y_e=\ell Y_e\Delta .
\end{equation}
There is no spatial variation. In lattice units set $b_0(t)=\int\exp(ts/P)\,\dd\beta(s,x)$. Hence
\begin{equation}\label{e:GS}
S=\sum_{e\le u^2 R_0'} b_0(e)Y_e,\qquad
GS=\ell S\Delta,\qquad \Delta^*K_S=K_S\Delta .
\end{equation}
In particular $\ell\Delta=S^{-1}G|_E S$. If $u^2 R_0'<e<\ell$, then $Y_e(e-\ell\Delta)=0$ has only the zero solution. This argument uses no unsmeared norm of the full column.
\end{proof}

\subsection{Where division by \(u\) is allowed}
Fix one chirality $\tau$ and its first momentum $r_\tau=-\tau/2$. Take $R_0'$ outside the spectra of both $H_0,H_\pi$. Use $V_H$ to write all measured matrices in the pole space. Denote the two projections of \eqref{e:heatr} at this endpoint by $E_0,E_\pi$, and their counterparts on the target by $F_0,F_\pi$. In particular $E_0$ represents $E$. Let $P_\lambda$ be as in \eqref{e:rough}. By \eqref{e:rankW},
\[
\|J_\lambda E_\lambda J_\lambda^*-F_\lambda\|
\le (\|J_\lambda\|+1)\|J_\lambda W_{R_0'}-F_\lambda\|\le\eps_u .
\]
Write $N=N_{\id}$, $Y_{\id}=u^{-1}P_\pi^* N P_0$ and $T=E_0P_0|_V$. Since $\chi=1$ on both fixed clusters, \eqref{e:Ntrue} yields $NE_0=E_\pi N$. Thus
\[
\begin{aligned}
u^{-1}J_\pi NT-J_\pi E_\pi J_\pi^*Y_{\id}|_V
&=u^{-1}J_\pi E_\pi(1-J_\pi^*J_\pi)\chi(t_\pi)NP_0|_V,\\
\|u^{-1}J_\pi NT-\nabla|_V\|
&\le C_* u+\eps_u+\|(1-F_\pi)\nabla|_V\|\le\eps_u .
\end{aligned}
\]
The factor $1-J_\pi^*J_\pi$ costs $C_*u^2$ by \eqref{e:lowcover}, while $\|N\|\le C_*$ by \eqref{e:Nseries}. The other terms use \eqref{e:formshift} on $V$ and $H_\pi\nabla=\nabla H_0$ by the Weitzenböck formula and $\operatorname{Ric}=0$. By \eqref{e:temporal} and the lower bound on $J_0$,
\[
\|T-S\|\le 2\big(\|J_0T-F_0|_V\|+\|J_0 S-F_0|_V\|\big)\le\eps_u.
\]
Thus $T$ maps $V$ onto $E_0$, with $\|T^{-1}\|\le2$. First use the lower bound on $J_\pi$, then change the input column. We obtain
\begin{equation}\label{e:NSgrad}
\begin{aligned}
\|u^{-1}NE_0\|&\le2\|u^{-1}J_\pi NT\|\,\|T^{-1}\|\le C_V,\\
\|u^{-1}J_\pi NS-\nabla|_V\|
&\le\|u^{-1}J_\pi NT-\nabla|_V\|+2C_V\|T-S\|\le\eps_u .
\end{aligned}
\end{equation}

\subsection{The simple pole of the odd current on a scalar}
In the frame $z_\tau=s-\ii\tau x$ of lattice units take $F_\tau=X_{\id}$ of \eqref{e:signhyp}. Use its two charge components separately, then add. Set
\[
\beta_*=-\ell^{3/2}=d_{\tau,P}/c_P .
\]
\begin{lemma}\label{l:halfpole}
For the specified transfer and anchor there is a unique odd column $Z$ such that
\begin{equation}\label{e:halfpole}
L^{1/2}T Z=ZD,\qquad
(F_\tau)_{(0)}Y_f=(u/\beta_*) Z_f
\end{equation}
in separated products. Its readings have spin $\tau/2\bmod4$. No higher pole occurs.
\end{lemma}
\begin{proof}
In the notation of \eqref{e:laurentinput} one may include the charged mirror of an arbitrary fixed column as an exterior test. We check the order of the argument. In a disk separated from all exterior boxes take $\psi$ supported strictly inside the disk and an original contour with varying band outside $\supp\psi$ and inside the disk. All prescribed entries, including this band, see the constant phase zero. Thus \eqref{e:phase}, \eqref{e:moveone} and \eqref{e:Qj} yield on the left
\[
0=\langle\mathcal Q_q\,\cV(\psi)\mathcal O\rangle
=-\frac{\lambda_*}{2\pi\ii}
\int d\psi\wedge\langle F_q(z)\mathcal O\rangle\,dz .
\]
Here the contour surrounds the phase variation alone. The variation is even, and we retain the order of the other insertions. Since $\lambda_*\ne0$, this proves the required holomorphicity without using a pole on the scalar. The right side uses the conjugate variable as in Proposition~\ref{p:supercircle}.

For $p\ge2$ the weight $3/2-p$ is negative, so Proposition~\ref{p:realpoles} applies. For $p=1$ take $S=L^{1/2}T$ on the whole physical odd space. If $SX=XD$, put $a=AX,\ \phi=Ka,\ b_X=\|a\|_{V\to L^\infty}$. Both spins and both physical duals are retained at weight $1/2$. All have positive normal sign. By \eqref{e:vcolumn} and \eqref{e:vsmooth}, since $\|D-1\|=O_*(u^2)$,
\begin{equation}\label{e:halfreg}
\|a-\phi\|_\infty+\|X-I\phi\|\le C_*u b_X,\quad
\|X\|+\|\phi\|_{C^2}\le C_* b_X .
\end{equation}
In particular $b_X=0$ implies $X=0$. Otherwise first divide $X$ by $b_X$. The stronger support estimate in the proof of \eqref{e:detect} applies. For the mirror let $\sigma$ be time reflection, $o=(-1/2,-1/2)$ the anchor offset and $\Theta$ the antilinear reflection reversing the word. Reflect the entire registration, including its mask,
\[
\begin{aligned}
\sigma(L^l j+d)&=L^l\sigma j+\sigma d,\qquad
\sigma_* q_{L^l,o}=q_{L^l,\sigma o},\\
S^\theta\Theta&=\Theta S,\qquad
X^\theta\bar f=\Theta(Xf),\qquad
S^\theta X^\theta=X^\theta\bar D,\qquad
\Theta(X D^{-l}f)=X^\theta\bar D^{-l}\bar f .
\end{aligned}
\]
The first line follows by convolution of the reflected digits. In the second, each marked integral is reflected with its actual intersections. All unmarked factors are even. Thus the reflected column uses the conjugate matrix on the conjugate space. Both sequences satisfy \eqref{e:rootseq}, as $\|D^{-l}\|\le(1+C_*u^2)^l$. The reflected label is therefore admissible before we know the residue.

Take the later insertion on the left in the ordered product of \eqref{e:segstar}. Let $\chi$ be a smooth nonnegative radial probability about $(s,x)=(1/2,0)$, supported in a box of radius $<1/8$. Use its mirror on the other side. In an orthonormal tangent frame put $h=\ii\gamma_2\gamma_1,\ p_\pm=(1\pm h)/2$. Let $D_0 v=(a,b)$ be the one-letter coefficients acting on the field and its time dual. For each $\sigma=\pm1,\ \nu>0$, set
\begin{equation}\label{e:halflines}
\begin{aligned}
B_\sigma v&=(p_{-\sigma}^{\vee}a,p_{-\sigma} b),\\
b_\sigma(\nu)&=\int\chi(s,x)\ee^{-\nu s+\ii\sigma\nu x}\dd s\dd x
=\ee^{-\nu/2},\\
G_\chi(v,v)&=\sum_{\sigma=\pm1}\int_0^\infty
|b_\sigma(\nu)|^2 |B_\sigma v|^2\,\frac{\dd\nu}{2\pi}
=\frac{|D_0 v|^2}{2\pi}\ge c|v|^2 .
\end{aligned}
\end{equation}
Indeed in \eqref{e:oddFock} the field creates a hole in the negative branch of $\sigma\nu h$. Its time dual has the opposite Fourier exponent and creates a particle in the positive branch of $-\sigma\nu h$. These orthogonal outputs use the same eigenspace of $h$. The first component uses the dual projection. The time change $D_0$, with the fixed normalizations of \eqref{e:fermilong}, is invertible. The second line follows from harmonicity and radial averaging. The two transforms are conjugate after reflection, with integrable product bounded by $\ee^{-3\nu/4}$. Contact terms between the boxes vanish.

For an orthonormal basis $f_j$ of $V$, use \eqref{e:detect} on the two boxes and sum. In the pairing $b_{\rho,\chi}$ the early factor is the actual reflected label. Restoring $b_X$ gives
\[
\begin{aligned}
\rho\Re\sum_j b_{\rho,\chi}(X f_j,X f_j)
&\ge c\sum_j\|\phi f_j\|_2^2-\eps_u b_X^2\\
&\ge(c'R^{-k}-\eps_u)b_X^2>0 .
\end{aligned}
\]
The second inequality uses the last bound of \eqref{e:vsmooth} on the normalized column. The basis sum dominates every single unit input. This proves separation on the whole fixed space.

For $m=O(\log R)$ of \eqref{e:vGbounds}, the essential norm of $\mathcal S_{1/2}^m$ is at most $\|S^m-IA\|\|D^{-m}\|=o(1)$ by compactness of $A$. Apply Lemma~\ref{l:onepole}. Its highest Laurent coefficient is determined by the common interior source before any exterior mirror is chosen. The separated readings transform under a lifted quarter turn $g=-\ii$ by $g^{3\tau/2}g^{-\tau}=g^{\tau/2}$, the second factor coming from the simple pole. We obtain
\[
Z=\frac{\beta_*}{u}\lim_{z\to1}(1-z)(1-z\mathcal S_{1/2})^{-1}K_1 .
\qedhere
\]
\end{proof}

\subsection{The two half frequencies in the same space}
Include $Z$ and its reflected label in Proposition~\ref{p:unitalign}. This is allowed before estimating its size. The construction of \eqref{e:anchorroll} at fixed $u$ is linear in the insertion and requires a bound on the inverse refinement matrix, which here is $L^{1/2}D^{-1}$. The trace argument only uses finitely many prescribed labels at a time. Use this same $V_H$ in \eqref{e:Scol} and \eqref{e:NSgrad}. For $r\in\Z+1/2$ write
\begin{equation}\label{e:MZ}
M_{Z_f,r}=(P/\ell)^{1/2}\frac1P
\sum_{l=0}^{P-1}\ee^{-\ii\ell r l/P}M_{Z_f}^l ,
\qquad Q_{\rm o}=\id_{G\le3\pi/2}.
\end{equation}
Each anchor $l$ uses its original sampling $\beta$. In the frame $w_\tau=\ell z_\tau/P$ put $\mathsf X=\beta_*(F_\tau)^{\rm cyl}_{-1/2}$. By \eqref{e:physicalhalf}, $U_\pi\mathsf X U_0=N$, and $\mathsf X\Omega=0$ by \eqref{e:oddgap}. Apply \eqref{e:smearmode} with $r=-1/2$. The only pole is \eqref{e:halfpole}, with multiplier $(P/\ell)^{3/2}(\ell/P)=(P/\ell)^{1/2}$ from the field and the relative coordinate. Keeping the test measure at the second position unchanged gives
\begin{equation}\label{e:Zline}
\widehat P_a [\mathsf X,Y_f(g)]\widehat P_c
=u(P/\ell)^{1/2}\widehat P_a Z_f(\ee^{-w_\tau/2}g)\widehat P_c .
\end{equation}
For the original spline $g_l$ at anchor $l$, take $g=\ee^{w_\tau/2}g_l$ in its lift. Across the seam the change of sign of the exponential compensates the odd transport. On the vacuum, for output $a\le3\pi/2$ the only possible intermediate energy is $e=a-\pi\le\pi/2$. For $e<0$ the term is zero. Otherwise by \eqref{e:Ye} and Proposition~\ref{p:Scol} it vanishes unless $e\le u^2R_0'$, and in the latter range
\[
\begin{aligned}
u(P/\ell)^{1/2}\widehat P_a Z_f(g_l)\Omega
&=\widehat P_a\mathsf X Y_e f
\int\ee^{((\pi+e)s+\ii\ell r_\tau(l+x))/P}\,\dd\beta(s,x),\\
Y_e f&=b_0(e)^{-1}\widehat P_e S f .
\end{aligned}
\]
The two frequencies differ by one, and the sum of a nontrivial character on the $P$ anchors is zero. Thus with $b_\tau(t)=\int\exp(((\pi+t)s+\ii\ell r_\tau x)/P)\,\dd\beta(s,x)$,
\begin{equation}\label{e:twohalf}
\begin{aligned}
Q_{\rm o}M_{Z_f,r_\tau}\Omega
&=u^{-1}N b_\tau(G)b_0(G)^{-1} S f,\\
Q_{\rm o}M_{Z_f,-r_\tau}\Omega&=0 .
\end{aligned}
\end{equation}
Here $b_0(G)^{-1}$ acts only on $E_0$. On $0\le t\le u^2R_0'$, bounded support gives
\[
|b_\tau(t)-d_{\tau,P}|+|b_0(t)-1|\le C_Vu^2/P .
\]
Consequently, for $r=\pm1/2$, \eqref{e:NSgrad} and \eqref{e:lowcover} give, with $\iota_r$ the inclusion of a single fermion at momentum $r$,
\begin{equation}\label{e:stategrad}
\|JQ_{\rm o} M_{Z_f,r}\Omega
-\id_{\{r=r_\tau\}} d_{\tau,P}\iota_r\nabla f\|
\le\eps_u\|f\|_2 .
\end{equation}
We retain the finite $P$ multiplier in this estimate.

\subsection{Uniform spanning at each required frequency}
Let $a=AZ$, $\phi=Ka$ as in \eqref{e:halfreg}, $M_*=\max(1,\|a\|_{V\to L^\infty})$. In this subsection $\|f\|_2\le1$. We keep the actual row of the odd letter. For any one of the finitely many $r\in\Z+1/2$ with $\ell|r|\le B$, define on the retained oscillator levels
\begin{equation}\label{e:Oferm}
O_{f,r}=\Pi_2\big(a_r^*(c_{f,r})+a_{-r}(d_{f,r})\big)\Pi_2 .
\end{equation}
The coefficients depend on $\tau$. The first term creates momentum $r$, the second removes momentum $-r$. To specify the two coefficients, start with the particle and hole components of the frozen letter $\phi_f$ and their duals. In \eqref{e:oddFock} apply the original time matrix, and on the respective creation and annihilation parts apply the rows
\[
\ell^{-1/2}\int
\exp\!\big((\ii\ell r x\pm\ell|r|s)/P\big)\,\dd\alpha_\psi(s,x).
\]

Here $\alpha_\psi$ includes interpolation, the spline and its offset. Indeed $\sum_{l=0}^{P-1}\ee^{\ii\ell(r'-r)l/P}/P=\id_{r'-r\in P\Z}$. For $r'\ne r$ in this sum, $\ell|r'|>D_2$ for large $P$. The remaining factor is $P^{-1/2}(P/\ell)^{1/2}$. The two real exponents are the energy differences in the adjacent intervals. We have
\begin{equation}\label{e:jointrow}
\begin{aligned}
c|\phi_f|&\le (|c_{f,1/2}|^2+|c_{f,-1/2}|^2)^{1/2}\le C|\phi_f|,\\
\|c_{f,r}\|_{C^1}+\|d_{f,r}\|_{C^1}&\le C_*M_*,\\
\|c_{f,r}-c_{f,\sgn(r)/2}\|_\infty&\le o(1)\|\phi_f\|_\infty .
\end{aligned}
\end{equation}
Use the time basis and both projections of \eqref{e:halflines}. For $\sigma=\sgn r$, with the unitary orderings $U_\sigma$ of the hole and particle, the limiting rows satisfy
\[
C^\infty_\sigma v=\ell^{-1/2}U_\sigma B_\sigma v,\qquad
\sum_\sigma |C^\infty_\sigma v|^2=\ell^{-1}|D_0v|^2 .
\]
Here the sampling row is taken on the local lift, before the
fixed time change. With the symbols of \eqref{e:sym}, the zero alias
of the uncut odd interpolation in \eqref{e:int} has multiplier
\[
 C_{1/2}W K_{1/2}
 =W\big(W^2\id+E_{1/2}C_{1/2}^{-1}\big)^{-1}
 \longrightarrow\id
\]
as $p\to0$, by the proof of Lemma~\ref{l:freeblock}.
All other aliases vanish at zero since $K_{1/2}(0)=0$, with summable
majorants as after \eqref{e:int}. For the dual row reverse the order
at $-p$ as after \eqref{e:carundo}, with the same limit.
Take the common smooth cutoff in Section~\ref{s:geo-lift} between
zero and one, equal to one up to distance $Q/32$ and supported
within $Q/16$. The exponential row bound
after \eqref{e:int} gives a mass error $O(\ee^{-cQ})$ and a
uniformly bounded absolute first moment. Both estimates persist
under convolution with the fixed splines of mass one and the
fixed offset. On the support the exponent above is $O_r(Q/P)=o(1)$.
Thus $|\ee^w-1|\le |w|\ee^{|w|}$ bounds the sampling error for each
fixed $r$ by
\[
C_r\left(\left\|\int\dd\alpha_\psi-1\right\|
+P^{-1}\int (|s|+|x|)\,\dd|\alpha_\psi|\right)=o(1).
\]
Here $D_0$ contains the fixed time change. Since $D_0$ is invertible, the two rows together have a uniform lower bound. This proves the first and third lines of \eqref{e:jointrow}. The second follows from the same row bounds and \eqref{e:halfreg}. Use the dual coefficient for annihilation, so that the operator is linear in $f$.

By the canonical anticommutation relations $\|O_{f,r}\|\le C_*M_*$. We give the details of the comparison on the whole window. Apply \eqref{e:anchorroll} to $Z/M_*$ before replacing the column by the short lift of $I\phi/M_*$. The latter need not satisfy the refinement equation. As in Lemma~\ref{l:wideM}, \eqref{e:intdiff} and \eqref{e:halfreg} bound the sum of the differences, including the extra background terms, by $\eps_u M_*$ in the weighted span norm. There is one marked input. The absolute spatial sum costs $(P/\ell)^{1/2}$, absorbed in $C_*$.

To remove the remaining protections, fix the cut path of length $m=p+q$ and use the two end norms $f_0,g_m$ of Section~\ref{s:seg}. As $\ee^{-2\pi m}\le1/3$, the Mehler estimate there gives
\[
\begin{aligned}
\mathbf E_d[(f_0(X_0)g_m(X_m))^{3/2}]
&\le\|f_0^{3/2}\|_{4/3}\|P_m g_m^{3/2}\|_4
\le(\|f_0\|_2\|g_m\|_2)^{3/2},\\
\mathbf E_d[f_0(X_0)g_m(X_m)\mathbf1_A]
&\le\|f_0\|_2\|g_m\|_2\,\Pr_d(A)^{1/3}.
\end{aligned}
\]
On the fixed templates use $A=\{\max |Z^{\rm obs}|>R^{1/4}\}$ for the scaled observations from the cut points. For $\max_i|d_i|\le cP^{-k} R^{1/4}$ their conditional means are at most $R^{1/4}/2$ and their coordinate variances bounded by $C P^k$ by the bridge representation. Hence $\Pr_d(A)\le C P^k\exp(-cR^{1/2}/P^k)$. Larger displacements have the Gaussian tail in \eqref{e:T0}. Both costs after the two Schur integrations are smaller than any power of $u$. On the remaining set move only the coefficient to the marked cut along the given path. Its error is bounded by $C_*u M_*(1+\sum_i|d_i|)$ by \eqref{e:jointrow}, and the moments are covered by \eqref{e:fixedselection}. A single contact leg has zero mean.

Denote by $O_{pq}$ the part of the row with the specified end lengths. For output and input oscillator energies $\lambda_+,\lambda_-$ the factor is
\[
\ee^{-(p-s/P)\lambda_+-(q+s/P)\lambda_-}
=\ee^{-p\lambda_+-q\lambda_-}\ee^{(\lambda_+-\lambda_-)s/P},
\qquad \lambda_+-\lambda_-=\pm\ell|r| .
\]
Thus the offset remains in $O_{pq}$. With $T_\Pi=T_0|_{\Pi_2}$, use Lemmas~\ref{l:oscheat} and~\ref{l:wideM} for the two ends to get
\begin{align*}
&\|\Lambda^{-p}J^*T_\Pi^p O_{pq} T_\Pi^q J\Lambda^{-q}
-J^*O_{pq}J\|\\
&\hspace{15mm}\le C_*u^2(p+q)\ee^{(H_*+2)(p+q)}\|O_{pq}\|,\\
&\sum_{p,q}(p+q)\ee^{(H_*+2)(p+q)}\|O_{pq}\|\le C_*M_*,
\qquad \sum_{p,q}O_{pq}=O_{f,r}.
\end{align*}
The last line uses the fixed span of the short template and its original partition, with the discarded tail already charged. Summing yields
\begin{equation}\label{e:wideZ}
\|M_{Z_f,r}-J^*O_{f,r}J\|\le\eps_u M_* .
\end{equation}

At $r=\pm1/2$ take $\psi=\iota_r c_{f,r}$ in \eqref{e:leveldist} with $\lambda=\pi,\ b=3\pi/2,\ a=1/2$. Then
\[
\|JQ_{\rm o}J^*\psi-\psi\|
\le\|(1-JJ^*)\psi\|+\|J\|\|(1-Q_{\rm o})J^*\psi\|
\le C_*\big(u^2\|\psi\|+u\|H_\pi^{1/2}\psi\|\big)\le C_*u M_* .
\]
Since $\|J\Omega-\iota_0 1\|\le\eps_u$ and $O_{f,r}\iota_0 1=\psi$, subtract \eqref{e:stategrad} from \eqref{e:wideZ} applied to the same vacuum. Using \eqref{e:jointrow} for the derivative gives
\[
h_{f,r}=c_{f,r}-\id_{\{r=r_\tau\}}d_{\tau,P}\nabla f,\qquad
\|h_{f,r}\|_2\le\eps_u M_*,\qquad
\|\nabla h_{f,r}\|_\infty\le C_* M_* .
\]
To interpolate without losing the factor $M_*$, let $b=\|h\|_\infty=|h(x)|>0$. Put
\[
 t=\min\left\{\frac{t_{\rm inj}}2,\frac b{2\|\nabla h\|_\infty}\right\},
 \qquad |h(y)|\ge b-t\|\nabla h\|_\infty\ge b/2\quad(y\in B(x,t)).
\]
The second entry is infinite if $\nabla h=0$. The bound follows by parallel transport along a minimizing geodesic. Since $\vol B(x,t)\ge c\,t^{d_{\R}}$ for $d_{\R}=\dim_{\R}M$,
\[
\|h\|_2^2\ge c b^2 t^{d_{\R}}
\ \Longrightarrow\
b\le C\big(\|h\|_2+
\|\nabla h\|_\infty^{d_{\R}/(d_{\R}+2)}
\|h\|_2^{2/(d_{\R}+2)}\big).
\]
For $h=h_{f,r}$ this gives $b\le\eps_u M_*$, decreasing the exponent if necessary. Hence \eqref{e:jointrow} and \eqref{e:halfreg} imply
\[
M_*\le 1+\|\phi\|_{V\to L^\infty}+C_*u M_*
\le C_V+(\eps_u+C_*u)M_*,\qquad M_*\le2C_V .
\]

Now use $d_{\tau,P}\to1$ and the last line of \eqref{e:jointrow}. For fixed real $f_i\in V$ with $\sum_i\dd f_i\otimes\dd f_i\ge c_0g$, we obtain
\begin{equation}\label{e:fermframe}
\begin{aligned}
c_{f,r}&=\id_{\{-\tau r>0\}}\nabla f+o(1)
&&\text{in } C^0,\\
\sum_i c_{f_i,r}c_{f_i,r}^*&\ge(c_0/2)\id
&&(-\tau r>0,\quad \ell|r|\le B).
\end{aligned}
\end{equation}
Indeed, in the common particle and hole frame identify the fiber with $T_xM\otimes_{\R}\C$ isometrically. For real $v,w$, writing $D_x=(\nabla f_i(x))_i,\ C_x=(c_{f_i,r}(x))_i$ as column matrices,
\[
\begin{aligned}
\|D_x^*(v+\ii w)\|^2&=\sum_i\big(\dd f_i(v)^2+\dd f_i(w)^2\big)
\ge c_0(|v|^2+|w|^2),\\
\|C_x^*z\|&\ge(\sqrt{c_0}-\|C_x-D_x\|)\|z\|\ge\sqrt{c_0/2}\,\|z\|.
\end{aligned}
\]
The number of probes and frequencies is fixed. The lower bound uses both charges.

\section{Generation by strictly increasing energy in a fixed window}\label{s:window}
\subsection{Localization of any missed state}
Apply Lemma~\ref{l:down} to the finite set of $\mathcal E_\lambda$ through $D_2$ in \eqref{e:oscK}. Fix $V$ as in Lemma~\ref{l:rigid}, including the $a_i$ and all levels of $H_0$ through $h^\dagger+1$. Take its upper endpoint $R_0'$ outside both spectra as above. Use a real orthonormal basis $f_i$ of $V$, adjoining the $a_i$ if necessary. This fixes every scalar used in Section~\ref{s:measured}. In the next argument all energy projections $P_e$ are relative to $G_{\rm p}$ on the measurement window $P_*$. Write $P_{<e}=\sum_{c<e}P_c$, $P_{\ge e}=P_*-P_{<e}$.
\begin{lemma}\label{l:windowloc}
Let $T_u=u^{-2\delta}$, where $\delta>0$ is sufficiently small and fixed. Suppose that
\begin{equation}\label{e:miss}
P_e v=v,\quad\|v\|=1,\quad 0<e\le B,\qquad
P_{<e} M_{f_i,0}v=0\quad(\forall i).
\end{equation}
For small $u$ there is a unique $\lambda\in\pi\Z\cap(0,B]$ such that $|e-\lambda|\le u^2 T_u$. With $\Pi_\lambda$ the free level projection,
\begin{equation}\label{e:singlelayer}
y=\id_{H_\lambda\le2T_u}\Pi_\lambda Jv,\qquad
\|Jv-y\|+\|v-J^*y\|+\big|\|y\|-1\big|\le C_*u^\kappa
\end{equation}
for some $\kappa>0$ independent of $e,v$.
\end{lemma}
\begin{proof}
Choose $0<\delta<1/12$ with $3\delta<\eta$ for the exponent in \eqref{e:dualblock}. For a level $\lambda$ put $h=(e-\lambda)/u^2$, $w=\Pi_\lambda Jv$, $H'=H_\lambda$. By \eqref{e:wideJ},
\[
\|(\ee^{-\lambda-u^2H'}-\ee^{-e})w\|\le C_*u^2 .
\]
For $h>T_u$, use $Z_h,D_h^-$ of \eqref{e:down} on that level, extended by zero. The distance in heat values on $1-Z_h$ within the level is at least $\ee^{-B}(1-\ee^{-u^2\epsilon\sqrt h})\ge c_B u^2\sqrt h$, since $u^2\sqrt h\le u\sqrt B$. On $D_h^-$, $K\ge\ee^{-e}(1+d u^2\sqrt h)$. Apply the separated spectral estimate to $D_h^- J P_{\ge e}$ to obtain
\begin{equation}\label{e:highband}
\|(1-Z_h)w\|+\|D_h^- J P_{\ge e}\|\le C_*h^{-1/2}
\le C_*u^\delta .
\end{equation}
Here $D_h^-\le W$. Since $m_{f_i}$ preserves the level, \eqref{e:wideM}, \eqref{e:wideJ} and \eqref{e:miss} give
\begin{equation}\label{e:lowerread}
\begin{aligned}
D_h^- m_{f_i} w
&=D_h^-J P_{\ge e}M_{f_i,0}v+D_h^-(1-JJ^*)m_{f_i}Jv\\
&\quad+D_h^-J(J^*m_{f_i}J-M_{f_i,0})v,\\
\sqrt{c_1}\|Z_h w\|
&\le\left(\sum_i\|D_h^- m_{f_i}Z_h w\|^2\right)^{1/2}\\
&\le C\big(\|D_h^-J P_{\ge e}\|+\|(1-Z_h)w\|
+C_*u^2+\eps_u\big).
\end{aligned}
\end{equation}
Thus $\|w\|\le C_*u^\kappa$ in this case. If $h<-T_u$, the whole level has distance at least $\ee^{-B}(1-\ee^{-u^2T_u})\ge c_B u^2T_u$. If $|h|\le T_u$, the same bound applies above $2T_u$ in $H'$. Both excluded parts have norm at most $C_*/T_u$. Since the levels differ by at least $\pi$, $B\in\pi\Z$ and $\|Jv\|=1+O_*(u^2)$, exactly one level in $[0,B]$ remains. The other two estimates in \eqref{e:singlelayer} follow from $\|1-J^*J\|\le C_*u^2$.

\step{Exclusion of the zero oscillator level}
Suppose $\lambda=0$. Then $0<e=u^2 h\le u^2 T_u$, so $v\in U_0$ by \eqref{e:oddgap}, \eqref{e:relheat}. First assume $h\ge h^\dagger$, increasing $h^\dagger$ in the initial choice if necessary. The shifted spectral coordinate on $v$ is
\begin{equation}\label{e:relband}
\begin{aligned}
r(e)&=r(0)+v_*u^{-2}(1-\ee^{-u^2h}),\\
|r(e)-h|&\le |r(0)|+|1-v_*|h+\tfrac12 v_*u^2 h^2
\le\eps_u+C_*u^2(T_u+T_u^2)=o(1).
\end{aligned}
\end{equation}
Here $r(0)=O(\eps_u)$ by \eqref{e:heatr}. Put $J_0=\pi_0\mathcal S|_{U_0}$. We apply Corollary~\ref{c:dualgraph} to the following three pairs of restrictions. In the last row use $r$ increasing and restrict $P_{\ge e}$ to $U_0$.
\[
\begin{array}{c|c|c}
A_-&A_+&\text{block or adjoint}\\ \hline
r(e)&H_0>h+\epsilon\sqrt h&
\id_{H_0>h+\epsilon\sqrt h}J_0 P_e\\
H_0<h-\epsilon\sqrt h&r(e)&
\id_{H_0<h-\epsilon\sqrt h}J_0 P_e\\
H_0|_{D_h^-}&r|_{U_0 P_{\ge e}}&
D_h^-J_0 U_0P_{\ge e}
\end{array}
\]
In each row $M\le 2h+1$, $A_+\ge0$ and $g\ge c\sqrt h$. Thus the three norms together are bounded by
\[
C_*u^\eta(1+h)^{3/2}\le C_*u^{\eta-3\delta}.
\]
To remove the restriction to $U_0$ in the last row, split the input at a fixed positive energy. Choose $0<d_c<d_0$ with $\chi=1$ on $[\ee^{-d_c},\ee^{d_c}]$, then $u^2 T_u<d_c/4,\ |\log v_*|<d_c/2$. Write
\begin{align*}
P_{\ge e}&=P_N+P_F,\qquad
P_N=\id_{[e,d_c/2]}(G_{\rm p}),\qquad P_F=\id_{(d_c/2,H_*]}(G_{\rm p}),\\
P_N&\le U_0,\qquad P_0^*P_N=J_0P_N=\pi_0 J P_N,\qquad
\|D_h^-J P_F\|\le\frac{\|KJ-JU\|}{\ee^{-d_c/4}-\ee^{-d_c/2}} .
\end{align*}
In this display only, $P_0=\chi(t_0)J_0^*$ denotes the test map. On $\im P_N$, \eqref{e:oddgap} gives even parity since $d_c/2<\pi$. Moreover $\ee^{-d_c}\le v_*\ee^{-G_{\rm p}}\le\ee^{d_c}$, so $P_N\le U_0$ and $\chi(t_0)P_N=P_N$. The last row of the table applies by restriction, since \eqref{e:dualgraph} holds on all of $U_0$. On $\im P_F$ we have $U\le\ee^{-d_c/2}$, whereas on $\im D_h^-$ we have $K\ge\ee^{-u^2 T_u}\ge\ee^{-d_c/4}$. The separated spectral bound above and \eqref{e:wideJ} now give
\[
\begin{aligned}
\|D_h^-J P_{\ge e}\|
&\le \|D_h^-J_0 P_N\|+\|D_h^-J P_F\|\\
&\le C_*u^{\eta-3\delta}+\frac{C_*u^2}{\ee^{-d_c/4}-\ee^{-d_c/2}}
=o(1).
\end{aligned}
\]
The first two rows bound $\|(1-Z_h)w\|$ by $C_*u^{\eta-3\delta}$. Inserting both bounds into \eqref{e:lowerread} gives $\|w\|=o(1)$, contradicting $\|w\|\to1$.

If $h<h^\dagger$, then $v\in E_0$. For the adjoint use the complex linear map $A_{\rm vac}f=E_0 M_{\bar f,0}^*\Omega$. By \eqref{e:temporal} and $m_{\bar f}^*=m_f$,
\[
\|A_{\rm vac}-W_0\|\le\eps_u,\qquad
\sum_i\|P_{<e}M_{f_i,0}v\|^2
\ge\sum_i|\ip{A_{\rm vac}f_i}v|^2
\ge\|A_{\rm vac}^*v\|^2\ge (1-\eps_u)^2 .
\]
Indeed $e>0$ puts the vacuum strictly below $e$. Sum over the real orthonormal basis first, then any additional probes, and use surjectivity of $W_0$. This contradicts \eqref{e:miss}.
\end{proof}

\subsection{Testing the occupied fermion modes}
For each $\tau$ let $M_\tau$ be $M_{\mathcal A}$ in \eqref{e:Ntrue} at $\mathcal A=\id$, prior to restriction to $U_\pi,U_0$ and multiplication by $c_P^{-1}$. In particular $\|M_\tau\|\le C_*$ by \eqref{e:intsum} and \eqref{e:sequential}.
\begin{proposition}\label{p:gen}
For all sufficiently small $u>0$, every $0<e\le B$ satisfies
\begin{equation}\label{e:gen}
\begin{aligned}
\mathscr M&=\{M_{f_i,0}^*,\ M_{Z_{\tau,f_i},r},\ M_\tau:
\ \tau=\pm1,\ r\in\Z+\tfrac12,\ -\tau r>0,\ \ell |r|\le B\},\\
\im P_e&=\sum_{M\in\mathscr M}\im(P_e M P_{<e}) .
\end{aligned}
\end{equation}
The same statement holds on the positive circle.
\end{proposition}
\begin{proof}
Suppose the assertion fails along $u\downarrow0$. Choose a unit vector $v$ orthogonal to the sum within $\im P_e$. It satisfies \eqref{e:miss}, hence \eqref{e:singlelayer}, and
\begin{equation}\label{e:missodd}
P_{<e}M_{Z_{\tau,f_i},r}^*v=0,\qquad P_{<e}M_\tau^*v=0 .
\end{equation}
For a section $\psi$ on a single level $\lambda'\le e-\pi/2$ with $\|\psi\|\le C$, $\|\psi\|_{H^1}\le C_*u^{-\delta}$, we have
\begin{equation}\label{e:below}
\|(K-\ee^{-\lambda'})\psi\|+
\|(1-JJ^*)\psi\|+\|P_{\ge e}J^*\psi\|\le C_*u^{1-\delta}.
\end{equation}
Apply \eqref{e:leveldist} at $a=1/2,\ b=e$. The two denominators are at least $\ee^{-B}\min(1-\ee^{-1/2},\ee^{\pi/2}-1)>0$, while $u\|H_{\lambda'}^{1/2}\psi\|=u\|\nabla\psi\|/\sqrt2\le C_*u^{1-\delta}$.

Put $\rho=\ell|r|$. If $\lambda<\rho$, $a_r(c_{f_i,r})y=0$. Otherwise $\psi=a_r(c_{f_i,r})y$ lies on level $\lambda-\rho\le e-\pi/2$ and satisfies the bounds in \eqref{e:below} by \eqref{e:jointrow}, \eqref{e:fermframe} and $\|\nabla y\|\le 2\sqrt{T_u}\|y\|$. For $\kappa>0$ possibly smaller we have
\[
\begin{aligned}
0&=\ip{P_{<e}J^*\psi}{M_{Z_{\tau,f_i},r}^*v}\\
&=\ip{J P_{<e}J^*\psi}{O_{f_i,r}^*Jv}+O_*(u^\kappa)\\
&=\ip{\psi}{O_{f_i,r}^*y}+O_*(u^\kappa)
=\|\psi\|^2+O_*(u^\kappa).
\end{aligned}
\]
Indeed by \eqref{e:missodd}, \eqref{e:wideZ} and \eqref{e:below}, the absolute error before the final scalar product is at most
\[
\begin{aligned}
&\eps_u M_*\|J^*\psi\|+\|O_{f_i,r}\|
\left(\|Jv\|\,\|(JP_{<e}J^*-1)\psi\|+\|\psi\|\,\|Jv-y\|\right)\\
&\qquad\le C\eps_u+C_*\big(u^{1-\delta}+\|Jv-y\|\big)=O_*(u^\kappa).
\end{aligned}
\]
The last scalar product is exact since
\[
\begin{aligned}
O_{f_i,r}^* y&=\psi+\Pi_2 a_{-r}^*(d_{f_i,r})y,\qquad
\psi\in\mathcal E_{\lambda-\rho},\qquad
\Pi_2 a_{-r}^*(d_{f_i,r})y\in\mathcal E_{\lambda+\rho}.
\end{aligned}
\]
The two levels are orthogonal. Thus by \eqref{e:fermframe},
\[
\begin{aligned}
C_*u^\kappa&\ge\sum_i\|a_r(c_{f_i,r})y\|^2
=\ip{y}{\dd\Gamma_r\Big(\sum_i c_{f_i,r}c_{f_i,r}^*\Big)y}\\
&\ge(c_0/2)\ip{y}{n_r^{\rm f}y}.
\end{aligned}
\]
Here $\dd\Gamma_r(C)=\sum_{\alpha,\gamma}C_{\alpha\gamma}a_{r,\alpha}^*a_{r,\gamma}$ preserves positivity by factoring $C$ as a square, and $n_r^{\rm f}=\dd\Gamma_r(1)$. All possible occupations on $\lambda\le B$ occur among the tested $r$. With $P_{\rm b}$ the parallel projection onto states without fermions,
\begin{equation}\label{e:bosononly}
y_{\rm b}=P_{\rm b}y,\qquad
\|y-y_{\rm b}\|^2\le\sum_r\ip{y}{n_r^{\rm f}y}\le C_*u^\kappa,\qquad
\|y_{\rm b}\|\to1 .
\end{equation}
Thus $\lambda\in\ell\Z_{>0}$. Parallelism also gives $\id_{H_\lambda\le 2T_u}y_{\rm b}=y_{\rm b}$.

\step{Converting one boson}
Let $b_{\tau m,\nu}$ remove a boson of momentum $-\tau m$ and let $\psi^\nu_{\tau,-r'}$ create a fermion of momentum $-\tau r'$, $r'>0$, using the real frame of \eqref{e:signhyp}. Define the parallel contraction from level $\lambda$ without fermions to level $\lambda-\pi$ with one fermion,
\begin{equation}\label{e:convert}
D_\tau=\frac{\sqrt2}{\ell}\sum_{m\ge1,\nu}
\sqrt m\,\psi^\nu_{\tau,-(m-1/2)} b_{\tau m,\nu}.
\end{equation}
The sum is finite on this layer. The contraction over $\nu$ is invariant under parallel changes of orthonormal frame. The fermion outputs for distinct $(m,\nu)$ are orthogonal. Hence
\begin{equation}\label{e:convertmass}
\sum_{\tau=\pm1}\|D_\tau y_{\rm b}\|^2
=\frac{2}{\ell^2}\sum_{\tau,m,\nu}m\|b_{\tau m,\nu}y_{\rm b}\|^2
=\frac{2\lambda}{\ell^3}\|y_{\rm b}\|^2 .
\end{equation}

We need only one matrix element of the original current. Put $g=y_{\rm b},\ h=D_\tau g$. We claim
\begin{equation}\label{e:convertread}
\ip{J^*g}{M_\tau J^*h}
=d_{\tau,P}\ip{D_\tau g}{h}+O(P^{-1})+O_*(u^{\eta'}) ,
\qquad\eta'>0 .
\end{equation}
Here and below the inner product is linear in the second slot. To check the end factors take $z=g,h$ at the respective levels $\lambda'=\lambda,\lambda-\pi$. Both satisfy
\[
\begin{aligned}
\|z\|&\le C,\qquad
\|(K-\ee^{-\lambda'})z\|\le u^2\|H_{\lambda'}z\|\le C u^2T_u,\\
\|(1-JJ^*)z\|+\|(\Lambda-\ee^{-\lambda'})J^*z\|
&\le C_*u^2T_u .
\end{aligned}
\]
Since $D_\tau$ is parallel, $H_{\lambda-\pi}D_\tau=D_\tau H_\lambda$ on the bosonic subspace. Thus both spectral cutoffs are at $2T_u$. The second line follows from \eqref{e:leveldist} at $a=1$ and $\|(\Lambda-U)J^*\|\le |v_*-1|\|J\|\le C_*u^2$. For $p\ge1$,
\[
\begin{aligned}
(\Lambda^{-p}-\ee^{p\lambda'})J^*z
&=\sum_{j=1}^{p}\Lambda^{-j}
(\ee^{-\lambda'}-\Lambda)\ee^{(p-j+1)\lambda'}J^*z,\\
\|J\Lambda^{-p}J^*z-\ee^{p\lambda'}z\|
&\le C_*u^2T_u(1+p)\ee^{(H_*+1)p}.
\end{aligned}
\]
Throughout these formulas $\Lambda$ is restricted to $P_*$. Use \eqref{e:intsum} with $\omega>2H_*+4$ in \eqref{e:sequential}. Replacing the two outer columns by $J$ as in Lemma~\ref{l:wideM} and then using the last estimate reduces the left side of \eqref{e:convertread} to
\[
\sum_{p,q\ge1}\ee^{p\lambda+q(\lambda-\pi)}
\ip{g}{\mathcal D_{\tau;pq}h}+O_*(u^2T_u).
\]

By \eqref{e:signhyp}, \eqref{e:anchorroll} and \eqref{e:intdiff}, the replacement by the single free current costs $O_*(u^\eta)$. The comparison of frames and rows in the proof of \eqref{e:weaksl} costs $O_*(u)$ before any derivative of an end. Equivalently, to move an end $z$ along a step, integrate the covariant derivative on each short geodesic. With $p_t=\exp_p(tu V)$ this gives
\[
\begin{aligned}
\int|\tau_{p_1\to p}z(p_1)-z(p)|^2\,\dd\mu(p)\,\dd\gamma(V)
&\le u^2\int_0^1\!\!\int |V|^2|\nabla z(p_t)|^2
\,\dd\mu(p)\,\dd\gamma(V)\,\dd t\\
&\le C u^2\|\nabla z\|_2^2\le C u^2 T_u .
\end{aligned}
\]
The Gaussian tangent measure $\dd\mu\,\dd\gamma$ is invariant under the geodesic flow, also with polynomial weights in the speed. Hence all these changes cost $O_*(u^{1-\delta})$ by Cauchy--Schwarz on the fixed number of steps. No pointwise norm of an end is required.

Condition on each target path in the frozen expression. The spatial constant mode of the ordinary derivative is a scalar in the space of nonzero boson modes. Its centered bridge and independent noise have no other ordinary letter to contract with. The remaining term $C_{pq}$ acts on the ordinary oscillators only through heat and parallel transport. For $l\ne0$ let $N_l$ be the occupation at momentum $l$, summed over the target index. Transport changes only this index. Thus it intertwines $N_l$ on the two fibers, as does the heat. Write $E_{\rm b}$ and $E_{\rm f}$ for the projections onto the two oscillator subspaces of $g,h$, respectively. Path by path,
\begin{equation}\label{e:freqblock}
\begin{aligned}
N_l C_{pq}&=C_{pq}N_l,\qquad
H_{\rm b}=\ell\sum_{l\ne0}|l|N_l,\qquad H_{\rm b} C_{pq}=C_{pq}H_{\rm b},\\
H_{\rm b}E_{\rm b}&=\lambda E_{\rm b},\qquad
H_{\rm b}E_{\rm f}\le(\lambda-2\pi)E_{\rm f}
\quad\Longrightarrow\quad E_{\rm b}C_{pq}E_{\rm f}=0 .
\end{aligned}
\end{equation}
The one fermion in $E_{\rm f}$ costs at least $\pi$ out of $\lambda-\pi$. The vanishing concerns only the frozen constant mode, after the preceding error estimates. A nonzero term must annihilate the unique fermion in $h$ and create a boson. For a boson of signed momentum $l$, its creation wave is proportional to $\exp(\ell(|l|s+\ii l x)/P)$. The derivative $\partial_s+\ii\tau\partial_x$ supplies $\ell(|l|-\tau l)/P$, so $l=-\tau m$. The other leg has momentum $-\tau r'$. The energy and spatial conditions both give $m-r'=1/2$. With the ordinary normalization $(2\ell m)^{-1/2}$, the product of the three factors is
\[
\frac{2\ell m}{P\sqrt{2\ell m}}\ P^{-1/2}(P/\ell)^{3/2}
=\frac{\sqrt{2m}}{\ell}.
\]

First recombine the terms with different end lengths. For a leg inserted at time offset $s$ in mesh units, the two oscillator energies $\mu_{\rm out},\mu_{\rm in}$ contribute
\[
\ee^{-(p-s/P)\mu_{\rm out}-(q+s/P)\mu_{\rm in}}
=\ee^{-p\mu_{\rm out}-q\mu_{\rm in}}
\ee^{s(\mu_{\rm out}-\mu_{\rm in})/P}.
\]
Apply this separately to the two legs with their own offsets. The first factors, including all spectator propagations, cancel $\ee^{p\lambda+q(\lambda-\pi)}$. Each pair of sampling positions now occurs with its original coefficient. Thus one integrates the product of the two complete sampling rows at the same spline variable.

To check both rows, let $p'=(\ell l/P,-\ii\ell |l|/P)$ for a created boson. The uncut interpolation is exact on this wave. In fact $p'\cdot p'=0$. With the scalar version of the notation of \eqref{e:carundo}, evaluate the regular products before taking this value,
\[
\begin{aligned}
K_0(p')&=\frac{p'\cdot p'}{W_0^2+(p'\cdot p')D_{\rm reg,b}}=0,\\
(C_0W_0 K_0 W_0)(p')&=(1-D_{\rm reg,b}K_0)(p')=1,\\
C_0(p'+2\pi j) W_j K_0(p')W_0&=0\qquad(j\ne0).
\end{aligned}
\]
The last line holds with a spatial or temporal derivative on the output as well. The sum converges by the bounds after \eqref{e:int}. For the odd leg use \eqref{e:carundo} at the corresponding frequency with the reversed wave for annihilation as in \eqref{e:realcreation}. The same proof applies since all frequencies here have size $O_B(P^{-1})$. The exponential row bounds absorb their growth in the time direction. Truncating the rows and restoring the scalar sum now costs at most $C_B P^{3/2}\ee^{-cQ}=o(P^{-1})$ after scaling.

Adding the two charges gives the real identity contraction in \eqref{e:signhyp}. Since $m-r'=1/2$, the two waves at the common point have product
\[
\ee^{\ell m(s-\ii\tau x)/P}\ee^{-\ell r'(s-\ii\tau x)/P}
=\ee^{(\pi s+\ii\ell r_\tau x)/P} .
\]
Its integral against $\beta$ is $d_{\tau,P}$. Together with the factor $\sqrt{2m}/\ell$ this proves \eqref{e:convertread}.

Finally $h$ satisfies \eqref{e:below}. By \eqref{e:missodd} and \eqref{e:bosononly},
\[
\begin{aligned}
|\ip{J^*g}{M_\tau J^*h}|
&\le \|M_\tau\|
\left(\|J^*g-v\|\|J^*h\|+\|P_{\ge e}J^*h\|\right)\\
&\le C_*\big(u^{\kappa/2}+u^{1-\delta}\big)=o(1).
\end{aligned}
\]
Since $d_{\tau,P}\to1$, \eqref{e:convertread} implies $\|D_\tau y_{\rm b}\|\to0$ for both signs. This contradicts \eqref{e:convertmass} because $\lambda\ge\ell$ and $\|y_{\rm b}\|\to1$. Apply \eqref{e:unitalign} to transfer the assertion.
\end{proof}

\begin{corollary}\label{c:finiteid}
On the ordinary NS space through $G\le B_{\rm ph}=\ell(n+1)$,
\begin{equation}\label{e:finiteid}
G=\ell A,\qquad S(v)\ee^{\ii\ell vJ_{\rm geo}}
=\chi_\Omega(v)\id,\qquad
\ee^{\ii\ell J_0^\tau}=1 .
\end{equation}
Here $v$ belongs to the geometric translation group already constructed and $S(v)\Omega=\chi_\Omega(v)\Omega$.
\end{corollary}
\begin{proof}
All three intertwiners in \eqref{e:threecentral} are block diagonal in $G$. Their vacuum values follow from \eqref{e:NSground}. The scalars, their adjoints and the current modes preserve them. By \eqref{e:Zline} so does $M_{Z_{\tau,f_i},r}$. Indeed the two products in the commutator with output energy $a$ and input energy $c$ use only the intermediate energies $a-\pi$ and $c+\pi$, respectively. For $a,c\le B$ these are below $H_*$ whenever present. Induct through the finite list of distinct energies using \eqref{e:gen}.
\end{proof}

\section{Geometric and conformal translations}\label{s:clock}
\subsection{Stress insertions on the same torus}
Let $\mathbb D=\Z[1/L]$, $(t_0,n_0)=((1,0),(0,1))$ and $(t_1,n_1)=((1,1),(-1,1))$. We take periods
\[
v=P t_o,\quad w=Pr t_o+Q n_o,\qquad
P,Q\in\mathbb D_{>0},\quad Pr\in\mathbb D,\quad o=0,1 .
\]
In this section $Q$ denotes a length. Use the commuting data $(g,\sigma),(h,\rho)$ of \eqref{e:therm}. In the two chiralities set
\begin{equation}\label{e:twoX}
\begin{aligned}
y&=\ell Q/P,\quad \eta_\tau=-\ii\tau\ell,\qquad
x_\tau^0=y+\eta_\tau r,\\
a&=k/4,\qquad B_\tau=A_\tau-a/2,\qquad
Y=H-A+a,\quad H=H_{\rm abs}/\ell ,\\
R_P(r)&=S_P(r)\ee^{\ii\ell rJ_{\rm geo}},\qquad
V=U(h^{-1})\Pi^{(1+\rho)/2}.
\end{aligned}
\end{equation}

Each frame is normalized by its own circumference. For diagonal time the local stress uses the same symmetric residue \eqref{e:realstress} as on the axes. In a change of affine coordinate $\zeta'=\lambda\zeta$, its two half-integral field weights and the power used for the simple pole give $3/2+3/2-1=2$. In particular the quarter turn multiplies it by $-1$. The diagonal reflection is the product of the axial reflection and a quarter turn. Passing to the frame rotated by $\pi/4$ multiplies the coefficient of a quadratic differential by a phase $\pm\ii$, whose ratio to its conjugate is $-1$. Thus the extra sign cancels on taking the adjoint. The proof of \eqref{e:modetrace} and \eqref{e:modecomm} for the stress on either cut gives
\[
B_\tau=\frac1{\eta_\tau}\int_{\eta_\tau}\mathsf T^\tau(\zeta)\,\dd\zeta,
\qquad (L_m^\tau)^*=L_{-m}^\tau,\qquad
[H,L_m^\tau]=-mL_m^\tau .
\]
These zero modes commute with $H,V,S_P(r)$ and each other. The spatial integral is invariant under each admissible translation. Neutrality and invariance of the stress give the other symmetries. Also $A_\tau\ge0$. Indeed, starting from a joint eigenvector of $H,A_\tau$, apply $L_1^\tau$ until the last nonzero vector $z$. This stops by the lower energy bound. At that vector
\[
2\ip{z}{A_\tau z}
=\ip{z}{[L_1^\tau,L_{-1}^\tau]z}
=\|L_{-1}^\tau z\|^2\ge0 .
\]
The initial weight exceeds this weight by a nonnegative integer. The estimate \eqref{e:modetrace} for $m=0$ gives $\|(1+A)\ee^{-sH}\|_1<\infty$ for all $s>0$. In particular
\begin{equation}\label{e:allmom}
\Tr(1+A)^N\ee^{-sH}
\le\|(1+A)\ee^{-sH/(2N)}\|^N\,\Tr\ee^{-sH/2}<\infty
\qquad(N\ge1).
\end{equation}

Consider the expansion about $\boldsymbol x^0$ of
\begin{equation}\label{e:stressZ}
Z_P(\boldsymbol x;y,r)
=\Tr V R_P(r)\exp\!\Big(-yY-\sum_{\tau}x_\tau B_\tau\Big).
\end{equation}
The exponential in \eqref{e:stressZ} is first interpreted on each finite energy space. More precisely, with $h_\tau=x_\tau-x_\tau^0$, our definition is
\[
[h_+^b h_-^d]Z_P
=\frac{(-1)^{b+d}}{b!\,d!}
\Tr V S_P(r)\ee^{-yH} B_+^b B_-^d .
\]
This uses \eqref{e:allmom}. No separate exponential of $Y$ or logarithm of $S_P(r)$ is required.
At the physical point the value is exactly $\Tr V S_P(r)\ee^{-yH}$, since $\sum_\tau x_\tau^0 B_\tau=y(A-a)+\ii\ell rJ_{\rm geo}$. To realize a coefficient with $N=b+d>0$, choose an admissible heat length $\delta=\ell D/P<y/(2N)$, $D\in\mathbb D_{>0}$. On a piece of this length integrate one stress over the spatial circle and against a smooth time probability in the interior. Denote the result by $K_{\tau,\delta}$. On two spectral blocks \eqref{e:moder} and the spatial integral give
\[
P_e K_{\tau,\delta} P_f
=\id_{e=f}\ee^{-\delta e}P_e B_\tau P_e .
\]
Use \eqref{e:HSresidue} on one pair of separated currents at a time, leaving all the other insertions fixed. Then \eqref{e:markedalign} and \eqref{e:allmom} give, in trace norm,
\[
\ee^{-(y-N\delta)H}K_{+,\delta}^b K_{-,\delta}^d
=\ee^{-yH} B_+^b B_-^d .
\]
The remaining length is admissible since $Q-ND\in\mathbb D_{>0}$. No exponential moment of $A$ has been used.

\subsection{Changing the two cycles coefficient by coefficient}
\begin{lemma}[Change of cycles]\label{l:cycle}
Suppose the bases $(v,w)$, $(v',w')=(mv+pw,lv+jw)$, $mj-pl=1$, define two allowed cuts of the same torus. Transform the commuting transports by the same powers, including the spin signs. At the physical pair of points one has equality of formal series
\begin{equation}\label{e:cyclejet}
Z_P(\boldsymbol x;y,r)=Z_{P'}(\boldsymbol x';y',r'),\qquad
x_\tau'=\eta_\tau\frac{l\eta_\tau+jx_\tau}{m\eta_\tau+px_\tau}.
\end{equation}
Here $y,r,y',r'$ remain fixed. Multiplication of both physical periods by $L$ also leaves all coefficients unchanged.
\end{lemma}

\begin{proof}
Take a single lift of a disk disjoint from both cuts, with all exterior insertions in its interior. For a fixed finite word choose strictly ordered subdisks in both time directions. Take $n$ large enough to clear the denominators of both pairs of periods. By $mj-pl=1$,
\[
\begin{aligned}
\Lambda_n&=\Z^2/\langle L^n v,L^n w\rangle
=\Z^2/\langle L^n v',L^n w'\rangle ,\\
|\Lambda_n|&=L^{2n}|t_o|^2P Q=L^{2n}|t_{o'}|^2P' Q',\\
(g',h')&=(g^m h^p,g^l h^j),\qquad
(\sigma',\rho')=(\sigma^m\rho^p,\sigma^l\rho^j).
\end{aligned}
\]
The last equality uses the constant flat frame. The diagonal coordinates $((a+b)/2,(b-a)/2)$ of $(a,b)\in\Z^2$ use both cosets. Keep the original mask and lattice origin throughout. In particular there is no resampling after a rotation through $\pi/4$. For each fixed word use \eqref{e:closedopen} in the two directions, keeping the annuli in \eqref{e:HSresidue} inside the chosen subdisks. This compares separated insertions before taking any derivatives of the periods. Both limits compute the same integral with the same $\xi_{\Lambda_n}$, including its tail. In the common physical coordinates $\zeta_\tau'=\lambda_\tau\zeta_\tau$, where $\lambda_\tau=\eta_\tau/(m\eta_\tau+px_\tau^0)$. By \eqref{e:realstress} the pullback contributes $\lambda_\tau^2$ per stress. A simultaneous refinement deletes the first term in the same sequence.

For disjoint disks at equal times, put the conjugate derivative of one test into the reflected square of the Hilbert--Schmidt norm. By \eqref{e:mirrormode} it gives zero with the mirror word fixed. The distribution is thus holomorphic in that position against each Hilbert--Schmidt functional. Convolution with a small radial probability represents evaluation by the mean value formula. Since the convoluted kernel itself is continuous in this norm, the equality extends to separated equal times. Leave an empty positive interval for the other Hilbert--Schmidt factor when closing the trace.

Fix one chirality, with $\eta=\eta_\tau,\ x=x_\tau^0+h$. Let $F$ be the formal word, $F_+(z)$ the word with one more stress of this chirality. A label $i$ on this side has weight $h_i=2$, or $h_i=1$ for the currents used below on the axes. Write $F_{\hat i}$ for deletion of a stress. Place the auxiliary zero modes in an initial gap on distinct lines. Put
\[
\begin{aligned}
W&=V S_P(r)\ee^{-yH}\exp(-\sum_\tau h_\tau B_\tau),\\
\mathcal B F&=-\partial_x F,\qquad
\mathcal E F=\sum_i(h_i+\zeta_i\partial_i)F .
\end{aligned}
\]
The derivative holds the lifted positions fixed. For the mode $X_b=L_b^\tau-(k/8)\delta_{b0}$, $[H,X_b]=[B_\tau,X_b]=-bX_b$, and $S_P(r)X_b S_P(-r)=\ee^{b\eta r}X_b$. Consequently $W X_b=\ee^{bx}X_b W$. Use finite energy blocks first, then the heat left on both sides of every line for cyclicity. For any fixed order the added powers of $|b|$ are absorbed by an exponential in the gaps. If the coefficient of $\ee^{-bz}$ is $a_b$, its initial and final values and the jump from earlier to later across $i$ are
\begin{equation}\label{e:stressjump}
\begin{aligned}
a_b^{\rm end}&=\ee^{bx} a_b^{\rm start},\qquad
a_0^{\rm start}=\mathcal B F,\qquad \sum_i\partial_iF=0,\\
a_b^+-a_b^-&=\ee^{b\zeta_i}
\left((\partial_i+bh_i)F+\id_{\{h_i=2\}}\tfrac{k}{4}b^3 F_{\hat i}\right).
\end{aligned}
\end{equation}
Indeed the jump is the commutator. The fourth-order pole gives $3k b^3/(2\cdot3!)$ and there is no pole at the opposite chirality. Summing at $b=0$ proves the derivative identity. Consider the kernel
\begin{equation}\label{e:xkernel}
\begin{aligned}
q(z)&=(1-\ee^{-z})^{-1},\qquad
K_x(z)=q(z)+\sum_{j\ge1}(q(z+jx)-1+q(z-jx)),\\
K_x(z+\eta)&=K_x(z),\qquad K_x(z+x)=K_x(z)+1 .
\end{aligned}
\end{equation}
The series and each fixed derivative converge normally off the period lattice for $\Re x>0$. The last identity follows by shifting the finite sum and passing to the limit. On $-\Re x<\Re z<0$,
\[
K_x(z)=-\sum_{b>0}\frac{\ee^{bz}}{1-\ee^{-bx}}+
\sum_{b>0}\frac{\ee^{-bz}}{\ee^{bx}-1}.
\]
Each Fourier coefficient jumps by one at the next strip. Therefore
\begin{equation}\label{e:stresskernel}
F_+(z)=\mathcal B F+
\sum_i\big(K_x(z-\zeta_i)\partial_i-h_i K'_x(z-\zeta_i)\big)F
-\frac k4\sum_{i:\,h_i=2} K'''_x(z-\zeta_i)F_{\hat i}.
\end{equation}
The right side has \eqref{e:stressjump}. Any difference has zero initial constant, and its other coefficients are killed by $\ee^{bx}-1$, a unit in the formal ring for $b\ne0$. This proves the formula first in the time gaps and then as a meromorphic continuation, order by order. In particular the period $x$ moves with $h$. For instance $G(z+x)=G(z)$ for $G=F_+$ implies $G_1(z+x^0)+\partial_z G_0(z+x^0)=G_1(z)$.

Set $A=m\eta+px,\ C=l\eta+jx$. Fix a path from $z_0$ to $z_0+A$ along the straight cycle, avoiding the insertions. Use the lifts with $\zeta_i\in z_0+\R A+(0,1)C$ at the physical point. For the comparison both cuts can be chosen outside one small disk with the chosen lift in their respective first strips. All path equations below include the moving endpoints. If $H_A(w)=\int_{z_0}^{z_0+A}K_x(z-w)\dd z$, then in this strip
\[
H_A'(w)=-p,\qquad H_A(w)=c_A-pw,\qquad
\int_A K'_x(z-w)\dd z=p,\quad
\int_A K'''_x(z-w)\dd z=0 .
\]
The constant disappears by $\sum_i\partial_i F=0$. For $J_A=\int_A F_+(z)\dd z$, this gives
\begin{equation}\label{e:Jperiod}
J_\eta=\eta\mathcal B F,\qquad
J_{m\eta+px}=(m\eta+px)\mathcal B F-p\mathcal E F .
\end{equation}
For arbitrary lifts, let $\zeta_i-n_i C$ be in the selected strip. By $pC-jA=-\eta$ the complete formula is
\begin{equation}\label{e:stripcorrection}
\begin{aligned}
H_A(\zeta_i)&=c_A-p(\zeta_i-n_i C)-n_i j A
=c_A-p\zeta_i-n_i\eta ,\\
J_A&=A\mathcal B F-p\mathcal E F-\eta\sum_i n_i\partial_i F .
\end{aligned}
\end{equation}
Indeed moving one lift by $C$ adds $j\partial_i F$ to $\mathcal B F$ and $C\partial_i F$ to $\mathcal E F$, canceled by the change of $n_i$.

Suppose the change of coordinates holds through total order $q$ for all exterior words. Write $\lambda=\eta/(m\eta+px)$, $w_I=\sum_{i\in I}h_i$ for the labels in this chirality, and suppress the common factors for the other chirality. Apply the hypothesis to $F_+$. Its coefficients on the two sides are meromorphic in the extra position by \eqref{e:stresskernel}. Equality on the common disk extends to a neighborhood of the integration path, since the poles are discrete and the path avoids them. Parametrizing by $z=z_0+t(m\eta+px)$, $0\le t\le1$, one can now integrate each finite jet, including the change of argument. Since $\dd\zeta'=\lambda\dd\zeta$, \eqref{e:Jperiod} gives
\[
\lambda^{w_I}\mathcal B'F'
=\frac{J_{m\eta+px}}{\eta\lambda}
=\lambda^{-2}\mathcal B F-\frac p{\eta\lambda}\mathcal E F .
\]
Now $\partial_x x'=\lambda^2,\ \partial_x\log\lambda=-p\lambda/\eta$. To order $q$,
\[
\begin{aligned}
\partial_x\big(\lambda^{w_I} F'(x';\lambda\boldsymbol\zeta)\big)
&=-\frac{p\lambda}{\eta}\mathcal E F
-\lambda^2\left(\lambda^{-2}\mathcal B F
-\frac p{\eta\lambda}\mathcal E F\right)
=-\mathcal B F=\partial_x F .
\end{aligned}
\]
For the difference $E$ of the two words and $b+d=q+1$ with $b>0$,
\[
b[h_+^b h_-^d]E=[h_+^{b-1} h_-^d]\,\partial_{x_+}E=0 .
\]
Use the other derivative if $b=0$. To reach total order $D$ on the empty word start with words of length at most $D$ and retain lengths at most $D-q$ at order $q$. Thus each step uses only finitely many positive gaps. This proves \eqref{e:cyclejet}.
\end{proof}

\subsection{Positive moments and the domain of convergence}
On an ordinary NS circle use $g=h=1,\ \rho=\sigma=-1,\ r=0$. Write $Z_{P,y}(x)$ for \eqref{e:stressZ} at $x_+=x_-=x$. The exchange $(v,w)\mapsto(w,-v)$, followed by rotation of the axes, gives
\begin{equation}\label{e:exchange}
Z_{P,y}(x)=Z_{Q,v_0}(\ell^2/x),\qquad v_0=\ell^2/y .
\end{equation}
We prove that both traces converge and are equal for all $x>0$. This step precedes any bound on $Y$. Indeed, with $z=1-x/y$, let $P_j(b)=[z^j]\exp(-bz/(1-z))$. For $p_i=\ee^{-yH_i}$, $p_i'=\ee^{-v_0H_i'}$ and $Z_*=\sum p_i=\sum p_i'$, Lemma~\ref{l:cycle} gives
\[
\sum_i p_i\frac{[y(A_i-a)]^m}{m!}
=\sum_i p_i' P_m(v_0(A_i'-a)).
\]

Put $q_j=(-1)^j j!P_j$. Differentiation of the generating series and multiplication by $(1-z)^2$ give
\[
q_0=1,\qquad q_1=b,\qquad
q_{j+1}=(b-2j)q_j-j(j-1)q_{j-1}.
\]
If $b\ge4m$ and $1\le j<m$, then
\[
q_j\ge m q_{j-1}>0
\ \Longrightarrow\
q_{j+1}\ge\big(4m-2j-j(j-1)/m\big)q_j\ge m q_j .
\]

Consequently $P_m(b)\le0$ in this range for odd $m$. On the rest of the spectrum, $-v_0a\le b\le4m$. Cauchy's inequality on $|z|=1/2$ gives $|P_m(b)|\le2^m\ee^{4m+v_0a}$. Bringing the negative part on the left to the right yields
\[
\sum_i p_i\frac{[y(A_i-a)]_+^m}{m!}
\le Z_*\left((2\ee^4)^m\ee^{v_0a}
+\frac{(ya)^m}{m!}\right)
\qquad(m\ \text{odd}).
\]
Multiply by $\alpha^m$, $0<\alpha<(2\ee^4)^{-1}$, and sum over odd $m$. Since $\ee^s\le1+2\sinh s$ for $s\ge0$, we have $\sum_i p_i\ee^{\alpha y A_i}<\infty$. Interchanging the two periods gives a positive exponential moment on the other side as well. The formal identity is now an analytic identity near the physical pair.

Suppose the abscissa of convergence $\sigma$ of the left trace is positive. Then $\sigma<y$. The right trace is analytic on an open neighborhood of $(0,y]$ in the $x$-plane, since $\ell^2/x\ge v_0$ on that interval. Thus it continues the left trace to a disk about $\sigma$. After removing $\ee^{ax}$, take $t>\sigma$ close enough that the Taylor disk about $t$ reaches $t-h<\sigma$ for some $h>0$. Monotone convergence gives
\[
\sum_i \ee^{-(t-h)A_i-yY_i}
=\sum_{m\ge0}\frac{h^m}{m!}
\sum_i A_i^m\ee^{-tA_i-yY_i}<\infty .
\]
This contradicts the definition of $\sigma$. Repeat for the other trace. Hence \eqref{e:exchange} holds on the full positive axis. On these ordinary NS spaces the series with any unitary insertion in \eqref{e:stressZ} now converges normally for $\Re x_\pm>0$, by domination with $\min(\Re x_+,\Re x_-)$ on compact sets. The map in \eqref{e:cyclejet} preserves the domain, since
\[
\Re x'_\tau=\frac{\ell^2\Re x_\tau}{|m\eta_\tau+px_\tau|^2}.
\]
Thus any two such analytic traces related by Lemma~\ref{l:cycle} agree throughout the domain.

\subsection{The absolute energy origin on a finite set of widths}
Use the ordinary axial NS circle. In this subsection write $Q_{\rm loc}$ for the earlier localization radius and let $N$ be an odd width comparable to the $P$ of \eqref{e:physicalscales}. We use the full normalization in \eqref{e:1190}, including the spatial winding tail in $\xi_\Lambda$. For one complex target direction put $h_{\rm b}=\log K_0$, $h_{\rm f}=\log\det K_{1/2}$ on the momentum torus. For real $p\ne0$, write $G_{1/2}=\kappa_{1/2}\id-\ii\gamma\cdot v(p)$ with $v(p)$ real. By the proof of Lemma~\ref{l:freeblock},
\[
\begin{aligned}
\det G_{1/2}&=\kappa_{1/2}^2+|v(p)|^2>0,\\
K_0&=\frac{|p|^2}{W^2+E_0 |p|^2},\qquad
\det K_{1/2}=\frac{|p|^2}{\det(W^2\id+E_{1/2}\ii\gamma\cdot p)} .
\end{aligned}
\]
Both denominators in the last line are real analytic and equal one at the origin. Thus each logarithm is $\log |p|^2$ plus a real analytic function there and is real analytic elsewhere. In distributions, with $\delta_0$ of mass one for Lebesgue measure,
\[
\begin{aligned}
(\partial_1^2+\partial_2^2)h&=4\pi\delta_0+h_1,\qquad h_1\in C^\omega,\\
-j^2\widehat h(j,0)
&=\frac{4\pi}{(2\pi)^2}+O(\ee^{-c|j|})\qquad(j\ne0).
\end{aligned}
\]

The coefficient $4\pi$ is the flux of $2/r$ on a circle of radius $r$. Integrate first over time momentum as in \eqref{e:affD}. In the equally spaced spatial sums of \eqref{e:cpath}, a shift by half a mode gives $(-1)^j$ at frequency $jN$. The constant spatial mode has already contributed its transition kernel. Thus for a density $f_{\rm ref}$ independent of $N$,
\[
\begin{aligned}
\log c(N)-N^2f_{\rm ref}
&=nN^2\sum_{j\ne0}\big((-1)^j\widehat h_{\rm f}(jN,0)
-\widehat h_{\rm b}(jN,0)\big)\\
&=\frac{2n}\pi\sum_{j\ {\rm odd}}\frac1{j^2}+O(\ee^{-c'N})
=\frac{\ell n}4+O(\ee^{-c'N}).
\end{aligned}
\]

The spatial contribution $a_j$ of \eqref{e:kappacycle} satisfies, for every fixed $b>0$,
\[
N^2\sum_{j\ge0}L^{2j}|a_j|\le
C q^m N^2\sum_{j\ge0}L^{2j}\exp(-cL^j N/Q_{\rm loc})=O_b(u^b).
\]
This uses $N/Q_{\rm loc}\gg q=1+\log(1/u)$. By \eqref{e:relheat} and \eqref{e:heatr},
\[
-E_{\min}(N)=\kappa_N+\log v_*(N)
=(f_{\rm ref}-f_u)N^2+\ell n/4+O_*(u^2).
\]
By \eqref{e:markstep} and \eqref{e:therm} we have $\Tr\ee^{-mH_{\rm abs}(N)}=\Tr\ee^{-mH_{\rm abs}(LN)}$ for all positive integers $m$. Taking $-m^{-1}\log$ and sending $m\to\infty$ gives $E_{\min}(N)=E_{\min}(LN)$. Subtraction shows that $(L^2-1)N^2(f_{\rm ref}-f_u)=O_*(u^2)$. Together with \eqref{e:twoaxes} and $k=k_{\rm e}$ this proves
\begin{equation}\label{e:smallb}
a=n/4+o(1),\qquad b_N=-E_{\min}(N)/\ell-a=o(1).
\end{equation}

Choose integers $d\ge4,\ h>0$ with $10/7<\chi=L^{h/d}<3/2$ by rational approximation. Put
\[
P_i=\operatorname{odd}(P\chi^i)\quad(0\le i<d),\qquad
P_{i+d}=L^h P_i,\qquad 10/7\le r_i=P_{i+1}/P_i\le3/2 .
\]
Here $\operatorname{odd}$ denotes a nearest odd integer. The ratio bounds include the last step for small $u$, since rounding costs at most one. The finite set of widths through $LP_i$ needed in \eqref{e:smallb} consists of fixed multiples of the scale in \eqref{e:physicalscales} up to bounded rounding. All estimates through Corollary~\ref{c:finiteid} hold simultaneously by taking the smallest of finitely many upper bounds on $u$. Extension to indices outside the initial period in the trace identities uses only simultaneous refinement. In particular, by Lemma~\ref{l:cycle} and the convergence just proved, the traces at a common aspect ratio and common arguments agree for $i,i+d$.

\subsection{Eliminating the time difference on the ordinary spectrum}
Write $A_i,G_i$ for the operators at $P_i$. In this subsection $D_i$ denotes the time difference, unrelated to the scalar refinement matrix. Put
\[
b_i=b_{P_i},\quad D_i=G_i/\ell-A_i,\quad Y_i=D_i-b_i,\quad
F_i(x,y)=\Tr_i\ee^{-xA_i-yD_i} .
\]
For $y=\ell P_j/P_i,\ v_0=\ell^2/y,\ x'=\ell^2/x$, \eqref{e:exchange} gives
\begin{equation}\label{e:FD}
F_i(x,y)=\ee^{a(x'-x)-yb_i+v_0 b_j}F_j(x',v_0)
\qquad(x>0).
\end{equation}
By \eqref{e:smallb} we may assume $|a-n/4|\le 1/100$ and $\ell |b_i|\le1/100$. Use an orthonormal joint eigenbasis, counting multiplicities. The logarithmic derivative in $x$ at $x=\ell$, where $\dd x'/\dd x=-1$, gives
\begin{equation}\label{e:avgA}
\langle A_i\rangle_{\ell,y}+\langle A_j\rangle_{\ell,v_0}=2a,
\qquad
\langle A_i\rangle_{\ell,y}=\frac{\Tr_i A_i\ee^{-\ell A_i-yD_i}}
{F_i(\ell,y)} .
\end{equation}

Take $j=i+md,\ m>0$. If $A_i\le n+1$ and $D_i<0$, then $G_i/\ell=A_i+D_i<n+1$, contrary to \eqref{e:finiteid}. As $A_j\ge0$, \eqref{e:avgA} implies
\[
\left(1-\frac{2a}{n+1}\right)F_i(\ell,y)
\le\Tr_{A_i\le n+1}\ee^{-\ell A_i-yD_i}
\le F_i(\ell,\ell),\qquad y=\ell L^{mh}.
\]
The factor on the left is positive. Any state with $D_i<0$ would contradict the bound as $m\to\infty$. Hence $D_i\ge0$. Now \eqref{e:FD} at $x=\ell,\ m=1$ yields
\[
\exp((y-v_0)b_i)=F_i(\ell,v_0)/F_i(\ell,y)\ge1,
\qquad b_i\ge0 .
\]

\step{Comparing two steps with one}
We sum cyclically over the widths. For $p=1,2$ put
\[
\begin{aligned}
y_{ip}&=\ell P_{i+p}/P_i,&
v_{ip}&=\ell P_{i-p}/P_i=\ell^2/y_{i-p,p},\\
c_{ip}&=\ee^{y_{ip}b_i}-\ee^{v_{ip}b_i},&
I_{ip}(z)&=\ee^{-v_{ip}z}-\ee^{-y_{ip}z}.
\end{aligned}
\]
In particular $v_{ip}$ uses the incoming ratio at $i$. Put $K(x)=\ee^{a(x'-x)}$. Apply \eqref{e:FD} to the first trace in each difference and replace $i-p$ by $i$ modulo $d$. Then
\begin{equation}\label{e:sumdiff}
\begin{aligned}
0\le S_p(x)&=\sum_{i=0}^{d-1}\ee^{v_{ip}b_i}
\Tr_i\ee^{-xA_i}I_{ip}(D_i)\\
&=\sum_i\left(K(x)\ee^{y_{ip}b_i}F_i(x',y_{ip})
-\ee^{v_{ip}b_i}F_i(x,y_{ip})\right),\\
S_p(\ell)&=\sum_i c_{ip}F_i(\ell,y_{ip}),\\
S_p(x)+K(x)S_p(x')&=\sum_i c_{ip}
\big(F_i(x,y_{ip})+K(x)F_i(x',y_{ip})\big).
\end{aligned}
\end{equation}
We compare the two positive sums at different values of $x$. Set
\[
\delta =\ell/5,\qquad x=\ell-\delta ,\qquad x'=5\ell/4,\qquad x'-x=9\delta /4.
\]
With $j=i+2$, apply \eqref{e:FD} at $x$ and at $\ell$. The factors involving $b_i,b_j$ cancel. Since $x'\ge\ell$ and $A_j,A_i\ge0$,
\[
\frac{F_i(x,y_{i2})}{F_i(\ell,y_{i2})}
=K(x)\frac{F_j(x',v_{j2})}{F_j(\ell,v_{j2})}\le K(x),\qquad
\frac{F_i(x',y_{i2})}{F_i(\ell,y_{i2})}\le1 .
\]
Also $c_{ip}=\int_{v_{ip}}^{y_{ip}}b_i\ee^{s b_i}\dd s$, and $F_i(\ell,y)$ decreases weakly in $y$ since $D_i\ge0$. Thus \eqref{e:sumdiff} gives
\[
\begin{aligned}
c_{i2}&\le\frac{9/4-4/9}{10/7-7/10}\ee^{9/400}c_{i1}
\le 3c_{i1},\\
S_2(x)&\le S_2(x)+K(x)S_2(x')\le 2K(x)S_2(\ell)
\le 6\ee^{9a\delta /4}S_1(\ell).
\end{aligned}
\]
In the other direction $v_{i1}-v_{i2}=\ell r_{i-1}^{-1}(1-r_{i-2}^{-1})\ge\ell(2/3)(3/10)=\delta $. Thus for $z>0$,
\[
\frac{I_{i2}(z)}{I_{i1}(z)}
=\ee^{(v_{i1}-v_{i2})z}
\frac{1-\ee^{-(y_{i2}-v_{i2})z}}{1-\ee^{-(y_{i1}-v_{i1})z}}
\ge\ee^{\delta z}.
\]
Where $I_{i1}(D_i)>0$, \eqref{e:finiteid} forces $A_i+D_i=G_i/\ell>n+1$. Since $(v_{i1}-v_{i2})b_i\le1/100$,
\[
\begin{aligned}
S_2(x)&\ge\ee^{-1/100}\sum_i\ee^{v_{i1}b_i}
\Tr_i\big(\ee^{-\ell A_i+\delta (A_i+D_i)}I_{i1}(D_i)\big)\\
&\ge\ee^{\delta (n+1)-1/100}S_1(\ell).
\end{aligned}
\]
A Ricci-flat curve is flat, so $n\ge2$. Hence
\[
\delta (n+1-9a/4)-1/100
>\frac65\left(\frac{7n}{16}+1-\frac9{400}\right)-\frac1{100}
>2>\log 6 .
\]
The two bounds force $S_1(\ell)=0$. The first and third lines of \eqref{e:sumdiff} are sums of nonnegative terms, with $F_i(\ell,y_{i1})>0$ by the vacuum. We conclude that
\begin{equation}\label{e:timeordinary}
D_i=0,\quad b_i=0,\quad H_{\rm abs}=\ell(A-k/4)
\quad(0\le i<d).
\end{equation}

\subsection{All allowed cuts and spatial twists}
In either direction suppose $Y=0$ on an ordinary NS family $Q=Q_0L^m$. In the axial case this is \eqref{e:timeordinary} and simultaneous refinement. More explicitly, the common moments with every positive integral time length determine $\Tr(A^s\id_{H=E})$ at each energy, by removing the lowest exponential successively in the trace. Moments of degrees $0,1,2$ suffice to transfer $\Tr(\id_{H=E}(H-A+a)^2)=0$. The removal is justified by \eqref{e:allmom} at one shorter length.

On an arbitrary circle in the same direction with data $P,g,\sigma$, take $r=0$ and ordinary temporal trace. The exchange of cycles gives
\begin{equation}\label{e:transfertime}
\Tr_{P,g,\sigma}\ee^{-x(A-a)-(\ell Q/P)Y}
=\Tr_{Q,1,-} U(g)\Pi^{(1+\sigma)/2}\ee^{-(\ell^2/x)(A-a)}.
\end{equation}
The new time transport is $g^{-1}$, giving $U(g)$ in the trace. The right side is analytic for $\Re x>0$ and independent of $m$ by the marked moments under simultaneous refinement. On the left, the Taylor coefficients towards smaller $x$, after removing $\ee^{ax}$, are nonnegative moments at the physical point. The right side bounds their series on a small disk by Cauchy's estimates. Monotone convergence as in the proof of \eqref{e:exchange} gives equality on that disk and then for all $x>0$.

As $m\to\infty$ any $Y<0$ would make the left side unbounded. With $Y\ge0$, the presence of any $Y>0$ would make it strictly decreasing. Hence $Y=0$ on every such space. This includes a possible zero space. Repeating \eqref{e:transfertime} for arbitrary $P,Q$ now proves independence of $P$ on the left and of $Q$ on the right. In particular the ordinary axial heat trace is independent of its width.

\step{The diagonal direction}
For $z=r=Q/P>0$ the basis $(w,-v)$, after a quarter turn if needed, has parameters
\begin{equation}\label{e:oblique}
\begin{array}{c|cc|c}
o\to o'&P'&Q'&r'\\ \hline
1\to0&2Pz&P&-1/(2z)\\
0\to1&Pz&P/2&-1/(2z)
\end{array}
\end{equation}
Indeed the first row has $w=2Pz(0,1)$, $-v=(-P,-P)$. The second has $w=Pz(1,1)$, $-v=(-P,0)$ and is used only if $P/2\in\mathbb D$. On both sides take ordinary NS data. Then \eqref{e:cyclejet} is analytic by the convergence following \eqref{e:exchange}. At $x_+=x_-=\ell$, the first row gives
\begin{equation}\label{e:diagonaltrace}
\left|\Tr_{1,P}R_P(z)\ee^{-\ell(A-a)-\ell zY}\right|
\le\Tr_{0,2Pz}\ee^{-\ell(A-a)}=C_{\rm ax}.
\end{equation}

Here $\Tr_{o,P}$ refers to ordinary NS data in direction $o$. To apply \eqref{e:diagonaltrace}, first fix a nonzero ordinary diagonal space. At zero angle let $y_m=\ell L^m$ for $m\ge0$. The derivative argument of \eqref{e:avgA} with $Y$ in place of $D_i$ gives mean $A$ at most $2a$ for the weights $\exp(-\ell A-y_mY)$. Thus at least half the mass lies on $A\le4a$. There $Y=H-A+a$ has a minimum $\lambda$, since $H$ is bounded below and $Y\le C$ there implies $H\le C+3a$. Hence
\[
\Tr\ee^{-\ell A-y_mY}
\le 2\Tr_{A\le4a}\ee^{-\ell A-y_mY}
\le 2\ee^{-(y_m-\ell)\lambda}\Tr\ee^{-\ell A-\ell Y}.
\]
Comparing each term as $m\to\infty$ gives $Y\ge\lambda$ everywhere.

For any unitary acting on the countable direct sum of its finite invariant blocks, there are positive integers $z_j\to\infty$ for which its $z_j$-th powers tend to the identity on each block. Indeed choose a subsequence of powers converging on the first $b$ blocks by compactness. Two exponents on it can differ by at least $b$ while the two powers differ by at most $1/b$. Use this difference of exponents for each $b$, passing to an increasing subsequence.

Use these integers for $R_P(1)$. At $z=z_j$, multiply \eqref{e:diagonaltrace} by $\ee^{\ell z_j\lambda}$. The absolute summand on the left is dominated by $\exp(-\ell(A-a)-\ell(Y-\lambda))$, summable by \eqref{e:therm}. If $\lambda<0$, dominated convergence gives
\[
0<\Tr_{Y=\lambda}\ee^{-\ell(A-a)}
\le\lim_j C_{\rm ax}\ee^{\ell z_j\lambda}=0 .
\]
Thus $Y\ge0$. At zero angle, \eqref{e:exchange} at $x=\ell,\ Q=LP$ and simultaneous refinement give
\[
\Tr\ee^{-\ell A-\ell L Y}=\Tr\ee^{-\ell A-(\ell/L)Y}.
\]
Each summand on the left is at most the corresponding one on the right. Hence $Y=0$. Now apply \eqref{e:transfertime} in the diagonal direction. This proves $Y=0$ on every allowed circle, including all spatial twists. In particular \eqref{e:cyclejet} holds analytically on $\Re x_\pm>0$ for all the stated changes of basis by absolute domination by the ordinary temporal trace on each space.

\subsection{One turn and the rational angles}
With $Y=0$ fix the remaining arguments of \eqref{e:stressZ} and take $r=p/q$ in lowest terms, $q>0$. For a width $P$ supporting this angle, $P,Pr\in\mathbb D$, whence $P/q\in\mathbb D$ by Bézout's identity. Keep $Q$ fixed and choose $-pj-ql=1$. Then
\[
v'=-pv+qw=qQn_o,\qquad
w'=lv+jw=-(P/q)t_o+jQn_o .
\]
The primed data have width $qQ$, angle $j/q$, and the same primed variables and transports for all such $P$. The only varying parameter on that side multiplies $Y=0$. Thus the trace is independent of the supporting width. For ordinary NS data take $x_+=x_-=x>0$ real and set
\[
\begin{aligned}
Z_o(r;x)&=\Tr_{o,P}R_P(r)\ee^{-x(A-a)},\qquad C_o(x)=Z_o(0;x),\\
\delta_o(r;x)&=C_o(x)-\Re Z_o(r;x)
=\tfrac12\|(1-R_P(r))\ee^{-x(A-a)/2}\|_2^2 .
\end{aligned}
\]

For $z\in\Q_{>0}$, take $P$ twice its denominator in \eqref{e:oblique}. This gives
\[
Z_o(z;x)=Z_{1-o}(-1/(2z);\ell^2/x).
\]
In either direction and on either half of the rational axis the supremum of $\Re Z_o(r;x)$ is $C_o(x)$. The upper bound is unitarity, and the lower bound follows from the subsequence of powers of $R_P(1)$ or $R_P(-1)$ at a single fixed width. Taking suprema and then subtracting gives
\begin{equation}\label{e:angdef}
C_o(x)=C_{1-o}(\ell^2/x),\qquad
\delta_o(z;x)=\delta_{1-o}(-1/(2z);\ell^2/x).
\end{equation}

If the second expression in \eqref{e:angdef} is positive at $x=\ell$, use the weights $(1-\Re\omega)\ee^{-\ell(A-a)}$ on each side, where $\omega$ runs over the respective eigenvalues of $R_P$. Divide by their equal total masses. Differentiation of the second identity gives
\[
\mathbb E_\delta A+\mathbb E_{\delta'} A=2a .
\]
The derivative converges absolutely by the heat trace at half the length. On the initial axial NS circle, $R_P(1)\Omega=\Omega$ by \eqref{e:therm} and \eqref{e:NSground}. By \eqref{e:timeordinary} we have $G=\ell A$. Hence $R_P(1)=1$ on $A\le 2a<n+1$ by \eqref{e:finiteid}. A positive $\delta_0(1;\ell)$ would force $\mathbb E_\delta A>2a$. Thus $\delta_0(1;\ell)=0$. Faithfulness of the heat weight and width independence give $R_P(1)=1$ on all ordinary axial NS circles.

For each $q\in\Z_{>0}$ use the first row of \eqref{e:oblique} at diagonal width $2q$, $z=1/(2q)$, $Q=1$. At this single width we have
\[
\begin{aligned}
\delta_1(1/(2q);\ell)&=\delta_0(-q;\ell)=0,\\
R_{2q}(p/q)&=R_{2q}(1/(2q))^{2p}=1\qquad(p\in\Z).
\end{aligned}
\]
Transfer the conclusion to all supporting widths, then back to the axis by \eqref{e:angdef}. This order of operations uses no division by two in $\mathbb D$.

For arbitrary $(g,\sigma)$ and ordinary temporal trace, again put $P=2q$ if $z=p/q>0$. The two rows of \eqref{e:oblique} now use $Pz=2p,\ P/2=q$. The new spatial transport is trivial with NS sign. Thus the change of cycles gives
\[
\Tr_{o,P,g,\sigma} R_P(z)\ee^{-\ell(A-a)}
=\Tr_{1-o,P',1,-}U(g)\Pi^{(1+\sigma)/2}\ee^{-\ell(A-a)} .
\]
The right side is independent of $P'$ by \eqref{e:transfertime}, hence of $z$. Recover the zero-angle value by the subsequence of powers of $R_P(1)$ at one fixed width. Equality of real parts in the positive temporal trace on the left forces $R_P(z)=1$ at each supporting width. Negative angles follow by adjunction. Combining the conclusions,
\begin{equation}\label{e:spaceall}
H_{\rm abs}=\ell(A-k/4),\qquad
S_P(r)=\ee^{-\ii\ell rJ_{\rm geo}},\qquad
\ee^{-\ii\ell J_{\rm geo}}=U(g)\Pi^{(1-\sigma)/2}.
\end{equation}
Since $|J_{\rm geo}|\le A$, the angles have a unique strongly continuous extension to $\R$. Indeed on the dense admissible subgroup, for $s>0$,
\[
\|(S_P(r)-S_P(r'))\ee^{-sA}\|_2^2
\le \ell^2|r-r'|^2\Tr A^2\ee^{-2sA}<\infty .
\]

\subsection{Vector charge on every energy block}
Return to the axial circles. Put $Q_\tau=J_0^\tau,\ Q_{\rm v}=Q_++Q_-$. In a joint eigenstate of weight $h_\tau$ and charge $q_\tau$, choose a mode $r$ nearest to $-q_\tau/k$ in the appropriate integer or half-integer lattice. The positive anticommutator in \eqref{e:fullN} gives
\begin{equation}\label{e:qbound}
\begin{aligned}
0&\le 2h_\tau+2r q_\tau+k(r^2-1/4)
=2h_\tau-q_\tau^2/k+k\big((r+q_\tau/k)^2-1/4\big)\\
&\le 2h_\tau-q_\tau^2/k,\qquad Q_{\rm v}^2\le4k A .
\end{aligned}
\end{equation}

\begin{proposition}[Vector charge and parity]\label{p:qparity}
On every axial space of Theorem~\ref{t:heat},
\begin{equation}\label{e:qparity}
\Spec Q_{\rm v}\subset\Z,\qquad
\ee^{\ii\pi Q_{\rm v}}=\Pi .
\end{equation}
\end{proposition}
\begin{proof}
Fix a slab of aspect ratio $s>0$ with both lengths admissible. Refine both lengths by $L^j$, and write $C_j$ for its empty operator \eqref{e:Xslab}. Use the simultaneous phase $\psi^\pm\mapsto\ee^{\pm\ii\phi}\psi^\pm$ on the output. The bulk and cut interactions preserve this action. Indeed the right inverse in Lemma~\ref{l:lineinverse}
is constructed on neutral data. Projection onto charge
zero acts as the identity on its line output. The
iteration in Proposition~\ref{p:line} therefore gives
neutral unmarked cut activities at every scale. In \eqref{e:boundary} the cross form pairs different net charges to zero by invariance. Its positive square root preserves this splitting, as do the complex-linear target transports.

Choose the output action adjoint to substitution in its coefficient. The odd letters at fixed $j$ are finite in number, so their net charge $K_j$ is bounded for that $j$. By change of variables in the slab,
\[
\begin{gathered}
V_j(\phi)=\ee^{\ii\phi K_j},\qquad
\Spec K_j\subset\Z,\qquad V_j(\pi)=\Pi_j,\qquad
[K_j,C_j]=0,\\
T_j=C_j^*C_j,\qquad D_j=C_j^*K_j C_j=K_j T_j .
\end{gathered}
\]
To express the derivative internally, rotate the bulk variables on the late side of one interior row, keeping the end coefficients fixed. Let $X_{j,b}(\phi)$ denote the resulting slab at row $b$. The paired Berezin Jacobians cancel. Substitution at the output gives, for every $b$ later than the full odd support of the input coefficient and
earlier than that of the output coefficient, with any probability weights on those rows,
\[
X_{j,b}(\phi)=V_j(\phi)C_j,\qquad
D_j=C_j^*\sum_b\pi_b\,X_{j,b}'(0)/\ii .
\]

On the time edge from early to late, $d_{\rm e}\chi=-1$ for the late-side indicator. Its flux is $-J_1^0$ in \eqref{e:edge0}. Thus the response in \eqref{e:bare} is $+J_1^0$, summed across the row. Replacing $J_1^0$ by $R_1^{\rm v}$ preserves the full spatial sum. Take a fixed starting spline of mass one in time inside each positive slab, with its entire refinement supported a positive distance from the ends. This can be done after a common initial refinement.

For $\epsilon=\pm1$ take $\Tr_\epsilon$ on the parity-$\epsilon$ subspace. For every fixed $m,b\ge0,\ m+b\ge2$, we claim
\begin{equation}\label{e:qmom}
\lim_j\Tr_\epsilon T_j^mD_j^b
=\Tr_\epsilon Q_{\rm v}^{\,b}\ee^{-2s(m+b)H_{\rm abs}} .
\end{equation}
Expand the parity projection as $(1+\epsilon\Pi_j)/2$ and use \eqref{e:Wslab}. Each differentiated row has its own positive slab and an empty reflected slab. There are no coincident derivatives. A local coefficient which sees both the row and an end has a path of length at least the cutoff $r_j$ of \eqref{e:cutword}. Thus replacing the internal response by its lifted bulk expression costs $C^{j+1}\exp(-c r_j/Q_{\rm loc})$ for the entire word. The number of rows, edge positions, fixed-order derivatives and subsequent transfer steps is covered by $C^{j+1}$ at this fixed $m,b$.

We detail the passage of $b$ row sums to the limit. The complete spatial sum and the temporal spline give independent vertex averages for all $b$ entries, with the factor $L$ per refinement for weight one. Subtract from each entry its \eqref{e:vertexp} projection. For a specified difference put $b_l=\|S^l(R_1^{\rm v}-R_{1,\rm pr}^{\rm v})\|\le C_u\theta^l$, with $S$ acting on the two spin combinations. Before the first intersection or failure of the short lift, fix the tuple
of level-$i$ parent positions. The independent descendant sums other than
the specified difference are bounded by $C_u^b$. With $N_0$ sites in the
initial period, the temporal weights have mass one and the spatial weights
have mass $N_0L^i$ per entry. Absorb the remaining factor $(N_0L^i)^b$
into $C^{i+1}$ for fixed $b$. A first discrepancy at level $i$ costs $\exp(-cL^{i-1})$ and retains $b_{j-i}$. The remaining $i$ steps cost at most $C^{i+1}$ by the marked tree estimate. For a change of cut, \eqref{e:markedcut} and \eqref{e:cutword} apply to these bounded independent sums. If there is a previous discrepancy at $p\ge i$, use $\sum_{p\ge i} C^{p-i+1}\exp(-c L^{p-1})\le C'\exp(-c'L^i)$ first. Thus the total error for the two replacements is bounded by a constant times
\[
\begin{aligned}
b_j+\sum_{i=1}^j C^{i+1}\ee^{-cL^{i-1}}b_{j-i}
+C^{j+1}\ee^{-cr_j/Q_{\rm loc}}
+\sum_{i=0}^{j-1} C^{i+1}\vartheta^{j-i-1}\ee^{-cL^{i/2}}
\longrightarrow0,
\qquad 0<\vartheta<1 .
\end{aligned}
\]

Both sums tend to zero by dominated convergence. By \eqref{e:jvertices}, in physical units of circumference $P$,
\begin{equation}\label{e:qproject}
R_{1,\rm pr}^{\rm v}=\frac{\ii}{\ell}(j_z-\bar j_{\bar z})
=\frac{j_{w_+}+\bar j_{w_-}}{P} .
\end{equation}
The spatial translates of the vertex spline sum to one. Hence integration of \eqref{e:qproject} along the full spatial period retains exactly $Q_++Q_-$ by \eqref{e:modetrace}. These commute with $H$, so the temporal spline contributes only its mass. The combined time length is $2s(m+b)$ in units of the circumference. This proves \eqref{e:qmom} by \eqref{e:markedalign}. Its right side converges absolutely by \eqref{e:qbound} and \eqref{e:spaceall}.

For each parity use the common spectral bases of $T_j,D_j$, with joint values $t,d$. From \eqref{e:qmom} with $(m,b)=(2,0),(0,2)$,
\[
\sup_j\big(\Tr T_j^2+\Tr D_j^2\big)<\infty .
\]
Thus all points with $t>0$ lie in a fixed compact rectangle. Enlarge it to contain all $(\ee^{-2sE},q\ee^{-2sE})$ for the joint spectrum of $H_{\rm abs},Q_{\rm v}$, using \eqref{e:qbound}. On that rectangle set
\[
\mu_{\epsilon,j}=\sum_{\Pi_j=\epsilon,\,t>0}t^2\delta_{(t,d)},\qquad
\mu_\epsilon=\sum_{\Pi=\epsilon}\ee^{-4sE}
\delta_{(\ee^{-2sE},\,q\ee^{-2sE})}.
\]
The moments of $t^a d^b$ converge by \eqref{e:qmom} with $m=a+2$, including the total masses. Uniform polynomial approximation gives convergence on continuous functions. Use
\[
f_\epsilon(t,d)=
\begin{cases}
t(1-\epsilon\cos(\pi d/t)),&t>0,\\
0,&t=0.
\end{cases}
\]
This function is continuous since $0\le f_\epsilon\le2t$. For $t>0$ at finite $j$, $d/t$ is a $K_j$-eigenvalue of the indicated parity. Thus
\[
0=\lim_j\int f_\epsilon\,\dd\mu_{\epsilon,j}
=\sum_{\Pi=\epsilon}\ee^{-6sE}(1-\epsilon\cos(\pi q)).
\]
Each heat weight is strictly positive. Thus $\cos(\pi q)=\epsilon$ on every block, proving \eqref{e:qparity}.
\end{proof}

\subsection{The two current sources}
On the square with trivial target transports and spins $\sigma,\rho$ put
\begin{equation}\label{e:twocharge}
\begin{aligned}
Z_{\sigma,\rho}(\boldsymbol X;\boldsymbol v)
&=\Tr_\sigma\Pi^{(1+\rho)/2}
\exp\!\sum_{\tau=\pm1}
\big[-X_\tau(A_\tau-k/8)+\ii\ell v_\tau Q_\tau\big],\\
X'_\tau&=\ell^2/X_\tau,\qquad
\lambda_\tau=\eta_\tau/X_\tau=-\ii\tau\ell/X_\tau .
\end{aligned}
\end{equation}
For $\Re X_\tau\ge s>0,\ |v_\tau|\le R$, \eqref{e:qbound} gives
\[
\ell R |q_\tau|\le\ell R\sqrt{2k h_\tau}
\le (s/2)h_\tau+k\ell^2R^2/s .
\]
Thus the traces converge normally on compact subsets of both right half-planes and all complex sources by \eqref{e:spaceall}. We prove
\begin{equation}\label{e:JacobiS}
Z_{\rho,\sigma}(\boldsymbol X';\boldsymbol\lambda\boldsymbol v)
=\exp\!\left(\frac k2\sum_\tau X'_\tau v_\tau^2\right)
Z_{\sigma,\rho}(\boldsymbol X;\boldsymbol v).
\end{equation}

Write $W=\Pi^{(1+\rho)/2}\exp(-\sum_\tau X_\tau B_\tau)$. Work first at zero source in strict time order near the physical square. Let $O$ be a product of the remaining currents in both chiralities and any fixed number of their zero modes. For the latest current in chirality $\tau$ abbreviate $X=X_\tau,\ J_n=J_n^\tau$. Cyclicity gives
\begin{equation}\label{e:currentloop}
\begin{aligned}
WJ_n&=\ee^{nX}J_nW,\qquad
\Tr(W OJ_n)=\Tr(J_n W O)=\ee^{-nX}\Tr(WJ_n O),\\
(1-\ee^{-nX})\Tr(WJ_n O)&=\Tr(W[J_n,O]).
\end{aligned}
\end{equation}
For $n=0$ retain $Q_\tau$ in the trace. For $n\ne0$ a commutator deletes one current of this chirality at $\zeta_i$ and multiplies by $kn\ee^{n\zeta_i}$. All other commutators vanish. At separation $0<\Re z<\Re X$ the pair contributes
\begin{equation}\label{e:currentpair}
C_X(z)=\sum_{n\ne0}\frac{kn\,\ee^{-nz}}{1-\ee^{-nX}}
=k\sum_{n>0}n\frac{\ee^{-nz}+\ee^{-nX+nz}}{1-\ee^{-nX}}
=-k K'_X(z).
\end{equation}
Use finite mode sums in \eqref{e:currentloop} first. For a fixed word, \eqref{e:modetrace} and the charge bound allow us to keep half of each positive gap and to vary $X_\tau$ in the empty gap. The two geometric series in \eqref{e:currentpair} converge normally on closed substrips separated from the edges.

In one chirality suppress $\tau$. By \eqref{e:xkernel} the function $C_X=-k K'_X$ is elliptic, with double-pole part $k/\zeta^2$, no other poles modulo periods and
\[
\int_\eta C_X\,\dd\zeta=0,\qquad \int_X C_X\,\dd\zeta=-k .
\]

The periods of $\lambda^2 C_{X'}(\lambda\zeta)$ are again $\eta,X$, since $\lambda X=\eta,\ \lambda\eta=-X'$. Its difference from $C_X$ has no pole and is constant. Integrating over $X$ gives
\begin{equation}\label{e:sourceconst}
\lambda^2 C_{X'}(\lambda\zeta)=C_X(\zeta)+k/X .
\end{equation}

Let $F(I)$ denote the trace with a finite set $I$ of labeled currents, and $M(I)$ the trace with each replaced by its zero mode. Put $C_{ij}=C_{X_\tau}(\zeta_i-\zeta_j)$ for equal chirality and zero otherwise. Classify terms according as the latest current contributes its zero mode or is paired with $j$. In the latter case delete both endpoints. Iteration counts each collection of disjoint unordered pairs once, leaving a joint moment for all unpaired labels,
\[
F(I)=\sum_{\mathcal P}
\left(\prod_{ij\in\mathcal P} C_{ij}\right)
M(I\setminus\cup\mathcal P)
=:(\mathcal W_C M)(I),
\]
where the empty collection is allowed. This proves meromorphic continuation in the positions for pure current words. To insert stresses, use \eqref{e:stresskernel} successively. Now apply the induction of Lemma~\ref{l:cycle} on the square with these exterior currents. Since $[\mathsf T_\lambda j]=(\partial+\lambda)j$, each current contributes $1+\zeta_i\partial_i$ to $\mathcal E$ and one factor $\lambda_\tau$ to the change of coordinates. At each order we need only the fixed current labels and finitely many stress lines. Equality of the Taylor coefficients gives equality near the physical square for each finite label set.

Coloring each pair by its choice of two kernels gives $\mathcal W_C\mathcal W_D=\mathcal W_{C+D}$. Thus by \eqref{e:sourceconst} the change of coordinates for all subsets of $I$ yields
\[
\mathcal W_C M=\mathcal W_{C+D}\widetilde M',\qquad
D_{ij}=\id_{\{\tau_i=\tau_j\}} k/X_{\tau_i},\qquad
\widetilde M'(I)=\prod_{i\in I}\lambda_{\tau_i}\,M'(I),\qquad
M=\mathcal W_D\widetilde M' .
\]
The last equality uses $\mathcal W_{-C}$. In an exponential generating series, the $p$ pairs of $m$ labels have multiplicity $m!/(2^pp!(m-2p)!)$. Hence their factor in each chirality is
\[
\sum_{p\ge0}\frac1{p!}
\left(\frac{k(\ii\ell v_\tau)^2}{2X_\tau}\right)^p
=\ee^{-k X'_\tau v_\tau^2/2}.
\]
Moving this factor to the other side gives \eqref{e:JacobiS} first as a formal identity at the square and then by normal convergence throughout the stated domain. This proof involves no division by a signed trace.

\subsection{A vacuum shift and the exact central charge}
\begin{theorem}\label{t:central}
On the nonflat factor, for every sufficiently small fixed $u>0$,
\begin{equation}\label{e:central}
k=n,\qquad c_L=c_R=3n,\qquad
H_{\rm abs}=2\pi(A-n/4).
\end{equation}
For $\alpha\in\tfrac12\Z$, write $\sigma_\alpha=-(-1)^{2\alpha}$. On the axial circles with trivial target twist the following map from NS joint eigenvalues to spin $\sigma_\alpha$ preserves multiplicity and parity,
\begin{equation}\label{e:specflow}
h_\tau'=h_\tau-\tau\alpha q_\tau+k\alpha^2/2,\qquad
q_\tau'=q_\tau-\tau k\alpha .
\end{equation}
\end{theorem}
\begin{proof}
By \eqref{e:qparity}, simultaneous translation of the two sources by $\alpha$ gives
\[
\ee^{\ii\ell\alpha Q_{\rm v}}=\Pi^{2\alpha},\qquad
Z_{-,-}(\boldsymbol X;\boldsymbol v+\alpha)
=Z_{-,\sigma_\alpha}(\boldsymbol X;\boldsymbol v).
\]

Apply \eqref{e:JacobiS} on both sides. We obtain
\begin{equation}\label{e:shiftv}
\begin{aligned}
&Z_{\sigma_\alpha,-}(\boldsymbol X';\boldsymbol\lambda\boldsymbol v)\\
&\qquad=\exp\!\left(-k\sum_\tau X'_\tau
(\alpha v_\tau+\alpha^2/2)\right)
Z_{-,-}(\boldsymbol X';\boldsymbol\lambda(\boldsymbol v+\alpha)).
\end{aligned}
\end{equation}
Put $s_\tau=\lambda_\tau v_\tau$. Since $\ii\ell\lambda_\tau=\tau X_\tau'$, the exponent on the right for one joint eigenvalue, in one chirality, is
\[
\begin{aligned}
&-X_\tau'(h_\tau-k/8)+\ii\ell(s_\tau+\lambda_\tau\alpha)q_\tau
-kX_\tau'(\alpha s_\tau/\lambda_\tau+\alpha^2/2)\\
&\qquad=-X_\tau'(h_\tau-\tau\alpha q_\tau+k\alpha^2/2-k/8)
+\ii\ell s_\tau(q_\tau-\tau k\alpha).
\end{aligned}
\]

Keep $\Re X_\pm'>0$ fixed. Varying $\Im X_\pm'$ and real $s_\pm$ identifies the Fourier transforms of two finite measures on $\R^4$. Finiteness follows from \eqref{e:qbound}, also after the indicated shift. Fourier uniqueness gives equality of the atoms with the same positive heat weights. Removing these weights proves \eqref{e:specflow}, since the affine map has inverse obtained with $-\alpha$. The sum $q_++q_-$ is unchanged, so \eqref{e:qparity} also gives the parity assertion.

Use the calibrated axial width and $\alpha=-1$. Its NS vacuum in \eqref{e:NSground} produces an actual NS atom
\[
(h_+',h_-',q_+',q_-')=(k/2,k/2,k,-k),\qquad G=\ell k .
\]
By \eqref{e:twoaxes} we may take $|k-n|<1/2$, so $G<B_{\rm ph}$. The vector charge of this atom is zero. It is the separate chiral identity in \eqref{e:finiteid} that gives $\ee^{2\pi\ii k}=\ee^{2\pi\ii q_+'}=1$. Since $n\in\Z$, we obtain $k=n$ and hence \eqref{e:central} by \eqref{e:vir} and \eqref{e:spaceall}. In particular $\alpha=1/2$ takes the NS vacuum to the Ramond atom $(n/8,n/8,-n/2,n/2)$ of multiplicity one. This uses only the action on joint spectra.
\end{proof}

\section{A pair of exchanged sheets}\label{s:tips}

We need a matrix joining two circles to one, before averaging by a finite group. We first describe the local changes in the construction of \eqref{e:physicalroot}. Work over two square lattices joined along an arc. The matrices across the arc on the ordinary and odd columns are respectively
\[
\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad
\begin{pmatrix}0&1\\-1&0\end{pmatrix}.
\]
Identify target frames on the lifted disc. Fix an integral square radius $h_0>10m$, where $m$ is the spline order. Omit the sample rows inside each hole. Keep the whole disc in the continuous integrals. At every refinement the mask of a retained center remains outside the hole, since $Lh_0-m(L-1)>h_0$. We write $N_\Lambda$ for a common lower bound on the distances between tips and the lengths of nonlocal identifications. Each ball of radius $c N_\Lambda$ lies in an ordinary chart or a single cone of angle $4\pi$. Take $N_\Lambda\ge P_{\min}$.

\subsection{Local data used at a tip}
In $z=w^2$ take the finite Dirichlet form for the scalar. For the odd field write $u_+=(2w)^{-1/2}v_+$, $u_-=(2\bar w)^{-1/2}v_-$. The two norms at zero are
\[
\|u\|^2=\int 2|w||v|^2\,\dd^2w,\qquad
\|D_z u\|^2=\int (2|w|)^{-1}|D_w v|^2\,\dd^2w .
\]
The second integral uses the distributional derivative on the whole disc. Write $D$ for the corresponding continuous operator, $W$ for the retained averages, $B_b=b^e Q_b$, $e=0,\frac12$, $S_b=\kappa(\id-B_bB_b^*)$, and $W_b$ for the fine average in coarse units with factor $b^{-e}$. Then
\[
B_bW_b=W,\qquad S_a+B_a S_b B_a^*=S_{ab},\qquad
S_b\ge\kappa(1-b^{2e-2})\id .
\]
The first equality follows from spline refinement and the second
from mask composition. The absolute row sums are $b^e$, since
each retained row has its full stencil. At a fine site the contributing
centers form a subset of those in the planar mask on the local lift,
so the absolute column sums are at most $b^{e-2}$, with equality
away from the holes. Hence $\|B_b\|^2\le b^{2e-2}$ by Schur's bound.

\begin{lemma}\label{l:conedata}
With this domain and these masks the sampling bounds on the plane, the single cone and the separated closed graphs are
\begin{equation}\label{e:tipinputs}
\begin{aligned}
D_{\rm f}^*&=-D_{\rm f},\qquad
\|v\|_2\le C(\|Wv\|_2+\|D_{\rm f}v\|_2)&&\text{odd},\\
&\hspace{17mm}\|v\|_2\le C(\|Wv\|_2+\|\nabla v\|_2)&&\text{ordinary}.
\end{aligned}
\end{equation}
Set $\mathscr R=(D+\kappa^{-1}W^*W)^{-1}$, $\mathscr E=\mathscr R\kappa^{-1}W^*$, $K=\kappa^{-1}(\id-W\mathscr E)$. With $H_b,\Gamma_b$ defined by \eqref{e:freeblock} and $T_b=W_b-B_b^*W$, the following identities hold
\begin{equation}\label{e:tipelim}
\begin{aligned}
S_b^{-1}(\id-B_b H_b)&=K,\quad
H_b=W_b\mathscr E+\kappa B_b^*K,\\
\Gamma_b&=\kappa(\id-B_b^*B_b)+T_b\mathscr R T_b^* .
\end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
For the odd field put
\[
\rho=2|w|,\qquad Uv=\big((2w)^{-1/2}v_+,(2\bar w)^{-1/2}v_-\big).
\]
Then
\[
D_z=\begin{pmatrix}0&2\partial_z\\2\partial_{\bar z}&0\end{pmatrix},
\quad D_z Uv=U(\rho^{-1}D_wv),\qquad
\ip{Uv}{D_z Ua}=\int v^*D_w a\,\dd^2 w .
\]
On concentric discs $B\Subset B'$ we have
\begin{equation}\label{e:tipreg}
\|v\|_{H^1(B)}\le C(\|D_wv\|_{L^2(B')}+\|v\|_{L^1(B')})
\le C'(\|\rho^{-1/2}D_wv\|_2+\|\rho^{1/2}v\|_2).
\end{equation}

Indeed convolve a cutoff of $D_wv$ with a fundamental solution. Its kernel is locally integrable and its first derivatives act by bounded Fourier multipliers. The difference from $v$ on an intermediate disc has holomorphic and antiholomorphic components. Apply their interior $L^1$ estimates and use $\int_{B'}\rho^{-1}<\infty$. This also gives local compactness in the weighted $L^2$ norm. Graph convergence implies local $L^1$ convergence of $v$ and local $L^2$ convergence of $D_wv$, so the operator is closed.

The pairing can now be integrated by parts on the whole disc, and at infinity a cutoff on the annulus $R<|z|<2R$ costs $C/R$. Thus $D\subset -D^*$. If $D^*Uv=Ug$, test with $Ua$ for every $a\in C_c^\infty(B')^2$, including $a(0)\ne0$. Then
\[
\int v^*D_w a=\int\rho g^*a,\qquad
D_wv=-\rho g,\qquad
\|\rho^{-1/2}D_wv\|_2^2=\|\rho^{1/2}g\|_2^2 .
\]
This proves the reverse inclusion and invariance of the domain under chirality. For the scalar the form in $w$ is $\int|\nabla v|^2$ with mass norm $\int\rho^2|v|^2$. Poincaré's inequality with an outer annulus controls the local unweighted $L^2$ norm, giving closedness and the same local compactness.

Put $G=\nabla$ or $D_{\rm f}$. On every ordinary sampling box subtract the mean on a larger fixed box and use that its spline has mass one. By Poincaré,
\[
\int_{\square_i}|v|^2\le C\left(|W_i v|^2+
\int_{\square_i^+}|\nabla v|^2\right).
\]
In the spin case multiply first by a cutoff $\chi$ off the core and use $\|\nabla(\chi v)\|=\|D_{\rm f}(\chi v)\|$ in the flat bundle. Bounded overlap gives
\[
\|v\|^2\le C(\|Wv\|^2+\|Gv\|^2+\|v\|_{B(o,r_0)}^2)
\]
with fixed $r_0$. If the first two terms could tend to zero on a sequence of unit vectors on the infinite cone, take a weak graph limit. The scalar limit is constant and the transformed spinor components are entire holomorphic and antiholomorphic. Their respective global weighted norms force them to vanish, by the mean value formula on expanding discs. Local compactness makes the last term tend to zero, a contradiction. On the plane the last term can simply be omitted.

On a closed graph take a bounded-overlap partition $\sum_a\eta_a^2=1$ in charts of diameter $O(b_0)$ with $|\nabla\eta_a|\le C/b_0$, constant near the respective tips. The product rule and the bounded diameter of each spline give
\begin{align*}
\sum_a\|G(\eta_a v)\|^2&\le 2\|Gv\|^2+C b_0^{-2}\|v\|^2,\\
\sum_{a,i}|W_i(\eta_a v)-\eta_a(i)W_i v|^2&\le C b_0^{-2}\|v\|^2 .
\end{align*}
Sum the local estimates and fix $b_0$ large enough to absorb $C b_0^{-2}\|v\|^2$. This proves \eqref{e:tipinputs}.

For $V=\kappa^{-1}W^*W$ the scalar form $D+V$ is coercive. In the odd case put $C_\pm=\pm D+V$. Then
\begin{equation}\label{e:oddconebound}
\kappa^{-1}\|Wv\|^2=\Re\ip v{C_\pm v},\qquad
\|v\|^2\le C(\|C_\pm v\|^2+\|v\|\|C_\pm v\|)\le C'\|C_\pm v\|^2+\tfrac12\|v\|^2 .
\end{equation}
Both ranges are closed, and $C_\pm^*=C_\mp$, so both are onto. In either case $\|\mathscr R\|+\|G\mathscr R\|\le C$.

The identities $D\mathscr E=W^*K$ and $\id=W\mathscr E+\kappa K$ imply
\begin{equation}\label{e:tippreserve}
W:\ker D\xrightarrow{\sim}\ker K,\qquad
(W|_{\ker D})^{-1}=\mathscr E|_{\ker K}.
\end{equation}
Indeed $D v=0$ gives $(D+V)v=Vv$, hence $\mathscr E Wv=v$. Conversely $Kx=0$ gives $D\mathscr E x=0$ and $W\mathscr E x=x$.

Denote the fine and coarse operators by $D_f,D_c$ in either case. Put $\mathcal D_b v(z)=b^e v(bz)$ for the change from fine to coarse units. Then
\[
\mathcal D_b^*D_c\mathcal D_b=D_f,\qquad
W_b=W_f\mathcal D_b^{-1},\quad B_bW_f=W_c\mathcal D_b,\qquad
\|\mathcal D_b v\|=b^{e-1}\|v\|.
\]
The first identity is in the form or Dirac pairing. The order $2-2e$ cancels the two field factors and the area scaling, with the full-disc domain preserved. For $v=\mathscr E_f x$ let $p(x)^2=\ip{x}{K_f x}$ in the scalar case and $p(x)=\|K_f x\|$ in the odd case. The identities just used give
\begin{equation}\label{e:rescaletip}
\begin{aligned}
\Re\ip x{K_f x}&=\Re\ip v{D_fv}+\kappa\|K_fx\|^2,\qquad
\|x-W_fv\|+\|G_fv\|\le C p(x),\\
\|x\|&\le C p(x)+C\|v\|\\
&\le C p(x)+C b^{1-e}(\|G_c\mathcal D_bv\|+\|B_b W_f v\|)\\
&\le C'(b p(x)+b^{1-e}\|B_b x\|).
\end{aligned}
\end{equation}
Here $\|G_c\mathcal D_bv\|=b^e\|G_fv\|$. Hence for $M_b=K_f+B_b^*S_b^{-1}B_b$ we have $\Re M_b\ge c b^{-2}\id$. This bound includes the fine variables outside all masks.

Use a source $h$ on the fine samples, writing $B=B_b,\ S=S_b,\ W=W_c$. With $v$ in coarse units solve
\[
p=\kappa^{-1}(x-W_bv),\qquad q=S^{-1}(y-Bx),\qquad
D_c v=W_b^*p,\qquad p=B^*q+h .
\]
Eliminating $v$ first gives $p=K_f x$, hence $x=H_b y+\Gamma_b h$. Instead eliminate $x$ using $S+\kappa BB^*=\kappa\id$. This gives
\begin{align*}
y&=Wv+\kappa q+\kappa B h,\\
(D_c+\kappa^{-1}W^*W)v
&=\kappa^{-1}W^*y+(W_b^*-W^*B)h,\\
v&=\mathscr E_c y+\mathscr R_c T_b^* h,\\
x&=T_bv+B^*y+\kappa(\id-B^*B)h .
\end{align*}
For $h=0$ we have $q=K_c y$. Compare the coefficients of $y,h$ to obtain \eqref{e:tipelim} with $K=K_c,\mathscr E=\mathscr E_c,\mathscr R=\mathscr R_c$. The left odd mean is $S^{-1}B\Gamma_b$, obtained by applying the same procedure to the adjoint and taking the adjoint back.
\end{proof}

\subsection{Squares on the punctured lattice}
We derive the changes needed in the interacting estimates from \eqref{e:tipinputs} and \eqref{e:tipelim}. In coarse units put $\rho_i=d(i,o)$ with $o$ the tip, and use $\nabla_\Lambda$ on retained nearest-neighbor edges. Distances on the retained graph and the cone are comparable on the vertices. Indeed a path entering the deleted square can be continued along its rim at bounded cost depending only on $h_0$. The graph has balls of cardinality $\le C(1+s)^2$ and annuli about the tip of cardinality $\le C(1+s)$ at integer radius $s$.
\begin{lemma}\label{l:conesquares}
On the single infinite cone the ordinary precision on the retained sites admits
\begin{equation}\label{e:Msquaretip}
K=\nabla_\Lambda^* M\nabla_\Lambda,\qquad
M\ge c\id,\qquad \kappa^{-1}\id-K\ge c\id .
\end{equation}
Both positive operators have exponentially summable rows. In a flat chart at distance $r$ they differ from their plane counterparts by $O(\ee^{-cr})$ in a smaller exponential row norm.
\end{lemma}
\begin{proof}
Conjugate $D+\kappa^{-1}W^*W$ by $\ee^{\epsilon\varphi}$ for a bounded real 1-Lipschitz function of the cone distance. For the scalar the difference in form norm is $O(\epsilon)$, by expanding $\nabla\pm\epsilon\nabla\varphi$. For the spinor it is a bounded perturbation of norm $O(\epsilon)$, since $\nabla_w\varphi=O(|w|)$ at the origin. The sampling perturbation has the same bound by finite range. By \eqref{e:tipinputs} on the scalar form space and \eqref{e:oddconebound} on the odd space the inverses stay uniformly bounded for small $\epsilon$. Take truncated distances to get
\begin{equation}\label{e:decaytip}
|K(x,y)|+\|\mathscr E\delta_y\|_{L^2(B_1(x))}\le C\ee^{-c d(x,y)} .
\end{equation}
At $\rho_x=r$ cut a plane column off between $r/8$ and $r/5$ from $x$ for $d(x,y)<r/16$. The error is a commutator with the cutoff supported in the enlarged annulus, of norm $O(\ee^{-cr})$ by the same bound for the plane inverse, in form spaces for the scalar. Multiply by the cone inverse. For the other columns sum \eqref{e:decaytip}. This gives the stated row comparison for $K$.

In the scalar case completion of the square gives
\begin{equation}\label{e:mincone}
\ip x{Kx}
=\min_v\{\|\nabla v\|^2+\kappa^{-1}\|x-Wv\|^2\}
\asymp\|\nabla_\Lambda x\|^2,\qquad v_{\min}=\mathscr E x .
\end{equation}
For the lower estimate subtract neighboring spline averages and apply Poincaré on the union of their supporting squares. For the upper estimate interpolate linearly on a triangulation and join the boundary to a central value taken at a rim vertex. Every difference between $x$ and the sampled interpolation is bounded by a sum along paths of bounded length and overlap. The same bound controls the interpolation energy, including the finite fan. To check the constant row, take $\chi_T(z)=\chi(|z|/T)$, with $\chi$ smooth, equal to one on $[0,1]$ and zero beyond $2$. Then
\[
\mathscr E W\chi_T=\chi_T-\mathscr R D\chi_T,\qquad
\|D\chi_T\|_2\le C T^{-2}T=C/T .
\]
By \eqref{e:decaytip} the left side tends locally in $L^2$ to the result of summing the columns of $\mathscr E$. The right side tends locally to one. Thus $\mathscr E\id_{\rm const}=\id_{\rm const}$ and $K\id_{\rm const}=0$. On a fixed unsampled disc $B$ centered at the tip let $v_T=\mathscr E W\chi_T-1$. Its circular mean is $a+b\log r$ by harmonicity. Finite Dirichlet energy gives $b=0$, so the mean value at the tip satisfies $|v_T(0)|=|\int_B v_T|/|B|\le |B|^{-1/2}\|v_T\|_{L^2(B)}\to0$.

On an open unit interval the nonzero translates of the one-dimensional spline are triangular combinations with nonzero diagonal of $(t+j)^{m-1}$, $0\le j<m$, by the truncated-power formula. Their coefficient matrix is invertible by the Vandermonde determinant. Take tensor products and choose smooth dual functions supported inside each open unit square, for instance by multiplying the polynomials by a positive interior bump and inverting the resulting Gram matrix. Taking one dual per retained site gives $WJ=\id$, $\|Jx\|_{H^1}\le C\|x\|$. Try $v=\delta Jx$ in \eqref{e:mincone}. Then
\[
\ip x{Kx}\le(C^2\delta^2+\kappa^{-1}(1-\delta)^2)\|x\|^2
\le(\kappa^{-1}-\delta/\kappa)\|x\|^2
\]
for sufficiently small $\delta>0$.

Let $M_{\rm pl}$ have the two diagonal symbols $b_\mu$ used in \eqref{e:lists}. Choose $3\delta\id\le M_{\rm pl}$. Use the row of $(M_{\rm pl}-2\delta\id)^{1/2}$ at radius $r\gg1$ up to distance $r/8$, elsewhere zero, to form $T_0$. Put $M_0=T_0^*T_0+2\delta\id$. In any missing product near a distant row at least one factor crosses distance $cr$. Thus $M_0$ has the required row comparison. Put
\begin{align*}
R_0&=K-\nabla_\Lambda^*M_0\nabla_\Lambda,\qquad
R_0\id_{\rm const}=0,\quad |R_0(x,y)|\le C\ee^{-c(\rho_x+\rho_y)},\\
M_1&=M_0-\sum_{\{x,y\},\,x\ne y}R_0(x,y)p_{xy}p_{xy}^{\mathsf t},
\qquad p_{xy}^{\mathsf t}\nabla_\Lambda v=v_y-v_x .
\end{align*}
Take $p_{xy}$ along a shortest path. Its length and the radii of its edges are bounded by $C(1+\rho_x+\rho_y)$. Hence $M_1-M_0$ decays exponentially in the sum of the two edge radii and is compact. By the zero row sum,
\[
\ip v{R_0v}=-\sum_{\{x,y\},\,x\ne y}R_0(x,y)|v_y-v_x|^2,\qquad
\nabla_\Lambda^*M_1\nabla_\Lambda=K .
\]

Enumerate the oriented vectors $q_j$ of all finite cycles. We claim that
\[
\mathcal G=\overline{\{\nabla_\Lambda v:v\text{ finitely supported}\}}^{\,\ell^2}
=\bigcap_j q_j^\perp .
\]
Indeed a field on the right integrates along paths to a single-valued function. Clip its real and imaginary parts at $\pm k$. Differences converge in $\ell^2$ by domination. For a bounded function multiply by the cutoff equal to one up to radius $R_0'$, linear in log radius until $(R_0')^2$, zero thereafter. The squared norm of the gradient of the cutoff is bounded by
\[
\frac{C}{\log^2 R_0'}\sum_{R_0'-1\le j\le(R_0')^2}\frac{1+j}{j^2}
=O(1/\log R_0').
\]
This proves the inclusion in $\mathcal G$. The reverse inclusion follows by telescoping.

Choose $c_0$ strictly below $2\delta$ and the lower constant in \eqref{e:mincone}. If $M_1+N\sum_{j\le N}q_j q_j^{\mathsf t}$ failed to dominate $c_0\id$ for every $N$, choose unit counterexamples $v_N\rightharpoonup v$ on a subsequence. For each $j$,
\[
N|\ip{q_j}{v_N}|^2\le c_0+\|M_1\|\quad(N\ge j),\qquad v\in\mathcal G .
\]
Compactness of $M_1-M_0$ now gives
\[
c_0\ge\liminf_N\ip{v_N}{M_1v_N}
\ge\ip v{M_1v}+2\delta(1-\|v\|^2)>c_0 .
\]
Take one successful $N$ and denote the resulting matrix by $M$. Its added terms kill gradients and have finite support. Averaging over the finite symmetry group preserves all bounds.
\end{proof}

For the observation squares in \eqref{e:lists}, each retained mask has sum one and the absolute column sums are at most $L^{-2}$. Two overlapping masks have centers within bounded coarse distance. Hence for $B=B_{L,0}$ and some fixed $a>0$
\[
|BB^*|_a\le C_m L^{-2},\qquad
|S_L^{-1}-\kappa^{-1}\id|_a
\le \kappa^{-1}\frac{C_m L^{-2}}{1-C_m L^{-2}} .
\]
The series for the inverse agrees with the plane series until a path leaves the common chart. The remaining sum is $O(\ee^{-cr})$ at distance $r$ from the hole, uniformly for large $L$.

Choose the reserved coefficient $\alpha$ in \eqref{e:lists} small enough for both plane and cone. The square roots of $M-2\alpha\id$ and $\kappa^{-1}\id-K-2\alpha\id$ have the same exponential comparison by the contour formula. Indeed the conjugated resolvents are bounded on a fixed contour, and a cutoff between $r/8,r/5$ gives the same commutator estimate as in \eqref{e:decaytip}. Choose a common finite range in \eqref{e:lists}. For the weak edges one can use a common exponential majorant of the two tails and enlarge it near the finite core, with the same strict row-sum margin. To see this, let $E_{\rm pl},E_{\rm tip}$ be the errors in that formula. Extend a plane bound by zero where no unique chart is available, using a symmetric support condition $d(i,j)<\min(\rho_i,\rho_j)/8$. Add the absolute difference of the two errors. The increase in row sums is bounded by $|E_{\rm pl}|_a+|E_{\rm tip}|_a$, made smaller than $\alpha/4$ when choosing the range. It is exponentially small at distant rows. Thus the strong squares, the single-site remainders and the weak edges match those on the plane to exponential accuracy.

\subsection{The conditional block at a branch point}
Assign a retained fine site $i$ to the nearest retained site $b(i)$ on its lift after shrinking by $L$, projecting radially out of the square first if necessary. Round half-integers towards zero in the two coordinates. A projected point has one coordinate equal to $\pm h_0$, so rounding leaves it on the rim. This rule commutes with signed permutations and with their lifts. Then
\[
d(i/L,b(i))\le C_{h_0},\qquad
\#\{i:b(i)=j\}\le C_{h_0}L^2 .
\]
Distances before shrinking are in fine units. Use \eqref{e:rescaletip} with $b=L,\ e=0,1/2$ respectively, and \eqref{e:mincone} for the scalar. This gives
\begin{equation}\label{e:tipcoerc}
\begin{aligned}
L^{-1}\|x\|&\le C(\ip{x}{Kx}^{1/2}+\|B_L x\|)
\le C'(\|\nabla_\Lambda x\|+\|B_L x\|),\\
\|x\|&\le C(L\|Kx\|+\sqrt L\,\|B_L x\|).
\end{aligned}
\end{equation}
On the second line $\Re\ip x{Kx}=\kappa\|Kx\|^2$. Apply that line to $Px$ with $P$ from \eqref{e:tubeprec}, using $B_LPx=B_Lx-B_L(\id-P)x$. Then
\[
\|x\|^2
\le C_L(\|KPx\|^2+\|B_L x\|^2+\|(\id-P^2)^{1/2}x\|^2)
\le C_L'\Re\ip x{A_{\rm f}x} ,
\]
since $0\le(\id-P)^2\le\id-P^2$. Both conditional estimates hold for arbitrary values of the site projections.

Use the same truncation rule on a single cone and in each tip chart of a
closed graph. Pass from the cone to the plane at radius $C_L m_{\rm
cut}$, taking $C_L$ large enough for an overlap wider than the retained
range. This is possible since $m_{\rm cut}=o(P_{\min})$. For square
kernels cut entrywise use a real symmetric distance cutoff, inverse
transports on reversal and the same chart weights for both orientations
of a pair. On the overlap the cone weight can be the mean of the two
endpoint values of a smooth radial switch, with complementary plane
weight. In particular $\gamma_*\widetilde K\gamma_*=\widetilde K^*$ holds
exactly for the odd precision, since each chart has this symmetry by
chirality invariance of the domain, anticommutation with the Dirac
operator and equivariance of sampling. Self-adjoint kernels cut this way
likewise remain self-adjoint. Keep the ordinary square lists of
\eqref{e:lists} as squares, using one choice per unordered weak edge for
both endpoint assignments. In particular the scalar precision still
factors through differences and the ordinary noise is formed as in
\eqref{e:squarenoise} before its square decomposition. For the
rectangular scalar mean use the output chart. Restore the scalar row sum by distributing its deficit
over adjacent blocks as in the truncation of $H_L$
preceding Lemma~\ref{l:commutator}. At a transition the two choices differ by $O_L(\ee^{-c_Lm_{\rm cut}})$ by \eqref{e:decaytip}, the square-root comparison and the resolvent identity. For the latter compare on a smaller chart and split the two kernels at distance $c_Lm_{\rm cut}$.
Symmetric selection changes entries only on this overlap. Since each row
and column has $O_L((1+m_{\rm cut})^2)$ retained entries, the absolute
row and column sums of the change remain exponentially small. Decreasing
the rate absorbs both the polynomial factor and a sufficiently small
exponential distance weight. The same bound for a product follows by
changing one factor at a time, so the strict envelope margin in the
decomposition of \eqref{e:squarenoise} is available also on the overlap. Consequently the four products in \eqref{e:gramerr} satisfy \eqref{e:gramsmall} there, with row sums taken after local transport. Give long squares half weight at each endpoint. For a partition $\sum_a\eta_a^2=1$ on balls of diameter $r_0$ in coarse units, of bounded overlap and Lipschitz constant $C/r_0$,
\[
\left|\ip x{Ax}-\sum_a\ip{\eta_a x}{A\eta_a x}\right|
\le\tfrac12\sum_{i,j,a}|A_{ij}|\,|x_i|\,|x_j|\,|\eta_a(i)-\eta_a(j)|^2
\le C_L r_0^{-2}\|x\|^2 .
\]
Use normalized tent functions on a maximal $r_0/8$-separated set. The second inequality follows from the absolute second moments. Fix $r_0$ so the loss is less than a quarter of the smallest conditional margin, then take $u$ small enough for the same bound on the local comparison errors. This proves the bounds on the closed graph.

For $b=L^j$ on the single cone let $p(y)=(\mathscr E_{\rm b}\delta_y)(o)$. In a fixed neighborhood of zero, $D\mathscr E\delta_y=W^*K\delta_y=0$. In the $w$ coordinate the scalar is harmonic and the two transformed spinor components are holomorphic and antiholomorphic. Indeed their distributional equations hold on the full disc. Bounds for values and first derivatives on a smaller disc follow from \eqref{e:decaytip} on an annulus by the interior representation formulas. Thus the scalar varies by $O(\sqrt{|z|})$, its $z$-gradient is $O(|z|^{-1/2})$, and the spinor in the original frame is $O(|z|^{-1/4})$, all with factor $C\ee^{-c\rho_y}$. Off the disc use the interior estimates with the spline source. The contact row in \eqref{e:tipelim} is $O(b^{e-2})$ with the same spatial decay in coarse units. Writing $H_{b,0},H_{b,{\rm f}}$ for the two means, we obtain

\begin{equation}\label{e:tipmeans}
\begin{aligned}
|H_{b,0}(i,y)|&\le C\ee^{-c d(i/b,y)},\qquad \sum_y p(y)=1,\\
|H_{b,0}(i,y)-p(y)|
&\le C((1+\rho_i)/b)^{1/2}\ee^{-c\rho_y} &&(\rho_i\le b/2),\\
|H_{b,{\rm f}}(i,y)|
&\le C b^{-1/2}(1+(b/(1+\rho_i))^{1/4})\ee^{-c d(i/b,y)},\\
|\nabla_i H_{L,0}(i,y)|
&\le C a_i\ee^{-c d(b(i),y)},\qquad
a_i=L^{-1}+[L(1+\rho_i)]^{-1/2}.
\end{aligned}
\end{equation}
For the last line the two averages are separated by $1/L$ and avoid the tip at distance at least $c(1+\rho_i)/L$. The adjoint gives the same estimate for the other odd leg. In particular
\begin{equation}\label{e:tipshell}
\sup_i a_i^2\le C/L,\qquad
\sup_j\sum_{b(i)=j}a_i^2\le C+
C\sum_{r=0}^{\lceil C_{h_0}L\rceil}(1+r)
\left(L^{-2}+\frac1{L(1+r)}\right)\le C' .
\end{equation}

\subsection{The scalar per branch point}
\begin{proposition}\label{p:coneheat}
For a separated closed graph let $d_*$ be the number of tips, $V_\Lambda$ the number of cells including the omitted squares, with multiplicity, and $c_\Lambda$ the frozen scalar of the actual step. With the $f_u$ of \eqref{e:areaconst}, we have
\begin{equation}\label{e:tipheat}
\begin{aligned}
\log c_\Lambda&=(L^2-1)V_\Lambda f_u+d_*\log\omega_u+\epsilon_\Lambda,\\
|\epsilon_\Lambda|&\le Cq^C V_\Lambda\ee^{-cN_\Lambda/Q_*},\qquad \omega_u>0,\\
\log\omega_u&=-\tfrac{3n}8\log L+o_{u\downarrow0}(1).
\end{aligned}
\end{equation}
Here $Q_*$ bounds the range per step of a path in the frozen expansion.
\end{proposition}

\begin{proof}
We first compare a branched pair of sheets with a disjoint pair at two scales. Write $R$ temporarily for its width. Take two $R\times4R$ flat tori with the same antiperiodic lifts in both directions. In $\mathsf C_R$ join the sheets across a fixed rescaled segment with the exchange matrices above. In $\mathsf T_R$ leave them disjoint. Take the ends at integral points for the sampled comparison. Put
\[
\delta_g F_R=F_{\mathsf C_R}-F_{\mathsf T_R},\quad
\delta_L F_R=F_{LR}-F_R,\quad k_0=2,\qquad
Q_{\rm b}=d^*d,\quad Q_{\rm f}=D_{\rm f}^*D_{\rm f}.
\]
Here $d$ is the finite energy gradient. We count one real scalar and one complex Dirac spinor, respectively. The number $k_0$ counts the branch points.

\step{The radial operators}
On the infinite cone the angular frequencies are $\nu=(j+\beta)/2$, $j\in\Z$, with $\beta=0,\frac12$, respectively. In the measure $r\,\dd r$, $r=|z|$, the radial operator and its Hankel order are
\begin{equation}\label{e:tiporders}
-\partial_r^2-r^{-1}\partial_r+\nu^2/r^2,\qquad
\eta=\begin{cases}
-1/4 & (+,\nu=-1/4)\ \text{or}\ (-,\nu=1/4),\\
|\nu|&\text{otherwise}.
\end{cases}
\end{equation}
To prove the domain assertion, use the unitary Hankel transform with kernel $J_\eta(pr)$ and measures $p\,\dd p,r\,\dd r$, valid for $\eta>-1/2$ \cite{Watson}. The inverse images of $C_c^\infty(0,\infty)$ are a core for the conjugate of multiplication by $p^2$. They decay rapidly at infinity and at zero have the form $r^\eta\sum_{j\ge0}c_j r^{2j}$. For the scalar the leading term has finite energy, and its flux at the tip vanishes. For the upper spinor the first derivative sends
\[
r^\eta \ee^{\ii\nu\theta}
\ \longmapsto\
(\eta-\nu)r^{\eta-1}\ee^{\ii(\nu+1)\theta}.
\]
For $\nu>0$ and for $\nu=-1/4$ this is zero. At $\nu=-1/4$ the original term becomes constant in the $w$-frame. At $\nu=-3/4$ the image becomes constant there in the lower component. For $\nu\le-5/4$ the image vanishes at the tip in that frame. The terms with $j\ge1$ and their first images vanish there. Thus both successive derivatives are whole-disc derivatives, with no point mass. Conjugation and exchange of components give the lower case. In contrast $r^{1/4}\ee^{-\ii\theta/4}$ in the upper component has first image $\frac12r^{-3/4}\ee^{3\ii\theta/4}$, proportional in the lower $w$-frame to $1/\bar w$, whose next derivative contains $\pi\delta_0$. This explains the two exceptional orders. Bessel's equation now gives the required operator on a core. Inclusion of self-adjoint operators yields equality.

\step{The two integrable moments}
By Weber's second exponential integral \cite{Watson}, for $s>0$
\[
\int_0^\infty \ee^{-sp^2}J_\eta(rp)J_\eta(r'p)p\,\dd p
=\frac1{2s}\ee^{-(r^2+r'^2)/(4s)}I_\eta(rr'/(2s)).
\]
Integrate the diagonal over $0\le\theta<4\pi$, subtract the planar density $1/(4\pi s)$ on both sheets, and put $x=r^2/(2s)$. The resulting density with respect to $\dd x$, first using only the nonnegative orders, is
\[
h_\beta(x)=\tfrac12(F_{\beta/2}+F_{(1+\beta)/2}-2),\qquad
F_a(x)=\ee^{-x}\sum_{j\in\Z} I_{|j+a|}(x).
\]
Each spinor component requires one more term
\[
h_*(x)=\tfrac12\ee^{-x}(I_{-1/4}-I_{1/4})
=\pi^{-1}\sin(\pi/4)\ee^{-x}K_{1/4}(x).
\]
The generating function gives $F_0=1$. For $0<a<1$, the series and its derivative converge locally uniformly on $x>0$ by the factorial bounds for $I_\nu$. Sum $2I'_\nu=I_{\nu-1}+I_{\nu+1}$ over $k+a,k+1-a$, $k\ge0$. The two inner sums cancel the derivative of $\ee^{-x}$, giving
\[
F_a(0+)=0,\qquad
F'_a(x)=\frac{\sin\pi a}{\pi}\ee^{-x}\big(K_a(x)+K_{1-a}(x)\big)>0 .
\]
For $p>\alpha>0$, the integral representation of $K_\alpha$, Tonelli's theorem and $y=\ee^t$ give
\[
\begin{aligned}
M_p(\alpha)&=\int_0^\infty x^{p-1}\ee^{-x}K_\alpha(x)\,\dd x
=\frac{\Gamma(p)}{2}\int_\R\frac{\ee^{\alpha t}}{(1+\cosh t)^p}\,\dd t\\
&= 2^{p-1}\Gamma(p)\int_0^\infty\frac{y^{p+\alpha-1}}{(1+y)^{2p}}\,\dd y
=\frac{2^{p-1}\Gamma(p)\Gamma(p+\alpha)\Gamma(p-\alpha)}{\Gamma(2p)},\\
M_1(\alpha)&=\frac{\pi\alpha}{\sin\pi\alpha},\qquad
M_2(\alpha)=\frac{\pi\alpha(1-\alpha^2)}{3\sin\pi\alpha}\qquad(0<\alpha<1).
\end{aligned}
\]
Consequently $\int F'_a=a+(1-a)=1$, and $1-F_a$ is the tail of this density. Thus
\[
\int_0^\infty(1-F_a)\,\dd x=\int_0^\infty xF'_a(x)\,\dd x
=\frac{a(1-a^2)+(1-a)(1-(1-a)^2)}3=a(1-a).
\]
In particular the subtractions are absolutely integrable. Per tip the two constants are
\begin{equation}\label{e:tipcoeff}
\begin{aligned}
a_{\rm b}&=\int_0^\infty h_0\,\dd x=-\tfrac12(0+1/4)=-1/8,\\
a_{\rm f}&=2\int_0^\infty (h_{1/2}+h_*)\,\dd x
=2\left(-\tfrac12(3/16+3/16)+1/4\right)=1/8 .
\end{aligned}
\end{equation}
Since $\cosh t\ge1+t^2/2$, the same representation gives $\ee^{-x}K_\alpha(x)\le C_\alpha \ee^{-2x}/\sqrt x$ for $x\ge1$. Hence the integral of $|h_0|+|h_{1/2}|+h_*$ over $r>b$ is bounded by $C\ee^{-cb^2/s}$.

\step{Local comparison on the closed surfaces}
At $R=1$ take a square partition of unity $\sum\phi_j^2=1$, constant near the tips. Let $T_j$ be localization by $\phi_j$, written in the flat frame or in the $w$-frame above. By \eqref{e:tipreg} and interior estimates,
\[
\|u\|^2\le C\sum_j\|T_j u\|_2^2,\qquad
\sum_j\|T_j u\|_{H^1}^2\le C(\|u\|^2+\|Q^{1/2}u\|^2).
\]
For a scalar the Dirichlet integral is unchanged in the $w$-chart. To control the unweighted norm, average over $b$ in a fixed outer annulus and integrate
\[
|u(\rho,\theta)-u(b,\theta)|^2
\le\log(b/\rho)\int_\rho^b|\partial_tu(t,\theta)|^2t\,\dd t .
\]
Logarithmic cutoffs remove the puncture in weak differentiation. Rellich compactness now applies. On the spectral interval $[0,\lambda]$, vanishing of all local Fourier coefficients of frequencies $|k|\le M$ on enclosing boxes implies $\|u\|^2\le CM^{-2}(1+\lambda)\|u\|^2$. Taking $M^2>2C(1+\lambda)$ of order $1+\lambda$ bounds the dimension by $C'(1+\lambda)$. By scaling,
\begin{equation}\label{e:conecompact}
\Tr\ee^{-sQ_R}\le C(1+R^2/s),\qquad
\|(1+Q_1)^{-1}\phi_j\|_2^2\le C .
\end{equation}
Here the second norm is Hilbert--Schmidt. The same local bound on the plane and cone follows from the diagonal formula and $\int_0^\infty s\ee^{-s}(1+s^{-1})\,\dd s<\infty$.

For $B=\left(\begin{smallmatrix}0&d^*\\d&0\end{smallmatrix}\right)$ or $B=\ii D_{\rm f}$, a bounded real function $\psi$ of Lipschitz constant one preserves the domain and $\|[B,\psi]\|\le1$. Indeed $|\nabla_w\psi(w^2)|\le2|w|$, which is precisely the weight in the first order formula. Thus
\[
\|\ee^{a\psi}\ee^{\ii\tau B}\ee^{-a\psi}\|\le\ee^{a|\tau|}\qquad(a>0).
\]
Take $\psi$ to be truncated distance from the initial support and let $a\to\infty$. The wave travels at speed at most one. On two isometric charts with identical lifts and tip domains the evolutions therefore agree until reaching the edge. Indeed extension by zero across the unused region solves the same equation for domain data, and the unitary bounds give the general case. The scalar block or the full even part of the two wave groups gives $\cos(\tau\sqrt Q)$.

Let $b>0$ be smaller than the chart margins. Choose $\chi=1$ on $[-b/2,b/2]$ smooth with support in $(-b,b)$. In the heat representation only the tail
\[
E_s(t)=(4\pi s)^{-1/2}\int_\R (1-\chi(\tau))
\ee^{-\tau^2/(4s)}\cos(t\tau)\,\dd\tau
\]
can differ on the two charts. Integrating by parts with $(1-\partial_\tau^2)^2$, and absorbing the polynomial factors into the Gaussian on $|\tau|\ge b/2$, yields, on both charts for $0<s\le1$,
\[
\|\phi_j E_s(\sqrt Q)\phi_j\|_1
\le\|(1+Q)^{-1}\phi_j\|_2^2
\sup_t(1+t^2)^2|E_s(t)|\le C\ee^{-c/s}.
\]
The areas agree. Summing and using \eqref{e:tipcoeff}, with the tail bound there, gives
\begin{equation}\label{e:tipclosed}
\mathcal H_R(s):=\delta_g\Tr\ee^{-sQ_R}
=\mathcal H_1(s/R^2)=k_0a_Q+O(\ee^{-cR^2/s})\qquad(0<s\le R^2).
\end{equation}
Fix $\eps>0$ and write $\mu_R=\eps/R$, $\mathcal H_{R,\eps}(s)=\ee^{-\mu_R^2s}\mathcal H_R(s)$. Use this mass at both scales, in their respective units. The difference is integrable for $\dd s/s$, since its constant terms cancel at zero. More precisely,
\begin{equation}\label{e:tipmass}
\int_0^\infty\delta_L\mathcal H_{R,\eps}(s)\frac{\dd s}s
=\lim_{\substack{b\downarrow0\\M\uparrow\infty}}
\left(\int_{b/L^2}^b-\int_{M/L^2}^M\right)
\mathcal H_{R,\eps}(s)\frac{\dd s}s
=2 k_0 a_Q\log L .
\end{equation}
Setting $\eps=0$ before the integration would add $-2\delta_g\dim\ker Q_R\log L$. For the scalar this is $2\log L$, since the two graphs have one and two components.

\step{The heat difference with sampling}
Let $V=\kappa^{-1}W^*W=\sum_j V_j$ be the sum of the operators of the individual rows. On the two kinds of fields put
\[
\begin{array}{c|c|c|c}
&A_\mu& Q^+_\mu& P_{j,\mu}\\ \hline
\mathrm b& Q+\mu^2&A_\mu+V&V_j\\
\mathrm f& D_{\rm f}+\mu&(A_\mu+V)^*(A_\mu+V)
&D_{\rm f}^*V_j+V_jD_{\rm f}+V_jV+2\mu V_j .
\end{array}
\]
Thus $Q_\mu^+=Q+\mu^2+P_\mu$, $P_\mu=\sum_jP_{j,\mu}$. Each row and its first derivatives have bounded norms and support in a fixed ball off the tips. Hence $V$ maps into the domain of $D_{\rm f}$, $D_{\rm f}^*V$ and the extension of $VD_{\rm f}$ are bounded, and the square has the domain of $Q$. By bounded overlap, for $0\le\mu\le1$
\begin{equation}\label{e:tipranges}
\|P_{j,\mu}\|_1+\|P_\mu\|\le C,\quad
\supp P_{j,\mu}\subset B(j,r_0)^2,\qquad
Q^+_\mu\ge Q^+_0\ge c\id .
\end{equation}
The last inequalities follow from $Q_\mu^+-Q_0^+=\mu^2\id$ or $\mu^2\id+2\mu V$, respectively, and \eqref{e:tipinputs}, \eqref{e:oddconebound}.
We give a shorter local comparison for the sampled traces. Set $P=P_0$, $U_t(s)=\ee^{-s(Q+tP)}$, $0\le t\le1$. Differentiation in trace norm and cyclicity give
\begin{equation}\label{e:conedyson}
\Tr(U_1(s)-U_0(s))=-s\int_0^1\sum_j \Tr(P_j U_t(s))\,\dd t .
\end{equation}
Suppose the $d$-neighborhoods of a row support agree with all local rows and lifts. In the iterated Duhamel expansion of $U_t(s)$, leave each of the $k$ factors $P$ summed. Write the $k+1$ intervening heat operators of durations $s_i$, $\sum s_i=s$, as Gaussian averages of waves of times $\tau_i$. The integrands for this row agree whenever
\[
2kr_0+\sum_{i=0}^k|\tau_i|<d ,
\]
by finite propagation and \eqref{e:tipranges}. On the complementary set majorize the indicator by $\exp(a(2kr_0+\sum_i|\tau_i|-d))$. Each Gaussian moment is bounded by $2\ee^{a^2s_i}$. The wave norms are at most one. Thus the difference of the two row traces is bounded by
\begin{equation}\label{e:tipwavelocal}
2C\ee^{-ad+a^2s}
\sum_{k\ge0} 2^{k+1}\ee^{2akr_0} \|P\|_{\max}^k\,\frac{s^k}{k!}
\le C_a\ee^{-ad+C_a s}.
\end{equation}
Here $\|P\|_{\max}$ denotes the larger bound on the two graphs. The factorial is the simplex volume factor. This also justifies termwise integration. Only the outside factor $P_j$ has been decomposed by rows.

Mark the same two points on the flat base. Within distance $bR$ of a mark, pair rows between the two scales, separately for the two geometries. Use unit lattice spacing and the same numerical radius $bR$ on both scales. For all remaining rows pair the geometries separately at each scale. For small fixed $b>0$ these identifications have margins $d\ge c_b R$, with the standard spin lift on the cone. In the exterior set a change of frame removes the cut. Using at most $C_L R^2$ rows, \eqref{e:tipclosed} and \eqref{e:conedyson}--\eqref{e:tipwavelocal} give
\[
\left|\delta_L\delta_g\Tr\ee^{-sQ^+_0}\right|
\le C\ee^{-cR^2/s}+C_LR^2s\ee^{-c'R+C's}\qquad(0<s\le R^2).
\]
For $s\ge1$ the min--max principle with $\|P\|\le C$ at $s=1$, followed by \eqref{e:tipranges}, bounds the four traces by $C_LR^2\ee^{-c(s-1)}$. Split at $\delta R>1$ with $C'\delta<c'/2$. Then
\begin{equation}\label{e:tipintegral}
\begin{aligned}
\int_0^\infty |\delta_L\delta_g\Tr\ee^{-sQ^+_0}|\,\frac{\dd s}{s}
&\le C\int_{R/\delta}^\infty\ee^{-cx}\frac{\dd x}x
+C_L R^3\ee^{-c'R/2}+C_L R^2\ee^{-c(\delta R-1)}\\
&\le C_L\ee^{-c_LR}.
\end{aligned}
\end{equation}
At fixed $R$ one can take $\eps\downarrow0$ inside the sampled integral. For $0<s\le1$, subtract the unsampled heat operator with the same mass on each graph. Formula \eqref{e:conedyson} costs $C_{R,L}s$ for these differences by \eqref{e:tipranges} and positivity of the convex combination. The unsampled terms together cost $C_{R,L}s+C\ee^{-cR^2/s}$ by \eqref{e:tipclosed}. For $s\ge1$ use the uniform gap. Bounded perturbation gives convergence for each $s>0$.

\step{A finite determinant identity}
Take $\mu=\eps/R>0$. At one scale set
\[
C_x=A_\mu+xV,\qquad K(x)=(\kappa\id+xWA_\mu^{-1}W^*)^{-1},
\qquad 0\le x\le1 .
\]
Write $T_x=C_x$ for a scalar, $T_x=C_x^*C_x$ for a spinor. The respective weights $\theta$ are $1,1/2$. In both cases $T_x\ge\mu^2\id$. The spinor chirality conjugates $C_x$ and $K(x)$ to their adjoints. Since the matrices $K(x)$ are invertible and start at $\kappa^{-1}\id$, their determinants are positive. By $A_\mu^{-1}W^*K(x)=C_x^{-1}\kappa^{-1}W^*$,
\begin{align*}
\partial_x\log\det K(x)
&=-\tr(K(x)WA_\mu^{-1}W^*)=-\Tr(C_x^{-1}V)\\
&=-\theta\Tr(T_x^{-1}T'_x)
=-\theta\int_0^\infty\Tr(T'_x\ee^{-sT_x})\,\dd s .
\end{align*}
For spinors $T'_x=C_x^*V+VC_x$. The two summands after multiplication by $T_x^{-1}$ have traces $\Tr(C_x^{-1}V)$ and its complex conjugate, equal by reality. Cyclicity applies since $V$ has finite rank with range in the first order domain and $VC_x$ extends boundedly. The integrand is bounded by $C_{R,\mu}\ee^{-\mu^2s}$. Integrate in $x$ using $\partial_x\Tr\ee^{-sT_x}=-s\Tr(T'_x\ee^{-sT_x})$. With $K_\mu=K(1)$ on $N_R$ samples,
\begin{equation}\label{e:tipdet}
\log\det K_\mu+N_R\log\kappa=
-\theta\int_0^\infty \Tr\big(\ee^{-s(Q+\mu^2)}-\ee^{-sQ^+_\mu}\big)\frac{\dd s}{s}.
\end{equation}

Under $\mathcal D_L$ in Lemma~\ref{l:conedata} the relation $\mu_R=L\mu_{LR}$ gives
\[
\mathcal D_L^* A_{\mu_R,c}\mathcal D_L=A_{\mu_{LR},f},
\qquad K_{\mu_R,c}^{-1}=B K_{\mu_{LR},f}^{-1} B^*+S,\qquad B=B_L,\quad S=S_L .
\]
Here $c,f$ designate the coarse and fine samples. Put $M_\mu=K_{\mu_{LR},f}+B^*S^{-1}B$, where the subscript on $M$ refers to the coarse mass. The two orders of elimination give
\[
\det\begin{pmatrix}M_\mu&-B^*S^{-1}\\-S^{-1}B&S^{-1}\end{pmatrix}
=\det M_\mu\det K_{\mu_R,c}
=(\det S)^{-1}\det K_{\mu_{LR},f}.
\]
At zero mass $K_{\mu}$ is continuous by $K_\mu=\kappa^{-1}\id-\kappa^{-2}W(A_\mu+V)^{-1}W^*$ and \eqref{e:tipranges}. The conditional matrix satisfies $\Re M_0\ge c L^{-2}\id$ by Lemma~\ref{l:conedata}. We use
\begin{equation}\label{e:tipratio}
\lim_{\eps\downarrow0}\delta_L\log\det K_{\mu_R}
=\log\det S+\log\det M_0 .
\end{equation}

For clarity, a formula using reduced determinants must include two corrections. Write $h=\dim\ker A_0$, $J=W|_{\ker A_0}$, $G_R=J^*J>0$ by \eqref{e:tipinputs}, and $\sigma=2,1$ for the scalar and spinor. On each fixed graph, in the splitting by $\im J$ and its orthogonal complement,
\[
K_\mu^{-1}=\mu^{-\sigma}JJ^*+C+O_R(\mu^\sigma),\quad
C=\kappa\id+W(A_0|_{(\ker A_0)^\perp})^{-1}W^*,\quad
\Re C\ge\kappa\id .
\]
Extend the displayed inverse by zero on the kernel. The first block has inverse $O_R(\mu^\sigma)$, determinant $\mu^{-\sigma h}\det G_R(1+O_R(\mu^\sigma))$. The other Schur block is $C_{22}+O_R(\mu^\sigma)$. Hence $K_0=0\oplus C_{22}^{-1}$. Since $h$ is unchanged by dilation,
\begin{equation}\label{e:tipgram}
\log\det S+\log\det M_0
=\delta_L\log\det{}' K_0-\sigma h\log L
-\log\frac{\det G_{LR}}{\det G_R}.
\end{equation}
On $\mathsf T_R$ the two unit constant scalars give $G_R=\id_2$. On $\mathsf C_R$ the unique unit positive constant is $1/\sqrt{8R^2}$. The $2k_0(2h_0-1)^2$ missing rows therefore give $\det G_R=1-2k_0(2h_0-1)^2/(8R^2)$. The error from dropping its ratio would decay only algebraically.

Let $c_R^{\rm ref}$ denote the untruncated frozen Gaussian factor. A real Gaussian with measure $\dd x/\sqrt{2\pi}$ gives determinant power $\chi=-1/2$. For a complex odd pair the noise has prefactor $\det S$, since its bare integral is $\det S^{-1}$. The two triangular shifts with means $M_0^{-1}B^*S^{-1}$ and $S^{-1}BM_0^{-1}$ leave the Berezin measure unchanged, giving $\chi=1$. Thus each factor is $(\det S\det M_0)^\chi$. Since the number of missing rows is independent of $R$, $\delta_L\delta_g N_R=0$. Normal white noise contributes only a constant times the difference in row numbers and disappears under $\delta_g$ on the step. Apply \eqref{e:tipmass}, \eqref{e:tipdet}, \eqref{e:tipratio}, and then \eqref{e:tipintegral}. For each field separately,
\begin{align*}
\delta_g\log c_R^{\rm ref}
&=\chi\lim_{\eps\downarrow0}\delta_L\delta_g\log\det K_{\mu_R}\\
&=-2\chi\theta k_0a_Q\log L+
\chi\theta\int_0^\infty\delta_L\delta_g\Tr\ee^{-sQ^+_0}\frac{\dd s}{s}.
\end{align*}
The coefficients $-2\chi\theta a_Q$ are $-2(-1/2)(-1/8)=-1/8$ and $-2(1/2)(1/8)=-1/8$. Summing over $2n$ scalars and $n$ complex spinors gives
\begin{equation}\label{e:tipref}
k_0^{-1}\delta_g\log c_R^{\rm ref}
=-\tfrac{3n}{8}\log L+O_L(\ee^{-c_LR}).
\end{equation}

\step{From the reference surface to the given step}
Assign a coarse site its noise diagonal and the precision diagonals of the $L^2$ sites of its centered fine square. Use all nominal sites, including those inside the holes. A missing row has zero diagonal. At a tip count both sheets. For the reference operators sum $\chi\log S,\chi\log M_0$ in this convention, including all normal directions. Let $d_0(j)$, $j\in\Z^2$, be this sum on the cone, traced over the two sheets, minus twice its planar value.

For $\Re D\ge a\id$, $\|D\|\le A_*$, take $b>A_*^2/a$. Then
\[
T=\id-D/b,\quad
\|T\|^2\le1-2a/b+A_*^2/b^2<1,\qquad
\log D=(\log b)\id-\sum_{k\ge1}T^k/k .
\]
For $D=S,M_0$, the row and column tails of \eqref{e:decaytip} and the inverse identity for $S$ give exponential moments. Thus $\|\ee^{\tau\psi}T\ee^{-\tau\psi}\|\le\vartheta<1$ for $|\tau|\le\tau_0$, uniformly in bounded real $1$-Lipschitz $\psi$. Indeed the change has row and column sums at most $C_L|\tau|$. Compare two charts of common radius $r$ using a cutoff identification $J$ equal to one in the inner half. If the compression of $D_1J-JD_2$ to the inner quarter has norm at most $\delta$, then, between the identified center vectors,
\begin{equation}\label{e:tiplogpower}
\begin{aligned}
T_1^k J-JT_2^k&=\sum_{i=0}^{k-1}T_1^i(T_1J-JT_2)T_2^{k-1-i},\\
\big|(T_1^k J-JT_2^k)_{xx}\big|
&\le C_L k\vartheta^{k-1}(\delta+\ee^{-c_L r}).
\end{aligned}
\end{equation}
When a middle index lies outside the quarter ball, conjugate the adjacent whole power by the exponential of distance from $x$. This proves the second line without summing absolute values inside powers. For the exact operators $\delta\le C_L\ee^{-c_L r}$ by the cutoff proof of \eqref{e:decaytip} on the common charts and
\[
S_1^{-1}J-JS_2^{-1}=S_1^{-1}(JS_2-S_1J)S_2^{-1}.
\]
The middle difference is supported near the cutoff annulus, with either inverse exponentially small from the inside. Summing \eqref{e:tiplogpower} after division by $k$ gives the same bound for any initial part of the series. It also works for the inverse square root since $\binom{2k}k4^{-k}\le1$. Comparing first with a flat disc at distance $|j|$ from a tip, then with the closed reference charts of \eqref{e:tipref}, gives
\begin{equation}\label{e:tiplocconst}
\begin{aligned}
|d_0(j)|&\le C_L\ee^{-c_L|j|},\\
\delta_g\log c_R^{\rm ref}
&=k_0\sum_{|j|<b'R}d_0(j)+O_L(R^2\ee^{-c_L R}),\\
\sum_{j\in\Z^2}d_0(j)&=-\tfrac{3n}8\log L .
\end{aligned}
\end{equation}
Choose $b'>0$ so that each quadrupled disc is still a single cone chart. Every exterior site has a flat chart of radius $cR$. These give the second line. The third follows by $R\to\infty$ with $L$ fixed.

\step{Noise factors and the actual logarithm}
Let $d_{\rm a}$ be the number of real ambient components. The changes $z=uZ$, $y=uY$ in Section~\ref{s:actual-density} give
\[
(2\pi u^2)^{-d_{\rm a}/2}\dd z=(2\pi)^{-d_{\rm a}/2}\dd Z,\qquad
\zeta=A_u(Y/d_u-BZ).
\]
Write $\widehat c_\Lambda$ for the step in these units and $b_{\rm vol}(u)=(2\pi u^2)^{d_{\rm a}/2}$. A density with respect to Lebesgue measure at $N$ sites gains $b_{\rm vol}(u)^N$ when converted to these units. Thus, in the convention of \eqref{e:density},
\begin{equation}\label{e:tipunits}
\log c_\Lambda=\log\widehat c_\Lambda+
(N^{\rm site}_{L\Lambda}-N^{\rm site}_\Lambda)\log b_{\rm vol}(u) .
\end{equation}
Keep this last term separate until the site count below. In $\widehat c_\Lambda$ the real noise contributes the logarithm
\[
\tr_{\R}\log A_u+N^{\rm site}_\Lambda
\left(\tfrac{d_{\rm a}}2\log(2\pi)-\log Z_u-d_{\rm a}\log d_u\right).
\]
The term in parentheses is $O(|\log d_u|+\ee^{-c/u^2})$ by the Gaussian tail. The noise factors for real and odd coordinates converge locally as
\[
\log A_u\longrightarrow-\tfrac12\log S_{\rm b},\qquad
-\log N_{\rm f}\longrightarrow\log S_{\rm f}.
\]
Indeed the precision in the odd exponent is $N_{\rm f}$, so the noise multiplier is its inverse determinant. In the conditional precision use $A_u^*A_u$ and $N_{\rm f}$. The factor $d_u$ occurs only at the output. With the projections frozen, the two fine precisions tend to $M_0$ of their respective types, with $K_f$ replaced by $\kappa^{-1}\id$ in the normal directions.

Use the initial sums preceding the remainder in \eqref{e:lng-log}. For each length $p\asymp_L q^3$, the same exponential row bounds and the telescoping identity in \eqref{e:tiplogpower} give
\[
\left\|(\log b)\id-\sum_{k=1}^{p-1}\frac{(\id-D_u/b)^k}{k}
-\log D_0\right\|
\le C_L(\ee^{-c_L m_{\rm cut}}+\vartheta^p).
\]
Here $D_u$ denotes the truncated frozen conditional precision, $D_0$ the full one. For the first term use the transition estimate after \eqref{e:tipcoerc}, summing both rows and columns. For the second sum the geometric tail. Convex interpolation of adjacent lengths preserves the bound. The remaining terms of \eqref{e:lng-log} stay in the activity.
Define $d^{\rm tip}_u(j)$ by the same cone subtraction as $d_0(j)$, using these actual terms. Put $p_0$ equal to the smaller length. Then
\begin{align*}
|d^{\rm tip}_u(j)-d_0(j)|&\le C_L e_u,\qquad
e_u=|\log d_u|+\ee^{-c/u^2}+\ee^{-c_Lm_{\rm cut}}+\vartheta^{p_0},\\
|d^{\rm tip}_u(j)|+|d_0(j)|&\le C_L\ee^{-c_L |j|}.
\end{align*}
For the second bound, at distance $r=|j|\le C_0m_{\rm cut}$ from the tip, the exact local comparison and the truncation error together cost $C_L\ee^{-c'_L r}$. At larger distances take $C_0$ large enough that the local rows agree identically with the planar ones in an inner chart of radius $cr$. Apply \eqref{e:tiplogpower} in both cases. Site constants cancel outside the holes. Chirality makes the component traces real. By \eqref{e:tiplocconst} and the geometric mean of these bounds,
\begin{equation}\label{e:tipomega}
\log\omega_u=\sum_j d^{\rm tip}_u(j),\qquad
\left|\log\omega_u+\tfrac{3n}{8}\log L\right|
\le C_L\sqrt{e_u}\sum_j\ee^{-c_L |j|/2}=o(1).
\end{equation}

Finally on any separated closed graph, the four corners of each cell receive weight $1/4$ each. A flat vertex receives one and a branch vertex two. It follows that
\[
N_\Lambda^{\rm site}=V_\Lambda-2d_*(2h_0-1)^2,\qquad
N_{L\Lambda}^{\rm site}-N_\Lambda^{\rm site}=(L^2-1)V_\Lambda .
\]
For unitary transport $r$ and the appropriate sign $p$, conjugation by $\operatorname{diag}(1,r)$ takes the exchange matrix with off-diagonal entries $r,pr^{-1}$ to the one with entries $1,p$. Reversing the cut replaces $r$ by $pr$, so both orientations give the same local traces. Divide the surface into tip discs of radius $b'N_\Lambda$ and the remainder. Take the diagonal comparison on a larger common chart. For truncated rows with range $C Q_*$, all powers of order below $cN_\Lambda/Q_*$ agree, and the other powers have a geometric tail by the uniform conditional bound. Using \eqref{e:tipomega} to complete each disc,
\[
\log c_\Lambda=V_\Lambda p_u+d_*\log\omega_u+
O(Cq^C V_\Lambda\ee^{-cN_\Lambda/Q_*}).
\]
The planar value $p_u$ per nominal coarse site includes $(L^2-1)\log b_{\rm vol}(u)$ from \eqref{e:tipunits}. Taking square tori without tips and dividing by $V_\Lambda$, \eqref{e:areaconst} identifies $p_u=(L^2-1)f_u$. This proves \eqref{e:tipheat}.
\end{proof}

In applying \eqref{e:tipheat} keep the same tail as for a periodic graph. Since $V_{L\Lambda}=L^2 V_\Lambda$ and $N_{L\Lambda}=L N_\Lambda$,
\begin{equation}\label{e:zetatip}
\begin{aligned}
\zeta_\Lambda&=\exp\left(-V_\Lambda f_u+\sum_{j\ge0}\epsilon_{L^j\Lambda}\right),\\
\sum_{j\ge0}|\epsilon_{L^j\Lambda}|
&\le Cq^C V_\Lambda\sum_{j\ge0}L^{2j}\ee^{-cL^jN_\Lambda/Q_*}<\infty,\\
\log(c_\Lambda\zeta_{L\Lambda}/\zeta_\Lambda)
&=d_*\log\omega_u+\epsilon_\Lambda-\epsilon_\Lambda=d_*\log\omega_u .
\end{aligned}
\end{equation}
This is a scalar per tip, before evolving a state there. The conditional estimates require no inverse of the unconditioned Dirac operator on closed graphs.

\subsection{A finite interface without translation invariance}
In $s_i,S_j$ use only retained edges. The estimates \eqref{e:pathcoeff} and \eqref{e:payD} still hold. Indeed the fine mask of any retained coarse point and the rectangles used for its paths lie outside the hole. For adjacent coarse points there is a shared coordinate half-plane with signed coordinate at least $h_0$, so the fine masks and their joining paths have that coordinate at least $Lh_0-m(L-1)>h_0$. The row and column counts of those paths thus obey the same bounds, up to a fixed factor for the lifts. The local diagonal term in \eqref{e:payD} is a square of $N_{{\rm sq},j}$ in the decomposition of $A_u^* A_u$. An individual entry of $A_u\nu$ can vanish by cancellation.
Use the notation of Lemma~\ref{l:commutator}. In place of a coefficient depending on offsets let $M_j(x,y)$ be the polarized matrix of the actual $j$-summand of $\mathcal A_E(Hv,v)-\mathcal C_E(v)$, in a parallel frame of the chart. Parallel transport $U_{xy}$ within this calculation is unambiguous since the ordinary target bundle is trivial on the lifted disc. Each row inside a gradient or an observation difference kills constants. By \eqref{e:tipshell}, \eqref{e:gramsmall} and the square lists,
\begin{equation}\label{e:tipM}
\begin{aligned}
\sum_y M_j(x,y)&=0,\qquad
\sum_{x,y}\ee^{a(d(j,x)+d(j,y))}|M_j(x,y)|\le C,\\
\sum_j M_j(x,y)&=R_Y(x,y),\qquad
\sup_x\sum_y|R_Y(x,y)|\le C_L\tau .
\end{aligned}
\end{equation}
Indeed the weighted sum for one fine gradient row is $C a_i$ before squaring. Moving to a neighboring row $i'$ in a convolution costs at most $C(1+d(i,i'))^{1/2}$, since this bounds $a_{i'}/a_i$. The observation rows of $\id-BH$ have total weight $O(1)$ per block. For the second line group all contributing rows in the chart at $x$, compare each product to \eqref{e:tipelim}, and sum the omitted rows beyond the cutoff by exponential decay.
\begin{align}
\mathcal A_E(Hv,v)-\mathcal C_E(v)
&=-\tfrac12\sum_{j,x,y}(\chi_j-\chi_x)M_j(x,y)|v_x-U_{xy}v_y|^2\nonumber\\
&\quad-\tfrac12\sum_{x\in E,y}R_Y(x,y)|v_x-U_{xy}v_y|^2 .
\label{e:tipdiff}
\end{align}
Here $\chi=\id_E$. We keep the full $y$-sum for each $x\in E$. The zero row sum gives the difference square with coefficient $-\chi_j/2$, then the second line of \eqref{e:tipM} allows subtraction of $\chi_x$. For the first sum a path from $x$ to $y$ costs $s\sum_{\rm path}|\nabla_\Lambda v|^2$, $s=C(1+d(j,x)+d(j,y))$. When $\chi_j\ne\chi_x$, its edges are at distance at most $s$ from $\partial E$. At any one edge the number of triples with $s$ in a unit interval is $\le C(1+s)^6$. Sum after reserving half the exponential in \eqref{e:tipM}. At $v=Y'$ the result is
\[
|\mathcal A_E(HY',Y')-\mathcal C_E(Y')|
\le C W_E(Y')+ C_L|E|\tau(M_u/u)^2\le (C\eta+o(1))E_D .
\]
Use $|E|\le C|D|$, $E_D\ge\rho R^2|D|$ and $\tau(M_u/u)^2=o(u^j)$ for every fixed $j$.

In \eqref{e:commT} replace $\chi^f_i$ by
\[
\psi_i=\frac{\sum_k(1-d(i,k)/L)_+\chi_{b(k)}}{\sum_k(1-d(i,k)/L)_+},
\qquad|\nabla_i\psi|\le C/L .
\]
Indeed the denominator is between $c L^2$ and $C L^2$, and adjacent numerators and denominators differ by at most $CL$. With $z=\mu+\xi$,
\begin{align*}
\ip{T(HY',Y')}{\chi T_0 z}
&=\ip{T(HY',Y')}{(\chi T_0-T_0\psi)z}+\ip{R_HY'}{\psi z}.
\end{align*}

For the first term \eqref{e:commT} still holds. In the proof the opposite weight on $T(HY',Y')$ now uses $\sum_{b(i)=j}a_i^2$. For the other factor the row of the commutator at a gradient equals $(\chi_j-\psi_i)\nabla_i z-(\nabla_i\psi)z_{i+e}$. For a nonzero coefficient both distances to the interface are bounded by $C(1+d(j,b(i)))$. Hence, restricting the first sum to contributing rows and setting $d_j=d(j,\partial E)$,
\begin{align*}
\sum_j\ee^{-\nu d_j}\|T(HY',Y')_j\|^2&\le C W_E(Y'),\\
\sum_j\ee^{\nu d_j}\|[(\chi T_0-T_0\psi)z]_j\|^2&\le C\mathcal L_E(z).
\end{align*}
In the second line one can move half the exponent to the input with positive sign before applying the row and column bounds. The observation block has these bounds $C,CL^{-2}$, hence operator norm $C/L$. For the last term use the row sum $C_L\tau$ and $|\supp\psi|\le CL^2|D|$. This gives
\begin{equation}\label{e:tipcross}
\begin{aligned}
|\ip{R_HY'}{\psi z}|
&\le \sigma L^{-2}\|\id_{\supp\psi}\xi\|^2\\
&\quad+C_{L,\sigma}|D|\{\tau R M_u/u+\tau^2(M_u/u)^2\}.
\end{aligned}
\end{equation}
When $E$ is the whole graph take both commutator sums to be zero. The remainders in \eqref{e:tipdiff} and \eqref{e:tipcross} persist.

In \eqref{e:normal-size} replace the factors $L$ on the gradients and $U_i Z_*$ by $a_i^{-1}$. Indeed, subtract the coarse value at $b(i)$ in $\nabla_i H$ and apply \eqref{e:tipmeans} and \eqref{e:outerS}. For $\mu_1$, crossing $\partial D$ in $\phi H v_d$ gives
\[
|\mu_{1,i}|+a_i^{-1}|\nabla_i\mu_1|
\le C\ee^{-c' d(b(i),\partial D)}\sum_k\ee^{-c d(b(i),k)}S_k^+
\]
by $|\nabla\phi|\le1/L\le a_i$ and \eqref{e:outer-shift}. A ball around one boundary site has at most $C(1+j)^2$ sites through distance $j$ also on the two sheets. Hence the added term in $W$ is bounded by $C_a e_u^2|D|$ as before. The $H v_o$ contribution inside has the same estimate, and on the outside the interface weight supplies the distance factor. The $B^*v_o$ contribution still has row bound $C L^{-2}$ and first difference bound $C L^{-3}$, since deleting rows of $B$ can only decrease both absolute sums. The identity \eqref{e:taylorcancel} requires only $H\id_{\rm const}=\id_{\rm const}$. In detail
\begin{align*}
n(z_i)-ul_i
&=\mathscr E_a(z_i)+n(a)+P(u Z_{*,i}-a)-\sum_j B^*_{ij}n(y'_j)\\
&=\mathscr E_a(z_i)-\sum_j H_{ij}P\mathscr E_a(y'_j)
-\sum_j B^*_{ij}(\id-P)n(y'_j).
\end{align*}
Since $(\id-P)n(y'_j)=(\id-P)\mathscr E_a(y'_j)$, no exact row sum for $B^*$ occurs. Squaring with \eqref{e:tipshell} proves \eqref{e:muW} and then \eqref{e:interface-expanded}.

For one omitted fine row use instead $\sup_i a_i^2\le C/L$. Thus the estimate for $\sum_{i\in I\setminus E^f}g_i$ loses one power of $L$. The normal estimate keeps the factor $L^{-2}$, because
\[
(1+L^2/\theta)\sum_{\alpha\in J_0\cup J}\|V_\alpha w\|^2
\le C_\theta\big(W+L^{-2}R^2(|I|+|J|)\big).
\]
Use \eqref{e:DS} with $\psi$ and \eqref{e:tipcoerc}. As $\sigma,\theta$ decrease, the excess is bounded by $C(\sigma+\theta) A_0$. In \eqref{e:oneD} we therefore obtain
\begin{equation}\label{e:tipforce}
\begin{aligned}
-\mathcal P+\tfrac12\sum_{\alpha\in J}\|V_\alpha l\|^2
&\le\tfrac12\ip{\xi}{D_{\mathcal S}\xi}
-b_*E_D+C_*R^2(L^{-1}|I|+L^{-2}|J|),\\
\widehat A_{\rm b}-D_{\mathcal S}&\ge6c_L\id .
\end{aligned}
\end{equation}

The same $D_{\mathcal S}$ works for every $J\subset\mathcal S$. With $\iota_i$ denoting extension by zero, put $\mathcal T(V)=\{i:V\iota_i\ne0\}$. Before testing thresholds let $T$ contain all raw and candidate coordinates and the following union,
\[
\mathcal T(\mathcal B_*)\cup\!
\bigcup_{\alpha\in J_0\cup\mathcal S}\mathcal T(V_\alpha Q_{\rm n})
\cup\mathcal T(\mathcal L_E+\mathcal L'_D)\cup\supp\psi .
\]
For a nonnegative form apply $\mathcal T$ to its matrix. In particular both ends of every gradient are included. Except for rows in $\mathcal S$ these sites lie within $C_L(1+m_{\rm cut})$ of $I\cup D^f$. Each remaining row has bounded output dimension. Thus
\begin{equation}\label{e:tipread}
\begin{aligned}
D_{\mathcal S}&=i_T D_T i_T^*,\qquad D_T=i_T^*D_{\mathcal S} i_T,\\
\rk D_T&\le C_L(1+m_{\rm cut})^2(|D|+|I|)+C|\mathcal S|,\\
\ip{x}{(A[T]-D_T)x}
&=\min_{i_T^*\xi=x}\ip{\xi}{(\widehat A_{\rm b}-D_{\mathcal S})\xi}
\ge 6c_L\norm{x}^2 .
\end{aligned}
\end{equation}
The last line uses \eqref{e:schur-marginal}. The subtracted form is constant on this fiber. Adding coordinates to the marginal leaves the original integral unchanged. A smaller marginal omitting an endpoint need not satisfy this equality with the principal submatrix of $D_{\mathcal S}$.

Use $2C_*/L<b'_0<b'_1<b_*\rho/4$ when choosing \eqref{e:weights-act}. The proof of \eqref{e:omission} now applies with $C_*/L$. In the cutoff test after \eqref{e:rowtails} the center bound becomes $CR/\sqrt L+C_LuR^2\le R/2$. For \eqref{e:oddhalf} sum over the coarse end on both sides of the conditional pair, using the adjoint for the row field. By \eqref{e:tipmeans} the first term is now at most
\[
C L^{-1/2}\big(1+(L/(1+\rho_i))^{1/4}\big)
\sum_y \ee^{-c d(i/L,y)}\le C'L^{-1/4}.
\]
Thus each exterior odd substitution still costs at most $1/2$ after fixing $L$ large and then $u$ small.

\subsection{Integration by parts before allocation to cells}
Use only the physical fields in \eqref{e:physicalroot}. From \eqref{e:exactaug}, \eqref{e:local-read} and the vanishing of $\bar b$ we have, for some $\eta_0>0$,
\begin{equation}\label{e:tipdatum}
\begin{aligned}
\|K_\infty\|+\|h\|_{C_u^1}+\|b_{\rm sc}\|_\infty+
\|J_{\rm div}b_{\rm sc}\|_{C_u^1}&=O_*(u^{\eta_0}),\\
J_{\rm div}b_{\rm sc}=J_{\rm div}e-J_{\rm div}r_u h,\qquad
P_u b_{\rm sc}&=0 .
\end{aligned}
\end{equation}
In fact $J_{\rm div}(M-1)a=0$, and $J_{\rm div}r_u$ reads order zero. No derivative of a general coordinate of $b_{\rm sc}$ occurs. Use the field change only at centers with complete support and farther than $CQ$ from a tip. For the multiplier retain such a set of centers $\mathfrak I$, fixed by the geometry alone. Write $\mathcal U_j$ for one summand of $\mathcal U$, $U=J_{\rm div}b_{\rm sc}$. Integrate on each complete chart before using cells $D_l$. Equation \eqref{e:divW} gives
\begin{equation}\label{e:tipdiv}
\begin{aligned}
\sum_{j\in\mathfrak I}\mathcal U_j(\mathcal D_u U)
&=-\sum_{j\in\mathfrak I,\mu}\tau_j
\int (\partial_\mu\vartheta)(z-j) B_U^\mu(z)\,\dd z\\
&=-\sum_l\int_{D_l}\sum_{j\in\mathfrak I,\mu}
\tau_j(\partial_\mu\vartheta)(z-j) B_U^\mu(z)\,\dd z
=\sum_l V_l^{\mathfrak I}(U),\\
\sum_{j\in\mathfrak I}\mathcal U_j(b_{\rm sc})-\sum_l V_l^{\mathfrak I}(U)
&=\sum_{j\in\mathfrak I}\mathcal U_j(P_u b_{\rm sc})=0 .
\end{aligned}
\end{equation}
First take a finite set of centers. Since $\tau_j$ is independent of $z$, this is integration by parts against a complete spline. Approximation in $C^1$ gives the identity for $U$ in \eqref{e:tipdatum}. On the infinite cone use it locally. The sum over $l$ includes every nominal cell. Where all contributing centers are present, use the omission test following \eqref{e:Vl}. If some but not all are present, do not cancel a sum of spline derivatives. There are at most $CQ^2$ such cells per tip and
\[
\sum_{l\ {\rm partial}}\|\ee^{V_l^{\mathfrak I}(U)}-1\|_w
\le C Q^2 R^k\|U\|_\infty
\exp(CR^k\|U\|_\infty)=O_*(u^{\eta_0})
\]
per tip by \eqref{e:lifterr}. Use this in the second class of \eqref{e:threeE}. At an artificial cut both lifts are changed together. A sign from a change of odd frame appears at both ends of each contraction, and all uncontracted factors transform with their recorded legs. Thus the change of labels preserves the physical integral.

\subsection{A single marked insertion at a tip}
On a single infinite cone take $K^\circ$ to be the plane solution lifted on supports $S$ at distance $s>CQ$ with $\diam S<s/16$, zero otherwise. Use the local integration algorithm above to define $\Psi^\circ$. For an unmarked fine support use the plane choice of root and of output square whenever the entire choice lies in a flat chart disjoint from the hole. In the other cases take the single support $\mathcal B_{Q/4}(b(S))$ with weight one. Include every short buffer there as in \eqref{e:shortcover}. Thus a missing coarse center never removes a part of the partition of unity. For counting fix a vertex $o_*$ on the rim and put
\begin{equation}\label{e:tipnorm}
\begin{aligned}
r&=\Psi^\circ(K^\circ)-K^\circ,\qquad N_*(S)=N_Q(S\cup\{o_*\}),\\
\|F\|_*&=\sum_{S,I}\ee^{a N_*(S)+b'R^2|I|}\|F_{S,I}\|_w .
\end{aligned}
\end{equation}
Only actual supports impose exclusion. Let $\star$ denote the ordered product on disjoint supports with both sets of labels united, zero on intersections. Since both counting covers contain $o_*$, $\|F\star G\|_*\le\|F\|_*\|G\|_*$.

Mark one input and collect all components meeting it as in \eqref{e:mark-push}, obtaining $P_\circ F$. Enlarge a marked input in the central square of radius $LQ/4$ to the output square $C_*$ of radius $Q$ on both sheets, keeping only retained sites. Use \eqref{e:shortcover} for the other inputs. Do this before testing intersections. Write $\mathcal U_c$ for the single label $(C_*,\varnothing)$ and $\mathcal U_v$ for the remaining labels in the space with norm \eqref{e:tipnorm}. The center output with no extra label uses the final protection $\chi_{C_*}$. Call the resulting conditional average on $\mathcal U_c$ $T^{\rm ord}$.

\begin{proposition}\label{p:tipT}
For small fixed $a>0$, $b'$ between the two omission weights and a possibly smaller $\eta>0$, the exact marked transfer relative to $K^\circ$ satisfies
\begin{equation}\label{e:tipT}
\begin{aligned}
T_*F&=(P_\circ F)\star\exp_\star r,\qquad
\exp_\star r=\sum_{j\ge0}r^{\star j}/j!,\\
\|r\|_*+\|T_{cc}-T^{\rm ord}\|+\|T_{vc}\|&=O_*(u^\eta),\qquad
\|T_{vv}\|\le 1/3,\quad\|T_{cv}\|+\|T_*\|\le C_L,\\
\|T_*(\id-P_m)\|&\le C_L\ee^{-c m},\qquad
P_m=\id_{\{N_*(S)\le m\}} .
\end{aligned}
\end{equation}
\end{proposition}
\begin{proof}
The shortened walk of \eqref{e:shortcover} can skirt the omitted square at a fixed extra cost per passage. Equivalently, take consecutive points at arclength $LQ/4$ in fine units. Their rounded images have mutual distances at most $Q/4+C_{h_0}$ in the cone, with at most $C_{h_0}$ extra distance to bypass the core. Hence the same cover estimate holds for $N_*$. The proof of \eqref{e:tree-output}, with \eqref{e:tipforce} and \eqref{e:tipdiv}, gives the local sum. For an output at distance $s>C'Q$, terms whose covering walks, including all input and comparison paths, have total coarse length $<cs$ occur unchanged in $\Psi(K_\infty)-K_\infty=0$. All other terms can pay $\ee^{-c's/Q}$ from the spare support exponent. In particular, for $a$ small,
\[
N_*(S)\le N_Q(S)+C(1+s/Q),\qquad
\|r\|_*\le C_L R^k u^{\eta_0}
\sum_{j\ge0}(1+j)\ee^{-c' j/(2Q)}
\le C'_L R^k Q^2 u^{\eta_0}.
\]
Here one can decrease $\eta_0$ to retain a fraction of each small factor. More precisely, test both the sum $m_1$ of covering numbers of enlarged outputs and the sum $m_2$ for fine inputs. If $Qm_1+Qm_2/L<cs$, the whole configuration fits in the common chart. Pair these terms first, applying the plane equation after collecting its coefficients on each actual support. The unpaired terms use the spare weight in at least one of the two sums. This leaves the estimate valid with a slightly larger $a_+>a$.

The other output components have background $K^\circ+r$. Expand them according to the chosen $r$'s. For each unordered collection of $j$ disjoint $r$'s the $j!$ orderings have the same sign since $r$ is even. An intersection with $P_\circ F$ is forbidden. This proves the first line of \eqref{e:tipT}, including the $r$'s disjoint from the marked output, which now travel with that output. For an unmarked density one may mark the background component occupying $o_*$, or the single-site unit there if no component occupies it. Each term is counted once by this rule.

At two steps the identity reads, with $P_i,r_i$ the marked map and the newly formed difference at step $i$,
\[
\sum_{j,k\ge0}\frac1{j!\,k!}\,
P_1\big((P_0 F)\star r_0^{\star j}\big)\star r_1^{\star k}.
\]
The first set of differences stays inside one joint input of $P_1$. Inserting it again as a background would replace $\exp_\star r_0$ by $\exp_\star(2r_0)$.

Write $P^0$ for the term without omissions or other labels. The Wick bound in \eqref{e:odd-total} and the normalized ordinary marginal contract the coefficient norm before support weights, so $P^0_{vc}=0$, $\|T^{\rm ord}\|\le1$. For an input with $n=N_*(S)$, its enlarged output has $n_0\le A+Bn/L$. A noncentral output of $P^0$ requires a point outside the square of radius $LQ/4$, hence $n\ge c_0 L$ by a chain from $o_*$. Choose $a_+ B/L\le a/2$. Then
\[
\ee^{a_+n_0-an}\le\ee^{a_+ A-an/2},\qquad
\|P^0_{vv}\|\le\ee^{a_+ A-a c_0L/2}\le\tfrac14,\quad
\|P^0_{cv}\|\le\ee^{a_+ A}.
\]
Let $\delta=C_LR^k u^\eta$ bound the sum of trees meeting any one output ball. By \eqref{e:tree-output} the first generation meeting the enlarged input costs at most $\sum_{j\ge1}(n_0\delta)^j/j!$. For an omitted input use $\ee^{-cR^2}$ even with no other label. Summing by input columns gives
\begin{align*}
\|(P_\circ-P^0)(1-P_m)\|_{a\to a_+}
&\le C_L R^k\sup_{n>m}
(1+n)^k\ee^{a_+ A-an/2+n_0\delta}
(n_0\delta+\ee^{-cR^2})\\
&\le C_L'R^{k'} u^\eta\ee^{-am/4}.
\end{align*}
Indeed $B\delta/L\le a/8$ and $(1+n)^{k+1}\le C\ee^{an/8}$. Since $\|\exp_\star r-1\|_{a_+}\le \|r\|_{a_+}\ee^{\|r\|_{a_+}}$, we obtain \eqref{e:tipT} also with the stronger output weight in the tail bound. The difference from $P^0$ costs less than $1/12$ in the original norm for small $u$.

\end{proof}

\subsection{The common scalar at the tip}
Let $D=2n=\dim_{\R} M$, $j=\lceil\log(1/u)\rceil$, $v_L=\log L/(4\pi)$ and $s=jv_Lu^2$. Use probability volume on $M$. In the following argument the target group has not been averaged. The function space $\mathcal X$ consists of bounded Borel functions with the pointwise supremum norm.

Write $\widetilde H_b=S_b^{-1}B_b\Gamma_b$ and $H_1=\widetilde H_1=\id$. Conditioning twice and using mask composition gives
\begin{equation}\label{e:tipcompose}
H_{ab}=H_bH_a,\qquad
\Gamma_{L^k}=\sum_{i=0}^{k-1} H_{L^i}\Gamma_L\widetilde H_{L^i}.
\end{equation}
Indeed the conditional mean on the intermediate layer is $H_a y$ and its covariance $\Gamma_a$, giving $\Gamma_b+H_b\Gamma_a\widetilde H_b$ on the finest layer. By \eqref{e:tipmeans} the two outer absolute sums at level $i$ are bounded by $C$ for scalars and $CL^{-i/4}$ for spinors. Thus
\[
|\Gamma_{L^k,0}(x,y)|\le Ck,\qquad
\big|\det(\Gamma_{L^k,{\rm f}}(x_i,y_l))_{i,l=1}^a\big|\le C^a .
\]
For the determinant take the Hilbert direct sum over layers of the rows and columns in \eqref{e:tipcompose}. Their squared norms are bounded by $C\sum_{i\ge0}L^{-i/2}$. Absorb $\Gamma_L$ on one side and apply the Gram inequality.

\begin{lemma}[Variance at a branch point]\label{l:tipvar}
On the single cone, for every fixed $b=L^k$, $k\ge1$, the full scalar conditional law satisfies
\begin{equation}\label{e:tipvar}
pH_{b,0}=p,\qquad p\Gamma_{b,0}p^*=\frac{\log b}{4\pi}=k v_L .
\end{equation}
\end{lemma}
\begin{proof}
Work with one real component in coarse coordinates. Write $D_c$ for the Dirichlet operator of the whole cone and $\mathcal V$ for its form domain. Set $W_1=W,\ \kappa=\kappa_0$ and
\[
R_i=(D_c+\kappa^{-1}W_i^*W_i)^{-1},\qquad E_i=R_i\kappa^{-1}W_i^*
\quad(i=1,b).
\]
The inverses act from $\mathcal V'$ to $\mathcal V$ by \eqref{e:tipinputs} and dilation. For $S v(z)=v(bz)$, invariance of the form and $W_b S=W$ give $R_b=S R_1 S^*,\ E_b=S E_1$, with $S^*$ acting on the dual. Retain a source $f\in\mathcal V'$ in the equations proving \eqref{e:tipelim},
\[
D_c v=\kappa^{-1}W_b^*(x-W_bv)+f,\qquad
\kappa^{-1}(x-W_bv)=B_b^* S_b^{-1}(y-B_bx).
\]
Eliminating $x$ uses $S_b+\kappa B_b B_b^*=\kappa\id$. Eliminating $v$ uses the symmetry of $R_b$. The two solutions are
\[
\begin{aligned}
v&=E_1 y+R_1 f,\\
v&=E_b x+R_b f,\qquad x=H_{b,0}y+\Gamma_{b,0} E_b^* f .
\end{aligned}
\]
Equating the coefficients of $y$ and $f$ gives
\begin{equation}\label{e:tipincrement}
E_b H_{b,0}=E_1,\qquad E_b\Gamma_{b,0} E_b^*=R_1-R_b .
\end{equation}

Choose $0<a<ba<r_0$ so that all coarse splines vanish on $|z|\le r_0$. For $r=a,ba$ use the bounded trace functional
\[
c_r(v)=\frac{1}{4\pi}\int_0^{4\pi} v(r,\theta)\,\dd\theta,\qquad
c_a E_b=c_{ba}E_1=c_a E_1=p.
\]
The equalities follow from $S^*c_a=c_{ba}$ and the harmonic mean value formula on the full $w$-disc, $z=w^2$. Point evaluation on $\mathcal V$ is not continuous. Apply \eqref{e:tipincrement} to $c_a$, identifying the two functionals with their transposes in the real pairing. This proves the mean identity and gives
\[
p\Gamma_{b,0}p^*=c_a R_1 c_a-c_{ba} R_1 c_{ba}
=(c_a+c_{ba})R_1(c_a-c_{ba}).
\]
With $r=|z|$, put
\[
g(r)=\frac{1}{4\pi}\log\frac{ba}{\min(ba,\max(a,r))}.
\]
It is constant at the tip, vanishes for $r\ge ba$ and satisfies $Wg=0$. Integrating first on smooth tests and then by trace continuity,
\[
\begin{aligned}
\langle R_1^{-1}g,\psi\rangle
&=-\frac{1}{4\pi}\int_0^{4\pi}\!\int_a^{ba}
\partial_r\psi\,\dd r\,\dd\theta
=(c_a-c_{ba})(\psi),\\
p\Gamma_{b,0}p^*&=(c_a+c_{ba})g=\frac{\log b}{4\pi}.
\end{aligned}
\]
This calculation precedes any truncation of the kernels.
\end{proof}

The row need not be positive. By \eqref{e:decaytip} and \eqref{e:tipmeans} its restriction $p'$ to radius $Q/3$ has sum $m_Q=1+O(\ee^{-cQ})>1/2$. Thus, for $1\le k\le2j$,
\begin{equation}\label{e:tipshort}
\begin{aligned}
p_Q&=p'/m_Q,\qquad p_Q\mathbf1=1,\qquad
\|p_Q\|_1\le C,\qquad \|p_Q-p\|_1\le C\ee^{-cQ},\\
|p_Q\Gamma_{b,0}p_Q^*-k v_L|
&\le Ck\|p_Q-p\|_1(\|p_Q\|_1+\|p\|_1)
\le C'k\ee^{-cQ},\qquad b=L^k .
\end{aligned}
\end{equation}
Here we changed the two rows in turn, using the entry bound after \eqref{e:tipcompose}. Define
\begin{equation}\label{e:tipJ}
q(y)=\pi\Big(\sum_i p_Q(i)y_i\Big),\qquad
(Jf)(y)=\chi_{C_*}(y)f(q(y))\in\mathcal U_c .
\end{equation}
Define the product to be zero where $\chi_{C_*}=0$. Otherwise all points on both sheets lie within $CuQR$ of one point of $M$, by paths inside the square along the rim of the hole. The same is true of their signed sum in \eqref{e:tipJ} by \eqref{e:tipshort}, so it lies in the tube. For $x=q(y)$ let $N=Q_{\rm n}(x),\ \Pi=\id-N$, and $Y_0=(y-x)/u$, extended by zero. Then
\[
\Pi p_QY_0=0,\qquad \|Y_0\|_\infty\le CQR,\qquad
\|NY_0\|_\infty\le CR+Cu Q^2R^2 .
\]
The first identity uses nearest projection, the last bound uses $Dn(x)=N$.

In the scaled field centered at any fixed $x\in M$, the frozen ordinary conditional mean and covariance on the cone are
\begin{equation}\label{e:tipfull}
\begin{aligned}
m_{b,x}&=H_{b,0}\otimes\Pi+B_{b,0}^*\otimes N,\\
C_{b,x}&=\Gamma_{b,0}\otimes\Pi+
\kappa_0(\id-B_{b,0}^* B_{b,0})\otimes N
\ \ge\ \kappa_0(1-b^{-2})\id .
\end{aligned}
\end{equation}
Indeed $K_0\le\kappa_0^{-1}\id$, so inversion in \eqref{e:freeblock} gives
\[
\Gamma_{b,0}\ge(\kappa_0^{-1}\id+B_{b,0}^*S_{b,0}^{-1}B_{b,0})^{-1}
=\kappa_0(\id-B_{b,0}^* B_{b,0}) .
\]
For the ordered odd pair use the two conditional means and the internal covariance on $P(x)$, with the contact formulas on the complement. Let $A_k:\mathcal U_c\to\mathcal X$ evaluate $F(x+u Z)$ by this frozen average at ratio $b=L^k$, zero exterior odd fields and $Z$ centered with covariance $C_{b,x}$. Take the marginal on $C_*$ after inverting on the cone. Extend $F$ by zero outside the field balls, leaving the measure unchanged.

\begin{lemma}\label{l:tipheatcomp}
With $U=T^{\rm ord}$ and $M_t=\ee^{-t\Delta_M}$, there is a $\delta>0$ such that
\begin{equation}\label{e:tipheatcomp}
\begin{aligned}
\max_{1\le k\le2j}(\|U^k\|+\|A_k\|)&\le C,\qquad
\|\nabla^l A_j\|\le C_l q^{C_l}u^{-l},\\
\|U^j-JA_j\|+\|A_jJ-M_{s/2}\|&\le u^\delta .
\end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
We give the argument for pointwise bounded Borel input. Use the coefficient norm in \eqref{e:acts} without its constant support weight on $\mathcal U_c$. First take the full cone and the completion in the absolute weighted sum of ordered odd coefficients. In the initial choice of $w_0,w$, include the Gram bounds after \eqref{e:tipcompose} and the contact kernels, with $w_0/w\le1/4$. Denote the two exterior coefficient sums per leg, maximized over the input generators, by a common upper bound $\sigma$. They satisfy $\sigma\le1/2$ for all the complete frozen steps by \eqref{e:tipmeans}, and for a protected actual step by \eqref{e:oddhalf} and Section~\ref{s:oneodd} with the cone estimates. A Wick map $\mathcal W$ on a unit monomial $\Theta$ of degree $d$ satisfies
\begin{align}
w^{-d}\|\mathcal W\Theta\|_w
&\le\sum_{h=0}^d\binom dh \sigma^h(w_0/w)^{d-h}
\le\rho^d,\qquad \rho=3/4,\nonumber\\
w^{-d}\|\dot{\mathcal W}\Theta\|_w
&\le d\,\sigma_\Delta\rho^{d-1}
+d(d-1)w^{-2}\delta_\Gamma\rho^{d-2}.\label{e:tipodd}
\end{align}
For the second inequality interpolate the two one-step substitutions and pairings linearly. Here $\sigma_\Delta$ bounds the absolute sums for the differences of the two exterior maps and $\delta_\Gamma$ bounds individual pairing differences. Designate one exterior leg or remove one row and one column by \eqref{e:minor}. The other internal legs still form a single minor. Convexity bounds the one-step pairing norms by $w_0^2$. The right side is at most $C_w(\sigma_\Delta+\delta_\Gamma)$ uniformly in $d$.

In the complete frozen composition the two exterior means compose in reverse orders and internal pairings add as in \eqref{e:tipcompose}. This follows first for finite sums by expanding the ordered pairings, then by the absolute exterior sums and bounded pairings. The ordinary fields have a joint law by the countable Gaussian construction with independent innovations,
\[
Y_{i+1}=m_{L,x}Y_i+\xi_{i+1},\qquad
\xi_{i+1}\sim\mathcal N(0,C_{L,x}).
\]
The sums converge in second moment at every fixed site by the uniform row sums and bounded second moments at each finite step for bounded $Y_0$. Retain both exterior fields until all frozen steps have composed. These bounds and Proposition~\ref{p:tipT} give the first bound on $U^k,A_k$.

For $A_j$ differentiate the ambient density $\varphi_x$ at fixed physical argument $z$. In \eqref{e:density-interp} use $m=x\mathbf1,\ C=C_{b,x}|_{C_*\times C_*}$, $v=(z-m)/u$. For $l\ge1$,
\begin{align*}
\partial\log\varphi_x
&=u^{-1}\ip{\partial m}{C^{-1}v}
+\tfrac12\ip v{C^{-1}(\partial C) C^{-1}v}
-\tfrac12\tr(C^{-1}\partial C),\\
\|C^{-1}\|&\le C_L,\quad \|\partial^l C\|\le C_l Q^2 j,\quad
\|\partial^l m\|\le C_l Q,\qquad
\int|\partial^l\varphi_x|\le C_l u^{-l}(1+Q+j)^{C_l}.
\end{align*}
Indeed $\partial^l\varphi_x/\varphi_x$ is a polynomial of degree at most $2l$ in $v$. Each derivative contributes at most one $u^{-1}$ and each coordinate variance is $O(j)$. At fixed $u$ a wider Gaussian times a polynomial dominates locally. For an odd minor of size $r$, \eqref{e:minor} costs $C_l(1+r)^{2l} w_0^{2r}$ since the individual differentiated entries are bounded. Divide by $w^{2r}$. This proves the derivative bound without differentiating $F$.

Fix $y$ with $\chi=\chi_{C_*}(y)>0$ and use $x=q(y)$ throughout. Put $d_*(z)=d(z,C_*)$ on the continuous cone. Scaling a nearest point of $C_*$ by $1/L$ and rounding to a retained site gives
\[
d_*(z)\le d(z,i/L)+L^{-1}d_*(i)+C_{h_0}.
\]
For a sufficiently small $\alpha>0$ write $|Y|_*=\sup_z\ee^{-\alpha d_*(z)}|Y_z|$ and $\mathfrak M_i=1+|Y_i|_*$. A step succeeds if $|\xi_{i+1}|_*\le\epsilon_0 R$. By summing in rings and using \eqref{e:tipmeans},
\begin{align*}
\Pr(|\xi_{i+1}|_*>\epsilon_0 R\mid Y_0,\ldots,Y_i)
&\le C_L\sum_{r\ge0}(1+Q+r)^2
\exp(-c_L\epsilon_0^2 R^2\ee^{2\alpha r})
\le C_L' Q^2\ee^{-c_L'R^2},\\
\mathfrak M_{i+1}&\le C_L(\mathfrak M_i+R)
\quad\text{on success}.
\end{align*}
Thus along successful paths $\mathfrak M_i\le (C_L+2)^{i+1}(1+CQR)$ for $i\le2j$. In this proof $O_\infty$ denotes $O_{L,p}(u^p)$ for every fixed $p>0$, so that $\ee^{-c_L Q}\mathfrak M_i=O_\infty$.

Inside the square of radius $2Q/3$ we maintain
\begin{equation}\label{e:tipgood}
\sup |Y_i|\le a_i'=C_1(1+i)QR,\qquad
\sup (|\nabla_\Lambda Y_i|+|NY_i|)\le C_2R .
\end{equation}
The initial estimates follow from \eqref{e:tipJ} and the protection. For $k\in C_*$, $z=b(k)$ has radius at most $Q/L+C_{h_0}$. Join each point $z'$ of the inner square to $z$ there by a path of length $C(1+d(z,z'))$, detouring along the rim as needed. In $H_{L,0}$ subtract $\Pi Y_i(z)$ using reproduction of constants. In $\nabla_\Lambda H_{L,0}$ use the same subtraction and the zero row sum. The rows outside the inner square cost $O_\infty$ by the weighted bound. Since $B_{L,0}^*$ has absolute row sum at most $L^{-2}$, the mean $m=m_{L,x}Y_i$ satisfies throughout $C_*$
\[
|m(k)-\Pi Y_i(z)|\le CC_2R+O_\infty,\qquad
|\nabla_\Lambda m(k)|+|Nm(k)|\le CC_2R L^{-1/2}+O_\infty .
\]
Fix $C_2$ for the initial bound, then take $L$ large, $\epsilon_0$ small and $C_1$ large. The next displacement is bounded by $a_i'+CC_2R+\epsilon_0 R+O_\infty\le a_{i+1}'$. The gradient and normal bounds become as small a fixed multiple of $R$ as needed. Passing to the tube normal costs at most $Cu(a_{i+1}')^2=o(R)$ in scaled units. Thus on success all new fields in $C_*$ lie inside their balls and their joint protection equals one.

We compare one step on a successful history. The data of \eqref{e:finiteG} at the fine sites of $C_*$ only use coarse sites within radius
\[
Q/L+C_{h_0}+C_L(1+n_{\rm prec})(1+m_{\rm cut})
\le Q/L+C_{h_0}+Q/100<2Q/3 .
\]
Here $n_{\rm prec}$ bounds the degrees in \eqref{e:finiteG} and we use its radius convention. Extend the actual projections by the fixed ones outside this region. This leaves the short polynomial unchanged on all required entries. Write $y_i=x+uY_i,\ Y_i'=(y_i/d_u-x)/u,\ v=n(y_i/d_u)/u$ on the region, and let $H^\circ$ be the truncated row with restored sum. With $B=B_{L,0}$ the ordinary mean $m^\circ$ of the actual step satisfies by \eqref{e:normalcent} with no omissions
\begin{align*}
m^\circ-m&=H^\circ(Y_i'-Y_i)+(B^*-H^\circ)(v-NY_i)
+(H^\circ-H_{L,0})\Pi Y_i,\\
|Y_i'-Y_i|&\le C/(uM_u),\qquad
|v-NY_i|\le C\big((uM_u)^{-1}+u(a_i')^2\big),\\
\|m^\circ-m\|_{\ell^2(C_*)}&\le C_L Q u(a_i')^2+O_\infty .
\end{align*}
In the last term of the first line use the exponential tail times $\mathfrak M_i$. All other terms read only the indicated region. The extended projections differ by $O(u a_i'+M_u^{-1})$ from the fixed ones. In the weighted norm of \eqref{e:powerbound}, the resulting full precision difference, including truncation, is therefore at most $C_L(u a_i'+\ee^{-c_L q^3}+M_u^{-1})$. Use
\[
\Gamma^\circ-A^{-1}
=(A^\circ)^{-1}(A-A^\circ) A^{-1}-(A^\circ)^{-1}F^\circ ,
\qquad |F^\circ|_a\le C_L\ee^{-c_Lq^3}
\]
before restriction. Here $A$ is the full frozen precision and $\Gamma^\circ,F^\circ$ are given by \eqref{e:finiteG} for the extended truncated precision $A^\circ$. Thus the ordinary marginal covariance difference has Hilbert--Schmidt norm at most $C_L Q u a_i'+O_\infty$ by summing the squared row bounds. Both ordinary marginals dominate $g\id$ for fixed $g>0$ by \eqref{e:tipfull} and this estimate. For the odd pair use the same identity and multiply by the corresponding observation kernels on either side, also restoring their tails. This gives $\sigma_\Delta+\delta_\Gamma\le C_Lu a_i'+O_\infty$ in \eqref{e:tipodd}.

For two ordinary laws with this lower bound, \eqref{e:density-interp} gives along the straight segment of means and covariances
\begin{align*}
\int |\partial_\theta\log\varphi_\theta|^2\varphi_\theta
&=\|C_\theta^{-1/2}\Delta m\|^2+
\tfrac12\|C_\theta^{-1/2}\Delta C\, C_\theta^{-1/2}\|_{\rm HS}^2,\\
\|\varphi_1-\varphi_0\|_1
&\le g^{-1/2}\|\Delta m\|+2^{-1/2}g^{-1}\|\Delta C\|_{\rm HS}.
\end{align*}
The first identity uses orthogonality of the linear and centered quadratic terms and the variance $2$ of a standard normal square. For the second integrate Cauchy--Schwarz along the segment. Use the actual odd map on the density difference and the difference of odd maps on the frozen density. By \eqref{e:tipodd} their total cost on any unit input supported on $C_*$ is bounded by
\[
C_Lu (1+i)^2 Q^3R^2+O_\infty .
\]

For clarity let $V$ denote the full frozen step at $x$, $W$ the actual step without its initial protection, and $g_r(Y)=(U^r F)(x+uY|_{C_*})$ with zero extension. On a successful history, $i\ge1$, the identity at $Y_i$ is
\[
g_r-V^r g_0=(W-V)g_{r-1}+V(g_{r-1}-V^{r-1}g_0),\qquad r\ge1 .
\]
At $i=0$ the left side is $g_j-\chi V^j g_0$ and the right side has an overall factor $\chi$, with $r=j$. This follows by retaining the factor in $U$, without division. Thus a one-step difference always acts on the actual central function. Stop at the first failure, where the remaining difference costs at most $2\|F\|_w$. Iteration, with initial exterior odd variables outside $C_*$ set to zero at the end, gives for $b=L^j$
\[
\|(U^jF)(y)-\chi(V^j g_0)(Y_0)\|_w
\le\big(C_L u j^3 Q^3R^2+O_\infty\big)\|F\|_w .
\]

For $e=0,1/2$ the complete mask $B_{b,e}(z,k)$ vanishes at every fine $k\in C_*$, since a nonzero entry would require $|k|_\infty\ge bh_0-m_{\rm spl}(b-1)>Q$. Thus the direct exterior normal mean is zero, while its internal covariance is $\kappa_0\id$. The same holds for the odd complement with $\kappa_{1/2}$. By $\Pi p_QY_0=0$, \eqref{e:tipmeans} and \eqref{e:tipshort},
\begin{align*}
(m_{b,x}Y_0)_k
&=\big(H_{b,0}(k,\cdot)-p+p-p_Q\big)\Pi Y_0 ,\\
\|m_{b,x}Y_0\|_{\ell^2(C_*)}
&\le C Q^2 R\big((1+Q)^{1/2}b^{-1/2}+\ee^{-cQ}\big).
\end{align*}
Remove this mean by the density bound. Scale the two exterior odd substitutions from one to zero, retaining every internal pairing. The first term of \eqref{e:tipodd} with $\sigma_\Delta\le C b^{-1/4}$ applies by the full Gram bound. What remains is $\chi(A_j F)(x)$. For $\chi=0$ both original outputs vanish. Since $b\ge u^{-\log L}$, we get the claimed bound for $U^j-JA_j$ with any $0<\delta<\min(1,(\log L)/4)$ after reducing $u$.

It remains to identify $A_j J$. For $Z$ as in \eqref{e:tipfull}, all field balls and protections are inactive on $\max_{C_*}|Z|\le\epsilon_0 R$. Its complement has probability at most $C Q^2\ee^{-cR^2/j}$. Remove the restrictions at this cost, extending $\pi$ measurably outside the tube. In the original unconditioned law
\begin{align*}
X=\Pi p_Q Z&\sim\mathcal N(0,\sigma^2\id_{T_xM}),\qquad
\sigma^2=j v_L(1+O_L(\ee^{-cQ})),\\
Y=Np_Q Z&\sim\mathcal N(0,\kappa_0\|p_Q\|_2^2\id_{N_xM}),
\qquad X,\ Y\ \text{independent}.
\end{align*}
This uses \eqref{e:tipshort} and the vanishing of the direct mask. At fixed $|Y|\le R$, for $|X|\le2R$ put $h(X)=u^{-1}\exp_x^{-1}\pi(x+u(X+Y))-X$. Taylor's formula gives
\[
|h|\le CuR^2,\qquad \|Dh\|\le CuR,\qquad \|D^2h\|\le Cu .
\]
Use the integration by parts in \eqref{e:IBP} directly in the tangent variable. For $0\le r\le1$, $h_r(X)=X+r h(X)$, take $V_r=(Dh_r)^{-1}h$, so $Dh_r V_r=\partial_r h_r$. Then $|V_r|\le Cu R^2,\ \|D V_r\|\le CuR$. For a smooth cutoff $\eta$ equal to one up to $R$, supported inside $2R$, with $|D\eta|\le C/R$, and $g_v$ the centered tangent Gaussian density of variance $v$,
\begin{align*}
\frac{\dd}{\dd r}\int f(\exp_x(u h_r))\,\eta g_{\sigma^2}
&=-\int f(\exp_x(u h_r))\operatorname{div}(\eta g_{\sigma^2} V_r),\\
\|\operatorname{div}(\eta g_{\sigma^2} V_r)\|_1
&\le C_L(uR+uR^3/j),\qquad
\|v\partial_v g_v\|_1\le\sqrt{D/2}.
\end{align*}
The last bound follows from $2v\partial_v\log g_v=|X|^2/v-D$. Integrate in $r$ for smooth $f$, remove the two tails and integrate in log variance from $u^2\sigma^2$ to $s$. For $G_s f(x)=\int f(\exp_x W)g_s(W)\dd W$ we obtain
\[
\|A_j J-G_s\|\le C_L(uR+uR^3/j+Q^2\ee^{-cR^2/j}+\ee^{-cQ}).
\]
The norm is valid on all of $\mathcal X$, since each row is a difference of finite regular measures and smooth tests are dense in $C(M)$.

For completeness, write $\dd\operatorname{vol}(\exp_x W)=J_x(W)\dd W,\ A=J_x^{-1/2}$, $r=|W|$. With a smooth radial cutoff $\eta_0$ equal to one near zero and supported below the injectivity radius, take relative to probability volume
\begin{align*}
K_t(x,\exp_x W)&=\operatorname{Vol}(M)\eta_0 A\, g_{2t}(W),\\
\frac{(\partial_t+\Delta_y)K_t}{\operatorname{Vol}(M)}
&=g_{2t}\Delta_y(\eta_0 A)+\frac r t g_{2t}\eta_0'A ,
\end{align*}
extending by zero. Indeed $2\partial_r A+A\partial_r\log J_x=0$. The last row has bounded integral in absolute value since $\eta_0'$ vanishes near zero. As $K_t$ tends weakly to the point mass, integration of $\partial_t(K_t M_{\tau-t})$ first on smooth tests gives
\[
\|K_\tau-M_\tau\|\le C\tau,\qquad
\|K_\tau-G_{2\tau}\|\le C\int |W|^2g_{2\tau}(W)\dd W+C\ee^{-c/\tau}
\le C'\tau .
\]
Here $J_x^{1/2}=1+O(r^2)$, and the same measure argument gives both bounds on $\mathcal X$. Take $\tau=s/2$.
\end{proof}

\subsection{The spectral radius before target averaging}
Write $\pi_d,\iota_d$ for the projections and inclusions of the two summands, $d=c,v$. Denote \eqref{e:tipJ} by $J_c$ and set $J=\iota_c J_c$. Put
\begin{equation}\label{e:tipAE}
\mathcal A=A_j\pi_c T_*^j,\qquad E=T_*^{2j}-J\mathcal A .
\end{equation}
For some $0<\epsilon<1$,
\begin{equation}\label{e:twotip}
\|\mathcal A\|+\|J\|\le C,\qquad
\|E\|+\|\mathcal A J-M_s\|\le u^\epsilon .
\end{equation}
To see this, retain the entire return $B=T_{cv}$ and set $V=T_{vv}$. By \eqref{e:tipT}
\begin{align*}
T^0&=\begin{pmatrix} U&B\\0&V\end{pmatrix},
& \rho&=\|T_*-T^0\|=O_*(u^\eta),\\
(T^0)^m&=\begin{pmatrix}U^m&B_m\\0&V^m\end{pmatrix},
&B_m&=\sum_{i=0}^{m-1}U^{m-1-i}BV^i .
\end{align*}
The formula follows from $B_{m+1}=U B_m+B V^m$. Hence $\sup_m\|(T^0)^m\|\le K=1+\|B\|\sum_{i\ge0}3^{-i}$. Grouping words with $h$ differences into $h+1$ triangular powers gives, for $0\le m\le2j$,
\begin{align*}
\|T_*^m-(T^0)^m\|
&\le K\sum_{h=1}^m\binom mh(K\rho)^h\le mK^2\rho\,\ee^{mK\rho},\\
C_j=\pi_c T_*^j&=U^j\pi_c+B_j\pi_v+O_L(j\rho),\qquad
\|W_j\|=\|\pi_v T_*^j\|\le 3^{-j}+O_L(j\rho).
\end{align*}
Here $W_j=\pi_v T_*^j$. In particular $C_j$ includes returns at the very first step. Insert the identity between the two sets of $j$ steps. With $K_X=A_jJ_c,\ E_X=K_X-M_{s/2}$, we get
\begin{equation}\label{e:tipreturn}
\begin{aligned}
E={}&(T_*^j\iota_c-\iota_c U^j)C_j
+\iota_c(U^j-J_c A_j)C_j+T_*^j\iota_v W_j,\\
\mathcal A J-M_s={}&A_j(C_j\iota_c-U^j)J_c
+A_j(U^j-J_c A_j)J_c+E_X K_X+M_{s/2}E_X .
\end{aligned}
\end{equation}
As $(T^0)^j\iota_c=\iota_c U^j$, the two norms are bounded by $C_L(j\rho+u^\delta+3^{-j})$ and $C_L(j\rho+u^\delta)$, respectively. Take $0<\epsilon<\min(\delta,\eta,\log 3)$. The factor $\omega_u$ per tip remains outside the transfer.

\begin{proposition}\label{p:tiprad}
Put $\theta=\epsilon/(4D+16)$ and $p_0=\lceil u^{-\theta}\rceil$. The maximum modulus of the spectrum of $T_*$ is attained by an eigenvalue. For any such eigenvalue $\lambda$, let $\mu=\lambda^{2j}$ and $\alpha=\omega_u\lambda$. Then
\begin{equation}\label{e:tiprad}
(1+p_0^{-1/2})^{-1/2}\le|\mu|\le1+Cu^\epsilon,\qquad
\|(T_*/\lambda)^m\|\le C_u(1+m)^{b_u}.
\end{equation}
Every vector in $V_\lambda=\ker(T_*-\lambda)$ has vector charge zero, is even and is invariant under the lifted lattice rotations and sheet changes fixing the tip.
\end{proposition}
\begin{proof}
The positive heat time occurs in the middle of the square. For $P_*=T_*^{2j}$,
\[
P_*^2-J M_s\mathcal A=E P_*+J\mathcal A E+
J(\mathcal A J-M_s)\mathcal A .
\]
Let $K_0'=b_0\log(1/u)/s$ for a sufficiently large $b_0$, $Q_0=\id_{[0,K_0']}(\Delta_M)M_s$, $W_0=\im Q_0$, $d_0=\dim W_0$. Give $W_0$ the supremum norm. The heat kernel bound yields
\begin{align*}
d_0&\le \ee\,\Tr M_{1/K_0'}\le C u^{-D},\\
\|M_s-Q_0\|_{\infty\to\infty}
&\le\|M_{s/2}\|_{2\to\infty}\ee^{-sK_0'/2}\le C s^{-D/4}\ee^{-sK_0'/2}\le u^\epsilon,\\
R_0&=T_*^{4j}-J Q_0\mathcal A,\qquad
\|R_0\|\le C(\|E\|+\|\mathcal A J-M_s\|+\|M_s-Q_0\|)\le Cu^\epsilon .
\end{align*}

In $|z|\le2$ put
\[
B(z)=Q_0\mathcal A(\id-zR_0)^{-1}J|_{W_0},\qquad d(z)=\det_{W_0}(\id-zB(z)).
\]
Factor off $\id-zR_0$ and apply $(\id-XY)^{-1}=\id+X(\id-YX)^{-1}Y$ in both directions. Thus $\id-zT_*^{4j}$ fails to be invertible exactly at the zeros of $d$. In the sum of coefficient norms,
\[
\|B(0)-M_{2s}|_{W_0}\|+\sum_{a\ge1}\|[z^a]B(z)\|\le C u^\epsilon ,
\]
since $Q_0 M_s|_{W_0}=M_{2s}|_{W_0}$ and $\|Q_0\|\le1+u^\epsilon$.
For the bound on the disk used below, take $u$ small enough that
$\|R_0\|\le1/4$. The Neumann series gives
\[
 \sum_{a\ge1}2^a\|[z^a]B(z)\|
 \le\|Q_0\mathcal A\|\,\|J\|\,
       \frac{2\|R_0\|}{1-2\|R_0\|}=O(u^\epsilon).
\]
Thus $\|B(z)-M_{2s}|_{W_0}\|\le C u^\epsilon$ throughout $|z|\le2$.

Write $p=p_0$ in this calculation. Expanding at zero and using $|\Tr B|\le d_0\|B\|$ gives
\begin{align*}
[z^p]\log d(z)&=-\sum_{m=1}^p m^{-1}[z^{p-m}]\Tr B(z)^m,\\
\left|[z^p]\log d(z)+p^{-1}\Tr_{W_0} M_{2ps}\right|
&\le d_0\sum_{m=1}^p \frac{(1+Cu^\epsilon)^m-1}{m}
\le C d_0 p u^\epsilon .
\end{align*}
The trace bound here uses eigenvalues, hence holds in the chosen norm. Since $ps\to0$,
\[
\Tr_{W_0}M_{2ps}\ge\Tr M_{2ps}-\ee^{-psK_0'}\Tr M_{ps}
\ge c(ps)^{-D/2}.
\]
The ratio of the error to the main term is at most
\[
C d_0 p^2 u^\epsilon (ps)^{D/2}
\le C j^{D/2}u^{\epsilon-(2+D/2)\theta}\to0 .
\]
If $d$ had no zero in $|z|<r=1+p^{-1/2}$, take the logarithm with value zero at zero. Each eigenvalue of $B(z)$ is bounded in modulus by $1+Cu^\epsilon$ there, so $H(z)=Cd_0-\log d(z)$ has positive real part. Integrating the $p$-th Fourier coefficient of $\Re H$ on $|z|=\rho<r$ gives
\[
\tfrac12\rho^p|[z^p]\log d(z)|\le
\int_0^{2\pi}\Re H(\rho\ee^{\ii t})\,\frac{\dd t}{2\pi}=Cd_0 .
\]
Letting $\rho\uparrow r$ contradicts the lower bound since $r^{-p}\le\ee^{-c\sqrt p}$. Conversely $d(z)\ne0$ for $|z|(1+Cu^\epsilon)<1$. Spectral mapping gives the two bounds for $\mu$. In $|z|\le3/2$ the finite matrix inverse above has only finitely many poles, and the corresponding principal parts of $(1-zT_*^{4j})^{-1}$ have finite rank. The associated Riesz spaces are invariant under $T_*$. Since $|\mu|^2\ge(1+p^{-1/2})^{-1}>2/3$, they contain all spectral values of maximum modulus. On their finite sum take Jordan powers, and use the strict spectral gap on its complement for $T_*^{4j}$. The exponent $b_u$ may depend on $u$.

Let $g$ be a lifted lattice rotation, a sheet change fixing the tip, or the common charge rotation $\Psi^\pm\mapsto\ee^{\pm\ii t}\Psi^\pm$. It acts boundedly on the full space. Indeed the rim point $o_*$ is used only in the norm, and moving it in its finite orbit changes the covering number by a bounded amount. The charge rotation preserves each coefficient modulus. Transport of the masks, protections and contractions gives $T_*g=gT_*$, and the central square is preserved. In $A_j$ the frozen evaluation has constant ordinary exterior and zero odd exterior, both fixed by $g$. Hence
\[
\mathcal A g=A_j g\pi_c T_*^j=\mathcal A,\qquad
G=gF-F,\quad F\in V_\lambda
\quad\Longrightarrow\quad
\mu G=T_*^{2j}G=EG .
\]
By \eqref{e:twotip} and \eqref{e:tiprad}, $\|E\|<|\mu|$, so $G=0$. The charge rotation at $t=\pi$ is parity. The target group has not been averaged.
\end{proof}

\subsection{Localization on the target}
Fix a unit $F\in V_\lambda$, write $f=\mathcal A F$, and put
\begin{equation}\label{e:localHB}
\begin{aligned}
H&=(\mu-E)^{-1}J-\mu^{-1}J,& Hf&=F-\mu^{-1}Jf,\\
B&=\mathcal A J-M_s+\mathcal A E(\mu-E)^{-1}J,&
Bf&=(\mu-M_s)f=:g .
\end{aligned}
\end{equation}
Indeed $(\mu-E)F=Jf$ gives the first identity and $\mathcal A T_*^{2j}F=\mu f$ gives the second. Thus $\|H\|+\|B\|\le Cu^\epsilon$ and $c\le\|f\|_\infty\le C$. The norm estimates alone would allow, for example, $B=u^\epsilon\id_{\rm const}\,\mathrm{ev}_y$ with $y$ far from $x$. We need locality of the actual integrations.

In the norm $\|\cdot\|_{*,x,C_1}$ restrict ordinary values on each support to ambient distance $uR^{C_1}$ from $x$. Write
\[
S_b f(x)=\sup_{d(x,y)<b}|f(y)|,\qquad
D_b f(x)=\sup_{d(x,y)<b}|f(y)-f(x)| .
\]

\begin{lemma}\label{l:tiplocal}
For any fixed $C_1$ and $N>D+4$ choose $C_2$ sufficiently large and $b=uR^{C_2}$. Then uniformly over the unit sphere of $V_\lambda$,
\begin{align}
|g(x)|+\|Hf\|_{*,x,C_1}
&\le Cu^\epsilon S_b f(x)+C_N u^N\|f\|_\infty ,\label{e:tiploc}\\
\|f\|_2^2&\ge c s^{D/2},\qquad
\|D_b f\|_2\le C_\gamma u^\gamma\|f\|_2
\quad(0<\gamma<\theta/4).\label{e:tiprel}
\end{align}
\end{lemma}
\begin{proof}
Split $f=f\id_{B(x,b)}+f_{\rm out}$. On the first term use the norms of the two complete differences in \eqref{e:localHB}. For the second only, expand
\[
(\mu-E)^{-1}=\sum_{a=0}^h\mu^{-1-a}E^a+
\mu^{-1-h} E^{h+1}(\mu-E)^{-1},
\qquad (h+1)\epsilon>N+1 .
\]

The remainder costs $C_h u^{(h+1)\epsilon}\|f\|_\infty$. In the other terms expand $E=T_*^{2j}-J\mathcal A$. These words contain $O_h(q)$ single steps and $O_h(1)$ occurrences of $J,A_j,M_s$. Trace a reading from the output back to $f_{\rm out}$. In \eqref{e:tipT} a disjoint $r$ belongs to the marked support but supplies no new reading of $f_{\rm out}$.

We discard terms as follows. For a covering number above $Q$ use \eqref{e:tipT} on an input and the stronger weight on an output. For a tree or path with cost above $Q$ in the counting of \eqref{e:tree-output}, retain the exponential slack there. This costs $C\ee^{-cQ}$. A short truncated row is kept at its actual endpoints, since the truncation error itself has only the exponent $c_L q^3$. For an omission retain the factor $\ee^{-cR^2}$ of \eqref{e:omission} once, including a last $r$ by the stronger omission weight in \eqref{e:tipnorm}. Finally, if an ordinary fluctuation first exceeds $R^2$, reserve one rank-one term in \eqref{e:marginal} to gain $\ee^{-c_L R^4}$. In $A_j$ the variance is $O(j)$, so the loss is bounded by $C Q^2\ee^{-cR^4/j}$. The same tail for displacements above $uR^2$ in $M_s$ follows from the Gaussian heat bound. Even with $CR^k$ per step, the sum discarded is bounded by
\[
C_h q\ee^{C_h q^{3/2}}
(\ee^{-cQ}+\ee^{-cR^2})\|f\|_\infty
\le C_Nu^N\|f\|_\infty .
\]
For an undiscarded step each visited fine site $i$ has $b(i)$ in its enlarged output. The read rows and the paths connecting them to this point lie inside the protection buffers in \eqref{e:shortcover}. Bypassing the fixed hole adds a bounded distance. The length of a path is at most $C Q^k$, since there are at most $Q$ covering balls and each has $O(Q^2)$ sites. On each edge the difference of unscaled arguments $Y_y$ is at most $CuR$. Thus, for a tangential row $h_{iy}$,
\[
\left|\sum_y h_{iy}Y_y-Y_{b(i)}\right|
=\left|\sum_y h_{iy}(Y_y-Y_{b(i)})\right|
\le C u Q^k R \sum_y|h_{iy}|\le C_L u Q^k R .
\]
Normal displacements cost $C_LuR$ by \eqref{e:normalcent}, and the retained fluctuation costs $uR^2$. The field change is applied to the density. Its local shift and the tube projection error satisfy the same bound after increasing the power of $R$. The distance to $x$ consequently changes from $d_0$ to at most $d_0+uR^{C_3}$. The coefficient of $d_0$ is one. For $J$ use $\sum p_Q=1$ and the bounded tube derivative. Only $O_h(1)$ such projections occur. The final distance is at most
\[
C_h(u R^{C_1}+q uR^{C_3})<uR^{C_2}.
\]
Thus none of the retained words reaches $f_{\rm out}$, proving \eqref{e:tiploc}.

By $\mu f=M_s f+g$ and the global bound on $B$,
\[
(|\mu|-Cu^\epsilon)\|f\|_\infty
\le \|M_s f\|_\infty\le C s^{-D/4}\|f\|_2,\qquad
\|f\|_2^2\ge c s^{D/2}.
\]
We iterate until the diffusion length exceeds $b$. Put $m=\lfloor\sqrt{p_0}\rfloor,\ a=\sqrt{ms}$. By \eqref{e:tiprad},
\[
\max_{0\le i\le m}|\mu|^{-i}\le(1+p_0^{-1/2})^{m/2}\le\ee^{1/2},
\quad b/a=O_*(u^{\theta/4}),\quad
f=\mu^{-m}M_{ms}f+\sum_{i=0}^{m-1}\mu^{-1-i}M_{is}g .
\]
For $0<h\le1$ and an integer $k>D/2$, scale Sobolev's inequality to $B(y,h)\subset B(x,b+h)$ for each $y\in B(x,b)$, then integrate over $x$. For $l=0,1$ elliptic regularity and $\sup_{z\ge0}z^r\ee^{-z}<\infty$ give
\[
\begin{aligned}
\|S_b v\|_2^2&\le C(1+b/h)^D\sum_{r=0}^k h^{2r}\|\nabla^r v\|_2^2,\\
h^l\|S_b\nabla^l M_{h^2}v\|_2&\le C(1+b/h)^{D/2}\|v\|_2 .
\end{aligned}
\]
At $i=0$, use \eqref{e:tiploc}. Since $B(y,b)\subset B(x,3b)$ for $y\in B(x,2b)$,
\[
\begin{aligned}
S_{2b} f(x)^2&\le C b^{-D}\int_{B(x,3b)}|S_b f|^2,\qquad
\|S_{2b} f\|_2\le C\|S_b f\|_2,\\
\|S_b g\|_2&\le Cu^\epsilon\|S_{2b} f\|_2+
C_Nu^Ns^{-D/4}\|f\|_2\le C'u^\epsilon\|S_b f\|_2 .
\end{aligned}
\]
Integrate the gradient of $M_{ms}f$ along minimizing geodesics. In the other terms use $D_b v\le 2S_b v$ with $h=\sqrt{is}$ for $i\ge1$. As $b/\sqrt s=O_*(1)$,
\[
\begin{aligned}
\|D_b f\|_2
&\le C b\|S_b\nabla M_{ms}f\|_2+
C m(1+b/\sqrt s)^{D/2}\|S_b g\|_2\\
&\le C(b/a)\|f\|_2+
O_*(u^{\epsilon-\theta/2})(\|f\|_2+\|D_b f\|_2).
\end{aligned}
\]
Since $\epsilon-\theta/2>\theta/4$, absorption proves \eqref{e:tiprel}.
\end{proof}

\subsection{The determinant for the reflected pair}
Take the base torus of size $P\times4P$, antiperiodic in both directions, with trivial target transport. Join the two sheets along the segment from $(0,-P)$ to $(0,P)$, with $P$ from \eqref{e:physicalscales}. Denote reflection in time, including conjugation, spin transport and reversal of odd order, by $\Theta$. At the reflected tip $T_*^\Theta\Theta F=\bar\lambda\Theta F$. We need a uniform bound on minors of all orders on this one graph. We first estimate the spectral mass of a single sample row in \eqref{e:tipmeasure}.

Let $D_P$ be the continuous Dirac operator on this graph. Diagonalize the odd exchange matrix, with eigenvalues $\pm\ii$. The period transports preserve these two lines. For a nonzero solution in the upper component ($\ii\gamma_2\gamma_1=+1$,
equivalently $\gamma_*=-1$), a nonzero exchange component $h$ would be holomorphic off the tips. The equation in the full $w$-disc gives exponents $-1/4+j/2,\ j\ge0$. The monodromies around the two ends are inverse. Thus the allowed exponents are $-1/4+\N_0$ at one end and $1/4+\N_0$ at the other. The single-valued differential $h^4\,\dd z$ has at most one simple pole, whose residue must vanish. Then $h^4$ is a holomorphic function on the torus with a zero, hence vanishes. Conjugation treats the lower component. By \eqref{e:tipreg} and Rellich compactness the graph domain embeds compactly into $L^2$ on this closed graph. Scaling from $1\times4$ yields
\begin{equation}\label{e:closedtipgap}
H=|D_P|\ge c_*/P,\qquad\|D_P^{-1}\|\le P/c_* .
\end{equation}

Let $w_i=W^*e_i$ be a sample row and $\Pi_\rho=\id_{(0,\rho]}(H)$. We claim
\begin{equation}\label{e:tipmeasure}
\|\Pi_\rho w_i\|^2\le C\rho^{5/4},\qquad 0<\rho\le1 .
\end{equation}
If the range is nonzero, take a unit vector $\psi$ in it. Let $r=\epsilon_0/\rho$, choosing $\epsilon_0$ so that a ball of radius $8r$ meets at most one tip and fits in one chart, by \eqref{e:closedtipgap}. For bounded $r$ increase $C$ in \eqref{e:tipmeasure}. Otherwise scale the chart by $r$, writing $g(z)=r\psi(rz)$ after translation. Then $\|g\|_2\le1,\ \|Dg\|_2\le\epsilon_0$, and the image $E$ of the sampling box has area $\le Cr^{-2}$. In a regular disc interior $H^1$ control and $H^1\subset L^8$ give
\[
\int_E|g|^2\le\|g\|_8^2 |E|^{3/4}\le Cr^{-3/2}.
\]
Near a tip center the chart there. The preceding interior bound gives $\|v\|_8\le C$ in the lifted coordinates. For the lifted box $E'$, split at $|w|=r^{-1/2}$. Then
\begin{align*}
\int_{E'}|w|^{4/3}\,\dd^2w
&\le C r^{-5/3}+ r^{1/3}\int_{E'}|w|^2\,\dd^2 w
\le C'(r^{-5/3}+r^{1/3}r^{-2}),\\
\int_E|g|^2
&\le 2\|v\|_8^2\left(\int_{E'}|w|^{4/3}\,\dd^2 w\right)^{3/4}
\le C''r^{-5/4}.
\end{align*}
Take the supremum of $|\ip{w_i}{\psi}|^2$ and use $\|w_i\|\le C$. This proves \eqref{e:tipmeasure} without a multiplicity factor.

By \eqref{e:oddconebound}, $R_P=(D_P+\kappa_{\rm f}^{-1} W^*W)^{-1}$ is uniformly bounded. Multiplication gives
\[
K_P=\kappa_{\rm f}^{-1}\id-\kappa_{\rm f}^{-2}WR_PW^*,\qquad
K_P^{-1}=\kappa_{\rm f}\id+ W D_P^{-1}W^* .
\]
Since $D_P=U H$ is normal, $U$ commutes with $H$, and
\[
\|H^{-1/2}w_i\|^2
\le C+\sum_{j\ge0}2^{j+1}\|\Pi_{2^{-j}}w_i\|^2
\le C+C'\sum_{j\ge0}2^{-j/4}<\infty .
\]

Take Gram vectors $H^{-1/2}w_i$ and $U^*H^{-1/2}w_l$ with the extra contact vectors $\sqrt{\kappa_{\rm f}}e_i,\sqrt{\kappa_{\rm f}}e_l$ in a direct sum. These give $K_P^{-1}$. For its actual truncated precision $\widetilde K$, the chart comparison in \eqref{e:decaytip} at radius $cP$ gives
\[
\|\widetilde K-K_P\|\le \eta_u=C_L(\ee^{-cP}+\ee^{-c_L m_{\rm cut}}),
\quad\|\widetilde K^{-1}-K_P^{-1}\|\le\frac{C^2P^2\eta_u}{1-CP\eta_u}=o(1).
\]

Here $\|K_P^{-1}\|\le CP$ by \eqref{e:closedtipgap}. Only at this starting width do we use $P^2\eta_u\to0$. Split the inverse difference by polar decomposition to give a second bounded Gram representation. Adding normal contact components and changing orthonormal frames in fixed rank gives the full frozen odd matrix $F_x$ at the target point $x$, with
\begin{equation}\label{e:tipminor}
|\det(F_x^{-1})_{I,J}|\le C_0^k\quad(|I|=|J|=k),\qquad \det F_x>0 .
\end{equation}
For the sign, $\Re K_P=\kappa_{\rm f}K_P^*K_P\ge c P^{-2}\id$ and $\widetilde K$ keeps half this bound. Truncation respects $\gamma_*\widetilde K\gamma_*=\widetilde K^*$. Thus nonreal eigenvalues occur in conjugate pairs and the real ones are positive. The determinant is independent of $x$ by frame conjugacy. With top product $\prod_i(-\bar\Psi_i\Psi_i)$, matching each row and column gives the determinant with the sign of the column permutation. Insertion of $k$ pairs gives, up to the ordering sign, an inverse minor times the determinant. Unequal numbers give zero. Hence for $w^2\ge C_0$,
\[
\bigg|\int\ee^{-\bar\Psi F_x\Psi}\mathcal P(\bar\Psi,\Psi)\bigg|
\le(\det F_x)\|\mathcal P\|_w .
\]
Reflection is antilinear and reverses the order. It preserves each $-\bar\Psi_i\Psi_i$ after interchanging the dual bases, with site permutation sign squared and inverse spin determinants on the two sets. The exchange matrix satisfies $k_{\rm f}^{-\mathsf t}=k_{\rm f}$. The ordered integral for the even mirror pair is therefore real.

\subsection{One integration over the target}
Write $\Lambda_i=L^i\Lambda_0$, $V_i=8P^2L^{2i}$. Let $K_i$ be the lift of $K^\circ$ near either tip, with the plane solution away from both, keeping supports in a chart of radius $cL^iP$ and the distance rule of \eqref{e:tipnorm}. Let $D_i$ denote the disjoint ordered product of the short lifts of $F,\Theta F$. Use the same radial restriction on each, with a smaller $c$ if necessary so that the two neighborhoods are disjoint. Denote by $I_i(\Xi)$ the unnormalized integral in the Lebesgue convention of \eqref{e:density}, with background $K_i$ and a joint insertion $\Xi$. The norm $\|\cdot\|_{\rm ins}$ sums the absolute coefficient norms with the omission weight after enforcing support exclusions, retaining represented supports. We may take the infimum over exact representations.

On the connected graph $\Lambda_0$ fix a retained site $o$. Let $m=d_{\rm a}N_s$, where $N_s$ is the number of retained sites. Set $x=\pi(y_o)$, $y_i=x+uZ_i$, with $Z_o\in N_x M$ and the other $Z_i$ ambient. Denote the ordinary frozen precision in these $m-D$ coordinates by $B_o$. We have
\begin{equation}\label{e:tipC}
c V_0^{-2}\id\le B_o\le C\id,\qquad
C(u)=(2\pi u^2)^{(m-D)/2}\vol_g(M)\frac{\det F_x}{\sqrt{\det B_o}}>0 .
\end{equation}
Indeed the ordinary squares dominate the nearest-neighbor differences and the normal square at each site. A path from $o$ has length at most $V_0$, so each squared tangential value is bounded by $V_0$ times the total squared differences. Thus one removes precisely the common tangent constant. Site anchoring gives no factor $N_s^{D/2}$.

\begin{lemma}\label{l:tipabs}
For $F$ as in Lemma~\ref{l:tiplocal}, with $m_F=|\mu|^{-2}\|f\|_2^2$, there exists $\delta>0$ such that
\begin{equation}\label{e:tipabs}
|I_0(\Xi)|\le C C(u)\|\Xi\|_{\rm ins},\qquad
\left|I_0(D_0)/C(u)-m_F\right|\le C u^\delta m_F .
\end{equation}
\end{lemma}

\begin{proof}
Fix $a_0=q^{b_0}$ with $b_0$ so large that $a_0^2/V_0^2\gg q$ and $a_0^2\gg V_0 q^2$, still $a_0=o(R)$. On the good region all adjacent differences and distances to the target are at most $u a_0$. Elsewhere \eqref{e:penalty} and the factor $\ee^{-\sum h_i}$ in \eqref{e:density} give at least $ca_0^2$ in the exponent even at an omission, since $a_0<\delta R/2$ for small $u$. The field balls cost $\exp(CV_0 q^2)$, the absolute sums of odd coefficients and background activities at most $\exp(CV_0)$. Thus
\[
|I_0^{\rm bad}(\Xi)|\le\ee^{CV_0 q^2-ca_0^2}\|\Xi\|_{\rm ins}
\le C_N u^N C(u)\|\Xi\|_{\rm ins}.
\]
The last inequality uses $|\log C(u)|\le C V_0(1+\log V_0+q)$, from \eqref{e:tipC} and the upper and inverse bounds for $F_x$.

On the good region $\max_i |Z_i|\le C V_0a_0$ and all protections equal one. Change variables first at $o$ and then at the other sites. The block triangular Jacobian yields
\[
\prod_i\dd y_i=u^{m-D}(1+O(ua_0))\dd\vol_g(x)\,\dd^{m-D}Z .
\]
The full Gaussian integral over $Z$ contributes $(2\pi)^{(m-D)/2}/\sqrt{\det B_o}$. The scalar in \eqref{e:tipC} therefore includes the conversion $(2\pi u^2)^{m/2}=b_{\rm vol}(u)^{N_s}$ from Gaussian units in \eqref{e:tipunits}. The good region contains the box $\max_i |Z_i|\le c a_0$. Its Gaussian complement has mass at most $CV_0\exp(-c'a_0^2/V_0^2)$ after normalization by \eqref{e:tipC}.

For the actual density use $n(x+uZ_i)/u=Q_{\rm n}(x)Z_i+O(u|Z_i|^2)$. The action error without omissions is at most $Cu V_0(1+V_0a_0)^4$ by expanding the squares and using the row bounds. The odd exponent changes in coefficient norm by at most $C_w u V_0^2 a_0$, by varying the two projections. The sum of nonempty background collections is bounded by $\exp(CV_0 O_*(u^{\eta_0}))-1$. Each omission costs at most $\exp(C(1+V_0a_0)^2-b'R^2)$. Thus, for some $\sigma>0$, the error in replacing the unmarked factors by the full frozen density is $O(u^\sigma)$ in the integral in units of $C(u)$, also pointwise in $x$ with the local coefficient bound on $\Xi$. Here use $|\ee^z-1|\le |z|\ee^{|z|}$ and \eqref{e:tipminor} for the remaining odd factors. Incompatible terms are simply left out of the absolute sums. This proves the first assertion.

At both ends the arguments of $f$ in \eqref{e:tipJ} belong to $B(x,b)$ since $C V_0a_0\le R^{C_1}$ and $p_Q$ has bounded absolute sum. Put $a(x)=\mu^{-1} f(x)$. At the two ends replace $F,\Theta F$ by $a(x),\overline{a(x)}$ on their original central supports. By Lemma~\ref{l:tiplocal} a common bound on either error is
\[
e(x)=C(u^\epsilon S_b f(x)+u^N\|f\|_\infty+D_b f(x)),\qquad
\|e\|_2\le C u^\gamma\|f\|_2 .
\]

Short restriction discards only noncentral terms, so it cannot enlarge the absolute error. The empty background is compatible with the two disjoint centers. Integrate at the same $x$ for both, with $\dd\mu_M=\dd\vol_g/\vol_g(M)$. We get
\begin{align*}
\left|I_0(D_0)/C(u)-m_F\right|
&\le C\int_M(2|a| e+e^2+u^\sigma(|a|+e)^2)\dd\mu_M+C_Nu^N\\
&\le C(2\|a\|_2\|e\|_2+\|e\|_2^2
+u^\sigma(\|a\|_2+\|e\|_2)^2)+C_Nu^N\\
&\le C'\big(u^\gamma+u^{2\gamma}+u^\sigma+u^N s^{-D/2}\big)m_F .
\end{align*}
Here $m_F\ge cs^{D/2}$ by \eqref{e:tiprel}. Since $N>D+4$, this proves \eqref{e:tipabs}.
\end{proof}

\subsection{The limit of the reflected pair}
\begin{proposition}\label{p:tipreflect}
With the same data and the scalar of \eqref{e:tipheat},
\begin{equation}\label{e:tipreflect}
\lim_{i\to\infty}\ee^{-V_i f_u}|\alpha|^{-2i} I_i(D_i)
=\zeta_0 C(u)|\mu|^{-2}\|f\|_2^2(1+O(u^\delta))>0 ,
\end{equation}
uniformly on the unit sphere of $V_\lambda$ for sufficiently small $u>0$.
\end{proposition}
\begin{proof}
Write $X_i=L^iP/Q$, $\Psi_i$ for the background pushforward after extracting $c_i=c_{\Lambda_i}$, and $R_i$ for the two short lifts of $r$, added. Put
\[
d_i=\Psi_i(K_{i+1})-K_i-R_i .
\]
For any ball the sum in \eqref{e:acts} for $d_i$ is bounded by $CR^k\ee^{-cX_i}$. In fact a short tree has either the same plane chart, where the fixed point cancels it, or one tip chart, where the difference is $r$. An ambiguity of lift, a second tip or a cut support requires total length at least $cL^iP$ in coarse units. The spare exponential in \eqref{e:tree-output} pays for this length as in Lemma~\ref{l:one-period}.

On a joint insertion add to the omission weight the exponential of $a$ times the least number of $Q$-balls covering its support in two connected families, one through each counting point. Call the resulting sum $\|\cdot\|_{O_i}$. Here an unused family can be empty and a covered component can be attached to either tip. In this fixed shape one can connect any chosen site to the closer tip with $C_{\rm sh}X_i+C$ extra balls. Taking $a<c/(4C_{\rm sh})$ below the ball exponent gives
\begin{equation}\label{e:tipresidue}
\|d_i\|_{O_i}\le CR^k V_i\ee^{-3cX_i/4}
\le C'R^{k'}\ee^{-cX_i/2}=:\rho_i,\qquad
\|R_i\|_{O_i}=O_*(u^\eta).
\end{equation}
Use $V_i=8Q^2 X_i^2$ only here. If $\mathcal C_i$ collects the components meeting the specified joint input, a representative of the exact transfer is
\begin{equation}\label{e:tipjoint}
\mathcal P_i\Xi=(\mathcal C_i\Xi)\star\exp_\star R_i\star\exp_\star d_i,
\qquad I_{i+1}(\Xi)=c_i I_i(\mathcal P_i\Xi).
\end{equation}
Indeed expand each remaining background factor into $K_i,R_i,d_i$, using evenness of both corrections. The two covers can be united under $\star$. By \eqref{e:shortcover}, $m$ input balls require at most $C+Cm/L$ output balls before summing contacts. As in Proposition~\ref{p:tipT} the contact factor is bounded by $\exp(O_*(u^\eta)(1+m))$, absorbed by the input weight. Use the joint conditional marginal once. Thus
\[
\|\mathcal P_i\|_{O_{i+1}\to O_i}\le K_u\le C R^k .
\]

For $D_{i+1}$ enlarge the two supports separately at the first step. When they stay in disjoint charts the two transfers factor and give $\lambda\bar\lambda D_i$. A first intersection, a cut root or an incompatible lift costs $\ee^{-c'X_i}$ by the same length argument, including the output tail of $\exp_\star r$. Selecting at least one $d_i$ costs $\ee^{\rho_i}-1$. Consequently
\[
c_i^{-1} I_{i+1}(D_{i+1})=I_i(|\lambda|^2D_i+\Xi_i),\qquad
\|\Xi_i\|_{O_i}\le CR^k(\ee^{-c'X_i}+\ee^{\rho_i}-1).
\]

Set $\zeta_i=\zeta_{\Lambda_i}$ and $B_i=\zeta_i|\alpha|^{-2i}I_i(D_i)$. Since $\zeta_{i+1}\prod_{h=0}^i c_h=\omega_u^{2(i+1)}\zeta_0$, iteration of \eqref{e:tipjoint} gives
\[
B_{i+1}-B_i
=\frac{\zeta_0}{|\lambda|^{2(i+1)}}
I_0(\mathcal P_0\cdots\mathcal P_{i-1}\Xi_i).
\]
The joint remainder need never be split into tensors. By \eqref{e:tipabs}, $\|\cdot\|_{\rm ins}\le\|\cdot\|_{O_0}$, $|\lambda|^{-2}\le2$ and $m_F\ge cs^{D/2}$,
\[
\frac{\sum_{i\ge0}|B_{i+1}-B_i|}{\zeta_0 C(u)m_F}
\le C s^{-D/2} R^k\sum_{i\ge0}(2K_u)^i
\ee^{-c''L^i P/Q}=O_N(u^N).
\]
Indeed the successive ratios are at most $2K_u\exp(-c''(L-1)P/Q)<1/2$ and $P/Q\asymp_L q^{22}$. Now $\zeta_i\ee^{V_i f_u}\to1$ at fixed $u$ by \eqref{e:zetatip}. Apply the second inequality of \eqref{e:tipabs} to $B_0$. The resulting limit is real by reflection. This proves \eqref{e:tipreflect}.
\end{proof}

Polarization within a single $V_\lambda$ gives a positive definite pairing. To use it we must identify this very integral with the squared norm of a matrix on open pieces.

\section{Opening the reflected surface}\label{s:openbranch}

\subsection{A common normalization at all cuts}
We use the same absolute refinement index $\nu$ as in Proposition~\ref{p:tipreflect}. The base width of that test is $P$ at $\nu=0$. Work first with positive lengths and translations in $\mathbb D=\Z[1/L]$ in lattice units. For a piece $v$ with positive collars, include in \eqref{e:Xslab} the scalar
\begin{equation}\label{e:branchnorm}
z_{\nu,v}=\ee^{-f_u V_v}
\prod_{a\in v^+}\alpha_a^{-\nu}
\prod_{a\in v^-}\bar\alpha_a^{-\nu}
\prod_{C\ {\rm at}\ v} c_C^{1/2}.
\end{equation}
Here $V_v$ includes the nominal hole cells and half of each incident strip. The two tip lists are for the original and reflected orientations. For each incident circle count its occurrence, twice in a self-sewing. Thus, with $\beta_a=\alpha_a$ or $\bar\alpha_a$,
\[
\prod_v z_{\nu,v}=\ee^{-f_u V_\nu}
\prod_a\beta_a^{-\nu}\prod_{\rm seams}c_C .
\]
Equation \eqref{e:boundary} reconstructs one cross kernel and one strip constant per seam. No other determinant occurs. For time closure use \eqref{e:Wslab}. In the base test $\rho=-1$, $h=1$, $B=0$, giving the identity. The two short circles are NS. Going twice around the base crosses the exchange twice, so the long circle is NS as well, since $k_{\rm f}^2=-\id$.

For a finite mixed contraction, fix the parity $p_e$ on each edge. Order the outgoing factors in reverse and the incoming ones in direct order. If $\sigma$ puts dual pairs next to one another in contraction order, the only rearrangement sign is
\begin{equation}\label{e:branchsign}
\begin{gathered}
\epsilon_{\rm ord}=\prod_{\substack{i<j\\\sigma(i)>\sigma(j)}}
(-1)^{p_i p_j},\qquad P_p=\tfrac12(\id+(-1)^p\Pi),\\
\sum_r\mathbb B_r^\dagger(P_p\mathbb B)_r
=\tfrac12\{\mathcal C_C(\id)+(-1)^p\mathcal C_C(\Pi)\}.
\end{gathered}
\end{equation}
Include any odd insertions in this permutation. The last two kernels differ by an actual spin flip. Hence any ordinary contraction with specified parities is a finite linear combination of physical closures. This calculation is independent of the chosen basis within a parity space.

All these closures admit a common local construction. To see this, take any fixed finite graph of compatible pieces and mirrors. Make each edge a positive rectangular collar. On one component unfold in its common spatial and time directions. Every translation period is an integer combination of finitely many displacements, positions and lengths. After clearing denominators it belongs to $\delta\Z^2$, with $\delta=L^{-b}$. Reduction of coordinates modulo this lattice gives a finite branched covering of the square torus, extending by $z=w^2$ at each tip. Indeed away from the branch values the map is a proper local isometry. Different tips with the same image are separated in the metric of the covering. Frame transitions between representatives use the original isometries. Write $g_i=k_i g k_i^{-1}$ for the two circle transports, in the same direction, and $d g_1=g_2 d$ for the seam identification. Then $(k_2^{-1}d k_1)g=k_2^{-1}d g_1 k_1=g(k_2^{-1}d k_1)$. No commutation is required between different edges.

\subsection{Removing auxiliary cuts}
\begin{lemma}\label{l:branchcut}
Every fixed mixed closure just described, with fixed separated insertions and positive collars, converges along the full sequence of common refinements to its uncut reading. The small interval for $u$ is common to all finite graphs. Constants in the convergence may depend on the graph and on $u$.
\end{lemma}
\begin{proof}
We spell out the two different distance estimates. Fix the graph and a finite choice of spline terms. Choose $\delta_0>0$ small compared to the required positive separations and chart radii on the unfolded surface. Start at an admissible level $\nu_0$ with $p_0=\delta_0 L^{\nu_0}$ sufficiently large. For $i\ge0$ the protection radius is $p_i=L^i p_0$, and
\[
V_i=C_{\rm sh}p_i^2,\qquad N_{s,i}=V_i-2d_*(2h_0-1)^2,\qquad
N_{s,i+1}-N_{s,i}=(L^2-1)V_i .
\]
Here $h_0$ is integral and sites on the rim are retained. Each ball of radius $p_i$ sees only one flat or single-tip rule, independently of the number of pieces.

To avoid a shape-dependent exponent in \eqref{e:tipresidue}, choose a net of spacing $\asymp\eta p_0$ on the starting surface. Dilate it with the surface and round locally. Add all genuine anchors, calling the resulting set $O_i$. The net is used only in the covering norm. With $r_*$ genuine anchors there are at most $b_*=C C_{\rm sh}\eta^{-2}+r_*$ points at every level, by packing balls in the charts. In the covering of a support each connected family must meet some counting point. Attaching a local label costs at most $C(1+\eta p_i/Q)$ extra balls. Thus for an unanchored error whose ball estimate has exponent $-\mu p_i/Q$, choose $Ca\eta<\mu/4$. Its sum in this norm is bounded by
\[
C_{u,\rm sh}p_i^k\ee^{-\mu p_i/Q+Ca\eta p_i/Q}
\le C'_{u,\rm sh}\ee^{-\mu p_i/(2Q)} .
\]
Single-tip corrections are counted at their own tips. Only the exponentially small global errors need this extra path. Under one step a covering by $N$ balls shrinks to at most $C b_*+CN/L$ balls by \eqref{e:shortcover}. Register every tree incident to the joint input at its first contact ball. Its sum per ball is bounded by $C_L\delta_u$, $\delta_u=O_*(u^\eta)$ for some positive exponent. The output weight with all contacts is therefore bounded by
\begin{equation}\label{e:jointballs}
\exp\{a C b_*+(aC/L+C_L\delta_u)N\}
\le \exp(a C b_*)\exp(aN/2) .
\end{equation}
Here take $C/L<1/4$ and $C_L\delta_u<a/4$. The factor $\exp(\sum_{\rm tips}\|r_a\|_*)$ from the individual corrections is independent of $N$. Hence increasing the number of tips alters only the constants and the initial refinement. In particular a joined input is integrated by one joint marginal as in \eqref{e:tipjoint}.

Write $\nu=\nu_0+l$. At each cut of width $x_C$ use $\lfloor\sqrt{L^\nu x_C}\rfloor$ rows, with minimum $r_\nu\ge c_{\rm sh}L^{\nu/2}$. Let $y_{l,i}$ denote the part of the background at level $\nu_0+i$ still carrying a line input. Compare it with the isolated lines of \eqref{e:linetrajectory}, whose norm is at most $\sigma_u\theta_0^{l-i}$, $0<\theta_0<1$. Let $\epsilon_{l,i}$ be the norm of the difference. With $Q_*$ enlarged to bound all fixed local ranges,
\begin{align*}
\epsilon_{l,l}&\le C(\ee^{-cr_\nu/Q_*}+\ee^{-cp_l/Q_*}),\\
\epsilon_{l,i}&\le M\epsilon_{l,i+1}
+C\theta_0^{l-i-1}\ee^{-cp_i/Q_*}.
\end{align*}

The first loss is truncation of the strip itself. The other initial loss is a long path at the finest scale. For the recurrence use the Lipschitz bound of \eqref{e:finite-errors} for differences of inputs. In the comparison at the isolated input a short tree agrees exactly in the collar. A different tree must contain a line factor and reach another line, a tip, a marked region or a period. This gives the second term. Iterating and dividing by $\theta_0^{l-i}$ yields

\[
\frac{\epsilon_{l,i}}{\theta_0^{l-i}}
\le C(M/\theta_0)^{l-i}(\ee^{-cr_\nu/Q_*}+\ee^{-cp_l/Q_*})
+\frac{C}{\theta_0}\sum_{h\ge0}(M/\theta_0)^h\ee^{-cL^h p_i/Q_*}.
\]

Increase $\nu_0$ until this stays in the small ball at every step. The first term is controlled by $r_\nu\gtrsim_{\rm sh} L^{(\nu_0+l)/2}$, and the series converges uniformly for $p_i\ge p_0$. Induction from $l$ to zero therefore gives $\|y_{l,i}\|\le C\theta_0^{l-i}$.

For the joint input remove the isolated factors $\beta_a$ at each step, using \eqref{e:zetatip}. After $l$ steps at depth $\nu$ the remaining factor is $\prod_a\beta_a^{-\nu_0}$. Let $P_i^s,P_i$ denote the joint maps with and without seams and $D_i$ the product of isolated marked inputs. Put $E_i=P_iD_{i+1}-D_i$ and $E_i^s=P_i^sD_{i+1}-D_i$. As in \eqref{e:firstdef} and \eqref{e:markedcut}, using \eqref{e:jointballs},
\begin{align*}
\|P_i^s\|+\|P_i\|&\le C,\qquad
\|P_i^s-P_i\|\le C\theta_0^{l-i-1},\\
\|E_i\|&\le C^{i+1}\ee^{-c p_i/Q_*},\\
\|E_i^s-E_i\|&\le C^{i+1}
\big(\theta_0^{l-i-1}\ee^{-cp_i/Q_*}+\epsilon_{l,i+1}\big).
\end{align*}
In the last line the isolated line must reach a mark. An ordinary remainder need not be supported near the line and receives only its own bound. After a first coalescence retain the joint input. The change of the term with first error at $i$ is exactly
\begin{align*}
&P_0^s\cdots P_{i-1}^s(E_i^s-E_i)\\
&\qquad+\sum_{t<i}P_0^s\cdots P_{t-1}^s(P_t^s-P_t)P_{t+1}\cdots P_{i-1}E_i .
\end{align*}

Sum the recurrence for $\epsilon_{l,i+1}$ before estimating the total. A source at $t$ receives at most $\sum_{i<t} C^{2i+2}M^{t-i-1}\le C_1^{t+1}$. A finest-level source receives the same bound with $t=l$. Also $\sum_{t<i}\theta_0^{l-t-1}\le\theta_0^{l-i}/(1-\theta_0)$. Including both endpoint errors, the difference is bounded by
\begin{equation}\label{e:branchremove}
C_2^{l+1}(\ee^{-cr_\nu/Q_*}+\ee^{-cp_l/Q_*})
+ C_2\theta_0^l+
\sum_{i<l} C_2^{i+1}\ee^{-cp_i/Q_*}\theta_0^{l-i-1}
\longrightarrow 0 .
\end{equation}
Use $\sum_i C_2^{i+1}\ee^{-c p_0L^i/Q_*}<\infty$ for dominated convergence and also for absolute convergence without seams. Only now replace $\zeta_{\Lambda_\nu}$ by its pure area factor in the limit. For general smooth tests first fix separated boxes. The spline terms carry the summable weight of \eqref{e:multiweight}, with the same first-error estimate since an ordinary mark is propagated independently until the first contact. Summing as in \eqref{e:terminal} and \eqref{e:cutword} removes this restriction.
\end{proof}

\subsection{Convergence on the open ends}
Use the partial isometries $V_{\nu,c}$ of \eqref{e:markedalign}, one for each circle type $c$, with conjugate spaces at incoming ends. Fix a piece $X_\nu$ with positive collars, first with one tip. On each incident leg split off an empty length $b_i>0$, leaving the shorter piece $Y_\nu$ with positive collars. Denote the empty pieces by $B_{\nu,i}$ and put $Z_\nu=(\bigotimes_i B_{\nu,i})Y_\nu$, using the appropriate duals. Lemma~\ref{l:branchcut} applies separately to all four contractions
\[
\ip{X_\nu}{X_\nu},\quad\ip{X_\nu}{Z_\nu},\quad
\ip{Z_\nu}{X_\nu},\quad\ip{Z_\nu}{Z_\nu}.
\]
Each has the same unfolded surface, lifts, insertions and level index. Thus they have the same limit. Apply the lemma also to the shorter reflected pair. We get
\[
\|X_\nu-Z_\nu\|_2^2
=\|X_\nu\|_2^2-2\Re\ip{X_\nu}{Z_\nu}+\|Z_\nu\|_2^2\longrightarrow0,
\qquad\sup_{\nu\gg1}\|Y_\nu\|_2<\infty .
\]
For a circle of width $x_i$ set $B_i=\ee^{-b_i H_{{\rm abs},i}/x_i}$ and $Q_{\nu,i}(R)=V_{\nu,i}\id_{(-\infty,R]}(H_{{\rm abs},i})V_{\nu,i}^*$. For fixed $R$ this is eventually a projection. By \eqref{e:alignempty},
\begin{align*}
\limsup_\nu\|(\id-Q_{\nu,i}(R))B_{\nu,i}\|_{\rm op}
&\le \limsup_\nu\|B_{\nu,i}-V_{\nu,i}B_i V_{\nu,i}^*\|_2
+\ee^{-b_iR/x_i}=\ee^{-b_iR/x_i},\\
\limsup_\nu\|(\id-\otimes_i Q_{\nu,i}(R))X_\nu\|_2
&\le C_X\sum_i\ee^{-b_iR/x_i}.
\end{align*}
For the last line use $Z_\nu$ and expand the complementary projection one factor at a time. The bound includes every direction outside the aligned subspaces. Thus with $\mathcal V_\nu=\bigotimes_i V_{\nu,i}$,
\begin{equation}\label{e:opentight}
\|(\id-\mathcal V_\nu\mathcal V_\nu^*)X_\nu\|_2\to0,\qquad
\{\mathcal V_\nu^*X_\nu\}_\nu\ \text{is relatively compact}.
\end{equation}
For the second assertion first choose $R$ large, then use boundedness in the fixed finite-dimensional blocks. A zero limiting leg forces the norm to tend to zero.

Take a countable family as in Proposition~\ref{p:markalign}, adding a basis of the tip space, the pieces with shortened collars, their reflections and all required subdivisions. Use \eqref{e:opentight} and one diagonal subsequence to get, simultaneously,
\[
\|X_\nu-\mathcal V_\nu X\|_2\to0,\qquad
X=(\otimes_i B_i)Y .
\]
This uses the two-norm convergence for the empty pieces to identify the product. All statements are linear in the tip vector and conjugate linear in its reflection. In replacing $\nu$ by $\nu+r$ for a fixed integer $r$, use the full sequence of the closed readings first, retaining the remaining factor from \eqref{e:branchnorm}.

For self-sewing this argument alone would not justify a trace. For $k$ legs take the infimum of $\sum_j\prod_{i=1}^k\|v_{ij}\|$ over expansions in $\otimes_i v_{ij}$ with each $v_{ij}$ homogeneous in parity. Denote this norm by $\|\cdot\|_\pi$. Splitting each vector into even and odd parts costs at most $2^{k/2}$, so this gives the usual projective completion. Graded permutations are isometries. For even operators $B_i$ and homogeneous orthonormal bases,
\begin{equation}\label{e:projsew}
\begin{aligned}
\|(\otimes_i B_i)Y\|_\pi
&\le \sum_{\mathbf a}|Y_{\mathbf a}|\prod_i\|B_i e_{i,a_i}\|\\
&\le \|Y\|_2\left(\sum_{\mathbf a}\prod_i\|B_i e_{i,a_i}\|^2\right)^{1/2}
=\|Y\|_2\prod_i\|B_i\|_2 .
\end{aligned}
\end{equation}

For any assignment of inputs and outputs each product term gives an operator of rank at most one with trace norm bounded by the same product of norms. Place the two ends of a seam last, including all permutation signs. Write $T:D\otimes K\to F\otimes K$ for the operator and $M:K\to K$ for the even unitary inserted in the seam. For $W:F\to D$ bounded, contraction $P_M$ satisfies
\begin{equation}\label{e:seamtrace}
\begin{aligned}
\Tr_D(WP_M T)&=\Tr_{D\otimes K}\big((W\otimes M)T\big),\\
\|P_M T\|_1&\le\|T\|_1\le\|T\|_\pi .
\end{aligned}
\end{equation}
Indeed on $T=|f\otimes y\rangle\langle d\otimes x|$ both traces are $\ip{d}{Wf}\ip{x}{My}$. Take the supremum over $\|W\|\le1$. Finite sums of these operators are dense in trace norm by approximation of both vectors in each rank-one term. This extends the first inequality to trace class and identifies the contraction with the indicated partial trace. On a homogeneous product the bound $|\ip x{My}|\le\|x\|\|y\|$ also gives $\|P_M T\|_\pi\le\|T\|_\pi$ by taking the infimum over all sums of such products. Two disjoint contractions commute on these products and hence on the completion.

Write $D_{\nu,i}=B_{\nu,i}V_{\nu,i}-V_{\nu,i}B_i$ and $P_{\nu,i}=V_{\nu,i}^*V_{\nu,i}$. By \eqref{e:alignempty} and strong convergence $P_{\nu,i}\to\id$,
\[
\|D_{\nu,i}\|_2
\le\|B_{\nu,i}-V_{\nu,i}B_iV_{\nu,i}^*\|_2+
\|B_i(\id-P_{\nu,i})\|_2\longrightarrow0 .
\]
For the last term approximate $B_i$ by finite rank operators in Hilbert--Schmidt norm. Put $b_*=\max(1,\sup_{\nu,i}\|B_{\nu,i}\|_2,\max_i\|B_i\|_2)$. Replacing the shorter tensor first and then one operator at a time, \eqref{e:projsew} yields
\[
\|Z_\nu-\mathcal V_\nu X\|_\pi
\le b_*^k\|Y_\nu-\mathcal V_\nu Y\|_2+
b_*^{k-1}\|Y\|_2\sum_{i=1}^k\|D_{\nu,i}\|_2\longrightarrow0 .
\]
Use Lemma~\ref{l:branchcut} to compare the entire closed graph with its subdivision. Apply \eqref{e:seamtrace} on the subdivided graph. This order avoids taking a trace of $X_\nu-Z_\nu$, for which we have only Hilbert norm convergence.

\subsection{A simultaneous choice of bases}
To make the preceding convergence simultaneous along the whole sequence we use arbitrary finite mixed graphs in Lemma~\ref{l:branchcut}. The separate reflected squares would only control lengths. We give the moment argument on the limiting spaces.

Let $\mathbf X,\mathbf X'$ be two simultaneous limits. Include among the vertices the same fixed data $\mathbf F$ of Proposition~\ref{p:markalign}, the transports of \eqref{e:frameinter} and the grading. Include adjoints and allow repeated vertices. For a unitary end operator insert positive heat lengths on both sides. Fix each edge parity by \eqref{e:branchsign}. Add on each edge $e$ an independent length $m_e b_e$, where $m_e\ge1$ is an integer and $b_e>0$ is admissible. Lemma~\ref{l:branchcut} and \eqref{e:projsew} identify the contractions of $(\mathbf F,\mathbf X)$ and $(\mathbf F,\mathbf X')$ for every such choice. For the generator $H_e$ in the units of this edge, write $\lambda_e(E)=\exp(-b_e E)$. Let $c_{\mathbf X}(\mathbf E)$ be the ordinary contraction restricted to the indicated full energy and parity blocks. The complex measure
\[
\sigma_{\mathbf X}
=\sum_{\mathbf E}c_{\mathbf X}(\mathbf E)
\left(\prod_e\lambda_e(E_e)\right)\delta_{(\lambda_e(E_e))_e}
\]
is supported on the compact box $\prod_e[0,\|\ee^{-b_e H_e}\|]$. Each entry at a vertex is bounded by the Hilbert tensor norm. Summing one orthonormal index per edge, also for a loop, gives
\[
\|\sigma_{\mathbf X}\|_{\rm TV}\le
\prod_v\|X_v\|_2\prod_e\Tr\ee^{-b_e H_e}<\infty .
\]
The mixed graphs give equality of the moments $\prod_e x_e^{m_e-1}$, including the constant. By polynomial density the two measures agree. At each positive tuple of heat values divide its mass by $\prod_e\lambda_e(E_e)$. Strict monotonicity gives
\begin{equation}\label{e:alltipmom}
c_{\mathbf X}(\mathbf E)=c_{\mathbf X'}(\mathbf E).
\end{equation}
Remove the fixed heat factors around a transport on these finite blocks.

Here is the application of Lemma~\ref{l:blockgram} with several ends. Fix their ordered types. In the limiting Hilbert tensor product let $Q_l$ retain the first $l$ full levels at every end and put $x_{\nu,a}=\mathcal V_\nu^*X_{\nu,a}$. For any pair $a,b$, take any subsequence, then pass to a further subsequence on which the pair and its shorter pieces converge as above. For the graph joining each end to the corresponding end of the reflected piece, the resulting limit is
\[
\lim_{\nu}\ip{Q_l x_{\nu,a}}{Q_l x_{\nu,b}}
=\sum_{\mathbf E\ {\rm in}\ Q_l}
c_{(a^*,b)}(\mathbf E).
\]
The sum includes the parity choices of the ordinary Hilbert pairing. Its value is independent of the further subsequence by \eqref{e:alltipmom}. Hence the pair limit exists on the full sequence, already before any changes of basis at the ends. The tail estimate preceding \eqref{e:opentight} proves the other hypothesis of Lemma~\ref{l:blockgram}. Choose the countable sets of that lemma for these ordered types and include their shortened pieces. It suffices to align this countable family. The same choice for the fixed ordinary pieces detects their entire stabilizer by \eqref{e:blockgram}.

On finitely many blocks $H_a$, indexed by circle type, energy and parity, take $G_0=\prod_a U(H_a)$. Distinct compact orbits of a finite list are separated by an invariant polynomial. Indeed approximate a separating continuous function on their union within $1/4$ by real polynomials and average over $G_0$. In a monomial of entries and conjugates the central circle average leaves equal numbers $k_a$ of $H_a$ and dual legs. The invariant coefficients lie, after reordering, in
\[
\bigotimes_a\End_{U(H_a)}(H_a^{\otimes k_a})
=\bigotimes_a\Span\{P_\sigma:\sigma\in S_{k_a}\}
\]
by Schur--Weyl duality \cite{Weyl}. Only spanning is needed. Each such permutation gives a contraction in \eqref{e:alltipmom}. Therefore the finite lists lie in a single orbit, with the fixed data included.

The closed conditions on $\prod_a U(H_a)$ for all finite lists have the finite intersection property. Thus a single element sends $\mathbf X$ to $\mathbf X'$ and fixes $\mathbf F$. Denote the stabilizer of $\mathbf F$ by $G_{\mathbf F}$. With the countable metric used after \eqref{e:filter}, every cluster point of the pulled back lists belongs to $G_{\mathbf F}\mathbf X$. Their distances to this compact orbit tend to zero by \eqref{e:opentight}. Right multiply the partial isometries at level $\nu$ by a minimizing element of $G_{\mathbf F}$. The initial projections consist of full blocks, so these changes commute with them. Hence all lists converge to the chosen $\mathbf X$ in the sense of \eqref{e:opentight}, preserving \eqref{e:markedalign}. The induced tensor products of unitaries commute with $Q_l$. Equation~\eqref{e:blockgram} extends the convergence to every allowed piece at fixed positive separation.

\subsection{The three-circle matrix}
Use the short circumference as one unit of time. Let $a,b$ denote compatible circle data including the target frames. Write $A_i$ for the conformal energies of the short circles and $A'$ for the long circle in its own units. By \eqref{e:central} the absolute generators divided by $\ell=2\pi$ are
\begin{equation}\label{e:AsAl}
\begin{aligned}
A_s&=A_1+A_2,& H_s&=A_s-n/2,\\
A_l&=A'/2+3n/8,& H_l&=(A'-n/4)/2=A_l-n/2 .
\end{aligned}
\end{equation}
For the long circle the time is divided by two. With $X_F(v,w)$ the one-tip piece, $v,w>0$, define on full energy blocks $d,c$ of $H_l,H_s$
\begin{equation}\label{e:Dmatrix}
(D_{F;a,b})_{dc}
=\ee^{\ell v d}(X_F(v,w))_{dc}\ee^{\ell w c},\qquad
X_F(v,w)=\ee^{-\ell v H_l}D_{F;a,b}\ee^{-\ell w H_s}.
\end{equation}
For two choices of admissible lengths, shorten both to a common smaller pair and use the subdivision identity to add back the differences. The first formula is independent of the lengths. The second is then Hilbert--Schmidt and continuous for arbitrary real $v,w>0$, by adjoining heat operators to a shorter admissible piece.
\begin{corollary}\label{c:tipinject}
For trivial target data on the two short NS ends at the reference width, $F\mapsto D_{F;1,1}$ is injective on $V_\lambda$.
\end{corollary}
\begin{proof}
The cuts at $0,2P$ on the surface of Proposition~\ref{p:tipreflect} leave a collar of unit length on both sides of each tip. By \eqref{e:branchnorm}, \eqref{e:branchremove} and \eqref{e:opentight}, for a unit $F$
\begin{equation}\label{e:tipHS}
\begin{aligned}
\|X_F(1,1)\|_2^2
&=\lim_\nu\ee^{-V_\nu f_u}|\alpha|^{-2\nu} I_\nu(D_\nu)\\
&=\zeta_0 C(u)|\mu|^{-2}\|\mathcal A F\|_2^2(1+O(u^\delta))>0 .
\end{aligned}
\end{equation}
If all the finite blocks vanished, so would the first line by \eqref{e:Dmatrix}. This proves the claim. The argument makes no assertion about a particular vacuum column or boundedness without collars.
\end{proof}

Move the arc with its endpoint and write $D=D_{F;1,1}$. Let $J_s=J_1+J_2$, $J_l=J'/2$, with $J_i,J'$ the geometric spins of \eqref{e:spaceall}, and let $k$ be the lifted exchange. For admissible positions translation gives the first relation below, with the sign from inverse displacement. Since $|J|\le A$ in the circle units it extends in every positive heat interval. Invariance in Proposition~\ref{p:tiprad} gives $U_l(k)D=D U_s(k)$ and $\Pi_l D=D\Pi_s$. Therefore
\begin{equation}\label{e:tipshift}
\begin{aligned}
D(x)&=\ee^{\ii\ell xJ_l} D\,\ee^{-\ii\ell xJ_s},\\
D(x+1)&=U_l(k)^{-1}\Pi_lD(x)\Pi_s
=D(x)U_s(k)^{-1},\\
D(x+2)&=D(x)\Pi_s .
\end{aligned}
\end{equation}
For the sign, fix $k$ by positive displacement on the base. Put $p=1$ on ordinary letters and $p=-1$ on odd letters. Translation of the pair of lifted samples by one short width acts as $p k$. Thus \eqref{e:spacelap} and \eqref{e:spaceall} give
\[
\ee^{-\ii\ell J_l}=S_{2P}(1/2)=\Pi_l U_l(k),\qquad
\ee^{-\ii\ell J_s}=\Pi_s,\qquad
(p k)^2=k^2=p\,\id .
\]
The short spins commute in sum with the exchange and $U_s(k)^2=\Pi_s$. Equation~\eqref{e:halfframe} below gives the corresponding computation with target transports.

\subsection{A common interval for the comparisons}\label{s:commoninterval}
We collect the restrictions on $u$ in the preceding arguments. There is a distinction between choosing the finitely many tests that determine a field and using this field in arbitrary finite products.

Fix one nonflat representative. In Lemma~\ref{l:commonchoice} include \eqref{e:tipforce} before fixing $L$. Use $b'_0,b'_1$ there, so
\[
\begin{aligned}
C_*L^{-1}-b'_0&<-b'_0/2,\qquad b'_1-b_*\rho/2<-b_*\rho/4,\\
C_LQ^k/R^2&\longrightarrow0 .
\end{aligned}
\]
These are precisely the margins used in \eqref{e:omission} on both surfaces. Thus the extension from \eqref{e:physicalroot} to \eqref{e:tipdatum} uses the curve of Corollary~\ref{c:local} without changing its plane equation. In particular \eqref{e:jointdefect} is applied before \eqref{e:loczero} and the latter before \eqref{e:closedopen}.

In the proof of Proposition~\ref{p:tipT} one can also fix $a,a_+$ before $L$. In \eqref{e:threeE} impose $C(a_1+4)/L<a_0/2$. Thus \eqref{e:tree-output} leaves weight $\exp(m_1+a_0m_2/2)$ for the two covering sums there. The walks have length at most $C Q(m_1+m_2/L)$ with $C$ independent of large $L$. A walk reaching distance $s$ therefore costs $\exp(-c s/Q)$ with $c>0$ independent of $L$. Choose $0<a<a_+$ small enough to pay for the path to $o_*$ from half this exponent. Then $\exp(a_+ A-ac_0L/2)\le1/4$ holds for all sufficiently large $L$.

For the empty cylinder it suffices to bound the closed readings at each fixed length from \eqref{e:closeempty}. In fact for $p=L$, $x,y\in\mathbb D_{>0}$ and fixed $u$, \eqref{e:heat-tail} gives
\[
0\le\limsup_{j\to\infty}\sum_{i>m}\lambda_i(P_j(y))
\le\frac{M_{y,p}^{\,p}}{p-1}m^{1-p}
\xrightarrow[m\to\infty]{}0 .
\]
The bound on $M_{y,p}$ uses the finite integrals at length $y/p$. Thus \eqref{e:alignempty} precedes any use of a limiting heat trace. The width $P$ of \eqref{e:physicalscales} is required for the estimates at the reference width. For another fixed admissible pair $x,y$ one may increase $j$ until the period bounds for \eqref{e:closeempty} hold.

For \eqref{e:scalartranslation} and Proposition~\ref{p:gen} use the single scalar space $V$ chosen at the start of Section~\ref{s:window}. The levels of \eqref{e:oscK} used to choose it are finite in number. The comparisons in \eqref{e:smallb} and \eqref{e:finiteid} use only $P_i,LP_i$, $0\le i<d$, up to simultaneous refinement. With $a=k/4$ the restrictions
\[
|a-n/4|\le 1/100,\qquad \max_{0\le i<d}\ell |b_i|\le 1/100,
\qquad \ell k<\ell(n+1)
\]
hold together for small $u$ by \eqref{e:twoaxes} and \eqref{e:smallb}. The argument from \eqref{e:sumdiff} to \eqref{e:spaceall} now uses exact trace identities at this $u$. In \eqref{e:specflow} the shift of the vacuum by $-1$ therefore stays within the range of \eqref{e:finiteid}.

Now fix $u$. For $r\ge1$ ordinary marks put $a_*=L^{1/4}$ as in \eqref{e:freeanchor}. After division by $a_*^{rk}$, the sum for the first merger in $k$ steps, for $r\ge2$, costs at most
\[
\sum_{i=0}^{k-1}a_*^{ri+(r-1)(k-1-i)-rk}
=a_*^{-r}\sum_{j=0}^{k-1}a_*^{-j}
\le \frac{a_*^{1-r}}{a_*-1}\le \frac1{a_*-1}.
\]
The constants for merged inputs occur at most $r-1$ times. For the ordered intervals of \eqref{e:occupied} the sum of the radii is $r\epsilon_u/(r+1)<\epsilon_u$, while coefficient extraction costs $((r+1)/\epsilon_u)^r$. Consequently neither \eqref{e:markedalign} nor the successive limits \eqref{e:sequential} in \eqref{e:mixedtrace} require smallness depending on $r$. To compare a period coefficient of total order $D$ in Lemma~\ref{l:cycle}, one uses at most $D$ additional stresses. For $D>0$ take $0<\delta<y/(2D)$ as after \eqref{e:allmom}. The remaining heat length exceeds $y/2$. The limit is taken at each order separately.

In \eqref{e:jointballs} the constant term in the exponent can depend on the number of marks and tips. Its coefficient of the input cover number is at most $a/2$, where $a$ now denotes the cover weight. At fixed graph $\mathcal G$, the sum in \eqref{e:branchremove} is bounded by
\[
\theta_0^l\sum_{i\ge0}(C_2/\theta_0)^{i+1}
\exp(-c p_0 L^i/Q_*)=O_{u,\mathcal G}(\theta_0^l).
\]
One increases the starting refinement for $\mathcal G$, keeping $u$ fixed. The choice of bases in \eqref{e:alltipmom} leaves all the earlier cylinder matrices fixed. Thus \eqref{e:tipreflect} and \eqref{e:opentight} refer to the same circle spaces as \eqref{e:closedopen}. Any further finite set of Laplace windows in Proposition~\ref{p:targetcluster} may require a smaller interval for comparison with the target. This last change only restricts the parameter of the family.

\subsection{Simultaneous comparison with the geometric data}\label{s:simultaneous}
We give the order of the choices for the actual integrals. In particular, adding a scalar eigenfunction later on must give the same fields on the earlier eigenspaces.

\begin{proposition}\label{p:jointuse}
Let $M,\Gamma$ be as in Section~\ref{s:flat}. Use the finite-period family of Proposition~\ref{p:period-family} and, for periodic spin on both cycles, the completion of Lemma~\ref{l:completion} through its stated orders. The construction in Sections~\ref{s:block}--\ref{s:openbranch} gives a number $u_\circ>0$, one curve on $0<u<u_\circ$ and, at each such $u$, one system of circle spaces and maps for which the three comparisons listed in
Theorem~\ref{h:input} hold simultaneously. In the comparison with $H_0$ there is an exhaustion $V_j\uparrow L^2(M,\pi)$ by spectral subspaces, with $V\subset V_1$, and thresholds $u_j\downarrow0$. For $0<u<u_j$ the choices in \eqref{e:YD} for $i\le j$ satisfy
\begin{equation}\label{e:jointwindows}
Y_j|_{V_i}=Y_i,\qquad D_j|_{V_i}=D_i,\qquad
Y_jD_j^{-a}|_{V_i}=Y_iD_i^{-a}\quad(a\in\Z_{\ge0}).
\end{equation}
All these columns use the same circle maps at $u$.
\end{proposition}
\begin{proof}
\step{Background}
Fix the constants as in Section~\ref{s:commoninterval}. In \eqref{e:actualroot} use the entire parameter ball. Equations \eqref{e:commonb}, \eqref{e:Breal} and \eqref{e:jointdefect} give, before restricting to a curve,
\[
\mathscr B_{u,x}\mathcal F_u(x)=0,\qquad
\|D^2\|+\|\bar D^2\|+\|D-\bar D\|\le p(s)|o|.
\]
Here $D,\bar D$ are the arrows of \eqref{e:actual-D}. The estimate, with $|o|\le p(s)u^4$, is the one used for the last term in \eqref{e:curved} in Proposition~\ref{p:actual-comp}. In particular, we can form the compressed matrices before proving they vanish. On the invariant curve \eqref{e:curve}, Corollary~\ref{c:local} verifies \eqref{e:h0}--\eqref{e:h2} for those matrices and gives \eqref{e:loczero}. For spin periodic on both cycles $w_\infty^b=\bar b=0$ gives $\pi_0 D Z_\Lambda=0$ by \eqref{e:exact-W} for
$n_\Lambda\ge P_0$ and by the source-free descent in
the proof of \eqref{e:Breal} for
$P_{\min}\le n_\Lambda<P_0$. Thus the completion is applied only after its hypothesis holds. This proves \textup{(i)}. Keep this solution throughout.

\step{Scalar columns}
Take $V_1$ through the endpoint in Section~\ref{s:window}. Use endpoints $B_j\to\infty$ increasing outside $\Spec H_0\cup\Spec H_\pi$. Such a choice is possible by ellipticity on the compact target. Around each distinct eigenvalue of $H$ in the proof of Proposition~\ref{p:targetcluster} fix one circle of radius less than a third of the distance to the remaining spectrum. For any fixed $j$ the comparison of the resolvents on the resulting finite union holds on an interval $0<u<\delta_j$. On the eigenspace with projection $P_\lambda$, the formula there reads
\[
Y_j P_\lambda=\Pi_\lambda B P_\lambda,\qquad
D_j P_\lambda=(P_\lambda A\Pi_\lambda B|_{\im P_\lambda})^{-1}
P_\lambda A T\Pi_\lambda B P_\lambda .
\]
In this display $A,B$ are the comparison maps for the scalar resolvent. The inverse exists by the estimate for $P_\lambda A Y$ there. Since $T$ preserves $\im\Pi_\lambda$, the image of the second expression lies in $\im P_\lambda$. Both expressions are independent of the upper endpoint. This proves \eqref{e:jointwindows} whenever the inverses exist.

For this finite list impose also the smallness bounds in the scalar estimates of Theorem~\ref{t:translation} and Proposition~\ref{p:Scol}. These bounds are uniform under the unitary choices in \eqref{e:markedalign}, since they use the operator norms on the indicated blocks and the pairings of the measured columns. Decrease $\delta_j$ so that $\|1-D_j\|\le C_j u^2<1-L^{-1/4}$. Take $u_1=u_\circ\le\delta_1$, with the restrictions of Section~\ref{s:commoninterval}, and $u_{j+1}=\min(u_j/2,\delta_{j+1})$. At a fixed $u$ set $r=\max\{j:u<u_j\}$. Then
\[
\|Y_rD_r^{-a}\|_{++}
\le \|Y_r\|_{++}(1-C_r u^2)^{-a}\le \|Y_r\|_{++}L^{a/4}.
\]
By $TY_r=Y_rD_r$ these are the columns of \eqref{e:rootseq} with $h=0$. Include this one finite space at the start of the cylinder comparison. No upper bound on the number of occurrences of its columns enters the choice of $r$.

\step{Closed and open integrals}
By \eqref{e:physicalroot} and \eqref{e:xi}, the scalar in a step of the normalized periodic integral is
\[
\xi_{L\Lambda}c_\Lambda/\xi_\Lambda
=\exp\left(\delta_\Lambda+\sum_{a\ge1}\delta_{L^a\Lambda}
-\sum_{a\ge0}\delta_{L^a\Lambda}\right)=1 .
\]
The restriction to physical fields works on each spin period. The identities involving the odd differential are first used on periodic spin. The estimates \eqref{e:finite-errors}, \eqref{e:partitionHS} and \eqref{e:heat-tail} now give the comparisons for empty pieces in Theorem~\ref{t:heat}. For the marked pieces apply Proposition~\ref{p:markalign}, \eqref{e:frameinter} and Corollary~\ref{c:opencommon}. This proves \textup{(ii)}. In this application there is no limit in the length of the word. For instance the coefficient bound for $m\ge1$ marked positions uses radii $\epsilon_u/m$, so the factor $(m/\epsilon_u)^m$ only multiplies an error tending to zero at fixed $m$.

\step{Contours and the time direction}
The reference exponential in \eqref{e:axisreference} is the one in this same periodic density. In particular the simple-pole calculation in Proposition~\ref{p:supercircle} uses, by \eqref{e:axiscontact},
\[
\mathfrak d\big((Z^0)'B_{q,2}\big)
=-\mathfrak d\big((Z^0)''(K_1,F_q)+V_1(Z^0)'F_q\big).
\]
For the opposite current use Proposition~\ref{p:oppreal}. In passing to the separated readings both identities use Lemma~\ref{l:removeQ}. Thus the scalar columns in Theorem~\ref{t:translation} and the ones used for the finite window in Proposition~\ref{p:gen} come from the same \eqref{e:markedalign}. With the bounds of Section~\ref{s:commoninterval} we can apply \eqref{e:sumdiff}--\eqref{e:spaceall} and Theorem~\ref{t:central}. In particular the heat factors on the long circle of \eqref{e:AsAl} are fixed before comparing the ramified pieces.

\step{Keeping the earlier limits}
Equation \eqref{e:tipdatum} restricts the background of \textup{(i)} away from the tips. With this restriction Proposition~\ref{p:tipreflect} gives \eqref{e:tipreflect}. Use the normalization \eqref{e:branchnorm}, then \eqref{e:branchremove} and \eqref{e:opentight}. To spell out the effect on the earlier comparison, denote the unitary change at an end $a$ by $U_{\nu,a}$. It belongs to the stabilizer obtained from \eqref{e:alltipmom}. For an earlier matrix $F:a\to b$ with both collars, and an earlier transport $U_g(h)$ from $g$ to $g'=h\cdot g$, we have
\[
U_{\nu,b}F U_{\nu,a}^*=F,\qquad
U_{\nu,g'}U_g(h)=U_g(h)U_{\nu,g}.
\]
For the second equality remove the two heat factors on each energy block. In the first, it suffices to use the determining sets of \eqref{e:blockgram}, since the unitaries preserve full blocks. Put $\widehat V_{\nu,a}=V_{\nu,a}U_{\nu,a}$. For every fixed earlier piece,
\[
\begin{aligned}
\|F_\nu-\widehat V_{\nu,b}F\widehat V_{\nu,a}^*\|_2
&=\|F_\nu-V_{\nu,b}FV_{\nu,a}^*\|_2\longrightarrow0,\\
U_{N_\nu,g}(h)\widehat V_{\nu,g}
&=V_{\nu,g'}U_g(h)U_{\nu,g}
=\widehat V_{\nu,g'}U_g(h)
\end{aligned}
\]
where the second line holds eventually by \eqref{e:frameinter}. The initial projections are unchanged. For the new pieces the same choice gives convergence by \eqref{e:alltipmom} and \eqref{e:blockgram}. This proves \textup{(iii)} on the spaces of \textup{(ii)}. All comparisons use $u<u_\circ$. Only the initial refinement, the constants in the estimates and the number of terms in a fixed contraction depend on the chosen word and geometry.
\end{proof}

\section{The stress residue at a branch point}\label{s:branchward}
Fix a maximal-modulus eigenvalue $\lambda$ in Proposition~\ref{p:tiprad}, $F\in V_\lambda$. Set $U=T_*/\lambda$, $\alpha=\omega_u\lambda$. The coordinates near the join are $w=\ell(y-\ii x)$, $\bar w=\ell(y+\ii x)$, in units of a short circumference. We use $J_s,J_l$ for the spins in \eqref{e:tipshift}. All end products are first taken with positive empty intervals. A point away from the branch point means a point on the unfolded surface. Two points with the same projection on different sheets are allowed.

\subsection{Ordinary discs on the joining surface}
First consider an ordinary disc on one sheet. Its insertions may be the currents $j,G^\pm,T$, their opposite chiralities, a measured scalar $Y$ or their reflections. The stress tensor on the cylinder includes the constant $-c/24$. For a holomorphic vector field $f$ on this disc the identity to transfer is
\begin{equation}\label{e:tipordinary}
\frac1{2\pi\ii}\oint_w f(z)T(z)B(w)\,\dd z
= f(w)\partial B(w)+f'(w)B(w)h_B
+\id_{\{B=T\}}\frac c{12}f'''(w)\id .
\end{equation}
Here $c=3n$, with $h_B=1,3/2,2,\Delta/2$, respectively, in the indicated chirality, and $h_B=0$ for currents of the opposite chirality. The derivative of an opposite current is zero in this direction. For the other sheet the whole integral is zero. Use smooth radial averages of the contour with a positive lower bound on its radius. Test the center as well. We also require $\bar\partial B=0$ for the chiral currents and the local residues of the other currents, including \eqref{e:halfpole}.

Let $X$ denote either a tested difference or the tested antiholomorphic derivative, in the piece containing the branch point. When their time projections are disjoint, cut out the ordinary strip. Then $X=0$ by \eqref{e:HSresidue}, \eqref{e:vir}, \eqref{e:scalarmode} and their reflected formulas. To include the time of the branch point cut off all ordinary boxes away from that time and retain a positive heat length $\delta$ on each side. In units of \eqref{e:Dmatrix} we have
\begin{equation}\label{e:ordinaryshift}
\begin{aligned}
X&=\ee^{-\ell\delta H_l}X_0\ee^{-\ell\delta H_s},
\qquad \|X_0\|_2<\infty,\\
\Phi(r)&=\ip{\ee^{\ii\ell rJ_l}X\ee^{-\ii\ell rJ_s}}{X}_2
=\sum_{a,b}\ee^{-\ii\ell r(j_a^l-j_b^s)}|X_{ab}|^2 .
\end{aligned}
\end{equation}
The sum converges normally for $|\Im r|<2\delta$ by $|J_i|\le A_i$. For admissible real $r$, \eqref{e:branchremove}--\eqref{e:projsew} give this pairing by translating the whole reflected piece, with opposite shifts at its two cuts.

Let \(0<x_1<\cdots<x_m<1\) be the distinct horizontal coordinates at this time. Put \(d=\min(x_1,1-x_m,\min_{i<m}(x_{i+1}-x_i))\), omitting the last term for \(m=1\). Shrink the ordinary discs to horizontal half-widths less than \(d/100\). For \(d/12<r<d/6\), rotate the original closed lattice by \((x',y')=(-y,x)\). The new times lie in disjoint bands about
\[
0,\quad r,\quad x_1,\quad x_1+r,\ldots,x_m,\quad x_m+r .
\]
Place both tips and the exchange arc inside the first region, up to the gap before $x_1$. Outside, each new circle traverses one path and its reflected reverse. Their target transports cancel and the induced spin is antiperiodic. Coincident horizontal coordinates on separate sheets are now on separate ordinary circles. The piece containing the tips is bounded in Hilbert--Schmidt norm by its reflected four-tip integral, by Lemma~\ref{l:branchcut}. Thus the vanishing of the ordinary difference suffices.

To check the units let $\beta>0$ be the sum of the two end lengths before reflection. On side $\tau$, $z'=d_\tau z$, $d_\tau=\ii\tau/(2\beta)$. For $f_{\rm new}(z')=d_\tau f(z'/d_\tau)$,
\[
\begin{aligned}
f(z)T(z)\,\dd z&=f_{\rm new}(z')T'(z')\,\dd z',&
f(z)\partial_z&=f_{\rm new}(z')\partial_{z'},\\
f'(z)&=f'_{\rm new}(z'),&
f'''(z)&=d_\tau^2 f'''_{\rm new}(z').
\end{aligned}
\]
The last factor agrees with that of the center $T$. The scalar matrix $(2\beta)^{-\Delta}$ commutes with $\Delta$ and is independent of position. The spin lifts for odd roots act on the center and its contour in the same order. For a current $B$ of weight $p$ the coefficient with test $(z-w)^m$ changes by $d_\tau^{p-1-m}$ in addition to the center factor, exactly its weight shift. These statements follow by changing coordinates in the actual roots with their masks. Thus the ordinary difference vanishes on the turned strip. The admissible shifts are dense in $(d/12,d/6)$, so $\Phi$ vanishes on this interval. The identity theorem on $|\Im r|<2\delta$ now gives $\Phi(0)=\|X\|_2^2=0$. A finite partition into these boxes proves the identities throughout the punctured region. In particular angular averages there compute Laurent coefficients in the presence of separated probes.

\subsection{Probes at the time of the branch point}\label{s:equal}
After rotation we need only a norm bound on the piece containing the two branch points. Let $D$ denote the branch matrix and $C_{q,\rho}$ the Laurent coefficient obtained by radial averaging on an annulus of outer radius $\rho$. Fix one of the differences
\begin{equation}\label{e:ann-diff}
X_\rho=C_{q,\rho}(B,F)\quad(q>p\ \text{or}\ q=(p+1)/2),\qquad
X_\rho=C_{2,\rho}(T_\Sigma,F)-D_{\mathsf H_\tau F}.
\end{equation}
Here $p$ is the weight of $B$, $T_\Sigma$ is the sum of the two stresses on the indicated side, and $\mathsf H_\tau$ is for now any fixed map on $V_\lambda$. Equip each term, including $D$, with identical external heat lengths. Write $X_\rho[h]$ for the difference with additional probes tested against $h$ on the original lattice and then passed to the limit.
\begin{lemma}\label{l:equaltime}
On the surfaces of Section~\ref{s:openbranch}, suppose $X_\rho=0$ for every sufficiently small fixed $\rho$ and arbitrary positive heat margins. Then $X_\rho[h]=0$ on the full domain of separated probes for all sufficiently small $\rho$ depending on the support of $h$.
\end{lemma}
\begin{proof}
It suffices to use admissible end lengths in the rotation. Cut at admissible heights in the empty end intervals, retaining positive margins on the inside. Upon restoring the omitted lengths one multiplies on each side by a bounded heat operator, by \eqref{e:markedalign} and \eqref{e:opentight}.
Localize near a fixed configuration. Cut off the probes whose times differ from the branch time. Measure distances in units of the short circumference. The remaining distinct horizontal coordinates satisfy
\[
0=x_0<x_1<\cdots <x_m<x_{m+1}=1,\qquad
12b<\min_{0\le i\le m}(x_{i+1}-x_i).
\]
At a repeated coordinate there is one probe on each sheet. Take boxes of horizontal half-width less than $b/8$. After fixing their vertical intervals around zero choose $\rho<b/8$ so that each interval contains a subinterval above $2\rho$. Translate the whole reflected piece by an admissible $r\in(b,2b)$. Fix a second test $h_0$ in these boxes, independently of $h$. Use $Y=X_\rho[h_0]$ on the reflected side and put
\begin{equation}\label{e:K-box}
K_r(h)=\ip{\ee^{\ii\ell rJ_l}Y\ee^{-\ii\ell rJ_s}}{X_\rho[h]}_2 .
\end{equation}
Apply the two inverse shifts at the seams before removing them. In coordinates $(x',y')=(-y,x)$ the bands have centers
\[
0,\ r,\ x_1,\ x_1+r,\ldots,x_m,\ x_m+r .
\]
Join the two branch points inside the first two bands and their gap. Outside this region each vertical circle follows a path and its reflected reverse. The two target transports cancel in that order and the trace gives antiperiodic spin. Thus the probes occupy two ordinary cylinders, each with strictly separated bands. This operation takes place on the whole test box. The supports remain separated on the cover even when an original time is zero.

Let $Q_\nu(h)$ be the ordinary part, and $C_{\nu,r}$ the remaining part, with the fixed mirror tests split between the two. The reflected square of $C_{\nu,r}$ has four separated branch points. For fixed $r,\rho,Y$ the separated graph estimate and convergence of the ordinary strips give
\begin{align}
|K_r(h)|
&=\lim_{\nu\to\infty}\abs{\Tr(C_{\nu,r}Q_\nu(h))}
\le \sup_\nu\norm{C_{\nu,r}}_2\lim_{\nu\to\infty}\norm{Q_\nu(h)}_2
\le C(r,\rho,Y)\norm{Q(h)}_2 . \label{e:weak-rot}
\end{align}
For a difference, take the corresponding finite direct sum. The map $Q(h)\mapsto K_r(h)$ is therefore a bounded linear functional on its span. Extend it to the closure and set it equal to zero on the orthogonal complement. This supplies one functional for all $h$, including tests meeting the original equal-time hyperplanes.

Fix product tests in the horizontal variables. We detail the passage from distributions to ordinary functions of the remaining angles. On a shortened ordinary band with one probe let $T$ be its Hilbert--Schmidt valued distribution in $y$. Its reflected norm in \eqref{e:markedalign} and continuity of the two separated tests give $\|T(f)\|_2\le C\|f\|_{C^m}$ on a fixed compact interval. For unit joint eigenvectors $a,b$ of $A,J$, translation of the test, initially by admissible displacements, gives
\[
\begin{aligned}
T_{ab}(y+r)&=\ee^{\ii\omega_{ab}r}T_{ab}(y),&
|\omega_{ab}|&\le|\kappa|(A_a+A_b),\\
T_{ab}(y)&=c_{ab}\ee^{\ii\omega_{ab}y},&
|c_{ab}|&=|T_{ab}(\chi\,\ee^{-\ii\omega_{ab}y})|
\le C_\chi(1+|\omega_{ab}|)^m .
\end{aligned}
\]
Here $\omega_{ab}=\pm\kappa(J_a-J_b)$ and $\int\chi=1$. Indeed continuity extends the first identity to all small shifts. The derivative of $\ee^{-\ii\omega_{ab}y}T_{ab}$ is then zero as a distribution. With extra heat $t>0$ on both ends,
\[
\sum_{a,b}\ee^{-2t(A_a+A_b)}|c_{ab}|^2
\le C_t\big(\Tr\ee^{-tA}\big)^2<\infty .
\]
The constant absorbs the polynomial in the preceding estimate. We take $t$ from the empty ends, leaving another positive interval on each. For the $i$-th remaining point the original time $y_i$ is an angle after the turn. Its two translation factors are $\exp(\pm\ii\kappa_i y_iJ)$, with real $\kappa_i$. Reserve heat length $a_i>0$ on each adjacent side. On the individual joint blocks, $|J|\le A$ gives
\begin{equation}\label{e:box-tails}
\norm{\id_{\{A>E\}}\ee^{-a_iA}\ee^{\pm\ii\kappa_i z_iJ}}
\le\sup_{\lambda>E}\ee^{-(a_i-|\kappa_i\Im z_i|)\lambda}
\le \ee^{-a_iE/2}\qquad (2|\kappa_i\Im z_i|\le a_i).
\end{equation}
Shorten the strips first to retain their Hilbert--Schmidt bounds. Inserting finite spectral projections at the angle factors now gives local uniform convergence in Hilbert--Schmidt norm. Hence $Q$, and by \eqref{e:weak-rot} also $K_r$, have real analytic densities in the $y_i$. On the nonempty subbox $\min_i y_i>2\rho$ one can cut an empty band after the annulus in the original direction. There the pairing vanishes by $X_\rho=0$. Analytic continuation gives $K_r(h)=0$ throughout the box. Continuity of the distributions and density of finite sums of product tests give the same identity for general $h$.

Finally put $Y=X_\rho[h]=\ee^{-\delta A_l}Y_0\ee^{-\delta A_s}$ with $\delta>0$ and $Y_0$ Hilbert--Schmidt, absorbing the vacuum constants. Then
\[
K_r(h)=\sum_{a,b}\ee^{-\ii\ell r(j_a^l-j_b^s)}
|Y_{ab}|^2,\qquad \ell|\Im r|<2\delta .
\]
The absolute sum is bounded by $\norm{Y_0}_2^2$. The admissible shifts are dense in $(b,2b)$, so $\norm{Y}_2^2=K_0(h)=0$. Use a finite cover of the support, choosing the radius below all the resulting bounds. On a free annulus the Laurent coefficient is independent of the averaging radius.
\end{proof}

\subsection{One shrinking annulus}
We prove the two identities required by Lemma~\ref{l:equaltime} without any extra probes on the side where the annulus shrinks. The mirror may contain an insertion on a fixed annulus. A choice of lift diagonalizes the finite monodromy by Fourier projection. On a component on which a turn acts by $\ee^{-2\pi\ii q}$, let $C_q$ denote the coefficient of $w^{-q}$ in the heat-sandwiched matrix. One may take four turns, since two turns on an odd root give a sign. For $T_\Sigma,T_\nabla=T_1-T_2$ we have respectively $q\in\Z,\Z+1/2$. The same argument uses the conjugate coordinate on the other side.

Choose $a$ large compared with the counting radius and the omitted central square. Take a smooth radial probability on $a<|v|<2a$, with normalized angular measure on the full turns, and denote the product by $\dd\beta(v)$. Set $s_m=s_0 L^{-m}$, $s_0=\ell/P$, where $P$ is the coarse short circumference. By ordinary holomorphy on the punctured disc, for all sufficiently large $m$,
\begin{equation}\label{e:annread}
\begin{aligned}
Z_m&=s_m^p\int v^q X(B(s_m v);F)\,\dd\beta(v)\\
&=s_m^p\sum_{q'}s_m^{-q'}C_{q'}
\int v^{q-q'}\,\dd\beta(v)
=s_0^{p-q}L^{(q-p)m}C_q .
\end{aligned}
\end{equation}
The Laurent series converges normally on this particular compact annulus. No upper bound on $q'$ has been assumed.

\begin{lemma}\label{l:annmerge}
There is a local root $K_q(F)$, independent of the surface outside the disc, with the following property. Let $Y_b$ be a reflected test piece with its spline starting levels at most $b$, or a piece $X_G$, $G\in V_\lambda$. For bounded linear functionals $\ell_{b,j}$ independent of $q$, and numbers $e_{b,m}$, one has
\begin{equation}\label{e:annmerge}
\begin{aligned}
\ip{Y_b}{Z_m}_2
&=\sum_{j=0}^m\ell_{b,j}U^{m-j}K_q(F)+e_{b,m},\\
\|\ell_{b,j}\|+|e_{b,j}|&\le C_b^{j+1}\ee^{-c_b L^j},\\
\sum_{j\ge0}\ell_{b,j}(G)&=\ip{Y_b}{X_G}_2
\qquad (UG=G).
\end{aligned}
\end{equation}
Constants in the error for $Z_m$ may depend on $q$.
\end{lemma}
\begin{proof}
We give the two telescopings, to distinguish a spline starting level from the level of the annulus. Work first on the infinite cone. In a finite sector partition use the test $v^q\dd\beta(v)$ with the chosen projection and lift. At relative level $i$ the coefficient of the ordinary root has factor
\[
s_m^p \big((P/\ell)L^{m+i}\big)^p=L^{pi}.
\]
On the long side $(2P/\ell)^p$ is accompanied by $2^{-p}$. The tip factor per step is $\alpha^{-1}\omega_u=\lambda^{-1}$. For a spline start $d$, write $A_{d,i}$, $i\ge d$, for the two prescribed inputs, including the descendants of the coefficients $u_d$ of \eqref{e:splitcost}. For $i<d$ propagate the two inputs independently, using $D_{\rm free}$ on the ordinary root and retaining their respective anchors. Terms from truncating a lift to a fraction of its distance to the tip are placed in the difference below. Let $\mathcal P$ be the cone step with its scalar removed. The difference before joining labels satisfies
\begin{equation}\label{e:anncost}
\begin{aligned}
B_{d,i}&=\lambda^{-1}\mathcal P A_{d,i+1}-A_{d,i},\\
\|B_{d,i}\|_{\{o_*,v_i\}}
&\le C^{i+1}\|u_d\|_1 L^{d/4+(d-i)_+/4}\ee^{-c a L^i/Q_*},\\
\|U^i B_{d,i}\|_*&\le C_a^{i+1}L^{d/2}\|u_d\|_1
\ee^{-c'a L^i/Q_*}.
\end{aligned}
\end{equation}

The middle norm is the sum over paths, with a second counting point at the current center $v_i$ of each path as in \eqref{e:tipresidue}. The child sums give the ordinary eigenrelation and $T_*F=\lambda F$ when $i\ge d$. Below $d$ use \eqref{e:freeanchor} for the $d-i$ remaining steps, with the initial bound $C L^{d/4}$ from \eqref{e:multiweight}. In either case only a tree joining the two regions, a truncated support or a failure of the ordinary chart survives. Since $|v_i|\ge aL^i/2$, \eqref{e:jointballs} and the unused length weight pay for the middle exponential. For the last line use the joint step on the difference with both counting points, moving $v_i$ to its nearest parent at each step. This costs $C^i$. Joining the two counting points costs $\exp(C(1+a/Q_*))$ at relative level zero. The notation $U^i$ here means this iteration on a joint representative. The one-anchor power estimate is used only after the joining.

By \eqref{e:splitcost} the sum of $L^{d/2}\|u_d\|_1$ is finite. At a finite depth $i_0\ge d$, successively subtracting the independent terms leaves $A_{d,0}+\sum_{i<i_0}U^i B_{d,i}$ at relative level zero. Combine the two inputs of $A_{d,0}$ with the original exclusion. Its norm is at most $C_a L^{d/2}\|u_d\|_1$. Hence the limit is
\begin{equation}\label{e:Kcone}
K_q(F)=\sum_{d\ge0}\left(A_{d,0}
+\sum_{i\ge0} U^i B_{d,i}\right).
\end{equation}

For the second telescoping let $p_{b,j}(G)$ be the closed functional on the original surface at absolute level $j$, with input $\alpha^{-j}G$ in place of the shrinking pair and the level-$j$ mirror data. Retain the full scalar \eqref{e:zetatip}. Put it equal to zero before a fixed admissible initial level greater than $b$, and put $p_{b,-1}=0$. Then
\[
\ell_{b,j}=p_{b,j}-p_{b,j-1}U,\qquad
p_{b,m}=\sum_{j=0}^m\ell_{b,j}U^{m-j}.
\]
All mirror masks at higher levels reproduce their parent sums exactly. The single-cone step at the marked tip gives $U$ on arbitrary inputs. The remaining terms cross a fixed distance or come from the background comparison of Proposition~\ref{p:tipreflect}, whence $\|\ell_{b,j}\|\le C_b^{j+1}\ee^{-c_b L^j}$. On $UG=G$ the sum is $\lim_j p_{b,j}(G)$, which is the asserted pairing by \eqref{e:branchremove}.

To compare $\ip{Y_b}{Z_m}_2$ with $p_{b,m}(K_q(F))$, classify the first contact with the exterior above level $m$. If it occurs while the two inputs are separate at relative level $i$, its length is at least $c_b L^{m+i}$. After an internal difference at level $m+i$ the contacting part still crosses at least $c_b L^m$ in the units where it occurs. If both estimates charge the same tree, use $\min(\ee^{-x},\ee^{-y})\le\ee^{-(x+y)/2}$. Including all later propagation, both errors are bounded together by
\[
C_b^{m+1}\sum_{d\ge0}L^{d/2}\|u_d\|_1
\sum_{i\ge0} C_b^{i+1}
\left(\ee^{-c_b L^{m+i}}
+\ee^{-c'aL^i/(2Q_*)-c_b L^m/2}\right)
\le (C'_b)^{m+1}\ee^{-c'_b L^m}.
\]
The internal comparison of a truncated lift with its cone lift obeys the same bound when the lift reaches the exterior. This proves \eqref{e:annmerge}.
\end{proof}

\begin{proposition}\label{p:tipward}
On every joining piece with separated probes, for either chirality,
\begin{equation}\label{e:tipward}
C_q(B,F)=0\quad(q>p),\qquad
C_2(T_\Sigma^\tau,F)=X_{\mathsf H_\tau F},\qquad
\mathsf H_\tau F=P_1 K_2^\tau(F)\in V_\lambda .
\end{equation}
Here $P_1$ is the spectral projection of $U$ at one, and the same probes are understood on both sides. In particular $T_\nabla^\tau$ has order at most $3/2$.
\end{proposition}
\begin{proof}
For now omit additional probes on the shrinking side. By \eqref{e:tiprad} and \eqref{e:annmerge},
\[
s_0^{p-q}L^{(q-p)m}|\ip{Y_b}{C_q}_2|
\le C_{b,q}(1+m)^{b_u}.
\]
If $q>p$, fix $b$ and let $m\to\infty$. Thus the pairing vanishes. For $T_\Sigma^\tau$ and $q=2$ put $K=K_2^\tau(F)$, $\mathcal E_b(z)=\sum_{j\ge0}z^j\ell_{b,j}$. Summing \eqref{e:annmerge} for $|z|<1$ gives
\begin{equation}\label{e:tipresolvent}
\mathcal E_b(z)(1-zU)^{-1}K
=\frac{\ip{Y_b}{C_2}_2}{1-z}+g_b(z).
\end{equation}
Both $\mathcal E_b$ and $g_b$ are entire, since changing the finite initial segment contributes a polynomial. By Proposition~\ref{p:tiprad}, $1$ is isolated with finite algebraic multiplicity. Write $N=(U-1)P_1$, $N^k=0$. Near $1$,
\[
(1-zU)^{-1}K=\sum_{i=0}^{k-1}
\frac{z^i N^iP_1K}{(1-z)^{i+1}}+R(z),\qquad R\ \text{holomorphic}.
\]
If the last nonzero term has $i=h\ge1$, then $G=N^hP_1K\ne0$, $UG=G$. At the reference width with trivial target frames, take $Y_b=X_G(1,1)$. Multiply \eqref{e:tipresolvent} by $(1-z)^{h+1}$ and let $z\uparrow1$. This gives
\[
0=\mathcal E_b(1)G=\|X_G(1,1)\|_2^2>0 ,
\]
by \eqref{e:tipHS}, a contradiction. Hence $NP_1 K=0$ for this source. This argument does not require $N=0$ on $\operatorname{im} P_1$. We have kept $b$ fixed throughout the Abel limit. In each frame comparison of the simple coefficients at one gives
\[
\ip{Y_b}{C_2}_2=\mathcal E_b(1)P_1K
=\ip{Y_b}{X_{P_1 K}}_2 .
\]

Fix one sufficiently large $m_0$ and take $Y=C_q$ in the first case, $Y=C_2-X_{P_1K}$ in the second, using \eqref{e:annread} at $m_0$ to represent each coefficient. For a single spline start, reflect that term against itself. The two copies of \eqref{e:multiweight} cost $A_{\mathbf d}^2$ and the remaining sum is finite by \eqref{e:branchremove}, at this fixed separation. Taking square roots and then summing gives
\[
\|Y-Y_b\|_2\le C_{m_0,q}\sum_{\max d_i>b} A_{\mathbf d}
\longrightarrow0,\qquad
\|Y\|_2^2=\lim_{b\to\infty}\ip{Y_b}{Y}_2=0.
\]
There is no uniformity requirement in $m_0$. By Laurent uniqueness these identities hold for all smaller annuli and Corollary~\ref{c:tipinject} makes the local map independent of the averaging rule. Lemma~\ref{l:equaltime} now restores all separated probes. Shortening and adjoining empty end intervals as in \eqref{e:Dmatrix} gives all positive heat margins.
\end{proof}

\subsection{The two weight operators}
Use the short coordinate $w_\tau$ for the stress on all three ends. The two short ends contribute their sum. On the long end the coordinate is $w_\tau'=w_\tau/2$, so the integral with the exponential test is
\[
\frac{1}{2\pi\ii}\int_{\rm long}
\ee^{m w_\tau}\tfrac14 T'(w_\tau/2)\,\dd w_\tau
=\tfrac12\left(L_{2m}'-\tfrac c{24}\delta_{m0}\right).
\]
Add $2c/24$ to the zero modes on both sides. With the chirality superscript suppressed this gives
\begin{equation}\label{e:longmodes}
L_m^s=L_m^1+L_m^2,\qquad
L_m^l=\tfrac12 L'_{2m}+\tfrac c{16}\delta_{m0}\id,\qquad
\delta_m X=L_m^l X-X L_m^s .
\end{equation}
Indeed $[L_m^l,L_{-m}^l]=2m L_0^l-mc/8+c(8m^3-2m)/48=2mL_0^l+2c(m^3-m)/12$. Both ends have charge $2c$, and the sums of their two chiral zero modes are $A_l,A_s$. Move the line with test $\ee^{mw_\tau}-1$ past the join. By \eqref{e:tipward} the simple pole drops out and the double pole contributes $m\mathsf H_\tau$. Thus on finite blocks,
\begin{equation}\label{e:tipmode}
\begin{aligned}
(\delta_m^\tau-\delta_0^\tau)D_F&=mD_{\mathsf H_\tau F},\\
D_{[\mathsf H_+,\mathsf H_-]F}
&=[\delta_1^+-\delta_0^+,\delta_1^--\delta_0^-]D_F=0 .
\end{aligned}
\end{equation}
There is only one intermediate energy per mode, so all compositions in the second line are defined. Corollary~\ref{c:tipinject} gives $[\mathsf H_+,\mathsf H_-]=0$. No reality of their eigenvalues has been used.

\section{Detection on the two vacua}\label{s:vacjoin}
Use trivial target transport on two short NS circles of the reference width. Put $o=\Omega\otimes\Omega$, and read $W_F=D_F o$ in the product of the long energy spaces. Since $L_0^s o=L_{-1}^s o=0$, the $m=-1$ equation of \eqref{e:tipmode} reads
\begin{equation}\label{e:Wker}
W_{\mathsf H_\tau F}=(L_0^{l,\tau}-L_{-1}^{l,\tau})W_F.
\end{equation}
The vacuum equation for $L_{-1}$ follows by squaring and using $[L_1,L_{-1}]=2L_0$. Thus $\ker W$ is invariant under the two commuting matrices. If it is nonzero, take a common eigenvector $F\ne0$ in this kernel, set $D=D_F$ and write $\mathsf H_\tau F=h_\tau F$. We allow $h_\tau\in\C$.

\subsection{Continuation of a measured insertion through time zero}
Let $B$ be a measured scalar, one of the supercurrents or its actual reflected insertion. On a small lift with $0<x<1$, let $X(w,\bar w)$ be its joint distribution with the join, with the two external heat factors removed on finite blocks. Use $p_\tau=\Delta/2$ on both sides for the scalar, $3/2,0$ in the active and inactive directions for a supercurrent, and the corresponding actions on the reflected labels. Set
\[
f(w)=\ee^w+\ee^{-w}-2,\qquad
\delta_f^\tau=\delta_1^\tau+\delta_{-1}^\tau-2\delta_0^\tau .
\]
Since $f(0)=f'(0)=0$, \eqref{e:tipward} cancels the entire contribution at the join, with the center of $B$ still tested. By \eqref{e:tipordinary} the only remaining residue is at $B$. Thus on the entire box,
\begin{equation}\label{e:parabolic}
\begin{aligned}
\delta_f^\tau X&=f(w_\tau)\partial_{w_\tau} X+f'(w_\tau)X p_\tau,\\
z&=(\ee^w-1)^{-1},& \dd z/\dd w&=-1/f(w),\\
Z&=X f(w)^{p_+}f(\bar w)^{p_-},&
\partial_z Z&=-\delta_f^+ Z,\qquad
\partial_{\bar z}Z=-\delta_f^- Z .
\end{aligned}
\end{equation}
Choose the branches on the box and pull back the distribution with the real Jacobian in the test. In the first derivative, $-f\partial_w(f^{p_+})=-f' f^{p_+}p_+$. This is precisely the second term required for the constant coefficient equation.

For unit output and input vectors of energies $a,b$ in the $A_l,A_s$ units, write $Z_{uv}=\ip{u}{Zv}$. Shorten the ends, leaving strictly positive reserves on each. Denote the exponents removed at the shortened ends by $t_l,t_s$. On an interior box $K$, \eqref{e:multiweight} and the reflected square give
\[
\|Z_{uv}\|_{H^{-d}(K)}
\le C_K\ee^{t_l a+t_s b}
\]
for a fixed integer $d$, by bounding the finitely many test derivatives by the $H_0^d$ norm. The three modes on either end have linear norm bounds. Indeed if $N_a=\|L_1 P_a\|$, then
\[
N_a^2\le N_{a-1}^2+2(a-1)\quad(a\ge1),\qquad
N_a=0\quad(a<1),\qquad
\|L_{-1}P_a\|^2\le N_a^2+2a .
\]
Here $P_a$ denotes the full conformal energy block of the end in question. Use adjoints from $a$ to $a-1$ and $0\le L_0^\tau\le A$ on that end. Thus each real derivative in \eqref{e:parabolic} acts on the two vectors by a fixed number of terms of norm at most $C(1+a+b)$, shifting the sum of energies by at most one. For $m=|\nu|,\ E=a+b,\ t=\max(t_l,t_s)$, iteration gives
\begin{equation}\label{e:throughest}
\|\partial^\nu Z_{uv}\|_{H^{-d}(K)}
\le C^{m+1}(1+E+m)^m\ee^{t_l a+t_s b+tm}.
\end{equation}

For $K'\Subset K$ choose a smooth cutoff $\chi=1$ on $K'$. Since $H^2(\R^2)\subset C^0$ and $\langle\xi\rangle^{2d+4}\le C_d\sum_{|\eta|\le d+2}|\xi^\eta|^2$, for every $\epsilon>0$
\[
\begin{aligned}
\sup_{K'}|\partial^\nu Z_{uv}|
&\le C\|\chi\partial^\nu Z_{uv}\|_{H^2}
\le C'\sum_{|\eta|\le d+2}
\|\partial^{\nu+\eta}Z_{uv}\|_{H^{-d}(K)}\\
&\le C_\epsilon^{m+1}m!\,\ee^{t_l a+t_s b+\epsilon E}.
\end{aligned}
\]
In the last step use $x^k\le k!\epsilon^{-k}\ee^{\epsilon x}$ up to $k=m+d+2$. Choose $\epsilon$ smaller than both reserves. Restoring the heat and summing squared entries costs at most the product of the two positive-time traces. Thus $Z$, and hence $X$, has one real analytic representative with values in the Hilbert--Schmidt class after heating. In particular the distribution has no additional part supported at time zero.

\subsection{Propagation of a zero column in a finite window}
Write $E_i(v)=\exp(-\ell v H_i)$, $i=s,l$. With positive outer lengths $v_l,v_s$, the two restrictions of the preceding function are
\begin{equation}\label{e:through}
\begin{cases}
E_l(v_l-y)B_l(x)E_l(y)D E_s(v_s),&0<y<v_l,\\
E_l(v_l)D E_s(-y)B_s(x)E_s(v_s+y),&-v_s<y<0.
\end{cases}
\end{equation}
Use the same sheet and spin lift, including the conversion from long to short units in $B_l$. These identities first hold after testing by subdivision. To evaluate an ordinary insertion, project to joint energy and spin eigenvectors of energies $a,b$. By \eqref{e:moder}, \eqref{e:scalarmode} and \eqref{e:spaceall} its dependence on $y,x$ is an exponential whose exponents are bounded by $C(1+a+b)$. On a ball of radius $\delta/(1+a+b)$ the exponential divided by its central value differs from one by at most $\ee^{2C\delta}-1<1/2$. Test with a smooth probability there. Its derivatives of order at most $k$ cost $C_\delta(1+a+b)^{k+2}$, absorbed by shortening the positive heat margins. This proves the pointwise identities and permits integration against the original sampling measures.

Let $z_0$ be a homogeneous short input of fixed energy with $Dz_0=0$. The upper line in \eqref{e:through} kills $z_0$, hence so does the lower line. For any fixed finite output vector $v$, write $P_\mu=\id_{\{\mu\}}(A_s)$. On removing the external factors and the common shift of $H_s$, we obtain
\begin{equation}\label{e:zerolap}
\sum_\mu \ee^{-s\mu}\ip{v}{D P_\mu B_s(x)z_0}=0,
\qquad s=-\ell y>0 .
\end{equation}
Initially $s$ lies in an interval. For $\Re s\ge\epsilon>0$ the sum of absolute values is bounded by
\[
\left(\sum_\mu\ee^{-\epsilon\mu}\|P_\mu D^*v\|^2\right)^{1/2}
\left(\sum_\mu\ee^{-\epsilon\mu}\|P_\mu B_s(x)z_0\|^2\right)^{1/2}
<\infty .
\]
Here $P_\mu D^*v$ is the adjoint of a finite block applied to $v$. Use \eqref{e:Dmatrix} and the ordinary point estimate. Continue to the right half-plane, multiply by $\ee^{s\mu_0}$ at the least exponent, and let real $s\to\infty$. Absolute convergence at $s=1$ gives the limit. Subtract and repeat. The spectrum has only finitely many exponents below each bound, so
\begin{equation}\label{e:zerocol}
Dz_0=0\quad\Longrightarrow\quad D P_\mu B_s(x)z_0=0
\quad\text{for every }\mu.
\end{equation}
This holds on either active leg. The finite-block exponentials give every angle, every time smearing and the reversed adjoint insertions. In particular the kernel propagates through projected modes of a supercurrent and their adjoints.

The odd descendant in \eqref{e:gen} needs no additional continuation. For $A_s z_0=\nu z_0$, \eqref{e:Zline} uses precisely
\[
\begin{aligned}
D P_\mu[\mathsf X,Y_f]z_0
&= D P_\mu\mathsf X P_{\mu-1/2}Y_f z_0
-D P_\mu Y_f P_{\nu+1/2}\mathsf X z_0=0 .
\end{aligned}
\]
Apply \eqref{e:zerocol} twice in each term, taking a missing block to be zero. For the adjoint the signs of the shifts are reversed and the order is reversed. The intermediate energy need not lie in the generation window. Multiplication by the smooth factor in \eqref{e:Zline} and sampling as in \eqref{e:MZ} preserve zero. For $M_\tau$ use its supercurrent combination directly. The parity sign from placing an odd insertion on the second leg is fixed on a homogeneous first leg.

Fix the second leg at the vacuum. Starting with $Do=0$, apply Proposition~\ref{p:gen} in order of increasing energy on the first leg. Next hold each resulting homogeneous basis vector fixed and apply the same induction on the second leg. With spectator energy $b$, the projection $P_{a+b}$ acts as the energy-$a$ projection on the active leg. By \eqref{e:central} the physical relative energy is $\ell a$. The window $B\ge\ell(n+1)$ therefore gives
\begin{equation}\label{e:zerowindow}
Do=0\quad\Longrightarrow\quad
D\,\id_{[0,n+1]}(A_s)=0 .
\end{equation}

\subsection{Reading the same two tips in the other direction}
Set $T_j=L^j,\ \beta_j=T_j^{-1},\ q=(L-1)/(2L)$. On a rectangle of width one and height $\beta_j$ put the two tips at $(0,0),(\beta_j r,\beta_j q)$, with $0<r<1/4$. The arc follows the indicated lift. The two readings of the reflected diagram give
\begin{equation}\label{e:vacrot}
\begin{aligned}
Z_j(r)
&=\Tr_s \ee^{-\ell\beta_j(1-q)H_s}D(\beta_jr)^*
\ee^{-\ell\beta_j qH_l}D\\
&=|\alpha|^{-2j}\Tr_s \ee^{-\ell T_jH_s}M(r),\\
M(r)&=\ee^{\ell r H_s}D(-q)^*\ee^{-\ell rH_l}D .
\end{aligned}
\end{equation}
For the equality take admissible $r$ and rotate the uncut grid by $(x',y')=(-y,x)/\beta_j$. The second tip now has coordinates $(-q,r)$. A shift to $1-q$ would insert the factor in \eqref{e:tipshift}. The two ordinary cycles are both antiperiodic. Proposition~\ref{p:tiprad} gives the trivial rotation character at each tip. The number of nominal cells has not changed, while the width $PL^\nu$ becomes $PL^{\nu-j}$. Thus the quotient of the multipliers in \eqref{e:branchnorm} after the seams are removed is
\[
\frac{\ee^{-f_u V_\nu}|\alpha|^{-2\nu}}
{\ee^{-f_u V_\nu}|\alpha|^{-2(\nu-j)}}=|\alpha|^{-2j}.
\]
Both closed graphs converge along the full sequence by \eqref{e:branchremove}. At fixed positive $r$, \eqref{e:Dmatrix} and \eqref{e:tipshift} give continuity of the traces by splitting the heat intervals. This yields \eqref{e:vacrot} for real $r$ in the indicated range. The positive exponential in $M$ acts only on the finite left block before taking the trace.

We need an estimate uniform down to $r=0$ in the second reading. Write $R=\ee^{\ell rH_s}D(-q)^*\ee^{-\ell rH_l}$, $w_\tau=\ell(r+\ii\tau q)$, and put
\[
\begin{aligned}
\delta_m^{\leftarrow,\tau}R&=L_m^{s,\tau}R-RL_m^{l,\tau},&
\delta_m^{s,\tau}M&=[L_m^{s,\tau},M].
\end{aligned}
\]
Take the adjoint of \eqref{e:tipmode} at $-m$. This changes both the direction and the sign of the commutator. Conjugating the result by the two translations multiplies the $m$-action by $\ee^{mw_\tau}$, since $[A,L_m^\tau]=-mL_m^\tau$ and $[J,L_m^\tau]=\tau m L_m^\tau$. Hence
\[
\begin{aligned}
\delta_m^{\leftarrow,\tau}R
&=\ee^{mw_\tau}(\delta_0^{\leftarrow,\tau}R
+m\bar h_\tau R),\\
(\delta_1^{s,\tau}-\delta_0^{s,\tau})M
&=(\ee^{w_\tau}-1)(\delta_0^{\leftarrow,\tau}R)D
+(h_\tau+\ee^{w_\tau}\bar h_\tau)M .
\end{aligned}
\]
The middle modes cancel by multiplication across a positive interval, where a linear energy factor is absorbed by half the heat. Since the two shifts in \eqref{e:AsAl} coincide, $R'=\ell\sum_\tau\delta_0^{\leftarrow,\tau}R$. We obtain
\begin{equation}\label{e:vacode}
M'(r)=\ell\sum_{\tau=\pm}
\frac{(\delta_1^{s,\tau}-\delta_0^{s,\tau})M
-(h_\tau+\ee^{w_\tau}\bar h_\tau)M}{\ee^{w_\tau}-1}.
\end{equation}

The squared denominator is $(\ee^{\ell r}-1)^2+4\ee^{\ell r}\sin^2(\pi q)\ge4\sin^2(\pi q)>0$. Write $m_{ab}=\|P_a M P_b\|$, with absent blocks zero. The linear three-mode bound used in \eqref{e:throughest} yields
\[
\|P_a M' P_b\|\le C(1+a+b)
\max_{(a',b')\in\{(a,b),(a+1,b),(a,b-1)\}} m_{a'b'} .
\]
Take $d_0>\ell/4+1$ and $0<r_0<1/4$ so that $x=C\ee^{d_0}r_0<1/2$. For real $N\ge1$ put $M_N(r)=\max_{1+a+b\le N}m_{ab}(r)$. On $0<r\le v\le r_0$, splitting the middle interval in two and using \eqref{e:Dmatrix} with outer exponent $1/2$ gives
\[
m_{ab}(v)\le C_r\ee^{\ell r_0 a+(a+b)/2},\qquad
M_N(r)\le C_{r_0}\ee^{d_0N}+CN\int_r^{r_0} M_{N+1}(v)\,\dd v .
\]
At the \(i\)-th iteration the ordered simplex contributes at most \(r_0^i/i!\). With \((N)_i=N(N+1)\cdots(N+i-1)\), \((N)_0=1\), this yields
\[
\ee^{-d_0 N}M_N(r)
\le C_{r_0}\sum_{i<k}\frac{(N)_i}{i!}x^i
+ C_r\frac{(N)_k}{k!}x^k
\xrightarrow[k\to\infty]{} C_{r_0}(1-x)^{-N}.
\]
Only the vanishing remainder uses $C_r$. Take $N=1+a+b$ to obtain
\begin{equation}\label{e:vacuniform}
m_{ab}(r)\le C_{r_0}\ee^{(d_0+1)(1+a+b)},\qquad 0<r\le r_0 .
\end{equation}

\begin{proposition}\label{p:vacdetect}
The map $F\mapsto W_F$ on $V_\lambda$ is injective.
\end{proposition}
\begin{proof}
For the nonzero common eigenvector chosen after \eqref{e:Wker}, \eqref{e:zerowindow} removes all diagonal blocks with $a\le n+1$. Fix a real threshold $T_{\rm cut}>2(d_0+1)/\ell$ independent of $j,r$.
For $T_j>T_{\rm cut}$, \eqref{e:vacuniform} gives
\[
\begin{aligned}
|Z_j(r)|&\le C|\alpha|^{-2j}\!
\sum_{a>n+1}(\rk P_a)\ee^{-\ell T_j(a-n/2)+2(d_0+1)a}\\
&\le C'|\alpha|^{-2j}
\ee^{-\ell(T_j-T_{\rm cut})(n/2+1)}
\Tr_s\ee^{-(\ell T_{\rm cut}-2d_0-2)A_s}
\longrightarrow0 .
\end{aligned}
\]
This holds uniformly for $0<r\le r_0$ because $T_j=L^j$. For each fixed $j$ take $r\downarrow0$ in the first line of \eqref{e:vacrot} only. By Corollary~\ref{c:tipinject} choose a nonzero entry $D_{vu}$ at fixed absolute energies $H_s u=x_u u,\ H_l v=y_v v$. The positive square gives
\[
Z_j(0)\ \ge\ \ee^{-\ell\beta_j((1-q)x_u+q y_v)}|D_{vu}|^2
\longrightarrow |D_{vu}|^2>0 .
\]
This contradicts the uniform upper bound.
\end{proof}

\section{The initial energy on the long circle}\label{s:initial}
We first read the weights from \eqref{e:Wker}. On the product of the energy spaces set
\begin{equation}\label{e:jW}
R_-=\sum_\tau L_{-1}^{l,\tau}=\tfrac12(L'_{-2}+\bar L'_{-2}),
\qquad \mathcal JF=\ee^{-R_-}W_F .
\end{equation}
Each factor of $R_-$ raises $A_l$ by one. Hence on each output both exponentials are finite sums and inverse to one another. From $[L_0^{l,\tau},R_-]=L_{-1}^{l,\tau}$, $[R_-,L_{-1}^{l,\tau}]=0$,
\[
\mathcal J\mathsf H_\tau F
=\ee^{-R_-}(L_0^{l,\tau}-L_{-1}^{l,\tau})W_F
=L_0^{l,\tau}\mathcal JF .
\]
By Proposition~\ref{p:vacdetect}, finitely many joint projections already separate the finite-dimensional space $\mathcal J V_\lambda$. Indeed, while their common kernel is nonzero, add a projection reducing its dimension. The projected image is invariant under two commuting Hermitian matrices. Pull their common eigenbasis back to $V_\lambda$. Applying the intertwining equation on every block shows that each basis vector $F$ gives a nonzero finite state $v=\mathcal J F$ with
\begin{equation}\label{e:initenergy}
\begin{aligned}
A'v&=Ev,\qquad L_0^{\prime,\tau}v=h'_\tau v,\qquad W_F=\ee^{R_-}v,\\
h_\tau&=3n/16+h'_\tau/2,\qquad h_++h_-=3n/8+E/2,\qquad E\ge0 .
\end{aligned}
\end{equation}
In particular both weights are real. Project \eqref{e:tipmode} applied to $o$, for $m>0$, to $A_l=h_++h_--m$. Only $L_m^{l,\tau}v$ can contribute, so $L_{2m}^{\prime,\tau}v=0$. Commuting $L_1^{l,\tau}$ to the right gives, with $(b)_j=\prod_{i=0}^{j-1}(b+i)$,
\begin{equation}\label{e:longstring}
\begin{aligned}
L_1^{l,\tau}(L_{-1}^{l,\tau})^jv
&=j(2h_\tau+j-1)(L_{-1}^{l,\tau})^{j-1}v,\\
\|(L_{-1}^{l,+})^i(L_{-1}^{l,-})^jv\|^2
&=i!j!(2h_+)_i(2h_-)_j\|v\|^2 .
\end{aligned}
\end{equation}
The terms for different $(i,j)$ are orthogonal by the joint zero modes.

\subsection{A thermal identity with measured stress insertions}
Use the following two unnormalized traces. In the first place $D_F,D_F^*$ at the two joins of \eqref{e:vacrot} and use the diagonal stress of charge $C=2c$ on either side. In the second use a single ordinary NS circle and any finite list of the measured scalars and their actual reflections, with $C=c$. By $GS=\ell S\Delta$ and \eqref{e:Sgeom}, $\Delta$ is Hermitian in the positive metric $K_S=S^*S$. We may use scalar eigenlabels of real weights $d_i/2,d_i/2$, with multiplicities. In either trace add any fixed finite number of stresses of either chirality. Denote the result by $F(x;\boldsymbol z)$ in this subsection, with
\[
x=\ell\beta,\qquad z_{i,\tau}=\ell(y_i-\ii\tau s_i),
\qquad 0<y_i<\beta,\qquad \tau=\pm .
\]
Use one lift with all positions in $0<y_i<\beta,\ 0<s_i<1$. Leave initial empty intervals for both cuts, on the short side for a pair of joins. This ensures \eqref{e:Jperiod} in both directions, with no contribution from \eqref{e:stripcorrection}. Start in a box with distinct times for each cut. Split every positive interval to retain heat at both ends of each matrix. The remaining heat absorbs complex changes of positions and of $x$ by $|J|\le A$. In detail a change $\delta y,\delta s$ of one position costs at most $\exp(\ell(|\delta y|+|\delta s|)(a+b)+O(1))$ between energies $a,b$. This gives normal convergence and real analyticity of all the traces on a smaller box. Increasing the number of stresses changes the initial separation and constants, but the bulk parameter is fixed by \eqref{e:jointballs}. Each stress is the single homogeneous input of \eqref{e:realstress}.

For the fixed chirality $\tau$, abbreviate $z_i=z_{i,\tau}$, $\partial_i=\partial_{z_{i,\tau}}$. Let $J_\tau$ be the set of stresses of that chirality and $I_\tau$ its union with the nonstress labels. Write $F_\tau(z)$ for the trace with one more stress, $F_{\hat i}$ for deletion of a stress, and $b_\tau$ for the initial constant mode of $F_\tau$. Put $\mathcal E_\tau=\sum_{i\in I_\tau}(h_{i,\tau}+z_i\partial_i)$, with $h_{i,\tau}=2$ on $J_\tau$. At fixed lifted positions,
\begin{equation}\label{e:tempward}
-\partial_xF=\sum_\tau b_\tau,\quad
\int_{\eta_\tau}F_\tau\,\dd z=\eta_\tau b_\tau,\quad
\int_{-x}F_\tau\,\dd z=-x b_\tau+\mathcal E_\tau F .
\end{equation}
Indeed, expand the added stress in $\ee^{-mz}$ in each open time interval. The jump of the $m$-th coefficient across the $i$-th point, from earlier to later, is
\[
J_{i,m}=\ee^{m z_i}
\left((\partial_i+mh_{i,\tau})F+
\id_{\{i\in J_\tau\}}\frac{C m^3}{12}F_{\hat i}\right).
\]
For a join this is \eqref{e:tipmode}, since translating the two ends gives $\partial_i=\delta_0^\tau$, and for its reverse use the adjoint calculation preceding \eqref{e:vacode}. For scalars use \eqref{e:scalarmode}. For a stress, substitution of $L_m-(C/24)\delta_{m0}$ into the Virasoro commutator changes $m^3-m$ to $m^3$. A stress of the opposite chirality contributes zero. Cyclicity relates the last coefficient to the initial one $a_m$ by $\ee^{mx}a_m$, so
\[
a_m=\frac{\sum_i J_{i,m}}{\ee^{mx}-1}\quad(m\ne0),
\qquad \sum_{i\in I_\tau}\partial_i F=0 .
\]
Thus the uniqueness argument after \eqref{e:stresskernel}
gives that formula with $\mathcal B F=b_\tau$ and the present
weights. In its last term replace $k/4$ by $C/12$ and sum over
the stress insertions $i\in J_\tau$. This proves both periods in \eqref{e:tempward} by \eqref{e:Jperiod}. The two constants insert $L_0^++L_0^--C/12$ in the initial gap. This is the time generator in $x$ units by \eqref{e:central} and \eqref{e:AsAl}, proving the derivative identity.

\subsection{From a square to rectangles}
Put $r_\tau=\ii\tau/\beta$, $x'=\ell^2/x$, $z'_{i,\tau}=r_\tau z_{i,\tau}$. A prime denotes the rotated configuration on the same reference width. Here $A=-x,\ C=\eta_\tau$ in \eqref{e:stripcorrection}, so the chosen lifts give $0<y_i'=s_i/\beta<1/\beta$ and $-1<s_i'=-y_i/\beta<0$. Keep these lifts under the coordinate change. Write $a_\tau=|J_\tau|$ and let $\mathcal D$ be the sum of the two weights over the nonstress labels. Define
\begin{equation}\label{e:hatrect}
\Lambda=\beta^{-\mathcal D}\prod_\tau r_\tau^{2a_\tau},
\qquad\widehat F(x;\boldsymbol z)=\Lambda F'(x';\boldsymbol z').
\end{equation}
For the two tips $\mathcal D=2(h_++h_-)$. The rotation at unit aspect ratio fixes each tip by Proposition~\ref{p:tiprad}, irrespective of the unknown conformal spin. For scalars use their actual rotated representatives, including their masks. At $x=\ell$ the rotation of the uncut square gives $F=\widehat F$ throughout each open box by \eqref{e:realstress} and \eqref{e:branchremove}. Each stress contributes $-1$.

As in Lemma~\ref{l:cycle}, suppose the identity holds through order $q$ at $x=\ell$ for all the words. This includes $F_\tau(z)=\Lambda r_\tau^2 F'_\tau(r_\tau z)$ to that order. By meromorphic continuation in $z$ integrate along $-x$, including the moving endpoint. Since $-xr_\tau=\eta_\tau$, \eqref{e:tempward} gives, through order $q$,
\[
-x b_\tau+\mathcal E_\tau F
=\Lambda r_\tau\eta_\tau b'_\tau
=-x\Lambda r_\tau^2 b'_\tau .
\]
Using $x\partial_x z_i'=-z_i'$, $x\partial_x\log\Lambda=-\mathcal D-2\sum_\tau a_\tau$, and $\partial_x x'=r_\tau^2$, we obtain at this same order
\begin{equation}\label{e:Eulerturn}
\begin{aligned}
\partial_x\widehat F
&=-\sum_\tau\left(\Lambda r_\tau^2 b'_\tau+x^{-1}\mathcal E_\tau\widehat F\right)\\
&=-\sum_\tau\left(b_\tau-x^{-1}\mathcal E_\tau F+x^{-1}\mathcal E_\tau F\right)
=\partial_x F .
\end{aligned}
\end{equation}
Position derivatives agree since the induction holds on an open box. This proves order $q+1$, using at most $q+1$ extra stresses at the square. Continue with $s_i,y_i/\beta$ fixed. Both strict orderings persist, so real analyticity gives $F=\widehat F$ throughout.

Use $\beta=1/L$ with the two tips of \eqref{e:vacrot}. For some $r>0$ close to zero the first trace is nonzero by continuity and the positive square at zero. Denoting the rotated trace by $Y(r)$ gives
\[
0\ne Z_1(r)=|\alpha|^{-2}Y(r)
=L^{2(h_++h_-)}Y(r).
\]
Consequently by \eqref{e:initenergy}, \eqref{e:tipomega} and \eqref{e:tiprad},
\begin{equation}\label{e:smallE}
\begin{aligned}
0\le E&=-2\log_L|\alpha|-3n/4\\
&=-\frac{2}{\log L}
\left(\log|\omega_u|+\tfrac{3n}8\log L+
\tfrac1{2j}\log|\mu|\right)=o(1).
\end{aligned}
\end{equation}
Here $j$ in $\mu=\lambda^{2j}$ is the power in Proposition~\ref{p:tiprad}. Uniformly for the basis, $E<1/4$ when $u$ is sufficiently small. On an ordinary NS circle every energy $a\le E$ then has spin zero and even parity since $|J|\le a$, $\ee^{-\ii\ell J}=\Pi$. The long circle here is NS in its own units, as a double traversal of the short lift contributes $U(k)^2=\Pi$.

\subsection{A strictly decreasing matrix element at twice the width}
We explain why the generation estimate need only be made at the reference width. For $R=P,2P$, normalize the scalar eigenlabel $i$ on its own circle by
\[
\Phi_i^{[R]}(z)=(R/\ell)^{d_i}B_i(Rz/\ell),
\]
with the corresponding normalization for the reflected label. Here $B_i$ is expressed in grid length units, before the change of circumference. Use a physical rectangle of width $P$ and height $2P$. For a word $F_R$ in the normalized labels, with any additional stresses, let $G_P$ use the inverse rotated representatives on that rectangle. Reading the same rectangle in both directions, then applying \eqref{e:hatrect} at the reference width with $\beta=2$, gives
\begin{equation}\label{e:twowidth}
G_P(2\ell;\boldsymbol z)
=\Lambda F_{2P}(\ell/2;\boldsymbol z')
=\Lambda F_P(\ell/2;\boldsymbol z').
\end{equation}
Each scalar contributes $2^{-d_i}$ and each stress $-1/4$ to both factors, since the whole sampling measure is rotated with the label. Cancel $\Lambda\ne0$ and use position analyticity on each strict time ordering. These identities for all additional stresses give all $x$-derivatives by \eqref{e:tempward} at $x=\ell/2$. As above, continuation with fixed time fractions gives
\[
F_P(x;\boldsymbol z)=F_{2P}(x;\boldsymbol z)
\qquad (x>0).
\]
The empty words give the same energies and multiplicities, also a consequence of \eqref{e:transfertime}. Thus both vacua are simple. Their characters are trivial. Indeed, for $R=P,2P$, rotating the ordinary time insertion $U(g)$ to a spatial twist gives, for $x=\ell m$, $m$ a positive integer,
\[
\Tr_{\NS,R} U(g)\ee^{-x A_R}
=\ee^{-nx/4}\Tr_{g,-}\ee^{-(\ell^2/x)(A_g-n/4)}\ge0 .
\]
Let $m\to\infty$. The limit is a nonnegative number of modulus one.

Suppose $0<E<1/4$. Put $P_b^{[R]}=\id_{\{b\}}(A_R)$ and use an eigenbasis of the full finite scalar space of Section~\ref{s:window}. On finite blocks define
\begin{equation}\label{e:downQ}
T_{R,i,b}=P_b^{[R]}\Phi_i^{[R]}(0)P_E^{[R]},\qquad
Q_R=\sum_{i,\ b<E}T_{R,i,b}^* T_{R,i,b}.
\end{equation}
If $Q_P v=0$ on the $E$-block for a unit $v$, then $T_{P,i,b}v=0$ for every label $i$ and every $b<E$. All these blocks have spin zero. Time smearing multiplies each entry by an integral of $\ee^{\ell y(b-E)}$, and the angular average leaves it unchanged. Reversing the finite change of labels gives \eqref{e:miss} with $e=\ell E<\pi/2$. Lemma~\ref{l:windowloc} would give $e\ge\pi-u^{2-2\delta}>\pi/2$. Thus $Q_P>0$.

Let \(d_E\) be the common multiplicity. For \(1\le k\le d_E\), each summand of \(\Tr Q_R^k\) is the coefficient at \((E,b_1,\ldots,E,b_k)\), up to a cyclic shift, of a trace of \(2k\) fields and their adjoints with \(2k\) independent positive heat lengths. Indeed, after removing the common vacuum shifts, write
\[
\begin{aligned}
&\Tr\prod_{j=1}^{2k}\left(\ee^{-t_j A_R}B_j\right)\\
&\hspace{8mm}=\sum_{a_1,\ldots,a_{2k}}\ee^{-\sum_j t_ja_j}
\Tr\!\left(P_{a_1}^{[R]}B_1P_{a_2}^{[R]}B_2
\cdots P_{a_{2k}}^{[R]} B_{2k}P_{a_1}^{[R]}\right) .
\end{aligned}
\]
Here the $B_j$ alternate between the indicated adjoints and fields. Split each heat interval into thirds. Two thirds put the incident matrices in the Hilbert--Schmidt class, and summing the last thirds costs at most $\prod_j\Tr\ee^{-t_j A_R/3}<\infty$. Taking one exponential coefficient at a time as in \eqref{e:zerolap} is therefore justified. With $c_0^{[R]}=1$, Newton's identities give
\[
\begin{aligned}
\Tr Q_P^k&=\Tr Q_{2P}^k,\qquad
j c_j^{[R]}=-\sum_{k=1}^j c_{j-k}^{[R]}\Tr Q_R^k,\\
\det Q_{2P}&=(-1)^{d_E}c_{d_E}^{[2P]}
=(-1)^{d_E}c_{d_E}^{[P]}=\det Q_P>0 .
\end{aligned}
\]
Thus the nonzero $v$ in \eqref{e:initenergy} has a strictly lower matrix element on the long circle,
\begin{equation}\label{e:downv}
A'w=E'w,\qquad 0\le E'<E,\qquad
c_1=\ip{w}{\Phi(0)v}\ne0,\qquad (p_+,p_-)=(d/2,d/2) .
\end{equation}
We used $Q_{2P}\ge0$ from its definition, and no uniform bound on $d_E$ as $u$ varies.

\subsection{The first state is the vacuum}
Assume \eqref{e:downv} and put $\eta=(E-E')/2>0,\ H=(d+\eta)/2$. Use the short coordinate $z$, so the long-circle position is $z/2$. Since both states have spin zero,
\[
F_{kj}(z)=\ip{w}{\Phi(z/2)(L_{-1}^{l,+})^k(L_{-1}^{l,-})^j v},
\qquad F_{00}(z)=c_1\ee^{-\eta\Re z}.
\]
As $E'<1/4$, both $L_1^{l,\tau}$ kill $w$. Commuting $L_{-1}^{l,\tau}$ to the left by \eqref{e:scalarmode} gives
\begin{equation}\label{e:firstflow}
\begin{aligned}
F_{k+1,j}&=\ee^{-z}(d/2-\partial_z)F_{kj},&
F_{k,j+1}&=\ee^{-\bar z}(d/2-\partial_{\bar z})F_{kj},\\
F_{kj}&=(H)_k(H)_j\ee^{-k z-j\bar z}F_{00}.
\end{aligned}
\end{equation}
Indeed the first derivative multiplies the expression in the last line by $-k-\eta/2$, the second by $-j-\eta/2$. For $0<r<\Re z$, orthogonality and \eqref{e:longstring} give
\[
\|\ee^{-rA_l}W_F\|^2
=\ee^{-2r(h_++h_-)}\|v\|^2
\prod_{\tau=\pm}\sum_{k\ge0}\frac{(2h_\tau)_k}{k!}\ee^{-2rk}
=\frac{\ee^{-2r(h_++h_-)}\|v\|^2}{(1-\ee^{-2r})^{2(h_++h_-)}} .
\]
The remaining length $\Re z-r>0$ makes the row of $\Phi$ continuous on this heated input by the estimate after \eqref{e:through}. Summing $F_{kj}/(k!j!)$ by the binomial formula yields
\begin{equation}\label{e:firstsing}
\ip{w}{\Phi(z/2)D_Fo}
=c_1\ee^{-\eta\Re z}|1-\ee^{-z}|^{-d-\eta}
=c_1\ee^{d\Re z}|\,\ee^z-1\,|^{-d-\eta}.
\end{equation}

Take a nonnegative vertex spline $\chi$ of integral one, translated so its compact support lies far inside $\Re y>0$. With $s_m=(\ell/P)L^{-m}$, the convergence $s_m^{-1}(\ee^{s_m y}-1)\to y$ is uniform there and bounded away from zero for large $m$. Therefore
\begin{equation}\label{e:firstlower}
\begin{aligned}
I_m&=s_m^d\int\chi(y)\ip{w}{\Phi(s_m y/2)D_Fo}\,\dd^2y,\\
s_m^\eta I_m&\longrightarrow
c_1\int\chi(y)|y|^{-d-\eta}\,\dd^2y\ne0 .
\end{aligned}
\end{equation}

Use exactly this spline on the reflected diagram. Take $\|w\|=\|o\|=1$ and external lengths $a=b=\ell$ in the $z$-coordinate. For $m$ large, $0<s_m\Re y<a/2$ on the support. By \eqref{e:AsAl},
\[
\begin{aligned}
Y_m&=s_m^d\int \chi(y)\ee^{-aH_l}\Phi(s_m y/2)D_F\ee^{-bH_s}\,\dd^2y ,\\
|I_m|^2&=\ee^{2a(E'/2-n/8)-bn}|\ip{w}{Y_m o}|^2
\le\ee^{2a(E'/2-n/8)-bn}\|Y_m\|_2^2 .
\end{aligned}
\]
For each $m$ the last square is the actual closed reading by \eqref{e:branchremove}. In its long coordinate the mesh position is $(2P/\ell)s_m y/2=L^{-m}y$. At level $m+i$ the multiplier from the chosen eigencolumn of the scalar refinement matrix is
\[
s_m^d(2P/\ell)^dL^{(m+i)d}=2^d L^{id}.
\]
Fix $u>0$, the reflected geometry, the spline and the exterior heat lengths. By
\eqref{e:branchremove} we can work on the uncut graph for each fixed $m$. No rate for
removal of the cuts uniform in $m$ is used. Stop first at finite relative depth $N$. At
absolute level $m+i$ the distance from a tip to the spline on its side is of order
$L^i$, whereas the two groups are separated by at least $cL^{m+i}$. For all large $m$
the two groups thus fit in disjoint tip charts of radii comparable to $L^{m+i}$. Choose
the net in the proof of \eqref{e:jointballs} at this latter scale, keeping both anchors
within each group as counting points. The net size and the cost per joint step are
bounded independently of $m,i,N$. In particular, for the unanchored background error a
net of sufficiently small fixed relative mesh absorbs the cost of attachment as before
\eqref{e:jointballs}.

On one cone let $H_i^{[N]}$ be the joint input pushed back from relative level $N$ to
$i$, with the two counting points retained as in \eqref{e:anncost}. First subtract the
separate terms on this side, with $p$ equal to the scalar weight $d$ and with the
single spline starting at relative level zero. By the cancellation of the scale factors
above the separate term at $i$ costs at most $C^{i+1}$. An internal difference at $l\ge
i$ costs at most $C^{l+1}\ee^{-cL^l}$ by \eqref{e:anncost}, followed by at most
$C^{l-i}$ for the joint steps down to $i$. With the sums over paths included, this
gives
\[
 \|H_i^{[N]}\|
 \le C^{i+1}+\sum_{l=i}^{N-1} C^{2l-i+1}\ee^{-cL^l}
 \le C_0^{i+1},
\]
by putting $l=i+t$ and summing $\sum_{t\ge0} C^{2t}\ee^{-cL^t}$. Joining the counting
points at zero costs a fixed factor. As in \eqref{e:Kcone}, the merged input
$H_0^{[N]}$ converges to a root $K$ independent of $m$.

Let $Z_i$ be the short lift to the closed graph of the product of $H_i^{[N]}$ and its
reflection, cutting at a small fixed fraction of the intergroup distance. Write
$\mathcal T_{m+i}$ for the joint step down to level $m+i$, normalized using
\eqref{e:zetatip}. For $0\le i<N$,
\[
 \|\mathcal T_{m+i}Z_{i+1}-Z_i\|
 \le C C_0^{2i+4}\ee^{-c'L^{m+i}} .
\]
Short terms within the two charts factor and cancel as after \eqref{e:tipjoint}, since
the conditional covariance has finite range and the enlarged supports include the
buffers. A long input uses the spare half of the covering exponent in
\eqref{e:jointballs} on its own side, before adding the net. A crossing tree, an
incompatible lift or a long output uses the spare length weight of
Section~\ref{s:commoninterval}. The global background error obeys the estimate of
\eqref{e:tipresidue} with the net just chosen. At relative level zero attach the spline
anchors to the tips at bounded cost. The remaining propagation from a difference at
$m+i$ through the initial integral thus costs at most $C_2^{m+i+1}$. The finest short
lifts can be used at the start, since a change of their outer cutoff costs
$O(C_2^{m+N+1}\ee^{-c'L^{m+N}})$ after propagation, enlarging $C_2$ if necessary. Use
the same short lift at relative level zero for the closed functional below. Telescope
at fixed $m$ and let $N\to\infty$ first. In an expansion tracking the two internal
lengths and the crossing length $t_0,t_1,t_2$ together, a missing length is set to zero
and a shared tree pays for a third of each length. Thus, increasing $C$ and decreasing
$c'$ if necessary, and using $2L^{m+i}\ge L^m+L^i$, we obtain
\[
\begin{aligned}
\ee^{-c\max_j t_j}&\le\prod_{j=0}^2\ee^{-c t_j/3},\\
|e_m|&\le\sum_{i\ge0} C^{m+i+1}\ee^{-c' L^{m+i}}
\left(1+\sum_{l\ge i}C^{l+1}\ee^{-c' L^l}\right)^2
\le C_1^{m+1}\ee^{-c_1' L^m}.
\end{aligned}
\]
Here $e_m$ denotes this part of the error. At the coarser levels let $p_r$ be the closed functional at level $r$ for two merged roots with their respective normalizations. Put $U=T_*/\lambda$, $d_r=p_r-p_{r-1}(U\,\cdot,\bar U\,\cdot)$. For arbitrary unit merged inputs the same one-step comparison
requires only the two tip anchors, separated by at least $cL^{r-1}$
at the output. The subsequent joint steps through the initial
integral cost at most $C^{r+1}$. Thus
\[
\begin{aligned}
\|d_r\|&\le C^{r+1}\ee^{-cL^{r-1}},\\
\|Y_m\|_2^2-e_m
&=p_m(K,\bar K)=p_0(U^mK,\bar U^m\bar K)\\
&\qquad+\sum_{r=1}^m d_r(U^{m-r}K,\bar U^{m-r}\bar K).
\end{aligned}
\]
Neither merged root has been averaged over the target group. Applying the power bound of Proposition~\ref{p:tiprad} on the full space gives
\begin{equation}\label{e:firstupper}
\begin{aligned}
|I_m|^2
&\le C(1+m)^{2b_u}+C^{m+1}\ee^{-cL^m}
+\sum_{r=1}^m C^{r+1}\ee^{-cL^{r-1}}(1+m-r)^{2b_u}\\
&\le C'(1+m)^{2b_u}.
\end{aligned}
\end{equation}
At this fixed positive $u$, $s_m^\eta(1+m)^{b_u}\to0$, contradicting \eqref{e:firstlower}. No gap uniform in $u$ is required. Hence $E=0$.

\begin{corollary}\label{c:firstvac}
For every maximal-modulus eigenvalue, $\dim V_\lambda=1$, and on its nonzero vectors
\begin{equation}\label{e:tipvac}
D_F o=\gamma_F\ee^{R_-}\Omega',\qquad
\gamma_F\ne0,\qquad h_+=h_-=3n/16,\qquad
|\omega_u\lambda|=L^{-3n/8}.
\end{equation}
This line is fixed pointwise by the target group $\Gamma$.
\end{corollary}
\begin{proof}
By \eqref{e:initenergy} the injective $\mathcal J$ takes the entire space into the simple vacuum line. This gives the first three assertions, and \eqref{e:smallE} gives the modulus. In the common realization, a change of target frame gives
\[
D_{gF}=U_{2P}(g)D_F(U_P(g)\otimes U_P(g))^{-1}.
\]
Both vacua are fixed and $R_-$ commutes with $U_{2P}(g)$. Thus $W_{gF}=W_F$ and Proposition~\ref{p:vacdetect} gives $gF=F$.
\end{proof}

\subsection{The reflected joining root}\label{s:whichroot}
When the direction of a cut changes, a reflected tip can become a join. We identify its root before comparing any four-tip diagrams. Identify the reflected cone with the original one. For the odd lift reverse the sign on the second sheet if necessary. In the convention $k(u,v)=(v,-u)$, the diagonal matrix $J_2=\operatorname{diag}(1,-1)$ satisfies $J_2 k J_2=k^{-1}$. The alternative identifications differ by the tip stabilizer of Proposition~\ref{p:tiprad}. The cells, rim and protections are transported with the cone. Tie assignments to a reading site are transported with that site. The even top coefficient is conjugated by reflection, with the odd order reversed. Thus on even inputs, the single marked step and the collection of the unmarked excess in \eqref{e:tipT} give
\[
\Theta r=r,\qquad \Theta(P_\circ F)=P_\circ\Theta F,\qquad
T_*\Theta F=\Theta T_*F .
\]
Here the first equality uses reflection of the lifted background and its plane subtraction with the same cutoff. In the last equality each factor of $\exp_\star r$ is even, and the same disjointness test is applied to the reflected supports. Thus $G=\Theta F$ has eigenvalue $\bar\lambda$, and $\alpha_G=\overline{\alpha_F}$ since $\omega_u>0$.

Keep the unnormalized matrices for $F,G$ in the common realization of Section~\ref{s:openbranch}. Corollary~\ref{c:firstvac} holds separately for each. Replace the second matrix in the first line of \eqref{e:vacrot}, namely the reflected one, by $D_G(\beta_j r)^*$ and retain $D_F$ at zero. Write $\Delta_*=3n/8$ and
\[
Y_j(r)=\Tr_s\ee^{-\ell(T_j-r)H_s}D_G(-q)^*
\ee^{-\ell rH_l}D_F .
\]
Reading the same grid in the other direction and, independently, applying \eqref{e:hatrect} give
\begin{equation}\label{e:mixturn}
(\alpha_F\overline{\alpha_G})^{-j}Y_j(r)
=L^{2j\Delta_*}Y_j(r).
\end{equation}
Indeed the two level factors in \eqref{e:branchnorm} belong to their respective inputs. The square comparison with any finite number of stresses applies to this mixed trace because both tips are fixed by rotation, and their Ward equations have the same real weights. The equality first holds for $0<r<1/4$. Both sides are real analytic on $0<r<T_j$ by the positive heat margins, so it holds on that interval without changing the lift.

Take $r=\rho T_j,\ \rho=L^{-1}$, so both intervals tend to infinity. The shifts in $H_s,H_l$ are $-n/2,-n/8$ relative to $A_s,A'/2$. It follows that
\begin{equation}\label{e:mixlimit}
\lim_{j\to\infty}
\ee^{-\ell T_j((1-\rho)n/2+\rho n/8)}Y_j(\rho T_j)
=\overline{\gamma_G}\gamma_F\ne0 .
\end{equation}
Indeed, put $s=\ell(1-\rho)T_j,\ t=\ell\rho T_j$. For $H=F,G$ write
\[
\begin{aligned}
B_{H,j}(x)&=\ee^{-tA'/4}D_H(x)\ee^{-sA_s/2}
\xrightarrow[\mathfrak S_2]{}\gamma_H|\Omega'\rangle\langle o|,\\
\ee^{-sn/2-tn/8}Y_j(\rho T_j)&=\ip{B_{G,j}(-q)}{B_{F,j}(0)}_2 .
\end{aligned}
\]
Keep a fixed positive length on both sides of each matrix. The remaining contractions converge strongly to their vacuum projections. On a fixed Hilbert--Schmidt matrix strong convergence on both sides gives norm convergence by finite-rank approximation. The two vacua have spin zero, and projection in \eqref{e:tipvac} removes every raised term. Thus the traces in \eqref{e:mixturn} may be cancelled for all large consecutive $j$. Dividing two consecutive identities,
\[
\alpha_F^2=\alpha_F\overline{\alpha_G}=L^{-2\Delta_*},
\qquad \alpha_F=\alpha_G\in\R .
\]

For completeness we determine the sign at a constant coarse field. Normalize $\|F\|_*=1$ and let $f=\mathcal A F$ as in \eqref{e:tipAE}. From \eqref{e:twotip} and \eqref{e:tiprad},
\[
\|\mu F-Jf\|_*+\|\mu f-M_s f\|_\infty\le C u^\epsilon,
\qquad c_0\le\|f\|_\infty\le C .
\]
The lower bound follows from $\|J\|\le C$ and $|\mu|\to1$. Integrating the first derivative of the heat kernel gives $\|\nabla M_s f\|_\infty\le Cs^{-1/2}\|f\|_\infty$, hence
\[
|f(x')-f(x)|\le C\left(u^\epsilon+
\dist(x,x')/\sqrt s\right).
\]
Choose $x$ with $|f(x)|\ge\|f\|_\infty/2$. Evaluate the central component at the constant field $x$ and zero odd variables. In one frozen step the expected displacement of $\pi(x+u p_Q Z)$ is bounded by $Cu$, since $\|p_Q\|_1\le C$ and the variances in one step are bounded. Outside the tube or the protection the error is bounded by $C Q^2\ee^{-cR^2}$. The one-step density comparison in Lemma~\ref{l:tipheatcomp} with the constant exterior costs $O_*(u^\delta)$. Thus by \eqref{e:tipT},
\[
\begin{aligned}
|\lambda-1|\, |f(x)|
&\le C u^\epsilon+\big|[(T_*Jf-Jf)_c](x,0)\big|\\
&\le C'\big(u^\epsilon+u/\sqrt s+Q^2\ee^{-cR^2}\big)+O_*(u^\delta)
=o(1)
\end{aligned}
\]
since $s=jv_Lu^2$, $j\to\infty$. This fixes the positive sign. Now $\lambda=\bar\lambda$, and $\Theta$ is an antilinear involution on the even line $V_\lambda$. Choose $F_0\ne0$ fixed by $\Theta$. Use the same choice in every frame and put
\begin{equation}\label{e:tipnormfinal}
\omega_u\lambda=L^{-\Delta_*},\qquad
D_{a,b}=D_{F_0;a,b}/\gamma_{F_0},\qquad
D_{1,1}o=\ee^{R_-}\Omega'.
\end{equation}
The reflected denominator is $\bar\gamma_{F_0}$. Even if a transverse cut treats a mirror tip as a join, the two original factors and their two conjugates still multiply to $|\gamma_{F_0}|^{-4}$.

\section{Regularity of the unfolded currents}\label{s:unfold}
Fix one chirality, $B=j,G^\pm,T$, of weight $p=1,3/2,2$, respectively. In this section a product at the join is initially tested away from it. For $w=\xi^2$ write
\begin{equation}\label{e:unfoldcurr}
\begin{aligned}
\{f,z\}&=\frac{f'''(z)}{f'(z)}
-\frac32\left(\frac{f''(z)}{f'(z)}\right)^2,\\
B^\natural(\xi)D
&=(2\xi)^p B(\xi^2)D-\id_{\{B=T\}}\frac{c}{8\xi^2}D .
\end{aligned}
\end{equation}
The stress correction is $c\{\xi^2,\xi\}/12$. The sign of an odd current after two base turns cancels that of $(2\xi)^{3/2}$. Thus the powers of $\xi$ are integral. A term $w^{-q}$ gives pole order $2q-p\le p$ by \eqref{e:tipward}. For $T$, the double coefficient on one sheet is $cD/32$, half that of the sum by \eqref{e:tipvac}, since the difference has no double pole. Therefore $4\xi^2(cD/32)\xi^{-4}$ cancels the correction. In all cases only one possible pole remains, with residue
\begin{equation}\label{e:NB}
N_B=2^p [w^{-q_B}]\big(B(w)D\big),\qquad
q_B=(p+1)/2,\qquad \nu_B=p-q_B=(p-1)/2 .
\end{equation}
By radial testing on a sufficiently small fixed annulus $N_B$ is Hilbert--Schmidt between arbitrary positive heat lengths. Its finite blocks are independent of this choice.

\subsection{The residue on the entire vacuum column}
Use the reference circle with trivial frames. On the long end put $z=\ee^{w/2}$. Write the Laurent fields of the current modes in the long units as $B^{\rm pl}(z)=\sum_r B'_r z^{-r-p}$, with $L'_r$ for the stress modes. By the relation between the cylinder modes and $L'_r$,
\[
B(w)=(z/2)^pB^{\rm pl}(z)-\id_{\{B=T\}}c/96 .
\]
The factor $1/4$ on the stress zero-mode shift is essential. On $\Omega'$ all modes lowering energy vanish. The two anticommutators in \eqref{e:fullN} at $r=\pm1/2$ give $J'_0\Omega'=0$ and $G_{-1/2}^{\prime,\pm}\Omega'=0$, and $\|L'_{-1}\Omega'\|^2=2\ip{\Omega'}{L'_0\Omega'}=0$. Thus each finite output of $B^{\rm pl}(z)\Omega'$ is a polynomial in $z$.

Put $V(z)=-1/(2z)$ and $\psi_a(z)=(z^2-a)^{1/2}$ with $\psi_0(z)=z$. The coefficient of $z^{-r-p}$ in the commutator with $-R_-$ is given by \eqref{e:fullN}. In terms of the series this reads
\[
[-R_-, B^{\rm pl}(z)]
=(V\partial_z+pV')B^{\rm pl}(z)+\id_{\{B=T\}}\tfrac c{12} V''' .
\]
Since $\partial_a\psi_a=V(\psi_a)$ and
$\{g\circ f,z\}=f'^2\{g,f(z)\}+\{f,z\}$ by differentiation, matching the constant term and then successive derivatives in $a$ gives
\begin{equation}\label{e:psiflow}
\begin{aligned}
B^{\rm pl}(z)\ee^{aR_-}\Omega'
=\ee^{aR_-}\big(&\psi_a'(z)^pB^{\rm pl}(\psi_a(z))\Omega'\\
&+\id_{\{B=T\}}\tfrac c{12}\{\psi_a,z\}\Omega'\big).
\end{aligned}
\end{equation}
For $\Re w>0$ the left side on a finite output converges for $|a|<\ee^r$, $0<r<\Re w$, by \eqref{e:longstring} and the positive-length estimate for one current. On the right the outer exponential truncates on every finite output and $|z|^2=\ee^{\Re w}>1$. Hence \eqref{e:psiflow} holds at $a=1$ in a sector. Compose $w=\xi^2,\ z=\ee^{w/2}$ and $\psi_1$. With $\eta(\xi)=\sqrt{\ee^{\xi^2}-1}=\xi+\xi^3/4+O(\xi^5)$ the chain rule gives
\begin{equation}\label{e:unfoldvac}
B^\natural(\xi)Do=\ee^{R_-}\left(
\eta'(\xi)^pB^{\rm pl}(\eta(\xi))\Omega'
+\id_{\{B=T\}}\tfrac c{12}\{\eta,\xi\}\Omega'\right).
\end{equation}
Since $\eta'(0)=1$, the right side is regular at zero on every finite block. Uniqueness in the punctured disc proves $N_B o=0$.

\subsection{Continuation of a residue with a probe}\label{s:ringcross}
We derive the required continuation directly from the stress identity with exterior probes. Write $h_*=c/16$ and fix a current $B$ of chirality $\tau$. On a small box about $z=\ell(y-\ii x)$, $0<x<1$, $y=0$, insert one of the probes $Y$ used in \eqref{e:through}, with its chosen lift. Write $X(z,\bar z)$ for the reading of \eqref{e:NB} with $Y$ present. More explicitly, take $2^p[w_\tau^{-q_B}]$ on an annulus about the join disjoint from the box, with $B(w_\tau)$ on that annulus. Use the original joint distribution even when the time projections overlap. Fix the odd order so that $Y$ stands on the left for $y>0$ above the annulus.

For $f_m(w)=\ee^{mw}-1$ move the stress line of chirality $\sigma$ across the three regions before taking the coefficient. Use a contour about the join strictly inside the annulus. Since $f_m(0)=0$, \eqref{e:tipward} and \eqref{e:tipvac} give $m h_*$ times the joint reading there. The residue at $B$ is zero for $\sigma\ne\tau$. For $\sigma=\tau$ apply \eqref{e:tipordinary}. The central term for $B=T$ is regular in $w$, and
\[
\begin{aligned}
(f_m\partial_w+p f_m')w^{-q}
&=\sum_{k\ge0}\frac{m^{k+1}}{(k+1)!}\big(p(k+1)-q\big)w^{k-q},\\
k\ge1,\quad q=q_B+k &\ \Longrightarrow\
q\ge q_B+1=(p+3)/2>p .
\end{aligned}
\]
Thus \eqref{e:tipward} with the probe still present kills every such $k\ge1$ term. The $k=0$ term gives $m\nu_B$. With $\delta_m^\sigma$ as in \eqref{e:longmodes}, the formula without a probe is
\begin{equation}\label{e:NBweights}
(\delta_m^\sigma-\delta_0^\sigma)N_B
=m(h_*+\id_{\{\sigma=\tau\}}\nu_B)N_B .
\end{equation}
With $Y$ present, its residue commutes with the fixed annular integration in the sense of distributions on the box. For $z_+=z,\ z_-=\bar z$ and the weights $p_\sigma^Y$ of the probe, we obtain on finite blocks
\[
(\delta_m^\sigma-\delta_0^\sigma)X
=m(h_*+\id_{\{\sigma=\tau\}}\nu_B)X
+f_m(z_\sigma)\partial_{z_\sigma} X+f_m'(z_\sigma)X p_\sigma^Y .
\]
Adding $m=1,-1$ cancels the first term. This is exactly \eqref{e:parabolic} with the weights of $Y$. The annulus is fixed and separated, so the bound preceding \eqref{e:throughest} holds by the same reflected square and \eqref{e:multiweight}. The derivative estimate \eqref{e:throughest} therefore gives a single real analytic heated matrix on the box. No vanishing at $q_B$ has entered this argument.

\subsection{The residue on all blocks}
Take $A_s z_0=\nu z_0$, $\Pi_s z_0=\pm z_0$ and $N_B z_0=0$. Then $N_B E_s(v)z_0=\ee^{-\ell v(\nu-n/2)}N_B z_0=0$. Take the annulus small enough to leave open subboxes above and below it. On the upper one, subdivision gives the first ordering of \eqref{e:through} with $D=N_B$, so $Xz_0=0$. The continuation in Section~\ref{s:ringcross} gives this identity on the lower one as well. There the second ordering differs only by the sign $(-1)^{|B||Y|}$. Thus \eqref{e:zerolap} gives
\[
N_B P_\mu Y_s(x)z_0=0 \qquad (0<x<1).
\]
Every fixed block is a finite sum of angular exponentials. Thus all the modes and samples in \eqref{e:zerocol} remain available. Starting with $N_B o=0$, the two inductions of \eqref{e:zerowindow} now give
\[
N_B\,\id_{[0,n+1]}(A_s)=0 .
\]

In \eqref{e:vacrot} use $N_B$ and its reflected adjoint in place of $D,D^*$. After fixing $j,r>0$, take both annuli small enough for the two time directions. In $w'=r_\tau w$, $r_\tau=\ii\tau/\beta_j$, the local field acquires $r_\tau^p$ and its $w^{-q_B}$ coefficient acquires $r_\tau^{-q_B}$ besides this. Their product has modulus $\beta_j^{-\nu_B}$. The mirror gives the same modulus, and the sign of a reordering does not affect the estimate. Hence
\begin{equation}\label{e:NBtrace}
\begin{aligned}
|Z_j^B(r)|&=|\alpha|^{-2j}L^{2j\nu_B}
\left|\Tr_s\ee^{-\ell(T_j-r)H_s}N_B(-q)^*
\ee^{-\ell rH_l}N_B\right|\\
&\le C|\alpha|^{-2j}L^{2j\nu_B}
\ee^{-\ell(T_j-T_{\rm cut})(n/2+1)} .
\end{aligned}
\end{equation}

The last line follows from \eqref{e:vacode}--\eqref{e:vacuniform} with the two weights of \eqref{e:NBweights}. Those estimates use only the three modes, the adjoint equation and a fixed positive separation $r_0$. The annulus chosen for a particular $r$ does not enter them. Let $r\downarrow0$ at fixed $j$ in the original trace. Its positive heat square bounds every fixed entry from below as in Proposition~\ref{p:vacdetect}. The bound in \eqref{e:NBtrace} tends to zero as $j\to\infty$, proving $N_B=0$ in the reference frame.

\begin{theorem}\label{t:unfoldreg}
For all the allowed frames and circumferences, the two chiralities of each field in \eqref{e:unfoldcurr} extend regularly across the join. This remains true with separated exterior tests.
\end{theorem}
\begin{proof}
Take a rectangle of width $Q_0$ and height $P$, with ordinary time trace and short frames $a,b$. Place the second tip at $(Pr,Pq)$, $0<Pr<Q_0/4$. Put the two spatial seams at admissible positions $Q_0/3<d_a<d_b<2Q_0/3$, clear of the short arc. On rotation the new width is $P$, and both seams are on the exterior pair of short cylinders. They give the separate unitary actions $V_{\rm ext}$ on these cylinders. The local representatives are unchanged by Corollary~\ref{c:firstvac} and the target invariance of the currents. Thus the rotated integral, up to the nonzero change of units, is
\[
\Tr_s V_{\rm ext}\ee^{-\ell(Q_0/P-r)H_s}
N_B(-q)^*\ee^{-\ell r H_l}N_B=0 .
\]
This argument does not commute the two frames. Let admissible $r\downarrow0$ in the original direction. We get
\[
\left\|\ee^{-\ell PqH_l^{ba}/(2Q_0)}N_{B;a,b}
\ee^{-\ell P(1-q)H_s^{a,b}/(2Q_0)}\right\|_2^2=0 .
\]
All finite blocks therefore vanish. Apply Lemma~\ref{l:equaltime} to $q_B$ and repeat with the conjugate coordinate for the other chirality.
\end{proof}

\section{A shrinking arc and the auxiliary vacuum}\label{s:arc}
We shall need the norm of the column obtained by putting the vacuum on one input of $D$. To keep every multiplicity, close that input separately in the piece and in its mirror, and take a square only on the other input. The only sewn objects used here are the measured cylinders and joining pieces of Section~\ref{s:openbranch}.

\subsection{The two auxiliary traces}
Take the first short end in any allowed sector $a$ at width $Q_0$, the second in the ordinary NS sector $1$ of the same width. Use $D=D_{a,1}$ from \eqref{e:tipnormfinal}. Let $A_1,A_2$ be the two conformal energies, $A_s=A_1+A_2,\ A_l=A'/2+\Delta_*$. With the reference $P$ fixed, put
\begin{equation}\label{e:arcforms}
\begin{aligned}
s_m&=2\ell(P/Q_0)L^{-m},\\
I_m&=|\alpha|^{2m}\ee^{s_m A_s/2}D^*\ee^{-s_m A_l}D
\ee^{s_m A_s/2},\\
F_m(\beta)&=\Tr_2\big((1\otimes\ee^{-\beta A_2})I_m\big),
\qquad Z_\beta=\Tr_2\ee^{-\beta A_2}.
\end{aligned}
\end{equation}
These formulas define positive forms on finite input blocks for $s_m<\beta$. The partial trace means the sum on an auxiliary energy basis, or equivalently the trace after splitting $\ee^{-\beta A_2}$ on either side. Choose $\rho,\beta>0$ with $\rho Q_0/\ell,\beta Q_0/\ell\in\Z[1/L]$. Leave length $\rho$ on each main end. Allow opposite time shifts $\pm\ell y$, $|\ell y|<\rho/4$, and an angular displacement $x$. When $s_m<\min(\rho,\beta)$ the actual outside lengths are
\[
\rho-\ell y-s_m/2,\qquad
\rho+\ell y-s_m/2,\qquad \beta-s_m .
\]
Write $b_\pm=\rho\pm\ell y-s_m/2$. Splitting both the auxiliary and middle lengths yields
\[
\begin{aligned}
Z_\pm&=|\alpha|^m\ee^{-s_mA_l/2}D
\big(\ee^{-b_\pm A_1}\ee^{-\ii\ell xJ_1}
\otimes\ee^{-(\beta-s_m)A_2/2}\big),\\
\Tr_2(Z_-^*Z_+)
&=\ee^{-b_-A_1}\ee^{\ii\ell xJ_1}
\ee^{-s_m A_1/2}F_m(\beta)
\ee^{-s_m A_1/2}\ee^{-\ii\ell xJ_1}\ee^{-b_+A_1},\\
\|\Tr_2(Z_-^*Z_+)\|_1&\le\|Z_-\|_2\,\|Z_+\|_2 <\infty.
\end{aligned}
\]
For the second line compare finite blocks. For the last line apply \eqref{e:seamtrace} to $Z_-^*Z_+$ and use \eqref{e:Dmatrix}. Thus no isolated growing exponential is applied to a general state. Remove all cuts at this fixed $m$ by \eqref{e:branchremove} and \eqref{e:projsew}.

The change from the absolute generators in \eqref{e:AsAl} to the relative ones contributes on a single piece
\[
\exp\left[-\tfrac c{12}
\big((2\rho-s_m)+(\beta-s_m)+2s_m\big)\right]
=\exp[-c(2\rho+\beta)/12].
\]
Thus in a main-circle square with $k=0,1,2$ independent auxiliary traces the factor is $\exp[-c(4\rho+k\beta)/12]$. The two auxiliary traces for $k=2$ have separate summation indices. A piece without an arc has no auxiliary factor.

\subsection{Replacing one arc by a joint insertion}
At absolute level $m+j$ the half-arc has length $a_j=PL^j$ in lattice units. The shortest protected distance to another arc or a nonlocal part of a circuit is at least $d Q_0 L^{m+j}$ with fixed $d>0$. Work first in the two infinite sheets joined along this one arc. Write $D_j$ for the ordered product of the two lifted tip roots, truncated to a fixed small fraction of $a_j$. Use $\mathcal P_j$ for the step on joint inputs with its scalar removed, and $\epsilon_j$ for the log scalar after subtraction of area and two isolated tip contributions. With the two counting points of \eqref{e:tipresidue} one has
\begin{equation}\label{e:arcjoint}
\begin{aligned}
\Xi_j&=\mathcal P_j D_{j+1}-|\lambda|^2D_j,\\
\|\mathcal P_j\|&\le C_u,\qquad
|\epsilon_j|+\|\Xi_j\|_{O_j}\le C_u\ee^{-c_0 a_j/Q_*}.
\end{aligned}
\end{equation}
Here $\|\cdot\|_{O_j}$ includes both counting points, also for the operator bound from $O_{j+1}$ to $O_j$. For the scalar apply the diagonal comparison of \eqref{e:zetatip} at each site. For the insertion, in either tip chart subtract the independent step, including its $\exp_\star r$ in \eqref{e:tipT}. The remaining terms reach the separating band, have a truncated support, or fail to lift from a plane chart. In the last case, at distance $l$ outside the two tip neighborhoods the cost is bounded by $C_u\exp(-c_1(a_j+l)/Q_*)$, using the actual path to an end of the arc. A flat subarc away from its ends is removed by a change of sheets. Attach the counting points using a fraction of this exponent as in \eqref{e:tipresidue}. Summing over the $O((1+a_j+l)^2)$ possible sites at that distance proves the second estimate. The first follows from \eqref{e:jointballs}, retaining a merged input as one insertion.

Separate the two length scales. Put $D_{m,j}=d Q_0 L^{m+j}$, and $a_j<D_{m,j}/100$ by increasing $m$. At distance $t$ from the nearer tip the infinite arc agrees with a single cone on a ball of radius $c a_j$ if $t\le a_j/2$, and with two planes on a ball of radius $c t$ otherwise. After subtracting the two plane terms and the individual cone differences the two-sheet diagonal $b_j(x)$ therefore satisfies
\[
|b_j(x)|\le C\ee^{-c(a_j+t)/Q_*},\qquad
|\epsilon_j|\le C\sum_{t\ge0}(1+t)^2\ee^{-c(a_j+t)/Q_*}.
\]
On the finite graph $\Lambda$ compare each core of radius $D_{m,j}/8$ with its infinite arc, and the complement with the unjoined graph $\widehat\Lambda$. The first path distinguishing the two readings and every discarded infinite tail cost length $c D_{m,j}$. Thus for $k=1,2$ arcs
\[
\left|\epsilon_{\Lambda,m+j}-\epsilon_{\widehat\Lambda,m+j}
-\sum_{\sigma=1}^k\epsilon_j^{(\sigma)}\right|
\le C(1+D_{m,j})^C\ee^{-cD_{m,j}/Q_*}
\le C'\ee^{-c'L^{m+j}} .
\]
Only this error carries the volume factor. In \eqref{e:zetatip} the resulting ratio at level \(m\) is the product of the \(b_\infty\)'s below up to relative error \(O(\ee^{-c'L^m})\). After \(j\) steps the factor per arc is \(|\alpha|^{2m}|\alpha|^{-2(m+j)}\omega_u^{2j}=|\lambda|^{-2j}\). Put \(S_i=|\lambda|^{-2}\mathcal P_i,\ S_{i:j}=S_i\cdots S_{j-1}\), with the empty product equal to one. The inner data are
\begin{equation}\label{e:arcinner}
\begin{aligned}
R_i&=D_i+\sum_{j\ge i}S_{i:j}|\lambda|^{-2}\Xi_j,\qquad
b_\infty=\exp\bigg(\sum_{j\ge0}\epsilon_j\bigg),\\
R_i&=S_i R_{i+1},\qquad
\|R_i-D_i\|_{O_i}\le \sum_{h\ge0}C^{h+1}\ee^{-c a_i L^h/Q_*}
\le C'\ee^{-c'a_i/Q_*}.
\end{aligned}
\end{equation}
The recursion follows by separating the term $j=i$. Let $\mathcal R_{m,j}$ be the ordered disjoint product of the short lifts of the $R_j$'s, and $\mathcal S_{m,j}$ the true joint step with the same normalization per arc. The short lift of each whole $R_j$ stops at distance $\delta_1 D_{m,j}$, with $\delta_1$ a small fixed constant. Separately, use the same local rule at a site of tip distance $t$ in the two inner constructions. Its radius on the infinite arc is $\delta_2(a_j+t)$ and on the finite surface $\delta_2\min(D_{m,j},a_j+t)$. These agree within distance $D_{m,j}/4$ of a tip, since $a_j<D_{m,j}/100$. Thus a tree reaching only the inner cutoff is treated identically on both sides. Put
\[
E_{m,j}=\mathcal S_{m,j}\mathcal R_{m,j+1}-\mathcal R_{m,j}.
\]
The terms confined to the individual common lifts cancel by \eqref{e:arcinner}, including every interaction within a single arc. All other terms meet an external identification, cross a lift boundary or connect distinct arcs. In \eqref{e:jointballs} reserve part of the exponential weight for this length. If $A_{m,J}$ is the isolated input at the fine end, then
\[
\begin{aligned}
\|\mathcal S_{m,j}\|&\le C,\qquad
\|E_{m,j}\|\le C\ee^{-cL^{m+j}},\\
\|\mathcal S_{m,0:J}A_{m,J}-\mathcal R_{m,0}\|
&\le C^J\|A_{m,J}-\mathcal R_{m,J}\|
+\sum_{j<J} C^j\|E_{m,j}\|\\
&\le C^{J+1}(\ee^{-c a_J/Q_*}+\ee^{-c L^{m+J}})
+\sum_{j<J}C^{j+1}\ee^{-cL^{m+j}} .
\end{aligned}
\]
Let $J\to\infty$ at fixed $m$. The error is at most $C'\ee^{-c'L^m}$ in the joint norm. For each arc use the insertion $|\gamma_{F_0}|^{-2}b_\infty R_0$, including the normalization in \eqref{e:tipnormfinal}.

In a box $B$ of diameter $O(P+Q)$ containing the arc, holes and finite-range buffers, restore each missing site by a bounded ordinary density of integral one and the ordered odd top monomial of integral one. Let $B_0\subset B$ contain exactly the protection sites to be changed, including the holes. Expand and absorb into the insertion all background terms meeting $B$ that are actually disjoint from the insertion and each other. If $I$ is the union of their omissions and the original omissions, replace the label by
\begin{equation}\label{e:arcerase}
I_{\rm new}=I\cup B_0,\qquad
K_{\rm new}=K_{\rm old}\,
\ee^{S_{\rm flat}-S_{\rm cut}}
\prod_{i\in B_0\setminus(I\cup{\rm holes})}G_i^{\rm cut}
\prod_{h\in{\rm holes}}B_h .
\end{equation}
Here $B_h$ denotes the two restoring factors. Multiplying by the flat weight $\ee^{-S_{\rm flat}}$ and its nonomitted protections leaves exactly the original cut density times $\prod_h B_h$. This works also at zeros of a protection. The absorbed terms cost at most $\exp(C_u|B|)$ by the bound on the background sum through one site. The remaining difference of backgrounds outside $B$ is included by the disjoint exponential as in \eqref{e:tipT}. Its terms have a path back to $B$ or a truncated lift and hence summable anchored norm by the preceding length estimate.

Include the four sites $D_\varnothing(0)$ of \eqref{e:cellcentre} on each sheet in $B$, registering the entire box on the two supports. Their background contacts have already been collected. Write $\mathcal K$ for the resulting joint insertion on the two unjoined planes. For support and omission labels $a,b$, odd monomials $A,H$ and ordinary variables $x,y$, its norm satisfies
\begin{equation}\label{e:arcnorm}
\|\mathcal K\|_{12}=\sum_{a,b}W_aW_b
\sup_{x,y}\sum_{A,H}w_Aw_H
|\mathcal K_{a,A;b,H}(x,y)|<\infty .
\end{equation}
The $W$'s include covers and omissions. Project every ball of a minimizing cover of size $N$ onto the base plane. A path in the two sheets projects to a path of no greater length. The projected $Q$-balls therefore cover the projected supports, and each family reaches the projection of its counting point in $B$. Use this entire cover on each plane. Joining the families within $B$ and covering $B$ costs at most $C_B$ further balls on each plane. Thus for the two cover numbers $N_1,N_2$,
\[
N_1+N_2\le 2N+2C_B,\qquad
\ee^{a'(N_1+N_2)}\le \ee^{2a'C_B}\ee^{aN}\qquad(0<2a'<a).
\]
Reserve the exponent $a$ for the joint estimate \eqref{e:jointballs} and $a'$ for the two single insertions, leaving a smaller positive exponent for the translation sum of Section~\ref{s:plane}. These are fixed choices before increasing $L$. The change of omissions costs at most $\exp(b' R^2|B_0|)$. Exclusions throughout still use the actual sheets. All costs here are independent of $m$ for fixed $u,P$.

We may now truncate the lift separately on each of the two unjoined sheets. Indeed the resulting prescription and the joint lift agree on terms confined to balls of radius $c D_{m,0}$ about the box, for sufficiently small fixed $c>0$. All exclusions agree there. If a connected family exits this region, the diameter bound for a union of $N$ balls gives
\[
C_B+C Q N\ge c D_{m,0},\qquad
\ee^{a'(N_1+N_2)-aN}
\le\ee^{2a'C_B-(a-2a')N}\le C'_B\ee^{-c' D_{m,0}/Q}.
\]
This pays for the difference in the two lifted sums. For a change in an exterior background coefficient use its path back to the box, with the same reserved exponent.

Apply the same bounded erasure to errors involving all anchors. The remaining sheets are a main circle and at most two independent auxiliary circles. On them the ordinary kernels form a product and the odd covariance a direct sum. Consequently one can take the maximum of the Gram constants. By \eqref{e:jointballs}, with a fixed number of additional counting points per exterior circuit, each step down to a common fixed level $m_0$ costs at most $C_2$. A merger on the main circle is propagated as one joint input. No decay of the individual roots is used in this estimate. The fixed terminal integral is bounded, hence the total error, including the tail converting the area factor to $\xi$ in \eqref{e:xi}, is bounded by
\begin{equation}\label{e:arcout}
C_2^{m-m_0+1}\ee^{-c_3 L^m}\le C'\ee^{-c_4 L^m}.
\end{equation}

\subsection{Integrating the second sheet at a finite level}
By Proposition~\ref{p:tiprad} the tip has vector charge zero.
Every operation in \eqref{e:arcjoint}--\eqref{e:arcerase} preserves the common charge, so $\mathcal K$ is neutral. After erasing the arc rotate the second sheet alone by the charge circle. On its closed grid $A_{m,\beta}$ of periods $Q_0 L^m,\ \beta Q_0 L^m/\ell$ define
\[
l_{m,\beta}(G)=\ee^{-c\beta/12}\xi_{A_{m,\beta}}
Z_{A_{m,\beta}}[E_m G],
\]
where $E_m$ is the short lift and $Z_{A_{m,\beta}}[\cdot]$ the unnormalized marked integral. Multiplying an odd variable of charge $q$ by $z^q$, $|z|=1$, fixes the action and the ordered top monomial since positive and negative charges balance. Thus $l_{m,\beta}=l_{m,\beta}\mathcal Q_2$ with $\mathcal Q_2$ the projection to charge zero, whose monomials are even.

Here the exponent $a'$ used in \eqref{e:arcnorm} can be smaller than $a_0$ in \eqref{e:anchornorm}. For precision take $0<a'<\min(a/2,a_0)$ and require $C(a_1+4)/L<a'/2$ when choosing $L$. Write $d$ for the norm in \eqref{e:taufixed} and $d'$ for the single insertion norm with exponent $a'$. A single step of \eqref{e:anchortransfer} gives
\[
\begin{aligned}
(a_1+4)C(1+n/L)-a'n&\le C(a_1+4)-a'n/2,\\
\|T\|_{d'\to d}&\le C_u,\qquad
\|T^j-I(\tau_0 T)\|_{d'\to d}
\le C_u\ee^{-bu^2(j-1)}\quad(j\ge1).
\end{aligned}
\]
The last assertion follows by composing \eqref{e:taufixed} on the right with $T$. The continuous extension $\tau_0 T$ agrees with $\tau_0$ on $d$. For $p_j E_j$ in \eqref{e:scalarfunctional} use the same first step. In the notation there,
\[
\|p_j E_j-p_{j-1}E_{j-1}T\|_{(d')^*}
\le C_{u,\Lambda_0} C_u^j \exp(-c p_{j-1}^{\min}/Q).
\]
Indeed the first line leaves half the input exponent for a long lift. Thus both conclusions hold with $d'$ as input norm. We keep the notation $\tau_0$.

On this subspace use \eqref{e:scalarfunctional} with $\Lambda_0=A_{m_0,\beta}$ at the first admissible level. The empty value with the full $\xi$ is $\ee^{c\beta/12}Z_\beta$ by \eqref{e:central}. Thus
\begin{equation}\label{e:auxL}
\|l_{m,\beta}-Z_\beta\tau_0\|
\le \ee^{-c\beta/12} C_{u,\Lambda_0}\ee^{-bu^2(m-m_0)}
\le C_{\beta,Q_0,u}\theta^m,\qquad \theta=\ee^{-bu^2}<1 .
\end{equation}

For a finite-grid functional $l$ write $C_l\mathcal K$ for evaluation in the auxiliary variables and labels alone. This is a measurable function of the remaining ordinary variables by finite integration. For fixed $a,x$ take independent complex numbers $|\eta_A|\le1$. By \eqref{e:arcnorm} and duality of the absolute coefficient sum,
\begin{equation}\label{e:arcslice}
\begin{aligned}
\sum_A w_A|(C_l\mathcal K)_{a,A}(x)|
&=\sup_{\eta}\left|l\left(
\sum_A\eta_A w_A\mathcal K_{a,A;\,\cdot}(x,\cdot)\right)\right|\\
&\le\|l\|\sum_b W_b\sup_y\sum_{A,H}w_Aw_H
|\mathcal K_{a,A;b,H}(x,y)|,\\
\|C_l\mathcal K\|_1&\le\|l\|\|\mathcal K\|_{12}.
\end{aligned}
\end{equation}

In the last line the subscript $1$ denotes the main root norm. In applying this inequality one projects the auxiliary arguments by $\mathcal Q_2$. Apply it to the difference of two finite functionals divided by their respective $Z_\beta$'s. With $G_{m,\beta}=C_{l_{m,\beta}}\mathcal K$, for another fixed pair $\beta',Q'_0$ one obtains
\[
\left\|Z_\beta^{-1}G_{m,\beta}-
Z_{\beta'}^{-1}G_{m',\beta'}\right\|_1
\le \|\mathcal K\|_{12}
\big(C\theta^m+C'(\theta')^{m'}\big).
\]
Here and below the chosen fixed widths are implicit. Hence the limit $G_*$ is independent of both widths, the auxiliary length and the exterior frame. The two sides are neutral in the main variables by common neutrality and $\mathcal Q_2$. This argument takes the limit of measurable insertions in norm. It does not require applying the limiting functional separately to arbitrary measurable sections.

Use $\tau_0$ from \eqref{e:taufixed} to define
\begin{equation}\label{e:arcneutral}
\begin{aligned}
d_*&=\tau_0(G_*),& d_m&=\tau_0(G_{m,\beta})\longrightarrow Z_\beta d_*,\\
K_m&=G_{m,\beta}-d_m e,& \tau_0(K_m)&=0,\\
\|T^j K_m\|_1+\|T_{\rm mir}^j\Theta K_m\|_1&\le C\vartheta^j,
&0&<\vartheta<1 .
\end{aligned}
\end{equation}
The last inequality uses $T_{\rm mir}=\Theta T\Theta^{-1}$ and the uniform bound on $K_m$ at fixed $\beta,Q_0,u$. Subtracting $d_m e$ before taking powers avoids multiplying the error in \eqref{e:auxL} by a growing transfer bound.

\subsection{Removing the position average on a whole block}
Use the no-derivative mask $q_{L,\varnothing}$ in \eqref{e:root-mask}. Choose $m_0$ sufficiently large and put $N=m-m_0,\ M_j=Q_0 L^{m_0+j}$. Let $r$ be the position obtained by $N$ successive mask digits, $(x,y)=r/M_N$. Since each digit has bounded support, all the partial positions in circumference units are bounded by $C/(Q_0 L^{m_0})$. We assume $|x|<1/16,\ |\ell y|<\rho/4$. On finite main blocks put
\begin{equation}\label{e:arcaverage}
\begin{aligned}
R_r&=\exp\big(\ell(y A_1+\ii xJ_1)\big),\qquad B_\rho=\ee^{-2\rho A_1},\\
X_m&=\mathbb E_r\left[
\ee^{-\rho A_1}R_r F_m(\beta)R_r^{-1}\ee^{-\rho A_1}\right].
\end{aligned}
\end{equation}
The expression in brackets is the actual piece with the positive lengths specified after \eqref{e:arcforms}. We claim
\begin{equation}\label{e:arcavgclaim}
\|X_m-d_m B_\rho\|_2\longrightarrow0 .
\end{equation}
Expand the square as
\[
\Tr X_m^*X_m-2\Re\big(\bar d_m\Tr B_\rho X_m\big)
+|d_m|^2\Tr B_\rho^2 .
\]
For the first term use independent $r,r'$. The two exterior main intervals and relative displacements are
\[
(2\rho-\ell(y+y')-s_m,x'-x),\qquad
(2\rho+\ell(y+y')-s_m,x-x').
\]
Indeed the operator between the pairs of tips contains $R_{r'}^*\ee^{-2\rho A_1}R_r$. Together with both arcs the time is $4\rho$ and the shifts cancel. In a term without one of the arcs restore its two half-intervals and put a dummy center there. In the four terms there are respectively two, one, one and zero independent auxiliary integrations. After \eqref{e:arcout} each one gives $G_{m,\beta}$ or its reflection. An absent arc gives $e$ times its displayed scalar. Replacing exact multiplication by one by its short lift costs $C^{m+1}\ee^{-c_1 L^m}$ by the spare exponent in the long-lift estimate
preceding \eqref{e:auxL} (see also the estimate leading
to \eqref{e:scalarfunctional}). An overlap with the
other mark also requires such a long lift since the
centers are separated by a fixed fraction of the
circumference.

On the remaining main torus let $\mathcal B_j(G,H)$ be the closed bilinear reading on $M_j$ with $j$ mask digits at each of the two centers. Include the common main factor $\exp(-4c\rho/12)$. The second center uses the reflected displacement. If $O$ reverses time, its registered index is $Oi+(Oo_\varnothing-o_\varnothing)$ at each level. Thus the digit between the reflected indices is $O(i-Lj)+(1-L)(Oo_\varnothing-o_\varnothing)$ and has the original mask weight by \eqref{e:cellcentre}. Then
\begin{equation}\label{e:Btwo}
\begin{aligned}
\left|\|X_m-d_m B_\rho\|_2^2
-\mathcal B_N(K_m,\Theta K_m)\right|&\le C\ee^{-c_2L^m},\\
\left|\mathcal B_j(G,H)-\mathcal B_{j-1}(TG,T_{\rm mir}H)\right|
&\le C^{j+1}\ee^{-c_3L^{j-1}}\|G\|_1\|H\|_1 .
\end{aligned}
\end{equation}

For the second line first fix the two last digits and the coarser displacements. Subtract the product of the two independent plane steps on the density. The enlarged supports have the same exclusion tests unless an input is long, sees a period or is connected to the other insertion. Such a difference needs total length at least $c_4 M_{j-1}$, uniformly in the coarser displacements. Use the spare exponential in \eqref{e:jointballs} and retain the two counting points during the remaining $j-1$ steps. The cost to the fixed terminal grid is at most $C^j$. Now sum all last digits independently. The subtracted product gives exactly the two complete operators $T,T_{\rm mir}$, with the remaining $j-1$ digits distributed as in $\mathcal B_{j-1}$. This proves the estimate before any restriction to neutral kernels.

Iterate \eqref{e:Btwo}, using \eqref{e:arcneutral} for the $N-j$ complete steps preceding each error and boundedness of $\mathcal B_0$. This gives
\[
\begin{aligned}
\|X_m-d_m B_\rho\|_2^2
&\le C\ee^{-c_2L^m}+C\vartheta^{2N}
+\sum_{j=1}^{N} C^{j+1}\ee^{-c_3 L^{j-1}}\vartheta^{2(N-j)}\\
&\le C\ee^{-c_2L^m}
+C'\vartheta^{2N}\left(1+\sum_{j\ge1}
(C/\vartheta^2)^j\ee^{-c_3 L^{j-1}}\right)\longrightarrow0 .
\end{aligned}
\]
This proves \eqref{e:arcavgclaim}. Let $\Pi_{E,S}$ be the full joint projection of $A_1,J_1$, and write $\Pi=\Pi_{E,S}$. Since $R_r\Pi=\exp(\ell(yE+\ii x S))\Pi$,
\begin{equation}\label{e:arcequal}
\begin{aligned}
\Pi X_m\Pi&=\ee^{-2\rho E}\Pi F_m(\beta)\Pi,\\
\|\Pi F_m(\beta)\Pi-Z_\beta d_*\Pi\|
&\le\ee^{2\rho E}\|X_m-d_mB_\rho\|_2
+|d_m-Z_\beta d_*|\longrightarrow0 .
\end{aligned}
\end{equation}
Positivity in \eqref{e:arcforms} on any nonzero block implies $d_*\ge0$. No inverse of the position mask at a nonzero frequency is involved.

\subsection{Selecting the auxiliary vacuum}
\begin{proposition}\label{p:arcratio}
Let $Q_0$ and $a$ be any allowed width and frame. Put $M_s v=\ee^{-sA_l/2}D_{a,1}(v\otimes\Omega_2)$ and take $s_m$ as in \eqref{e:arcforms}. For $v,w$ in the same joint eigenspace of $A_1,J_1$,
\begin{equation}\label{e:arcratio}
\lim_{m\to\infty} (2\sinh(s_m/2))^{2\Delta_*}\ip{M_{s_m}w}{M_{s_m}v}
=(P/Q_0)^{2\Delta_*}\ip{w}{v}.
\end{equation}
\end{proposition}
\begin{proof}
Write \(\psi_0=\Omega_2,\psi_1,\ldots\) for an orthonormal energy basis of the auxiliary circle with eigenvalues \(\lambda_j\). By \eqref{e:transfertime} its vacuum is simple. The positive-time trace implies a gap \(g>0\) above it at the chosen \(u\). For \(\Pi v=v,\ \|v\|=1\), put
\[
i_{mj}(v)=|\alpha|^{2m}\ee^{s_m(E+\lambda_j)}
\|\ee^{-s_m A_l/2}D(v\otimes\psi_j)\|^2 .
\]
For fixed admissible $\beta\ge\beta_0>0$, and all large $m$, positivity gives
\begin{equation}\label{e:vactail}
\begin{aligned}
0\le\ip{v}{F_m(\beta)v}-i_{m0}(v)
&=\sum_{j\ge1}\ee^{-\beta\lambda_j}i_{mj}(v)\\
&\le\ee^{-(\beta-\beta_0)g}\ip{v}{F_m(\beta_0)v}
\le C_{\Pi,\beta_0}\ee^{-(\beta-\beta_0)g}.
\end{aligned}
\end{equation}
The last step uses \eqref{e:arcequal} at a single temperature. By that formula at $\beta$, and the same gap estimate for $Z_\beta-1$,
\[
\limsup_m\sup_{\Pi v=v,\ \|v\|=1}|i_{m0}(v)-d_*|
\le \big(C_{\Pi,\beta_0}+d_*(Z_{\beta_0}-1)\big)
\ee^{-(\beta-\beta_0)g}.
\]
Take $\beta=k\ell\to\infty$ only now. The limit $i_{m0}(v)\to d_*$ holds uniformly on the unit sphere of each fixed block. For $Q_0=P,\ v=\Omega$ combine \eqref{e:tipnormfinal} with \eqref{e:longstring} to compute
\begin{equation}\label{e:arcconstant}
\begin{aligned}
d_*&=\lim_m L^{-2m\Delta_*}\ee^{-s_m\Delta_*}
(1-\ee^{-s_m})^{-2\Delta_*}\\
&=\lim_m\big(L^m 2\sinh(s_m/2)\big)^{-2\Delta_*}
=(2\ell)^{-2\Delta_*}>0 .
\end{aligned}
\end{equation}
This is the same constant in every sector and at every allowed width by \eqref{e:arcslice}--\eqref{e:arcneutral}.

Since $|\alpha|=L^{-\Delta_*}$, on a unit vector in this block we have
\[
\begin{aligned}
(2\sinh(s_m/2))^{2\Delta_*}\|M_{s_m}v\|^2
&=(2L^m\sinh(s_m/2))^{2\Delta_*}\ee^{-s_m E}i_{m0}(v)\\
&\longrightarrow(2\ell P/Q_0)^{2\Delta_*}d_*=(P/Q_0)^{2\Delta_*}.
\end{aligned}
\]
Polarization gives \eqref{e:arcratio}.
\end{proof}

\section{Capping one end}\label{s:capping}
Write the frame data relative to NS as $a,b\in\Gamma\times\{1,\pi_f\}$, where $\pi_f$ acts by $\Pi$. The long frame, read along the chosen lift, will be $ba$. The coordinate of the unfolded surface and the planar coordinates at the short and long ends satisfy
\begin{equation}\label{e:Ycover}
\begin{aligned}
Y^2&=z-1,\qquad z=\ee^w,\qquad z'=\ee^{w/2},\\
a_1&=\ii,\quad a_2=-\ii,\qquad
Y-a_j=f_j(z)=a_j(\sqrt{1-z}-1),\qquad
Y=\psi(z')=\sqrt{z'^2-1}\sim z' .
\end{aligned}
\end{equation}
Choose the branch at each short end by $Y(0)=a_j$, with argument $-\pi/2$ for $f_1'(0)$ and $+\pi/2$ for $f_2'(0)$. The germ at the join in the regular coordinate $\xi$ is $\eta(\xi)$ of \eqref{e:unfoldvac}.

\subsection{Coordinate changes on finite-energy vectors}
Let $f(t)=b t+O(t^2)$, $b\ne0$, and choose $\log b$ along the lift. Define
\begin{equation}\label{e:germU}
\begin{aligned}
f(t)&=b\exp\left(\sum_{m>0}u_m t^{m+1}\partial_t\right)t,\\
U_+(f)&=b^{L_0}\exp\left(\sum_{m>0}u_m L_m\right),\\
f^c(t)&=\overline{f(\bar t)},\qquad U(f)=U_+(f)U_-(f^c).
\end{aligned}
\end{equation}
The coefficient of \(t^{m+1}\) in \(b^{-1}f\) is \(u_m\) plus a polynomial in \(u_1,\ldots,u_{m-1}\), so the formal vector field exists uniquely. A product of positive modes of total index greater than the input energy is zero. Thus \(U(f)^{\pm1}\) use finite sums on every finite vector. No analytic embedding of the germ in a flow is required.

For the three planar currents of \eqref{e:unfoldcurr}, \eqref{e:fullN} gives the infinitesimal and finite formulas on the active side
\begin{equation}\label{e:covU}
\begin{aligned}
[L_m,B(t)]&=\big(t^{m+1}\partial_t+p(m+1)t^m\big)B(t)
+\id_{\{B=T\}}\tfrac c{12}(m^3-m)t^{m-2},\\
U(f)B(t)U(f)^{-1}
&= f'(t)^pB(f(t))+\id_{\{B=T\}}\tfrac c{12}\{f,t\}.
\end{aligned}
\end{equation}
For the second identity first multiply the vector field in \eqref{e:germU} by a formal parameter. Differentiation in that parameter gives the first equation after summation against $u_m$, with the central term given by the chain rule in \eqref{e:psiflow}. Then apply the dilation. The same argument, or the composition law for formal vector fields, gives $U(f\circ g)=U(f)U(g)$ with the composed lift. In the latter assertion the commutators on nonnegative modes have no central term. At infinity the negative-power series for $\psi$ acts by $\ee^{-R_-}$, as in \eqref{e:psiflow}.

\subsection{Three contours on the unfolded sphere}
Use the finite input spaces and the product of the output energy spaces. Set
\begin{equation}\label{e:capC}
\begin{aligned}
C_{a,b}(u,v)&=\ee^{-R_-}D_{a,b}
(U(f_1)^{-1}u\otimes U(f_2)^{-1}v),\\
\mathcal P(x)&=\exp(x L'_{-1}+\bar x\bar L'_{-1}),\qquad
W_a u=\mathcal P(-\ii) C_{a,1}(u,\Omega_2).
\end{aligned}
\end{equation}
Here $W_a$ acts on states and is distinct from the vacuum column $W_F$ of \eqref{e:Wker}. Let $p_0(Y)(\dd Y)^{1-p}$ be a test differential with possible poles only at $\ii,-\ii,\infty$, with spin lift such that its product with the field is single-valued. Expand at $a_j$ in $Y-a_j$, and near infinity in descending powers of $Y$. In each expansion pair the coefficient of the power $r+p-1$ with $B_r$. Denote the sums by $B_1[p_0],B_2[p_0],B_\infty[p_0]$, using long modes for the last. For homogeneous $u,v$,
\begin{equation}\label{e:capward}
B_\infty[p_0] C_{a,b}(u,v)
=C_{a,b}(B_1[p_0]u,v)
+(-1)^{|B||u|}C_{a,b}(u,B_2[p_0]v).
\end{equation}
Indeed, the large contour of $p_0(Y)B(Y)\dd Y$ deforms to the two small contours by Theorem~\ref{t:unfoldreg}. The only exchange of odd factors is that of $B$ with $u$ on the way to the second input. In the original coordinates the small-contour operators are $U(f_j)^{-1}B_j[p_0]U(f_j)$, and the large one is $\ee^{R_-}B_\infty[p_0]\ee^{-R_-}$, by \eqref{e:covU} including its Schwarzian. Substitution gives \eqref{e:capward}. One may first keep all contours in positive strips. At each short input sufficiently high positive modes annihilate the vector, while at the long output sufficiently negative modes cannot reach a given block. Hence the displayed identity uses only finite sums per matrix element.

With $v=\Omega_2$ and $p_0(Y)=(Y-\ii)^{r+p-1}$, the first input gives $B_r$. The exponent is integral for the stress, the current and an NS supercurrent. For a Ramond supercurrent $r\in\Z$, choose the half power along the cut from $\ii$ to infinity. Its sign cancels the sign of the planar field. The second input is NS and the multiplier is analytic there. Its modes have indices at least $1-p$, hence kill $\Omega_2$. At infinity,
\[
B_\infty[p_0]
=\sum_{k\ge0}\binom{r+p-1}{k}(-\ii)^k B'_{r-k}
=\mathcal P(\ii) B'_r \mathcal P(-\ii).
\]
The last equality follows from $[L'_{-1},B'_r]=-(r+p-1)B'_{r-1}$. In the other chirality use the conjugate coordinate. We have proved
\begin{equation}\label{e:capint}
W_a B_r=B'_r W_a,\qquad B=L,J,G^\pm .
\end{equation}
The two zero modes of the stress put $W_a u$ in a single joint block when $u$ is in that block. Parity and simultaneous changes of frame are preserved by the original pieces. For a simultaneous Virasoro primary $u$ of weights $p,q$, \eqref{e:germU} and \eqref{e:capC} now give
\begin{equation}\label{e:capp}
D_{a,1}(u\otimes\Omega_2)
=(-\ii/2)^p(\ii/2)^q \ee^{R_-}\mathcal P(\ii)W_a u .
\end{equation}

\subsection{Summing the descendants}
Fix a primary $u$ of weights $p,q$, put $w=W_a u,\ E=p+q$ and $z=\ee^{-s}$. In the first chirality set
\[
K_+=L'_{-2}/2,\qquad K_-=L'_2/2,\qquad K_0=L'_0/2+h_* .
\]
By \eqref{e:fullN}, $[K_-,K_+]=2K_0,\ [K_0,K_\pm]=\pm K_\pm$. We use
\begin{equation}\label{e:capgauss}
\ee^{K_-}z^{K_0}\ee^{K_+}
=\ee^{bK_+}c_0^{K_0}\ee^{bK_-},
\qquad b=\frac z{1-z},\qquad c_0=\frac z{(1-z)^2}.
\end{equation}
For a direct verification put $A=z/(1-tz),\ B=-2\log(1-tz),\ C=t/(1-tz)$. The right logarithmic derivative of $\ee^{AK_+}\ee^{BK_0}\ee^{CK_-}$ is
\[
A'K_++B'(K_0-AK_+)+C'\ee^{-B}(K_--2AK_0+A^2K_+)=K_-
\]
since $A'=A^2,\ B'=2A,\ C'\ee^{-B}=1$. At $t=0$ the product is $\ee^{zK_+}$, so at $t=1$ it is $\ee^{K_-}\ee^{zK_+}$. Multiply on the right by $z^{K_0}$ to get \eqref{e:capgauss}.

By \eqref{e:capint}, $w$ is primary or zero. Put $M=L'_{-1}$. Successive commutators with $M$ give
\[
\ee^{-dM}K_-\ee^{dM}w
=\left(K_-+\tfrac{3d}2 L'_1+\tfrac{3d^2}2 L'_0
+\tfrac{d^3}2 M\right)w
=\tfrac12(3p d^2+d^3 M)w .
\]
Thus in $\ee^{bK_-}\ee^{dM}w=A(b)\ee^{D(b)M}w$ the equations are $D'=D^3/2,\ A'/A=3pD^2/2$ with $D(0)=d,\ A(0)=1$. Hence
\begin{equation}\label{e:captrans}
\ee^{bK_-}\ee^{dM}w
=(1-bd^2)^{-3p/2}
\exp\big(d(1-bd^2)^{-1/2}M\big)w .
\end{equation}
For $d=\ii$ use $1+b=(1-z)^{-1}$, orthogonality at different $L'_0$ levels and $\|M^k w\|^2=k!(2p)_k\|w\|^2$. By \eqref{e:capgauss}--\eqref{e:captrans} the first chirality contributes the factor
\[
\begin{aligned}
(1-z)^{3p} c_0^{p/2+h_*}
\sum_{k\ge0}\frac{(2p)_k}{k!}
\big((1-z)\sqrt{c_0}\big)^k
&= z^{p/2+h_*}(1-z)^{2p-2h_*}(1-\sqrt z)^{-2p}\\
&= z^{p/2+h_*}(1-z)^{-2h_*}(1+\sqrt z)^{2p}.
\end{aligned}
\]

The other chirality uses $q,-\ii$, and its operators commute with the first. Its descendants of $w$ are still primary for the first chirality. Multiplying the two factors and $2^{-2E}$ from \eqref{e:capp}, with $2h_*=\Delta_*$, gives
\begin{equation}\label{e:capnorm}
\begin{aligned}
&\|\ee^{-sA_l/2}D_{a,1}(u\otimes\Omega_2)\|^2\\
&\quad=\|W_a u\|^2(2\sinh(s/2))^{-2\Delta_*}
\ee^{-sE/2}\left(\frac{1+\ee^{-s/2}}2\right)^{2E}.
\end{aligned}
\end{equation}
These computations take place first coefficient by coefficient in $\sqrt z$ after removing the lowest power. Only finitely many translations and raising modes occur in each coefficient, since $b$ has no constant term. The right side converges for $0<z<1$. The left side is the positive heat square of \eqref{e:Dmatrix}, whose series converges for every $s>0$. This justifies \eqref{e:capnorm} without assigning a norm to the unheated formal translate.

\begin{theorem}\label{t:capunit}
For every allowed width and frame the following map is unitary and intertwines the two sets of current modes, the gradings and simultaneous transport,
\begin{equation}\label{e:capV}
V_a=(Q_0/P)^{\Delta_*} W_a\colon
\HH_{Q_0}^a\longrightarrow\HH_{2Q_0}^a .
\end{equation}
At $Q_0=P$, $V_1\Omega=\Omega'$.
\end{theorem}
\begin{proof}
By \eqref{e:capnorm} and Proposition~\ref{p:arcratio}, each primary $u$ satisfies
\[
\|W_a u\|^2=\lim_m(2\sinh(s_m/2))^{2\Delta_*}
\|M_{s_m}u\|^2=(P/Q_0)^{2\Delta_*}\|u\|^2.
\]
Polarize in each joint primary space. On each finite energy block the orthogonal complement of the images $L_{-m}^\tau\HH_{E-m}$, $m>0$, is the common kernel of the positive modes. These two subspaces remain orthogonal under $V_a$ by \eqref{e:capint}. Suppose the inner products are preserved below $E$. For $x$ at $E-m$ and $y$ at $E$,
\[
\ip{V_a L_{-m}^\tau x}{V_a y}
=\ip{V_a x}{L_m^{\prime,\tau} V_a y}
=\ip{V_a x}{V_a L_m^\tau y}
=\ip{x}{L_m^\tau y}=\ip{L_{-m}^\tau x}{y}.
\]
There are finitely many levels below each bound. This proves isometry by induction. The same-sector traces at $Q_0,2Q_0$ agree by \eqref{e:transfertime} with $Y=0$. Successively extracting the least remaining exponent yields equality of the full block dimensions. The isometry is therefore onto each block and extends to a unitary. The vacuum equality follows from \eqref{e:tipnormfinal}, \eqref{e:capC} and $L'_{-1}\Omega'=\bar L'_{-1}\Omega'=0$.
\end{proof}

\subsection{The other input and the lift of a half turn}
Fix the identification of the second segment of the long circle by $B_{a,b}=\operatorname{diag}(1,b)$. The sheet exchange and its change of frames satisfy
\begin{equation}\label{e:halfframe}
\begin{aligned}
k&=\begin{pmatrix}0&1\\ \pi_f&0\end{pmatrix},&
B_{a,b} k\operatorname{diag}(a,b)B_{a,b}^{-1}
&=h_{ba}=\begin{pmatrix}0&1\\ \pi_f ba&0\end{pmatrix},\\
B_{b,a} k B_{a,b}^{-1}
&=\begin{pmatrix}0&b^{-1}\\ \pi_f a&0\end{pmatrix}
&&=\operatorname{diag}(b^{-1},b^{-1})h_{ba}.
\end{aligned}
\end{equation}
We fix the sign of the half turn from the samples. Write $S'=L_0'-\bar L_0'=-J'$, $w=ba$, $p=\pi_f$. Let $\varphi=-2\pi x$ in short units and use the two sections $Y_1,Y_2$ in the frames of \eqref{e:halfframe}. In parallel coordinates their boundary condition is inverse to transport. On the unfolded circle set
\[
\begin{aligned}
Y(\varphi+2\pi)&=(p h_w)^{-1}Y(\varphi),\\
Z(\varphi)&=Y_1(\varphi),\qquad Z(\varphi+2\pi)=w^{-1}Y_2(\varphi)
&&(0\le\varphi<2\pi),\\
Z(\varphi+4\pi)&=p w^{-1} Z(\varphi).
\end{aligned}
\]
The shift by one short width sends $Z(\varphi)$ to $Z(\varphi-2\pi)$. On the two segments its action is therefore
\[
\binom{p w Z(\varphi+2\pi)}{w Z(\varphi)}
=\binom{pY_2(\varphi)}{wY_1(\varphi)}
=p h_w Y(\varphi),\qquad
\ee^{\ii\pi S'}=S_{2Q_0}(1/2)=\Pi_l U_l(h_w).
\]
The last equality uses \eqref{e:spaceall} and the action on each leg with its dual. On the input $k$ first acts by parity on the first leg and then by graded exchange. Thus
\begin{equation}\label{e:halfswap}
D_{b,a}(v\otimes u)
=(-1)^{|u||v|+|u|}U_l(b^{-1})\Pi_l
\ee^{\ii\pi S'}D_{a,b}(u\otimes v).
\end{equation}

The transport by $b^{-1}$ sends the frame $ba$ to $ab$ by conjugation. For $b=1,\ v=\Omega_2$, the parity on the long output cancels $(-1)^{|u|}$. The half turn fixes $R_-$, replaces $\mathcal P(\ii)$ by $\mathcal P(-\ii)$, and composes $f_1$ with the positive half turn, giving $f_2$. Hence for arbitrary finite $u$, with $\gamma_0=(P/Q_0)^{\Delta_*}$,
\begin{equation}\label{e:twocaps}
\begin{aligned}
D_{a,1}(u\otimes\Omega_2)&=\gamma_0\ee^{R_-}\mathcal P(\ii)V_a U(f_1)u,\\
D_{1,a}(\Omega_2\otimes u)&=\gamma_0\ee^{R_-}\mathcal P(-\ii)V_a U(f_2)u .
\end{aligned}
\end{equation}
In particular both columns use the same $V_a$.

\section{The three-point tensor on a sphere}\label{s:three}
Use the reference width $P$. The order of the two inputs is $u\in\HH_a,\ v\in\HH_b$, and the output frame is $ba$. All formulas initially refer to joint finite-energy vectors. Write $U(\kappa)$ for the linear germ $z\mapsto\kappa z,\ \kappa=\ii/2$, with argument $\pi/2$. The affine coordinate $Z=\kappa(Y-\ii)$ takes the three centers to $0,1,\infty$. Put
\begin{equation}\label{e:stateY}
\mathcal Y_b(v,1)u=(-1)^{|u||v|}V_{ba}^{-1}
\mathcal P(1/2) U(\kappa)
C_{a,b}(U(\kappa)^{-1}u,U(\kappa)^{-1}v).
\end{equation}
The sign changes input order to field order. The exponential $\mathcal P$ acts at the long end. Since $U(\kappa)\mathcal P(x)=\mathcal P(\kappa x)U(\kappa)$ and $1/2+\kappa\ii=0,\ 1/2-\kappa\ii=1$, \eqref{e:twocaps} gives
\begin{equation}\label{e:Yvac}
\mathcal Y_1(\Omega,1)u=u,\qquad
\mathcal Y_b(v,1)\Omega=\ee^{L_{-1}+\bar L_{-1}}v .
\end{equation}
At other nonzero points use $R(t)=\exp(tL_0+\bar t\bar L_0)$ on the respective legs and
\begin{equation}\label{e:Yscale}
\mathcal Y_b(v,\ee^t)=R(t)\mathcal Y_b(R(-t)v,1)R(-t).
\end{equation}
Positions carry their lifts. The branch reached by a turn is specified by \eqref{e:spaceall}, including the target action. The next estimate supplies the convergence needed for these formulas. We vary the boundary to prove it.

\subsection{Three parametrized discs}
Let $\mathbf F=(F_1,F_2,F_3)$ be maps of the unit disc into a sphere, univalent on neighborhoods of its closure and with pairwise disjoint closed images. For an analytic family we take joint analytic dependence on a neighborhood of the closed discs, locally on the parameter space. Normalize the centers by the unique Möbius map to $\ii,-\ii,\infty$ in this order, and keep the name $F_j$ for the normalized maps. Set
\[
y_1=Y-\ii,\qquad y_2=Y+\ii,\qquad
y_3=1/Y,\qquad g_j=y_j\circ F_j .
\]
On the conjugate space use $L_m^\vee\bar w=\overline{L_m w}$ and $U^\vee(g)\bar w=\overline{U(g^c)w}$, with the conjugate lift. For a homogeneous triple define the complex trilinear functional
\begin{equation}\label{e:tri}
\begin{aligned}
\mathfrak C_0(u,v,\bar w)&=\ip{V_{ba}w}{C_{a,b}(u,v)},\\
\mathfrak C_{\mathbf F}
&=\mathfrak C_0\circ\big(U(g_1)\otimes U(g_2)\otimes U^\vee(g_3)\big).
\end{aligned}
\end{equation}
For $0<r_j\le1$, restriction to the smaller discs $F_j(r_j\,\cdot)$ precomposes this functional by $\bigotimes_j r_j^{A_j}$. Here and below $A_j$ denotes the energy on the indicated leg in its own units. A full change of logarithm acts on that leg by a unitary preserving energy.

\begin{theorem}\label{t:threedisc}
For each such triple there is an $\eta>0$ for which
\begin{equation}\label{e:threeheat}
\sum_{i,j,k}\ee^{2\eta(E_i+E_j+E_k)}
|\mathfrak C_{\mathbf F}(e_i,e_j,\bar e_k)|^2<\infty .
\end{equation}
The $e_i,e_j,e_k$ run over complete orthonormal energy bases, of energies $E_i,E_j,E_k$ on the three legs. The bound and $\eta$ can be chosen locally uniformly in the analytic parameters. Along a finite-dimensional analytic family the coefficients give a real analytic vector in this weighted space, after decreasing $\eta$ if necessary.
\end{theorem}

\subsection{The double cover of an annulus}
First take $0<r<1<R$ and the complement of $r<|1+Y^2|<R$. Its three discs have the parametrizations
\begin{equation}\label{e:threebase}
F_1(t)=\ii\sqrt{1-rt},\qquad F_2(t)=-\ii\sqrt{1-rt},\qquad
F_3(t)=\frac{\sqrt R}{t}\sqrt{1-t^2/R}.
\end{equation}
The roots are positive at $t=0$ before multiplication by the prefactors. Each map extends univalently to a slightly larger disc. For the third this follows by squaring, since opposite nonzero arguments give opposite nonzero images. The first two germs are $f_j(rt)$ of \eqref{e:Ycover}. For the last,
\[
g_3(t)=\frac{t/\sqrt R}{\sqrt{1-t^2/R}},\qquad
U(g_3)=\exp\big((L_2+\bar L_2)/2\big)R^{-A/2}.
\]
Indeed $t(1-t^2)^{-1/2}$ is the time-one flow of $t^3\partial_t/2$. By \eqref{e:capint} its exponential moves to the long output as $\ee^{R_-}$, cancelling $\ee^{-R_-}$ on each finite row. Thus
\begin{equation}\label{e:threeseed}
\begin{aligned}
\mathfrak C_{\mathbf F}(u,v,\bar w)
&=\ip{V_{ba} R^{-A/2} w}{D_{a,b}(r^Au\otimes r^Av)},\\
\|\mathfrak C_{\mathbf F}\|_2^2
&=R^{2\Delta_*}
\|\ee^{-(\log R)A_l}D_{a,b}(r^A\otimes r^A)\|_2^2<\infty .
\end{aligned}
\end{equation}
Here the squared norm on the left is
$\sum_{i,j,k}|\mathfrak C_{\mathbf F}(e_i,e_j,\bar e_k)|^2$. The equality uses surjectivity of $V_{ba}$, including all multiplicities. The bound follows from \eqref{e:Dmatrix} and persists if the three radii are multiplied by $\ee^\delta$ for $\delta<\min(-\log r,\tfrac12\log R)$.

\subsection{The rational stress differential}
Let $\mathsf v$ be a rational vector field with possible poles only at $\ii,-\ii,\infty$. In the local coordinates $y_j$ write its coefficients as $\sum_m v_{jm} y_j^{m+1}$. The stress identity \eqref{e:capward} reads on a finite tensor $\mathbf u$
\begin{equation}\label{e:threevir}
\mathfrak C_0\left(\sum_{j,m}v_{jm} L_m^{(j)}
\mathbf u\right)=0 .
\end{equation}
At infinity $Y^{m+1}\partial_Y=-y_3^{1-m}\partial_{y_3}$. Moving $L'_m$ to the third argument uses $(L'_m)^*=L'_{-m}$ and \eqref{e:capint}. The conjugate space keeps the coefficient complex linear. The same formula holds for the right modes in the conjugate coordinate.

Apply the three coordinate operators in \eqref{e:tri} to $\mathbf u$, obtaining $\mathbf u'$. Consider the three formal series
\[
Q_j(y_j)=\sum_m
\mathfrak C_0(L_m^{(j)}\mathbf u')y_j^{-m-2}.
\]
They are the local expansions of one rational quadratic differential $Q$. To see this, add the finite principal parts at the first two centers, in $Y$ coordinates, then a polynomial to prescribe the poles of order at least four at infinity. With $t=1/Y$ the coefficient there is $t^{-4}Q(1/t)$. The three remaining principal coefficients at infinity are determined by pairing with $1,Y,Y^2$ times $\partial_Y$. Their residues agree by \eqref{e:threevir}. There is no holomorphic quadratic differential on the sphere. For a regular coefficient of order $k\ge0$ of the difference, take a vector field with sole principal part $y_j^{-k-1}\partial_{y_j}$ at the corresponding point. In the finite chart use $(Y-a_j)^{-k-1}\partial_Y$, and at infinity use $-Y^{k+3}\partial_Y$. Equation \eqref{e:threevir} and the residue theorem give zero for this coefficient. This also proves convergence of all three series in their Laurent annuli.

By \eqref{e:covU} the actual disc expansion is
\begin{equation}\label{e:ratstress}
\begin{aligned}
P_j(t)&=\sum_m\mathfrak C_{\mathbf F}(L_m^{(j)}\mathbf u)t^{-m-2}\\
&= F'_j(t)^2 Q(F_j(t))+
\tfrac c{12}\{F_j,t\}\mathfrak C_{\mathbf F}(\mathbf u).
\end{aligned}
\end{equation}
The first term denotes pullback of the quadratic differential, also when a different Möbius chart is used. The second is invariant under that change of chart. Thus $P_j$ extends to a collar across the unit circle. The proof used only matrix elements with finite inputs.

\subsection{Variation of the boundary parameters}\label{s:weld}
Keep the surface $\Sigma$ outside the three open discs fixed. Replace its analytic boundary parameters $\gamma^0_j$ by $\gamma^0_j\circ\beta_{j,s}$, where the $\beta_{j,s}$ are orientation-preserving analytic circle diffeomorphisms starting at the identity. Carry the lifts along the path. Fill with discs along the new parameters, and normalize the resulting sphere by the three centers. Write $F_{j,s}$ for the disc maps and $G_s$ for the map from $\Sigma$ into the normalized sphere. We first take paths real analytic in $s$.

We record the dependence on $s$. Use the filled sphere at $s_0$ as reference. From the reference sphere to the new filling keep the identity on $\Sigma$, and on each reference disc use
\[
t\longmapsto t+\chi(|t|)
\left(\beta_{j,s}^{-1}\circ\beta_{j,s_0}(t)-t\right)
\]
with smooth cutoff one near the boundary and zero off a fixed inner annulus adjoining the boundary. The inverse circle maps are holomorphic on a common collar for $s$ near $s_0$. The map is $C^1$-close to the identity and its Beltrami coefficient is supported in a fixed intermediate annulus. This coefficient is real analytic in $L^\infty$ and has norm less than one. By the normalized measurable mapping theorem and Ahlfors--Bers dependence \cite{AhlforsBers}, the map integrating this coefficient with three fixed centers depends real analytically on $s$. Its complex structure agrees with that of the new filling. Near each center use the integrating map itself in the reference chart. Near each boundary precompose with the relative map $\beta_{j,s_0}^{-1}\circ\beta_{j,s}$. Cauchy estimates on smaller collars give real analytic dependence of all required jets. The same construction gives convergence of those jets for approximation of the boundary parameters on a common complex collar.

Put $\mathfrak C_s=\mathfrak C_{\mathbf F_s}$ and
\begin{equation}\label{e:weldspeed}
\begin{aligned}
X_j(t)&=\dot\beta_{j,s}(t)/\beta_{j,s}'(t)
=\sum_m x_{jm}t^{m+1},\qquad x_{j,-m}=-\bar x_{jm},\\
\eta_j(t)&=\dot F_{j,s}(t)/F'_{j,s}(t)
= (V\circ F_{j,s})(t)/F'_{j,s}(t)+X_j(t),
\qquad V=\dot G_s\circ G_s^{-1}.
\end{aligned}
\end{equation}
The first symmetry follows from reality of $X_j(t)/(\ii t)$ on the circle. The second identity follows by differentiating $F_{j,s}=G_s\circ\gamma_j^0\circ\beta_{j,s}$ there. In fixed center charts $\eta_j$ is holomorphic throughout the disc and vanishes at its center, whereas $V$ is holomorphic on the exterior with its collars.

Suppose first that $X_j$ has finitely many modes. The left derivative from right composition in \eqref{e:germU} is $\sum_j\oint P_j\eta_j\,\dd t/(2\pi\ii)$, since only nonnegative modes occur in $\eta_j$. Subtract the term with $X_j$ in its place. By \eqref{e:ratstress} the contribution of $Q$ to that difference is
\[
\sum_j\oint_{|t|=1} F_{j,s}'(t)
Q(F_{j,s}(t)) V(F_{j,s}(t))\frac{\dd t}{2\pi\ii}
=-\frac{1}{2\pi\ii}\oint_{\partial\Sigma_s} Q V=0 .
\]
Here $\Sigma_s=G_s(\Sigma)$. The integrand is holomorphic on the exterior. The Schwarzian times $\eta_j$ has zero residue. In the other chirality the scalar multiplying the original value is conjugated, while that value is left unchanged. Thus
\begin{equation}\label{e:weldlaw}
\begin{aligned}
\partial_s\mathfrak C_s(\mathbf u)
&=\mathfrak C_s(B_X\mathbf u)+\kappa_s\mathfrak C_s(\mathbf u),\\
B_X&=\sum_{j,m}\big(x_{jm}L_m^{(j)}
+\bar x_{jm}\bar L_m^{(j)}\big),\\
\kappa_s&=-\frac c6\Re\sum_j\oint_{|t|=1}
\{F_{j,s},t\}X_j(t)\frac{\dd t}{2\pi\ii}.
\end{aligned}
\end{equation}
The contours on the disc side run counterclockwise. The third leg uses the conjugate representation of \eqref{e:tri}. By \eqref{e:weldspeed} and the mode adjoints, $B_X$ is skew-symmetric on finite tensors.

\begin{lemma}\label{l:reweld}
If the three-leg coefficients are square summable for one choice of analytic boundary parameters on a fixed $\Sigma$, they are square summable for every such choice. For a path as above their norm changes by $\exp(\int\kappa_s\,\dd s)$.
\end{lemma}
\begin{proof}
For $m\ge1$ let $N_m(E)=\|L_m\id_{\{A=E\}}\|$, with zero for absent energies. If $E\ge m$, taking the adjoint on the block of energy $E-m$ gives
\[
\begin{aligned}
N_m(E)^2&\le N_m(E-m)^2+2m(E-m)+c(m^3-m)/12\\
&\le \lfloor E/m\rfloor(2mE+cm^3/12).
\end{aligned}
\]
For $E<m$ it is zero. The same adjoint identity for $L_{-m}$ costs one more step. Different input energies have orthogonal outputs at fixed $m$, so for all $m\in\Z$
\begin{equation}\label{e:virlinear}
\|L_m\id_{\{A\le E\}}\|
\le C(1+|m|)^2(1+E) .
\end{equation}

On a segment with constant $X$ and frequencies $|m|\le N,\ N\ge1$, every term raises the total energy by at most $N$. For total energy at most $E$,
\[
\|B_X^k\mathbf u\|\le C_X^k\prod_{l=0}^{k-1}(1+E+lN)\|\mathbf u\|.
\]
By the ratio test $\exp(tB_X)\mathbf u$ converges for $|t|<(C_XN)^{-1}$, independently of $E$. For real $t$ the derivative of the squared norm vanishes by pairing the two absolutely convergent differentiated series and using skew-symmetry term by term. Thus it extends to an isometry. If $\mathfrak C_s$ is bounded on the Hilbert tensor product, the derivatives of $\exp(-\int_s^{s+t}\kappa_v\,\dd v)\mathfrak C_{s+t}(\mathbf u)$ at zero are $\mathfrak C_s(B_X^k\mathbf u)$ by \eqref{e:weldlaw}. Hence
\begin{equation}\label{e:weldexp}
\mathfrak C_{s+t}(\mathbf u)=
\exp\left(\int_s^{s+t}\kappa_v\,\dd v\right)
\mathfrak C_s\big(\ee^{tB_X}\mathbf u\big).
\end{equation}
First compare analytic germs for each finite tensor and then use real analytic uniqueness along the common interval. By the Riesz representation theorem, the norm of the functional is the square root of the sum of the squared coefficients. It increases by at most the scalar in \eqref{e:weldexp}. Subdivide each constant segment into finitely many such intervals.

For an arbitrary analytic change of parameter lift the angular map to $\phi(\theta)$, with $\phi(\theta+2\pi)=\phi(\theta)+2\pi$. Take $\phi_s=(1-s)\theta+s\phi(\theta)$. Its derivative on the real line has a uniform positive lower bound, so $v_s=\dot\phi_s/\phi_s'$ is holomorphic on a common strip. More generally along any compact piecewise analytic path this holds after a finite subdivision. Approximate $v_s$ by real trigonometric polynomials constant on time subintervals, including uniform approximation of the first angular derivative on a smaller strip. For the inverse map $\psi_s$ one has
\[
\dot\psi_s=-v_s\circ\psi_s,\qquad
|\Im v_s(\zeta)|\le C|\Im\zeta| .
\]
The second estimate holds uniformly also for the approximants. On a narrower initial strip the solutions stay in the common strip by $|\Im\psi_s|\le\ee^{Cs}|\Im\psi_0|$. Grönwall's inequality gives uniform convergence, and the backward equation gives the same conclusion for the direct maps. The dependence proved in Section~\ref{s:weld} and Cauchy estimates imply convergence of the center jets, the first three boundary derivatives and the integrals of $\kappa_s$. For every finite sum of squares take the limit in the bound from \eqref{e:weldexp}, then take the supremum over these sums. This gives
\[
\|\mathfrak C_{\rm end}\|_2\le
\exp\left(\int_0^1\kappa_s\,\dd s\right)
\|\mathfrak C_{\rm start}\|_2 .
\]
Reversing the path changes the sign of the integral and proves equality.
\end{proof}

\subsection{Reduction to the double cover}
We first prove the unweighted assertion of Theorem~\ref{t:threedisc}. Suppose the third complementary disc is the exterior of the unit circle and the first two are round discs in $\mathbb D$. View these as balls in the Poincaré metric of curvature $-1$. Indeed a disc automorphism sending the hyperbolic midpoint of the two endpoints of a diameter on a radial line to zero makes the circle concentric with the unit circle.

Suppose first that the two hyperbolic radii agree. Move the midpoint of the centers to zero and their geodesic to the real diameter. The discs $D_1,D_2$ then satisfy $D_2=-D_1$ and neither closure contains zero. Put
\[
\Sigma=\mathbb D\setminus(\overline D_1\cup\overline D_2),
\quad q(u)=u^2,\quad W=\mathbb D\setminus q(\overline D_1).
\]
The map $q$ is injective in a neighborhood of each closed inner disc. Its restriction to $\Sigma$ is a double cover of $W$ branched only at zero. Map $W$ conformally to a round annulus, with outer boundary going to outer boundary, and divide by the image of zero. This gives a map $\varphi$ with $\varphi(0)=1$ and image $r<|z|<R,\ r<1<R$. Analytic reflection extends the map and its inverse across the boundaries.

Now $\varphi(u^2)-1$ has a double zero at zero and no other zero. Its winding along each inner boundary is zero since $r<1$, and the winding around a small circle about zero is two. These loops generate the first homology after deleting zero. Hence
\[
Y(u)=\sqrt{\varphi(u^2)-1},\qquad
Y(-u)=-Y(u),\qquad r<|1+Y(u)^2|<R
\]
defines a single-valued coordinate with a simple zero. The sign relation follows near zero and then everywhere. Each fiber of $q$ off zero has two points giving the two opposite values, so $Y$ maps $\Sigma$ biholomorphically to the domain of \eqref{e:threebase}. Choose the sign preserving the order of the two inner boundaries. By \eqref{e:threeseed} and Lemma~\ref{l:reweld}, summability holds for every analytic parametrization of this surface.

For unequal radii $B>b$ let $d>B+b$ be the center distance. Move the smaller center away from the larger along their geodesic by $B-b$. Take balls of radius $B+\epsilon$ about this new center and the unchanged larger center, where $0<2\epsilon<d-B-b$. Then
\[
d+B-b-2(B+\epsilon)=d-B-b-2\epsilon>0,\qquad b+(B-b)<B+\epsilon .
\]
The two new balls are disjoint and strictly contain the old closed balls. Choose Möbius parametrizations of the larger discs. The preimage of each old disc is round. Precompose by a disc automorphism making it concentric, so that the old disc is obtained by restricting the argument to $q_j\mathbb D,\ 0<q_j<1$. Retain the exterior disc. The three centers for these parametrizations do not change under the restrictions. The two factors $q_j^{A_j}$ are contractions. Hence one parametrization of the old domain has finite squared norm, and Lemma~\ref{l:reweld} gives all of them.

For the complement of three arbitrary analytic closed discs, Koebe's circle domain theorem for finitely connected domains \cite{KoebeCircle} gives a circular domain with the specified third component outside. Analytic reflection extends this equivalence to collars. Fill along the transported boundary parameters on the circular domain. The equivalence, extended by the identity on the three parameter discs, is conformal across the analytic seams, so normalization at the three centers recovers exactly the original three maps. This proves the unweighted assertion.

\subsection{A common positive margin}
\begin{lemma}\label{l:germheat}
Let $\theta\in\mathbb R,\ b>0,\ R>\ee^{-\theta}$. Suppose $f(0)=0$ and $\epsilon=\sup_{|x|\le R}|f(x)-x|$ is sufficiently small, with $f$ holomorphic near this disc. Take the lift near the identity. For $P_E=\id_{\{A=E\}}$ and either sign,
\begin{equation}\label{e:germheat}
\big\|\ee^{\theta A}U(f)^{\pm1}\ee^{-(\theta+b)A}P_E\big\|_1
\le (\rk P_E)\exp\{C\epsilon(1+E)-bE\}.
\end{equation}
The resulting sum over $E$ is analytic in trace norm, also for independent holomorphic families of the two chiral germs near the identity.
\end{lemma}
\begin{proof}
Fix $\ee^{-\theta}<r<R$. On $f_s=\id+s(f-\id),\ 0\le s\le1$, Cauchy's estimate gives $|f_s'-1|<1/2$ on the disc of radius $(r+R)/2$. Its image contains the disc of radius $r$ by Rouché's theorem. For the first chirality write
\[
\begin{aligned}
\dot f_s\circ f_s^{-1}&=\sum_{m\ge0}v_m x^{m+1},
& |v_m|&\le\epsilon r^{-m-1},\\
\partial_s U_+(f_s)&=\sum_{m\ge0}v_m L_m U_+(f_s),
& \ee^{\theta A}L_m\ee^{-\theta A}&=\ee^{-m\theta}L_m .
\end{aligned}
\]
On $A\le E$ both chiralities preserve this subspace. By \eqref{e:virlinear} the sum of the two conjugated generators has norm at most
\[
\frac{2C\epsilon}r(1+E)
\sum_{m\ge0}(1+m)^2(\ee^{-\theta}/r)^m\le C_{\theta,r}\epsilon(1+E).
\]
Integrate the finite-dimensional equation forward or backward, then multiply the input block by $\ee^{-bE}$. This gives \eqref{e:germheat}. For $C_{\theta,r}\epsilon<b/2$ the holomorphic blocks sum normally by $\sum_E(\rk P_E)\ee^{-bE/2}<\infty$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:threedisc}]
Choose $\delta>0$ so that the three maps remain univalent with disjoint closed images for $|t|\le\ee^{3\delta}$. Put $F_j^\delta(t)=F_j(\ee^\delta t)$. Applying the unweighted result to $\mathbf F^\delta$ gives \eqref{e:threeheat} for $\mathbf F$ with $\eta=\delta$.

Normalize a nearby triple $\widetilde{\mathbf F}$ at the same centers. The maps $p_j=F_j^{-1}\circ\widetilde F_j$ are defined near $|t|\le\ee^{2\delta}$, fix zero and approach the identity there. Put $\eta=\delta/2$. On each leg the operator required for comparison with $\mathbf F^\delta$ is
\begin{equation}\label{e:Uopp}
B_j=U(\ee^{-\delta}p_j)\ee^{\eta A}
=\left(\ee^{-\delta A}U(p_j)\ee^{\delta A}\right)
\ee^{-(\delta-\eta)A},
\end{equation}
using the dual action on the third leg. Apply Lemma~\ref{l:germheat} with $\theta=-\delta,\ b=\delta-\eta,\ R=\ee^{2\delta}$. Here each mode acquires the factor $\ee^{m\delta}$, absorbed by the larger disc. Composition gives
\[
\mathfrak C_{\widetilde{\mathbf F}}\circ
\bigotimes_j\ee^{\eta A_j}
=\mathfrak C_{\mathbf F^\delta}\circ\bigotimes_j B_j .
\]
The right side is a locally bounded analytic functional on the Hilbert tensor product. This proves the weighted statement.
\end{proof}

\begin{corollary}\label{c:Yheat}
For every finite $v$ and $p,q>0$, $\ee^{-pA}\mathcal Y_b(v,1)\ee^{-qA}$ is trace class.
\end{corollary}
\begin{proof}
In the $Z$-coordinate use the three discs
\[
q_1 t,\qquad 1+q_2 t,\qquad 1/(q_3 t),\qquad
q_1=q_3=\ee^{-\epsilon},\qquad q_2=(1-\ee^{-\epsilon})/2 .
\]
Their closures are disjoint since $q_1+q_2<1$, $1+q_2<1/q_3$. The centered germs in $Y$ are $q_j t/\kappa$ for $j=1,2$, and $\kappa q_3 t/(1-q_3t/2)$ for $j=3$. The latter is dilation by $q_3$, followed by the flow of $t^2\partial_t/2$, then dilation by $\kappa$. Moving the dual action to the output gives $\mathcal P(1/2)U(\kappa)$. By \eqref{e:stateY},
\[
\mathfrak C_{\mathbf F}(u,v,\bar w)=
(-1)^{|u||v|}\ip{q_3^Aw}{\mathcal Y_b(q_2^Av,1)q_1^Au}.
\]
Choose $0<\epsilon<\min(p,q)$. Contract against $q_2^{-A}v$, which is finite, and use \eqref{e:threeheat}. The middle operator with heat $\epsilon$ on each side is Hilbert--Schmidt. Multiplying by the two remaining heat operators gives the asserted trace norm bound.
\end{proof}

\section{Recovering the field from a short cut}\label{s:cutfield}
We next compare \eqref{e:stateY} with two measured joins. This comparison will allow us to use distinct orders of cuts for products of fields. Let $d=ba$, take $\Re\sigma>0$, and put $k=\ee^{-\sigma/2}$. The operator $R_l(-\sigma)$ uses the two zero modes of \eqref{e:longmodes}. Define
\begin{equation}\label{e:cutsigma}
\begin{aligned}
c(\sigma)&=(2\sinh(\sigma/2))^{2h_*}
(2\sinh(\bar\sigma/2))^{2h_*},\\
\ip{w}{B_\sigma(v)u}
&=(-1)^{|u||v|} c(\sigma)
\ip{D_{d,1}(w\otimes\Omega)}
{R_l(-\sigma) D_{a,b}(u\otimes v)} .
\end{aligned}
\end{equation}
Use the lift from positive real $\sigma$. Split the middle heat interval in two in this pairing. By \eqref{e:Dmatrix}, after supplying any fixed positive heat on the external legs the two sides are Hilbert--Schmidt. A finite external block permits removal of those factors.

\subsection{Moving the two centers}
The following finite-energy calculation allows descendants at all three ends. Write $\varepsilon=(-1)^{|u||v|}$, $\delta=y_2-y_1$. Along the lift starting at $y_1=\ii,y_2=-\ii,\ \arg\delta=-\pi/2$ set
\[
\mathcal C_{y_1,y_2}(u,v)
=\varepsilon\mathcal P(y_1)U(\delta)V_d
\mathcal Y_b(U(\delta)^{-1}v,1)\,U(\delta)^{-1}u .
\]
Here $\mathcal C_{\ii,-\ii}=C_{a,b}$ by \eqref{e:stateY}, since $(-2\ii)\kappa=1$. On fixed rows the translation truncates. Complexify the two chiral variables independently and hold the second fixed. For a polynomial $p$ put
\[
L'(p)=\sum_{j\ge-1}[Y^{j+1}]p\,L'_j,\qquad
l_y(p)=\sum_{j\ge-1}\frac{p^{(j+1)}(y)}{(j+1)!}L_j .
\]
Pulling back by $Y=y_1+\delta x$ gives the coefficient $p(y_1+\delta x)/\delta$. The factors $\delta^j$ cancel the dilations at the two inputs in \eqref{e:capward}. Thus, writing $\mathcal C=\mathcal C_{y_1,y_2}$,
\[
L'(p)\mathcal C(u,v)
=\mathcal C(l_{y_1}(p)u,v)+\mathcal C(u,l_{y_2}(p)v).
\]
Differentiating first in the common displacement and then in $\delta$ at fixed $y_1$, and using this identity with $p=1,Y-y_1$, gives
\[
\begin{aligned}
(\partial_1+\partial_2)\mathcal C&=L'_{-1}\mathcal C,\\
\delta\partial_2\mathcal C(u,v)
&=(L'_0-y_1L'_{-1})\mathcal C(u,v)
-\mathcal C(L_0u,v)-\mathcal C(u,L_0v)\\
&=\delta\,\mathcal C(u,L_{-1}v),\qquad
\partial_1\mathcal C(u,v)=\mathcal C(L_{-1}u,v).
\end{aligned}
\]
Let $\dot F_t=p\circ F_t,\ F_0(Y)=Y,\ y_i(t)=F_t(y_i)$, and $F_{t;i}(x)=F_t(y_i+x)-F_t(y_i)$. In the local coordinate the velocity is $p(y_i(t)+x)-p(y_i(t))$. Hence
\[
\partial_t U_+(F_{t;i})=
\big(l_{y_i(t)}(p)-p(y_i(t))L_{-1}\big)U_+(F_{t;i}).
\]
The two subtracted terms are supplied by the derivatives of the centers. Matching successive coefficients in $t$ now yields
\begin{equation}\label{e:centerflow}
\begin{aligned}
\ee^{tL'(p)}\mathcal C(u,v)
&=\mathcal C_{y_1(t),y_2(t)}
\big(U_+(F_{t;1})u,U_+(F_{t;2})v\big),\\
p=Y^3/2&:\quad F_t(Y)=\Phi_t(Y)=Y/\sqrt{1-tY^2},\\
p=Y^2&:\quad F_t(Y)=H_t(Y)=Y/(1-tY).
\end{aligned}
\end{equation}
At order $m$, a row of energy $E$ reads only energies $\le E+m(\deg p-1)$ for the indicated flows. For $v=\Omega$ the second germ fixes the vacuum. In particular the formula applies to $\mathcal P(y_1)V_a u$ by \eqref{e:Yvac}.

\subsection{The three germs of the two-tip piece}
Write $u_0=U(f_1)u,\ v_0=U(f_2)v,\ w_0=U(f_1)w$ with the germs of \eqref{e:Ycover}. By \eqref{e:capC} and \eqref{e:twocaps} the early and late columns of \eqref{e:cutsigma} are respectively
\[
X=\ee^{R_-}\mathcal C_{\ii,-\ii}(u_0,v_0),\qquad
Z=\ee^{R_-}\mathcal P(\ii)V_d w_0 .
\]
In the first chirality put $\rho=\sqrt{1-k^2},\ b_0=k^2/\rho^2,\ s_0=k/\rho^2,\ N(k)=s_0^{-2h_*}$. The shift by $h_*$ in $K_0$ cancels the first factor of $c(\sigma)$. Indeed by \eqref{e:capgauss}
\[
N(k)\ee^{K_-} k^{2K_0}\ee^{K_+}
=\ee^{b_0 K_+}N(k)s_0^{2K_0}\ee^{b_0K_-}
=\ee^{b_0 K_+}s_0^{L'_0}\ee^{b_0K_-}.
\]
Use the bilinear pairing $[\bar w,u]=\ip{w}{u}$ on the conjugate space times the original space. With $\widehat L_j\bar w=\overline{L_j w}$,
\[
[\eta,L'_m X]=[\widehat L'_{-m}\eta,X],\qquad
\overline{U_+(f)w}=\widehat U_+(f^c)\bar w .
\]
Thus the original late column conjugates $\ii$ to $-\ii$, while transposing the modes preserves $k$. Apply \eqref{e:centerflow} with one vacuum on that side. For $P_k(x)=\sqrt{(1-x)/(1-k^2x)}$, $P_k(0)=1$,
\[
\begin{aligned}
M(x)&=\Phi_{b_0}(-\ii\sqrt{1-x})+\ii\rho
=\ii\rho(1-P_k(x)),\\
\ee^{b_0\widehat K_-}\ee^{-\ii\widehat L'_{-1}}
\widehat V_d\widehat U_+(f_1^c)\bar w
&=\ee^{-\ii\rho\widehat L'_{-1}}\widehat V_d\widehat U_+(M)\bar w,\\
\ee^{-\ii\rho L'_1}s_0^{L'_0}
&=s_0^{L'_0}\ee^{t_0 L'_1},\qquad t_0=-\ii k/\rho .
\end{aligned}
\]
Consequently the action on the early column is $s_0^{L'_0}\ee^{t_0 L'_1}\ee^{b_0K_-}$. The parameters $t_0=O(k),\ b_0=O(k^2)$ permit the two successive substitutions in \eqref{e:centerflow} on every finite row at each order. Before the last dilation the centers and input coordinates have become
\[
\begin{aligned}
Z_\pm(x)&=H_{t_0}\circ\Phi_{b_0}(\pm\ii\sqrt{1-x})
=\frac{\pm\ii\rho P_k(x)}{1\mp kP_k(x)},\\
z_1&=Z_+(0),\quad z_2=Z_-(0),\quad
\delta_0=z_2-z_1=-2\ii/\rho,\\
A_0&=s_0 z_1=\frac{\ii k}{\rho(1-k)},\qquad
d_0=s_0\delta_0=-2\ii k/\rho^3 .
\end{aligned}
\]
Return to $0,1$ by the definition of $\mathcal C$. Its sign cancels $\varepsilon$. The remaining output factor $\ee^{A_0L'_{-1}}d_0^{L'_0}V_d$ acts on the dual row, by unitarity and mode intertwining, as $d_0^{\widehat L_0}\ee^{A_0\widehat L_1}\widehat U_+(M)$ including its existing germ. Thus
\begin{equation}\label{e:cutgerms}
\begin{aligned}
f_\sigma(x)&=(Z_+(x)-z_1)/\delta_0
=\tfrac{1+k}2\,\frac{1-P_k(x)}{1-kP_k(x)},\\
g_\sigma(x)&=(Z_-(x)-z_2)/\delta_0
=-\tfrac{1-k}2\,\frac{1-P_k(x)}{1+kP_k(x)},\\
h_\sigma(x)&=\frac{d_0 M(x)}{1-A_0 M(x)}
=\tfrac{2k}{1+k}\,\frac{1-P_k(x)}{1-kP_k(x)} .
\end{aligned}
\end{equation}
Here $1-A_0M=(1-kP_k)/(1-k)$. For $0<k<1$ the two flows have positive derivatives at the moving centers. Subtracting $\arg\delta_0=-\pi/2$ from $-\pi/2,\pi/2$ gives $0,\pi$. At the late end the arguments of $d_0,M'(0)$ cancel. Consequently
\[
f_\sigma'(0)=(1+k)^2/4,\qquad
g_\sigma'(0)=\ee^{\ii\pi}(1-k)^2/4,\qquad h_\sigma'(0)=k .
\]
For the second chirality replace $\ii,k$ by $-\ii,\tilde k$ throughout. On setting $\tilde k=\bar k$ the dual action gives the identity
\begin{equation}\label{e:cutgermid}
B_\sigma(v)=U(h_{\bar\sigma})^*
\mathcal Y_b(U(g_\sigma)v,1)\,U(f_\sigma).
\end{equation}

To justify evaluation of the series take $w$ of joint weight $(r,\tilde r)$. Write $\alpha,\tilde\alpha$ for the fractional parts of these weights. Only the late column $Z$ is needed to restrict the common spectrum. By its construction it is supported on $(r+\Z,\tilde r+\Z)$ in the nonnegative quadrant. Write $\Pi_{mn}$ for the long joint block of weights $(\alpha+m,\tilde\alpha+n)$ and $d_{mn}=\ip{\Pi_{mn} Z}{\Pi_{mn} X}$. For every $0<q_0<1$,
\[
\begin{aligned}
\frac{\ip{w}{B_\sigma(v)u}}{k^\alpha\tilde k^{\tilde\alpha}}
&=\varepsilon(1-k^2)^{2h_*}(1-\tilde k^2)^{2h_*}
\sum_{m,n\ge0}d_{mn} k^m\tilde k^n ,\\
\sum_{m,n\ge0}|d_{mn}|q_0^{m+n}
&\le q_0^{-\alpha-\tilde\alpha}
\|q_0^{A'/2}Z\|\,\|q_0^{A'/2}X\|<\infty .
\end{aligned}
\]
The last inequality uses \eqref{e:Dmatrix}. On the other side $\widehat U_+(h)=k^{\widehat L_0}\widehat U_+(h/k)$. After removing $k^\alpha$ only nonnegative integral powers remain on the finite dual row. The jets of $h/k,f,g$ and the lifted logarithms of their derivatives are holomorphic for $|k|<1$, and likewise on the other side. Thus agreement at each bidegree proves \eqref{e:cutgermid} on the bidisc with the specified lifts. In particular, for primaries of left weights $p,q,r$ and corresponding right weights,
\begin{equation}\label{e:cutp}
\begin{aligned}
a_{pqr}(k)&=k^r\left(\frac{1+k}{2}\right)^{2p}
\left(\frac{1-k}{2}\right)^{2q}\ee^{\ii\pi q},\\
\ip{w}{B_\sigma(v)u}
&=a_{pqr}(k)\overline{a_{\tilde p\tilde q\tilde r}(k)}
\ip{w}{\mathcal Y_b(v,1)u}.
\end{aligned}
\end{equation}

\subsection{The limit in trace norm}
Put $\lambda_\sigma=(1-k)^2/4$. In \eqref{e:cutgerms} use
$1-P_k^2=(1-k^2)x/(1-k^2x)$ and $1-k^2P_k^2=(1-k^2)/(1-k^2x)$. Rationalizing the three fractions gives
\begin{equation}\label{e:cutgermlim}
\begin{aligned}
f_\sigma(x)&=\tfrac{1+k}2\,x\,\frac{1+kP_k(x)}{1+P_k(x)},\\
h_\sigma(x)&=\tfrac{2k}{1+k}\,x\,\frac{1+kP_k(x)}{1+P_k(x)},\\
-g_\sigma(x)/\lambda_\sigma
&=\frac{2(1+k)x}{(1-k^2x)(1+P_k(x))(1+kP_k(x))}.
\end{aligned}
\end{equation}
On every $|x|\le r<1$ the three right sides are analytic near $k=1$, with limits $x,x,x/(1-x)$. Cancel the complete middle germ and align the late end with the early one by setting
\begin{equation}\label{e:Zcut}
Z_\sigma(v)=R(\sigma)B_\sigma(U(g_\sigma)^{-1}v).
\end{equation}
On a fixed finite window the inverse of the normalized last germ acts by a bounded triangular matrix near zero. The inverse dilation costs at most $C|\sigma|^{-2E_{\max}}$ on a bounded interval of arguments. In \eqref{e:cutgermid} this inverse cancels before any limit.

One can detect the quadratic term of the inverse on an actual pair of states. For real $s>0$ let $a=(1+k)^2/4,\ \lambda=(1-k)^2/4,\ j=n^{-1/2}J_{-1}\Omega,\ v=L_{-1}j$. By \eqref{e:fullN}, $j$ is a unit primary, $L_1 v=2j,\ L_m v=0$ for $m\ge2$. Equation \eqref{e:cutgerms} yields
\[
\begin{aligned}
g_s(x)&=-\lambda(x+a x^2+O(x^3)),\quad U(g_s)j=-\lambda j,\\
U(g_s)v&=\lambda^2 v-2a\lambda j,\qquad
U(g_s)^{-1}v=\lambda^{-2}(v-2aj).
\end{aligned}
\]
Since $U(h_s)j=kj$, \eqref{e:Yvac} and $\ee^s=k^{-2}$ give
\begin{equation}\label{e:germtest}
\ip{j}{R(s)B_s(\lambda^{-2}(v-c_sj))\Omega}
=\frac{c_s-2a}{k\lambda}.
\end{equation}
This is $-32s^{-2}+O(s^{-1})$ for $c_s=0$, $16s^{-1}+O(1)$ for $c_s=2$, and zero for every $s>0$ for the inverse in \eqref{e:Zcut}.

\begin{proposition}\label{p:shortY}
For each finite $v$ and $p,q>0$, after heating on both sides $Z_\sigma(v)$ extends real analytically to zero and
\begin{equation}\label{e:shortY}
\|\ee^{-pA}(Z_\sigma(v)-\mathcal Y_b(v,1))\ee^{-qA}\|_1
\le C_{p,q,v}|\sigma| .
\end{equation}
The left and right parameters admit independent complexification near zero. Products at strictly ordered times converge with arbitrary positive outer margins.
\end{proposition}
\begin{proof}
Take $0<2\delta<\min(p,q)$ and $\ee^{-\delta}<R<1$. By \eqref{e:cutgermlim} both $f_\sigma,h_\sigma$ differ from the identity by $O_R(|\sigma|)$ on this disc. Apply Lemma~\ref{l:germheat} with $\theta=\delta$ and $b=q-\delta,\ p/2-\delta$, respectively. The factor $\ee^{-m\delta}$ permits $R<1$. By \eqref{e:cutgermid},
\[
\begin{aligned}
\ee^{-pA} Z_\sigma(v)\ee^{-qA}
={}&\left(\ee^{\delta A}U(h_{\bar\sigma})R(\sigma)^*
\ee^{-pA}\right)^*
\left(\ee^{-\delta A}\mathcal Y_b(v,1)\ee^{-\delta A}\right)\\
&\hspace{20mm}\cdot\left(\ee^{\delta A}U(f_\sigma)\ee^{-qA}\right).
\end{aligned}
\]
Reserve part of $p$ for $R(\sigma)^*$. Corollary~\ref{c:Yheat} handles the middle factor. The outer factors are analytic in trace norm with the conjugate parameters on the adjoint side interchanged. Evaluation at zero gives the field with the prescribed end lengths. The analytic estimate on a smaller neighborhood gives \eqref{e:shortY}. Splitting each positive interval between its two adjacent fields now proves convergence and local analyticity for every fixed strictly ordered product.
\end{proof}

\section{Changing time order with four branch points}\label{s:four}
We compare two strict orders in the same space of heated matrices. The continuation is made on a single real analytic path. The intermediate part of the path need not carry an ordered product. We first track the frames in the two orders in \eqref{e:twopaths}, then identify the matrices at the two ends of the path in \eqref{e:twostrict}.

\subsection{Frames and two strict orders}
Use $w=t+\ii\theta,\ \theta=-\ell x,\ S=L_0-\bar L_0$. Choose two disjoint angular intervals $I_1,I_2$ in increasing order away from the reference cut. The base sheet is $0$ and the auxiliary sheets are $1,2$. Inside $I_j$ an arc exchanges only $0,j$. Denote the base input frame by $a_0$, the input and output frames on auxiliary leg $j$ by $b_j,d_j$, and put $c_j=d_j^{-1}b_j$. If the incoming base frame at the arc is $a$, join by $D_{a,b_j}$ and split by $D_{c_ja,d_j}^*$. These have the same internal frame since $d_j c_j a=b_j a$. The identity $k^{-1}\operatorname{diag}(1,g)k=\operatorname{diag}(g,1)$ transports the local change to the base sheet.

Keep the frame on the $2\pi$ side when transporting to the reference cut. Along each band use the ordered product of the base cuts encountered later in angle, with later factors on the left. This acts simultaneously on the two auxiliary end vectors of that band. In order $12$ both products are the identity. In order $21$ the second band is encountered first in time and leaves $c_2$ beyond the first band. Thus
\begin{equation}\label{e:twopaths}
\begin{aligned}
12&\colon a_0\ \longmapsto\ c_1 a_0\ \longmapsto\ c_2 c_1 a_0,\\
21&\colon a_0\ \longmapsto\ c_2 a_0\ \longmapsto\
(c_2c_1c_2^{-1})c_2a_0=c_2c_1a_0 .
\end{aligned}
\end{equation}
Transport the auxiliary frames back on their external ends. Both matrices $X^{12}$ and $X^{21}$ therefore go from $(a_0,b_1,b_2)$ to $(c_2c_1a_0,d_1,d_2)$, in sheet order with graded permutations. At either strict order at most one pair is joined at a time. Its conformal generator changes from $A_0+A_j$ to $A'/2+2h_*$. By \eqref{e:AsAl} the shift from the sum of the relative generators to the absolute one is $-3c/12$ in all intervals. It only contributes a constant at fixed total length.

Write $R_{\bf a}(w)=\exp((\Re w)A_{\bf a}+\ii(\Im w)S_{\bf a})$, summing the generators on the active circles, with half the long spin on a joined pair. Each elementary matrix at $W$ is its zero-position value conjugated as $R_{\rm out}(W)D R_{\rm in}(-W)$, or with the splitting matrix in its place. The unused circle is carried through by the identity. Products $X^o(W)$ are written with the two external propagators removed on finite blocks. For estimates put
\[
\mathsf X^o(W)=\ee^{-\lambda_+ A_+}X^o(W)
\ee^{-\lambda_- A_-},
\qquad \lambda_\pm>0 ,
\]
where $A_+,A_-$ here denote the total outgoing and incoming energies, respectively. Use $S_+,S_-$ for their spins. Choose the positions near time zero so both exterior collars are strictly positive. The following estimates apply for any such fixed end margins by working first on a shorter strip.

\subsection{A single fractional linear motion}
Fix $\theta_i$ in the interior of $I_i$, set $z_i^0=\ee^{\ii\theta_i}$, and use a real parameter $t$ for the motion
\begin{equation}\label{e:phimove}
h=\frac{2}{z_1^0-z_2^0},\qquad
\phi_t(w)=w-\log(1-th\ee^w),\qquad
\partial_t\phi_t=h\ee^{\phi_t},\qquad
\phi_t^{-1}=\phi_{-t}.
\end{equation}
The logarithm starts at zero. Since $|z_1^0|=|z_2^0|=1$, $\Re(hz_1^0)=-\Re(hz_2^0)=1$. For $a>0$ small define
\[
\begin{aligned}
D_a&=\{(w_1',w_2'):\ |\Re w_i'|<4a,\quad
|\Im w_i'-\theta_i|<4a\},\\
D_a^\pm&=\{(w_1',w_2')\in D_a:\ \pm\Re(w_2'-w_1')>5a\},\\
w_i&=\phi_{-8a}(w_i'),\qquad
W_{i,k}=w_i+(k-e_i)(s+\ii y),\qquad e_i,k\in\{0,1\}.
\end{aligned}
\]
The choice $e_i=0$ centers at the earlier tip and $e_i=1$ at the later one. For every target in $D_a$,
\[
\Re(w_2-w_1)=\Re(w'_2-w'_1)+16a+O(a^2)>7a .
\]

Choose first a fixed small $\eta>0$ and then $a$ sufficiently small. Take $a<s<3a/2$, $0\le y\le2\eta$. For $0\le t\le8a$, $|\phi_t'-1|\le C a$ on both bands near the chosen centers. The change in displacement from a center is at most $Ca(3a/2+2\eta)<a/4$. Hence at both ends of the path the time separation within a pair is at least $3a/4$. For targets in $D_a^\pm$ the gap between the two pairs at the final end is at least
\[
5a-2(3a/2+a/4)>a.
\]
Thus the initial order is $12$, while the final one is $12$ on $D_a^+$ and $21$ on $D_a^-$. In the first case it stays strict throughout, since the center gap along the motion is $\Re(w'_2-w'_1)+2(8a-t)+O(a^2)$. We now treat the second case.

\subsection{A common pairing after rotation}
For a target in $D_a^-$ we may take the length of the heated strip to be $\ell L^{-h_0}$, with $h_0$ a fixed large integer, by adjoining unused heat later. The strip contains the time-zero line with a fixed margin on either side. For $t$ near $0$ or $8a$, write
\[
\begin{aligned}
X_i(t)&=\mathsf X^{o_i}\big(\phi_t(W)\big),&
(t_1,o_1)&=(0,12),\quad(t_2,o_2)=(8a,21),\\
\|Y\|_\delta&=\|\ee^{\delta A_+}Y\ee^{\delta A_-}\|_2,&
\mathcal R_r Y&=\ee^{\ii r S_+}Y\ee^{-\ii rS_-}.
\end{aligned}
\]
By strict separation, $X_i$ is real analytic near $t_i$ for the norm $\|\cdot\|_\delta$. Reserve $\delta>0$ independent of $a$ on each exterior interval, and $a/16$ for each incident matrix on each interior gap. Then $|S|\le A$ absorbs small complex shifts there.

Choose $b>0$ fixed with $2b<\eta/4$ and $4b<\delta$. Keep $y$ near $\eta$ and $a$ so small that the angular errors relative to the centers $\theta_i+(k-e_i)\eta$ are less than $b/8$. Translate the entire reflected piece by an admissible $r\in[b,2b]$ along all external legs. For any two real starting parameters $t',t$ in their respective strict end intervals, denote the closed pairing by
\begin{equation}\label{e:mixedgram}
\ip{\mathcal R_r X_i(t')}{X_j(t)}_2=k_r(t',t),
\qquad i,j\in\{1,2\}.
\end{equation}
We show that the right side is a single function for all four pairs. In the joining of the outer ends the two shifts compensate after the reflected coordinates are translated. Carry the parallel transports across all vertical cuts. Remove the original seams by \eqref{e:branchremove} and rotate the closed rectangle, reading increasing angle as time. In each band the four times, relative to its first reference point, are
\[
0,\quad r,\quad\eta,\quad\eta+r
\quad\text{up to errors smaller than }b/8 .
\]
Outside both bands a transverse loop traverses the piece and the mirror on the same sheet at displacement zero. The small displacement can be removed there without crossing a tip, so its sheet permutation is still the identity. Inside $I_j$ each change is the transposition $\tau_j=(0,j)$. The successive permutations are
\begin{equation}\label{e:rotperms}
1,\quad\tau_j,\quad1,\quad\tau_j,\quad1 .
\end{equation}

Thus the two possible widths after rotation are $2PL^{-h_0}$ and $4PL^{-h_0}$, with a common refinement by $h_0$ levels if needed. For a cycle $C$ of length $l_C=1,2$, write $u_C$ for its ordered transport relative to the base signs. The frame relative to a single NS circle is $\pi_f^{l_C-1}u_C$, since the traversal has $l_C$ base signs. These transports need not be trivial. The unused sheet is an ordinary through cylinder. The join or split of the remaining pair uses \eqref{e:tipnormfinal}, also when its root came from the mirror. The tip normalization factors are preserved with their positions. No new normalization is chosen for a transverse cut.

The order \eqref{e:rotperms} and the exterior paths of \eqref{e:twopaths} stay fixed as the original times pass through equality. These times change only the angular positions in the rotated rectangle. For $0\le t',t\le8a$ the changes in the original angles are $O(a+|y-\eta|)<b/8$. Hence the rotated time gaps stay positive. By \eqref{e:Dmatrix} the rotated product defines a single real analytic $k_r$ on a neighborhood of the parameter square. To obtain \eqref{e:mixedgram} first approximate all tip positions in the two diagrams independently by admissible coordinates in circumference units. Keep the open strict inequalities and the chosen lifts. Both readings are continuous by the reserved heat lengths. Substitute $\phi_{t'}(W),\phi_t(W)$ only after taking this limit. The motion need not preserve the grid.

\subsection{The mode equation along the motion}
Put $T_t=\exp(t h L_1+t\bar h\bar L_1)$ and let a hat denote the tensor product on the three corresponding ends. On the initial strict domain, moving one mode across the four tips gives
\[
L_m^{\rm out}X-X L_m^{\rm in}
=\sum_{i,k}\ee^{mW_{i,k}}(\partial_{W_{i,k}}+m h_*)X,\qquad m=0,1 ,
\]
where each external mode is the sum of the three modes. At a join use \eqref{e:tipmode} and at a split its negative-index adjoint. The unused mode passes through the third cylinder, and neighboring terms cancel on each intermediate space. All intermediate sums converge after using part of the strict heat gap in \eqref{e:virlinear}. The other chirality has the conjugate equation. Since $\partial_t\log\phi_t'(W)=h\ee^{\phi_t(W)}$, comparison of derivatives at zero gives
\begin{equation}\label{e:tipmove}
\begin{aligned}
J_t(W)&=\prod_{i,k}|1-th\ee^{W_{i,k}}|^{-2h_*},\\
J_t(W) X^{12}(\phi_t(W))
&=\widehat T_{t,{\rm out}} X^{12}(W)
\widehat T_{t,{\rm in}}^{-1}.
\end{aligned}
\end{equation}
Initially \eqref{e:tipmove} holds near zero. Take $\xi_\pm=\lambda_\pm-\delta$ and reserve $0<\epsilon<\min\xi_\pm$ from the two external lengths. The factors at the ends of the shortened matrix are
\[
\ee^{-\xi_+ A_+}\widehat T_{t,{\rm out}}\ee^{(\xi_+-\epsilon) A_+},
\qquad
\ee^{(\xi_--\epsilon) A_-}\widehat T_{t,{\rm in}}^{-1}\ee^{-\xi_- A_-}.
\]
Apply Lemma~\ref{l:germheat} to $x/(1-thx)$ on each leg, with $b=\epsilon$ and $\theta=-\xi_+,\ \xi_--\epsilon$, respectively. For $R>\ee^{\xi_+}$, $|th|R<1/2$, the deviation from the identity is at most $2|th|R^2$. The matrix between these two analytic factors is Hilbert--Schmidt. Thus
\[
\mathsf M(t)=J_t(W)^{-1}\ee^{-\lambda_+ A_+}
\widehat T_{t,{\rm out}} X^{12}(W)
\widehat T_{t,{\rm in}}^{-1}\ee^{-\lambda_- A_-}
\]
is real analytic in the norm $\|\cdot\|_\delta$ on an interval about zero of size independent of the inner heat gaps. Indeed $J_t(W)\ne0$ there by \eqref{e:phimove}, and the two end estimates depend only on the exterior lengths and $h$. Take $8a$ inside this interval. By \eqref{e:tipmove}, $\mathsf M(t)=X_1(t)$ near zero.

\subsection{Identifying the other order}
On $D_a^-$ set $T=8a,\ Z=X_2(T)$ and take $y$ near $\eta$. For every admissible $r$ above, \eqref{e:mixedgram} gives, for $v,w$ near zero,
\[
\begin{array}{ll}
\ip{\mathcal R_r\mathsf M(v)}{\mathsf M(w)}_2=k_r(v,w),&
\ip{\mathcal R_r\mathsf M(v)}{Z}_2=k_r(v,T),\\
\ip{\mathcal R_r Z}{\mathsf M(w)}_2=k_r(T,w),&
\ip{\mathcal R_r Z}{Z}_2=k_r(T,T).
\end{array}
\]
Continue the first three identities along the real intervals to $v=w=T$. All four pairings are now equal. For $Y=\mathsf M(T)-Z$ this gives
\[
0=\ip{\mathcal R_r Y}{Y}_2
=\sum_{u,v}\ee^{-\ii r(S_u-S_v)}|Y_{uv}|^2 .
\]
The sum of absolute values is bounded by $\|Y\|_\delta^2$ for $|\Im r|<2\delta$, since $|S_\pm|\le A_\pm$. Uniqueness from the dense set in $[b,2b]$ gives $\|Y\|_2^2=0$ at $r=0$. Thus the continued matrix equals the actual order $21$.

At both endpoints strict separation persists over $0\le y\le\eta$, so real analytic uniqueness gives the equality at $y=0$. There the change of each internal displacement is at most $Ca s$. Both endpoints stay strict for $0<s<3a/2$, and we continue throughout this interval. For $D_a^+$ use the strict motion directly. We obtain at $y=0$
\begin{equation}\label{e:twostrict}
J_{8a}(W) X^o(\phi_{8a}(W))
=\widehat T_{8a,{\rm out}}X^{12}(W)
\widehat T_{8a,{\rm in}}^{-1},
\qquad o=\begin{cases}
12&\text{on } D_a^+,\\
21&\text{on } D_a^- .
\end{cases}
\end{equation}
The right side is analytic on the entire target box with the same $8ah$. We next take the limit on the auxiliary legs.

\subsection{The early auxiliary vector}
For one band omit its index and set $\beta=8ah,\ T=T_{8a},\ w'=\phi_{8a}(w)$. Use the same lifts as in \eqref{e:cutgerms}. Let $J_i$ denote this band's factor in $J_{8a}$. For $e_i=0$ the change of local base coordinate at the early point is
\[
B=\beta\ee^w,\quad m(x)=\frac{(1-B)x}{1-Bx},\quad
\sigma=\log m(\ee^s),\quad k=\ee^{-s/2},\quad k'=\ee^{-\sigma/2}.
\]
We have $\Re\sigma>s/2,\ |\sigma|<2s$. Since $1-m(x)=(1-x)/(1-Bx)$,
\[
\begin{aligned}
(k')^2&=(k^2-B)/(1-B),\qquad P_{k'}(m(x))=P_k(x),\\
\frac{2\sinh(\sigma/2)}{2\sinh(s/2)}
&=\big((1-B)(1-B\ee^s)\big)^{-1/2},\qquad
J_i c(s)=c(\sigma).
\end{aligned}
\]
Writing $P=P_k(x)$, we obtain directly
\begin{equation}\label{e:earlyH}
\begin{aligned}
g_s(x)&=\frac{(1-k)(P-1)}{2(1+kP)},\qquad
\frac{1}{g_s(x)}+1=\frac{(1+k)(P+1)}{(1-k)(P-1)},\\
\frac1{g_\sigma(m(x))}+1
&=\lambda\left(\frac1{g_s(x)}+1\right),\qquad
\lambda=(1-B)\frac{(1+k')^2}{(1+k)^2},\\
g_\sigma\circ m&=H\circ g_s,\qquad H(y)=\frac{y}{\lambda+(\lambda-1)y}.
\end{aligned}
\end{equation}
In particular $U(m)=R(-w')TR(w)$. Given a finite $v$ in the incoming auxiliary sector, take
\[
v_s=U(H)^{-1}v,\qquad a_s=R(w)U(g_s)^{-1}v_s.
\]
Use $Ta_s$ on the incoming auxiliary leg in \eqref{e:twostrict} and the vacuum on its outgoing leg. On the left
\[
U(g_\sigma)R(-w')Ta_s
=U(g_\sigma\circ m)U(g_s)^{-1}v_s=U(H)v_s=v .
\]
On the right $T^{-1}$ restores $a_s$ and $T^*\Omega=\Omega$. Include $c(s)$ and the sign in \eqref{e:cutsigma}. With the center translations restored, the two contractions are exactly
\[
R(w')Z_\sigma(v)R(-w'),\qquad
R(w)Z_s(v_s)R(-w).
\]
For example the late factor on the first base output is $R(w'+\sigma)=R(w')R(\sigma)$, as required in \eqref{e:Zcut}. The vector $v_s=v_0+O(s)$ stays in a fixed finite window by \eqref{e:earlyH}. No bound on $a_s$ uniform down to zero is needed.

\subsection{An outgoing covector and two different heat lengths}
For $e_i=1$ the late tip is at $w$. Read the adjoint in the opposite direction from $w^\#=-\bar w$. Let $v$ be a simultaneous primary of weights $(p,q)$ in the auxiliary output sector. Put
\[
T^\#=(T^{-1})^*=\mathcal P(-\bar\beta),\qquad
B=\overline{\beta\ee^w},\quad A_0=1-B,\quad D_0=1-Bk^2,\quad b=-B/A_0.
\]
On this leg we need a convergence estimate. Since $L_1L_{-1}^jv=j(2p+j-1)L_{-1}^{j-1}v$ and the two chiralities commute, orthogonality of distinct weights gives, for $\ee^r|y|<1$,
\begin{equation}\label{e:Pprimary}
\begin{aligned}
\|\ee^{rA}\mathcal P(y)v\|^2
&=\ee^{2r(p+q)}\|v\|^2
\sum_{j,l\ge0}\frac{(2p)_j(2q)_l}{j!l!}
(\ee^{2r}|y|^2)^{j+l}\\
&=\ee^{2r(p+q)}(1-\ee^{2r}|y|^2)^{-2(p+q)}\|v\|^2 .
\end{aligned}
\end{equation}
The zero weight factors are one. First take $a$ small for the fixed exterior heat lengths in \eqref{e:twostrict}. For $v_s\in\C v$ write $a_s^\#=R(w^\#)U(g_s)^{-1}v_s$. This is again on the primary line. By \eqref{e:Pprimary}, $T^\#a_s^\#$ admits the inverse exterior heat, for every $s>0$ in use. Pair the auxiliary output with this vector, and take the vacuum as input. On finite $u$ we have
\[
\ip{T^\#a_s^\#}{Tu}=\ip{a_s^\#}{u}.
\]
Apply this first with a finite output projection before $T$, and remove that projection using the exterior reserve in \eqref{e:tipmove}. Thus the right side uses the original test at each $s$.

For the other side observe that $w'^\#=w^\#+\log A_0$. Thus
\[
R(-w'^\#)T^\# R(w^\#)=\mathcal P(b)R(-\log A_0),\qquad
m(x)=b+x/A_0,\qquad \sigma=\log m(\ee^s).
\]
Now $k'=\ee^{-\sigma/2}$ satisfies
\[
\begin{aligned}
(k')^2&=k^2A_0/D_0,\quad
\frac{1-m(x)}{1-(k')^2m(x)}
=\frac{D_0}{A_0}\frac{1-x}{1-k^2x},\\
P_{k'}(m(x))&=(k/k')P_k(x),\qquad
\frac{2\sinh(\sigma/2)}{2\sinh(s/2)}=(A_0D_0)^{-1/2}.
\end{aligned}
\]
In particular $J_i c(s)=c(\sigma)$ also in this direction. The denominators $1+kP$ in \eqref{e:earlyH} now agree. Taking $P=1$ and comparing the derivatives in $P$ yields
\begin{equation}\label{e:lateH}
\begin{aligned}
g_\sigma(m(x))&=\rho+\lambda g_s(x),&
\lambda&=\frac{k(1-(k')^2)}{k'(1-k^2)}=(A_0D_0)^{-1/2},\\
\rho&=\frac{(k-k')(1-k')}{2k'(1+k)},&
k-k'&=\frac{Bk^2(1-k^2)}{D_0(k+k')}.
\end{aligned}
\end{equation}
Consequently $|\rho|\le C|B|s^2$. Set $v_s=R(-\log\lambda)v$.

We detail the change of coordinates on this translated vector. For $v'\in\C v$, the following identity holds first as a series in $y,\bar y$.
\[
U(g)\mathcal P(y)v'
=\mathcal P(g(y))R(\log g'(y))v' .
\]
Indeed $U(g)L_{-1}U(g)^{-1}$ is the vector field with coefficient $g'\circ g^{-1}$. The Schwarzian residue vanishes for a regular vector field. Expanding at $g(y)$, the two terms acting on a primary have coefficients $g'(y)$ and $g''(y)/g'(y)$. Thus the right side has the required $y$-derivative by the product rule. The conjugate derivative and the common value at zero give the identity. Apply it to \eqref{e:cutgermid} with $g=g_\sigma$, obtaining
\begin{equation}\label{e:lateP}
B_\sigma(\mathcal P(y)v')
=U(h_{\bar\sigma})^*
\mathcal Y\big(\mathcal P(g_\sigma(y))R(\log g_\sigma'(y))v',1\big)
U(f_\sigma).
\end{equation}
Here and below the frame is implicit if the sector is specified by the cut. For convergence on the left of \eqref{e:lateP} use \eqref{e:cutsigma} with a fixed auxiliary heat length $r_0>0$, then \eqref{e:Pprimary} on $|y|\le r_1<\min(1/4,\ee^{-r_0})$. We take $|b|<r_1$ at the initial choice of $a$. On the right fix the strict time gaps first. The proof of Corollary~\ref{c:Yheat} gives, with $D_\epsilon=-\log((1-\ee^{-\epsilon})/2)$,
\[
\|\ee^{-\epsilon A}\mathcal Y(x,1)\ee^{-\epsilon A}\|_2
\le C_\epsilon\|\ee^{D_\epsilon A}x\|.
\]
Choose $\epsilon$ within the gaps. By \eqref{e:cutgermlim}, uniformly on this disc $|g_\sigma(y)|\le C s^2$, and $g_\sigma'$ has no zero there for small $s>0$. Thus $\ee^{D_\epsilon}|g_\sigma(y)|<1/2$ for $s$ small, and the two analytic functions in \eqref{e:lateP} agree. Inserting $y=b$ and $v'=R(-\log A_0)U(g_s)^{-1}v_s$, we find
\[
\begin{aligned}
g_\sigma(b)&=\rho,\qquad A_0^{-1}g_\sigma'(b)=\lambda g_s'(0),\\
\mathcal P(g_\sigma(b))R(\log g_\sigma'(b))v'&=\mathcal P(\rho)v,\\
\|\ee^{D_\epsilon A}(\mathcal P(\rho)-1)v\|
&\le C_{\epsilon,v}|\rho|\le C'_{\epsilon,v}|B|s^2 .
\end{aligned}
\]
The last line follows by subtracting the term $j=l=0$ in \eqref{e:Pprimary}. In particular we never need $\ee^{D_\epsilon}|b|<1$. By Proposition~\ref{p:shortY} and its factorization, the error is $O(s)$ in trace norm between the prescribed exterior heats. Taking the adjoint interchanges these two heats. Since $R(w^\#)^*=R(-w)$, this gives the actual translated adjoint in the limit.

\subsection{The common analytic germ}
Use cylinder notation
\begin{equation}\label{e:YZ}
\begin{aligned}
Y_b(v,w)&=R(w)\mathcal Y_b(v,1)R(-w),\\
Z_{b^{-1}}(v,w)&=R(w)\mathcal Y_b(v,1)^*R(-w).
\end{aligned}
\end{equation}
The subscript on $Z$ records the frame of the reversed puncture. The sector of its argument has frame $b$.

\begin{theorem}\label{t:exchange}
Let $v,u$ have definite parity and finite energy. Take $Q_{c_2}=Y_{c_2}$, or take $Q_{c_2}=Z_{c_2}$ with $u$ a simultaneous primary. In disjoint angular bands $\theta_1<\theta_2$, the products
\begin{equation}\label{e:Yexchange}
\begin{aligned}
&Q_{c_2}(u,w'_2)Y_{c_1}(v,w'_1),\\
&(-1)^{|u||v|}
Y_{c_2c_1c_2^{-1}}(U(c_2)v,w'_1)Q_{c_2}(u,w'_2)
\end{aligned}
\end{equation}
at positive and negative $\Re(w'_2-w'_1)$, respectively, have a common real analytic continuation across equality, in trace norm after any strictly positive exterior collars. Here $U(c_2)$ denotes change of frame.
\end{theorem}
\begin{proof}
Translate the common time to zero. Contract \eqref{e:twostrict} as above, with the first center early and the second early for $Y$, late for $Z$. Normalize in the original order as in \eqref{e:cutsigma}. On the right the two limiting vectors $v_0,u_0$ vary real analytically in fixed windows. Only the base end transformations remain. The limit there is
\begin{equation}\label{e:exchbox}
T_+ Q_{c_2}(u_0,w_2)Y_{c_1}(v_0,w_1)T_-^{-1}.
\end{equation}
On the whole $D_a$ the gap exceeds $7a$. Use separate parts of this gap for the two inner heat factors and a complex neighborhood of the positions. The outer reserve is the one in \eqref{e:tipmove}. Proposition~\ref{p:shortY} and \eqref{e:lateP} now give local trace norm convergence and analyticity of \eqref{e:exchbox} throughout $D_a$, at fixed $a$.

On $D_a^+$ and $D_a^-$ the left side can be contracted with a gap exceeding $5a$ between the centers. The vectors there are exactly $v,u$ in the limit. In the reversed order \eqref{e:twopaths} changes the first vector by $U(c_2)$. If the first auxiliary input and output have parities $p_1,q_1$, the second insertion crosses respectively its outgoing or incoming leg. The difference of sign exponents is
\[
q_1|u|-p_1|u|\equiv (p_1+q_1)|u|=|v||u|\pmod 2.
\]
This proves the two identifications with \eqref{e:exchbox} on the two nonempty open sets. Each strict half of the box is connected. Uniqueness gives the assertions there and compatibility on overlaps on shrinking the heat margins or the bands. The opposite angular order follows by reversing the exchange.
\end{proof}

\section{Radial adjoints and measured fields}\label{s:adj}
We recover the involution from an actual output leg. The argument then identifies each measured scalar in the same field correspondence, also on twisted sectors. We use the angular convention in Theorem~\ref{t:exchange}. Lemma~\ref{l:separateY} reduces the comparison to the vacuum column.

\begin{lemma}\label{l:separateY}
Let $D(w)=R(w)D(0)R(-w)$ admit strictly positive heat on its two sides on every input sector. Suppose that as a second insertion it satisfies \eqref{e:Yexchange} with every first field $Y_a(v,w_1)$. If $D(0)\Omega=0$ on every finite output block, then $D=0$.
\end{lemma}
\begin{proof}
Apply the two products to the vacuum. In the order where $D$ acts first the answer vanishes. Thus it vanishes in the other order, locally by continuation and then throughout the strict time interval by analyticity. For a weight vector $v$ of weights $p,q$, \eqref{e:Yvac} gives
\begin{equation}\label{e:vacget}
\ee^{-p w_1-q\bar w_1}Y_a(v,w_1)\Omega
=\mathcal P(\ee^{w_1})v\longrightarrow v
\qquad(\Re w_1\to-\infty).
\end{equation}
The convergence holds after $\ee^{rA}$ for each fixed $r>0$. Indeed for $E=p+q$ the sum of the norms at degree $m$ is bounded by
\[
\ee^{rE}\|v\|\big(2C\ee^{r+\Re w_1}\big)^m
(1+E)_m/m!
\]
by the successive mode bound \eqref{e:virlinear}. We can therefore take the limit with a positive heat factor before $D$, for any finite output row. Removing the finite block translations gives $D(0)v=0$ in every sector.
\end{proof}

\subsection{Primaries and the two angular phases}
For a simultaneous primary $v$ of frame $b$, weights $p,q$, put $Z=\mathcal Y_b(v,1)^*$. Translate \eqref{e:capward} to $0,1,\infty$ by \eqref{e:stateY}. At $1$ the coefficient $(1+t)^{m+1}$ has first two coefficients $1,m+1$. The higher terms annihilate $v$. Subtracting the $m=0$ equation and taking the negative adjoint at index $-m$ gives
\begin{equation}\label{e:Zprimary}
\begin{aligned}
[L_m,\mathcal Y_b(v,1)]&=[L_0,\mathcal Y_b(v,1)]+mp\mathcal Y_b(v,1),\\
[L_m,Z]&=[L_0,Z]+mpZ,\qquad
[\bar L_m,Z]=[\bar L_0,Z]+mqZ .
\end{aligned}
\end{equation}
The bracket denotes the difference of the output and input actions. Write $z_{r,t}$ for the two-weight component of $Z\Omega$, zero at absent weights. At $m=-1$,
\[
(r-p)z_{r,t}=L_{-1}z_{r-1,t},\qquad
(t-q)z_{r,t}=\bar L_{-1}z_{r,t-1}.
\]
Descending by unit steps reaches a negative index unless the recursion stops at $p$ and $q$. Hence
\begin{equation}\label{e:Cstart}
Cv=z_{p,q}\in\HH_{b^{-1}},\qquad Z\Omega=\mathcal P(1)Cv .
\end{equation}
At $m>0$ the component $(p-m,q)$ of the second equation of \eqref{e:Zprimary} gives $L_m Cv=0$. The other side gives $\bar L_m Cv=0$. Thus $C$ is an antilinear map on primaries preserving weights and parity. It is equivariant under simultaneous changes of frame by unitarity of the actual change on each end. Apply Lemma~\ref{l:separateY} to the difference of the two fields below, using Theorem~\ref{t:exchange} and \eqref{e:Yvac}. Then take the adjoint again and compare the first vacuum component. We obtain
\begin{equation}\label{e:Ctwice}
\mathcal Y_b(v,1)^*=\mathcal Y_{b^{-1}}(Cv,1),\qquad C^2 v=v .
\end{equation}

For $b=(g,\sigma)$ with $\sigma=-1$ on an NS circle, the action relative to NS is $U(b)=U(g)\Pi^{(1+\sigma)/2}$. By \eqref{e:spaceall},
\begin{equation}\label{e:bigturn}
\ee^{2\pi\ii S}=\Pi U(b),\qquad
(-1)^{|v|} U(b^{-1})v=\ee^{-2\pi\ii(p-q)}v .
\end{equation}
Take $z=w_2-w_1,\ \Re z>0,\ 0<\Im z<2\pi$. By \eqref{e:Pprimary}, now with the phases of the two degrees kept separate,
\begin{equation}\label{e:twoVacY}
\begin{aligned}
\ip{\Omega}{Z_{b^{-1}}(v,w_2)Y_b(v,w_1)\Omega}
&=\ip{\mathcal P(1)v}{R(-z)\mathcal P(1)v}\\
&=\|v\|^2\ee^{-p z-q\bar z}
\sum_{j,l\ge0}\frac{(2p)_j(2q)_l}{j!l!}\ee^{-jz-l\bar z}\\
&=\|v\|^2(2\sinh(z/2))^{-2p}
(2\sinh(\bar z/2))^{-2q}.
\end{aligned}
\end{equation}
In the first inner product split the positive heat between the two columns. Use the branches from positive real $z$. Throughout the strip the first hyperbolic sine has positive imaginary part and the second has negative imaginary part. In the left half-strip passing to the powers at $-z$ contributes
\[
\ee^{-2\pi\ii p}\ee^{2\pi\ii q}.
\]
On the other hand, exchange the two insertions in \eqref{e:twoVacY}. By \eqref{e:Ctwice} the reversed pairing is the pairing for $Cv$ at $-z$, multiplied by precisely this number by \eqref{e:bigturn}. Thus $\|Cv\|=\|v\|$. Polarization within a joint weight and parity space gives antiunitarity, since all other spaces are orthogonal.

\begin{theorem}\label{t:radadj}
There are antiunitary maps $\Theta:\HH_b\to\HH_{b^{-1}}$ with $\Theta^2=1$, commuting with both Virasoro actions. On all finite vectors
\begin{equation}\label{e:inversion}
\begin{aligned}
\mathcal Y_b(v,1)^*&=\mathcal Y_{b^{-1}}(U(\iota)\Theta v,1),\\
\iota(t)&=-t/(1+t),\qquad
U(\iota)=\exp(L_1+\bar L_1)\ee^{\ii\pi S}.
\end{aligned}
\end{equation}
\end{theorem}
\begin{proof}
On primaries let $\Theta v=\ee^{-\ii\pi(p-q)}Cv$. Both phases cancel on squaring this antilinear operator. Extend by
\[
\Theta\left(\sum_I z_I L_{-I}v_I\right)
=\sum_I\bar z_I L_{-I}\Theta v_I ,
\]
where $I$ includes both chiralities. All entries of the Gram matrix on the descendants of an orthonormal primary family are real polynomials in $p,q,c$ on each primary module. Indeed commuting a positive mode through each negative mode gives a shorter word and real coefficients, and the zero modes act by real weights. Distinct orthogonal primary families give zero cross terms by the same reduction. Thus null relations are preserved. The decomposition in Theorem~\ref{t:capunit} gives the extension on each block and hence on the Hilbert space. The positive mode relations follow by taking adjoints.

We prove the field identity by induction on the number of negative modes on $v$. Write $Y(v)=\mathcal Y_b(v,1)$ and $Y^\vee(v')=\mathcal Y_{b^{-1}}(v',1)$. For a rational vector field $p(z)\partial_z$ with possible poles only at $0,1,\infty$, let $D_a(p)$, $a=0,1$, pair its expansion in $z-a$ with the modes, and $D_\infty(p)$ its expansion in descending powers of $z$. In all three sums the coefficient of the power $j+1$ multiplies $L_j$. The stress version of \eqref{e:capward} in these coordinates is
\[
Y(D_1(p)v)=D_\infty(p)Y(v)-Y(v)D_0(p).
\]
For $m\ge1$ take $p(z)=(z-1)^{1-m}$, so $D_1(p)=L_{-m}$. Inversion sends $z^{j+1}\partial_z$ to $-\zeta^{1-j}\partial_\zeta$, $\zeta=1/z$. At $1$ its germ $\iota$ is dilation by $-1$ followed by $t\mapsto t/(1-t)$. Its Schwarzian vanishes. Thus, by the mode adjoints at the ends and \eqref{e:covU} at the middle point,
\[
\begin{aligned}
p^\#(z)&=-z^2\overline{p(1/\bar z)},&
D_\infty(p^\#)&=-D_0(p)^*,\qquad D_0(p^\#)=-D_\infty(p)^*,\\
D_1(p^\#)&=U(\iota)L_{-m}U(\iota)^{-1}.
\end{aligned}
\]
The last equality uses the real coefficients of $p$. Each sum at zero terminates on a finite input, and each sum at infinity terminates against a finite row. With $v'=U(\iota)\Theta v$ the induction step is therefore
\begin{align*}
Y(L_{-m}v)^*
&=Y(v)^*D_\infty(p)^*-D_0(p)^*Y(v)^*\\
&=D_\infty(p^\#)Y^\vee(v')-Y^\vee(v')D_0(p^\#)\\
&=Y^\vee(D_1(p^\#)v')=Y^\vee(U(\iota)\Theta L_{-m}v).
\end{align*}
The conjugate coordinate gives the same step for $\bar L_{-m}$. At a primary the phases cancel and \eqref{e:Ctwice} starts the induction. Corollary~\ref{c:Yheat} gives the identity between arbitrary positive heats.
\end{proof}

\subsection{The geometric scalar on every sector}
Let $\mathfrak B_f(w)$ denote the measured scalar of \eqref{e:scalarmode} at the reference width, in the same lattice units as \eqref{e:Scol}. By \eqref{e:GS} choose a $K_S$-orthonormal basis of $V$ consisting of eigenvectors $\Delta f=\delta f$. Work first on such a vector. The weights of the measured scalar are $(\delta/2,\delta/2)$. We establish its exchange before identifying its state.

\begin{lemma}\label{l:mixscalar}
In the bands of Theorem~\ref{t:exchange}, in the same sense of continuation,
\begin{equation}\label{e:mixscalar}
\mathfrak B_f(w'_2) Y_b(v,w'_1)
\ \sim\ Y_b(v,w'_1)\mathfrak B_f(w'_2).
\end{equation}
\end{lemma}
\begin{proof}
Use only the first auxiliary circle. Keep the two tips on its vertical segment, $W_{1,0}=w_1,\ W_{1,1}=w_1+s,\ 0<s<3a/2$, and the point $w_2$ in the second band. During \eqref{e:phimove} the tips stay separated in time by at least $s/2$. Whenever the second point is at the time of one tip, the other tip can therefore be excluded by a strict cut. We explain why we can use \eqref{e:parabolic} on this remaining single-tip piece.

Move its tip to zero. The proof of \eqref{e:parabolic} used only \eqref{e:tipordinary}, \eqref{e:tipward} and the distribution bound with shorter ends. These hold in each frame. In particular the double zero of $f_0(w)=\ee^w+\ee^{-w}-2$ cancels the tip terms even before choosing its eigenvector. On the lift of the scalar $f_0\ne0$. The same constant-coefficient equations and the mode estimate following them give a single analytic matrix with positive end margins. For a split apply the reflected equations. The other tip can now be restored with a portion of its strict gap. A simultaneous translation of the tip and the point acts by the two end translations and is analytic using part of these margins. Thus for each fixed $s$ the whole path gives a continuation of the measured distributions. No uniform lower bound on this intermediate radius as $s\to0$ is required. The second band lies on the side of the first cut leading to the fixed terminal frame, so it incurs no frame change.

In the differentiated identity \eqref{e:tipmove}, \eqref{e:scalarmode} contributes the additional nonzero multiplier
\[
M=(1-\beta\ee^{w_2})^{-\delta/2}
(1-\bar\beta\ee^{\bar w_2})^{-\delta/2}.
\]
The transformed side with exterior $T$'s is analytic on a radius independent of $s$ by the exterior estimate following \eqref{e:tipmove}. By uniqueness it agrees along the path just constructed. On the two open sets contract the first band by \eqref{e:earlyH} and divide by $M$. The initial expression, after passing to the limit, is
\[
M^{-1}T_+\mathfrak B_f(w_2)Y_b(v_0,w_1)T_-^{-1}.
\]
The point estimate in \eqref{e:through} and \eqref{e:shortY} give an analytic matrix on $D_a$. Its two strict readings are \eqref{e:mixscalar}.
\end{proof}

\begin{theorem}\label{t:pointscalar}
With the notation of \eqref{e:Scol} let $G_E=G|_{\im E}$ and let $s:V\to\im E$ be the first component of the unsampled vacuum column, given on an eigenvector by $s(f)=\id_{(\delta/2,\delta/2)}\mathfrak B_f(0)\Omega$. On all sectors and on the scalar window, respectively,
\begin{equation}\label{e:pointscalar}
\begin{aligned}
\mathfrak B_f(0)&=\mathcal Y_1(s(f),1),\\
S&=b_0(G_E)s,\qquad
E\mathcal Y_1(s(f),1)E=b_0(\ad_{G_E})^{-1} B_f .
\end{aligned}
\end{equation}
Here $S$ on the second line denotes the map in \eqref{e:Scol}, and $b_0(t)=\int\exp(t y/P)\,\dd\beta(y,x)$ includes the sampling offset. In particular $s$ is invertible.
\end{theorem}
\begin{proof}
By \eqref{e:GS}, $0\le\ell\delta\le u^2R_0'$. In \eqref{e:scalarmode} take $m=-1,0$ on the vacuum. As in \eqref{e:Cstart},
\[
\begin{aligned}
(A_\tau-\delta/2)\mathfrak B_f(0)\Omega
&= L_{-1}^\tau\mathfrak B_f(0)\Omega,\\
\mathfrak B_f(0)\Omega&=\mathcal P(1)s(f).
\end{aligned}
\]
By \eqref{e:Yvac} the first difference in \eqref{e:pointscalar} has zero vacuum column. Lemma~\ref{l:mixscalar} and Theorem~\ref{t:exchange} give identical exchange for its terms. Lemma~\ref{l:separateY} proves the first identity, extended by linearity.

In the ordinary NS window $E$, $|L_0-\bar L_0|\le u^2R_0'/\ell<1/2$, so \eqref{e:bigturn} forces zero spin. If $P_i,P_j$ project to the eigenvalues $e_i,e_j$ of $G_E$, then
\[
\begin{aligned}
P_i B_f P_j
&=\int\ee^{(e_i-e_j)y/P}\,\dd\beta(y,x)
\ P_i\mathfrak B_f(0) P_j\\
&=b_0(e_i-e_j)P_i\mathcal Y_1(s(f),1)P_j .
\end{aligned}
\]
For the vacuum input $e_j=0$ and all positive-degree terms in $\mathcal P(1)s(f)$ have physical energy at least $\ell$. This proves the second line of \eqref{e:pointscalar}. The sampling measure is positive with mass one, so $b_0(t)>0$ for real $t$. Proposition~\ref{p:Scol} gives invertibility.
\end{proof}

\subsection{The complete current expansions}
For $F=J,G^\pm,L$ take $h=1,3/2,2$, respectively. Put $\alpha=1/2$ for a supercurrent on an exterior Ramond circle, and $0$ in all other cases. In the three-point identity \eqref{e:capward} transferred to $0,1,\infty$, take $v=\Omega$ at $1$ and use
\[
\frac{z^\alpha}{z-1}(\dd z)^{1-h},\qquad
\frac{z^\alpha}{z-1}
=\begin{cases}
\sum_{j\ge0}z^{\alpha-1-j},&|z|>1,\\
-\sum_{j\ge0}z^{\alpha+j},&|z|<1.
\end{cases}
\]
Use the cut from zero to infinity with positive branch at one. At the middle point only the pole survives on the vacuum, with coefficient one and index $-h$. The sign of moving $F$ past the first input cancels the sign in \eqref{e:stateY}. The large contour minus the small contour at zero gives
\begin{equation}\label{e:currY}
\mathcal Y_1(F_{-h}\Omega,1)
=\sum_{j\ge0}F_{\alpha-h-j}
+\sum_{j\ge0}F_{\alpha+1-h+j}.
\end{equation}
The two sets of indices partition $\alpha-h+\Z$. In particular the Ramond $G_0$ occurs once, as the first term of the second sum. Between any two fixed energy spaces there is at most one nonzero term. With positive end heats \eqref{e:modetrace} gives normal convergence. Restoring cylinder coordinates introduces the factors $\ee^{-rw}$ on the modes and adds only $-c/24$ for the stress, since $\{\ee^w,w\}=-1/2$. The second chirality uses $\bar w$.

\section{Associativity and separating circles}\label{s:assoc}
We work first with finite states in translated plane coordinates. All formulas are read on the chosen lifts of the angular variables. Let $\mathcal L(P)=\sum_{m=-1}^1 P_m L_m$ if $P(z)=\sum_{m=-1}^1 P_m z^{m+1}$. In the coordinates of \eqref{e:stateY} the three-center equation for $P=1,z$ gives
\[
\begin{aligned}
[L_{-1},\mathcal Y(v,1)]&=\mathcal Y(L_{-1}v,1),\\
[L_0,\mathcal Y(v,1)]&=\mathcal Y(L_{-1}v,1)+\mathcal Y(L_0v,1).
\end{aligned}
\]
Differentiating \eqref{e:Yscale} in $z=\ee^t$ therefore gives
\begin{equation}\label{e:transY}
\begin{aligned}
\partial_z\mathcal Y(v,z)
&=z^{-1}R(t)\mathcal Y(L_{-1}R(-t)v,1)R(-t)\\
&=[L_{-1},\mathcal Y(v,z)]=\mathcal Y(L_{-1}v,z),\\
\mathcal Y(v,z)\Omega&=\mathcal P(z)v .
\end{aligned}
\end{equation}
Including $P=z^2$, whose Taylor coefficients at $z$ are $z^2,2z,1$, gives
\begin{equation}\label{e:quadY}
\begin{aligned}
[\mathcal L(P),\mathcal Y(v,z)]
={}&P(z)\partial_z\mathcal Y(v,z)
+P'(z)\mathcal Y(L_0v,z)\\
&+\tfrac12P''(z)\mathcal Y(L_1v,z).
\end{aligned}
\end{equation}
Use the conjugate equation on the right. In strictly ordered products the intermediate commutators cancel. Split every separating heat length in thirds for the two neighboring fields and the bound \eqref{e:virlinear} on the mode.

We derive skew symmetry on one joining piece. Write $u\in\HH_a,\ y\in\HH_h,\ a'=hah^{-1},\ \epsilon=(-1)^{|u||y|}$ and $\mathcal R(\theta)=\ee^{\ii\theta S}$. In \eqref{e:halfswap} change all frames by $h$. The output parity leaves the factor $(-1)^{|y|}\epsilon$. Substitute $U(h)^{-1}y=(-1)^{|y|}\mathcal R(-2\pi)y$ by \eqref{e:bigturn}. With $F_j=U(f_j)$,
\[
\begin{aligned}
D_{h,a'}(y,U(h)u)
&=\epsilon\mathcal R'(\pi) D_{a,h}(u,\mathcal R(-2\pi)y),\\
F_2^{-1}&=F_1^{-1}\mathcal R(-\pi),\qquad
\mathcal R(-2\pi)F_1^{-1}=F_2^{-1}\mathcal R(-\pi),\\
C_{h,a'}(y,U(h)u)
&=\epsilon\mathcal R'(\pi)
C_{a,h}(\mathcal R(-\pi)u,\mathcal R(-\pi)y).
\end{aligned}
\]
The last line uses $[R_-,\mathcal R'(\pi)]=0$. The two half turns on the inputs cancel those in \eqref{e:Yscale} at $-1$ with argument $-\pi$. On the output, $\mathcal R'(-\pi)\mathcal P(1/2)\mathcal R'(\pi)=\mathcal P(-1/2)$. With $K=U(\ii/2)$, \eqref{e:stateY} gives
\[
\begin{aligned}
\mathcal Y_{a'}(U(h)u,-1)y
&=V_{ha}^{-1}\mathcal P(-1/2)K\,C_{a,h}(K^{-1}u,K^{-1}y)\\
&=\epsilon\mathcal P(-1)\mathcal Y_h(y,1)u .
\end{aligned}
\]
Dilate by $x$, taking $\arg(-x)=\arg x-\pi$. On every finite output row,
\begin{equation}\label{e:skewY}
\mathcal P(-x)\mathcal Y_h(y,x)u
=(-1)^{|u||y|}\mathcal Y_{hah^{-1}}(U(h)u,-x)y .
\end{equation}
This identity moves a variable middle state $y$ to an ordinary matrix column while leaving the field state on the right fixed.

\begin{theorem}\label{t:assoc}
Suppose $u\in\HH_a,\ v\in\HH_b,\ w\in\HH_c,\ d\in\HH_{cba}$ are finite vectors, and put $h=cb$. For any homogeneous orthonormal energy and spin basis $(e_j)$ of $\HH_h$, on $\mathcal O=\{|x|<1,\ \Re x>1/2\}$ one has
\begin{equation}\label{e:assocY}
\begin{aligned}
&\ip{d}{\mathcal Y_c(w,1)\mathcal Y_b(v,x)u}\\
&\qquad=\sum_j\ip{d}{\mathcal Y_h(e_j,x)u}
\ip{e_j}{\mathcal Y_c(w,1-x)v}.
\end{aligned}
\end{equation}
The expansions on both sides, over $\HH_{ba}$ and $\HH_h$, converge absolutely and locally uniformly with all derivatives. The lifts start at $1/2<x<1$.
\end{theorem}
\begin{proof}
We use only one exchange near $x=1/2$. Take joint eigenvectors. Write $x=r\zeta,\ r>0,\ |\zeta|=1,\ \Re\zeta>0$, and put
\[
\begin{aligned}
L&=\zeta L_{-1}+\bar\zeta\bar L_{-1},&
Y_r&=\mathcal Y_c(w,1-r\zeta),\\
\xi_x&=\mathcal Y_b(v,x)u,&
\xi'_x&=(-1)^{|u||v|}\mathcal Y_{bab^{-1}}(U(b)u,-x)v .
\end{aligned}
\]
By \eqref{e:transY}, $Y'_r=-[L,Y_r]$. Thus as Taylor series on finite rows and columns,
\[
\frac d{dr}\big(\ee^{rL}Y_r\ee^{-rL}\big)=0,\qquad
\ee^{-rL}Y_0=Y_r\ee^{-rL}.
\]
Set $d_0=E_u+E_v$. By \eqref{e:Yscale}, $r^{d_0}\xi_x=\sum_E r^E a_E$ and $r^{d_0}\xi'_x=\sum_E r^E a'_E$, with $a_E,a'_E$ in energy $E$. Since $L$ raises energy by one, \eqref{e:skewY} says exactly
\[
a'_E=\sum_{j=0}^{\lfloor E\rfloor}\frac{(-L)^j}{j!}a_{E-j}
\qquad(a_F=0\ \text{if}\ F\notin\operatorname{spec}A).
\]
Thus $\ee^{-rL}Y_0\xi_x=Y_r\xi'_x$ coefficient by coefficient. Each comparison uses only finitely many levels. For a finite output window $Q$, $Q\ee^{-rL}$ is a polynomial and $QY_r\ee^{-A}$ is analytic at zero by \eqref{e:Yscale} and Corollary~\ref{c:Yheat}. For $0<r<\ee^{-2}$ the same corollary gives
\[
\sum_E (\ee r)^E\|a_E\|
\le \left(\sum_E(\ee^2 r)^{2E}\right)^{1/2}
\left(\sum_E\ee^{-2E}\|a_E\|^2\right)^{1/2}<\infty .
\]
The first sum is bounded by a heat trace. The same bound holds for $a'_E$. Summing the two series for small $r$ gives on finite rows
\[
\mathcal P(-x)\mathcal Y_c(w,1)\xi_x
=(-1)^{|u||v|}\mathcal Y_c(w,1-x)
\mathcal Y_{bab^{-1}}(U(b)u,-x)v .
\]
On $D=\{|x|<1,\ \Re x>0\}$ choose right half-plane logarithms of $x,1-x$ and $\log(-x)=\log x-\ii\pi$. The left side is real analytic on $D$. The last line is real analytic on $D_-=\{x\in D:\Re x<1/2\}$ since $|1-x|^2-|x|^2=1-2\Re x$. Hence equality on the initial open subset extends throughout $D_-$. Near $x=1/2$ the two angular bands are disjoint and $\arg(-x)<\arg(1-x)<\arg(-x)+2\pi$. By \eqref{e:YZ} the changes from plane to cylinder arguments act on fixed finite windows. Apply Theorem~\ref{t:exchange} with both insertions in the forward direction. The changed state is $U(c)U(b)u=U(h)u$, the output frame $cba=(hah^{-1})h$. The two continuations agree on a disc about $1/2$, hence on the connected domain $\mathcal O$ by real analyticity there. Thus
\begin{equation}\label{e:assocshift}
\begin{aligned}
&\mathcal P(-x)\mathcal Y_c(w,1)\mathcal Y_b(v,x)u\\
&\qquad=(-1)^{|u|(|v|+|w|)}
\mathcal Y_{hah^{-1}}(U(h)u,-x)\mathcal Y_c(w,1-x)v .
\end{aligned}
\end{equation}

Pair the right side with $\mathcal P(x)^*d$ and insert the entire basis. Both inserted fields now have fixed states. On a compact subset $K\subset\mathcal O$ set
\[
\tau_0=\min_{x\in K}\min\{\log(1/|x|),
\log(|x|/|1-x|)\}>0 .
\]
For example in this new order take $t_1=\log(1-x),\ t_2=\log(-x)$. Write $E_j,S_j$ for the energy and spin of $e_j$ and put
\[
\begin{aligned}
a_j&=\ip{\mathcal P(x)^*d}
{R(t_2)\mathcal Y(R(-t_2)U(h)u,1)e_j},\\
b_j&=\ip{e_j}{\mathcal Y(R(-t_1)w,1)R(-t_1)v}.
\end{aligned}
\]
The intermediate factor is $\ee^{-\tau E_j+\ii(\Im t_1-\Im t_2)S_j}$, with $\tau=\Re(t_2-t_1)\ge\tau_0$. On the original side take $t_1=\log x,\ t_2=0$ and the original row and states. In either case
\begin{equation}\label{e:assoctail}
\begin{aligned}
\sum_{E_j>N}|a_j b_j|\ee^{-\tau E_j}
&\le\ee^{-\tau_0 N/2}\sum_j
|a_j|\ee^{-\tau_0 E_j/4}|b_j|\ee^{-\tau_0 E_j/4}\\
&\le\ee^{-\tau_0 N/2}
\left(\sum_j |a_j|^2\ee^{-\tau_0 E_j/2}
\sum_j |b_j|^2\ee^{-\tau_0 E_j/2}\right)^{1/2}.
\end{aligned}
\end{equation}
Both sums are uniformly bounded by Corollary~\ref{c:Yheat}, since all external arguments vary in bounded subsets of finite windows. Each fixed order of differentiation costs a polynomial in $E_j$, absorbed by using $\tau_0/2$ in place of $\tau_0$. Finally apply \eqref{e:skewY} backwards to the first matrix element of each term in \eqref{e:assocshift}. The incoming state $e_j$ has parity $|w|+|v|$ in each nonzero term, so the signs cancel. Moving $\mathcal P(x)$ back from the row cancels $\mathcal P(-x)$, proving \eqref{e:assocY}.
\end{proof}

\subsection{Inversion at infinity and lifted charts}
In the all-incoming convention put
\begin{equation}\label{e:pairY}
\mathfrak b(q,u)=\ip{\Theta q}{u},
\qquad q\in\HH_{a^{-1}},\quad u\in\HH_a .
\end{equation}
This complex bilinear form identifies either space isometrically with the continuous dual of the other. The order in the pairing is fixed, and a permutation of homogeneous legs is graded. To verify its normalization take $y=1/z$ at infinity. For $R_0>0$ send infinity to $R_0$ by $z\mapsto z/(1+z/R_0)$. The centered germ and its action, with $t=\log R_0$, are
\[
f(y)=-\frac{R_0^2 y}{1+R_0y},\qquad
U(f)=R(t)U(\iota)R(t),\qquad t=\log R_0 .
\]
The half-turn of $f$ is $+\pi$. Since $\ee^{\ii\pi S}$ changes the signs of $L_1,\bar L_1$, one has $U(\iota)\Theta U(\iota)\Theta=1$. Thus by \eqref{e:Yscale}, \eqref{e:inversion} and \eqref{e:Yvac},
\begin{equation}\label{e:capinf}
\begin{aligned}
\ip{\Omega}{\mathcal Y(U(f)q,R_0)u}
&=\ip{\Omega}{\mathcal Y(U(\iota)R(t)q,1)R(-t)u}\\
&=\ip{\mathcal P(1)R(t)\Theta q}{R(-t)u}\\
&=\ip{\mathcal P(1/R_0)\Theta q}{u}
\longrightarrow\mathfrak b(q,u).
\end{aligned}
\end{equation}
Convergence against any fixed positive margin follows from the estimate in \eqref{e:vacget}. At a finite point, increasing the argument by one turn changes \eqref{e:Yscale} by the three factors in \eqref{e:bigturn}. Parity conservation cancels the three parity operators, so
\begin{equation}\label{e:cutturn}
\left.\mathcal Y_b(v,z)_{\arg+2\pi}\right|_{\HH_a}
=U(ba)\mathcal Y_b(U(b^{-1})v,z)\,U(a^{-1})|_{\HH_a}.
\end{equation}
A turn of the parameter disc alone still acts by $\Pi U(b)$.

For at most four marked points choose a sphere coordinate in which all radii are finite, positive and distinct. Use the vacuum matrix element in radial order and transport the arguments by the centered local germs. To change this coordinate follow a Möbius path with the specified lifts. On any strict interval \eqref{e:quadY} describes exactly the derivative of the center and the local parameter at each point. All intermediate actions cancel. On the two vacua the modes $-1,0,1$ vanish. The value is constant.

One may avoid zeros, poles and simultaneous crossings by a small perturbation of the path fixing its strict endpoints. For three equal radii one can independently prescribe the three velocities by quadratic interpolation. For two pairs with distinct radii the differential of the difference of the logarithmic radii in one pair equals
\[
\Re\left((z_i-z_j)
\left(P_1-\frac{P_{-1}}{z_i z_j}\right)\right).
\]
The absolute ratios of the coefficients of $P_{-1}$ and $P_1$ are the inverse squared radii and are different. The two real differentials are independent. All exceptional loci therefore have real codimension at least two. A generic path crosses only one smooth wall at a time and transversally. At each crossing \eqref{e:Yexchange} implements precisely the change of angular order and of the transported frames. At a cut use \eqref{e:cutturn}. The total sign is the graded sign of the induced permutation. These comparisons give a common value for the specified lifts and transports. Centers at zero or infinity follow by \eqref{e:transY} or \eqref{e:capinf}.

\begin{corollary}\label{c:circleY}
Let a geometric circle separate at most two marked points on each side. With the indicated spin lifts and frame paths, the sphere amplitude is the Hilbert space pairing on the entire intermediate sector. For a word $\mathcal W$ on the inside and the reflected word $\widetilde{\mathcal W}^{\,\dagger}$ on the outside,
\begin{equation}\label{e:circleY}
\begin{aligned}
F(\widetilde{\mathcal W}^{\,\dagger}\mathcal W)
&=\ip{\widetilde\psi}{\psi},&
F(\mathcal W^\dagger\mathcal W)&=\|\psi\|^2,\\
\|\ee^{\epsilon A}\psi\|+
\|\ee^{\epsilon A}\widetilde\psi\|&<\infty
&&\text{for some }\epsilon>0 .
\end{aligned}
\end{equation}
\end{corollary}
\begin{proof}
Map the circle to $|z|=1$. Enclose the interior centers in $|z|<r'<1$. For strict order evaluate on the circle of radius $r'$ by \eqref{e:transY} and Corollary~\ref{c:Yheat}. At equal radii the centers are distinct. Apply \eqref{e:exchbox} with the vacuum on the input and an output margin ending at $r'$. In either case propagation to the unit circle gives
\[
\psi=(r')^A\psi_{r'},\qquad
\|\ee^{\epsilon A}\psi\|\le\|\psi_{r'}\|
\quad (0<\epsilon<-\log r').
\]
Apply this also after reflection, using \eqref{e:inversion} for each exterior insertion in reverse order and \eqref{e:capinf} at infinity. With $P_{\le N}=\id_{[0,N]}(A)$, the omitted pairing is bounded by
\[
\big|\ip{\widetilde\psi}{(1-P_{\le N})\psi}\big|
\le\ee^{-2\epsilon N}
\|\ee^{\epsilon A}\widetilde\psi\|\,\|\ee^{\epsilon A}\psi\|.
\]
This proves the pairing by the spectral expansion, first for strict order and then by the same continued matrices for equal radii. Return by the chart comparison above.
\end{proof}

\section{Metric factors and variations of an analytic seam}\label{s:metrics}
So far the local changes of parameter have been evaluated on states. Sewing also changes a real scalar. We compute it on a capped sphere. Throughout this section $c_L=c_R=c=3n$.

\subsection{The same geometric cap at every end}
Use elementary genus-zero pieces $U$ with at most three analytic parametrized boundary circles. Each parameter extends univalently to a two-sided annulus with the disc side to be filled. A metric is adapted if on the collars it is $|\dd z/z|^2$. Fill each circle on the base surface by the same unit disc $D$ with smooth radial metric $h$ agreeing with this cylinder near its boundary. Keep the spin and target data on the original piece and on its states. In particular a Ramond boundary is allowed whether or not its spin structure extends over a disc. Denote the resulting metric sphere by $(\widehat U,\widehat g)$.

Let $C_U$ be the all-incoming sphere tensor at the cap centers, using the germs of the cap maps. At the dual end use \eqref{e:pairY}. Indeed $\Theta U(f)=U(f^c)\Theta$, so this is the dual coordinate action of \eqref{e:tri}. The Koszul permutation from the two inputs in \eqref{e:stateY} is included in the chosen order. For fewer than three ends put vacuum insertions in additional disjoint discs. By \eqref{e:Yvac} this leaves the value unchanged. Theorem~\ref{t:threedisc} gives, for a suitable $\epsilon>0$,
\begin{equation}\label{e:abstensor}
\begin{aligned}
\sum_I\ee^{\epsilon E_I}|C_U(e_I)|
&\le \Big(\sum_I\ee^{4\epsilon E_I}|C_U(e_I)|^2\Big)^{1/2}
\prod_j(\Tr\ee^{-2\epsilon A_j})^{1/2}<\infty,\qquad
E_I=\sum_j E_{i_j}.
\end{aligned}
\end{equation}
Here \(I=(i_1,\ldots,i_k)\) indexes a product of homogeneous orthonormal energy bases. The bound follows by taking \(2\epsilon\le\eta\) in \eqref{e:threeheat}. The same choice works locally in analytic families after reducing \(\epsilon\).

In this section $\dd\mu_g=\dd\vol_g$ is the area measure of the surface. With $K_g$ its Gauss curvature and $\Delta_g$ the nonnegative Laplacian, set
\begin{equation}\label{e:Weyl}
\begin{aligned}
\mathcal W(g,\sigma)&=\frac c{24\pi}
\int\big(|\nabla_g\sigma|^2+2K_g\sigma\big)\,\dd\mu_g,\\
K_{\ee^{2\sigma}g}\,\dd\mu_{\ee^{2\sigma}g}
&=(K_g+\Delta_g\sigma)\,\dd\mu_g.
\end{aligned}
\end{equation}
On a closed surface, or for changes fixed on boundary collars, integration by parts gives
\begin{equation}\label{e:Wcoc}
\begin{aligned}
\mathcal W(g,\sigma+\phi)-\mathcal W(g,\sigma)
&=\mathcal W(g,\phi)+\frac c{12\pi}\int\phi\,\Delta_g\sigma\,\dd\mu_g\\
&=\mathcal W(\ee^{2\sigma}g,\phi),\\
\frac{\dd}{\dd s}\mathcal W(g,\sigma_s)
&=\frac c{12\pi}\int K_{g_s}\dot\sigma_s\,\dd\mu_{g_s},
\qquad g_s=\ee^{2\sigma_s}g.
\end{aligned}
\end{equation}
The first formula also holds if $\partial_\nu\sigma=0$ on the boundary, by the same integration by parts.

Uniformize $\widehat U$ onto the sphere with the round metric $g_*$ of curvature one and write $\widehat g=\ee^{2\sigma}g_*$ in that coordinate. Put
\begin{equation}\label{e:metricr}
b_*=\mathcal W(g_*,\sigma_{D\cup\bar D}),\qquad
r(U,g)=\exp(\mathcal W(g_*,\sigma)-b_*),\qquad
A_U(g)=r(U,g)C_U .
\end{equation}
For a path of Möbius maps from the identity, write $g_s=M_s^*g_*=\ee^{2\lambda_s}g_*$. Since $K_{g_s}=1$,
\[
\frac{\dd}{\dd s}\mathcal W(g_*,\lambda_s)
=\frac{c}{24\pi}\frac{\dd}{\dd s}\vol(g_s)=0 .
\]
Thus \eqref{e:Wcoc} shows that $r$ is independent of the uniformizing coordinate. Reflection also preserves $r$, since it is enough to compose with a round reflection. A single standard cap has $r=1$, and changing the metric by $\ee^{2\phi}$, with $\phi$ zero on the collars, multiplies $r$ by $\exp\mathcal W(g,\phi)$ by extension by zero on the caps.

\subsection{The two velocities in the uniformizing coordinate}
Let an analytic seam in a fixed surface chart $p$ be $p=\chi_s(z)$, $|z|=1$, with cap inside. Allow a normal velocity. Take metrics $g_s$ adapted to the moving seam, with $\dot g_s=2\lambda_s g_s$ at fixed physical points. On the cap $h$ is fixed. Use the following notation on the seam,
\begin{equation}\label{e:metricX}
X(z)=\frac{\dot\chi_s(z)}{\chi_s'(z)}
=\sum_{j\in\Z}x_j z^{j+1},\qquad
F_s(z)=Y_s(\chi_s(z)).
\end{equation}
Here $F_s$ and $Y_s$ are the cap and physical charts in one uniformization, respectively. Choose a fixed interior physical point away from
the seams and a fixed coordinate $w$ centered there.
Normalize the uniformization by
\[
 Y_s(w)=a/w+O(w),\qquad a\ne0\ \text{fixed}.
\]
This prescribes the pole, its principal part and the
zero Laurent constant, removing the remaining translation. For $s$ in a short interval the maps depend differentiably on it. Indeed the collar identification $\chi_s^{-1}\circ\chi_{s_0}$ can be cut off as in Section~\ref{s:weld}. The Beltrami coefficients are supported in a fixed annulus and depend differentiably in $L^\infty$. The normalized solution and its jets on the undisturbed collars have that dependence by \cite{AhlforsBers} and Cauchy estimates. On fixed regions crossing the cutoff one can choose the cutoff in a disjoint subcollar and use uniqueness of the normalization.

In the common coordinate $Y$, write $v_+\circ F_s=\dot F_s,\ v_-\circ Y_s=\dot Y_s$. The velocities are holomorphic on their respective pieces and $v_-=O(1)$ at infinity. Differentiation of \eqref{e:metricX} gives
\begin{equation}\label{e:metricjump}
(v_+-v_-)\circ F_s=F_s'X.
\end{equation}
Write $\widehat g_s=\ee^{2\varphi}|\dd Y|^2$ and take $\lambda=0$ on each cap. Differentiating the pulled back log length in a fixed source coordinate gives, at fixed $Y$,
\[
\dot\varphi=\lambda-v\varphi_Y-\bar v\varphi_{\bar Y}
-\Re v'(Y).
\]
The derivative on the left is that of the factor relative to the fixed round metric. Apply \eqref{e:Wcoc} on the whole sphere before dividing into the present regions. Since $K\,\dd\mu=-4\varphi_{Y\bar Y}\dd^2Y$, the contribution from a region $B$ after removing the $\lambda$ term is
\begin{equation}\label{e:metricStokes}
\begin{aligned}
&\frac{c}{3\pi}\Re\int_B
(2v\varphi_Y+v')\varphi_{Y\bar Y}\,\dd^2Y\\
&\qquad=\frac{c}{3\pi}\Re\int_B
\partial_{\bar Y}(v\varphi_Y^2+v'\varphi_Y)\,\dd^2Y\\
&\qquad=\frac c3\Re\int_{\partial B}
(v\varphi_Y^2+v'\varphi_Y)\frac{\dd Y}{2\pi\ii}.
\end{aligned}
\end{equation}
At infinity $\varphi_Y=O(|Y|^{-1}),\ v'_-=O(|Y|^{-2})$, so the large circle integral tends to zero. On each flat collar $\varphi_{Y\bar Y}=0$, hence
\[
\oint v'\varphi_Y\,\dd Y
=-\oint v\,\dd\varphi_Y
=-\oint v\varphi_{YY}\,\dd Y.
\]
Use the positive cap orientation and the opposite physical orientation, and substitute \eqref{e:metricjump}.

Put $F=F_s,\ U(z)=\varphi(F(z))+\log|F'(z)|=-\log|z|$ on the collar. With $\{F,z\}$ the Schwarzian derivative, we have
\[
\begin{aligned}
U_z&=F'(\varphi_Y\circ F)+\tfrac12 F''/F',\\
U_{zz}&=(F')^2\varphi_{YY}\circ F+F''\varphi_Y\circ F
+\tfrac12(F'''/F'-(F''/F')^2),\\
(F')^2(\varphi_Y^2-\varphi_{YY})\circ F
&=U_z^2-U_{zz}+\tfrac12\{F,z\}
=-\frac1{4z^2}+\tfrac12\{F,z\}.
\end{aligned}
\]
One factor $F'$ comes from the jump and one from $\dd Y$. Denote the coefficient of $z^{-1}$ on the annulus by $\Res_z$. Combining the two sides of \eqref{e:metricStokes}, we obtain for one moving circle
\begin{equation}\label{e:metricvar}
\frac{\dd}{\dd s}\log r
=\frac c{12\pi}\int_{U_s} K_{g_s}\lambda_s\,\dd\mu_{g_s}
+\frac c6\Re\Res_z(\{F,z\}X)-\frac c{12}\Re x_0 .
\end{equation}
For the field tensor choose normalization at the centers instead. The change is Möbius and leaves the Schwarzian unchanged. The proof of \eqref{e:weldlaw} applies to a moving boundary as well. Indeed $\dot F/F'=X+(v_-\circ F)/F'$, and the exterior integral of the rational stress differential paired with $v_-$ still vanishes. Fixed boundaries are included in this exterior sum, with zero jump. The integrand $\{F,z\}\dot F/F'$ has zero residue since it is regular on the cap. Only the reality condition $x_{-j}=-\bar x_j$ was specific to tangential change, and it was not used in the contour calculation. For the derivative on finite arguments we get
\begin{equation}\label{e:metricfield}
\begin{aligned}
B_X&=\sum_{j\in\Z}(x_jL_j+\bar x_j\bar L_j),\\
\dot C_U(v)&= C_U(B_Xv)-\frac c6\Re\Res_z(\{F,z\}X) C_U(v).
\end{aligned}
\end{equation}
The full series converges by the Fourier decay on the collar and \eqref{e:virlinear}. Multiplying by $r$ and adding $\dot r C_U$ proves
\begin{equation}\label{e:metrictotal}
\dot A_U(v)=A_U(B_Xv)
+\left(\frac c{12\pi}\int_{U_s} K_{g_s}\lambda_s\,\dd\mu_{g_s}
-\frac c{12}\Re x_0\right) A_U(v).
\end{equation}
With multiple moving ends sum the mode and $x_0$ terms over the ends. This derivation is valid on zero matrix elements.

For a cylinder of length $s$ increase the length at its inner radius $\ee^{-s}$. Here $F$ is linear, $X=-z$, and $\lambda=0$. The metric at zero length is the union of two standard caps. In the common plane coordinate the caps are dilated and inverted with collar metrics $|\dd z/z|^2$, hence the metrics converge smoothly to that union as $s\downarrow0$. Equations \eqref{e:metricvar} and \eqref{e:pairY} yield
\begin{equation}\label{e:metriccyl}
r_{\rm cyl}=\ee^{sc/12},\qquad
A_{\rm cyl}(s,\theta)=\ee^{-s(A-c/12)}\ee^{\ii\theta S}.
\end{equation}
This is exactly the absolute heat and rotation of \eqref{e:central} and \eqref{e:spaceall}.

\subsection{Unitary changes of the boundary parameter}
For a fixed boundary consider $\chi_s=\chi_0\circ\beta_s$, where $\beta_s$ is a path of analytic orientation-preserving diffeomorphisms of the circle starting at the identity. Interpolating between the identity and a prescribed increasing lift of the angle gives such a path. Its derivative in the angle has a uniform positive lower bound. On reducing the width of the complex strip the inverse maps exist on a common collar. In \eqref{e:metricX} we now have
\[
x_{-m}=-\bar x_m,\qquad
M(s)=\sum_m (1+|m|)^4\ee^{\eta|m|}|x_m(s)|,\quad
\int_0^1 M(s)\,\dd s<\infty
\]
for some $\eta>0$. Set $W=1+A,\ P_N=\id_{\{W\le N\}},\ B_N=P_N B_XP_N$. On finite vectors $B_X^*=-B_X$ in the sense of forms. For $D_m=L_m$ or $\bar L_m$, \eqref{e:virlinear} and orthogonality of distinct input energies after the same shift give
\[
\|D_mW^{-1}\|\le C(1+|m|)^2,\qquad
\|W^{-1/2}D_mW^{-1/2}\|\le C(1+|m|)^3 .
\]
In the second bound a block of weight $w$ goes to $w-m\ge1$ when nonzero, so $w/(w-m)\le1+|m|$. Put $B_N(r)=\ee^{rW}B_N\ee^{-rW}$. For $0\le r\le\eta$,
\begin{equation}\label{e:unitB}
\begin{aligned}
\|B_N(r)W^{-1}\|&\le C M(s),\\
|\Re\ip{v}{B_N(r)v}|
&\le \left|\ip{v}{(B_N(r)-B_N)v}\right|\\
&\le C\sum_m|x_m|\,|\ee^{-rm}-1|(1+|m|)^3\ip{v}{Wv}\\
&\le C r M(s)\ip{v}{Wv}.
\end{aligned}
\end{equation}
The factor $r$ in the last line permits a positive exponential weight along the whole path. Let
\[
V_N'=-B_N V_N,\quad V_N(0)=1,\quad
r(s)=r_0\exp\left(-C\int_0^s M(t)\,\dd t\right),\quad
0<r_*=r(1)\le r_0<\eta .
\]
These finite-block evolutions are unitary and act identically on the complement. For $v=\ee^{r(s)W}V_N(s)f$ one has
\[
\tfrac12(\|v\|^2)'=r'\ip{v}{Wv}-\Re\ip{v}{B_N(r)v}
\le(r'+CrM)\ip{v}{Wv}\le0 .
\]
Reverse the path from any current parameter and use density in the weighted norm. This gives
\begin{equation}\label{e:unitwidth}
\|\ee^{r_*W} V_N(s)^{\pm1}f\|
\le\|\ee^{r_0W}f\|=:D_f .
\end{equation}

For $g=V_K(s)f$ use the first inequality of \eqref{e:unitB}, also valid without the projections on exponentially weighted inputs. Then
\[
\begin{aligned}
\|(1-P_N)B_Xg\|+\|B_X(1-P_N)g\|
&\le C\ee^{-r_*N/2} M(s)\|W\ee^{r_*W/2}g\|\\
&\le C_{r_*}\ee^{-r_*N/2} M(s)D_f .
\end{aligned}
\]
In the Duhamel difference of the two evolutions the propagator on the left is unitary. Insert $B_X$ between $B_N$ and $B_K$ and integrate the last bound. It follows that
\[
\sup_s\|(V_N(s)-V_K(s))f\|
\le C_{r_*}D_f\ee^{-r_*\min(N,K)/2}\int_0^1 M(s)\,\dd s .
\]
The same bound holds on the reversed path. Thus the evolutions and their adjoints converge strongly, uniformly in $s$, first on finite vectors and then everywhere. Their limits $V(s),V(s)^*$ are inverse unitaries. Taking finite output projections in \eqref{e:unitwidth} proves the same bound for the limits. Below exponent $r_*$, convergence in the weighted norm follows by cutting the uniformly bounded tail at a smaller exponent. This permits passage through $B_X$ in the integral equation using \eqref{e:unitB}, so $V'=-B_XV$ on the weighted inputs. The action is even and commutes with each change of target frame.

Write $g_s=\ee^{2\phi_s}g_0$ on the fixed physical piece. Reflection across the boundary is unchanged, since
\[
\beta_s(1/\bar z)=1/\overline{\beta_s(z)}
\]
by continuation from the circle. Both cylinder metrics extend smoothly by that reflection. Hence $\partial_\nu\phi_s=0$ there. Formula \eqref{e:Wcoc} applies by the zero normal derivative, equivalently by taking half the identity on the double. Since $\Re x_0=0$, applying \eqref{e:metrictotal} to $V(s)v$ gives
\[
\frac{\dd}{\dd s}\left[\ee^{-\mathcal W(g_0,\phi_s)}
A_{U,s}(V(s)v)\right]=0 .
\]
The differentiations follow first for finite test vectors by cutting the evolved vector at energy $N$, then in the limit by \eqref{e:abstensor}, \eqref{e:unitB} and \eqref{e:unitwidth}. With $\beta=\beta_1$ and $\mathcal U(\beta)=V(1)^*$, we have proved
\begin{equation}\label{e:unitrepar}
A_{U,1}(v)=\ee^{\mathcal W(g_0,\phi_1)}
A_{U,0}(\mathcal U(\beta)v).
\end{equation}
For two paths with the same lifted endpoint apply this equation on one end of a positive cylinder with common final metric and arbitrary arguments at the other end. The operator in \eqref{e:metriccyl} has zero kernel. Thus the two unitaries agree. Concatenation gives the composition law with the parameter order in \eqref{e:unitrepar}. For a positive full turn $B_X=2\pi\ii S$, so $\mathcal U=\ee^{2\pi\ii S}=\Pi U(b)$ on frame $b$.

\subsection{Pairing two ends of one tensor}
We give the summability argument also when only one side carries a specified heat length $a>0$. Choose $0<r_0<\min(a,\eta)$ and use $r_*$ of \eqref{e:unitwidth}. For $\mathcal U=\mathcal U(\beta)$ the operators $K_\pm=\ee^{r_*A}\mathcal U^{\pm1}\ee^{-r_0A}$ have norm at most $\ee^{r_0-r_*}$. Thus, for $0<d<\min(r_*,a-r_0)$,
\begin{equation}\label{e:unitmatrix}
\begin{aligned}
&\sum_{i,j}\ee^{d(E_i+E_j)}
|\ip{e_i}{\mathcal U^{\pm1}\ee^{-aA}e_j}|\\
&=\sum_{i,j}\ee^{-(r_*-d)E_i-(a-r_0-d)E_j}
|\ip{e_i}{K_\pm e_j}|\\
&\le\ee^{r_0-r_*}\Tr\ee^{-(r_*-d)A}\Tr\ee^{-(a-r_0-d)A}<\infty .
\end{aligned}
\end{equation}
The unweighted sum over either index above $N$ is at most $\ee^{-dN}$ times the last bound. The same holds in trace norm by the rank-one expansion. Taking adjoints exchanges the two indices.

For two sides of a seam take $\zeta=1/z$. The opposite parameter and velocity are
\[
\beta^\vee(\zeta)=1/\beta(1/\zeta),\qquad
X^\vee(\zeta)=-\zeta^2 X(1/\zeta),\qquad
x_j^\vee=-x_{-j}.
\]
For a tangential change $x_j^\vee=\bar x_j$. By Theorem~\ref{t:radadj}, $B_{X^\vee}\Theta=\Theta B_X$. This identity holds also under the two conjugate finite energy projections. Passing through the finite evolutions and their adjoints gives
\begin{equation}\label{e:unitpair}
\begin{aligned}
\mathcal U(\beta^\vee)\Theta&=\Theta\mathcal U(\beta),\\
\mathfrak b(\mathcal U(\beta^\vee)q,\mathcal U(\beta)v)
&=\mathfrak b(q,v).
\end{aligned}
\end{equation}
Thus both sides can be changed with the paired orthonormal bases $e_i,\Theta e_i$. A spin lift sign acts by $\Pi$, and a full turn still acts as in \eqref{e:bigturn}. All these changes preserve parity.

For a self-sewing, \eqref{e:abstensor} implies $\|T\|_\pi<\infty$. With the ordered slots of \eqref{e:seamtrace}, simultaneous changes of basis replace $T,M$ by
\[
T'=(\id\otimes U^*)T(\id\otimes U),\qquad M'=U^*MU,\qquad
U=\mathcal U(\beta).
\]
For every $W$, cyclicity gives
\[
\Tr((W\otimes M')T')=\Tr((W\otimes UM'U^*)T)=\Tr((W\otimes M)T).
\]
Hence $P_{M'}T'=P_MT$. The change of basis need not preserve energy.

\subsection{A fixed decomposition}
Choose a decomposition $\mathcal D$ into the elementary pieces by analytic circles with compatible collars. Restrict the given spin structure and flat target bundle to the pieces. Orient each internal pairing provisionally. In matched frames insert $e_i,\Theta e_i$ in the two slots and sum. Include on the corresponding slot the actual change of frame if the two frames differ. Use the lift of $\zeta=1/z$ with the half-turn of \eqref{e:capinf} as reference at $z=1$. The other lift inserts $\Pi$. All changes of slot order are graded. In particular an ordinary temporal closure with forward sample multiplier $h$ and sign $\rho$ uses
\[
\Tr\!\left(U(h^{-1})\Pi^{(1+\rho)/2}T\right)
\]
as in \eqref{e:therm}. Reversing a paired edge interchanges the two slots. The form $\mathfrak b$ is symmetric by $\Theta^2=1$. At $z=1$ the inverse lift has derivative square root $\ii^{-1}=-\ii$, so the extra $\Pi$ cancels the graded interchange sign $(-1)^{|e_i|}$. Changes of common trivialization cancel by unitarity and equivariance of $\Theta$. Distinct pairs are even and can be inserted in either order. The contraction converges absolutely by \eqref{e:abstensor} or by the projective norm in \eqref{e:projsew}.

Let $N_{\mathcal D}$ denote this contraction of the $C_U$. Take $g_{\mathcal D}=\ee^{2\tau_{\mathcal D}}g$ adapted to the internal parameters and unchanged on the exterior collars. Such a factor is obtained by extending the required log length ratios with smooth cutoffs in disjoint collars. Set
\begin{equation}\label{e:fixeddecomp}
\begin{aligned}
A_{\mathcal D}(\Sigma,g)
&=M_{\mathcal D}(\Sigma,g)N_{\mathcal D},\\
M_{\mathcal D}(\Sigma,g)
&=\exp(-\mathcal W(g,\tau_{\mathcal D}))
\prod_{U\in\mathcal D} r(U,g_{\mathcal D}).
\end{aligned}
\end{equation}
The difference of two extensions vanishes near every seam. Its Weyl integral on $\Sigma$ is the sum over the pieces, cancelling by \eqref{e:Wcoc}. Hence this expression is independent of the extension.

\begin{proposition}\label{p:moveseam}
The value in \eqref{e:fixeddecomp} is constant under motion of the internal seams through disjoint analytic parametrized circles, with their lifts transported. It obeys \eqref{e:unitrepar} at an exterior boundary. Under a Weyl change fixed on the exterior collars it is multiplied by $\exp\mathcal W(g,\phi)$.
\end{proposition}
\begin{proof}
First work along a differentiable arc with a common analytic collar. Choose adapted metrics $g_s=\ee^{2\tau_s}g$ varying differentiably by shrinking the collars before using the cutoffs. For general normal or tangential motion $x_j^\vee=-x_{-j}$. Hence
\[
\begin{aligned}
\mathfrak b(L_j q,v)&=\mathfrak b(q,L_{-j}v),\\
\mathfrak b(B_{X^\vee}q,v)+\mathfrak b(q,B_Xv)&=0,
\qquad \Re(x_0^\vee+x_0)=0 .
\end{aligned}
\]
The first identity follows from \eqref{e:fullN} and Theorem~\ref{t:radadj}, and the same holds for the other chirality. Transposition gives cancellation of the two actions on the inverse pairing as well. For convergence first fix $j$ and restrict all remaining indices to finite sets. In the matrix of $L_j$, only $E'=E-j$ occurs. For two tests at these indices the weighted factors absorb
\[
\big|\ip{e_{i'}}{L_j e_i}\big|\ee^{-\epsilon(E_i+E_{i'})}
\le C(1+|j|)^2(1+E_i)\ee^{-\epsilon E_i}
\le C_\epsilon(1+|j|)^2 .
\]
The two coefficients in a cross-sewing supply both weights by \eqref{e:abstensor}. In a self-sewing they come from the two slots of the same coefficient. Summing the weighted absolute coefficients and then using $\sum_j (1+|j|)^2|x_j|<\infty$ justifies the cancellation. Differentiation is valid with a reduced weight by Theorem~\ref{t:threedisc}, first on analytic arcs, or by its local germ estimate and the chain rule on differentiable arcs.

Consequently the derivative of the contraction of the $A_U(g_s)$ is the contraction itself times
\[
\frac c{12\pi}\sum_U\int_{U_s}K_{g_s}\dot\tau_s\,\dd\mu_{g_s}
=\frac c{12\pi}\int_\Sigma K_{g_s}\dot\tau_s\,\dd\mu_{g_s}
=\frac{\dd}{\dd s}\mathcal W(g,\tau_s).
\]
This cancels the derivative of the prefactor in \eqref{e:fixeddecomp}. A finite cover of the path suffices. A boundary change supported near one exterior circle can be made on the corresponding elementary piece using \eqref{e:unitrepar}. Interior Weyl changes and the remaining assertion follow by \eqref{e:Wcoc}.
\end{proof}

\section{The four-holed sphere}\label{s:fourholed}
We prove the first change of decomposition by deforming the separating seam. Let $S_0$ be the sphere obtained by capping all exterior boundaries of a piece with at most four ends. Fix a parametrized analytic simple circle $\chi$ on $S_0$, disjoint from the exterior caps, with at most two of them on each side. Denote the two capped spheres obtained after cutting by $S_1,S_2$.

Write $g$ for the metric including the exterior caps and take $g'=\ee^{2\tau}g$ adapted at $\chi$ by changing it in a narrow collar. Write $g_i$ for the metrics on $S_i$ extended by the standard caps. Use $r(S,g)$ also for the scalar on a closed sphere with no further filling. By \eqref{e:Wcoc} and \eqref{e:fixeddecomp} one has
\begin{equation}\label{e:fourratio}
\begin{aligned}
b_\chi&=\frac{r(S_1,g_1)r(S_2,g_2)}{r(S_0,g')},\\
A_\chi&=\ee^{-\mathcal W(g,\tau)}
r(S_1,g_1)r(S_2,g_2) N_\chi
=r(S_0,g)b_\chi N_\chi .
\end{aligned}
\end{equation}
For any two metrics adapted to $\chi$, their log length ratio vanishes on a smaller collar. Extend its two restrictions by zero over the added caps. Their Weyl integrals sum to the original one. Thus numerator and denominator in $b_\chi$ change by the same scalar. Keeping $S_0,\chi$ fixed, one can vary the exterior discs and their states, or the spin and target data, without changing $b_\chi$.

If the seam is parametrized by a Möbius map, send it to the unit circle with its parameter. Let $g_b$ be the metric from the two standard caps there. Since $g_b=g'$ near the circle, we can write
\[
g'=\ee^{2(\phi_1+\phi_2)}g_b,\qquad
g_i=\ee^{2\phi_i}g_b,\qquad
\supp\phi_1\cap\supp\phi_2=\varnothing
\]
on the same sphere, using $z$ and $1/z$ as cap parameters. Since $r(S_0,g_b)=1$, this gives
\[
b_\chi=\exp\big(\mathcal W(g_b,\phi_1)+\mathcal W(g_b,\phi_2)
-\mathcal W(g_b,\phi_1+\phi_2)\big)=1 .
\]
Corollary~\ref{c:circleY} gives $N_\chi=C_{\rm sph}$, the sphere value in the given exterior germs. The vacuum identities include the cases with fewer marked ends.

\begin{theorem}\label{t:fourholed}
For every such separating seam with the given lifts, one has
\begin{equation}\label{e:fourholed}
b_\chi N_\chi=C_{\rm sph},\qquad
A_\chi=r(S_0,g)C_{\rm sph}.
\end{equation}
In particular both decompositions of a local four-holed sphere in a change of pants decomposition give the same tensor on all exterior Hilbert spaces.
\end{theorem}
\begin{proof}
Choose a plane chart in which one side of $\chi$ is bounded, and let $f$ map the unit disc conformally onto that side. Both $f$ and its inverse extend conformally across the analytic boundary by reflection. First change the parameter of $\chi$ to that of $f$ by interpolating the lifted angles. Move the seam along
\[
\begin{array}{ll}
f(\rho z), &1\ge\rho\ge r,\\[2pt]
(1-s)f(rz)+s(f(0)+rf'(0)z),&0\le s\le1 .
\end{array}
\]
Choose a fixed $r>0$ so small that on $|z|\le1+\delta$, after subtracting $f(0)$ and dividing by $rf'(0)$, the derivative of each map in the second line is within $1/2$ of one. For the normalized map $H$, integration along a segment gives
\[
|H(z_1)-H(z_2)|\ge\tfrac12|z_1-z_2|.
\]
The interpolated curves are embedded, and their insides contain a common neighborhood of $f(0)$, since $H(0)=0$ and $|H(z)|\ge1/2$ on $|z|=1$. The exteriors also contain a common open set, near infinity.

Temporarily choose the marked centers in those two open sets, and the exterior discs sufficiently small. Keep their states and the physical metric fixed along the motion. Proposition~\ref{p:moveseam} gives a constant value for $A_\chi$. Positive collar margins exist on a finite cover of the compact parameter interval. At the last circle the round computation applies. Dividing by the same positive $r(S_0,g)$ gives the first equality of \eqref{e:fourholed} on an open set of exterior configurations.

Fix now the original seam. The product of the ordered configuration spaces on its two sides is path connected. Transport the cuts and lifts, choosing the initial data by transport back from the prescribed final data. For finite states the left member $b_\chi N_\chi$ is real analytic locally on this lifted space. Indeed $b_\chi$ is independent of the moving exterior centers. In each of the two fixed capped spheres take small exterior discs, varying by translations in their local charts. Theorem~\ref{t:threedisc} gives a common positive exponent in a neighborhood, and \eqref{e:abstensor} then gives a normally convergent contraction there, also in the complexified parameters. The sphere member is locally analytic by \eqref{e:transY}, \eqref{e:quadY} and a chart with strict radii. Uniqueness propagates the equality along every lifted path.

At any stage one can shrink an exterior disc by a positive factor $\lambda<1$. This precomposes both readings by $\lambda^A$ and is invertible on each finite block. Any fixed centered analytic coordinate acts by the triangular operator \eqref{e:germU}. Thus the equality for small translated discs gives the equality for the original exterior germs on finite vectors. The two sewn tensors with their original collars are continuous by \eqref{e:abstensor}. Density gives the same value on the full exterior tensor product.
\end{proof}

\begin{corollary}\label{c:fixedcuts}
On a sphere with any finite number of analytic boundaries, \eqref{e:fixeddecomp} is independent of the decomposition. On a connected surface of genus $g$, fix $g$ disjoint cuts leaving a connected genus-zero surface. The tensor is independent of the subdivision of this cut surface and of the representatives of the chosen cut system within its isotopy class.
\end{corollary}
\begin{proof}
For a sphere with at least four boundary components use connectivity of the pants graph \cite{Hatcher}. Here each elementary move takes place on a four-holed sphere. When representatives have been fixed on the other pieces, the new circle can be chosen analytic in the interior of this sphere. Indeed embed the compact double real analytically into Euclidean space, for example by a projective embedding of the double followed by the rank-one Hermitian projection associated to a projective point. The nearest point projection is analytic on a smaller tubular neighborhood by the inverse function theorem. Approximate the given smooth interior parametrized circle in $C^1$ by its finite Fourier sums in this embedding and project back. For a close approximation the embedded circle stays in the interior and is isotopic to the original one. Its analytic parametrization extends univalently to a collar by compactness and the local inverse theorem. A finite family with prescribed transverse intersections is handled with the same accuracy.

For a change of representative subdivide an isotopy into finitely many small steps in disjoint annuli, choosing analytic intermediate representatives as above. In one step insert two parallel auxiliary circles bounding the annulus and containing both representatives in its interior. The two representatives may intersect. With just one of them present at a time, the cases of Theorem~\ref{t:fourholed} with fewer exterior ends eliminate the interior subdivision of the annulus and then the auxiliary collars. The same cases eliminate a circle bounding a disc. Thus each step preserves the value. Each elementary move preserves it by that theorem on the four-holed sphere itself. For a specified cut system apply this sphere result before pairing its ends, then use the annuli for a change of representatives.
\end{proof}

\section{Changing a nonseparating circle}\label{s:changehandle}
This section separates a calculation on one marked surface from deformation of the complex structure. We give the exact range of discrete data used in the reduction. For each row of \eqref{e:threehandles} we pull back the spin structure and the flat bundle to the same surface and compare the readings in the coordinates $w$ and $w'=\ii w$.

\subsection{A marked genus-two surface}
Cut each of two unit square tori along a short segment of displacement $(q,q)$, $0<q<1/8$, with $q$ allowed by the common subdivision. Join the two banks crosswise to obtain $\Sigma_*$. It is connected, and the double covering of a torus with two simple branch points gives
\[
2-2g(\Sigma_*)=2(2-2)-2=-2 .
\]
Take one horizontal and one vertical short circle avoiding the slit on each sheet. The horizontal pair $m$ and the vertical pair $m'$ each leave a connected four-holed sphere on cutting. Indeed the preimage of a small disc about the slit is an annulus connecting the two punctured tori, and each selected circle cuts its punctured torus into a pair of pants. Use the ordinary coordinates $w=\ell(y-\ii x)$ and $w'=\ii w$ in the two readings. Choose a nonempty open box $O$ on a single short sheet away from both cuts, all rays, the slit projections and the period edges.

For a given spin structure and flat bundle call the following the comparison on $\Sigma_*$. With both readings pulled back to $w$, require
\begin{equation}\label{e:samplegoal}
N_m(W)=N_{m'}(W).
\end{equation}
Here the subdivisions consist of the two branch pieces and intervening ordinary cylinders. $W$ is any finite word of left or right stresses in $O$, including the empty word. It suffices that each of the two coordinate projections of the centers have no repetitions. Equivalently take smooth tests in sufficiently small boxes with this separation. The $N_\xi$ are the contractions before the metric factors of \eqref{e:fixeddecomp}, including the lifted identifications at the returns. The same fixed parameter and the same state spaces must work at every finite order.

\begin{proposition}\label{p:sample}
With the common limits in Sections~\ref{s:clock}--\ref{s:openbranch}, the comparison \eqref{e:samplegoal} holds for the data pulled back in each row of \eqref{e:threehandles}.
\end{proposition}
\begin{proof}
\step{Frames on the surface with the tips removed}
We use the restricted bundles on the pieces. This avoids solving for a simultaneous trivialization of the two handles. Put $K=\Gamma\times\{1,p\}$, $p=\pi_f$. On the regular part of $\Sigma_*$ pull back the oriented orthonormal frame of the flat torus. Its spin lifts form a two-sheeted cover. Together with the given flat target bundle it defines path transport $T$ with group $K$. In frames at the ends, for composable paths $\beta,\gamma$ with $\beta$ traversed first,
\begin{equation}\label{e:samplepaths}
\begin{aligned}
T(\gamma\beta)&=T(\gamma)T(\beta),&
T(\beta^{-1})&=T(\beta)^{-1},\\
T^{\,b}(\beta)&=b(\beta(1))T(\beta)b(\beta(0))^{-1},&
T(\partial D_j)&=p\quad(j=1,2).
\end{aligned}
\end{equation}
By convention $T$ returns a parallel vector to the designated end frame. In a parallel chart on the lifted path the boundary condition on components thus uses $T^{-1}$. Take a positive circuit in complex angle along $-x$. Its $T$ equals the multiplier of sample values along $+x$ in \eqref{e:spacelap}. Forward time is $+y$. Here $b$ changes frames and $D_j$ is a small disc about a tip. In the regular coordinate $t$ there, the differential of $w-w_j=t^2$ is $2t\,\dd t$. The lift of the flat frame acquires the sign of $(2t)^{-1/2}$ on one circuit, and the target frame extends across the disc. In particular the two successive sheet changes about a branch value multiply to $p$ in either order. Choosing the second frame by one of the paths gives the local exchange $k$ of \eqref{e:halfframe}.

Choose frames at the retained vertices of one refined graph. On each lifted edge and on the paths of a local support use \eqref{e:samplepaths}. In a disc away from the tips the product around each face is one. Around a removed square in the cover the product is $p$. Thus the fine rule of Section~\ref{s:tips} applies. Within a regular chart the endpoint changes $b^{-1}b$ cancel at each internal contraction. A change on an entire chart acts on the free legs by simultaneous transport. At a tip use Proposition~\ref{p:tiprad}, Corollary~\ref{c:firstvac} and \eqref{e:tipnormfinal} for the chosen even root $F_0$. These statements give invariance under the remaining choice of lifted frame and sheet, including a reflected identification. The same argument applies to the stress in \eqref{e:realstress} with its quadratic coordinate factor. The integral is unchanged since the real measure is invariant and the odd variables occur with the dual measures.

\step{The two restrictions to a long collar}
In either direction choose the short cuts in the complement of the time projection of the slit. Each of the two elementary pieces has one tip, two short ends and one long end. To see its parametrization, translate the tip to $w=0$ in its cylinder and project by $z=\exp w$. A circuit of $0$ does not exchange sheets on the short side. A circuit of $1$ does. Thus the two-fold cover of the annulus is $Y^2=z-1$, with precisely the three boundary germs \eqref{e:threebase}. For the splitting piece take the reflected chart. Moving the drawing of the slit changes just the choice of sheets of the same cover.

On a joining piece choose paths from a common point to the short ends in the order of \eqref{e:halfframe}. Denote the two based transports relative to NS by $a,b$. The actual flat-frame transports at the ends are $pa,pb$. The ordered transport round the long end, based on the first segment, is
\[
\big(k\operatorname{diag}(pa,pb)\big)^2
=\operatorname{diag}(pba,pab),\qquad d=ba .
\]
These data identify the restricted bundle with the one used for $D_{a,b}$. Indeed a pair of pants with the tip deleted retracts to a bouquet of three circles. The two based short loops and the tip loop freely generate its fundamental group. The spin factor at the tip is fixed by \eqref{e:samplepaths}. An identification at the common point therefore extends by parallel transport, since every word in the three generators acts alike on both sides. It extends at the filled tip in the $t$-frame. The same proof applies to the reflected piece, giving some long label $d'$ in its own coordinates. We use the same forward orientation on both sections of the intervening cylinder.

Join the two chosen origins by a path $\delta$ in the long collar. If $\Delta x$ is its lifted displacement in short circumferences, take $\theta=\ell\Delta x/2$ on states. This is the negative of the increment of the complex angle. Put $c=T(\delta)$ in the chosen end frames. Transporting one full loop through the annulus gives
\[
(pd')c=c(pd),\qquad d'=cdc^{-1}.
\]
Write $\mathcal U_{x}(c)$ for the end identification at width $x$, including the lift sign. At the common width $P$, Theorem~\ref{t:capunit} gives, with $S=L_0-\bar L_0$ in the respective spaces and $b_0>0$,
\begin{equation}\label{e:longnatural}
V_{d'}^*\mathcal U_{2P}(c)\ee^{\ii\theta S}\ee^{-b_0 A}V_d
=\mathcal U_P(c)\ee^{\ii\theta S}\ee^{-b_0 A}.
\end{equation}

The sign can also be read before taking a limit. In a parallel trivialization, use the forward map from the earlier origin to the later one. The later sample at coordinate $s$ reads the lifted sample at $s+\Delta x$ with the endpoint change $c$. By \eqref{e:spacelap} and \eqref{e:spaceall} the action on a long circle, with argument in units of its own circumference, is
\[
\mathcal U_{2P}(c)S_{2P}(\Delta x/2)
=\mathcal U_{2P}(c)\ee^{-\ii\ell(\Delta x/2)J'}
=\mathcal U_{2P}(c)\ee^{\ii\theta S}.
\]
Here $\mathcal U_x(c)$ acts from label $d$ to label $d'$. In particular $\mathcal U_{2P}(c)V_d=V_{d'}\mathcal U_P(c)$. If the transport path is prefixed by a positive angular loop, replace $c$ by $c(pd)$ and the remaining rotation by $\theta-2\pi$. The product is unchanged since $\mathcal U_x(pd)=\ee^{2\pi\ii S}$ by \eqref{e:spaceall}. Starting instead at the other segment gives exactly the lifted half turn in \eqref{e:halfswap}. Its permutation has sign $(-1)^{|u||v|}$, the input lift supplies $(-1)^{|u|}$, and the long action is $U_l(b^{-1})\Pi_l\ee^{\ii\pi S'}$. All three factors occur on both sides of the comparison. Thus \eqref{e:longnatural} uses the originally specified path, including any change of segment.

The two short returns are read separately in their actual frames. For a late-to-early pairing with forward multiplier $(h,\rho)$ of the sample values, the return transport is $(h^{-1},\rho)$ and the factor at zero angular displacement is $U(h^{-1})\Pi^{(1+\rho)/2}$ by \eqref{e:Wslab} and Section~\ref{s:seam}. On a homogeneous line of parity $j$ this uses
\[
(-1)^j\rho^j=(-1)^{j(1+\rho)/2}.
\]
The first sign comes from moving that leg across the other factors of the even word. With several legs use the single permutation \eqref{e:branchsign} on both contractions. The same factors occur in \eqref{e:fixeddecomp}. All transports just used are restrictions of \eqref{e:samplepaths}. For instance, transports computed on either side of a corner square agree by homotopy of the two paths relative to their endpoints. No two return matrices have been interchanged. This is also why the argument applies to a handle with nontrivial boundary commutator.

\step{Based transports in the two directions}
We spell out the identification of the long ends for noncommuting holonomies. Use two corners on the two sheets over the same point. Factor $p$ out of each full short return along $-x,+y$, and write the remaining matrices as $A_0=\operatorname{diag}(a,b)$, $H=\operatorname{diag}(c_1,d_1)$. Draw a ray to the right from each tip. Let $r$ be transport from the second corner to the first along the lift of a positive loop about the lower tip with its access path. Traverse the square in the order $+x,+y,-x,-y$. The two boundary transports are
\[
d_{\rm I}=c_1^{-1}a c_1 a^{-1},\qquad
d_{\rm II}=d_1^{-1}b d_1 b^{-1}=r^{-1}d_{\rm I}^{-1}r .
\]
Indeed they form the two boundary components of the lifted annulus with opposite orientations after identification by $r$. The flat-frame spin signs of both commutators are one, in agreement with the product of the two tip signs. The first change of sheet has square $p$ and upper right entry $r$. The two rays are crossed in order from below. Thus with $s=d_{\rm I}r$,
\begin{equation}\label{e:samplemarks}
\begin{aligned}
k_r&=\begin{pmatrix}0&r\\p r^{-1}&0\end{pmatrix},&
R_1&=k_r,\qquad R_2=\operatorname{diag}(d_{\rm I},d_{\rm II})k_r^{-1}=k_s^{-1},\\
A_1&=k_r A_0=k_s A_2,&
A_2&=R_2R_1A_0=H^{-1}A_0H=\operatorname{diag}(\hat a,\hat b).
\end{aligned}
\end{equation}
Use $P_r=\operatorname{diag}(1,r)$ on the first pair and $P_s$ on the second. In \eqref{e:halfframe} the changes on the long segments agree as matrices, since $s\hat b=rb$, $\hat a=sr^{-1}a$. Explicitly
\[
\begin{aligned}
B_{a,rbr^{-1}} P_r
&=\operatorname{diag}(1,rb)=B_{\hat a,s\hat b s^{-1}} P_s,\\
(rbr^{-1})a&=(s\hat b s^{-1})\hat a,\qquad
P_r H P_s^{-1}=\operatorname{diag}(c_1,r d_1 s^{-1}).
\end{aligned}
\]
The last matrix acts on the returning short legs. For $(x',y')=(-y,x)$ the three new short transports are $H,\ H R_1,\ H R_2R_1$, by following $+y$ before crossing the old time edge. Thus
\[
A'_0=H,\qquad H'=A_0^{-1},\qquad
R'_i=H R_i H^{-1},\qquad A'_2=(H')^{-1}A'_0H' .
\]
One uses \eqref{e:longnatural} within each direction. No identification between the two long sectors is required. The two relative displacements are $(\Delta y,\Delta x)=(q,q),(q,-q)$, so the two long propagations have opposite angular shifts.

\step{The common scalar}
Choose $O$ inside both short regions. Put $\gamma=\gamma_{F_0}$. A join with short time $s>0$ and long time $t>0$, in units of the short circumference, has the following factorization. Define $N_+$ by the trilinear form in \eqref{e:threeseed} with $r=\ee^{-\ell s}$, $R=\ee^{\ell t}$, using its third slot as output. Then on finite blocks
\begin{equation}\label{e:samplepiece}
\begin{aligned}
N_+&=V_d^*\ee^{-\ell t A'/2}D_{a,b}\ee^{-\ell s A_s},\\
X_{F_0}(t,s)
&=\ee^{-\ell t(A'/2-n/8)}\gamma D_{a,b}
\ee^{-\ell s(A_s-n/2)}
=\gamma\ee^{\ell n(t/8+s/2)}V_d N_+ .
\end{aligned}
\end{equation}
The second equality uses \eqref{e:Dmatrix} and \eqref{e:tipnormfinal}. Reflection gives $N_-V_{d'}^*$ with scalar $\bar\gamma\ee^{\ell n(t'/8+s'/2)}$. For a middle cylinder of short time $l>0$ use $b_0=\ell l/2$ in \eqref{e:longnatural}. Its remaining scalar is $\ee^{\ell nl/8}$. A pair of short cylinders of time $l$ contributes $\ee^{\ell nl/2}$. This includes each short interval cut out for $W$, since its affine stress is exactly \eqref{e:currY} with the cylinder constant. The ordinary angles act on both sides by \eqref{e:spaceall}. These identities extend to the contractions by \eqref{e:projsew} and \eqref{e:abstensor}.

For the horizontal and vertical readings the two time differences between tips are both $q$, and the complementary times on the two short sheets are both $1-q$. Use $PL^\nu$ intervals per unit, with $\nu$ large enough for the tip positions. The decorated uncut graph is the same in both calculations. In fact the quarter turn identifies the sampling squares, the omitted rows and the lifted paths. The tip roots are fixed. For each stress the pullback from $w'=\ii w$ gives $\ii^2=-1$ on the left and $(-\ii)^2=-1$ on the right. In the uncut integral use the two factors $L^{\nu\Delta_*}$ of \eqref{e:tipnormfinal} and the same area factor. Apply Lemma~\ref{l:branchcut} separately in each direction to this one sequence of numbers, with the common alignment obtained from
\eqref{e:alltipmom} by the countable-family and
invariant-polynomial arguments following it. We obtain
\begin{equation}\label{e:sampleequal}
\begin{aligned}
C_* N_m(W)&=Z_m(W)=Z_{m'}(W)=C_*N_{m'}(W),\\
C_*&=|\gamma|^2\exp\!\left(\ell n\Big(\frac{1-q}2+\frac q8\Big)\right)>0 .
\end{aligned}
\end{equation}
Both calculations use the original layer index $\nu$, even when the tip positions require omitting finitely many initial layers. If the tips are divided by $\gamma,\bar\gamma$, both $Z_\xi$ and $C_*$ in \eqref{e:sampleequal} are divided by $|\gamma|^2$. The equality on separated tests gives the point values in the specified boxes by holomorphicity with the other positions fixed. Dividing by the known positive scalar proves \eqref{e:samplegoal}, including when the empty integral vanishes.
\end{proof}

\begin{proposition}\label{p:modgenus}
For each fixed choice of the discrete data for which \eqref{e:samplegoal} holds on $\Sigma_*$, the identity
\begin{equation}\label{e:modgenus}
A_m(\Sigma,g)=A_{m'}(\Sigma,g)
\end{equation}
holds on the entire space of marked genus-two surfaces with those data and every compatible smooth metric $g$. The subscripts denote any refinements preserving the indicated cuts.
\end{proposition}
\begin{proof}
\step{The common metric}
On each torus the map $(x,y)\mapsto(y,x)$, taking coordinates with the initial tip at zero, fixes the slit and interchanges its banks. It induces an anticonformal involution $\iota_*$ of $\Sigma_*$. In a coordinate $t^2=w-w_0$ at an endpoint this lift has the form $t\mapsto\zeta\bar t,\ |\zeta|=1$, and is smooth. It exchanges the base decompositions with conjugation, with cap parameters differing at most by rotations. Choose the widths of the ordinary collars correspondingly. Take any smooth compatible metric and average with its pullback to obtain an invariant $g_0$. Use $\tau_m$ for one system and $\tau_m\circ\iota_*$ for the other. The cap metric is radial, so
\begin{equation}\label{e:modmetric}
\begin{aligned}
M_m(\Sigma_*,g_0)&=M_{m'}(\Sigma_*,g_0),\\
M_m(\Sigma_*,\ee^{2\phi}g_0)
&=\ee^{\mathcal W(g_0,\phi)} M_{m'}(\Sigma_*,g_0)
=M_{m'}(\Sigma_*,\ee^{2\phi}g_0).
\end{aligned}
\end{equation}
This uses only the scalar in \eqref{e:fixeddecomp}. The involution need not preserve the spin or target data. We do not use the singular pullback of the flat metric as $g_0$.

\step{Three fixed exterior slots}
In $O$ choose disjoint discs $w=p_i+r_i z,\ |z|\le1,\ i=1,2,3$, with disjoint slightly larger discs. The centers will be specified below. Choose the same metric $g$ on $\Sigma_*$ making these discs standard caps. For either cut system first remove their interiors in the genus-zero part. This gives a continuous trilinear functional $B_\xi$, $\xi=m,m'$, on the three NS state spaces by Corollary~\ref{c:fixedcuts} and \eqref{e:abstensor}. Hold this functional fixed as the positions in the discs vary.

For a separated stress word inside the discs write $\psi_i(W)$ for its plane state on disc $i$ in the $z$ coordinate, using the vacuum on an empty disc. The left stress in that coordinate is $r_i^2T_w(p_i+r_i z)$ and likewise on the right. The local change is affine. In particular the Schwarzian of the exponential used to pass from the cylinder to the plane has already contributed $-c/24$ in \eqref{e:currY}. For projected positions strict on both axes,
\[
B_\xi\left(\bigotimes_i\psi_i(W)\right)
=M_\xi(\Sigma_*,g)\,N_\xi(W),
\]
where the same coordinate factors are included in $W$ on the right. To see this, use the short cylinder cuts between successive insertions. These become geometric circles in the exponential coordinate and contribute factor one by the disjoint-support
calculation for a parametrized circle following
\eqref{e:fourratio}. Opening an additional little disc about a mark can first be done in a metric making it a standard cap. Upon filling it the same capped sphere is recovered, regardless of the state. The compensating Weyl factor returns the reading to $g$. Regrouping the marks in the three original discs uses only genus-zero moves, with the original cuts held fixed.

By \eqref{e:samplegoal} and \eqref{e:modmetric} these two trilinear evaluations agree. They are continuous on the whole separated configuration space in the three discs. Locally choose disjoint small discs about the individual points, refine the remaining sphere part, and use the locally uniform weighted convergence in Theorem~\ref{t:threedisc}. Equivalently, move each marked point in its own small disc by \eqref{e:transY} using a fraction of the margin in \eqref{e:abstensor}. The configurations with both projections strict are dense. Hence equality holds on any collection of mutually disjoint concentric mode contours within the respective discs.

Use different radii, in order from the inside out. The mode integral on one contour is
\[
\frac1{2\pi\ii}\oint z^{-1} r_i^2 T_w(p_i+r_i z)\,\dd z
=\frac1{2\pi\ii}\oint\sum_{j\in\Z}L_j z^{-j-3}\,\dd z
=L_{-2}.
\]
The right mode uses the conjugate coordinate and opposite orientation. The integrals act on the continuous point values, with normal convergence of the mode expansions by \eqref{e:modetrace} at the distinct radii. Thus
\begin{equation}\label{e:moddisc}
(B_m-B_{m'})\left(\bigotimes_{i=1}^3
L_{-2}^{j_i}\bar L_{-2}^{k_i}\Omega\right)=0
\quad(j_i,k_i\ge0).
\end{equation}
All six degrees may be chosen independently. Each tuple uses only a finite word.

\step{Varying the caps}
With the exterior unchanged, replace the inside of a disc using
\begin{equation}\label{e:schiffer}
W_s(z)=z(1+2s/z^2)^{1/2},\qquad
\eta_s(y)=1/W_s(1/y)=y(1+2sy^2)^{-1/2}.
\end{equation}
The lift begins at $s=0$. The first map is univalent for $|z|>\sqrt{2|s|}$. Equality of the squares of two values implies equality or opposition of the arguments, and $W_s$ is odd and nonvanishing. The new cap is the bounded side of its image circle. In the resulting capped sphere we can use the first map on the exterior and the identity on the interior. In the coordinate at infinity $\eta_s$ is the time-one flow of $-sy^3\partial_y$. With the metric factor left out, its state $V_s$ therefore satisfies
\[
\begin{aligned}
\mathfrak b(q,V_s)
&=\mathfrak b(U(\eta_s)q,\Omega)\\
&=\mathfrak b\big(q,\exp(-s L_{-2}-\bar s\bar L_{-2})\Omega\big).
\end{aligned}
\]
The transpose here uses a bilinear pairing. By $[L_2,L_{-2}]=4L_0+c/2$,
\begin{equation}\label{e:capheat}
\begin{aligned}
L_2 L_{-2}^j\Omega
&=\sum_{a=0}^{j-1}(8a+c/2)L_{-2}^{j-1}\Omega
=4j(j-1+c/8)L_{-2}^{j-1}\Omega,\\
\|L_{-2}^j\Omega\|^2&=4^j j!(c/8)_j,\\
\|\ee^{\epsilon A}V_s\|^2
&=\left(\sum_{j\ge0}\frac{(c/8)_j}{j!}
(4\ee^{4\epsilon}|s|^2)^j\right)^2
=(1-4\ee^{4\epsilon}|s|^2)^{-c/4}.
\end{aligned}
\end{equation}
The last line uses orthogonality in the two weights and holds when $2\ee^{2\epsilon}|s|<1$. By Cauchy--Schwarz on a larger bidisc, the vector series converges absolutely locally, allowing the two chiral parameters to vary independently. The first calculation on finite $q$ now identifies the actual vector by density.

Use an independent $s_i$ at each of the three discs. Extend the metric smoothly into each new cap, keeping the exterior metric and the product collars fixed. Let $a_i(s_i)>0$ be the new cap scalar from \eqref{e:metricr}. The contractions with the new caps are genuine sphere sewings after the chosen cuts. Thus the difference on the new surface is
\begin{equation}\label{e:modcaps}
(A_m-A_{m'})(\Sigma_{\mathbf s},g_{\mathbf s})
=\left(\prod_{i=1}^3 a_i(s_i)\right)
(B_m-B_{m'})\left(\bigotimes_{i=1}^3 V_{s_i}\right).
\end{equation}
The second factor is real analytic. It vanishes by \eqref{e:moddisc} and \eqref{e:capheat}.

\step{An open set of marked surfaces}
The complex cotangent space of Teichmüller space at a marked genus-two surface is $H^0(K^2)$ by the Beltrami differential description \cite{ImayoshiTaniguchi}. It has dimension three by Riemann--Roch, since $K^{-1}$ has negative degree. Take a basis $f_l(w)\,\dd w^2$, $1\le l\le3$, on the chosen box of the single sheet. The evaluation vectors $(f_l(p))_{l=1}^3$ for $p\in O$ span $\C^3$. A linear relation valid on $O$ would continue over the whole connected surface. Choose three distinct $p_i$ giving an invertible matrix and then disjoint radii $r_i>0$.

In the $i$-th disc the velocity at zero is $z^{-1}\partial_z$. To represent the variation on a fixed smooth surface, interpolate from the identity near the center to $W_{s_i}$ near the boundary using a radial cutoff $\chi$. The resulting Beltrami coefficient on the transition region has first variation $\partial_{\bar z}(\chi(z)z^{-1})$. With the pairing normalized by $1/\pi$ times area, Stokes' formula gives
\[
\begin{aligned}
\frac1\pi\int_{|z|<1}r_i^2 f_l(p_i+r_i z)
\partial_{\bar z}(\chi(z)z^{-1})\,\dd^2 z
&=\frac1{2\pi\ii}\oint_{|z|=1}
r_i^2 f_l(p_i+r_i z)z^{-1}\,\dd z\\
&=r_i^2 f_l(p_i).
\end{aligned}
\]
These three rows remain independent. The small Beltrami coefficients depend holomorphically on the parameters and project holomorphically to Teichmüller space. The inverse function theorem gives an open neighborhood of the marked complex structure. Use \eqref{e:Wcoc} to transfer the equality to every compatible metric in it.

At any other marked surface choose analytic representatives of both cut systems and three discs away from their union. The same construction gives a connected parameter chart and \eqref{e:modcaps} there, with its own fixed exterior rows. Its vanishing is equivalent to that of the real analytic second factor since the first factor is positive. If the equality holds on a nonempty open subset of the chart it holds throughout. The set of points where it holds in a neighborhood is therefore open and closed. Teichmüller space is connected, and all discrete data are transported by the marking. This proves \eqref{e:modgenus}.
\end{proof}

\subsection{Three comparisons on the double of a torus with one boundary}
Let $U$ be a one-holed torus with all boundary data fixed. For each nonperipheral simple circle $\xi$ in $U$, cut along $\xi$ and pair the two new ends of the resulting three-holed sphere. Write $J_\xi$ for the retained boundary state in outgoing convention. Its Hilbert norm is finite by \eqref{e:abstensor}. Form $DU$ by gluing $U$ to its reflection with the ordinary positive pairing on the common boundary. Internal traces retain their given lifts.

Suppose $\alpha,\beta$ meet once. Choose orientations giving an integral basis and let $\zeta$ have slope $[\alpha]+[\beta]$. The three pairwise intersection numbers in absolute value are one. This use of homology only specifies curves. The transport on $\zeta$ is read on its based path. We require the comparisons on the marked sample for precisely the following pairs of cut systems, pulling back the full data of $DU$ in each row,
\begin{equation}\label{e:threehandles}
\begin{array}{c|c}
m&m'\\ \hline
(\alpha,\bar\alpha)&(\beta,\bar\beta)\\
(\alpha,\bar\alpha)&(\beta,\bar\zeta)\\
(\alpha,\bar\beta)&(\beta,\bar\zeta)
\end{array}
\end{equation}
Each row specifies an ordered pair of circles meeting once on either half. Their regular neighborhood is a torus with one boundary and their exterior up to the boundary of the half is an annulus. Thus the oriented neighborhoods of the two crosses, followed by extensions across the annuli, give a marking from the sample. The orientations may be chosen independently for the unoriented circles.

Here is the corresponding check at the common boundary. Choose a path from its base point to the crossing of $X=\bar\alpha,\ Y=\bar\beta$ with intersection $-1$. Use right-to-left composition and the boundary word $d(X,Y)=Y^{-1}XYX^{-1}$. The two twists $Y\mapsto XY$ and then $X\mapsto XY^{-1}$ in the new basis can be performed away from the boundary. They preserve its based word, since
\[
d(X,XY)=Y^{-1}X^{-1}X(XY)X^{-1}
=d(X,Y)=Y^{-1}(XY^{-1})Y(YX^{-1})=d(XY^{-1},Y).
\]
If the full short returns in the first row are $p x,p y$, the three pairs of words and labels relative to NS are
\[
\begin{array}{c|c}
(X,Y)&(x,y)\\
(X,XY)&(x,p x y)\\
(XY^{-1}X^{-1},XY)&(xy^{-1}x^{-1},p x y)
\end{array}
\]
Indeed in the flat frame of the filled torus the simple primitive slopes have zero tangent winding, so $p y_2=(p x)(p y)$. The boundary spin is bounding, since all spin structures differ from one extending over the filling disc by a class evaluating trivially on the boundary. Its target transport may be a nontrivial commutator. The transverse lift is fixed by the ordinary pairing in the definition of $DU$. A change of access path conjugates both words and changes the connecting transport $r$ of \eqref{e:samplemarks} with them.

\begin{proposition}\label{p:onehandle}
If \eqref{e:samplegoal} holds on the three pullbacks in \eqref{e:threehandles}, then $J_\alpha=J_\beta$ on the whole boundary Hilbert space.
\end{proposition}
\begin{proof}
Write $Z_{\xi,\eta}$ for the value of \eqref{e:fixeddecomp} with cuts $(\xi,\bar\eta)$. After opening those cuts, the common boundary is a separating seam in a four-holed sphere. Use Theorem~\ref{t:fourholed} to keep this seam. Reflection reverses the order of the homogeneous legs and takes the adjoint by \eqref{e:inversion}. The factors in \eqref{e:fixeddecomp} are real and reflection invariant. In a homogeneous basis of the common boundary one obtains
\begin{equation}\label{e:handlesquare}
Z_{\xi,\eta}
=\sum_i\overline{\ip{e_i}{J_\eta}}\ip{e_i}{J_\xi}
=\ip{J_\eta}{J_\xi}.
\end{equation}
By Proposition~\ref{p:modgenus} the three rows give, in order,
\[
\begin{aligned}
\|J_\alpha\|^2&=\|J_\beta\|^2,\\
\|J_\alpha\|^2&=\ip{J_\zeta}{J_\beta},\\
\ip{J_\beta}{J_\alpha}&=\ip{J_\zeta}{J_\beta}.
\end{aligned}
\]
Consequently
\[
\|J_\alpha-J_\beta\|^2
=\|J_\alpha\|^2+\|J_\beta\|^2-2\Re\ip{J_\beta}{J_\alpha}=0.
\]
Only the common boundary pairing was used for positivity. The argument applies to zero vectors as well and requires no positivity of any signed internal trace.
\end{proof}

\subsection{Passage to arbitrary genus}
\begin{theorem}\label{t:curvedsew}
Fix an admissible parameter for the factor under consideration. For the data of Theorem~\ref{h:input}, the following
amplitude is independent of the decomposition.
\begin{equation}\label{e:anygenus}
\mathcal A_M(\Sigma,g)
=\exp\left(-\mathcal W(g,\tau_{\mathcal D})
+\sum_{U\in\mathcal D}(\mathcal W(g_*,\sigma_U)-b_*)\right)
N_{\mathcal D}.
\end{equation}
Here $\Sigma$ is a compact oriented spin Riemann surface with a flat $\Gamma$-bundle, parametrized analytic boundary components with positive collars and compatible metric $g$ cylindrical on the boundary collars. Closed surfaces are allowed. The tensors are equivariant under isomorphisms with their lifts, satisfy sewing including traces, and obey
\[
\begin{aligned}
\mathcal A_M(\Sigma,\ee^{2\phi}g)
&=\ee^{\mathcal W(g,\phi)}\mathcal A_M(\Sigma,g),\\
\mathcal A_M({\rm cyl}_{s,\theta})
&=\ee^{-s(A-n/4)}\ee^{\ii\theta S}\qquad(s>0).
\end{aligned}
\]
The first line is for $\phi$ vanishing in the prescribed collars. Reflection gives the adjoint, and the double with ordinary boundary pairing gives the squared Hilbert norm.
\end{theorem}
\begin{proof}
Proposition~\ref{p:sample} supplies all three comparisons required by Proposition~\ref{p:onehandle}. On a one-holed torus the slopes of unoriented nonperipheral simple circles are primitive integer pairs modulo sign. Adjacent convergents in the continued fraction of a rational slope satisfy $|p_jq_{j-1}-p_{j-1}q_j|=1$, starting with $1/0$. Thus Proposition~\ref{p:onehandle} compares any two such cuts through a finite chain. For a closed torus first remove a small disc away from both representatives and fill it at the end. Its boundary has the induced bounding spin structure and trivial target holonomy. The disc case of Theorem~\ref{t:fourholed} removes the auxiliary seam.

For a stable surface any two pants decompositions are related up to isotopy by moves in four-holed spheres and one-holed tori \cite{Hatcher}. Choose analytic representatives and compare isotopic curves by the annuli in Corollary~\ref{c:fixedcuts}. The local moves give equal tensors on all exterior states by Theorem~\ref{t:fourholed} and the preceding paragraph. Apply these equalities with the remaining circles fixed. All remaining contractions converge absolutely by \eqref{e:abstensor}. Disc-bounding and parallel curves can be deleted by the same sphere result. Discs, annuli and spheres use their elementary evaluations. This proves independence of \eqref{e:anygenus} with the original spin and bundle restrictions.

To sew, take a decomposition containing the proposed circle. The products of the $r$'s on the two pieces give exactly the product after sewing, and $\tau_{\mathcal D}$ can vanish on the fixed product collar. Thus the $\mathcal W$ integrals add. For a self-sewing the collection of elementary pieces is unchanged. The contraction in either case is precisely that of the given Hilbert spaces. Equations \eqref{e:unitmatrix} and \eqref{e:unitpair} justify changes of parametrization and removal of the finite projections. For every choice of inputs and outputs, \eqref{e:abstensor} and \eqref{e:seamtrace} give a trace-class operator and identify each self-sewing with its partial trace, with the indicated spin and frame insertion. The metric and cylinder laws follow from Proposition~\ref{p:moveseam} and \eqref{e:metriccyl}. Transport of all choices by a lifted isomorphism preserves the expression. Reflection conjugates the germs and reverses the order, so \eqref{e:inversion} gives the adjoint on each piece. The real scalars are unchanged. Sewing to the reflection with the positive pairing gives the squared norm by an orthonormal basis expansion.
\end{proof}

\subsection{Local current identities on the sewn surface}
Under the hypotheses of Theorem~\ref{t:curvedsew} insert the current by \eqref{e:currY} in a small NS disc at a regular point. Let $v$ be a finite state on a circle of spin $\sigma$, with $Av=Ev$. For the current of weight $h\in\{1,3/2,2\}$, put
\begin{equation}\label{e:sewlocal}
\begin{aligned}
\mathcal R_{\sigma,h}&=
\begin{cases}
\tfrac12+\Z,&\sigma=-1\ (\NS),\ h=3/2,\\
\Z,&\text{otherwise},
\end{cases}\\
\operatorname{Sing}_{z=0}F(z)v
&=\sum_{\substack{r\in\mathcal R_{\sigma,h}\\-h<r\le E}}
(F_r v) z^{-r-h}.
\end{aligned}
\end{equation}
Indeed the annulus expansion of \eqref{e:currY} holds on every finite test row. Since $A F_r v=(E-r)F_r v$ and $A\ge0$, $F_r v=0$ for $r>E$. For a Ramond supercurrent use the chosen square root of $z$. If $f(z)=\sum_{p\ge p_0}f_pz^p$ is meromorphic with the complementary spin, then in this coordinate
\begin{equation}\label{e:sewtest}
\Res_{z=0} f(z)F(z)v\,\dd z
=\sum_{\substack{r\in\mathcal R_{\sigma,h}\\p_0+1-h\le r\le E}}
f_{r+h-1} F_r v .
\end{equation}
Indeed $p-r-h=-1$. Only the singular part of $F(z)v$ enters for $p_0\ge0$. For $p_0<0$ the lower limit retains the necessary regular terms as well.

For a test differential $f(z)(\dd z)^{1-h}$, multiply by $F(z)(\dd z)^h$ and integrate the resulting one-form, keeping the affine coordinate for the inhomogeneous stress term. To pass through a seam, isolate a smaller annulus with two auxiliary boundary circles on either side. A marked disc inside this annulus can be placed on either side of the original seam by changing the intermediate circle. Theorem~\ref{t:fourholed}, applied in the annulus with that disc removed, gives the same value with the same lift. Thus the two sides of the integral are boundary values of the same local insertion. Explicitly in $\zeta=1/z$ their two tensor powers multiply by
\[
\left(\frac{\dd z}{\dd\zeta}\right)^{1-h}
\left(\frac{\dd z}{\dd\zeta}\right)^h
=\frac{\dd z}{\dd\zeta}.
\]
For $h=3/2$ the same square root occurs in both factors. The sign for placing an odd insertion in slot $i$ is $(-1)^{\sum_{j<i}|v_j|}$. The seam orientations are opposite, so the two contour integrals cancel. Inversion has zero Schwarzian. For a nonprojective coordinate use a projective chart $y=y(z)$ on the uniformizing cover. The difference
\[
T_z(z)-\frac c{12}\{y,z\}\id=y'(z)^2 T_y(y(z))
\]
transforms quadratically by \eqref{e:covU}. Two such $y$'s differ locally by a Möbius map and give the same correction. Its pairing with $f$ contributes $(c/12)\Res_z(f\{y,z\})\id$ to the integral with $T_z$, zero at an ordinary center if $f$ is regular there. The remaining local residues are given by \eqref{e:sewtest}. One can choose all annuli with strictly positive margins and first take Laurent polynomials, then pass to analytic tests using \eqref{e:modetrace} and \eqref{e:abstensor}.

In particular take successively two nested odd contours with constant test in an ordinary flat disc. Subtracting the two contour orders includes the odd interchange sign. From \eqref{e:fullN} and \eqref{e:transY},
\[
\{G^+_{-1/2},G^-_{-1/2}\}=2L_{-1},\qquad
\mathcal Y(2L_{-1}v,z)=2\partial_z\mathcal Y(v,z).
\]
On a Ramond cylinder the zero modes instead give
\begin{equation}\label{e:Rclock}
\tfrac12\{G_0^+,G_0^-\}=L_0-n/8,\qquad
\frac{\ell}{2}\sum_{\tau=\pm}
\{G_0^{\tau,+},G_0^{\tau,-}\}
=\ell(A-n/4)=H_{\rm abs}.
\end{equation}
These are equalities on each finite block. Since the zero modes preserve the blocks, the orthogonal sum of the nonnegative operators on the left gives the same self-adjoint generator.

\section{The normal cover and the affine torus}\label{s:cover}
Return to the compact connected smooth Ricci-flat Kähler manifold $(X,g_X)$ of complex dimension $d$ with a nonzero parallel holomorphic volume form. The Beauville--Bogomolov decomposition \cite{Beauville} and the isometric de Rham decomposition of the simply connected cover give a finite local isometry, holomorphic for the given complex structure, from a product of a flat torus and simply connected compact nonflat factors. We use the splitting for the given metric. To make the cover normal let $\Lambda^{(0)}$ denote its translation subgroup in the deck group of the universal cover. Replace it by
\[
\bigcap_{\gamma\in\pi_1(X)}
\gamma\Lambda^{(0)}\gamma^{-1}.
\]
This is the kernel of the action on finitely many cosets. It still acts trivially on every nonflat factor and by translations on the Euclidean space $V$. Denoting its translation lattice by $2\pi\Lambda$, we have
\begin{equation}\label{e:targetcover}
Y=T\times\prod_{i\in I}M_i,\qquad
T=V/(2\pi\Lambda),\qquad X=Y/G,\qquad
d=d_0+\sum_{i\in I}n_i .
\end{equation}
Here $d_0=\dim_{\C}V,\ n_i=\dim_{\C}M_i$, and the finite group $G$ acts freely on $Y$. The parallel complex structure preserves each irreducible nonflat summand. Indeed an off-diagonal component would intertwine two distinct factors of the product holonomy group, one acting trivially on the other summand. There are no invariant vectors on a nonflat irreducible summand. Its real irreducibility implies complex irreducibility for the preserved complex structure, and its complex dimension is at least two since a Ricci-flat complex curve is flat. The action of $G$ is affine unitary on $T$ and permutes isometric nonflat factors by holomorphic isometries.

Choose a representative $M$ of each such orbit and maps $s_i:M\to M_i$ induced by deck transformations. For $a,b\in G$ define
\begin{equation}\label{e:targettransport}
\begin{aligned}
\gamma(b,i)&=s_{bi}^{-1}b|_{M_i}s_i\in\Gamma,\\
\gamma(a,bi)\gamma(b,i)
&=s_{abi}^{-1}a|_{M_{bi}}s_{bi}s_{bi}^{-1}b|_{M_i}s_i
=\gamma(ab,i),
\end{aligned}
\end{equation}
where $\Gamma$ is the image on $M$ of the stabilizer of its index. The stabilizer need not preserve a separate volume form. Apply the preceding construction once per representative with $u=2\sqrt\pi\,t$. There are finitely many representatives, so their parameter thresholds have a common positive lower bound for any fixed choice of the required geometric tests. In the flat coordinates use
\[
\Lambda_t=(\sqrt2\,t)^{-1}\Lambda,\qquad
T_t=V/(2\pi\Lambda_t),\qquad
S_{\rm b}(Y_0)=\frac1{4\pi}\int_\Sigma |\dd Y_0|^2 .
\]
The affine translations are scaled by the same factor as the lattice. The letter $Y_0$ denotes a section, as distinguished from the covering space $Y$. All factors will use a single flat right principal $G$-bundle with specified boundary frames. We adopt $[p b,y]=[p,by]$, so a section has end value $b^{-1}y$ on a positive circuit with transport $b$.

\subsection{Components and oscillator measure}
We describe the flat factor including its given affine holonomies. The untwisted scalar case of compact boson sewing is treated in \cite[\S8.6]{GKR}. For a general affine bundle we compute the integral classes and the matching conditions along a seam below. If $d_0=0$ the entire flat factor is the one-dimensional even unit.

Fix a lift $b^{-1}y=Ly+2\pi a$ of the inverse action on $T_t$. Choose $s$ divisible by the order of $b$ and set
\[
F=\ker(1-L),\qquad P_F=s^{-1}\sum_{k=0}^{s-1}L^k,\qquad
\Lambda_F=\Lambda_t\cap F .
\]
For a smooth lifted section around the circle, let $l\in\Lambda_t$ be given by $Y_0(\varphi+2\pi)=LY_0(\varphi)+2\pi(a+l)$. There is a unique decomposition
\begin{equation}\label{e:affineloop}
\begin{aligned}
Y_0(\varphi)&=y+c_l+w\varphi+x(\varphi),&
y&\in F,\qquad w=P_F(a+l),\\
c_l&=2\pi(1-L)^{-1}_{F^\perp}(1-P_F)(a+l),&
x(\varphi+2\pi)&=Lx(\varphi),\quad \int_0^{2\pi}P_F x\,\dd\varphi=0 .
\end{aligned}
\end{equation}
Indeed the constant term of the boundary difference fixes $w,c_l$ by the two orthogonal projections, and $y$ is the average of $P_F(Y_0-w\varphi)$. A change $Y_0\mapsto Y_0+2\pi k,\ k\in\Lambda_t$, changes
\[
l\mapsto l+(1-L)k,\quad c_l\mapsto c_l+2\pi(1-P_F)k,
\quad y\mapsto y+2\pi P_F k .
\]
Changing $a$ by $k_0\in\Lambda_t$ changes $l$ by $-k_0$. Thus after fixing the representative of each component, the position, momentum and component labels are
\begin{equation}\label{e:flatlabels}
y\in F/(2\pi\Lambda_F),\qquad
p\in\Lambda_F^*,\qquad
[l]\in\Lambda_t/(1-L)\Lambda_t .
\end{equation}
The positions have Euclidean Haar measure and the momenta are normalized by $(p,\Lambda_F)\subset\Z$. The possible slopes form $P_Fa+P_F\Lambda_t$, with
\[
\begin{gathered}
\Lambda_F\subseteq P_F\Lambda_t\subseteq s^{-1}\Lambda_F,\\
0\longrightarrow\frac{\Lambda_t\cap F^\perp}{(1-L)\Lambda_t}
\longrightarrow\frac{\Lambda_t}{(1-L)\Lambda_t}
\xrightarrow{P_F}P_F\Lambda_t\longrightarrow0 .
\end{gathered}
\]
The first inclusion follows from the fixed vectors, the second from the finite average. Both projected lattices have full rank in their respective summands. Since $1-L$ is invertible on $F^\perp$, the kernel in the second line is finite. Each slope occurs with this multiplicity. The slope zero occurs precisely when $(1-L)c=2\pi(a+l)$ is solvable, that is, when $b$ has a fixed point on this factor.

With the boundary inner product using $\dd\varphi/(2\pi)$, let $A_\partial=\sqrt{-\partial_\varphi^2}$ on the linearly twisted real sections. Use real orthonormal coordinates for the nonzero eigenvalues $\lambda$, repeated with multiplicity. The boson boundary space is
\begin{equation}\label{e:bosonH}
\begin{aligned}
\mu_b&=\bigotimes_{\lambda>0}
\sqrt{\lambda/\pi}\,\ee^{-\lambda x_\lambda^2}\,\dd x_\lambda,\\
\HH_{{\rm b},b}
&=\bigoplus_{[l]} L^2(F/(2\pi\Lambda_F),\dd y)\otimes L^2(\mu_b).
\end{aligned}
\end{equation}
The position measure has mass one in dimension zero. Since the frequencies are finite unions of shifted integer sequences,
\[
\int \|x\|_{H^{-\delta}}^2\,\dd\mu_b
=\sum_{\lambda>0}\frac{(1+\lambda^2)^{-\delta}}{2\lambda}
<\infty\qquad(\delta>0).
\]
The normalized characters $\vol(F/(2\pi\Lambda_F))^{-1/2}\ee^{\ii(p,y)}$ times finite products of normalized Hermite polynomials give an orthonormal basis on each component. Completeness follows by conditioning on initial finite sets of frequencies.

For a change of frame $hY_0=HY_0+2\pi d_1$, let $(L',a')$ refer to $(hbh^{-1})^{-1}$. Substitution in \eqref{e:affineloop}, using $L'H=HL$, gives
\[
\begin{aligned}
l'&=H(a+l)+(1-L')d_1-a'\in\Lambda_t,\\
w'&=Hw,\quad y'=Hy+2\pi P_{F'}d_1,\quad x'=Hx .
\end{aligned}
\]
Apply the preceding representative change if necessary. Products of two lifts differ from the chosen lift of the product only by a lattice translation. Pullback of wave functions by $h^{-1}$ thus gives a genuine unitary action $U(h)$. In particular $b^{-1}Y_0(\varphi)=Y_0(\varphi+2\pi)-2\pi l$. Restoring the representative by $2\pi l$ gives
\begin{equation}\label{e:bturn}
(y,x)\longmapsto(y+2\pi w,Lx),\qquad
U(b)|_{p,\,{\rm osc.\ vac.}}=\ee^{2\pi\ii(p,w)} .
\end{equation}
Reversal of the circle replaces $L,a,l$ by $L^{-1},-L^{-1}a,-L^{-1}l$. In particular $w$ changes sign and $c_l$ is unchanged. Reversal and complex conjugation give the Hilbert dual identification.

\subsection{Relative classes of sections}
Let $\mathcal T$ be the affine torus bundle of the chosen principal bundle. Write $E$ for its real linear flat bundle and $\mathscr L$ for the parallel lattice system with fiber $\Lambda_t$. Begin with smooth fixed boundary loops. There is an obstruction
\[
o(\mathcal T,Y_\partial)\in
H^2(\Sigma,\partial\Sigma;\mathscr L).
\]
Indeed extend over the relative one-skeleton by connectedness of the fiber. In a trivialization on each face take the winding on its boundary in units of $2\pi$. Changes of chart act on these windings by linear lattice transport. Changing the extension on the edges adds the coboundary of an arbitrary relative one-cochain. Thus all faces can be filled precisely when the obstruction vanishes. A homotopy of the prescribed loops can be inserted in a collar, so the criterion is constant on each tuple of boundary components of the loop spaces.

When the class is nonzero take the corresponding amplitude to be zero. Otherwise choose a reference extension. The difference from it is a section of $E/(2\pi\mathscr L)$, zero on the boundary. Its integral windings on the edges are a cocycle. Changing the lifts at vertices adds a coboundary. There is no further choice on filling a face up to homotopy, since the fiber has $\pi_2=0$. Hence the set of relative classes is a torsor for
\begin{equation}\label{e:bclasses}
H^1(\Sigma,\partial\Sigma;\mathscr L).
\end{equation}
In particular two extensions are in the same class exactly when their difference has a global lift to $E$ zero on the boundary. In one direction lift a relative homotopy starting at zero, and in the other take the straight homotopy of the lift. All statements include the closed case with absolute cohomology.

Work one connected component at a time. For each class $\alpha$ minimize $S_{\rm b}$ by adding a section of $E$ with zero boundary values. With boundary the Dirichlet Laplacian is positive. In the closed case the source in the Poisson equation is orthogonal to parallel sections by integration by parts. The minimizing derivative is unique, and the ambiguity in the position is exactly
\begin{equation}\label{e:bparallel}
W/\Gamma_W,\qquad W=H^0(\Sigma,\partial\Sigma;E_{\rm flat}),\qquad
\Gamma_W=2\pi H^0(\Sigma,\partial\Sigma;\mathscr L),
\end{equation}
where $E_{\rm flat}$ denotes the locally constant system. Use the norm of a value at one point on $W$, and put $a_0=\dim_\R W$. This space is zero in the presence of any exterior boundary.

The group in \eqref{e:bclasses} is finitely generated. Tensoring a finite cellular cochain complex with $\R$ identifies its free quotient with a full lattice in real cohomology. For a basis of this quotient let $\omega_j$ be the differences of the corresponding minimizing derivatives from a reference derivative $\omega_0$. They are closed, coclosed and have zero tangential restriction at the boundary. Their real classes are $2\pi$ times the given basis. A relatively exact linear combination has a harmonic potential with zero boundary value, or a parallel potential in the closed case, so its derivative is zero. Consequently the $\omega_j$ are linearly independent and
\[
S_{\alpha(z,\nu)}
=\frac1{4\pi}\left\|\omega_0+\sum_{j=1}^b z_j\omega_j\right\|^2
\ge c_1 |z|^2-C,\qquad z\in\Z^b,\quad
\nu\in H^1_{\rm tors}.
\]
Here torsion maps to zero in real cohomology, so the corresponding derivative differences vanish. The finite torsion sum still counts each class separately. This proves convergence of the classical sum at fixed smooth data.

\subsection{The boson kernel}
Write $\det_\zeta D=\exp(-\zeta_D'(0))$ for a positive elliptic operator, with a prime if zero modes are omitted. Denote the nonnegative connection Laplacian on $E$ by $\Delta$, its Dirichlet realization by $\Delta_D$, and the area of a connected component by $V_\Sigma$. With $r_b=\dim_\R F$ for a single boundary, set
\begin{equation}\label{e:bconstants}
\begin{aligned}
\mathfrak b_b&=(2\pi)^{-r_b/4}
\det{}'_\zeta(2A_\partial)^{-1/4},\\
\mathcal A_{\rm b}(y,x)
&=(\det_\zeta\Delta_D)^{-1/2}\prod_i\mathfrak b_{b_i}
\sum_\alpha \exp\left(-S_\alpha(y,x)
+\tfrac12\ip{x}{A_\partial x}\right),\\
Z_{\rm b}
&=\left(\frac{\sqrt{V_\Sigma}}{2\pi}\right)^{a_0}
\vol(W/\Gamma_W)(\det{}'_\zeta\Delta)^{-1/2}
\sum_\alpha \ee^{-S_\alpha}.
\end{aligned}
\end{equation}
The second line is for a component with boundary and uses the direct sum of its boundary operators. The third is for a closed component. We verify both the meaning and the sewing constants of these formulas.

Fix smooth reference loops in the selected components. The Dirichlet-to-Neumann operator $N$ uses the outgoing normal and our normalized boundary measure. For a smooth linear variation $\phi$ of the loops,
\[
S_\alpha(\phi)=S_\alpha(0)
+\ip{\partial_\nu Y_\alpha}{\phi}
+\tfrac12\ip{\phi}{N\phi}.
\]
This follows by integration by parts of the harmonic extension of $\phi$, with the factor $1/(4\pi)$ in the action. On a product collar of length $l>0$, solving $-f''+\lambda^2 f=0$ with its two endpoint values gives the matrix
\[
\begin{pmatrix}D_l&-K_l\\-K_l&D_l\end{pmatrix},
\qquad D_l(\lambda)=\lambda\coth(l\lambda),\qquad
K_l(\lambda)=\lambda/\sinh(l\lambda),
\]
with both functions valued at $1/l$ at zero. Eliminating the inner data using the remaining operator $N_{\rm int}\ge0$ gives
\[
N-A_\partial=(D_l-A_\partial)
-K_l(D_l+N_{\rm int})^{-1}K_l .
\]
Here $D_l\ge l^{-1}$ and both $D_l-A_\partial$ and $K_l$ decay exponentially on the positive frequencies. Thus $N-A_\partial$ is smoothing. The exponent in \eqref{e:bconstants}, after combining the two terms, is a constant plus a smooth linear form and a smoothing quadratic form in the nonzero boundary coordinates. It extends to $H^{-\delta}$ for every $\delta>0$. This defines nonnegative measurable kernels by monotone summation. Only the component labels of the smooth reference loops are used for the topology.

\section{Sewing the compact boson}\label{s:bsew}
\subsection{The integral classes over a fixed glued class}
Consider a connected surface $\Sigma$ with $m\ge1$ seams and let $\Sigma^\circ$ be its cut surface. Identify both sides of each seam using the prescribed orientation change and affine transport. Put
\[
U=\bigoplus_{i=1}^m F_i,\qquad
\Gamma=\bigoplus_{i=1}^m 2\pi\Lambda_{F_i},\qquad
r=\dim_\R U,\qquad
\iota:W\longrightarrow U ,
\]
where $\iota$ is restriction, with $W,\Gamma_W$ as in \eqref{e:bparallel} for $\Sigma$. Fix the exterior data and a glued class $\alpha$. Choose a smooth representative $s_0$. Every section in this class restricts to the same component of each seam loop space. For prescribed loops in those components the difference from $s_0$ on the seams has a real lift by homotopy lifting. The lifts form a translate of $\Gamma$.

\begin{lemma}\label{l:bunfold}
With the actual seam values fixed, the tuples of cut classes gluing to $\alpha$ form a torsor for $\Gamma/\iota\Gamma_W$. For nonnegative integrands invariant under $\iota\Gamma_W$ the resulting sum and integral in the zero frequencies satisfy
\begin{equation}\label{e:bunfold}
\int_{\mathscr D}\sum_{\gamma\in\Gamma/\iota\Gamma_W}
g(u+\gamma)\,\dd u
=\int_{U/\iota\Gamma_W}g(u)\,\dd u,\qquad
\vol(\iota W/\iota\Gamma_W)=m^{a_0/2}\vol(W/\Gamma_W),
\end{equation}
where $\mathscr D$ is any fundamental domain of $\Gamma$ in $U$.
\end{lemma}
\begin{proof}
Extend a common lift on each seam in a tubular neighborhood by a cutoff, and add the result to $s_0$. Any two real extensions of these same lifts are homotopic by interpolation relative to the whole cut boundary. Conversely, glue representatives of a tuple in the stated fiber. Their difference from $s_0$ has a global real lift vanishing on the exterior boundary by \eqref{e:bclasses}. Restriction recovers a common lift on each seam. This also works when both sides lie on the same piece.

If two choices give the same tuple, lift the relative homotopies on the pieces starting from the first choice. The endpoint differences from the second choice are locally constant lattice sections. They vanish on exterior boundaries and agree across each seam since the homotopies fix the boundary values. They therefore give one element of $\Gamma_W$. Conversely subtracting such an element reduces to equal lifts. Also $\iota$ is injective and $\Gamma\cap\iota W=\iota\Gamma_W$, since transport of one lattice value stays in the lattice. The translates of $\mathscr D$ tile the quotient in \eqref{e:bunfold}. Finally, the inner product on $U$ is the sum over seams, so $\iota^*\iota=m\id_W$. This gives the volume formula.
\end{proof}

Let $j$ prescribe the same variation on both sides and zero on exterior boundaries. Denote harmonic extension by $\cP$, and write $D=j^*Nj$, with the sum of the two outward derivatives. For seam lifts $f$ and a lift $f_\alpha$ of the harmonic representative on $\Sigma$,
\begin{equation}\label{e:benergy}
\begin{aligned}
\tfrac12\ip{v}{Dv}
&=(4\pi)^{-1}\|\nabla\cP jv\|^2,\qquad\ker D=\iota W,\\
S_{{\rm cut},\alpha}(f)
&=S_\alpha+\tfrac12\ip{f-f_\alpha}{D(f-f_\alpha)} .
\end{aligned}
\end{equation}
Indeed zero energy gives parallel sections agreeing on each seam. The cross term in the second line vanishes since the normal derivatives of the glued minimizer cancel.

\subsection{The determinant and its small eigenvalues}
We specify which determinant formula is used. Let $G$ be the Laplace type operator on the sewn surface, $C$ the direct sum on the pieces with Dirichlet conditions at the new circles. Keep Dirichlet conditions on exterior boundaries. We use the connection Laplacian and, below, a chiral Dirac square, in both cases with unitary transport and product expression $-\partial_x^2+B^2$ near each seam. Here $B^2$ counts each seam once. Suppose $G\ge0,\ C>0$. Let $E_\rho$ solve the Poisson problem for $C+\rho$ with the two copies of each boundary value, and let $D_\rho$ sum their outward normal derivatives.
\begin{equation}\label{e:bfkpos}
\det_\zeta(G+\rho)=\det_\zeta(C+\rho)\det_\zeta D_\rho
\qquad(\rho>0).
\end{equation}
This is the positive parameter gluing formula of Burghelea, Friedlander and Kappeler \cite{BFK}, in the form \cite[(1.4) and the following remark]{KirstenLee}. The cut surface may be connected. The local polynomial is zero in dimension two. In product coordinates the corresponding constant in \cite[Corollary 1.3]{Lee} vanishes since
\[
\zeta_{B^2+\rho}(0)+\dim\ker(B^2+\rho)
=[t^0]\Tr\ee^{-t(B^2+\rho)}=0 .
\]
Indeed Poisson summation on each shifted integer sequence gives a multiple of $t^{-1/2}\ee^{-t\rho}$ up to an exponentially small term. Complexification of a real bundle counts the original real multiplicities.

For use at $\rho=0$ and in the Gaussian integral, recall that for $J>0,\ J+S>0$ of order one with $S$ smoothing,
\begin{equation}\label{e:zetafred}
\frac{\det_\zeta(J+S)}{\det_\zeta J}
=\det_F(\id+J^{-1/2}SJ^{-1/2}).
\end{equation}
Along $J_v=J+vS,\ 0\le v\le1$, Duhamel's formula gives $\partial_v\Tr\ee^{-tJ_v}=-t\Tr(S\ee^{-tJ_v})$. This is $O(t)$ at zero and exponentially small at infinity. Mellin transformation and differentiation at zero give
\[
\partial_v\log\det_\zeta J_v
=\int_0^\infty\Tr(S\ee^{-tJ_v})\,\dd t
=\Tr(SJ_v^{-1})
=\partial_v\log\det_F(\id+vJ^{-1/2}SJ^{-1/2}).
\]
The ratio in \eqref{e:zetafred} and the Fredholm determinant both start at one. We only use the formula for this relative determinant.

\begin{lemma}\label{l:bfkzero}
For the connection Laplacian, with $D=D_0$, one has
\begin{equation}\label{e:bfkzero}
\det{}'_\zeta G=\det_\zeta C\,\det{}'_\zeta D
\left(\frac{V_\Sigma}{2\pi m}\right)^{a_0}.
\end{equation}
For either operator with $\ker G=0$, formula \eqref{e:bfkpos} holds also at $\rho=0$.
\end{lemma}
\begin{proof}
Use $\dd\varphi$ temporarily in Green's identity on each seam. The Dirichlet inverse is analytic near zero. The collar calculation of Section~\ref{s:cover} gives $D_\rho=2\sqrt{B^2+\rho}+S_\rho$, where $S_\rho$ is continuous down to zero in smoothing norms. For the Dirac square the inverse in the collar calculation exists by eliminating the interior data. A null vector would glue to a null vector of $C+\rho$. The two zero-frequency functions $D_l,K_l$ are analytic in $\lambda^2$ at zero. Thus $D_\rho-D_0$ is a bounded analytic perturbation. Matching values and normal derivatives gives $\ker D_0=\operatorname{res}\ker G$, with injectivity by $C>0$.

In the connection case $G$ has precisely the parallel kernel in \eqref{e:bparallel}. In the derivative of the Poisson energy the variations of the solutions have zero trace. Stationarity thus gives $D'_\rho=E_\rho^*E_\rho$. For $u,v\in W$ this yields
\[
\ip{\iota u}{D'_0\iota v}_{\partial}=V_\Sigma(u,v),\qquad
\ip{\iota u}{\iota v}_{\partial}=2\pi m(u,v).
\]
The off-diagonal blocks between the kernel and its complement are $O(\rho)$, and the complementary block has a bounded inverse for small spectral parameter. Taking its Schur complement gives each of the $a_0$ small eigenvalues as $\rho V_\Sigma/(2\pi m)+O(\rho^2)$.

For continuity of the remaining determinant add the small spectral projection to $D_\rho$. It is a continuous smoothing family by elliptic regularity on a fixed resolvent contour. Apply \eqref{e:zetafred} with $J=2\sqrt{B^2+\rho+\Pi_{\ker B^2}}$. Its zeta determinant is continuous by the circle heat expansion and the positive gap. The same heat argument works directly for $C$ and for $G$ off its kernel. Divide \eqref{e:bfkpos} by $\rho^{a_0}$ and take the limit. This proves \eqref{e:bfkzero}, including the direction of its volume ratio. When $G$ is invertible the argument has no small eigenvalues to remove.
\end{proof}
In terms of the Gram matrix $A_0$ of the restricted $L^2(\Sigma)$-orthonormal parallel sections, the multiplier is
\[
(\det A_0)^{-1}
=\det\!\left(\frac{2\pi m}{V_\Sigma}\id_{a_0}\right)^{-1}.
\]
This agrees with combining (1.4) and (1.10) in the cited preprint version of \cite{KirstenLee} and with the sign of the Gram term in \cite[(6.8)]{MuellerMueller}. We use the limit above to fix the sign, since (1.11) of that version of \cite{KirstenLee} prints the opposite sign.

\subsection{The seam Gaussian integral}
Use $\dd\varphi/(2\pi)$ again. Write the seam lifts in affine coordinates with positive-frequency origin $x=0$ in \eqref{e:affineloop}. The same change of origin is made in $f_\alpha$ and $f$ in \eqref{e:benergy}. The frame changes of Section~\ref{s:cover} preserve this origin. Denote the sum of the $A_\partial$, once per seam, by $A$. Put
\[
W_0=\iota W,\qquad U'=U\ominus W_0,\qquad
J=2A+\Pi_{U'},\qquad K=J^{-1/2}(D-J)J^{-1/2}\quad\text{on }W_0^\perp .
\]
The trace class operator $K$ is smoothing and self-adjoint. Moreover $\id+K\ge c\id$ for some $c>0$. Indeed it is nonnegative by \eqref{e:benergy}, and a null vector would be smooth and yield a nonzero vector of $\ker D$ in $W_0^\perp$.

The $W_0$ integral contributes the volume in \eqref{e:bunfold}. On $U'$ write $\dd u=(2\pi)^{(r-a_0)/2}\ee^{|u|^2/2}\dd\gamma(u)$ with $\gamma$ standard Gaussian. The positive frequencies use one copy of $\mu_b$ per seam, while the two ends contribute $\tfrac12\ip{x}{2Ax}$ in total. Thus the joint probability is that of $f=J^{-1/2}g$, with $g$ independent standard Gaussian coordinates. For smooth exterior data put $f_0=P_{W_0^\perp}f_\alpha$. After removing $-S_\alpha$ and the exterior compensation the combined exponent is
\begin{equation}\label{e:gausscut}
X=(g,h)-\tfrac12\|h\|^2-\tfrac12(g-h,K(g-h)),\qquad h=J^{1/2}f_0 .
\end{equation}
Indeed $(\id+K)h=J^{-1/2}Df_0$. The smoothing quadratic form is the joint frequency limit by the support estimate after \eqref{e:bosonH}. Weighting the law by $\exp((g,h)-\|h\|^2/2)$ makes $g-h$ standard Gaussian again, as its characteristic function at each finite test $v$ is $\exp(-\|v\|^2/2)$ by completing the square. For eigenvalues $k_i$ of $K$ and the corresponding independent Gaussian coordinates $Z_i$, this gives
\[
\begin{aligned}
\mathbb E\,\ee^X
&=\mathbb E\,\exp\big(-\tfrac12\textstyle\sum_i k_i Z_i^2\big)
=\prod_i(1+k_i)^{-1/2}\\
&=\det_F(\id+K)^{-1/2}
=\big(\det{}'_\zeta(2A)/\det{}'_\zeta D\big)^{1/2}.
\end{aligned}
\]
The frequency and spectral limits agree in $L^1$ since $\mathbb E|(g,Rg)|\le\|R\|_1$ by diagonalization for finite-rank self-adjoint $R$. For $k_i<0$ use monotone convergence, and for $k_i\ge0$ bounded convergence. The products converge since $1+k_i\ge c$ and $\sum|k_i|<\infty$. The last equality is \eqref{e:zetafred}.

For fixed exterior loop labels let smooth exterior data converge in $H^{-\delta}$. The block of $N$ from exterior circles to seams is smoothing. Hence the corresponding seam sources converge in every smooth norm. Solving the stationary equation on $W_0^\perp$ by $D^{-1}$ gives the same convergence for $f_0$. Since the exterior compensated exponent is continuous, \eqref{e:gausscut} holds also at the limiting data, where the same Gaussian integration applies. For the sum over classes the normal derivatives at a reference loop are affine functions of the integral vector $z$ of Section~\ref{s:cover}, with smooth coefficients. On compact position domains we consequently have
\[
-S_{\alpha(z,\nu)}(y,x)+\tfrac12\ip{x}{A_\partial x}
\le -c_1'|z|^2+C(1+|z|)\|x\|_{H^{-\delta}}
+C(1+\|x\|_{H^{-\delta}}^2).
\]
This gives locally uniform summability at fixed labels. For the sum over seam labels we use Tonelli's theorem. In particular the identities hold for the stated representatives at prescribed distributional boundary data.

\begin{proposition}\label{p:bosonsew}
The kernels \eqref{e:bconstants} sew by integration against \eqref{e:bosonH}. A surface with boundary defines a vector in the Hilbert tensor product over the boundaries.
\end{proposition}
\begin{proof}
Retain the exterior constants and the glued exponential. The factor contributed by the cut determinants, the two ends of each seam, and the above integrals is
\begin{equation}\label{e:bosonk}
\begin{aligned}
&\frac{(2\pi)^{-r/2}(\det{}'_\zeta(2A))^{-1/2}}{(\det_\zeta C)^{1/2}}\,
(2\pi)^{(r-a_0)/2}
\left(\frac{\det{}'_\zeta(2A)}{\det{}'_\zeta D}\right)^{1/2}
m^{a_0/2}\vol(W/\Gamma_W)\\
&=\frac{\vol(W/\Gamma_W)}{(\det{}'_\zeta G)^{1/2}}
\left(\frac{m}{2\pi}\cdot\frac{V_\Sigma}{2\pi m}\right)^{a_0/2}
=\frac{\vol(W/\Gamma_W)}{(\det{}'_\zeta G)^{1/2}}
\left(\frac{\sqrt{V_\Sigma}}{2\pi}\right)^{a_0}.
\end{aligned}
\end{equation}
The first equality uses \eqref{e:bfkzero}. With an exterior boundary $a_0=0$ and the volume is one. Otherwise this is the closed coefficient of \eqref{e:bconstants}. If no extension exists, no matching piecewise sections exist. Sum over $\alpha$ and multiply over components. Finally sew to the reflected surface along every boundary. The left side is the integral of the squared modulus by reality and transport, and the right side is a convergent classical sum times the determinant factor. This proves the Hilbert norm claim.
\end{proof}

\subsection{The cylinder and self-sewing}
Use the frame parallel along a cylinder of length $s>0$. Put $A=A_\partial$, and let $\zeta_A$ omit the $r_b$ zero frequencies. Poisson summation on the Dirichlet interval gives
\[
\sum_{n\ge1}\ee^{-t(\pi n/s)^2}
=\frac{s}{2\sqrt{\pi t}}-\frac12+
\frac{s}{\sqrt{\pi t}}\sum_{j\ge1}\ee^{-j^2s^2/t}.
\]
Multiply by the sum over $\lambda>0$ of $\ee^{-t\lambda^2}$, then take the Mellin transform divided by $\Gamma(z)$. This gives
\[
\frac{s\Gamma(z-\tfrac12)}{2\sqrt\pi\,\Gamma(z)}\zeta_A(2z-1)
-\tfrac12\zeta_A(2z)
+\frac{s}{\sqrt\pi\,\Gamma(z)}
\sum_{j\ge1,\,\lambda>0}\int_0^\infty t^{z-3/2}
\ee^{-j^2s^2/t-t\lambda^2}\,\dd t .
\]
The double sum is normally convergent near zero since half the exponent gives $\ee^{-js\lambda}$ and the rest bounds the integral uniformly. At $z=0$ the integral is $\sqrt\pi\,\ee^{-2js\lambda}/(js)$. Each zero frequency gives $(s/\pi)^{2z}\zeta_{\rm Riem}(2z)$ with derivative $-\log(2s)$ at zero. Hence
\begin{equation}\label{e:bcyl}
\begin{aligned}
\det_\zeta\Delta_{{\rm cyl},D}
&=(2s)^{r_b}\frac{\ee^{s\zeta_A(-1)}}{\det{}'_\zeta A}
\prod_{\lambda>0}(1-\ee^{-2s\lambda}),\\
\mathfrak b_b^2(\det_\zeta\Delta_{{\rm cyl},D})^{-1/2}
&=(2\pi s)^{-r_b/2}\ee^{-s\zeta_A(-1)/2}
\prod_{\lambda>0}(1-\ee^{-2s\lambda})^{-1/2}.
\end{aligned}
\end{equation}
In the second line $\det{}'_\zeta(2A)=2^{-r_b}\det{}'_\zeta A$, since $\zeta_A(0)=-r_b$ by the circle heat expansion.

The two loops must have the same component. Lifting the difference from a reference cylinder starting at one end leaves a displacement $2\pi k$, $k\in\Lambda_F$, at the other. All displacements occur by linear interpolation, and equal lifts give homotopic sections. The slope is orthogonal in the action to all oscillator derivatives by the vanishing average of the fixed components. Thus the position and slope factor is
\[
\frac{\ee^{-s|w|^2/2}}{(2\pi s)^{r_b/2}}
\sum_{k\in\Lambda_F}
\exp\left(-\frac{|y'-y+2\pi k|^2}{2s}\right).
\]
By the collar matrix, after compensation the factor of a real oscillator, with $q=\ee^{-s\lambda}$, is
\[
(1-q^2)^{-1/2}\exp\left\{
\lambda\,\frac{2qxx'-q^2(x^2+x'^2)}{1-q^2}\right\}.
\]
Mehler's formula gives eigenvalues $q^n,\ n\ge0$, in the Hermite basis for $\mu_b$. The finite products form an $L^2$ martingale of squared norms bounded by $\prod_{\lambda>0}(1-\ee^{-2s\lambda})^{-1}$. Their limit agrees with the pointwise product on distributions by exponential decay. Fourier expansion in $y$ now gives the complete cylinder spectrum
\begin{equation}\label{e:bosonspec}
\begin{aligned}
E_{\rm b}&=\tfrac12(|p|^2+|w|^2)+\sum_{\lambda>0}n_\lambda\lambda
+\tfrac12\zeta_A(-1),\\
\Tr\ee^{-sH_{\rm b}}
&=\ee^{-s\zeta_A(-1)/2}\sum_{[l],p}\ee^{-s(|p|^2+|w|^2)/2}
\prod_{\lambda>0}(1-\ee^{-s\lambda})^{-1}<\infty .
\end{aligned}
\end{equation}
The last inequality uses the two lattices and finite multiplicity in \eqref{e:flatlabels}. For one complex direction of angle $2\pi\theta,\ 0\le\theta<1$, the contribution to $\zeta_A(-1)/2$ is $\theta(1-\theta)-1/6$ by $\zeta(-1,a)=-\tfrac12(a^2-a+1/6)$, counting both real directions and omitting zero.

\begin{corollary}\label{c:bosontrace}
Every sewing in Proposition~\ref{p:bosonsew}, including a self-sewing, agrees with Hilbert contraction and has absolutely summable coefficients in compatible energy bases after positive collars.
\end{corollary}
\begin{proof}
Remove a cylinder of length $s_e>0$ at each boundary, leaving shorter positive collars. Let $T$ be the remaining kernel. By the proposition the original kernel is given by restoring the cylinders $C_{s_e}$ through actual integration. Hence
\begin{equation}\label{e:babs}
\sum_{\boldsymbol i}|T_{\boldsymbol i}|\prod_e\ee^{-s_e E_{i_e}}
\le \|T\|_2\prod_e\big(\Tr\ee^{-2s_e H_{{\rm b},e}}\big)^{1/2}<\infty .
\end{equation}
For two identified ends write $z,Uz$ for the prescribed boundary data, including the isometric frame change, and $a$ for the remaining data. The identity proved for representatives, followed by Tonelli, gives
\[
\begin{aligned}
\int\cA_{\rm b}(z,Uz;a)\,\dd z
&=\int T_0(x,y;a)\,B(x,y)\,\dd x\,\dd y,\\
B(x,y)&=\int C_{s_1}(x,z)C_{s_2}(y,Uz)\,\dd z .
\end{aligned}
\]
Here $T_0$ removes just the two indicated cylinders and $\dd z$ includes all measures and the component sum in \eqref{e:bosonH}. The operator $B$ is a product of two Hilbert--Schmidt operators with a unitary identification between them. Thus it is trace class and the displayed pairing of kernels is the Hilbert pairing. Multiple seams use tensor products of these $B$'s. This proves the assertion without restricting an $L^2$ equivalence class to a diagonal.
\end{proof}

\subsection{Bosonic rotations and change of metric}
Temporarily absorb the square root of the Gaussian density on each finite set of oscillator coordinates. Write $P_Y=-\ii\delta/\delta Y$ with the normalized circle pairing. Define
\[
j_\pm=(P_Y\pm Y')/\sqrt2,\qquad
\mathcal U_a f(Y)=f(Y(\cdot+a)).
\]
Extend the real metric complex bilinearly. For $Lv=\ee^{2\pi\ii\theta}v$, use the test functions $\ee^{\ii r\varphi}v,\ r\in\Z+\theta$ for $j_+$ and $\ee^{-\ii r\varphi}v,\ -r\in\Z+\theta$ for $j_-$. Denote the modes by $\alpha_r^\pm(v)$. For two test functions $f,g$ the canonical commutator gives
\[
\begin{aligned}
[j_\pm(f),j_\pm(g)]&=\mp\ii\int_0^{2\pi}(f',g)\,\frac{\dd\varphi}{2\pi},
& [j_+(f),j_-(g)]&=0,\\
[\alpha_r^\pm(v),\alpha_q^\pm(v')]&=r(v,v')\id_{\{r+q=0\}},
& (\alpha_r^\pm(v))^*&=\alpha_{-r}^\pm(\bar v).
\end{aligned}
\]
At $r>0$ both signs reduce to $P-\ii r X$ in the corresponding frequency space, up to the indicated normalization, and annihilate the Gaussian. The tests with $r>0$ of the two signs together give the two Fourier directions of each positive eigenvalue of $A$. They therefore give the full Hermite basis by creation. The zero modes are $(p\pm w)/\sqrt2$. Conjugating by $\mathcal U_a$ multiplies the modes by $\ee^{\mp\ii ra}$, while $y$ moves by $aw$. With $N_\pm^{\rm b}$ the two sums of creation energies, \eqref{e:bturn} yields
\begin{equation}\label{e:bosont}
\mathcal U_a=\ee^{\ii a((p,w)+N_+^{\rm b}-N_-^{\rm b})},
\qquad \mathcal U_{2\pi}=U_{\rm b}(b).
\end{equation}

For $g_s=\ee^{2s\sigma}g$ with $\sigma=0$ in boundary collars, the classical energies and boundary measures are unchanged. In two dimensions $\dot\Delta_s=-2\sigma\Delta_s$ in fixed section coordinates. Let $P_s$ be the kernel projection. The Mellin transform of the heat trace, differentiated first in a convergent half-plane, gives
\[
\begin{aligned}
\partial_s\zeta_{\Delta_s}(z)
&=2z\Tr(\sigma\Delta_s^{-z}(1-P_s)),\\
-\tfrac12\partial_s\log\det{}'_\zeta\Delta_s
&=[t^0]\Tr(\sigma\ee^{-t\Delta_s})-\Tr(\sigma P_s)\\
&=\frac{2d_0}{12\pi}\int_\Sigma K_{g_s}\sigma\,\dd\mu_{g_s}
-\frac{a_0}{V_s}\int_\Sigma\sigma\,\dd\mu_{g_s}.
\end{aligned}
\]
The local scalar coefficient is $R/(24\pi)=K/(12\pi)$ per real component by the heat coefficient formula \cite{Gilkey}. Parallel orthonormal sections have squared length $1/V_s$. As $\partial_s\log V_s^{a_0/2}=a_0V_s^{-1}\int\sigma\,\dd\mu_{g_s}$, the last term cancels. Integration using \eqref{e:Wcoc} multiplies the kernel by $\exp\mathcal W(g,\sigma)$ with $c=2d_0$.

\section{The two chiralities with flat coefficients}\label{s:fsew}
\subsection{Cauchy data on the entire boundary}
We use the same spin structure for both chiralities and the unitary flat coefficient bundle $E^{1,0}$ of rank $d_0$. Denote the positive chiral Dirac operator and the two squares by
\[
D:S^+\otimes E^{1,0}\longrightarrow S^-\otimes E^{1,0},
\qquad\Delta_+=D^*D,\quad\Delta_-=DD^*.
\]
On a closed connected surface set
\begin{equation}\label{e:Fclosed}
Z_{\rm f}=\begin{cases}
\det_\zeta\Delta_+ & \ker D=0,\\
0 & \ker D\ne0 .
\end{cases}
\end{equation}
In genus $g$, the spin line has degree $g-1$ and the flat coefficient has degree zero. By Riemann--Roch, $\operatorname{ind}D=d_0(g-1)+d_0(1-g)=0$. The nonzero spectra of the two squares agree by $D$. This proves symmetry of \eqref{e:Fclosed} under interchange of the chiralities.

Suppose every component meets the boundary. The Dirichlet squares are strictly positive. A zero mode would solve the first order equation by integration by parts. Its extension by zero through a product collar would be a weak solution, hence smooth and zero by local holomorphic or antiholomorphic continuation in a flat frame. Use the outgoing normal $\nu$, and identify the two boundary spaces by $c(\nu)$. On the collar, with $\HH_\partial$ the positive boundary space in arc length measure,
\[
D=c(\nu)(\partial_\nu+B),\qquad
D^*(c(\nu)v)=(-\partial_\nu+B)v,\qquad B=B^* .
\]
Let $N_\pm$ denote the Dirichlet-to-Neumann maps of the squares in this identification. For the harmonic extensions $u,v$ of $f,c(\nu)g$, respectively, put
\[
\begin{aligned}
R_+&=N_++B,& R_-&=N_--B,& R&=R_++R_-,\\
\|Du\|^2&=\ip{f}{R_+ f},& c(\nu)^*\gamma Du&=R_+ f,\\
\|D^*v\|^2&=\ip{g}{R_-g},& \gamma D^*v&=-R_-g .
\end{aligned}
\]
Here $\gamma$ is the trace and the last two lines follow from Green's formula. Since $Du,D^*v$ solve the opposite first order problems, $R_-R_+=R_+R_-=0$. The two spaces of first order traces are orthogonal by the boundary term in Green's formula, summed over all circles. Thus $\ker R=0$, since a vector in it would be in both spaces. In this argument every such vector is smooth by ellipticity, as $N_\pm=|B|+\text{smoothing}$ by the collar formula.

Consequently $R$ has positive lower bound. Commuting $R_\pm$ with $R$ on smooth sections and using elliptic regularity gives the orthogonal projections
\begin{equation}\label{e:cauchyP}
P=R_-R^{-1},\qquad Q=R_+R^{-1},\qquad
P+Q=\id,\quad PQ=QP=0 .
\end{equation}
On smooth sections $R_+P=0$, and $R_+f=0$ implies $Qf=0$. Thus $P\HH_\partial$ is the closure of the traces of solutions of $D$, and $Q\HH_\partial$ is the corresponding space for $D^*$.

\subsection{Fermion operators and their absolute expansions}
For an oriented physical circle use the exterior representation with the levels $B<0$ occupied and the zero modes empty, where $B$ uses the output convention. The Hilbert space $\cF$ has an orthonormal basis of finite changes of occupation from this reference. Parity counts the changes modulo two. With linear exterior multiplication $a$,
\[
\{a(f),a(g)^*\}=\ip{g}{f}\id,\qquad \{a(f),a(g)\}=0 .
\]
In the output and input decomposition $\HH_\partial=H_1\oplus H_0$, let $\Pi_i$ denote physical reference projections. In the outward description
\begin{equation}\label{e:fsea}
\Pi=\Pi_1\oplus(\id-\Pi_0)
=\id_{\{B<0\}}+\id_{\{B=0,\ \text{input}\}} .
\end{equation}
In particular the zero frequencies of the two matched ends are complementary.

We use the operator convention of Tener \cite[Definition 4.1, Lemma 4.7]{Tener}. On the Hilbert--Schmidt space from $\cF_0$ to $\cF_1$, for $T$ of parity $p$, it is realized by
\[
\begin{aligned}
a_\partial(f)T&=a_1(f_1)T-(-1)^pT a_0(f_0),\\
a_\partial(g)^*T&=a_1(g_1)^*T+(-1)^pT a_0(g_0)^* .
\end{aligned}
\]
The change of parity in the adjoint accounts for the second sign. The mixed anticommutators vanish. The two products for the input anticommutator give $T a_0(g_0)^*a_0(f_0)$ and $T a_0(f_0)a_0(g_0)^*$. The reference is the matrix unit from the input reference to the output reference. All other matrix units arise up to signs by finite changes, giving a unitary identification with the representation for $\Pi$. For $P$ in \eqref{e:cauchyP} the annihilation conditions are therefore
\begin{equation}\label{e:carline}
\begin{aligned}
a_1(f_1)T&=(-1)^pT a_0(f_0) &&(f\in P\HH_\partial),\\
a_1(g_1)^*T&=-(-1)^pT a_0(g_0)^* &&(g\in Q\HH_\partial).
\end{aligned}
\end{equation}

\begin{lemma}\label{l:carexp}
There is one homogeneous solution line of \eqref{e:carline}. For a unit Hilbert--Schmidt representative $\xi(P)$, let $\xi_\alpha$ be its matrix coefficients in the occupation bases and $w_\alpha$ the sum of the absolute frequencies of all changes. For $0<c<a$, where the product collars have available length $a>0$,
\begin{equation}\label{e:carexp}
\sum_\alpha\ee^{cw_\alpha}|\xi_\alpha|<\infty .
\end{equation}
There are approximating projections $P_n$ equal to $\Pi$ above frequency $n$, reducing the frequency window, with $\|P_n-P\|_1\to0$ and unit representatives converging in \eqref{e:carexp}.
\end{lemma}
\begin{proof}
The following estimate allows simultaneous traces on the same piece. For $0<d<a$, write $\mathcal I_d$ for the operators $S$ with $\|\ee^{d|B|}S\ee^{d|B|}\|<\infty$. The formula at the end of Section~\ref{s:cover} gives $N_\pm-|B|\in\mathcal I_d$. The diagonal correction decays at rate $2a$ and both exterior factors of the other term decay at rate $a$, up to polynomial factors. The middle inverse is bounded by the Dirichlet uniqueness argument in Lemma~\ref{l:bfkzero}. Put $J=2|B|+\id_{\{B=0\}}$. Then $R-J,\ R_- -\Pi R\in\mathcal I_d$, and
\[
P-\Pi=(R_- -\Pi R)\big(J^{-1}-R^{-1}(R-J)J^{-1}\big)\in\mathcal I_d .
\]
In the second summand the left and right exponential weights act on separate smoothing factors. In particular for the eigenvalues $b_i$ of $B$, $0<c<d<a$,
\[
\sum_{i,j}\ee^{c(|b_i|+|b_j|)}|(P-\Pi)_{ij}|
\le C_d\left(\sum_i\ee^{-(d-c)|b_i|}\right)^2<\infty .
\]
This implies the Hilbert--Schmidt hypothesis of \cite[Lemma 4.7]{Tener}, proving the assertion about the line.

Set $E_n=\id_{\{|B|\le n\}}$, $T_n=E_n P E_n+(1-E_n)\Pi$. The last estimate gives $\|T_n-P\|_1\to0$. Choose $n_0$ with $\|T_{n_0}-P\|<1/5$. The spectrum lies within $1/5$ of $\{0,1\}$, so
\[
P_0=\id_{(1/2,\infty)}(T_{n_0}),\qquad \|P_0-P\|<2/5 .
\]
The restriction of $P_0$ to $P\HH_\partial$ and its adjoint are bounded below. Hence the restriction maps onto $P_0\HH_\partial$ isomorphically. The range of $P$ is the graph of
\[
K=(\id-P_0)P P_0(P_0 P P_0|_{P_0\HH_\partial})^{-1}.
\]
For $S=P_0(P-P_0)P_0$, use $(\id+S)^{-1}=\id-S+S(\id+S)^{-1}S$. Since $P_0-\Pi$ is confined to a fixed window, $S\in\mathcal I_d$ and this identity gives $K\in\mathcal I_d$. Diagonalize $P_0$ within that window, assigning weight $w_i=0$ there and $w_i=|b_i|$ outside. Then
\[
\kappa_c(K)=\sum_{i,j}\ee^{c(w_i+w_j)}|K_{ij}|<\infty,\qquad
K_n=E_nKE_n,\qquad \kappa_c(K-K_n)\to0 .
\]
For $n\ge n_0$ the orthogonal projection on the truncated graph is
\[
P_n=\binom{\id}{K_n}(\id+K_n^*K_n)^{-1}
\begin{pmatrix}\id&K_n^*\end{pmatrix}.
\]
This converges to $P$ in trace norm of the difference by the inverse difference identity. Expand the unit exterior product of the changed columns $e_j+K_ne_j$ in the occupied subspace of $P_0$. Removing $J'$ and filling $I$ gives
\[
\pm\det(K_n)_{I,J'}\,\det_F(\id+K_n^*K_n)^{-1/2},
\qquad |I|=|J'| .
\]
The last factor is the inverse square root of the Gram determinant. For $w(I)=\sum_{i\in I}w_i$,
\[
\sum_{|I|=|J'|=m}\ee^{c(w(I)+w(J'))}|\det K_{I,J'}|
\le\frac{\kappa_c(K)^m}{m!}.
\]
Each unordered matching of distinct rows and columns occurs $m!$ times in the power. Marking one omitted entry bounds the sum of all omitted terms by $\kappa_c(K-K_n)\exp\kappa_c(K)$. The Gram factors converge in view of trace norm convergence. Restoring the original fixed window changes the weighted norm by a bounded factor. The limit satisfies \eqref{e:carline} by norm convergence of $P_n$ and boundedness of the fields. This proves \eqref{e:carexp} with the claimed approximation.
\end{proof}

\subsection{Reflection and the signs in the paired theory}
In the time and angular frame $(\tau,\eta)$ take
\[
c(\tau)=\begin{pmatrix}0&-1\\1&0\end{pmatrix},\qquad
c(\eta)=\begin{pmatrix}0&\ii\\\ii&0\end{pmatrix}.
\]
The outward normal is $\tau$ at outputs and $-\tau$ at inputs. Reflection reverses the time frame and exchanges the spin weights, so $D$ on the reflected surface corresponds to $D^*$ with the same unitary coefficients. The boundary values $c(\nu)g$ have actual time-frame components $g_1,-g_0$. Thus, with $J(g_1,g_0)=(-g_0,g_1)$,
\begin{equation}\label{e:fmirror}
P_{\rm ref}=JQJ^*,\qquad Q_{\rm ref}=JPJ^*,\qquad
R_{\rm ref}=JRJ^* .
\end{equation}
In the last identity the two $N_\pm$ are interchanged, and the two changes of basis differ by a common sign. Taking adjoints in \eqref{e:carline} gives the reflected line spanned by $\xi(P)^*$, as in \cite[Proposition 4.15]{Tener}.

Use the graded tensor product $(T\widehat\otimes S)(x\otimes y)=(-1)^{|S||x|}Tx\otimes Sy$. For homogeneous $T$ put
\begin{equation}\label{e:fpair}
\begin{aligned}
\mathfrak D(T)&=\ii^{|T|}T\widehat\otimes\bar T,\qquad
\mathfrak D(zT)=|z|^2\mathfrak D(T),\\
\cA_{\rm f}(\Sigma)&=
\left(\det_\zeta\Delta_{+,D}\,\det_\zeta\Delta_{-,D}\,
\det_\zeta R\right)^{1/2}\mathfrak D(\xi(P)).
\end{aligned}
\end{equation}
The square root is positive. The subscript $D$ on a square denotes Dirichlet conditions. All circles occur in the single operator $R$. The two chiralities are ordered together at each boundary. The coefficient in \eqref{e:fpair} will be proved by full sewing. For $p=|T|$, $q=|S|$, the identities
\[
\ii^p\ii^q(-1)^{pq}=\ii^{p+q-2pq},\qquad
(-\ii)^p(-1)^{p^2}=\ii^p,\qquad
\ii^{p+q-2pq}(-1)^{pq}=\ii^p\ii^q
\]
give, respectively, compatibility of $\mathfrak D$ with composition, adjoints and the graded reordering of tensor products. The tensor product of the two solution lines solves \eqref{e:carline} for the direct sum. Moving an input field of the first piece past the second map contributes $(-1)^q$, and moving an output field of the second piece past the first map contributes $(-1)^p$. The Hilbert--Schmidt norms multiply. Hence $\cA_{\rm f}$ is multiplicative on disjoint unions and $\cA_{\rm f}(\Sigma^{\rm ref})=\cA_{\rm f}(\Sigma)^*$.

For the partial supertrace, put the contracted factor $Z$ last. A finite expansion $T=\sum_i A_i\widehat\otimes B_i$ has $|A_i|+|B_i|=p\bmod2$. Write $\operatorname{str}B=\Tr(\Gamma B)$ with $\Gamma$ the parity operator. In the double sum reordering contributes $(-1)^{|B_i||A_j|}$. If either $B_i$ or $B_j$ is odd the product basis has zero diagonal at that term. Otherwise the sign is one and both $A_i,A_j$ have parity $p$. Consequently, with the reordering understood,
\begin{equation}\label{e:fsuper}
\begin{aligned}
\operatorname{str}_{Z\widehat\otimes\bar Z}\mathfrak D(T)
&=\ii^p\sum_{i,j}\operatorname{str} B_i\,
\overline{\operatorname{str} B_j}\, A_i\widehat\otimes\bar A_j\\
&=\mathfrak D(\operatorname{str}_Z T).
\end{aligned}
\end{equation}
Equation \eqref{e:carexp} justifies passage to the matrix unit series. Spin and parallel frame identifications preserving the physical reference are implemented by sending the reference vector to the reference vector and transporting all changes. They are even unitaries by the CAR. A negative spin lift inserts $\Gamma$ on each chirality. Thus changing the lift on a matched circle changes the supertrace to the ordinary trace there.

\subsection{The full trace and its modulus}
Pair all boundaries of a possibly disconnected surface with every component meeting the boundary. Let $U:H_1\to H_0$ be the unitary matching including the chosen spin lifts, and $\widehat U$ its physical implementer. Put
\[
j_\pm x=(x,\pm Ux),\qquad
M=\begin{pmatrix}0&U^*\\U&0\end{pmatrix},\qquad
j_\pm j_\pm^*=\id\pm M,\qquad j_\pm^*j_\pm=2\id .
\]
Positive chirality matches by $j_+$, negative chirality by $j_-$ in the $c(\nu)$ coordinates. The physical matching preserves the physical reference, so \eqref{e:fsea} gives
\[
M\Pi M=\id-\Pi,\qquad
j_\pm^*\Pi j_\pm=j_\pm^*(\id-\Pi)j_\pm=\id .
\]
\begin{lemma}\label{l:ffull}
With the determinants restricted to the displayed subspaces,
\begin{equation}\label{e:ffull}
\begin{aligned}
\delta:=|\operatorname{str}(\widehat U\xi(P))|^2
&=\det_F(\id-PMP|_{P\HH_\partial})\\
&=\det_F(\id+QMQ|_{Q\HH_\partial}) .
\end{aligned}
\end{equation}
They vanish precisely if the sewn closed surface has a chiral kernel.
\end{lemma}
\begin{proof}
Consider $A_+=Qj_+$ with target $Q\HH_\partial$, and $A_-=Pj_-$ with target $P\HH_\partial$. Then
\[
A_\pm^* A_\pm=\id+\text{smoothing},\qquad
A_+A_+^*=\id+QMQ,\qquad A_-A_-^*=\id-PMP .
\]
In the last two terms the perturbations are smoothing since $\Pi M\Pi=(\id-\Pi)M(\id-\Pi)=0$ and $P-\Pi$ is smoothing. Both maps are Fredholm with smooth kernels and cokernels. Writing $\Sigma$ for the sewn surface gives
\begin{equation}\label{e:fid}
\begin{array}{c|cc}
&\ker &\operatorname{coker}\\\hline
A_+ &\ker D_\Sigma &\ker D_\Sigma^*\\
A_- &\ker D_\Sigma^*&\ker D_\Sigma
\end{array}
\qquad\Longrightarrow\qquad\operatorname{ind}A_\pm=0 .
\end{equation}
Indeed $A_+x=0$ means that $j_+x$ is a smooth $D$-trace. In the weak equation the boundary terms cancel, so this gives a smooth solution across the seam. Restriction is inverse by Dirichlet uniqueness. The cokernel is $Q\HH_\partial\cap(j_+H_1)^\perp=Q\HH_\partial\cap j_-H_1$, giving the matching $D^*$-traces. Interchanging the two proves the second row. The indices then follow by Riemann--Roch.

Use $P_n$ from Lemma~\ref{l:carexp}, $Q_n=\id-P_n$. The windows reduce the matching. For large $n$, $Q:Q_n\HH_\partial\to Q\HH_\partial$ is an isomorphism since $\|Q_n-Q\|<1$, and $QQ_n j_+\to A_+$ in operator norm. Thus $\operatorname{ind}(Q_nj_+)=0$. Outside the window, $(\id-\Pi)j_+$ is unitary onto the indicated complement, with inverse $(x,y)\mapsto x+U^*y$. If the one-sided window has dimension $k$, this gives
\[
0=k-\dim Q_n E_n\HH_\partial,\qquad
\dim P_n E_n\HH_\partial=\dim Q_n E_n\HH_\partial=k .
\]
The reference in the full window also has $k$ occupied levels, so $\xi(P_n)$ is even. Its high-frequency block is the vacuum matrix unit.

Within the window the supertrace functional is the Hilbert--Schmidt pairing with $W_n=\widehat U_n^*\Gamma_{0,n}$, of squared norm $2^k$. The two identities
\[
a_1(x)W_n=W_n a_0(-Ux),\qquad
a_1(x)^*W_n=-W_n a_0(Ux)^*
\]
identify its occupied plane as $\im j_-$ by \eqref{e:carline}. Let $V_P,V_Q$ be isometric frames of the two window subspaces. Taking the inner product of unit exterior products gives
\[
\begin{aligned}
|\operatorname{str}(\widehat U\xi(P_n))|^2
&=2^k|\det(V_P^*j_-/\sqrt2)|^2\\
&=\det(V_P^*(\id-M)V_P)=\det(V_Q^*(\id+M)V_Q).
\end{aligned}
\]
The last equality uses complementary minors of the unitary $(V_P,V_Q)^*(j_-,j_+)/\sqrt2$. Extend both compressed determinants by the identity. Since $\|P_nMP_n-PMP\|_1\le2\|P_n-P\|_1$ and likewise for $Q_n$, their limits are the Fredholm determinants in \eqref{e:ffull}. The supertraces converge by \eqref{e:carexp}. The criterion for vanishing follows from \eqref{e:fid}.
\end{proof}

\begin{proposition}\label{p:fsew}
Equations \eqref{e:Fclosed} and \eqref{e:fpair} agree under every sewing, with the chosen spin lifts and parallel transports.
\end{proposition}
\begin{proof}
First close all boundaries. If a closed component has a kernel, both answers vanish by Lemma~\ref{l:ffull} and \eqref{e:fsuper}. Otherwise the two seam operators for the squares are
\[
D_\pm^{\rm s}=j_\pm^*N_\pm j_\pm=j_\pm^*R_\pm j_\pm .
\]
Here $j_\pm^*B j_\pm=0$ by reversal of the outward normal, and the matching maps are used without dividing by $\sqrt2$. Put $F(x,y)=Qj_+x+Pj_-y$. From \eqref{e:cauchyP} and the proof of Lemma~\ref{l:ffull},
\[
D_+^{\rm s}\oplus D_-^{\rm s}=F^*RF,\qquad
FF^*=\id+S,\quad S=QMQ-PMP .
\]
By \eqref{e:fid}, $F$ is invertible. Both $F$ and $F^{-1}=F^*(\id+S)^{-1}$ preserve Sobolev orders since matching preserves $|B|$ and $S,\ P-\Pi$ are smoothing. In particular $R^{1/2}F$ with domain $H^{1/2}$ is closed and bijective with bounded inverse. Its polar decomposition identifies the spectrum of $F^*RF$ with that of $R+R^{1/2}SR^{1/2}$. The added operator is smoothing by elliptic regularity. By \eqref{e:zetafred} this gives
\begin{equation}\label{e:fmod}
\frac{\det_\zeta D_+^{\rm s}\det_\zeta D_-^{\rm s}}{\det_\zeta R}
=\det_F(\id+S)=\delta^2 .
\end{equation}
Apply Lemma~\ref{l:bfkzero} separately to the two squares and take the positive geometric mean. For the cut surface $X$ we obtain
\[
\begin{aligned}
Z_{\rm f}(\Sigma)
&=\big(\det_\zeta\Delta_{+,D}\det_\zeta\Delta_{-,D}
\det_\zeta R\big)^{1/2}\delta\\
&=\operatorname{Contr}_U\cA_{\rm f}(X)
\end{aligned}
\]
by \eqref{e:fsuper} and \eqref{e:ffull}. This proves the full contraction formula.

Next sew part of $X$ to obtain $Y$, and put $W=\operatorname{Contr}_U\cA_{\rm f}(X)$, $V=\cA_{\rm f}(Y)$, from external $B_0$ to $B_1$. Each closed component of $Y$ comes from entire components of $X$ and has just been treated. Removing those components, we have
\[
\begin{aligned}
W_{\alpha\beta}
&=\sum_{s,t}(-1)^{|t|}\widehat U^{\rm dbl}_{ts}\,
\cA_{\rm f}(X)_{\alpha s,\beta t},\\
\|W\|_{\rm HS}&\le\sum_{\alpha,\beta}|W_{\alpha\beta}|
\le \sum_{i,j}|\cA_{\rm f}(X)_{ij}|<\infty .
\end{aligned}
\]
The internal legs are last, and $\widehat U^{\rm dbl}$ is the paired implementer. Its nonzero entries have $|s|=|t|$. Thus transposition and conjugation give $W^*=\operatorname{Contr}_{U^{-1}}\cA_{\rm f}(X^{\rm ref})$. Geometrically the negative trace satisfies $g_0=-Ug_1$, so \eqref{e:fmirror} gives $g_1=U^{-1}(-g_0)$ after reflection.

For $D_1,D_2$ chosen from $V,W$, the Hilbert--Schmidt pairing is
\[
\Tr_{B_0}(D_1^*D_2)
=\operatorname{str}_{B_0}(\Gamma_{B_0}D_1^*D_2).
\]
Thus on the reflected double of $Y$ use the direct matching at $B_1$ and the reversed spin lift on every circle of $B_0$ in all three pairings. Keeping or omitting the internal cuts on the two halves changes neither this spin structure nor the bundle. The absolute sum allows simultaneous full contraction. Denoting this particular double by $\mathfrak M$, we get
\begin{equation}\label{e:fdouble}
\ip{V}{V}=\ip{V}{W}=\ip{W}{W}=Z_{\rm f}(\mathfrak M),
\qquad \|V-W\|_{\rm HS}^2=0 .
\end{equation}
This proves partial sewing without division by a closed amplitude.
\end{proof}

\subsection{Fermionic time evolution and the spin lift}
For a complex direction on which $L=\dd b^{-1}$ has eigenvalue $\ee^{2\pi\ii\theta}$, put
\begin{equation}\label{e:falpha}
\begin{aligned}
\eps&=(1-\sigma)/2,\qquad \nu=\{\theta+\eps/2\},&
\alpha&=\begin{cases}\nu & \nu>0,\\1 &\nu=0,\end{cases}\\
r&\in\Z+\nu,\qquad e_r\propto\ee^{\ii r\varphi},&
B e_r&=-r e_r .
\end{aligned}
\end{equation}
Here $\sigma=-1$ for NS and $+1$ for R. Thus $r>0$ is occupied and $r=0$ is empty. On a cylinder of length $s>0$ the two planes at frequency $r$ are spanned respectively by $(\ee^{sr}e_r,e_r)$ and $(-e_r,\ee^{sr}e_r)$, by solving $Du=0$ and taking its trace orthogonal complement. The map $T$ is even by the rank argument of Lemma~\ref{l:ffull}. With $a_r=a(e_r)$, \eqref{e:carline} yields
\[
T a_r=\ee^{sr}a_r T,\qquad
T a_r^*=\ee^{-sr}a_r^*T .
\]
The reference line is preserved. Its coefficient cannot vanish since otherwise all finite changes would be killed. A filling at $r\le0$ or a hole at $r>0$ multiplies it by $\ee^{-s|r|}$. The paired reference coefficient $b(s)>0$ is determined by the ordinary trace, closing with antiperiodic time,
\[
b(s)\prod_r(1+\ee^{-s|r|})^2
=\det_\zeta(-\partial_\tau^2+B^2)_{\rm AP}.
\]
Here and below the product includes all complex directions with multiplicities. At $r=0$ the temporal zeta function is $2(s/(2\pi))^{2z}(2^{2z}-1)\zeta_{\rm Riem}(2z)$, with derivative $-2\log 2$ at zero. For $r\ne0$ replace the interval heat trace in \eqref{e:bcyl} by
\[
\frac{s}{\sqrt{4\pi t}}\sum_{j\in\Z}(-1)^j
\ee^{-j^2s^2/(4t)} .
\]
The zero winding gives $s\zeta_{|B|}(-1)$ in the log determinant. For each $r\ne0$ the other terms pair to give
\[
-2\sum_{j\ge1}\frac{(-1)^j}{j}\ee^{-js|r|}
=2\log(1+\ee^{-s|r|}),
\]
with the same absolute convergence as in \eqref{e:bcyl}. Each spatial zero gives $4$ on both sides. Hence
\begin{equation}\label{e:fcyl}
b(s)=\ee^{s\zeta_{|B|}(-1)},\qquad
E_{{\rm f},0}=-\zeta_{|B|}(-1)
=\sum_{i=1}^{d_0}\big((\nu_i-\tfrac12)^2-\tfrac1{12}\big).
\end{equation}
The last equality uses the two Hurwitz values at $\nu_i,1-\nu_i$, or $2\zeta_{\rm Riem}(-1)$ at zero. The product is finite for every $s>0$.

For a frame change $h$ the relation $H L=L'H$ gives an implementer $V_h$ by $e_r(v)\mapsto e_r(Hv)$ and preservation of the reference, including its zero modes. These prescriptions give $V_k V_h=V_{kh}$ on every finite word. The plane and determinant data transform by conjugation. Substitution in \eqref{e:carline} gives the new unit line and \eqref{e:fpair} removes its phase. Thus the action is $U_{\rm f}(h)=V_h\widehat\otimes\bar V_h$ even if $\det H\ne1$.

For a lifted angle $a\in\R$, pullback by the inverse rotation on
boundary tests in the parallel frame sends $e_r(\varphi)$ to
$e_r(\varphi-a)=\ee^{-\ii r a}e_r(\varphi)$. This preserves the
reference projection, including the zero-mode convention.
Implement the rotation on finite changes of occupation by fixing
the reference. By linear exterior multiplication and adjunction,
a filling and a hole on the left acquire respectively the phases
$\ee^{-\ii r a}$ and $\ee^{\ii r a}$. On the right take the
conjugate. The phases multiply under addition of angles. The
unitaries are strongly continuous by density of the finite words,
and the two reference phases cancel in the pair.
On the left a filling changes the energy and spin by $-r$, a hole by $r$. On the right reverse spin. For $h=b$ one has $H=L^{-1}$, so on fillings and holes respectively the left phases obey
\[
\ee^{-2\pi\ii r}=\ee^{-2\pi\ii\theta}(-1)^\eps,\qquad
\ee^{2\pi\ii r}=\ee^{2\pi\ii\theta}(-1)^\eps .
\]
The conjugate phases hold on the right. In particular the signs cancel for a zero frequency in an NS circle with $\theta=1/2$. The reference has zero spin since the two sides are conjugate.

\subsection{Weyl variation of the paired determinant}
For $g_s=\ee^{2s\sigma}g$, in the unitary $L^2$ identification the conformal transformation law of the Dirac operator gives $D_s=\ee^{-s\sigma/2}D\ee^{-s\sigma/2}$. Thus kernel dimensions are fixed, and a closed zero amplitude stays zero. In the invertible case, suppressing $s$,
\[
\begin{aligned}
\dot \Delta_+
&=-\tfrac12(\sigma\Delta_++\Delta_+\sigma)-D^*\sigma D,\\
\partial_s\Tr\Delta_+^{-z}
&=-z\Tr(\dot\Delta_+\Delta_+^{-z-1})
=z\big(\Tr(\sigma\Delta_+^{-z})+\Tr(\sigma\Delta_-^{-z})\big).
\end{aligned}
\]
We used $D\Delta_+^{-z-1}D^*=\Delta_-^{-z}$. In the Lichnerowicz formula the potential is $R_{\rm scal}/4$ on both sides since the coefficient bundle is flat. Taking the two local coefficients with their negative signs gives
\[
\partial_s\log Z_{\rm f}
=-\frac{2d_0}{4\pi}\left(\frac16-\frac14\right)
\int R_{\rm scal}\sigma\,\dd\mu_{g_s}
=\frac{d_0}{12\pi}\int K_{g_s}\sigma\,\dd\mu_{g_s}.
\]
On a bordered surface keep the collars fixed. Conformal covariance preserves the Cauchy plane, hence the only change in \eqref{e:fpair} is a positive scalar. Its square is given by the closed variation on the double in \eqref{e:fdouble}. The integral there is twice the integral on the original surface. Thus \eqref{e:Weyl} holds for the fermions with $c=d_0$, and for the product with $c=3d_0$.

\section{Local fields of the flat factor}\label{s:flatlocal}
\subsection{Point splitting in each sector}
Fix a complex orthonormal eigenbasis for $L$. Use $+,-$ for the resulting isotropic labels in the complexified real space, paired by $(v_i^+,v_j^-)=\delta_{ij}$. In this section $j_i^\pm$ are the components with
complex labels $\pm$ of the left current
$j_+=(P_Y+Y')/\sqrt2$ defined before \eqref{e:bosont}.
The superscript here denotes the complex label. The fermion modes are $\psi^+_{i,r}=a_{i,r}$, $\psi^-_{i,-r}=a_{i,r}^*$. The fields use powers $z^{-r-h}$ for weight $h=1,\frac12$, respectively. On the right use conjugate modes in the reversed angular coordinate and interchange complex labels so the right charge is the negative of the conjugate left charge.

At $|z|>|w|$, put $x=w/z$ and $\eta=\theta$ for $\theta>0$, $\eta=1$ for $\theta=0$. For a fixed complex line the positive-frequency contractions of opposite labels are
\begin{equation}\label{e:fcon}
\begin{aligned}
C_{\rm b}(z,w)
&=\frac1{zw}\sum_{n\ge0}(n+\eta)x^{n+\eta}
=\frac{x^\eta}{zw}\left(\frac{\eta}{1-x}
+\frac{x}{(1-x)^2}\right)\\
&=\frac1{(z-w)^2}+\frac{\eta(1-\eta)}{2w^2}+O(z-w),\\
C_{\rm f}(z,w)
&=\sum_{n\ge0}z^{-n-\alpha-1/2}w^{n+\alpha-1/2}
=\frac{x^{\alpha-1/2}}{z-w}\\
&=\frac1{z-w}+\frac{q}{w}
+\frac{q(q-1)}{2w^2}(z-w)+O((z-w)^2),
\qquad q=\tfrac12-\alpha .
\end{aligned}
\end{equation}
The second contraction is $\psi^+(z)\psi^-(w)$ in the chosen reference. Reverse order uses the complementary occupation, including a zero mode when present. In particular when $\nu=0$ the empty mode has charge $-1/2$ by \eqref{e:falpha}. Subtraction of the displayed poles, followed by restriction to the diagonal, defines the local normal products. For differentiated fields subtract the corresponding differentiated poles. Define
\begin{equation}\label{e:flatcurr}
\begin{aligned}
T_{\rm b}&=\sum_i:j_i^+j_i^-:,&
T_{\rm f}&=\tfrac12\sum_i
\big(:\partial\psi_i^+\psi_i^-:-:\psi_i^+\partial\psi_i^-:\big),\\
J&=\sum_i:\psi_i^+\psi_i^-:,&
G^\pm&=\sqrt2\sum_i:\psi_i^\pm j_i^\mp:,\qquad T=T_{\rm b}+T_{\rm f}.
\end{aligned}
\end{equation}
The labels contract invariantly for the full unitary group. In each pair the target twists cancel. The fields $G^\pm$ retain the spin lift. On finite-energy inputs each fixed normally ordered mode has only finitely many terms, since large positive frequencies annihilate the input, and the two frequencies have prescribed sum. The zero-frequency subspace is finite at fixed momentum and loop component. Moving annihilators to the right by the commutation relations gives the contraction expansion in strict radial order. The geometric series and all fixed derivatives in \eqref{e:fcon} converge normally there.

The constant term of $C_{\rm b}$ gives the oscillator ground weight. Writing $D_{\rm f}=C_{\rm f}-(z-w)^{-1}$, the corresponding fermion contribution is
\[
\left.\tfrac12(\partial_z-\partial_w)D_{\rm f}(z,w)\right|_{z=w}
=\frac{q(q-1)+q}{2w^2}=\frac{(\nu-1/2)^2}{2w^2}.
\]
The two occupation commutators of $J_0$ with $a_r,a_r^*$ are $a_r,-a_r^*$, respectively. On the right these signs reverse. Thus each change, including a zero mode, changes total charge by $1$ or $-1$. Both references together have zero total charge.

\Needspace{6\baselineskip}
\begin{proposition}\label{p:flatalg}
The fields \eqref{e:flatcurr} and their right counterparts satisfy the two commuting graded $N=2$ algebras with $c_L=c_R=3d_0$. On the paired oscillator basis let $N_\pm$ count all excitation energies of the respective sides. Before the finite group projection one has
\begin{equation}\label{e:flatspec}
\begin{aligned}
h_\pm&=\tfrac14|p\pm w|^2+N_\pm+
\tfrac12\sum_i\big(\theta_i(1-\theta_i)+(\nu_i-\tfrac12)^2\big),\\
H_{\rm b}+H_{\rm f}&=h_++h_- -d_0/4,\qquad S=h_+-h_-,\\
\ee^{2\pi\ii S}&=U_{\rm flat}(b)\Pi_{\rm flat}^{\eps},\qquad
\ee^{\ii\pi(Q_++Q_-)}=\Pi_{\rm flat}.
\end{aligned}
\end{equation}
The time unit here is the cylinder of circumference $2\pi$.
\end{proposition}
\begin{proof}
Write $u=z-w$. A single contraction of $T_{\rm b}$ with $j^\pm$ gives $j^\pm(z)/u^2$. For $T_{\rm f}$ with $\psi^\pm$, the order of the two odd factors gives
\[
\tfrac12\left(\frac{\partial\psi^\pm(z)}u+
\frac{\psi^\pm(z)}{u^2}\right)
\sim\frac{\psi^\pm(w)}{2u^2}+\frac{\partial\psi^\pm(w)}u .
\]
The two terms have the same sign because differentiation of the pole and interchange of odd fields each contribute a minus sign. For $J(z)J(w)$ the two single contractions cancel and the double contractions give $d_0/u^2$. The single contractions of $J(z)$ with $\psi^\pm$ give $\pm\psi^\pm(w)/u$. Thus $J(z)G^\pm(w)\sim\pm G^\pm(w)/u$. Equal supercharges have no contraction. The opposite pair gives
\[
\begin{aligned}
G^+(z)G^-(w)
&\sim \frac{2d_0}{u^3}+\frac2{u^2}
\sum_i\big(:\psi_i^+\psi_i^-:(w)+u:\partial\psi_i^+\psi_i^-:(w)\big)
+\frac{2T_{\rm b}(w)}u\\
&=\frac{2d_0}{u^3}+\frac{2J(w)}{u^2}
+\frac{2T(w)+\partial J(w)}u .
\end{aligned}
\]
We used $2\sum_i:\partial\psi_i^+\psi_i^-:=2T_{\rm f}+\partial J$. These identities give \eqref{e:FT} with $b_F=2,\ k=d_0$. The residue calculation from \eqref{e:FT} to \eqref{e:vir} now gives
\[
\begin{aligned}
T(z)T(w)&\sim\frac{3d_0}{2u^4}+\frac{2T(w)}{u^2}
+\frac{\partial T(w)}u,\\
T(z)X(w)&\sim\frac{h_X X(w)}{u^2}+\frac{\partial X(w)}u,
\qquad (X,h_X)=(J,1),(G^\pm,3/2).
\end{aligned}
\]
Here the residue identity is the contour identity for convergent radial products, obtained by taking the difference of the two nested contours. The right calculation uses the conjugate fields. Across the sides only the grading sign occurs. The adjoints on finite blocks send a mode to the opposite index with opposite charge by the oscillator adjoints and the real zero-mode constants.

The zero momentum modes of the two boson currents give $\frac12|(p\pm w)/\sqrt2|^2$. The constant terms just computed give the ground shifts. The simple and double poles of $T$ show that a mode of index $r$ changes its side's weight by $-r$, proving the first line of \eqref{e:flatspec}. Its energy assertion follows from \eqref{e:bosonspec} and \eqref{e:fcyl}, since $-1/6-1/12=-1/4$. Equation \eqref{e:bosont}, the fermion phases at the end of the cylinder calculation, and the total charge computation prove the remaining equalities on a complete basis.
\end{proof}

\subsection{Variation in the boundary Hilbert spaces}
\begin{lemma}\label{l:flatvary}
For smooth finite-parameter families pulled back to a fixed surface with fixed shorter product collars, the flat kernels are smooth as Hilbert tensors. A fixed finite number of derivatives admits a locally uniform positive margin in the energy weights at the boundaries.
\end{lemma}
\begin{proof}
First consider closed surfaces, identifying the bundles by transport. For the scalar Laplacian the parallel kernel has constant dimension. For $\Delta_+$ choose $b>0$ off the spectrum at the given metric, and put $P=\id_{[0,b]}(\Delta_+)$. In local unitary identifications the resolvent on the contour around this interval is smooth by the inverse formula
\[
\partial (C-z)^{-1}=-(C-z)^{-1}(\partial C)(C-z)^{-1},
\qquad C-z:H^2\longrightarrow L^2 .
\]
Thus $P$ is smooth of fixed rank locally. Including all zeros in the finite determinant gives
\[
Z_{\rm f}=\det(\Delta_+|_{\im P})\,
\det_\zeta(\Delta_+|_{\ker P}).
\]
The second factor and the scalar determinant off the parallel kernel are smooth by the heat expansion \cite{Gilkey}. Indeed subtract the expansion of the complementary trace through $t^1$ at zero, including the Taylor terms of the removed finite block. For any finite number of parameter derivatives the remainder divided by $t$ stays integrable, by taking two additional differential orders in the parametrix per derivative. At infinity use the uniform gap on the complement and Duhamel's formula. These estimates require only uniform ellipticity and bounds on finitely many derivatives of the coefficients.

The obstruction and integral classes in \eqref{e:bclasses} are fixed. The harmonic representatives vary smoothly by the same inverse formula off the parallel kernel. Their energies are quadratic in the free lattice coordinates $z$, with locally uniform positive quadratic part by Section~\ref{s:cover}. Thus for every order $k$
\[
|\partial^k\ee^{-S_{\alpha(z,\nu)}}|
\le C_k(1+|z|)^{2k}\ee^{-c|z|^2}.
\]
This proves closed smoothness. Now let $F(s)$ be a boundary tensor for either field. By Propositions~\ref{p:bosonsew} and~\ref{p:fsew}, $K(s,t)=\ip{F(s)}{F(t)}$ is the closed amplitude on the reflected double with independent metrics on the two halves, using the spin lifts of \eqref{e:fdouble}. The fixed collars give a smooth family on the double. With $\delta_h^\alpha$ an iterated real difference quotient in the indicated coordinates,
\[
\ip{\delta_h^\alpha F(s)}{\delta_l^\beta F(t)}
=\delta_{h,s}^\alpha\delta_{l,t}^\beta K(s,t)
\longrightarrow \partial_s^\alpha\partial_t^\beta K(s,t).
\]
For $s=t,\ \alpha=\beta$ the squared norm of the difference of two quotients tends to zero by expanding its three terms. Convergence is locally uniform by smoothness of $K$. Taking the increments to zero successively identifies the limits as the continuous derivatives of $F$. Finally remove shorter fixed collars and restore them by sewing. Their constant heat factors give the positive margin by \eqref{e:babs} and \eqref{e:fcyl}.
\end{proof}

\subsection{The geometric stress tensor}
Write $\cA$ for the product kernel. Let $f$ be a holomorphic test section of the linear flat bundle on an annulus extending across its two boundaries. In the circle frames let $j(f_i)$ denote the left current smeared by the restriction to end $i$. On finite-energy matrix elements,
\begin{equation}\label{e:linearflat}
j(f_1)\cA=\cA j(f_0).
\end{equation}
Indeed put the square root of the Gaussian density into the wave functions for the finitely many differentiated coordinates. It cancels the compensation in \eqref{e:bconstants} in those coordinates. The derivative of the classical action is the normal derivative of the harmonic section. Thus $P_Y$ acting at the output gives $+\ii\partial_\nu Y$. By integration by parts at the input it gives $-\ii\partial_\nu Y$. Boundary terms on the position domain cancel by the relabeling of lifts. In the coordinate $\tau+\ii\varphi$ increasing toward the output, at both ends one obtains
\[
\frac{\ii\partial_\tau Y+\partial_\varphi Y}{\sqrt2}
=\ii\sqrt2\,\partial_{\tau+\ii\varphi}Y .
\]
The pairing of $f$ with $\partial Y$ is a single-valued holomorphic one-form. Its integrals agree on the two circles. First take smooth boundary data in the differentiated kernel. The resulting boundary identity extends by continuity in distributions since the remaining terms pair $N$ and the tangential derivative with smooth tests.

For the integration by parts fix the loop labels and a compact domain of positions. In each torsion class the dependence on the free integral vector $z$ in the compensated kernel is a Gaussian with positive matrix $H$ and center $z_*$ affine in the boundary variation. Thus
\[
\frac{\sum_z(1+|z|)\ee^{-|z-z_*|_H^2}}
{\sum_z\ee^{-|z-z_*|_H^2}}
\le 1+|z_*|+C_H\le C(1+\|x\|_{H^{-\delta}}).
\]
Indeed the mean distance is bounded by periodicity and continuity, and the linear term pairs $x$ with smooth data. Each smeared normal derivative is linear in $z$ and in the boundary variation up to a constant. Hence after summation its absolute contribution is bounded by $C_f(1+\|x\|_{H^{-\delta}})\cA_{\rm b}$, uniformly for Fourier truncations of $f$. This is integrable against any finite oscillator polynomial by Proposition~\ref{p:bosonsew}, Cauchy--Schwarz and the Gaussian moments. We can integrate by parts with compact cutoffs in the differentiated coordinates, remove the cutoffs and then sum the analytic Fourier series. On energy $E$ the mode of index $r$ has norm at most $C(1+E+|r|)^{1/2}$ by the oscillator formula. This proves \eqref{e:linearflat} and the oriented sum identity on several ends. The right current uses the conjugate coordinate.

For $\psi^+$ the test is a holomorphic half-differential with values in $E^{1,0}$. Its traces lie in $P\HH_\partial$. For $\psi^-$ take a holomorphic half-differential with dual coefficients. Hermitian conjugation gives a negative chiral solution, and identification by $c(\nu)$ supplies the input sign. The two equalities are now exactly \eqref{e:carline}. Passing the test through the paired operator in \eqref{e:fpair} cancels the factor $(-1)^p$ by the grading on the other chirality. Thus for the pullback across the inner parameter $f$, a weight $h=1,\frac12$ field of mode index $r$ uses the test
\begin{equation}\label{e:ftest}
f(z)^{r+h-1} f'(z)^{1-h} .
\end{equation}
The lift determines the square root. In this formula the coefficient of a half-differential is in the plane frame. Multiplication by $z^{1/2}$ gives its cylinder coefficient.

\begin{proposition}\label{p:flatward}
For the product kernel the local variation formula is \eqref{e:metrictotal}, with $c=3d_0$ and with the modes of \eqref{e:flatcurr}.
\end{proposition}
\begin{proof}
Consider the standard annulus with inner parameter $f_0(z)=qz,\ 0<q<1$. Perturb it by $f_\epsilon(z)=q(z+\epsilon z^{k+1})$ on a fixed collar, for $k\in\Z$. The parameter need only be defined on that collar. For small $\epsilon$ this gives actual embedded circles. Take metrics obtained by a radial cutoff of the change in the log conformal factor from the new collar to the old cylinder. This choice is natural under rotations and at zero the metric is flat. Use the two real derivatives to form $\partial_\epsilon$ at zero, denoted by a dot. If $B_r$ is a left linear field mode of weight $h$, \eqref{e:ftest} and the corresponding transmission identity give
\[
\begin{aligned}
\left.\partial_\epsilon(f_\epsilon^{r+h-1}
(f_\epsilon')^{1-h})\right|_0
&=q^r\big(r+(1-h)k\big)z^{r+k+h-1},\\
B_r\dot\cA
&=q^r\big(\dot\cA B_r+(r+(1-h)k)\cA_0B_{r+k}\big),\\
[B_r,L_k]&=(r+(1-h)k) B_{r+k}.
\end{aligned}
\]
The commutator follows from the two poles in Proposition~\ref{p:flatalg}. Subtracting shows that $D_k=\dot\cA-\cA_0 L_k$ satisfies all undeformed transmission identities. The right tests have zero holomorphic derivative and commute with $L_k$. Differentiation is valid by Lemma~\ref{l:flatvary} and the analytic collar Fourier bounds.

An annulus preserves the loop component. Simultaneous translation of its ends by $F$ preserves the metric action, hence momentum is preserved. At fixed component and momentum every positive mode kills the image under $D_k$ of the ground space. Thus the image lies in that same space. The zero fermion modes act there by the full matrix algebra, so $D_k$ is scalar there. Applying the creation modes with their factors $q^{|r|}$ determines $D_k$ on every finite vector. It is consequently a multiple of $\cA_0$ on that component and momentum. For $k\ne0$, rotation of both parameters through $a$ takes $f_\epsilon$ to $f_{\epsilon\exp(-\ii ka)}$ by $z\mapsto\ee^{\ii a}f_\epsilon(\ee^{-\ii a}z)$. Both terms in $D_k$ therefore transform by $\ee^{-\ii ka}$, whereas $\cA_0$ is invariant on the same block. The multiple is zero.

For $k=0$ use \eqref{e:flatspec}. If $q$ is multiplied by $\ee^{t x_0}$, the derivative of the cylinder is
\[
\cA_0\big((\Re x_0)(A-c/12)+\ii(\Im x_0)S\big)
=\cA_0\big(x_0L_0+\bar x_0\bar L_0-(c/12)\Re x_0\big).
\]
Let $V_N$ be the symmetric Laurent truncations of
an analytic velocity $V$. On a strictly shorter closed
collar their errors in every fixed $C^j$ norm are
$O_j(\ee^{-cN})$ by Cauchy estimates. Take a smooth
bump $\eta$ supported in $(-1/4,1/4)$ with $\eta(0)=1$
and set
\[
 V(t)=V+\sum_{N\ge2}\eta\big(N^2(t-1/N)\big)(V_N-V).
\]
The supports in $t$ are disjoint. Each fixed number of
$t$-derivatives costs only a polynomial in $N$, so this
is smooth through zero with $V(0)=V$ and $V(1/N)=V_N$.
Use $q(z+\epsilon V(t,z))$ on a common shorter collar,
with the same cutoff construction and fixed shorter
product collars after pullback. For small real $\epsilon$
these are embeddings by uniform $C^1$ control. Thus
Lemma~\ref{l:flatvary} makes the derivative at
$\epsilon=0$ continuous in $t$. The same holds with
$\ii V$ in place of $V$. Hence the first variations
for the truncations converge to the desired one. On finite inputs the mode sum converges by \eqref{e:virlinear}, whose proof uses just positivity, the Virasoro relations and the adjoints. Cut out a standard annulus at the moving end of an arbitrary surface. Its exterior stays fixed. Any remaining infinitesimal change of the adapted metric gives $(c/(12\pi))\int K_g\lambda\,\dd\mu_g$ by the two Weyl calculations. The cutoff change on the standard annulus itself contributes zero to this integral since $K_g=0$ there at the base point. Sewing back gives \eqref{e:metrictotal}.
\end{proof}

\subsection{The cap, the dual circle and local insertions}
For the standard disc with the radial cap metric the bundle is trivial, the boundary spin is NS and only winding zero extends. The scalar Dirichlet-to-Neumann map is \(A_\partial\) by the Fourier expansion of harmonic functions, so the oscillator compensation is exact. The kernel is constant in position. Holomorphic half-differentials on the disc have cylinder frequencies \(1/2,3/2,\ldots\), hence \(P=\Pi\) and the fermion is in the reference line. Let \(d_*>0\) be the norm of this disc state. Multiply every surface by \(d_*^{-\chi(\Sigma)}\). Euler characteristic adds under circle sewing. With the positive choice of the paired reference this gives
\[
\Omega_{\rm flat}
=\vol(T_t)^{-1/2}\id_{\{[l]=0\}}\otimes
\Omega_{\rm f},\qquad \|\Omega_{\rm flat}\|=1 .
\]
On the untwisted NS circle this is the unique weight-zero line by \eqref{e:flatspec}. Filling both ends of a disc annulus $P_f=\mathbb D\setminus f(\overline{\mathbb D})$ by such caps gives exactly $r(P_f,g)$ in \eqref{e:metricr} for $c=3d_0$. Indeed the reference double of two caps has value one and the sphere value changes by the proved Weyl factor. Filling only the inner end gives $r(P_f,g)\Omega_{\rm flat}$, since the resulting unit disc has unchanged outer parameter and differs from the standard disc by a change of interior metric.

For clarity, the dual circle can be recovered directly from sewing. Parametrize both ends of a round cylinder of length $s>0$ as incoming, with inverse frames and compatible spin lifts. Regard its bilinear form as $B_s:\HH_b\to\HH_{b^{-1}}^\vee$, where the dual is the continuous linear dual. Reflect with inverse frame matching. On the common leg choose the lift giving the ordinary contraction as in \eqref{e:fdouble}. Indeed, writing $b_{ji}=B_s(e_i)(f_j)$ in homogeneous bases and placing that leg last gives
\[
\sum_j(-1)^{|f_j|}(-1)^{|f_j|}\overline{b_{jk}}b_{ji}
=(B_s^*B_s)_{ki}.
\]
The first sign comes from the supertrace, the second from the lift. On interchanging the legs the two graded permutation signs cancel, since $B_s$ is even. The result in either case is a positive operator on a cylinder with no angular shift or frame change. The only possible extra factor is parity, excluded on a nonzero odd space by strict positivity of the heat operator there. Thus sewing one end or adjoining an ordinary cylinder gives, for $H=A-c/12$,
\[
B_s^*B_s=\ee^{-2sH_b},\qquad
B_s B_s^*=(\ee^{-2sH_{b^{-1}}})^\vee,\qquad
B_{s+t}=B_s\ee^{-tH_b}.
\]
Both heat operators are injective with dense range. Polar decomposition gives $B_s=B\ee^{-sH_b}$ with $B$ unitary and independent of $s$ by the last identity. Attaching this cylinder changes a boundary from output to input with the same positive heat factor as in the original orientation. Canceling the factor on each finite block gives the dual identification for that boundary. Reflection gives its inverse. The signs under changes of order are the graded permutation signs.

For an annulus punctured at $z$, with a small ordinary NS disc removed there, normalize by the scalar of the capped metric sphere. This scalar is defined using the trivial bundle and the fillable spin structure even when the actual annulus is twisted. A cylinder at a hole of radius $\rho$ then contributes $\rho^A$ by \eqref{e:metriccyl}. Remove this factor on finite inputs. Apply the oriented form of \eqref{e:linearflat} or \eqref{e:carline} with a test of the form
\[
\frac{(\zeta/z)^\gamma}{\zeta-z}(\dd\zeta)^{1-h},\qquad
\gamma\equiv r+h-1\pmod\Z ,
\]
with the chosen spin and frame lift and the branch equal to one in the numerator at $\zeta=z$. Its small-circle pole acts by $B_{-h}\Omega_{\rm flat}$. The regular terms have indices at least $1-h$ and kill the vacuum, including the zero boson momentum. On the other circles the two expansions of the coefficient are
\[
\begin{array}{ll}
\displaystyle\sum_{n\ge0}\zeta^{\gamma-1-n}z^{n-\gamma},
&|\zeta|>|z|,\\[3pt]
\displaystyle-\sum_{n\ge0}\zeta^{\gamma+n}z^{-1-n-\gamma},
&|\zeta|<|z|.
\end{array}
\]
Subtracting the two boundary readings gives all tests $\zeta^{r+h-1}$ once each with coefficients $z^{-r-h}$. Hence the local insertion of $B_{-h}\Omega_{\rm flat}$ is the linear field itself. With two such discs take the finite part after subtracting \eqref{e:fcon}'s poles. The strict annulus convergence and Cauchy's formula give exactly \eqref{e:flatcurr} as state insertions. The same argument applies to the right fields. By the proven sewing on the complement of a disc, these local identities hold in arbitrary sewn surfaces.

\subsection{The momentum three-point coefficient}
Write $e_k$ for the NS state with zero winding and no excited oscillators whose position wave function is $\vol(T_t)^{-1/2}\ee^{\ii(p,y)}$, $p=\sqrt2\,t\,k$, $k\in\Lambda^*$. Then
\begin{equation}\label{e:planewave}
A e_k=t^2|k|^2e_k,\qquad
\ip{e_i}{\cY(e_j,1)e_k}=\id_{\{i=j+k\}} .
\end{equation}
The first statement is \eqref{e:flatspec}. For the second, cap the holes by vacuum discs after multiplying each boundary state by its character. Use the trivial bundle on the sphere. The constant position integral divided by its vacuum value gives $\id_{\{\sum p_i=0\}}$, with the dual momentum at the output. For a neutral list the character is independent of the common translation. The remaining normalized integral is a Gaussian characteristic function. Indeed the filled sphere has one homotopy class, and Lemma~\ref{l:bunfold} unfolds the relative lifts of the boundaries with just the common lattice divided out. The covariance off the constants is $D^{-1}$ by \eqref{e:benergy} and \eqref{e:gausscut}.

For disjoint discs $D_i$ of centers $z_i$ and radii $\rho_i$, set
\[
V(z)=-\sum_i p_i\int_0^{2\pi}
\log|z-z_i-\rho_i\ee^{\ii\theta}|\,\frac{\dd\theta}{2\pi}
=-\sum_i p_i\log\max(|z-z_i|,\rho_i).
\]
The second equality is the mean value formula applied inside and outside each circle. Neutrality makes $V$ regular at infinity. The function is continuous and harmonic off the circles. Its outward normal derivatives from the two sides of the $i$-th seam sum to $p_i$ in the unit collar metric, since the exterior side contributes $-\rho_i\partial_{\rho_i}(-p_i\log\rho_i)=p_i$ and the interior side contributes zero for the self term. Thus $V$ realizes $D^{-1}$ on the prescribed sources up to a constant. Averaging it over the circles gives the normalized integral
\[
\id_{\{\sum p_i=0\}}
\exp\left(\tfrac12\sum_i|p_i|^2\log\rho_i
+\sum_{i<j}(p_i,p_j)\log|z_i-z_j|\right).
\]
Take the two finite discs at $0,1$. For the output at infinity use $|z|=R$ enclosing both, with radius $\rho_3=R^{-1}$ in the coordinate $1/z$. The same mean value formula holds with the outer circle term $-p_3\log\max(|z|,R)$. The self and cross terms involving this circle in the exponent are now
\[
\big(\tfrac12|p_3|^2+(p_1+p_2,p_3)\big)\log R
=-\tfrac12|p_3|^2\log R=\tfrac12|p_3|^2\log\rho_3 .
\]
Thus multiplication by $\prod_{i=1}^3\rho_i^{-|p_i|^2/2}$ cancels all radius factors. The pair at $0,1$ contributes one. This proves \eqref{e:planewave}. A change of affine frame acts by pullback on these characters, so the identification is equivariant.

\section{The permutation cover and the motion of a disc}\label{s:perm}
\subsection{One cover for each orbit}
Use the single principal $G$-bundle $P$ on the base surface for every factor of \eqref{e:targetcover}. For each nonflat representative we use
Theorem~\ref{t:curvedsew} and the comparison
\eqref{e:samplegoal} proved in Proposition~\ref{p:sample}.
If $I=\varnothing$, this step is unnecessary.

Fix an orbit $I_0\subset I$ with representative $M$ and $c=3\dim_\C M$. Take the unramified cover, the pulled-back metric and spin structure, and transport by \eqref{e:targettransport}. In a boundary cycle $C$ of length $l$, write $z=y^l$ on the collar. The pulled-back metric there is $l^2|\dd y/y|^2$. For a smooth function $\psi$ equal to $-\log l$ on each such collar, set
\begin{equation}\label{e:permsurf}
\begin{aligned}
\widetilde\Sigma&=P\times_G I_0,\qquad
\widetilde g=\pi^*g,\\
\mathcal B_{I_0}(\Sigma,P;g)&=
\ee^{-\mathcal W_c(\widetilde g,\psi)}\,
\mathcal A_M(\widetilde\Sigma,\ee^{2\psi}\widetilde g).
\end{aligned}
\end{equation}
The subscript on $\mathcal W$ specifies the central charge. If $\psi$ changes to $\psi+\phi$, then $\phi$ vanishes on shorter collars. Equations \eqref{e:Wcoc} and \eqref{e:anygenus} cancel the change. On sewing, take the same constant on the two lifted ends. The two integrals add and the lifted Hilbert contractions agree with cutting the entire inverse image of the seam. A base Weyl change $\lambda$ supported off the collars gives
\[
\mathcal W_c(\widetilde g,\pi^*\lambda)
=|I_0|\,\mathcal W_c(g,\lambda)
=\mathcal W_{|I_0|c}(g,\lambda).
\]
This is exactly the change of log scale in \eqref{e:permsurf} by the cocycle identity. No separate gauging has been made on the cover.

At a boundary with holonomy \(b\), start a cycle at \(i\). The successive indices are \(i,bi,\ldots,b^{l-1}i\), since \([p b,i]=[p,bi]\). The lifted circle thus has spin \(\sigma^l\) and holonomy \(v=\gamma(b^l,i)\). A prime denotes quantities for this circle in its own circumference units. A base cylinder of length \(s\) gives length \(s/l\) upstairs after the constant rescaling. For a field of cylinder weight \(h\) the change of coordinate contributes \(l^{-h}\). Unfolding the angular integral gives
\[
\sum_{j=0}^{l-1}\int_0^{2\pi}
\ee^{\ii r\varphi}\sigma_h^j l^{-h}
F'\left(\frac{\varphi+2\pi j}{l}\right)\frac{\dd\varphi}{2\pi}
=l^{1-h}\int_0^{2\pi}
\ee^{\ii lr u}F'(u)\,\frac{\dd u}{2\pi}.
\]
Here $\sigma_h=\ee^{2\pi\ii r}$ is $1$ for the stress tensor and current, and $\sigma$ for the supercurrents. For the right modes reverse the Fourier sign. The fields being summed are the geometrically normalized insertions of Section~\ref{s:metrics} on each sheet, transported to the starting frame. They are invariant under the target transports. The stress zero mode uses $L_0-c/24$ on a cylinder. Thus
\begin{equation}\label{e:longperm}
\begin{aligned}
L_m^C&=l^{-1}L'_{lm}+\delta_l\id_{\{m=0\}},&
\delta_l&=\frac c{24}(l-l^{-1}),\\
J_m^C&=J'_{lm},&
G_r^{C,\pm}&=l^{-1/2}G_{lr}^{\prime\pm},\\
A_C&=l^{-1}A'+2\delta_l,& S_C&=S'/l .
\end{aligned}
\end{equation}

For an even cycle in the NS sector $lr$ is integral as required by $\sigma^l=1$. To check the central terms in \eqref{e:fullN} use
\[
\begin{aligned}
\frac c{12l^2}\big((lm)^3-lm\big)-2m\delta_l
&=\frac{lc}{12}(m^3-m),\\
\frac c{3l}\big(l^2 r^2-\tfrac14\big)-2\delta_l
&=\frac{lc}3\big(r^2-\tfrac14\big),&
\frac c3(lm)&=\frac{lc}3m.
\end{aligned}
\]
For the noncentral terms the index change supplies a factor $l$ for every linear frequency and the field factors are $l^{1-h}$. For instance $l^{-3/2}(lm/2-lr)G'_{l(m+r)}=(m/2-r)G^C_{m+r}$. Thus each cycle contributes $lc$ in each chirality.

\subsection{Changing the start of a cycle}
Continuing the lifted angular variable by one base turn multiplies it by the short-circle spin sign on an odd state when the original frame is restored. Write $\eps_\sigma=(1-\sigma)/2$. The resulting operator and its $l$-th power are
\begin{equation}\label{e:startcycle}
\begin{aligned}
R_C&=\Pi_C^{\eps_\sigma}\ee^{2\pi\ii S'/l},\\
R_C^l&=\Pi_C^{l\eps_\sigma+\eps_{\sigma^l}}U'(v)=U'(v).
\end{aligned}
\end{equation}
The second line uses \eqref{e:spaceall} and the congruence $l\eps_\sigma\equiv\eps_{\sigma^l}\pmod2$. In particular $R_C$ intertwines the base modes. For an odd mode the angular conjugation gives $\ee^{-2\pi\ii r}=\sigma$, and the parity conjugation gives $\sigma$ again.

Let $b_1=hbh^{-1}$ and choose the initial index $i_1$ of $hC$. For $hi=b_1^r i_1$ set
\[
\eta_h=\gamma(b_1^{-r}h,i),\qquad
U_C(h)=R_{hC}^r\,U'(\eta_h).
\]
By \eqref{e:targettransport}, $\eta_h v=v_1\eta_h$ with $v_1=\gamma(b_1^l,i_1)$. Replacing $r$ by $r+l$ replaces $\eta_h$ by $v_1^{-1}\eta_h$, which cancels the extra factor in \eqref{e:startcycle}. For a second change $k$, let $b_2=kb_1k^{-1}$, $ki_1=b_2^s i_2$. Then
\[
\begin{aligned}
(b_2^{-s}k)(b_1^{-r}h)&=b_2^{-s-r}kh,\\
U_{hC}(k)U_C(h)&=R_{khC}^{s+r}
U'(\gamma(b_2^{-s-r}kh,i))=U_C(kh).
\end{aligned}
\]
The second identity uses the intertwining of $S'$ and parity by $U'$. The only further operation on the cycles is graded permutation. This gives a genuine action on their tensor product.

\subsection{Moving the center by varying the collar}
We prove the disc formula directly from the stress variation. This proof also applies to the affine torus part. Let $f$ be holomorphic and injective on a neighborhood of the closed unit disc, with $f(\overline{\mathbb D})\subset\mathbb D$. Use the lift of the inner coordinate along the chosen path. On the annulus $P_f$ put
\begin{equation}\label{e:disckernel}
K_C(f)=\frac{\mathcal B_C(P_f,g)}{r_c(P_f,g)^l},
\qquad r_c(P_f,g)=\ip{\Omega}{\mathcal A_M(P_f,g)\Omega}>0 .
\end{equation}
Here $\mathcal B_C$ is the single annular component of \eqref{e:permsurf}. The denominator uses the untwisted NS sector on the base. It equals \eqref{e:metricr} by capping with vacua. For the flat factor read $l=1,\ c=3d_0$, take the flat amplitude in the numerator and use the preceding cap calculation in the denominator. The Weyl laws make $K_C$ independent of the choice of adapted metric. Filling just the inner end of the reference annulus gives $r_c\Omega$. For the nonflat case this also follows from \eqref{e:Yvac} and the invariance of the vacuum under the centered coordinate and translation. Therefore the reference scalars multiply. By sewing and \eqref{e:metriccyl},
\begin{equation}\label{e:discmult}
K_C(f\circ h)=K_C(f)K_C(h),\qquad
K_C(\rho z)=\rho^{(A'-c/12)/l+lc/12}=\rho^{A_C}\quad(0<\rho<1).
\end{equation}
For the flat case $A_C$ denotes $A$. The cylinder rotation also gives the chosen lift of $\exp(\ii\theta S_C)$.

\begin{lemma}\label{l:discvel}
On finite inputs, along any smooth path of these disjoint inner and outer circles with the outer parameter fixed,
\begin{equation}\label{e:discvel}
\dot K_C=K_C\sum_{j\ge-1}
(x_j L_j^C+\bar x_j\bar L_j^C),
\qquad \frac{\dot f}{f'}=\sum_{j\ge-1}x_j z^{j+1}.
\end{equation}
\end{lemma}
\begin{proof}
At the parameter in question isolate a strictly positive annulus next to the moving edge, using the current parameter as chart. Keep its outer cut fixed. Choose the metric to be flat cylindrical on this annulus at the given time, extending the change of collar metric by a cutoff there and making no change on its complement. Only the velocity at this time is needed. The outer piece is fixed by construction, and by metric independence we may repeat this choice at every parameter.

On its lift take $\psi=-\log l$ throughout. The lifted annulus has geodesic boundaries for the adapted metrics, so Gauss--Bonnet gives $\int K\,\dd\mu=0$. Thus $\mathcal W_c(\widetilde g,\psi)=0$ along the local variation. The velocity on the lifted collar is determined by $\dd(y^l)$,
\[
\widetilde X(y)=\frac{X(y^l)}{l y^{l-1}}
=\frac1l\sum_{j\ge-1}x_j y^{lj+1}.
\]
This identity is used on a collar only. A pole at $y=0$ for $j=-1,\ l>1$ is allowed. Formula \eqref{e:metrictotal} on the lifted annulus gives the right action
\[
\frac1l\sum_{j\ge-1}(x_jL'_{lj}+\bar x_j\bar L'_{lj})
-\frac{c}{12l}\Re x_0\,\id .
\]
The curvature integral vanishes at this time. For $r_c$, use \eqref{e:metricvar} on the base. The cap chart $F$ is $f$ up to a Möbius change on the sphere. Both $\{F,z\}$ and $X$ extend holomorphically to the closed disc, so $\Res_z(\{F,z\}X)=0$. The metric change has support where the initial curvature vanishes. Consequently $\dot r_c/r_c=-(c/12)\Re x_0$. After division the additional term is
\[
\frac c{12}(l-l^{-1})\Re x_0
=\delta_l(x_0+\bar x_0).
\]
This is precisely \eqref{e:longperm}. For the flat case the same computation uses Proposition~\ref{p:flatward}. In each case sewing to the fixed exterior gives \eqref{e:discvel}.
\end{proof}

\begin{proposition}\label{p:discmove}
Let $a=f(0)$, and let $U_C$ be the centered germ action \eqref{e:germU} for the modes in \eqref{e:discvel}. Then on each finite-energy vector
\begin{equation}\label{e:discmove}
K_C(f)=\mathcal P_C(a)U_C(f-a),\qquad
\mathcal P_C(a)=\exp(a L_{-1}^C+\bar a\bar L_{-1}^C).
\end{equation}
The series on the right converges in the Hilbert space for the stated inputs.
\end{proposition}
\begin{proof}
For $f(0)=0$ put $f_s(z)=f(sz)/s$, extending to $s=0$ by $f'(0)z$. The maximum of $|f(z)/z|$ on the disc is less than one by the maximum principle, so these are strict embeddings. The velocity has $x_{-1}=0$. On every finite initial energy interval, \eqref{e:discvel} is a finite system on the input, since no mode raises energy. The same system holds for $U_C(f_s)$ by composition of germs. Their initial values agree by \eqref{e:discmult} and rotation. Uniqueness proves the centered case.

Next fix $0<\rho<1-|a|$ and $f_s(z)=sa+\rho z,\ 0\le s\le1$. Write $K_s=K_C(f_s)$ and $B=\rho^{-1}(a L_{-1}^C+\bar a\bar L_{-1}^C)$. Then $\dot K_s=K_sB$. For $v$ in the spectral subspace $0\le A_C\le E$, \eqref{e:virlinear} gives
\[
\|B^j v\|\le C_{a,\rho}^j
\prod_{i=0}^{j-1}(1+E+i)\,\|v\| .
\]
The kernels $K_s$ have bounded norm on this compact path. This follows locally from the positive collar bounds \eqref{e:abstensor} on the lifted annulus and continuity of the metric factors, or from Lemma~\ref{l:flatvary}. Against a finite row $u$, the $j$-th derivative is $\ip{u}{K_sB^jv}$. The displayed estimate divided by $j!$ gives a positive Taylor radius independent of $s$, by the integral remainder formula. At $s=0$ the derivatives are
\[
\ip{u}{\rho^{A_C} B^jv}
=\ip{u}{(a L_{-1}^C+\bar a\bar L_{-1}^C)^j\rho^{A_C}v}.
\]
These vanish for $j$ above the largest energy of $u$. The resulting polynomial agrees with the matrix element on the entire interval by real analyticity. For an input eigenvector the terms of different total degree have different energies. Their partial sums at $s=1$ are the corresponding orthogonal projections of $K_1v$. This proves convergence in norm and $K_1=\mathcal P_C(a)\rho^{A_C}$ on finite vectors.

Finally choose $0<s<1$ so small that $h(z)=(f(sz)-a)/\rho$ is a strict centered disc. By the two cases and \eqref{e:discmult},
\[
\begin{aligned}
K_C(f)s^{A_C}
&=K_C(a+\rho z)K_C(h)
=\mathcal P_C(a)\rho^{A_C}U_C(h)\\
&=\mathcal P_C(a)U_C(f-a)s^{A_C}.
\end{aligned}
\]
Cancel $s^{A_C}$ on each finite input block. Only the collar velocity was lifted, so the location of zero relative to the moving disc has played no role.
\end{proof}

\section{Sewing on the quotient}\label{s:quot}
\subsection{One projection with the full multiplicities}
Use the graded tensor product of the flat space and all the cycle spaces at the same framed boundary,
\[
\HH_{\sigma,b}(Y)=\HH^{\rm flat}_{\sigma,b}
\widehat\otimes
\mathop{\widehat\bigotimes}_{C\ {\rm of}\ b}
\HH^M_{\sigma^{|C|},\,\gamma(b^{|C|},i_C)} .
\]
The representative $M$ in each factor is the one for its orbit. Denote the simultaneous frame action by $U(h)$, from $b$ to $hbh^{-1}$. Let $A_a$ denote the sum of the base energies in the $a$-sector, and define $S,Q_\pm$ by the corresponding sums. For $h=b$ the action on cycle $C$ is $R_C$ by the choice $r=1$ above. Equations \eqref{e:qparity}, \eqref{e:flatspec} and \eqref{e:startcycle} give
\begin{equation}\label{e:preproj}
\ee^{2\pi\ii S}=U(b)\Pi^{\eps_\sigma},\qquad
\ee^{\ii\pi(Q_++Q_-)}=\Pi .
\end{equation}
Each factor has a finite heat trace at every positive time, since the time on a cycle is divided by a finite length. All these operators, and the sums of the local modes, are intertwined by the simultaneous frame changes.

Set $D_G=|G|$, $\widehat\HH_\sigma=\bigoplus_{b\in G}\HH_{\sigma,b}(Y)$, and
\begin{equation}\label{e:quotH}
\HH_\sigma(X)=\widehat\HH_\sigma^G,\qquad
\ip{x}{y}_X=D_G^{-1}\sum_b\ip{x_b}{y_b}_Y .
\end{equation}
In particular $U(b)$ fixes component $b$ of every invariant family. Choose an orthonormal basis $e_i$ for \eqref{e:quotH} diagonalizing parity and total energy $E_i$. For $P_{B,a}=\id_{[0,B]}(A_a)$,
\begin{equation}\label{e:quotproj}
\sum_{E_i\le B}|(e_i)_b\rangle\langle(e_i)_a|
=\sum_{h:\,hah^{-1}=b} U(h)|_a\,P_{B,a}.
\end{equation}
Indeed $e_i/\sqrt{D_G}$ are orthonormal in the unweighted direct sum. Its orthogonal group projection is $D_G^{-1}\sum_h U(h)$, which commutes with $\bigoplus_a P_{B,a}$. Multiplying their product by $D_G$ and taking the $(b,a)$ block gives the formula. Thus compensating group phases of distinct factors survive the projection whenever their product is trivial. An independent projection on each factor could remove such vectors.

\subsection{The bundle sum}
Let $\mathscr P(\boldsymbol b)$ denote isomorphism classes of flat principal $G$-bundles with specified boundary frames and their required holonomies. Boundary orientation is read in the parameter of the corresponding physical circle. Write $\Aut_\partial P$ for automorphisms preserving the boundary frames. Let $\mathcal B_Y(\Sigma,P)$ be the product of \eqref{e:permsurf} over the orbits and the flat kernel with its disc normalization. For $k$ external circles and with incoming and dual outgoing variables in the prescribed order, set
\begin{equation}\label{e:quotsew}
\mathcal A_X(\Sigma)(v_1,\ldots,v_k)
= D_G^{\chi(\Sigma)/2-k}
\sum_{\boldsymbol b}\,\sum_{[P]\in\mathscr P(\boldsymbol b)}
\frac{\mathcal B_Y(\Sigma,P)((v_1)_{b_1},\ldots,(v_k)_{b_k})}
{|\Aut_\partial P|}.
\end{equation}
The compatible metric and spin structure are understood. The weights have no additional phase. These sums are finite since the fundamental groupoid on a finite set of base points meeting each component is finitely generated. A smooth map $\Sigma\to X$ pulls $Y$ back to a principal bundle with equivariant map to $Y$. Conversely, projecting such a map to $X$ identifies the given principal bundle with that pullback. On each fiber the equivariant map is a bijection of free transitive $G$-sets. This explains the use of the same bundle for every factor at the level of the geometric data.

\begin{theorem}\label{t:quotsew}
Under the hypotheses of Section~\ref{s:perm}, \eqref{e:quotsew} gives natural spin surface amplitudes with sewing, reflection and the Weyl factor \eqref{e:Weyl} for $c=3d$. The cylinder and the circle spaces satisfy
\begin{equation}\label{e:quotlaw}
\begin{aligned}
\mathcal A_X({\rm cyl}_{s,\theta})
&=\ee^{-s(A-d/4)}\ee^{\ii\theta S},\qquad
\Tr_{\HH_\sigma(X)}\ee^{-sA}<\infty\quad(s>0),\\
J_{\rm geo}&=-S,\qquad
\ee^{-2\pi\ii J_{\rm geo}}=\Pi^{\eps_\sigma},\qquad
\ee^{\ii\pi(Q_++Q_-)}=\Pi .
\end{aligned}
\end{equation}
Every positive collar gives an exponential summation margin. In particular every surface operator with prescribed incoming and outgoing circles is trace class.
\end{theorem}
\begin{proof}
Use an additional framed point on every connected component, divide by $D_G$ per point, and count the framed transport assignments. This is the same weight as in \eqref{e:quotsew} by orbit--stabilizer. Additional interior points may be inserted or kept across a sewing, since each has $D_G$ possible frames and the same divisor. This convention also works for closed components with stabilizers.

On cutting a sewn bundle, choose independent frames on the two new boundaries. There are $D_G^2$ choices. They determine both boundary holonomies and a unique matching $h$ in \eqref{e:quotproj}. Conversely those two frames and that matching reconstruct the sewn object with the prescribed auxiliary frames. The count contributes $D_G^2$ per seam against $D_G^{-2}$ from the two new ends. Euler characteristic adds along a circle. The contraction in each summand is the original sewing on all inverse images. This proves the equality of weights and includes nonseparating cuts. The cylinder has all possible endpoint transports. In the input sum $D_G^{-1}\sum_h U(h)$ acts as the identity on invariant families, giving the first formula of \eqref{e:quotlaw}. The trace bound follows by restriction of a finite sum of finite products of positive-time heat traces. The angular and charge identities are \eqref{e:preproj} on this subspace.

To justify the contractions let $T_v$ be the tensor on the piece at vertex $v$ of a finite sewing graph. Remove lengths $a_{ve}>0$ of all its incident collars, leaving a strict piece $T_v^0$. For $0<b_{ve}<a_{ve}$, Cauchy--Schwarz gives
\begin{equation}\label{e:quotmargin}
\begin{aligned}
M_v&=\sum_{\boldsymbol i}|(T_v)_{\boldsymbol i}|
\exp\!\left(\sum_e b_{ve}E_{i_e}\right)\\
&\le\|T_v^0\|_2\prod_e
\ee^{a_{ve}d/4}\big(\Tr\ee^{-2(a_{ve}-b_{ve})A}\big)^{1/2}
<\infty .
\end{aligned}
\end{equation}
The same bound applies before projection with the appropriate circle. A cycle margin $\ee^{a A'}$ gives $\ee^{la A_C}$ up to a constant by \eqref{e:longperm}. Thus the finite sum of bundle terms also satisfies the estimate. The Hilbert norm used here follows from the factor norms and restriction to the invariant subspace. By \eqref{e:seamtrace} the bound $M_v$ controls every trace norm obtained by grouping the remaining inputs and outputs, before and after self-sewing.

For each internal edge use $b_e$ equal to the sum of the margins at its two ends, even if they are on the same piece. Truncate the total energy there at $B_e$. With the absolute sum over exterior indices using the weights in \eqref{e:quotmargin}, the error is bounded by
\begin{equation}\label{e:quottail}
\|\operatorname{Contr}T-\operatorname{Contr}_{\boldsymbol B}T
\|_{{\rm ext},1}
\le \prod_v M_v\sum_{e\ {\rm internal}}\ee^{-b_eB_e}.
\end{equation}
Indeed mark an edge above its cutoff, extract its two exponential weights and drop the equal-index restrictions after taking absolute values. In applying \eqref{e:quotproj} choose the basis adapted to the matched Hilbert pairing. The estimate holds also in the presence of multiplicities, since \eqref{e:quotmargin} used the Hilbert norm before summing coefficients. It proves convergence of all the preceding comparisons.

The common metric change is the sum of those on the orbit covers and the flat surface. Its coefficient is $3d_0+\sum_{i\in I}3n_i=3d$. Bundle isomorphisms permute the summands with the unitary changes already computed. Reflection takes adjoints termwise and preserves the weights. Sewing to the reflection with ordinary pairing therefore gives the squared Hilbert norm.
\end{proof}

\subsection{Fields on every finite-energy state}
On a sphere remove disjoint coordinate discs around the insertions, specifying lifts and cuts. Use the same denominator $r_{3d}$ of the capped metric sphere in all sectors. At an incoming center with local chart $z+\rho u$, remove $\rho^A$ on each fixed finite input. Use the dual chart at the output. The resulting forms are independent of the radii by \eqref{e:discmult}. Under a change of center or chart they transform by \eqref{e:discmove} on each factor. Products of the reference scalars for a round separating circle give the original denominator. Indeed after filling the other ends by ordinary vacuum discs, each half is a disc with its remaining parametrized boundary. For a round separating circle in the plane chart, a similarity or an inversion takes it to a unit circle. The half with all other discs filled is then the standard disc with an interior Weyl change. Its boundary vector is the vacuum times the one-sided scalar. Pairing the two gives their product. This argument for the denominator uses the fillable spin structure independently of the cut on the inserted surface.

Fix the tree of cuts for inputs $u_a,v_b$ at $0,1$ and the dual of $z_{ba}$ at infinity. The outgoing holonomy is $ba$ in this order. With an interior framed point there are $D_G^3$ choices of boundary frames. Equivariance of the input families cancels their effect, and their count cancels $D_G^{-3}$ in \eqref{e:quotsew}. The interior frame divisor is $D_G^{-1}$, and the Euler weight is $D_G^{-1/2}$. On the disc only the trivial holonomy extends and the Euler weight is $D_G^{1/2}$. Thus, writing $\cY_b$ for the field before summing over bundles,
\begin{equation}\label{e:quotpoint}
\begin{aligned}
(\Omega_X)_a&=\id_{\{a=1\}}\sqrt{D_G}\,\Omega_Y,\qquad
\|\Omega_X\|_X^2=D_G^{-1}D_G=1,\\
\ip{z}{\cY_X(v,1)u}_X&=D_G^{-3/2}
\sum_{a,b\in G}\ip{z_{ba}}{\cY_b(v_b,1)u_a}_Y,\\
\big(\cY_X(v,1)u\big)_k&=D_G^{-1/2}\sum_{ba=k}\cY_b(v_b,1)u_a .
\end{aligned}
\end{equation}
The last line holds on finite test rows by equivariance. Filling an ordinary vacuum hole is the identity sewing. Applying \eqref{e:discmove} at an insertion with the other input vacuum gives
\begin{equation}\label{e:quotcreate}
\cY_X(\Omega_X,z)=\id,\qquad
\cY_X(v,z)\Omega_X=\exp(zL_{-1}+\bar z\bar L_{-1})v
\longrightarrow v\quad(z\to0).
\end{equation}
The second identity holds in the unit disc in norm. The factor $\sqrt{D_G}$ cancels $D_G^{-1/2}$ in either identity. Thus each finite-energy state is recovered from its field, including any multiplicity invisible to a specified set of low-energy probes. Finite-energy states are dense by \eqref{e:quotlaw}. With positive collars the tensors extend continuously to all states. Unsmeared point fields are used as matrix elements between finite-energy states.

\subsection{Two expansions of the same bundle sum}
For $u,v,w,x$ of finite energy take
\[
|z_1|>|z_2|>|z_1-z_2|>0 .
\]
Cut first along $|z|=R$, where $|z_2|<R<|z_1|$, and then, in a second decomposition, along $|z-z_2|=R'$, where $|z_1-z_2|<R'<|z_2|$. The exterior discs may be chosen small enough for both decompositions. At an intermediate eigenvector with weights $h,\bar h$, the two opposite chart scales are $R$ and $R^{-1}$. The two factors on that term cancel since $R^{h+\bar h}R^{-h-\bar h}=1$, and likewise for $R'$. Translation in the iterated disc is exactly \eqref{e:discmove}. Hence the corresponding sums, before taking limits, are
\[
\begin{aligned}
P_B&=\sum_{E_i\le B}
\ip{x}{\cY_X(u,z_1)e_i}\,\ip{e_i}{\cY_X(v,z_2)w},\\
I_{B'}&=\sum_{E_i\le B'}
\ip{x}{\cY_X(e_i,z_2)w}\,\ip{e_i}{\cY_X(u,z_1-z_2)v}.
\end{aligned}
\]
The basis on each line belongs to the corresponding intermediate spin sector. Take the same lifts and paths in the sewn surface. The two decompositions reduce to the same bundle sum by Theorem~\ref{t:quotsew}. The use of that theorem includes full sewing on the lifted surfaces, which may have handles. With the outer factors removed on the fixed external states, \eqref{e:quottail} yields
\begin{equation}\label{e:quotcross}
|P_B-I_{B'}|\le C_1\ee^{-bB}+C_2\ee^{-b'B'},
\qquad b,b'>0.
\end{equation}
The constants may be chosen locally uniformly by shortening the collars. This proves absolute convergence and equality of the two limits. With finitely many nested discs apply \eqref{e:quottail} to all interior edges at once. The same estimates give the matrix elements after any fixed number of derivatives. Indeed on a shortened edge the Virasoro bounds \eqref{e:virlinear} are absorbed by positive heat time, and the coordinate action on centered finite inputs is triangular by \eqref{e:germU}. Locally the angular and radial variables may be continued separately, consuming a smaller heat margin.

In exchanging two adjacent insertions the ordered holonomies $(b,c)$ change to $(c,cbc^{-1})$, preserving the product $cb$. This is a bijection, and the transported component is $U(c)v_b=v_{cbc^{-1}}$ in an invariant family. Thus an ordinary NS exchange leaves just the grading sign. Ramond insertions keep the transported spin cut. Reflection uses the adjoint pairing already proved on the pieces.

For a current insertion in the trivial sector the factor $\sqrt{D_G}$ again cancels $D_G^{-1/2}$ in \eqref{e:quotpoint}. Its lifts are the sum over sheets, already computed in \eqref{e:longperm}. Different factors graded commute. Consequently the modes on $\HH_\sigma(X)$ satisfy \eqref{e:fullN} with $k=d$, and the two central charges are
\[
c_L=c_R=3d_0+\sum_{I_0}|I_0|\,3\dim_\C M=3d .
\]
To see the local Ward relations at an input of energy $E$, use the base coordinate $z$. On a cycle, a monomial $f(z)=z^p$ selects $r=p+1-h$ in \eqref{e:longperm}. In the stress term the change from $y$ to $z=y^l$ adds
\[
\frac{lc}{12}\{z^{1/l},z\}
=\frac{lc}{24}(1-l^{-2})z^{-2}=\delta_l z^{-2}.
\]
This contributes $\delta_l f_1$ to the residue, exactly the zero-mode correction in that formula. Summing the modes, including the flat contribution, gives \eqref{e:sewtest} with the total $F_r$. Indeed every summand changes the base energy by $-r$, so the same upper limit $E$ works after projection.
The cylinder generator in circumference one is $H_{\rm abs}=2\pi(A-d/4)$ by \eqref{e:quotlaw}. Uniqueness of the NS vacuum still requires an estimate in nontrivial sectors, which we give next.

\section{The lower NS spectrum on the quotient}\label{s:twistedlow}

\begin{proposition}\label{p:nontwist}
For all sufficiently small $t>0$ every NS state with $A\le7/8$ on $X$ lies in the identity component of \eqref{e:quotH}. The NS zero-energy space is $\C\Omega_X$. On
\[
E_{\rm ev}=\id_{\{\Pi=1\}}\id_{[0,7/8]}(A)\HH_{\NS}(X)
\]
one has
\begin{equation}\label{e:evenquot}
S=0,\qquad h_\pm\le7/16,\qquad Q_+=Q_-=0,\qquad
J_m^\tau E_{\rm ev}=0\quad(m>0).
\end{equation}
\end{proposition}
\begin{proof}
First suppose that $b$ has a nontrivial cycle on a nonflat orbit of complex dimension $n\ge2$ per factor. For even $l$ the lifted spin is R, so \eqref{e:Rclock} gives $A'\ge n/4$. For odd $l$ use $A'\ge0$. By \eqref{e:longperm},
\[
A\ge A_C=\frac{A'}l+\frac n4(l-l^{-1})
\ge\begin{cases}
nl/4\ge1 & l\ \text{even},\\
n(l-l^{-1})/4\ge4/3 &l\ge3\ \text{odd}.
\end{cases}
\]
All other factors have nonnegative weights. Thus only one-cycles remain. If $b\ne1$ acts separately on all factors, at least one factor action has no fixed point since the action on $Y$ is free. On a fixed-point-free affine torus factor the unscaled slope coset is discrete and omits zero by \eqref{e:flatlabels}. Hence $A\ge|w|^2/2\ge c_b/t^2$.

It remains to consider a fixed-point-free $v\in\Gamma$ on $M$. Write $U_v$ for its ambient orthogonal action in the equivariant embedding. Let
\[
d_v=\min_{x\in M}|U_v\iota(x)-\iota(x)|>0 .
\]
Use the \(P\) by \(2P\) lattice of \eqref{e:physicalscales} with spatial twist \(v\), trivial temporal transport and both spins NS. Suppose a contributing family in \eqref{e:density} omits no factor on a spatial row. Lift the row to \(z_0,\ldots,z_P\) with \(z_P=U_v z_0\), using \(v^{-1}\) instead if the lift is reversed. The retained factors \(G_i\) in \eqref{e:penalty} require distance to \(\iota(M)\) and all neighboring differences on this row to be at most \(C uR\), including on the seam. Taking a nearest point at \(z_0\) gives
\[
d_v\le 2\dist(z_0,\iota(M))+\sum_{j=0}^{P-1}|z_{j+1}-z_j|
\le C(P+2)uR\le C'(1+q^{28})\ee^{1-q+\sqrt{q-1}}\longrightarrow0 .
\]
This contradiction forces a nonempty omission set. At fixed ordinary variables the sum of the absolute activity coefficients is consequently bounded by
\[
\begin{aligned}
\sum_{\mathcal A}^{\rm disj}\id_{\{I\ne\varnothing\}}
\prod_{\alpha\in\mathcal A}\|K_\alpha\|_w
&\le \ee^{-b'R^2}\exp\!\left(\sum_\alpha
\ee^{b'R^2|I_\alpha|}\|K_\alpha\|_w\right)\\
&\le \exp\big(-b'R^2+2P^2\|K_\Lambda\|_{a,b'}\big).
\end{aligned}
\]
We used \eqref{e:acts} and bounded a sum over sets by its exponential series. The background norm is bounded by \eqref{e:seambulk}. The ordinary weights outside these activities have modulus at most one. The normalized field balls cost at most $\exp(CP^2q^2)$ since $\log M_u=(q-1)^2$. The absolute odd coefficient sum costs $\exp(CP^2q^k)$ by the absolute row bound of the finite kernel and the fixed odd weight. Both estimates are unchanged for orthogonal seam transport upon increasing $C$. The factor $\xi_\Lambda$ has the same upper bound by \eqref{e:areaconst}--\eqref{e:xi}. No twisted fermion inverse is used.

The preceding bound is at width $P$. To compare it with the Hilbert trace, take $m$ large enough for \eqref{e:closeempty}. The empty coefficient of \eqref{e:markstep}, with the full factor \eqref{e:xi}, and then \eqref{e:therm}, \eqref{e:central} give
\[
\mathscr I_\Lambda(0)=\mathscr I_{L^m\Lambda}(0)
=F_P(2P;0,1,-1)
=\Tr_{\NS,v}\ee^{-2\ell(A'-n/4)} .
\]
The time spin gives exponent zero on $\Pi$. Since $R^2=\exp(2\sqrt{q-1})$ grows faster than every fixed power of $q$,
\begin{equation}\label{e:nofix}
\begin{aligned}
0\le\Tr_{\NS,v}\ee^{-2\ell(A'-n/4)}
&\le\exp(-b'R^2+CP^2q^k)\le\ee^{-b'R^2/2},\\
A'&\ge n/4+b'R^2/(4\ell)
\quad\text{on every nonzero eigenvector}.
\end{aligned}
\end{equation}
Only here have we used positivity of the trace. Taking the minimum of finitely many parameter thresholds excludes all nonidentity sectors in the stated window.

On the identity NS component the unique zero line of every nonflat factor is the invariant even line of \eqref{e:oddgap} and \eqref{e:NSground}, using $G=\ell A$ by \eqref{e:timeordinary} with the vacuum subtraction. The flat statement follows from \eqref{e:flatspec}. Their product is invariant including the graded permutations, so \eqref{e:quotpoint} gives precisely one vacuum.

For $A\le7/8$ each factor has $A_i\le7/8$. In a nonflat factor $G_i\le7\pi/4<B_{\rm ph}$, so each of its two charges is integral by \eqref{e:finiteid}. For the untwisted flat factor the two NS reference charges vanish by \eqref{e:falpha}, and the other charges differ by integers. Now for $\Pi=1$, \eqref{e:quotlaw} gives $S\in\Z$, while $|S|\le A<1$. Thus $S=0$ and $h_\tau=A/2\le7/16$. The two anticommutators with $r=\pm1/2$ in \eqref{e:fullN} imply
\[
0\le2h_\tau\pm q_\tau,\qquad
|q_\tau|\le2h_\tau\le7/8<1\quad\Longrightarrow\quad q_\tau=0 .
\]
Every $J^\tau_m$ with $m>0$ lowers energy by at least one, proving \eqref{e:evenquot}. This proof has used integrality of individual charges only on the indicated finite windows.
\end{proof}

\section{Half-unit spectral flow}\label{s:quotflow}
\subsection{The centralizer on a joint eigenspace}
Suppose $d>0$. Fix $b,h\in G$ with $bh=hb$, and write $H_\tau=L_0^\tau,\ Q_\tau=J_0^\tau$. For $\Re X_\tau>0$, define before projection
\begin{equation}\label{e:charZ}
Z^{b,h}_{\sigma,\rho}(X,v)=
\Tr_{\HH_{\sigma,b}(Y)}
U(h^{-1})\Pi^{(1+\rho)/2}
\exp\sum_{\tau=\pm1}
\left[-X_\tau(H_\tau-d/8)+\ii\ell v_\tau Q_\tau\right].
\end{equation}
The operators in \eqref{e:charZ} commute on every energy block. Apply \eqref{e:qbound} with $k=d$, choosing the nearest allowed mode on the base circle. For $s>0$,
\[
q_\tau^2\le 2d h_\tau,\qquad
\ell R |q_\tau|\le s h_\tau/2+d\ell^2 R^2/s .
\]
The heat traces give normal convergence on compact subsets of the two right half-planes and both complex sources, with all fixed derivatives.

\begin{lemma}\label{l:char}
Let $\sigma_\alpha=-(-1)^{2\alpha}$, $\alpha\in\tfrac12\Z$. For every $b$ the map
\begin{equation}\label{e:charatom}
h_\tau'=h_\tau-\tau\alpha q_\tau+d\alpha^2/2,\qquad
q_\tau'=q_\tau-\tau d\alpha
\end{equation}
preserves the characters of $C_G(b)$ on the joint eigenspaces from NS to spin $\sigma_\alpha$, including parity.
\end{lemma}
\begin{proof}
On the physical torus let $X_\tau=\ell(s-\ii\tau r)$ with $s>0,\ r\in\R$. Exchange the two periods by $(v_1,v_2)\mapsto(v_2,-v_1)$. In the positive and negative coordinates the new periods and the changes of coordinate are
\[
X'_\tau=\ell^2/X_\tau,\qquad
\lambda_\tau=-\ii\tau\ell/X_\tau,\qquad
(b,h;\sigma,\rho)\longmapsto(h,b^{-1};\rho,\sigma).
\]
Here $v_1,v_2$ have complex components $-\ii\tau\ell,X_\tau$. In the conventions of \eqref{e:samplepaths} and \eqref{e:Wslab}, $b,h$ multiply the parallel components along $v_1,v_2$. In particular the positive angular loop is $-v_1$, and the return operator for $v_2$ uses $h^{-1}$. This changes the cut of the same bundle. Use \eqref{e:permsurf} on its inverse images and Propositions~\ref{p:bosonsew} and \ref{p:fsew} on the flat factor. The constant rescaling of a flat torus has zero Weyl integral. Insert any finite number of separated total currents. Their target framing is trivial, and the change of coordinate gives one factor $\lambda_\tau$ for each current. This holds first with distinct time projections in both cuts and then at all separated positions by the local Ward identities.

The total currents have integer modes also on the twisted space. Since $[U(h^{-1}),J_m^\tau]=0$, cyclicity in \eqref{e:currentloop} leaves $U(h^{-1})$ inside every unpaired moment. Apply \eqref{e:currentpair}--\eqref{e:sourceconst} and the pairing count in the proof of \eqref{e:JacobiS} to each commuting pair. With $k=d$ the extra pair contributes $d/X_\tau$, and its exponential factor is $\exp(-dX'_\tau v_\tau^2/2)$. Hence
\begin{equation}\label{e:charS}
Z^{h,b^{-1}}_{\rho,\sigma}(X',\lambda v)
=\exp\!\left(\frac d2\sum_\tau X'_\tau v_\tau^2\right)
Z^{b,h}_{\sigma,\rho}(X,v).
\end{equation}
The map from the complexified $s,r$ to $X_+,X_-$ is invertible. Analytic continuation from real $s,r$ first in one variable, then in the other, followed by connectedness, proves \eqref{e:charS} in both right half-planes.

Apply \eqref{e:charS} to the pair $(h^{-1},b)$ with both spins NS. The common shift of both sources by $\alpha$ inserts $\ee^{\ii\ell\alpha(Q_++Q_-)}=\Pi^{2\alpha}$ by \eqref{e:preproj}. As in \eqref{e:shiftv}, set $x=X'$ and denote the new sources by $u_\tau=\lambda_\tau v_\tau$. Eliminating the untransformed trace gives
\begin{equation}\label{e:charshift}
\begin{aligned}
Z^{b,h}_{\sigma_\alpha,-}(x,u)
&=\exp\sum_\tau\big(-dx_\tau\alpha^2/2-\ii\ell\tau d\alpha u_\tau\big)\\
&\quad{}\cdot
Z^{b,h}_{-,-}\big(x,(u_\tau-\ii\tau x_\tau\alpha/\ell)_\tau\big).
\end{aligned}
\end{equation}
Use $\ii\ell\lambda_\tau=\tau x_\tau$ as in \eqref{e:shiftv}. The same exponent calculation gives \eqref{e:charatom}. The new coefficient of an atom is the original trace of $U(h^{-1})$ on its block $V$. The bounds
\[
|\Tr_V U(h^{-1})|\le\dim V,\qquad
h'_\tau\ge \tfrac12 h_\tau-\tfrac12 d\alpha^2
\]
allow the Fourier uniqueness argument of Theorem~\ref{t:central} for finite complex measures. Hence the characters agree for all $h\in C_G(b)$. The inverse shift is $-\alpha$, and \eqref{e:preproj} gives equal parity since $q'_++q'_-=q_++q_-$. Taking centralizer invariants and summing over conjugacy classes gives equality of the multiplicities on the quotient.
\end{proof}

For $\alpha=1/2$, Proposition~\ref{p:nontwist} and Lemma~\ref{l:char} give a single even R line in the quotient with
\begin{equation}\label{e:Sext}
h_\tau=d/8,\qquad q_\tau=d\eta_\tau,\qquad \eta_\tau=-\tau/2.
\end{equation}
It has only the identity bundle component. Indeed the inverse atom has zero NS weight. The same holds in the identity sector before projection, and its centralizer character agrees with that of the vacuum. Choose a unit vector $S_*$ on this line. This step fixes the action of the frame group without choosing any additional phase on a single factor.

\subsection{Projection of the extremal field}
We construct an operator on the physical circle. We use the reflected product to prove isometry in Proposition~\ref{p:stariso}, then compute the conjugation of fields in Theorem~\ref{t:flow}. In this subsection all norms refer to \eqref{e:quotH}. Thus $S_*$ has component $\sqrt{D_G}$ times a unit vector of the cover in sector $1$. Write $S^\vee$ for its radial dual on the positive ray.

Indeed $2h_\tau-d/4\ge0$ by the R zero modes, so all positive Virasoro and current modes annihilate $S_*$. Reversing the two ends in the annular pairing of Section~\ref{s:quot} gives
\begin{equation}\label{e:starvee}
\cY_X(S_*,1)^*=\cY_X(S^\vee,1),\qquad
\|S^\vee\|=1,\qquad Q_\tau S^\vee=-d\eta_\tau S^\vee .
\end{equation}
To see this, reflect the small disc at $1$. Its transition after conjugation is $\iota(t)=-t/(1+t)$. In \eqref{e:inversion} and \eqref{e:discmove} the positive modes vanish and the rotation acts by $1$ on the reflected state, since the two weights agree. The dual cylinder pairing is unitary on the cover, also on the flat part by polar decomposition, and commutes with changing frames. The factors $\sqrt{D_G}$ and $D_G^{-1/2}$ cancel in both directions. The reflected state has the same two weights, and taking the adjoint of the $J_0^\tau$ commutator changes the sign of its charge. Apply \eqref{e:quotcreate} to recover the state from this identity of fields. Reflection twice gives back $S_*$ with these lifts.
\[
\|(L_{-1}^\tau-\eta_\tau J_{-1}^\tau)S_*\|^2
=2h_\tau-2\eta_\tau q_\tau+d\eta_\tau^2
=d/4-2d\eta_\tau^2+d\eta_\tau^2=0 .
\]
The same calculation applies to $S^\vee$ with $-\eta$. Denote by $\cK_\sigma(h,q)$ the common kernel of $J_m^\tau,\ m>0$, in the joint block $(h,q)$. Here $h,q$ are pairs. Put $z_+=z,\ z_-=\bar z,\ V(z)=\cY_X(S_*,z)$. In one chirality suppress the index $\tau$ and use $z$ for its coordinate. On finite rows and columns,
\begin{equation}\label{e:stardiff}
\begin{aligned}
[J_m,V(z)]&=d\eta z^m V(z),\\
\partial_z V(z)&=\eta\Big(\sum_{m\ge1}z^{m-1}J_{-m}V(z)
+\sum_{m\ge0}z^{-m-1}V(z)J_m\Big).
\end{aligned}
\end{equation}
The first formula integrates $u^m J(u)$ around the insertion. In the second use the null vector and integrate $J(u)/(u-z)$. Outside expand in $z/u$, and inside in $u/z$. The negative sign of the inner expansion cancels the orientation sign. These contours may cross the spin cut since $J$ is even and untwisted.

Let $v\in\cK_{\NS}(h,q)$. A row in the R kernel eliminates the first sum in \eqref{e:stardiff}, and the second gives $\eta q/z$ times the matrix entry. Dilation and rotation give exponent $h'-h-d/8$ in this coordinate. Thus the only possible outgoing kernel block is
\begin{equation}\label{e:starC}
\begin{aligned}
T_\eta(h,q)_\tau&=(h_\tau+\eta_\tau q_\tau+
d\eta_\tau^2/2,\ q_\tau+d\eta_\tau),\\
C_\eta v&=P_{\cK_{\Ram}(T_\eta(h,q))}V(1)v .
\end{aligned}
\end{equation}
The projection means finitely many entries, with value zero for an empty block. Every joint block is spanned by negative current monomials on the kernels. Indeed the orthogonal complement of the sum of the images of $J_{-m}^\tau$, $m>0$, is precisely the kernel by adjunction, and each image comes from energy at least one lower. Finite descent gives the assertion. With $z^{\eta q}=\prod_\tau z_\tau^{\eta_\tau q_\tau}$ we obtain
\begin{equation}\label{e:starexp}
V(z)v=z^{\eta q}
\exp\Big(\sum_{\tau=\pm1}\sum_{m\ge1}\frac{\eta_\tau z_\tau^m}{m}
J_{-m}^\tau\Big) C_\eta v .
\end{equation}
First test on the kernels by \eqref{e:starC}. Against a descendant, moving each positive mode to the right gives $d\eta_\tau z_\tau^m$ on both sides by \eqref{e:stardiff} and $[J_m^\tau,J_{-m}^\tau]=dm$. This proves the identity on finite rows.

\begin{proposition}\label{p:stariso}
On the current kernels $C_\eta$ is unitary from NS to R with inverse $C_{-\eta}$ defined using $S^\vee$. The unique extension $\widetilde{\mathcal U}$ commuting with nonzero current modes preserves parity and each target conjugacy class.
\end{proposition}
\begin{proof}
On kernel vectors the inner product of two current monomials vanishes unless all occupation numbers agree. For occupation $l$ at $(\tau,m)$ the contraction factor is $(dm)^l l!$ by commuting one mode at a time. For $0<r<1$ put $x=r^2,\ P_v=\sum_\tau\eta_\tau q_\tau$. Parseval in \eqref{e:starexp} gives
\begin{equation}\label{e:starparseval}
\begin{aligned}
\|V(r)v\|^2
&=x^{P_v}\|C_\eta v\|^2\prod_{\tau=\pm1}\prod_{m\ge1}
\sum_{l\ge0}\frac1{l!}
\left(\frac{d\eta_\tau^2 x^m}{m}\right)^l\\
&=x^{P_v}\|C_\eta v\|^2
\exp\Big(\frac d2\sum_{m\ge1}\frac{x^m}{m}\Big)
=x^{P_v}(1-x)^{-d/2}\|C_\eta v\|^2 .
\end{aligned}
\end{equation}
The sums of nonnegative terms prove norm convergence at the same time. Put $V^\vee=\cY_X(S^\vee,\cdot)$. Reflection at the unit circle and dilation by $r$ give
\[
\|V(r)v\|^2=r^{-d/2}\ip{v}{V^\vee(1/r)V(r)v}
=\ip{v}{V^\vee(1)V(x)v}.
\]
The two field weights give $r^{d/2}$ in the second step, with the two weights of $v$ canceling. In \eqref{e:quotcross} take $z_1=1,z_2=x$, $1/2<x<1$. The two fields fuse to an NS input in sector $1$. The outer field at $x$ contributes $x^{-E_i}$ and the inner one at $1-x$ contributes $(1-x)^{E_i-d/2}$. Thus
\begin{equation}\label{e:starfusion}
(1-x)^{d/2}\|V(r)v\|^2
=\sum_i \left(\frac{1-x}{x}\right)^{E_i}
\ip{v}{\cY_X(e_i,1)v}\,\ip{e_i}{V^\vee(1)S_*}.
\end{equation}
At $x=3/4$ the absolute sum is finite, say $M_v$. Write $\delta>0$ for a lower bound on the positive energies at this fixed target, which exists by the heat trace. For $3/4\le x<1$ the absolute sum over these energies is at most
\[
M_v\big(3(1-x)/x\big)^\delta\ \longrightarrow\ 0 .
\]
The unit term is $\|v\|^2\ip{\Omega_X}{V^\vee(1)S_*}=\|v\|^2$, by \eqref{e:starvee} and the projection of \eqref{e:quotcreate} to the weight of $S_*$. Comparing \eqref{e:starparseval} and \eqref{e:starfusion} yields $\|C_\eta v\|=\|v\|$.

Extend by $\widetilde{\mathcal U}P(J_{-m}^\tau)v=P(J_{-m}^\tau)C_\eta v$. The contraction factors above give an isometry on the spanning set and its linear span. Each current monomial adds the same weight and zero charge on both sides, so \eqref{e:starC} still gives the image block. By Lemma~\ref{l:char} with $\alpha=1/2$,
\[
\dim\widetilde{\mathcal U}\HH_{\NS}(h,q)
=\dim\HH_{\NS}(h,q)=\dim\HH_{\Ram}(T_\eta(h,q))<\infty .
\]
Thus the isometry is onto each block and extends to a unitary. It commutes with all nonzero current modes by construction and adjunction. It therefore maps the kernels onto one another. On them \eqref{e:starvee} and $T_{-\eta}T_\eta=\id$ give $C_{-\eta}=C_\eta^*=C_\eta^{-1}$. The target class is preserved by \eqref{e:quotpoint} and the support of $S_*$. The total charge is unchanged, so \eqref{e:preproj} gives parity preservation.
\end{proof}

\subsection{Exchange with the extremal field}
For an NS insertion $a$ write $Y_\sigma(a,z)=\cY_X(a,z)|_{\HH_\sigma(X)}$. The subscript now specifies the input spin. Define
\begin{equation}\label{e:flowphase}
\mathcal U=\widetilde{\mathcal U}
\exp\!\big(\ii\pi(Q_++Q_-)/2\big).
\end{equation}
\begin{theorem}\label{t:flow}
The unitary $\mathcal U$ sends $\Omega_X$ to $S_*$. For $a\in\cK_{\NS}(h_a,p)$ one has on finite rows and columns
\begin{equation}\label{e:flowinsert}
\mathcal U^*Y_{\Ram}(a,z)\mathcal U
=z^{\eta p}Y_{\NS}(a,z) .
\end{equation}
The powers use the lifts starting on the positive ray.
\end{theorem}
\begin{proof}
The assertion on the vacuum follows from \eqref{e:quotcreate} and \eqref{e:starC}. By the current Ward identity
\[
[J_m^\tau,Y_\sigma(a,1)]=p_\tau Y_\sigma(a,1)
\qquad(m\in\Z).
\]
Indeed only the residue of the simple pole survives, since $a$ is in the kernel. Let $v,w$ be homogeneous NS kernel vectors of charges $q,q'$, respectively. Put
\[
B_{\Ram}=\ip{C_\eta w}{Y_{\Ram}(a,1)C_\eta v},\qquad
B_{\NS}=\ip{w}{Y_{\NS}(a,1)v}.
\]
Both vanish unless $q'=q+p$. On $z_\tau=r\ee^{-\ii\tau\pi}$ consider the two radial orders
\begin{equation}\label{e:floworders}
\begin{aligned}
\ip{C_\eta w}{Y_{\Ram}(a,1)V(z)v}
&=z^{\eta q}(1-z)^{\eta p}B_{\Ram} &&(0<r<1),\\
\ip{C_\eta w}{V(z)Y_{\NS}(a,1)v}
&=z^{\eta q'}(1-z^{-1})^{\eta p}B_{\NS} &&(r>1).
\end{aligned}
\end{equation}
For the first line move the negative modes of \eqref{e:starexp} to the left. Each gives $-p_\tau$ and the exponential becomes
\[
\exp\Big(-\sum_{\tau=\pm1}\sum_{m\ge1}\eta_\tau p_\tau z_\tau^m/m\Big)
=\prod_\tau(1-z_\tau)^{\eta_\tau p_\tau}.
\]

For the second line evaluate the row of $V(z)$ on an arbitrary finite NS column $u$. Equations \eqref{e:starC} and \eqref{e:stardiff} give
\[
\ip{C_\eta w}{V(z)u}
=z^{\eta q'}\left\langle w,
\exp\Big(-\sum_{\tau=\pm1}\sum_{m\ge1}\frac{\eta_\tau z_\tau^{-m}}m
J_m^\tau\Big)u\right\rangle .
\]
On a kernel column this follows from $C_\eta^*C_\eta=\id$. For a negative mode on the column both sides acquire $-d\eta_\tau z_\tau^{-m}$, proving the formula by descent. Move the positive modes past $Y_{\NS}(a,1)$ to $v$. This gives the second exponential. All operations first concern finite blocks. At a fixed oscillator degree only finitely many monomials occur, and the strict radial inequalities give absolute convergence by \eqref{e:quottail}.

Near $r=1$ the two moving discs remain disjoint. Cut around both in the same surface and keep a small positive collar at each end. The normalized value is continuous through $r=1$ by disc motion, with the same boundary lifts on both sides. In the exchange convention of \eqref{e:Yexchange}, the angle of $S_*$ is $-\pi<0$, so the NS frame of $a$ acts on $S_*$. The action fixes it, by Lemma~\ref{l:char} and its even parity. There is no grading sign. This termwise transport also applies when $a$ has several target components, by \eqref{e:quotpoint}. Now both $1-z_\tau$ and $1-z_\tau^{-1}$ tend to $2$ through positive values. Since
\[
z^{\eta q}=r^{P_v}\ee^{\ii\pi(q_++q_-)/2},
\]
equality of the limits of \eqref{e:floworders} gives
\[
B_{\Ram}=\ee^{\ii\pi(p_++p_-)/2}B_{\NS},\qquad
\ip{\mathcal U w}{Y_{\Ram}(a,1)\mathcal U v}
=\ee^{-\ii\pi(p_++p_-)/2}B_{\Ram}=B_{\NS}.
\]
This comparison does not divide by a matrix entry. To add negative modes on either leg, move the adjoint positive modes to the right or the negative modes to the left. The commutators give only $p_\tau$ and $dm\delta_{m+n,0}$, equal in the two calculations since $\mathcal U$ intertwines all nonzero current modes. Induction on the number of modes proves the identity at $1$ on all finite rows and columns. By \eqref{e:starC}, the difference of the two external weights in chirality $\tau$ increases by $\eta_\tau(q'_\tau-q_\tau)=\eta_\tau p_\tau$. Scaling and rotation give \eqref{e:flowinsert}.
\end{proof}

\subsection{The superconformal modes and the scalar window}
For an insertion with current descendants, integrate the kernel $(u-z)^{-k}$ in one chirality, $k\ge1$. Expanding on the two circles as in \eqref{e:stardiff} gives
\begin{equation}\label{e:flowdesc}
\begin{aligned}
Y_\sigma(J_{-k}a,z)
&=\sum_{j\ge0}\binom{k+j-1}{j}
\big[z^j J_{-k-j}Y_\sigma(a,z)\\
&\hspace{33mm}{}+(-1)^{k+1}z^{-k-j}Y_\sigma(a,z)J_j\big].
\end{aligned}
\end{equation}
The sums terminate on fixed rows and columns. Under conjugation by $\mathcal U$ the term $j=0$ in the second part picks up $d\eta$ in $J_0$. Thus \eqref{e:flowinsert} together with this recurrence treats every NS insertion.

\begin{corollary}\label{c:flowmodes}
On the quotient, for $r,m\in\Z$ and either chirality, with NS understood on the right,
\begin{equation}\label{e:flowmodes}
\begin{aligned}
\mathcal U^*G^{\tau,\pm}_{r,\Ram}\mathcal U
&=G^{\tau,\pm}_{r\pm\eta_\tau},\\
\mathcal U^*J^\tau_{m,\Ram}\mathcal U
&=J_m^\tau+d\eta_\tau\delta_{m0},\\
\mathcal U^*L^\tau_{m,\Ram}\mathcal U
&=L_m^\tau+\eta_\tau J_m^\tau
+(d/2)\eta_\tau^2\delta_{m0}.
\end{aligned}
\end{equation}
In particular,
\begin{equation}\label{e:flowlow}
\mathcal U E_{\rm ev}
=\HH_{\Ram}(X)^{Q_+=-d/2,\,Q_-=d/2,\, A-d/4\le7/8}.
\end{equation}
\end{corollary}
\begin{proof}
Take $a=G^{\tau,\pm}_{-3/2}\Omega_X$. For $m\ge1$,
\[
J_m^\tau a=\pm G^{\tau,\pm}_{m-3/2}\Omega_X=0
\]
by the vacuum relations. The opposite current commutes. Compare the coefficient of $z_\tau^{-r-3/2}$ in \eqref{e:flowinsert} to obtain the first line, including $r=0$. The second follows from the extension of $C_\eta$ and \eqref{e:starC}. In one chirality set $m=r+s$ and use the mixed anticommutator of \eqref{e:fullN} in both orders.
\[
\begin{aligned}
&2\mathcal U^*L_{m,\Ram}\mathcal U+
(r-s)(J_m+d\eta\delta_{m0})+d(r^2-1/4)\delta_{m0}\\
&\qquad=2L_m+(r-s+2\eta)J_m+d((r+\eta)^2-1/4)\delta_{m0}.
\end{aligned}
\]
The remaining scalar is $d(2r\eta+\eta^2-(r-s)\eta)\delta_{m0}=d\eta^2\delta_{m0}$, proving the third line. Now use \eqref{e:evenquot}. For $q_+=q_-=0$ the change in $A$ is $d/4$. Conversely the two specified R charges give zero NS charges and hence even parity by \eqref{e:preproj}. Unitarity proves \eqref{e:flowlow}. On $E_{\rm ev}$ both the phase in \eqref{e:flowphase} and the field multiplier in \eqref{e:flowinsert} are $1$.
\end{proof}

The same operator gives a multipoint identity. At strictly ordered radii and for homogeneous $a_j\in\cK_{\NS}$ of charge $p_j$,
\begin{equation}\label{e:flowmany}
\left\langle S_*,\prod_jY_{\Ram}(a_j,z_j)S_*\right\rangle
=\Big(\prod_j z_j^{\eta p_j}\Big)
\left\langle\Omega_X,\prod_jY_{\NS}(a_j,z_j)\Omega_X\right\rangle .
\end{equation}
Insert the orthonormal basis transported by $\mathcal U$ at each intermediate circle. Its vectors have finite energy by \eqref{e:starC}. The sums on both sides are absolutely convergent by \eqref{e:quottail}, hence the termwise comparison \eqref{e:flowinsert} proves the claim. For $0<|z|<1$ the same comparison on a vacuum column gives the vector identity
\[
\begin{aligned}
x_z(a)&=z^{-\eta p}Y_{\Ram}(a,z)S_*=\mathcal U\cP(z)a,\\
\ip{x_z(a)}{x_w(b)}&=\ip{\cP(z)a}{\cP(w)b},\qquad
\|x_z(a)-\mathcal U a\|=\|\cP(z)a-a\|\longrightarrow0,
\end{aligned}
\]
where $\cP(z)=\exp(zL_{-1}+\bar z\bar L_{-1})$ as in \eqref{e:quotcreate}. This determines the phase even inside a multiple eigenspace.

\section{Identification of the target metric}\label{s:metricread}
\subsection{Compatible choices of the measured subspaces}
Work first on one nonflat representative $M$, with probability volume $\mu_M$, $H_0=\Delta_M/2$, $G=\ell A$ in the ordinary NS space and $\ell=2\pi$. The letter $G$ in this subsection denotes the energy above the vacuum. Use the map $S$ of \eqref{e:Scol}. We give the order of the choices.

Use the windows and endpoints $B_j$ of Proposition~\ref{p:jointuse}. Write
\[
V_j=\id_{[0,B_j]}(H_0)L^2(M,\mu_M),\quad
E_j=\id_{[0,u^2 B_j]}(G),\quad F_\nu=\ker(H_0-\nu).
\]
Equation \eqref{e:jointwindows} identifies the inserted columns on common eigenspaces at every refinement. Keep the unit and sampling offsets fixed. The operators $D,\Delta$ in \eqref{e:YD} preserve the individual $F_\nu$. For $S_j$ defined by \eqref{e:Scol}, Proposition~\ref{p:Scol} and \eqref{e:GS} give
\begin{equation}\label{e:geomcluster}
\begin{aligned}
G S_j&=\ell S_j\Delta,\qquad S_j:V_j\xrightarrow{\ \sim\ }\im E_j,\\
(u^{-2}\ell\Delta)|_{F_\nu}&=\nu\id+o_j(1)
\quad (u\downarrow0).
\end{aligned}
\end{equation}
For each $j$ choose $0<v_j<u_j$, with $v_{j+1}<v_j/2$, so that for $0<u\le v_j$ the following hold for the first $j$ windows. We have $u^2 B_j<\ell/4$, Proposition~\ref{p:Scol} and Theorem~\ref{t:pointscalar} apply, and the errors in the second line of \eqref{e:geomcluster} lie below a third of the smallest positive gap among the eigenvalues $\nu\le B_j$ and the first $j$ endpoints. This is possible on each finite list. Since $v_j<u_j$, all these tests were included before \eqref{e:markedalign} and \eqref{e:alltipmom}. No choice of integral or basis is made at this step.

For $i\le j$ we have $S_i=E_i S_j|_{V_i}$ by \eqref{e:Scol}. Each $S_j F_\nu$ reduces $G$, since it is a finite-dimensional invariant subspace of a self-adjoint operator. Their spectral intervals are disjoint, and each lies on the same side of $u^2B_i$ as $u^2\nu$. They exhaust $\im E_j$, so each is an entire spectral cluster, with all multiplicities. Thus
\begin{equation}\label{e:geomnest}
S_jV_i=\im E_i,\qquad S_j|_{V_i}=S_i,\qquad
S_jF_\nu\perp S_jF_{\nu'}\quad(\nu\ne\nu').
\end{equation}
All estimates below use the constants of the fixed window being tested.

Fix $j$ and omit this index. On $\im E$ put $G_E=G|_{\im E}$. In \eqref{e:pointscalar} write $w(z)=\int\exp(zy)\,\dd\beta(y,x)$, with offsets $|y|\le b$ in lattice units. For any bounded operator $T$, if $\rho=\ee^{b\|T\|}-1<1$, then
\begin{equation}\label{e:geomw}
\|w(T)-\id\|\le\sum_{m\ge1}\frac{b^m\|T\|^m}{m!}=\rho,\qquad
\|w(T)^{-1}-\id\|\le\sum_{m\ge1}\rho^m=\frac{\rho}{1-\rho}.
\end{equation}
We apply this only to $G_E/P$ and $\ad_{G_E}/P$, with norms at most $u^2 B_j/P$ and $2u^2 B_j/P$, respectively. For every $W:V\to\im E$ with $\delta_W=\|W-S\|\le1$, Theorem~\ref{t:pointscalar} gives
\begin{equation}\label{e:geomwithdraw}
\begin{aligned}
T_W&=s^{-1}W=S^{-1}w(G_E/P)W,\qquad s(T_W v)=Wv,\\
E\cY_1(Wv,1)E&=w(\ad_{G_E}/P)^{-1}[B_{T_Wv}].
\end{aligned}
\end{equation}
In the first line the input of the field is the vacuum. In the second it can have positive energy, so the multiplier depends on the energy difference.

Write $m(f,v,h)=\int_M\bar f v h\,\dd\mu_M$ and $m_W(f,v,h)=\ip{Wf}{\cY_1(Wv,1)Wh}$. Denote the supremum over the three unit balls by $\|\cdot\|_3$. With constants depending on $j$, we have
\begin{equation}\label{e:geomW}
\|T_W-\id\|+\|u^{-2}W^*GW-H_0|_V\|+\|m_W-m\|_3
\le C_j(\eps_u+u^2/P+\delta_W),
\end{equation}
where $\eps_u$ is as in \eqref{e:Sgeom}. Indeed $\|S^{-1}\|$ and $\|W\|$ are bounded. Hence
\[
\begin{aligned}
\|T_W-\id\|
&\le\|S^{-1}\|\big(\|w(G_E/P)-\id\|\|W\|+\delta_W\big),\\
u^{-2}\|W^*GW-S^*GS\|
&\le B_j(\|W\|+\|S\|)\delta_W .
\end{aligned}
\]
By \eqref{e:temporal} we have $\|B_v\|\le C_j\|v\|_2$. For unit $v$ use \eqref{e:geomw} twice to obtain
\[
\begin{aligned}
\|E\cY_1(Wv,1)E-B_v\|
&\le\|w(\ad_{G_E}/P)^{-1}-\id\|\,\|B_{T_Wv}\|
+\|B_{(T_W-\id)v}\|\\
&\le C_j(u^2/P+\delta_W).
\end{aligned}
\]
Between $Wf,Wh$ the first error costs at most $\|W\|^2$ times this bound. Replacing the outer legs of $B_v$ costs at most $\|B_v\|(\|W\|+\|S\|)\delta_W$. Adding \eqref{e:Sgeom} proves \eqref{e:geomW}.

\begin{lemma}\label{l:geomreal}
Let $C f=\bar f,\ R_b f=f\circ b^{-1}$ for $b\in\Gamma$, and let $U_b$ act on the physical circle. For each window in use there is a unitary $W:V\to\im E$ with
\begin{equation}\label{e:geomreal}
W1=\Omega,\qquad U_bW=WR_b,\qquad\Theta W=WC,\qquad
\|W-S\|\le C_j(\eps_u+u^2/P).
\end{equation}
It takes each $F_\nu$ onto $S F_\nu$ and restricts to the same map on all smaller windows in use.
\end{lemma}
\begin{proof}
Every vector in $\im E$ is a sum of spin-zero double primaries by \eqref{e:Ye} and the energy bound $u^2B_j<\ell/4$. Thus for $a,c\in\im E$
\[
\ip{\Omega}{\cY_1(a,1)c}
=\ip{\cY_1(\Theta a,1)\Omega}{c}
=\ip{\Theta a}{c}.
\]
The first equality uses \eqref{e:inversion} and the second the degree-zero term of the creation formula. The higher terms have energy at least $\ell$. By \eqref{e:geomW} for $W=S$, $S1=\Omega$, and \eqref{e:Sgeom},
\[
\begin{aligned}
|\ip{\Theta Sv-SCv}{Sh}|
&\le |m_S(1,v,h)-m(1,v,h)|+|\ip{Cv}{(\id-S^*S)h}|\\
&\le C_j(\eps_u+u^2/P)\|v\|_2\|h\|_2 .
\end{aligned}
\]
Taking $h=S^{-1}c$ yields $\|\Theta S-SC\|\le C'_j(\eps_u+u^2/P)$. This deduction uses the point field before any choice of real coordinates.

By \eqref{e:Ycovexact}, $U_b^{\rm in}YD^{-m}=YD^{-m}R_b$ for every refinement $m$. Sampling and projection onto $E$ commute with the action, and $U_b\Omega=\Omega$. Hence $U_bS=S R_b$. The field covariance with these same transports and the preceding vacuum pairing imply
\[
\ip{\Theta U_ba}{U_bc}=\ip{\Omega}{U_b\cY_1(a,1)c}
=\ip{\Theta a}{c}.
\]
Both $\Theta$ and $U_b$ preserve each physical cluster since they preserve $G$. They therefore commute there. Set
\[
M_0=\tfrac12(S+\Theta S C),\qquad
W=M_0(M_0^*M_0)^{-1/2}.
\]
The complex linear map $M_0$ intertwines both actions. For $e=\eps_u+u^2/P$ we have
\[
\begin{aligned}
\|M_0-S\|&\le C_j e,\qquad
\|M_0^*M_0-\id\|\le(\|M_0\|+\|S\|)\|M_0-S\|+\eps_u\le C'_j e,\\
\|W-M_0\|&\le\|M_0\|\big((1-C'_j e)^{-1/2}-1\big)\le C''_j e .
\end{aligned}
\]
Here $C'_j e\le1/2$ after decreasing the corresponding threshold. The inverse square root is given by a real power series and preserves the intertwinings. Equal dimensions give surjectivity. By \eqref{e:geomnest} all operations are blockwise, with $1\mapsto\Omega$ on the zero block. This proves both the unit claim and compatibility.
\end{proof}

\subsection{A cutoff on the original target}
Return to $p:Y\to X$ in \eqref{e:targetcover}, with deck group $G$ of order $D_G$. For any $\lambda_*>0$ outside $\Spec\Delta_X$ set
\[
V_X(\lambda_*)=\id_{[0,\lambda_*]}(\Delta_X)L^2(X,\mu_X),
\qquad E_X(t,\lambda_*)=\id_{[0,t^2\lambda_*]}(A)\HH_{\NS}(X).
\]
All geometric volumes in these $L^2$ spaces are normalized to mass one.
On the finite-dimensional window $E_X(t,\lambda_*)$, define $\Theta_X$ by the Riesz identity
\[
\ip{\Theta_X a}{c}_X=\ip{\Omega_X}{\cY_X(a,1)c}_X
\qquad(a,c\in E_X(t,\lambda_*)).
\]
This defines an antilinear map before choosing $W_t$. Its antiunitarity and
compatibility under restriction for the small $t$ of the theorem follow from
\eqref{e:geompull} and the vacuum pairing below.

\begin{theorem}\label{t:geomlow}
For every such $\lambda_*$ there is $t_{\lambda_*}>0$ so that for $0<t<t_{\lambda_*}$ there are unitaries
\begin{equation}\label{e:geomX}
W_t:V_X(\lambda_*)\longrightarrow E_X(t,\lambda_*),\qquad
W_t1=\Omega_X,\qquad \Theta_X W_t=W_t C .
\end{equation}
Their restrictions agree on common windows, and
\begin{equation}\label{e:geomlimit}
\begin{aligned}
\|t^{-2}W_t^* A W_t-\Delta_X|_{V_X(\lambda_*)}\|&\longrightarrow0,\\
\left\|\ip{W_t f}{\cY_X(W_t v,1)W_t h}_X
-\int_X\bar f v h\,\dd\mu_X\right\|_{3}&\longrightarrow0
\qquad(t\downarrow0).
\end{aligned}
\end{equation}
In the second line the norm is that of the form in $f,v,h$.
\end{theorem}
\begin{proof}
We use the full product before projecting. Since $p$ is a finite local isometry, $p_*\mu_Y=\mu_X$ and the fiberwise constant functions are exactly the invariant functions. Therefore
\[
p^*:L^2(X,\mu_X)\xrightarrow{\ \sim\ } L^2(Y,\mu_Y)^G,\qquad
\Delta_Yp^*=p^*\Delta_X .
\]
The operator equality follows first on smooth functions, then by closure, since averaging a smooth core over the finite group gives a core for the restriction.

On each representative use a window with $B_j>(\lambda_*+1)/2$, the same one on the whole orbit. Take the choices of Lemma~\ref{l:geomreal} to the other factors by \eqref{e:targettransport}. On the flat torus take all characters $e^{\ii(k,y)}$ with $|k|^2\le B_T$, $B_T>\lambda_*+1$, and send them to the normalized states of \eqref{e:planewave}. Complex conjugation exchanges $k,-k$, and the affine pullback includes its translation phase. Write $\mathcal V,\mathcal E,W_Y$ for the tensor products of the geometric spaces, their physical images and these maps. Each image reduces the factor energy. All states are even. The stabilizer intertwinings and the identity for $\gamma$ in \eqref{e:targettransport} give exact $G$-equivariance of $W_Y$, including permutations.

The physical space $\mathcal E$ contains the entire identity-sector subspace with $A_Y\le t^2\lambda_*$. Indeed on a joint eigenvector each nonnegative summand $A_i$ is at most $t^2\lambda_*$, while $u^2 B_j/\ell=2t^2B_j>t^2\lambda_*$. On the flat factor nonzero winding costs at least $c/t^2$ and any oscillator excitation costs at least $1/2$ by \eqref{e:flatspec}. Thus only the indicated characters can occur. Proposition~\ref{p:nontwist} excludes the other sectors for $t^2\lambda_*<7/8$.

Write $D_t=t^{-2}W_Y^*A_YW_Y,\ D_0=\Delta_Y|_{\mathcal V}$. On a nonflat factor, with $G_i=\ell A_i,\ u=2\sqrt{\pi}\,t$, equations \eqref{e:geomW} and \eqref{e:geomreal} give
\[
\begin{aligned}
t^{-2}W_i^*A_iW_i
&=\frac{u^2}{\ell t^2}\,W_i^*(u^{-2}G_i)W_i
=2H_{0,i}|_{V_i}+o(1)=\Delta_i|_{V_i}+o(1),\\
\epsilon_t=\|D_t-D_0\|
&\le\sum_i\|t^{-2}W_i^* A_iW_i-\Delta_i|_{V_i}\|\longrightarrow0 .
\end{aligned}
\]
Here $V_i$ is the window on factor $i$. The flat contribution to the error is zero. The subtraction of the vacuum energy precedes division by $t^2$.

For each eigenvalue $\nu$ of $D_0$ combine all summands with that total,
\[
\mathcal V_\nu=\bigoplus_{|k|^2+\sum_i2\nu_i=\nu}
\C\ee^{\ii(k,y)}\otimes\bigotimes_i F_{\nu_i,i}.
\]
Here $F_{\nu_i,i}=\ker(H_{0,i}-\nu_i)$ in the chosen window. By \eqref{e:geomnest} and Lemma~\ref{l:geomreal}, $D_t$ preserves this whole subspace and its spectrum there lies in $[\nu-\epsilon_t,\nu+\epsilon_t]$. The group preserves the sum over the decompositions of $\nu$. Let $Q$ be its average on $\mathcal V$. If $\nu=\lambda_*$ occurs then $Q\mathcal V_\nu=0$, since a nonzero invariant vector would descend to an eigenfunction of $\Delta_X$ of eigenvalue $\lambda_*$. Every spectral subspace produced by splitting that cluster also lies in $\ker Q$. On the remaining clusters take $\epsilon_t<\min_{\nu\ne\lambda_*}|\nu-\lambda_*|$. Thus
\begin{equation}\label{e:geomcut}
\begin{aligned}
Q\id_{D_t\le\lambda_*}
&=Q\id_{D_0\le\lambda_*},\\
\id_{A_Y\le t^2\lambda_*}\HH_{\NS,1}(Y)^G
&=W_Y p^* V_X(\lambda_*) .
\end{aligned}
\end{equation}
For the second equality, the geometric tensor window contains all the total eigenvectors up to $\lambda_*$ by the same nonnegativity argument as on the physical side.

By \eqref{e:quotH} and \eqref{e:geomcut} the required unitary is
\begin{equation}\label{e:geompull}
(W_t f)_b=\id_{\{b=1\}}\sqrt{D_G}\,W_Yp^*f.
\end{equation}
It respects the vacuum by \eqref{e:quotpoint} and gives the first limit in \eqref{e:geomlimit} by compression. On the identity component the radial dual of a spin-zero primary on each factor is carried to the corresponding dual on the quotient. Indeed in \eqref{e:quotpoint} only $a=b=1$ contributes for three such inputs, and
\[
D_G^{-3/2}(\sqrt{D_G})^3=1,\qquad
\ip{W_t f}{\cY_X(W_t v,1)W_t h}_X
=\ip{W_Yp^* f}{\cY_Y(W_Yp^* v,1)W_Yp^*h}_Y .
\]
With $f=1$ this gives the claim about the dual by the vacuum pairing in Lemma~\ref{l:geomreal}. On a flat momentum state the same pairing is $\id_{\{k+l=0\}}$ by \eqref{e:planewave}. This proves the real structure in \eqref{e:geomX}.

Choose orthonormal tensor bases of the windows. For factor $i$ denote the error in the three-point form by $\zeta_i$ and bound the norms of the limiting and measured forms by $C_i\ge1$. In the identity bundle each coefficient is a product, since all states are even. Telescoping over the factors and then using Cauchy--Schwarz for the coefficient array of size $N^3,\ N=\dim\mathcal V$, we obtain
\[
\left\|\ip{W_Y f}{\cY_Y(W_Y v,1)W_Y h}_Y
-\int_Y\bar f v h\,\dd\mu_Y\right\|_3
\le N^{3/2}\sum_i\zeta_i\prod_{a\ne i} C_a\longrightarrow0 .
\]
Here $N$ is fixed and $\zeta_i\to0$ by \eqref{e:geomW}, \eqref{e:geomreal} and \eqref{e:planewave}. Apply this estimate to the three pullbacks, using $p_*\mu_Y=\mu_X$. This proves the second limit for all inputs, including invariant vectors that are sums of simple tensors. On increasing the endpoint, first choose common factor windows. Formula \eqref{e:geomnest} and the restriction property of Lemma~\ref{l:geomreal} give identical maps on the overlap.
\end{proof}

\subsection{From compressed three-point coefficients to the metric}
The order of the two limits is important. Write $P_B=\id_{[0,B]}(\Delta_X)$ with $B\notin\Spec\Delta_X$. For $v,h\in V_X(B)$ define $m_{t,B}(v,h)\in V_X(B)$ by
\[
\ip{f}{m_{t,B}(v,h)}=\ip{W_t f}{\cY_X(W_t v,1)W_t h}_X
\quad(f\in V_X(B)).
\]
Writing $\epsilon(t,B)$ for the second norm in \eqref{e:geomlimit}, finite-dimensional duality gives
\[
\|m_{t,B}(v,h)-P_B(vh)\|_2\le\epsilon(t,B)\|v\|_2\|h\|_2.
\]

For $B'<B$ and $v,h\in V_X(B')$ the compatibility gives $P_{B'}m_{t,B}(v,h)=m_{t,B'}(v,h)$. This only compares the rows that are retained. In general $vh$ lies outside the original window. For finite eigenfunction sums $v,h$ take $B$ large enough to include them. For $q_k(f)=\|(\id+\Delta_X)^k f\|_2$, $k\ge0$, and any integer $a\ge1$,
\begin{equation}\label{e:geomalgebra}
\begin{aligned}
q_k(m_{t,B}(v,h)-vh)
&\le (1+B)^k\epsilon(t,B)\|v\|_2\|h\|_2+q_k((\id-P_B)(vh))\\
&\le (1+B)^k\epsilon(t,B)\|v\|_2\|h\|_2+(1+B)^{-a}q_{k+a}(vh).
\end{aligned}
\end{equation}
The second inequality uses $(1+\lambda)^{-a}\le(1+B)^{-a}$ for the omitted output eigenvalues. Elliptic regularity on the given smooth compact target gives $q_{k+a}(vh)<\infty$. Consequently
\[
\lim_{B\to\infty}\ \lim_{t\downarrow0}m_{t,B}(v,h)
=vh\quad\text{in all }q_k .
\]
No rate uniform in $B$ has been used. With $2m>\dim_{\R}X/2$ and $m\ge k$, elliptic estimates and Sobolev multiplication \cite{Taylor} give
\[
\begin{aligned}
\bigcap_{k\ge0}\cD((\id+\Delta_X)^k)&=C^\infty(X,\C),\\
q_k(vh)&\le C_{k,m}\|vh\|_{H^{2m}}
\le C'_{k,m} q_m(v)q_m(h),\\
q_k(\Delta_X v)&\le q_{k+1}(v).
\end{aligned}
\]
Finite eigenfunction sums are dense for these seminorms by the same tail estimate as in \eqref{e:geomalgebra}. The recovered product and Laplacian therefore extend uniquely to the smooth algebra. Conjugation is determined on each window by \eqref{e:geomX}. The unit gives the probability integral through $\ip{1}{f}$.

Every unital complex character $\chi$ of this algebra is evaluation. Otherwise, if $\ker\chi$ had no common zero, compactness would give finitely many $f_i\in\ker\chi$ such that $b=\sum_i\bar f_i f_i>0$ everywhere. Then $b\in\ker\chi$, whereas $b^{-1}$ is smooth, a contradiction. At a common zero $x$, $f-\chi(f)1\in\ker\chi$ gives $\chi(f)=f(x)$. Smooth functions separate points. The evaluation map is a continuous bijection from the compact target to the characters with the topology of pointwise convergence, a Hausdorff space. It is a homeomorphism. Local coordinates multiplied by cutoffs give global smooth functions, recovering the smooth structure.

Finally, since $\Delta_X=-\operatorname{div}\nabla$, the product rule gives
\begin{equation}\label{e:readmetric}
\begin{aligned}
\Delta_X(vh)
&=-\operatorname{div}(v\nabla h+h\nabla v)\\
&=v\Delta_X h+h\Delta_X v-2g_X^{-1}(\dd v,\dd h),\\
\ip{\phi_i}{g_X^{-1}(\dd\phi_j,\dd\phi_k)}
&=\tfrac12(\lambda_j+\lambda_k-\lambda_i)
\ip{\phi_i}{\phi_j\phi_k}.
\end{aligned}
\end{equation}
Here $\Delta_X\phi_i=\lambda_i\phi_i$ on an orthonormal eigenbasis. The last scalar product is exactly a limit in \eqref{e:geomlimit} on any window containing the three vectors. At each point the differentials of the cut-off coordinates span the cotangent space. Thus the real part on real inputs determines $g_X^{-1}$ and hence $g_X$, including its scale.

To check independence of bases, suppose two sets of limiting data are obtained from the same physical measurements along $t_n\downarrow0$. Take common nonspectral endpoints $B_j\uparrow\infty$. For each $j$, choose $n_j>n_{j-1}$ so both identifications hold up to $B_j$. An identification of the physical windows preserving $A$, the unit, conjugation and the three-point form restricts to all the smaller windows. Composing it on both sides with \eqref{e:geomX} and its inverse gives compatible finite-dimensional unitaries for $i\le j$. By compactness and a diagonal subsequence they converge for each $i$. The limits agree on overlaps. Their union extends to a unitary $T$ on the two $L^2$ spaces. Equation \eqref{e:geomlimit} gives
\[
T\Delta_1=\Delta_2 T,\qquad
\ip{Tf}{(Tv)(Th)}=\ip{f}{vh}=\ip{Tf}{T(vh)}
\]
on finite eigenfunction sums, with $T1=1$ and $T\bar f=\overline{Tf}$. Finite sums are a core for both Laplacians. Hence Lemma~\ref{l:isometry} gives $T=F^*$ for a unique isometry $F:X_2\to X_1$. This identifies the Riemannian target in the large-volume limit. It does not assert pointwise classical multiplication of the quantum fields at positive $t$.

For $d=0$ connectedness gives a point. Use the even line on each circle and the unit tensor on each connected surface, with all modes zero. The spectral flow is the identity and \eqref{e:geomX}--\eqref{e:readmetric} hold on the constants.

\clearpage
\appendix
\section{The initial datum for a reflected cut}\label{s:heatcontrol}
We give the analytic estimate used in \eqref{e:heatline}. The argument allows the spectrum of the heat operator to approach either of the two circles. In this appendix $m=\dim_\R M$ and $H=M_\ell$ on $\mathcal X=C(M;E_0\oplus E_1)$ as in \eqref{e:lineM}. Write $\mathcal A_b(Y)$ for the functions on $|z|\ge b$, including infinity, continuous there and holomorphic in the interior, with values in a Banach space $Y$. Write $\|\cdot\|_{[b]}$ for their supremum norm.

\begin{lemma}\label{l:seamdatum}
Let $0<\rho<\delta<\theta<1$, $\alpha>0$ and $C,D\in\mathcal A_\rho(\mathcal L(\mathcal X))$, with $\|C\|_{[\rho]}+\|D\|_{[\rho]}\le u^\alpha$. For all sufficiently small $u$ there is a linear map from $g\in\mathcal A_\delta(\mathcal X)$ to $(v,w)\in\mathcal X\oplus\mathcal A_\theta(\mathcal X)$ such that
\begin{equation}\label{e:seamdatum}
\begin{aligned}
(z-H-D(z))w(z)&=(1+C(z))v+g(z),\qquad w(\infty)=0,\\
\|v\|_\infty+\|w\|_{[\theta]}&\le C_*\|g\|_{[\delta]} .
\end{aligned}
\end{equation}
The constant is independent of $u,C,D$.
\end{lemma}
\begin{proof}
\step{Reduction to a finite band}
For smooth $a$ on $[0,L]$ the kernel of $a(H)-a(0)$ satisfies
\begin{equation}\label{e:seamkernel}
|K_a(x,y)|\le C_N\|a\|_{C^{k_N}}u^{-m}(1+\dist(x,y)/u)^{-N}.
\end{equation}
Indeed for $c=1,L$ the functions $a(c\exp(-s_0 r^2/2))-a(0)$ have Schwartz seminorms bounded by finitely many derivatives of $a$. Apply the kernel bound in Lemma~\ref{l:gain2} to these profiles, summing a dyadic partition at infinity. On a fixed band the heat trace gives $\rk\id_{[\epsilon,L]}(H)\le C_\epsilon u^{-m}$ for $\epsilon>0$.

Choose numbers
\[
\rho<r_1<r_2<\gamma_1<\gamma_0<\gamma<\delta .
\]
Write $P_i=\chi_i(H)$, $i=0,1,2$, with $0\le\chi_i\le1$ smooth, vanishing near zero, $\chi_{i+1}=1$ on $\supp\chi_i$, $\chi_0=0$ on $[0,r_1]$ and $\chi_0=1$ on $[r_2,L]$. Take $V=\im\id_{[\epsilon_0,L]}(H)$ containing $\im P_2$ with fixed $\epsilon_0>0$. Put $n=\dim V$. For $|z|\ge\gamma_1$ let
\[
\begin{aligned}
R_0&=(1-P_0)(z-H)^{-1}, & B&=(1-DR_0)^{-1},\\
A&=P_0 B D P_1,& C'&=P_0(B(1+C)-1)P_1,\qquad g'=P_0 B g .
\end{aligned}
\]
The first operator uses the smooth multiplier set to zero above $r_2$, so $R_0$ and $B$ are uniformly bounded by \eqref{e:seamkernel} and a Neumann series. We use $g'$ only for $|z|\ge\delta$. It suffices to solve in $V$
\begin{equation}\label{e:seamband}
(z-H-A(z))h(z)=(P_0+C'(z))v'+g'(z),\qquad h(\infty)=0 .
\end{equation}
On $\ker P_0$, the component of $h$ vanishes first near infinity and then everywhere by analyticity. Hence $P_1 h=h$. Set
\[
v=P_1v',\qquad y=B((1+C)v+g+Dh),\qquad w=h+R_0 y .
\]
Then $(z-H)h=P_0y$, whence $(z-H)w=y=(1+C)v+g+Dw$.

\step{One Hilbert norm for all coefficients}
Write $F_j$ for the $z^{-j}$ coefficient of $F=A,C'$. By Cauchy's estimate,
\[
F_jP_2=F_j,\qquad \|F_j\|_{\mathcal X\to\mathcal X}
\le C u^\alpha\gamma_1^j.
\]
Each $F_j$ has a smooth kernel since there is a finite spectral multiplier at each end. By duality on each output fibre, integrating its matrix norm in the second variable costs at most a fixed multiple of the displayed bound. Use normalized volume and set
\[
\dd\nu_x(y)=\sum_{F,j}\gamma_0^{-j}|F_j(x,y)|\,\dd y,\qquad
\sup_x\nu_x(M)\le C u^\alpha .
\]

Fix $0<\eta<\min(1/2,\alpha/m)$, $b=u^{1-\eta}$ and $a>m+2$. With $K_b(z,y)=b^{-m}(1+\dist(z,y)/b)^{-a}$ solve
\[
\pi(y)=1+c u^{-\alpha}\iint\pi(x)K_b(z,y)\,\dd\nu_x(z)\,\dd x .
\]
The integral operator has $L^1$ norm at most $1/2$ for fixed small $c>0$. The positive Neumann series, the equation and the triangle inequality give
\[
1\le\pi\le C b^{-m},\qquad \int\pi\le2,\qquad
\pi(x)/\pi(y)\le(1+\dist(x,y)/b)^a .
\]
Give $V$ the $L^2(\pi\,\dd x)$ norm. By $F_j=F_jP_2$ and \eqref{e:seamkernel}, for $N>a$,
\[
\begin{aligned}
|F_j(x,y)|&\le C\gamma_0^j\int u^{-m}
(1+\dist(z,y)/u)^{-N}\,\dd\nu_x(z)
\le C\gamma_0^j u^{-m\eta}\int K_b(z,y)\,\dd\nu_x(z),\\
\int\pi(x)|F_j(x,y)|\,\dd x&\le C u^{\alpha-m\eta}\gamma_0^j\pi(y),\\
\|F_j\|_\pi&\le C u^{\alpha-m\eta/2}\gamma_0^j .
\end{aligned}
\]
The last line is Schur's test. Conjugating $H,P_0$ by $\sqrt\pi$ changes their kernels by the factor $\sqrt{\pi(x)/\pi(y)}-1$, bounded by $C(\dist(x,y)/b)(1+\dist(x,y)/b)^a$. Both absolute integrals of the change are $O(u/b)$ by \eqref{e:seamkernel}. Compare the two sesquilinear forms on the whole weighted space and then restrict to $V$. With adjoints on this restriction,
\[
\|H-H^*\|_\pi+\|P_0-P_0^*\|_\pi\le C u^\eta,\qquad
\|H\|_\pi+\|P_0\|_\pi\le C .
\]

\step{Bounds for the quotient and the invariant subspace}
Choose $0<2\beta\le\min(\eta,\alpha-m\eta/2)$ and $\epsilon=u^\beta$. In $\cK=V\oplus\ell^2(\N_{\ge1};V)$ denote the inclusion of the first summand by $\iota$ and put $Q=1-\iota\iota^*$. Define
\[
\begin{aligned}
\mathbb T x&=\left((H+A_0)x_0+\epsilon^{-1}
\sum_{j\ge1}\gamma^{1-j}A_jx_j,\
\epsilon x_0,\gamma x_1,\gamma x_2,\ldots\right)\\
&=(H_0\oplus R)x+E x,\qquad H_0=(H+H^*)/2 .
\end{aligned}
\]
The tail shift has norm $\gamma$. Since $\gamma_0/\gamma<1$, $\|E\|\le C\epsilon$ and $\rk E\le2n$. Choose
\[
\delta<\delta_1<\sigma_-<\sigma<\sigma_+<r<\theta_1<\theta .
\]
Only $\sigma$ may depend on $u$. For $|z|>\gamma$ elimination of the tail gives the finite matrix $z-H-A(z)$. Its determinant is nonzero near infinity, so one can choose $|z|=\sigma$ disjoint from the spectrum. All resolvent poles outside have finite-rank principal parts. Take $U$ to be the outer spectral space of $\mathbb T^*$ and $S=U^\perp$, with orthogonal projections $P_U,P_S$. Then $S$ is invariant under $\mathbb T$ and equals the range of the inner Riesz projection. Put $T_U=P_U\mathbb T|_U$, $T_S=\mathbb T|_S$.

We claim
\begin{equation}\label{e:seamsplit}
\|T_U^{-1}\|\le\delta_1^{-1},\qquad \|QP_U\|\le C\epsilon,
\qquad \|T_S\|\le\theta_1 .
\end{equation}
Omit the first assertion when $U=0$. Write $k=\dim U$. After subtraction of a map of rank at most $n$, $T_U^*$ has norm at most $\gamma+C\epsilon$. Thus if $k>n$ its singular values give
\[
\sigma_-^k\le|\det T_U^*|\le C^n(\gamma+C\epsilon)^{k-n},
\qquad k\le C'n\le C''u^{-m}.
\]
Let $T_j$ be the leading $j$-dimensional block in a unitary upper triangularization of $T_U^*$, on the invariant subspace $U_j$. Write $q_j=\|Q|_{U_j}\|$, $q_0=0$. In dimension $j$, taking the strictly upper triangular part costs at most $\lceil\log_2(2j)\rceil$ in operator norm. Indeed pad the matrix by zeros to a power of two and repeatedly bisect the diagonal blocks. At each level the upper right rectangles have mutually orthogonal initial spaces and mutually orthogonal final spaces. Apply this bound to $T_j-T_j^*$, whose upper part agrees with that of $T_j$. The $H_0$ terms cancel. In the compression of $R^*-R$ the leading block has norm at most $2\gamma q_{j-1}^2$, and the last column and row off the diagonal each cost at most $2\gamma q_{j-1}$. Discard the last diagonal entry. Thus
\[
\|T_j-\operatorname{diag}T_j\|
\le C\log(2+k)(\epsilon+q_{j-1}).
\]
Fix $C_1$ larger than $\|E\|/(\epsilon(\delta_1-\gamma))$ uniformly. If $q_{j-1}\le C_1\epsilon$, the last bound is less than $\sigma_- -\delta_1$ for small $u$. Thus $\|T_j^{-1}\|\le\delta_1^{-1}$ and
\[
(Q|_{U_j}) T_j=R^*(Q|_{U_j})+Q E^*|_{U_j},\qquad
q_j\le(\gamma q_j+\|E\|)/\delta_1\quad
\Longrightarrow\quad q_j\le C_1\epsilon .
\]
Induction proves the first two bounds in \eqref{e:seamsplit}.

The bound on $QP_U$ expresses $U$ as a graph of slope $O(\epsilon)$ over $U_0=\iota\iota^*U$. Rotate the singular vector planes of this graph to carry $U_0$ onto $U$. The unitary differs from $1$ by rank at most $2k$ and norm $O(\epsilon)$. Thus on $U_0^\perp$ the operator $T_S$ is unitarily equivalent to
\[
T=X+F,\qquad X=H_S\oplus R,\qquad H_S=H_S^*,\quad
\rk F\le N=C_2 n,\quad \|F\|\le C\epsilon ,
\]
where $H_S$ is the compression of $H_0$ on the first summand. For $R_*=0\oplus R$ and $|\zeta|\le1/r$ take
\[
p(\zeta)=\log\det\big((1-\zeta T)(1-\zeta R_*)^{-1}\big),\qquad p(0)=0 .
\]
The determinant is nonzero since $\Spec T\subset\{|z|\le \sigma\}$. The perturbation of the identity has rank at most $n+N$ and bounded norm, so $\Re p\le Cn$. Near zero, differentiate along $R_*+t(T-R_*)$, expand the inverse and integrate for $0\le t\le1$. Cyclicity under the trace gives
\[
p(\zeta)=-\sum_{j\ge1}\frac{\zeta^j}{j}\Tr(T^j-R_*^j),\qquad
|\Tr(T^j-R_*^j)|\le C'nj r^j .
\]
For the inequality take Fourier coefficients of $Cn-\Re p\ge0$ on $|\zeta|=1/r$. Each is bounded by the mean $Cn$. The traces are of finite-rank differences.

For even $j$ put $a_j^j=\Tr|H_S|^j+N\gamma^j$, and let $P$ project onto $\im F$. For $1\le l\le j$,
\[
\|X^lP\|_{S_{j/l}}\le a_j^l,\qquad
\|F\|_{S_j}\le C N^{1/j}\epsilon .
\]
Indeed the $i$th singular value of $X^lP$ is bounded by $\max(s_i(H_S)^l,\gamma^l)$ and is zero for $i>N$. Every word in $T^j-X^j$ cycles to a product of blocks $X^l P F$, allowing $l=0$. The sum of the reciprocals of the displayed Schatten exponents over all factors is one. Hölder's inequality gives
\[
\begin{aligned}
|\Tr(T^j-X^j)|&\le(a_j+C N^{1/j}\epsilon)^j-a_j^j
\le (\exp(Cj\epsilon/\gamma)-1)a_j^j,\\
a_j^j&=\Tr(X^j-R_*^j)+N\gamma^j\\
&\le C n j r^j +N\gamma^j+(\exp(Cj\epsilon/\gamma)-1)a_j^j .
\end{aligned}
\]
Take the least even $j\ge K\log(1/u)$ with fixed $K$ so large that $r\exp(m/K)<\theta_1$. Since $j\epsilon=o(1)$ and $n\le C u^{-m}$, the last term can be absorbed and
\[
\limsup_{u\downarrow0}\|T_S\|\le
\limsup_{u\downarrow0}\big(\max(a_j,\gamma)+C\epsilon\big)
\le r\exp(m/K)<\theta_1 .
\]
This finishes \eqref{e:seamsplit}.

\step{One initial condition}
Set $\mathcal J=\iota^*|_U$. From \eqref{e:seamsplit} and the first row of $\mathbb T^*$,
\[
\|\mathcal J a\|_\pi^2\ge(1-C\epsilon^2)\|a\|^2,\qquad
\mathcal J T_U^*=H\mathcal J+E_1,\qquad \|E_1\|\le C\epsilon .
\]
The derivatives of $(1-\chi_0(\lambda))\lambda^l$ through fixed order $k$ on $[0,L]$ cost at most $C_k(1+l)^k r_2^l$. By \eqref{e:seamkernel} and the weight ratio bound, $\|(1-P_0)H^l\|_\pi\le C(1+l)^k r_2^l$ for some fixed $k$. Since $r_2<\delta_1$, iteration yields
\[
(1-P_0)\mathcal J=\sum_{l\ge0}(1-P_0)H^l E_1(T_U^*)^{-l-1},
\qquad \|P_0^*\mathcal J a\|_\pi\ge(1-C\epsilon)\|a\|.
\]
Write $g'=\sum_{j\ge0}g'_j z^{-j}$ and $G=\|g\|_{[\delta]}$. Then $\|g'_j\|_\pi\le C\delta^j G$ by $\int\pi\le2$. Define
\[
\begin{aligned}
B_U&=P_U\iota P_0+\sum_{j\ge0} T_U^{-j}P_U\iota C'_j,\qquad
b_U=\sum_{j\ge0}T_U^{-j}P_U\iota g'_j,\\
v'&=-B_U^*(B_UB_U^*)^{-1}b_U,\qquad f=(P_0+C')v'+g' .
\end{aligned}
\]
The perturbation of $P_U\iota P_0$ is $O(\epsilon^2)$ since $\gamma_0<\delta_1$. Its unperturbed adjoint is $P_0^*\mathcal J$, hence $B_UB_U^*\ge(1-C\epsilon)^2$ and $\|v'\|_\pi\le CG$. For $U=0$ take $v'=0$. With $Y_j=P_U\iota f_j$,
\[
\sum_{j\ge0}T_U^{-j}Y_j=0,\qquad \|f_j\|_\pi\le C\delta^j G .
\]

Now solve the two rows, starting with the quotient,
\[
\begin{aligned}
x_U(z)&=-\sum_{j\ge1}\sum_{a=0}^{j-1} z^{-a-1}T_U^{-(j-a)}Y_j,\\
x_S(z)&=(z-T_S)^{-1}(P_S\iota f(z)+P_S\mathbb T x_U(z)).
\end{aligned}
\]
On $|z|\ge\theta$ the first series costs at most $C G\theta^{-1}\sum_{a\ge0}(\delta/\theta)^a\sum_{b\ge1}(\delta/\delta_1)^b$ and the resolvent norm is at most $(\theta-\theta_1)^{-1}$. Multiplication by $z-T_U$ gives $\sum_{j\ge1}(z^{-j}Y_j-T_U^{-j}Y_j)=P_U\iota f(z)$. Hence $(z-\mathbb T)(x_U+x_S)=\iota f$. Its tail entries are $\epsilon\gamma^{j-1}z^{-j}h$ for $h=\iota^*(x_U+x_S)$, so the first row is precisely \eqref{e:seamband}. Both solutions vanish at infinity. A wider cutoff equal to one on $V$ has kernel of $L^2$ row norm at most $C u^{-m/2}$ by \eqref{e:seamkernel}. As $\pi\ge1$, we obtain in the original norm
\begin{equation}\label{e:seamloss}
\|v\|_\infty+\|w\|_{[\theta]}\le C u^{-m/2}G .
\end{equation}

\step{Removing the factor $u^{-m/2}$}
For $\delta\le a<b<\theta$ fix $a<a_1<b_1<b$ and a smooth $\chi$ equal to zero below $a_1$ and to one above $b_1$. For $p=\sum_{j\ge0}p_j z^{-j}\in\mathcal A_a(\mathcal X)$ take
\[
\begin{aligned}
v_p&=-\sum_{j\ge0}H^{-j}\chi(H)p_j ,\\
w_p&=(1-\chi(H))(z-H)^{-1}p
-\sum_{j\ge1}\sum_{l=0}^{j-1}z^{-l-1}H^{-(j-l)}\chi(H)p_j .
\end{aligned}
\]

All inverse powers are cut off. By \eqref{e:seamkernel}, $\|H^{-j}\chi(H)\|\le C(1+j)^k a_1^{-j}$. The two series converge by $a/b<1$ and $a/a_1<1$. Direct multiplication gives
\[
\begin{aligned}
(z-H-D)w_p-(1+C)v_p&=p-(Dw_p+Cv_p),\\
\|v_p\|_\infty+\|w_p\|_{[b]}&\le C_{a,b}\|p\|_{[a]},\\
\|Dw_p+Cv_p\|_{[b]}&\le C_{a,b}u^\alpha\|p\|_{[a]} .
\end{aligned}
\]
Choose a fixed integer $q$ with $q\alpha>m/2$ and radii $\delta=a_0'<\cdots<a_q'<\theta$. Start with $p=g$ and use the last residual on each successive circle. Apply \eqref{e:seamloss} between $a_q'$ and $\theta$ to the last residual. On adding the solutions the intermediate terms cancel. The cost is bounded by $C(\sum_{j<q}u^{j\alpha}+u^{q\alpha-m/2})G$. All choices up to the right inverse of $B_U$ depend only on the operators, so this is the asserted linear map.
\end{proof}

\begingroup
\small
\raggedright
\setlength{\emergencystretch}{2em}
\newcommand{\arxref}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\endgroup

\end{document}